\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{correction}[theorem]{Correction}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{hislayer}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{3.0em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{4.5em}{4.2em}}
\makeatother
\hypersetup{pdftitle={Book I, Tome A: Schemes, descent, representable functors, duality and étale cohomology},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\providecommand{\gr}{\operatorname{gr}}

\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}
\newcommand{\findingfield}[2]{\par\smallskip\noindent#1.\ #2\par}
\space
\usepackage{tome-onepass}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}
\hypersetup{pdftitle={Book I, Tome A: Through the Trenches of the Elements. Schemes, descent, representable functors, duality and étale cohomology after EGA IV},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development; working version of 16 December 2026}}%
\begin{titlepage}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~I\quad Tome~A\par}
\vspace{8mm}
{\Huge\bfseries Through the Trenches\par of the Elements\par}
\vspace{9mm}
{\large Schemes, descent, representable functors,\par duality and étale cohomology after EGA~IV\par}
\vfill
{\large AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
\vspace{2mm}
{\normalsize No human review.\par}
\vspace{7mm}
{\large Working version of 16 December 2026\par}
\vspace{2mm}
{\normalsize Unfinished. The series will be continued.\par}
\vspace{8mm}
\begin{withouthis}
\begin{minipage}{\textwidth}\small\seriesfrontnote\end{minipage}\par
\end{withouthis}
\end{titlepage}
\hypersetup{pageanchor=true}
\input{his/front.tex}
\chapter*{Scope and status}
This reference work brings together the scheme-theoretic results arising
from Grothendieck's published work and Montpellier notes, together with
their subsequent development and the constructions checked for this volume.
The present text is incomplete. The sections printed here contain settled
statements and their proofs; their inclusion does not assert completion
of the surrounding chapter or of the volume.

The sections start from their sources, cited at their exact statements and methods. In particular,
Grothendieck's local-ring question, Ferrand's reconstruction from prime
localizations, and Kleiman's clarification of meromorphic functions
organize the first included sections. Constructions assembled from those
sources are proved in full.

The mathematics and the text of this tome are AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode. No human expert has checked the mathematics. Claude Opus 5.5 (Anthropic), at effort max and at effort high, and Claude Fable 5.2 (Anthropic), at effort max, edited it for publication on 15 and 16 December 2026: they chose the sections, wrote the front matter, put the bibliography in order and edited the wording, inside statements and proofs as well. Three statements are in their formulation: Theorems~\ref{c6perm:primitive-defining} and~\ref{c6perm:alternating-catalogues}, which carry the hypotheses that their proofs use, and Theorem~\ref{c2arith:h0a2-114}, which uses the generalized Riemann hypothesis for Dirichlet $L$-functions as proved by Alp\"oge \citep{c2arith:AlpogeRemark}.

\paragraph{Writing and mathematical discovery.}
The organization of a proof can reveal a condition that its first formulation
left implicit. We keep the constructions, comparison maps and examples together
so that the passage from a proposed statement to its exact hypotheses remains
visible. A failed comparison is then part of the mathematics: its defect names
the additional structure that a successful theorem must control.

Toën's account of Grothendieck's manuscripts closes by connecting the act of
writing with mathematical discovery
\citep[76:02--76:38]{c2toen2025}. His lecture places the
\emph{Esquisse d'un programme} within the continuing mathematical work of the
Montpellier period. The opening of the \emph{Esquisse} itself presents a set of
connected research directions, with their origins and the questions they raise
\citep[\S1, pp.~7--8]{c2esquisse1984}.
For the subjects treated here, this suggests a concrete way of reading the
notes: identify the construction being sought, state the comparison it should
satisfy, and follow the examples until the necessary hypotheses can be named.
The letter to Serre of 25 July 1985 supplies a direct written witness to the
place of expression in that process
\citep[letter of 25 July 1985, p.~272]{c2grothserre1985}.
We use Toën's lecture as historical interpretation beside these primary texts.
Every mathematical assertion in the chapters has its own proof or its own
precise source.

\chapter*{Plan of the tome}
\label{ch:plan-of-the-tome}
The chapters below describe the mathematical organization of the tome. Each printed chapter is written in part. The two chapters listed at the end are still to be written, and the placement of the remaining manuscript material is not yet final.

\paragraph{Chapter~\ref{ch:local-algebra}: Local algebra and complete presentations.}
Completion, ordinary finite presentation and compatible finite realizations are compared through their exact hypotheses. Manuscript cotes cited in the current text: 23. Written in part; the printed text begins on p.~\pageref{ch:local-algebra}. 

\paragraph{Chapter~\ref{ch:local-ring-networks}: Schemes and their local-ring networks.}
Local rings, specialization and gluing recover scheme-theoretic structures and morphisms. No manuscript cote is cited as a direct source in the current text of this chapter. Written in part; the printed text begins on p.~\pageref{ch:local-ring-networks}. 

\paragraph{Chapter~\ref{ch:morphisms-and-fibers}: Local isomorphisms and fiber dimensions.}
Geometric fibers, flatness, representability and their local comparison arguments are developed. Manuscript cotes cited in the current text: 29, 31, 57, 58, 100. Written in part; the printed text begins on p.~\pageref{ch:morphisms-and-fibers}. 

\paragraph{Chapter~\ref{ch:divisors-and-meromorphic-functions}: Coherent modules, divisors and meromorphic functions.}
Sheaf localization and regular denominators control meromorphic functions and Cartier divisors. The archival comparison includes cote~23, with the letters credited to their actual authors at the cited passages. Written in part; the printed text begins on p.~\pageref{ch:divisors-and-meromorphic-functions}. 

\paragraph{Chapter~\ref{ch:descent-and-limits}: Descent and limits.}
Henselian comparison, inverse limits and étale descent are treated with their effectivity conditions. Manuscript cotes cited in the current text: 66. Written in part; the printed text begins on p.~\pageref{ch:descent-and-limits}. 

\paragraph{Chapter~\ref{ch:representable-functors}: Representable functors and moduli.}
Torsors, principal parts and natural operations are organized through representable functors. Manuscript cotes cited in the current text: 23, 43, 68. Written in part; the printed text begins on p.~\pageref{ch:representable-functors}. 

\paragraph{Chapter~\ref{ch:infinitesimal-lifting}: Infinitesimal lifting and divided powers.}
Formal smoothness, coefficient algebras and divided powers are compared with ordinary lifting problems. Manuscript cotes cited in the current text: 22, 37. Written in part; the printed text begins on p.~\pageref{ch:infinitesimal-lifting}. 

\paragraph{Chapter~\ref{ch:derived-divided-powers}: Derived and divided-power constructions.}
Derived limits, cotangent complexes and absolute divided powers are compared on their stated sites and categories. No manuscript cote is cited as a direct source in the current text of this chapter. Written in part; the printed text begins on p.~\pageref{ch:derived-divided-powers}. 

\paragraph{Chapter~\ref{ch:homotopical-depth}: Local homotopical depth and integral torsion.}
Local homotopy, supported cohomology and integral torsion determine the depth comparisons. No manuscript cote is cited as a direct source in the current text of this chapter. Written in part; the printed text begins on p.~\pageref{ch:homotopical-depth}. 

\paragraph{Chapter~\ref{ch:induced-nerve-defects}: Pointwise defects of induced nerves.}
Comma-category homology measures the defect of comparison maps for induced nerves. No manuscript cote is cited as a direct source in the current text of this chapter. Written in part; the printed text begins on p.~\pageref{ch:induced-nerve-defects}.

\paragraph{Chapter~\ref{ch:fundamental-groups}: Fundamental groups and finite coverings.}
Finite covers, valuations and ramification boundaries control fundamental-group reconstruction. Manuscript cotes cited in the current text: 29, 31, 34. Written in part; the printed text begins on p.~\pageref{ch:fundamental-groups}. 

\paragraph{Chapter~\ref{ch:integer-valued-field}: Relative integer-valued polynomials over a field.}
Relative integer-valued polynomial constructions are classified over field bases. No manuscript cote is cited as a direct source in the current text of this chapter. Written in part; the printed text begins on p.~\pageref{ch:integer-valued-field}.

\paragraph{Chapter~\ref{ch:relative-tensor-operations}: Relative tensor operations over a ring epimorphism.}
Tensor, composition and intersection operations are compared over an epimorphic coefficient extension. No manuscript cote is cited as a direct source in the current text of this chapter. Written in part; the printed text begins on p.~\pageref{ch:relative-tensor-operations}.

\paragraph{Chapter~\ref{ch:arithmetic-consequences}: Arithmetic consequences and finite covering categories.}
Explicit arithmetic inputs are transferred to geometric exceptional loci and finite-covering questions. Manuscript cotes cited in the current text: 29, 34, 100. Written in part; the printed text begins on p.~\pageref{ch:arithmetic-consequences}. 

\paragraph{Planned chapter 15: Duality, differentials and discriminants.}
The remaining comparisons connect duality constructions, differential invariants and discriminants. To be written.

\paragraph{Planned chapter 16: Étale cohomology, purity and traces.}
The remaining cohomological comparisons concern étale cohomology, purity morphisms and trace constructions. To be written.

\paragraph{Unresolved allocation.}
Further statements from the manuscripts remain to be placed. They may require further chapters or the division of an existing chapter, so the plan is not yet a final partition of the tome.

\space
\chapter*{New findings}
The integer-valued-polynomial classification over an arbitrary Noetherian
domain is Theorem~\ref{c6int:classification}, p.~\pageref{c6int:classification}.
Its conductor and residue-separation arguments are
Theorem~\ref{c6int:conductor-free} and Proposition~\ref{c6int:residue-separation}.
The quadratic-order consequence is Corollary~\ref{c6int:quadratic-orders}.
The full closed-fiber Hopf cohomology formula is
Theorem~\ref{c5agbasic33:687}, with its additive example in
Corollary~\ref{c6diag:alpha-pinched}.

The local-ring reconstruction criterion is
Theorem~\ref{thm:network-reconstruction}, p.~\pageref{thm:network-reconstruction};
its exact affine-line source test is
Theorem~\ref{thm:network-source}, p.~\pageref{thm:network-source}.
The two examples that delimit reconstruction by specialization data
appear on pp.~\pageref{thm:network-failure}--\pageref{thm:network-uniqueness-failure}.

The prescribed-localization realization is
Theorem~\ref{thm:meromorphic-realization}, p.~\pageref{thm:meromorphic-realization}.
The necessary and sufficient closed-support criterion is
Theorem~\ref{thm:meromorphic-support}, p.~\pageref{thm:meromorphic-support}.
The Cartier-germ formulas on p.~\pageref{cor:meromorphic-cartier} are
standard divisor definitions at the corrected meromorphic stalk.
The fixed-order natural-bundle classification is Theorem~\ref{theorem-fixed-order-natural-bundles}, p.~\pageref{theorem-fixed-order-natural-bundles}. Cliff's sharp weight bound over an arbitrary scheme is Theorem~\ref{theorem-natural-module-weight}, p.~\pageref{theorem-natural-module-weight}; the formal-locality criterion is Theorem~\ref{theorem-formal-locality-finite-order}.
The uniform-presentation criterion, including the distinction between an
ordinary finite realization and its inverse limit, is
Theorem~\ref{theorem-uniform-adic-presentations},
p.~\pageref{theorem-uniform-adic-presentations}.
The relation module makes the distinction precise:
Proposition~\ref{proposition-d11-dense-relations},
p.~\pageref{proposition-d11-dense-relations}, characterizes ordinary
finite presentation by a finite dense submodule.
Corollary~\ref{corollary-d11-separated-realization} identifies the
additional separatedness requirement.
The shrinking-ideal and finite-branch constructions are
Propositions~\ref{proposition-d11-decaying-ideals}
and~\ref{proposition-d11-finite-branches}.

The ordinary power-series differential obstruction and the exact
positive-characteristic criterion are
Theorems~\ref{theorem-characteristic-zero-power-series-obstruction}
and~\ref{theorem-positive-characteristic-power-series-criterion},
pp.~\pageref{theorem-characteristic-zero-power-series-obstruction}--\pageref{theorem-positive-characteristic-power-series-criterion}.

The henselian comparison and its normal integral counterexample are
Theorems~\ref{theorem-noetherian-henselian-comparison}
and~\ref{theorem-torsion-comparison-counterexample},
pp.~\pageref{theorem-noetherian-henselian-comparison} and
\pageref{theorem-torsion-comparison-counterexample}.
The polyhedral torsion criterion is Theorem~\ref{thm-vsd-pair},
p.~\pageref{thm-vsd-pair}; its analytic obstruction is computed in
Theorem~\ref{thm-vsd-brieskorn}, p.~\pageref{thm-vsd-brieskorn}.
Proposition~\ref{prop:valuation-inertia-repair},
p.~\pageref{prop:valuation-inertia-repair}, gives both the false arbitrary
valuation choice and its surjective Gauss repair.

The finite-projective inverse-limit theorem is stated with its full
effectivity hypotheses in Theorem~\ref{c2projlim:main},
p.~\pageref{c2projlim:main}.  Two complete proofs are included, using
compatible idempotents and henselian lifting.
The second-total derived adjunction, including noncommutative
coefficient rings, is Theorem~\ref{thm:c2q27:derived-lower-shriek},
p.~\pageref{thm:c2q27:derived-lower-shriek}.
The absolute divided-power comparison for arbitrary Grothendieck
topoi is Theorem~\ref{c2pd:absolute-topos},
p.~\pageref{c2pd:absolute-topos}.
The unbounded nerve-image criteria are
Theorem~\ref{fresh-abd-theorem-images},
p.~\pageref{fresh-abd-theorem-images}.

The field classification for integer-valued constructions is
Theorem~\ref{c2intfield:classification},
p.~\pageref{c2intfield:classification}.  Its tensor and composition
comparison over a general base is
Theorem~\ref{c2scalar:full-relative-comparison},
p.~\pageref{c2scalar:full-relative-comparison}.
Example~\ref{c2scalar:intersection-counterexample} and
Proposition~\ref{c2scalar:intersection-corrected},
pp.~\pageref{c2scalar:intersection-counterexample}--\pageref{c2scalar:intersection-corrected},
separate a flat submodule from a flat ambient epimorphic extension
in the finite-intersection formula.

\makeatletter
\renewcommand{\@pnumwidth}{2.5em}
\renewcommand{\@tocrmarg}{3.5em}
\makeatother
\tableofcontents
\mainmatter
\setcounter{chapter}{0}
\providecommand{\Tor}{\operatorname{Tor}}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Exal}{\operatorname{Exal}}
\providecommand{\Der}{\operatorname{Der}}
\providecommand{\m}{\mathfrak m}
\providecommand{\n}{\mathfrak n}
\providecommand{\aI}{\mathfrak a}

\chapter{Local algebra and complete presentations}
\label{ch:local-algebra}
\section{Completion and residue-field equations}
\emph{Methods: Koszul complexes with their transition maps,
fibrewise regular sequences, nilpotent filtrations and Bass modules.}

Pierre Deligne's letter to Grothendieck of 17 October 1966,
Montpellier cote~23, scans~60--65, asks for the local Tor comparison
and states the Artinian lifting problem for algebraic residue fields
\citep{letter}. The full nonlocal Tor comparison below retains the
canonical quotient-induced map. The two classes of local bases in the
second theorem distinguish universal flatness from universal freeness.
The perfect-ring and sequence-module ingredients are due to Hyman Bass
\citep[Theorem~P and \S\S1--2]{bass}. 

A system $\{V_r\}$ is pro-zero if, for every $r$, some later
transition $V_s\to V_r$ is zero. A levelwise map is a pro-isomorphism
if its kernel and cokernel systems are pro-zero.

\begin{theorem}[Deligne's completion comparison]\label{theorem-deligne-tor}
Let $A\to B$ be any homomorphism of Noetherian rings, let $\aI\subset A$ be an ideal, $N$ a finite $A$-module and $M$ a finite $B$-module. For every $p\ge0$ the quotient maps of $N$ induce a pro-isomorphism of $B$-modules
\[
 \{\Tor^A_p(N,M)/\aI^r\Tor^A_p(N,M)\}_r
 \longrightarrow \{\Tor^A_p(N/\aI^rN,M)\}_r .
\]
The inverse limit on the right is the $\aI$-adic completion of $\Tor^A_p(N,M)$.
\end{theorem}

\subsection{The two Koszul filtrations}
We prove the comparison at the level of its transition maps. For a finite sequence $x=(x_1,\ldots,x_d)$ in a ring $R$ set $I_r(x)=(x_1^r,\ldots,x_d^r)$, and write $K_r(H)$ for the homological Koszul complex on these powers with coefficients in $H$. From level $s$ to $r\le s$ the basis vector $e_i$ maps to $x_i^{s-r}e_i$ and the map in degree zero is the identity.

\paragraph{The Koszul calculation.}
If $R$ is Noetherian and $H$ finite over $R$, the systems $H_i(K_r(H))$ are pro-zero for $i>0$.

\begin{proof}
This is also the Koszul form of \cite[Tags 0911, 0921]{Stacks}. To specify the maps on coefficients, induct on $d$, starting with the empty sequence. Let $y=x_d$ and let $C_r$ use just the first $d-1$ generators. The cone of multiplication by $y^r$ gives
\[
0\to H_i(C_r)/y^r H_i(C_r)\to H_i(K_r(H))
 \to H_{i-1}(C_r)[y^r]\to0 .
\]
For the right map from level $s$ to $r$, follow the coefficient transition by multiplication by $y^{s-r}$. Induction treats both ends for $i>1$ and the left end for $i=1$. In the remaining term put $Q_r=H_0(C_r)$. The ascending chain $\ker(y^n:Q_r\to Q_r)$ stabilizes, say at $c$. The image of an element of $Q_s[y^s]$ in $Q_r$ is $y$-power torsion. It is killed by $y^{s-r}$ once $s\ge r+c$. In a short exact sequence with pro-zero ends a composite of two suitably late transitions kills the middle, which proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-deligne-tor}]
The zero ideal is immediate; choose generators $x_1,\dots,x_d$ otherwise. Take a resolution $F_\bullet\to N$ by finite free $A$-modules, in nonnegative homological degrees, and put $L=F_\bullet\otimes_A M$. Its homology is finite over $B$. Filter the total complex $K_r(A)\otimes_A L$ by Koszul degree. Its second page has entries
\[
 E^2_{ij}=H_i(K_r(H_j(L)))\,,\qquad 0\le i\le d ,
\]
where the Koszul differential uses the images of $x$ in $B$. By the preceding Koszul calculation every column except the zeroth is pro-zero. Every subquotient of such a system is pro-zero. Each differential into column zero therefore has pro-zero image. The filtration of total homology has at most $d+1$ pieces, so its edge map
\[
 \{H_p(L)/I_r(x)H_p(L)\}\longrightarrow
 \{H_p(K_r(A)\otimes_A L)\}
\]
has pro-zero kernel and cokernel. The map comes from the inclusion of the degree-zero Koszul component; the powers $x_i^r$ act null-homotopically in the Koszul complex.

For the other filtration let $T_r=K_r(A)\otimes_A F_\bullet$ and choose a free resolution $P_\bullet\to M$ over $A$. The first-quadrant double complex $T_r\otimes_A P_\bullet$ has total homology $H_*(T_r\otimes_A M)$ by flatness of the terms of $T_r$. Filtering by the resolution degree gives
\[
 {}'E^2_{ij}=\Tor_i^A(H_j(T_r),M).
\]
Bounded freeness of $K_r(A)$ identifies $H_j(T_r)$ with $H_j(K_r(N))$. This is zero for $j>d$ and pro-zero for $j>0$ by the preceding Koszul calculation over $A$. Applying the functor $\Tor_i^A(-,M)$ preserves zero transitions. As above only finitely many filtration pieces or differentials affect a fixed total degree. The edge map induced by $T_r\to H_0(T_r)$ gives a pro-isomorphism
\[
  \{H_p(T_r\otimes_A M)\}
  \longrightarrow \{\Tor_p^A(N/I_r(x)N,M)\}.
\]
All maps are natural in $M$, hence respect the $B$-action (lift its endomorphisms to $P_\bullet$ up to homotopy). The composite of the two edge maps is induced by $F_\bullet\to T_r\to N/I_r(x)N$, which resolves the given quotient map on $N$. Finally $\aI^{d(r-1)+1}\subset I_r(x)\subset\aI^r$ by counting exponents. These inclusions identify the two systems of quotients, and taking inverse limits of a pro-isomorphism gives the completion identity.
\end{proof}

\begin{corollary}[The direct positive-Tor reduction]\label{cor:deligne-direct-prozero}
Let $A\to B$ be a homomorphism of Noetherian rings, let $\aI\subset A$
be an ideal, and let $M$ be a finite $B$-module. For every $p>0$ and
every $r\geq1$ there is $s\geq r$ such that the map
\[
 \Tor_p^A(A/\aI^s,M)\longrightarrow\Tor_p^A(A/\aI^r,M)
\]
induced by the quotient $A/\aI^s\to A/\aI^r$ is zero. In particular
this holds for the local Noetherian setting and the reduction $M=B$
in Deligne's letter.
\end{corollary}
\begin{proof}
Set $N=A$ in Theorem~\ref{theorem-deligne-tor}. For $p>0$ the source
pro-system is zero, since $A$ is free over itself. The target is
therefore pro-zero, which means exactly the quantified vanishing
of the stated quotient-induced transition maps. This also follows
from the comparison of systems (1) and (4) in the Stacks Project,
Remark~51.21.9, Tag~0GA5: use its $P\to A$ for the present $A\to B$
and its finite coefficient module for $M$. Positive homology of
system (1), concentrated in degree zero, vanishes. Neither argument
asserts that the individual Tor groups vanish. The example below
shows why the transition maps are indispensable.
\end{proof}

\paragraph{The transition maps matter.}
For $A=B=k[t]$, $\aI=(t)$, $N=A$ and $M=k=A/(t)$, the individual groups $\Tor_1^A(A/(t^r),k)$ are all $k$. In the two-term resolution with differential $t^r$, a transition $s>r$ is multiplication by $t^{s-r}$ in degree one. After tensoring with $k$ it is zero. The canonical comparison in Theorem~\ref{theorem-deligne-tor} need not be an isomorphism at any common index. Finiteness on the coefficient side also matters: with $M=\bigoplus_{j\ge1}A/(t^j)$, the summand $j=s$ carries $1$ to $t^{s-r}\ne0$ for each $s\ge r$. Thus the higher Tor system in that case is not pro-zero.

\subsection{Universal lifting of field equations}
A \emph{triangular presentation} of a field $K/k$ here has a well-ordered family of generators $u_\alpha$, each algebraic over its predecessors. The relation $g_\alpha$ is its monic minimal polynomial over the field of the predecessors, with the coefficients represented by polynomials in them. A generator already in the preceding field is permitted. An ideal is \emph{nil} if every element is nilpotent, and \emph{T-nilpotent} if every sequence of its elements has a zero finite initial product.

\begin{theorem}[Lifting residue-field equations]\label{theorem-deligne-fields}
Every algebraic extension $K/k$ admits a triangular presentation. Fix any such presentation and a local ring $(A,\m)$ with a chosen isomorphism $A/\m\simeq k$. Choose an arbitrary lift $f_\alpha\in A[T_\beta\mid\beta<\lambda]$ of each equation, allowing variables of any index. For a fixed local ring $(A,\m,k)$, all such lifted algebras, for every triangular presentation of every algebraic extension of $k$, are flat over $A$ if and only if $A_{\mathfrak p}$ is a field for every prime $\mathfrak p\ne\m$. For necessity it suffices to test the presentation $k=k[X,Y]/(X,Y)$. If $\m$ is nil, the quotient by each finite set of lifted equations in the full polynomial ring is free over $A$, with the usual reduced monomials as basis.

All the lifted algebras above are free over $A$ if and only if $\m$ is T-nilpotent. It is enough to test all lifts of the countable presentation of $k$ by the equations $T_i=0$ for $i\ge1$.
\end{theorem}

\subsection{Proof of the field-equation criterion}
Here we separate two issues which coincide over Artinian local rings: the flatness of a lifted algebra and the existence of a basis for its underlying module.

\begin{proof}[Proof of Theorem~\ref{theorem-deligne-fields}]
Well-order a set of field generators $(u_\alpha)_{\alpha<\lambda}$ of $K/k$. The algebra generated by any subset is a field: every element belongs to a finite-dimensional intermediate field generated by a finite subset. The monic minimal polynomial of $u_\alpha$ over $k[u_\beta:\beta<\alpha]$ therefore has coefficients represented by polynomials in earlier $T_\beta$. Call the resulting polynomial $g_\alpha$. Transfinite induction identifies the quotient at stage $\alpha$ with $k[u_\beta:\beta<\alpha]$. Successor stages use division by a monic polynomial; at limit stages every polynomial and every membership expression uses finitely many variables and relations. This gives the claimed presentation.

Fix a finite set $S$ of indices. Include the indices in $S$ and all variables occurring in the chosen $g_\alpha,f_\alpha$ for $\alpha\in S$ in a finite set $W$. Put $P=A[T_\beta:\beta\in W]$, $Q=P/(f_\alpha:\alpha\in S)$. The quotient in the full polynomial ring is a polynomial algebra over $Q$. To show $Q$ flat, consider a prime $\mathfrak q$ of $P$ containing the chosen equations, over $\mathfrak p$ of $A$. When $\mathfrak p\ne\m$, $Q_{\mathfrak q}$ is a module over the field $A_{\mathfrak p}$ under our hypothesis. When $\mathfrak p=\m$, the local map $A\to P_{\mathfrak q}$ is flat and essentially of finite presentation. In the closed fiber, order the indices of $S$ increasingly and start with the variables in $W\setminus S$ as coefficient variables. The successive equations are monic in their own variables. They form a regular sequence in the polynomial ring over $k$, and also in its localization at $\mathfrak q/\m P$, since that prime contains all the equations. The fiberwise regular-sequence lemma~\cite[Tag 0470]{Stacks} gives flatness of $Q_{\mathfrak q}$ over $A$. Flatness can be checked at all source and target primes. This gives flatness of every finite quotient and hence of their filtered colimit.

Conversely, test flatness for the presentation $k=k[X,Y]/(X,Y)$. For $a,b\in\m$ lift the equations to $X(1+aX)$ and $Y(1+aX)+bX$. The ideals generated by $X$ and $1+aX$ are comaximal. The Chinese remainder theorem identifies their lifted quotient algebra with
\[
 A\times \big(A[1/a]/bA[1/a]\big)[Y].
\]
Indeed on the first component $X=Y=0$; on the second $a$ is invertible and $X=-1/a$. If this algebra is flat, then its second component and its constant polynomials are flat, being module summands. Thus $A[1/a]/bA[1/a]$ is flat over $A[1/a]$ for all $a,b\in\m$. Fix a prime $\mathfrak p\ne\m$ and take $a\in\m\setminus\mathfrak p$. For $b\in\mathfrak p$, the quotient $A_{\mathfrak p}/bA_{\mathfrak p}$ is flat. Tensoring $bA_{\mathfrak p}\hookrightarrow A_{\mathfrak p}$ with that quotient gives $bA_{\mathfrak p}=b^2A_{\mathfrak p}$. As $b$ is in the maximal ideal, Nakayama gives $bA_{\mathfrak p}=0$. This holds for every $b\in\mathfrak p$, so $A_{\mathfrak p}$ is a field.

We now prove the basis assertion, which contains more information than flatness of a finite quotient. Suppose $\m$ is nil. For each $\alpha\in S$ choose a monic triangular lift $h_\alpha$ of $g_\alpha$ to $A$. Let $D$ be generated by the coefficients of all the differences $f_\alpha-h_\alpha$ for $\alpha\in S$. There are finitely many coefficients. As each is nilpotent, $D^c=0$ for some $c$ (for generators with nilpotence exponents $c_j$, one can use $1+\sum_j(c_j-1)$). Work modulo $D$. Treat variables whose indices are outside $S$ as coefficient variables and adjoin the remaining variables in order. Division by each $h_\alpha$ shows that the quotient has a basis over $A/D$ consisting of the monomials with $T_\alpha$-degree less than $\deg_{T_\alpha}g_\alpha$ for $\alpha\in S$. Moreover the successive monic equations act injectively on polynomial modules with coefficients in \emph{any} $A/D$-module: their leading terms have coefficient one. At every step, division gives the same direct sum description with that coefficient module. The cone description of adjoining an element to a Koszul sequence now implies that $K(f_\alpha:\alpha\in S)\otimes_A V$ is exact in positive degrees for every $A/D$-module $V$.

For arbitrary $A$-modules $V$, the filtration by the $D^iV$ has finitely many factors killed by $D$. Each term of the Koszul complex is free over $A$, so the long exact sequences in homology give the same vanishing for all $V$. With $V=A$ this complex is a free resolution of the quotient $Q_S$. With varying $V$ it follows that $Q_S$ is flat. Lift the reduced monomial basis itself to $Q_S$ to get a map $F\to Q_S$ from the free $A$-module on these monomials. Reduction modulo $D$ is an isomorphism. The cokernel equals $D$ times itself, hence is zero by nilpotence. Since $Q_S$ is flat, the kernel too reduces to zero and vanishes by the same argument. This proves the finite-subfamily claim. The quotient by all the equations is the filtered colimit of the $Q_S$, and is flat.

Suppose next that $\m$ is T-nilpotent. In particular every element of $\m$ is nilpotent. Bass's Theorem~P~\cite{bass} says in this case that every flat $A$-module is projective. Projective modules over a local ring are free \cite[Tag 0593]{Stacks}, without a rank bound. This proves the universal freeness assertion under T-nilpotence.

Conversely suppose there exists a sequence $a_1,a_2,\dots\in\m$ with all initial products nonzero. Take $K=k$, let $u_i=0$ and lift its countably many equations to $T_i-a_iT_{i+1}$. Write $S$ for the quotient. Eliminating the first $j-1$ variables gives
\[
 S=\varinjlim_j A[X_j],\qquad X_j\longmapsto a_jX_{j+1}.
\]
This algebra is flat over $A$. Its augmentation $S\to A$ has a nonzero kernel: the image of $X_1$ at stage $j+1$ is $(a_1\cdots a_j)X_{j+1}$, nonzero for every $j$. On the other hand $S/\m S=k$ with basis the class of $1$. If $S$ were $A$-free it would have rank one. Writing $1$ in any basis of that free module gives a coefficient outside $\m$, hence a unit. Thus $1$ generates $S$ over $A$ and the augmentation would have zero kernel. This contradiction proves necessity, using only the indicated countable presentation.
\end{proof}

\paragraph{A nil, non-T-nilpotent base.}
For $A=k[a_1,a_2,\ldots]/(a_i^2:i\ge1)$ the maximal ideal is nil: each of its elements belongs to the nilpotent augmentation ideal of a finite-variable subalgebra. The squarefree monomials form a $k$-basis, so $a_1\cdots a_j$ is nonzero for every $j$. The last construction in Theorem~\ref{theorem-deligne-fields} therefore gives an explicit flat, nonfree lift over a ring with nil maximal ideal.

\paragraph{A nonflat two-equation lift.}
The nil hypothesis also has content for flatness. Put $A=k[s,t]_{(s,t)}$ and lift the two equations $X=Y=0$ for $k/k$ to
\[
 X(1+tX),\qquad Y(1+tX)+sX .
\]
The ideals $(X)$ and $(1+tX)$ are comaximal. In the first factor the second equation sets $Y=0$. In the second, $t$ is invertible and $X=-1/t$, so the resulting algebra is $A\times (A[1/t]/sA[1/t])[Y]$. Its second factor is nonzero and killed by the nonzero divisor $s$ of $A$. This lift is not $A$-flat. A local base without the nil hypothesis can thus fail even for two linear residual equations.

\begin{theorem}[Arbitrary lifts of a transfinite triangular field presentation]\label{c5agbasic28:590}
For every algebraic extension \(K/k\) of fields, there is an ordinal \(\lambda\) and a presentation
\[
K\cong k[T_\alpha\mid\alpha<\lambda]/(P_\alpha\mid\alpha<\lambda)
\]
such that \(P_\alpha\) is monic in \(T_\alpha\) and uses only variables with index at most \(\alpha\). Let \((A,\mathfrak m)\) be any commutative Artinian local ring equipped with an identification \(A/\mathfrak m\cong k\). For every family of polynomials
\[
\widetilde P_\alpha\in A[T_\beta\mid\beta<\lambda]
\]
whose reductions modulo \(\mathfrak m\) are the respective \(P_\alpha\) in \(k[T_\beta\mid\beta<\lambda]\), the algebra
\[
A[T_\beta\mid\beta<\lambda]/(\widetilde P_\alpha\mid\alpha<\lambda)
\]
is a free \(A\)-module. The lifted equations may involve variables of later index and need not remain triangular.
\end{theorem}
\begin{proof}
Since the maximal ideal of an Artinian local ring is nilpotent, hence T-nilpotent, this is a case of Theorem~\ref{theorem-deligne-fields}; we give the direct argument.
Well-order a set of generators of \(K/k\), and let
\(x_\alpha\) be the resulting generators. Put
\(K_\alpha=k(x_\beta\mid\beta<\alpha)\). Because the extension is
algebraic, the subalgebra generated by any finite subset is a field:
the inverse of a nonzero algebraic element is a polynomial in that
element, by its nonzero constant term in a minimal polynomial.
Thus \(K_\alpha=k[x_\beta\mid\beta<\alpha]\).
Lift the coefficients of the monic minimal polynomial of
\(x_\alpha\) over \(K_\alpha\) to polynomials in the earlier
variables. This gives \(P_\alpha\). Transfinite induction proves
the asserted presentation: the successor quotient is the indicated
simple field extension, and a limit quotient is the union of its
preceding quotients. This also covers a redundant generator, whose
minimal polynomial can have degree one.

Consider any finite set of lifted relations, indexed in increasing
order as \(\alpha_1<\cdots<\alpha_c\). Choose a finite set of
variables containing every variable in these lifted polynomials,
in their reductions, and the leading variables
\(T_{\alpha_i}\). In the polynomial ring over \(k\) on this finite
set, \(P_{\alpha_1},\ldots,P_{\alpha_c}\) is a regular sequence.
At each step the earlier equations use only earlier variables,
and the next equation is monic in a variable that does not occur
in any earlier equation. Multiplication by a monic polynomial
is injective over any coefficient ring, by comparison of the
highest coefficient; the quotient is nonzero and free over the
ring in the other variables. This proves the regular-sequence
claim even if intervening earlier equations were omitted.

Let \(S\) be the polynomial ring on the chosen finite set over
\(A\). For a prime of \(S\) containing the lifted relations,
its contraction to \(A\) is \(\mathfrak m\), since that ideal is
nilpotent. The localized map from \(A\) is flat and local, and
the displayed sequence remains regular in its closed fiber.
The fiberwise regular-sequence flatness criterion
\cite[Tag 00MG, Lemma 10.99.3; its preceding Lemmas 10.99.1--2]
{Stacks} makes the quotient by the lifted equations flat over
\(A\) at every such prime. Hence the finite-variable quotient
is flat over \(A\). Adding the unused polynomial variables
preserves flatness. This argument places no restriction on the
variables occurring in a lifted equation beyond its prescribed
reduction.

The quotient by all lifted relations is the filtered colimit of
the quotients by finite subsets of relations, so it is flat over
\(A\). For completeness, flatness commutes with this colimit
because tensor products commute with colimits and a filtered
colimit preserves injective maps of modules. A flat module over
a local ring with nilpotent maximal ideal is free
\cite[Tags 051F--051G, Lemmas 10.101.1--2]{Stacks}.
Indeed, choose lifts of a residue-field basis. They generate by
iteration of the equality \(M=F+\mathfrak mM\), since a power
of \(\mathfrak m\) is zero. In the resulting exact sequence
\(0\to L\to F\to M\to0\), flatness makes the reduction of
\(L\) zero, and \(L=\mathfrak mL\) then forces \(L=0\).
This proves freeness without a finite-generation assumption on
the module or the ordinal.
\end{proof}

\begin{lemma}[Effective Frobenius roots in finite function-field towers]\label{c5agbasic28:594}
Fix a prime \(p\), let \(C=\overline{\mathbb F}_p\) with effective finite-subfield arithmetic, and put \(k=C(t)\) for a transcendental element \(t\). Finite extensions are supplied by explicit field towers and bases. Write \(K^p=\{z^p:z\in K\}\).

For every explicitly presented finite extension \(K/k\), membership
in \(K^p\) is decidable, and the unique \(p\)-th root of an element
of \(K^p\) is computable. The same holds for iterated \(p\)-th roots.
\end{lemma}
\begin{proof}
All computations below take place in explicitly
given field bases. The perfect field \(C\) has computable inverse
Frobenius: a coefficient lies in a given finite subfield, where
Frobenius is a computable permutation. Thus
\(k^p=C(t^p)\), with basis \(1,t,\ldots,t^{p-1}\) for \(k/k^p\).
The definition and differential criterion for such bases are
\cite[Tags 07P1--07P2, Definition 15.47.1 and Lemma 15.47.2]{Stacks}.
Here the basis and its coordinate operations are elementary:
write \(f(t)/g(t)=f(t)g(t)^{p-1}/g(t)^p\), then group the numerator
monomials by their exponents modulo \(p\).

Let \(e_1,\ldots,e_d\) be the given \(k\)-basis of \(K\).
The \(pd\) elements \(t^ae_i\), with \(0\leq a<p\), form a
\(k^p\)-basis of \(K\). The elements \(e_i^p\) form a
\(k^p\)-basis of \(K^p\). They span because
\((\sum b_ie_i)^p=\sum b_i^pe_i^p\); if
\(\sum c_ie_i^p=0\) with \(c_i\in k^p\), take the unique roots
\(b_i\in k\) and use injectivity of Frobenius to obtain
\(\sum b_ie_i=0\), hence every \(c_i=0\).

Compute the coordinates of the \(e_i^p\) and of an input \(x\)
in the \(pd\)-element basis. Gaussian elimination over the
effective field \(C(t^p)\) decides and, when possible, solves
\[
                 x=\sum_{i=1}^d c_i e_i^p,
                 \qquad c_i\in C(t^p).
\]
The corresponding root is
\(\sum_i c_i^{1/p}e_i\). The roots of rational-function
coefficients are computed by dividing the exponents and applying
inverse Frobenius to their finite-field coefficients. This gives
an exact finite name. In a field Frobenius is injective, so this
root is unique. Iteration decides and computes any prescribed
finite number of Frobenius roots, stopping with a negative answer
at the first failed membership test. No separability assumption
on the finite tower entered the argument.
\end{proof}

\begin{lemma}[Singular derived matrices and square-coordinate graph points]\label{c5agbasic28:595}
Let \(k\) be perfect of characteristic two, let \(K/k\) be a field extension, and put \(K_0=\{u^2:u\in K\}\). Write \(d:K\to\Omega_{K/k}\) for the universal \(k\)-derivation, applied entrywise to matrices. For a trace-zero matrix
\(\mathsf T\in M_2(K)\), define
\[
 Z_{\mathsf T}=\{x\in K_0^2:\mathsf T x\in K_0^2\},\qquad
 \Gamma_{\mathsf T}=\{(x,\mathsf T x):x\in K^{\oplus2}\}.
\]
The following are equivalent: every \(k\)-derivation \(\delta:K\to K\)
has \(\det(\delta\mathsf T)=0\); \(Z_{\mathsf T}\ne0\); and
\(\Gamma_{\mathsf T}\cap K_0^4\ne0\).
If \(d\mathsf T=0\), then \(\dim_{K_0}Z_{\mathsf T}=2\).
If \(d\mathsf T\ne0\) and these conditions hold, then
\(\dim_{K_0}Z_{\mathsf T}=1\) and
\[
 \mathsf T=\mathsf T_0+zN,
 \quad \mathsf T_0,N\in M_2(K_0),\quad z\in K\setminus K_0,
 \quad N\ne0,\quad N^2=0,
 \qquad Z_{\mathsf T}=\ker_{K_0}N.
\]
Both constant matrices in this expression have trace zero.
\end{lemma}
\begin{proof}
Since \(k\) is perfect, the common constants of
all \(k\)-derivations of \(K\) are \(K_0=K^2\)
\cite[Tag 031W, Lemma 10.158.2]{Stacks}. We will also use the
existence and differential characterization of a possibly infinite
\(2\)-basis, \cite[Tag 07P2, Lemma 15.47.2]{Stacks}.
Every element uses finitely many basis monomials, so no finite
transcendence-degree assumption is needed.

We first record a consequence that keeps track of the coefficient
field. If \(db\ne0\) and \(da=u\,db\), extend \(b\) to a
\(2\)-basis and expand \(a\) in its square-free monomials over
\(K_0\). Vanishing of each partial derivative except the
\(b\)-derivative removes all monomials involving another basis
element. Thus \(a=A+Bb\), with \(A,B\in K_0\), and \(u=B\).
Equivalently, if every derivation annihilating \(b\) also
annihilates \(a\), then this conclusion holds; linear functionals
on the differential vector space show that \(da\) lies in
\(K\,db\).

Write \(\mathsf T=\begin{pmatrix}a&b\\c&a\end{pmatrix}\).
Assume all its derived matrices are singular. If \(db=dc=0\),
then \(\det(\delta\mathsf T)=(\delta a)^2\) forces \(da=0\).
If \(d\mathsf T\ne0\), one may therefore interchange the two
coordinates so that \(db\ne0\). Every derivation with
\(\delta b=0\) then has \(\delta a=0\). The preceding
observation gives \(a=A+Bb\) for \(A,B\in K_0\).
Choose a derivation \(\delta_0\) with \(\delta_0b=1\), using
the same \(2\)-basis. Singularity for \(\delta_0\) yields
\(\delta_0c=B^2\). Apply singularity also to
\(\delta_0+\delta\), where \(\delta b=0\); subtraction gives
\(\delta c=0\). Therefore \(c=C+Db\), with \(C,D\in K_0\),
and application of \(\delta_0\) shows \(D=B^2\). We obtain
\[
 \mathsf T=
 \underbrace{\begin{pmatrix}A&0\\C&A\end{pmatrix}}_{\mathsf T_0}
 +b\underbrace{\begin{pmatrix}B&1\\B^2&B\end{pmatrix}}_N.
\]
The nonzero matrix \(N\) has \(N^2=0\), trace zero, rank one,
and kernel \(K_0(1,B)\). As \(b\notin K_0\), a vector
\(x\in K_0^2\) has \(\mathsf T x\in K_0^2\) exactly when
\(Nx=0\): a nonzero coordinate of \(Nx\) would otherwise
express \(b\) as a quotient of two elements of \(K_0\).
This proves the normal form and the asserted one-dimensional
space. If a coordinate interchange was used, conjugating the
two constant matrices back preserves all of these properties.
If \(d\mathsf T=0\), all entries lie in \(K_0\) and the
space instead has dimension two.

Conversely, if a nonzero \(x\in Z_{\mathsf T}\) is given, then
\(\delta x=0\) and \(\delta(\mathsf T x)=0\), so
\((\delta\mathsf T)x=0\) for every derivation. Thus each
derived matrix is singular. Finally, projection on the first two
coordinates identifies
\(\Gamma_{\mathsf T}\cap K_0^4\) with \(Z_{\mathsf T}\).
This proves all equivalences and both dimension assertions.
\end{proof}

\begin{lemma}[A normalized symmetric tensor detects nonconstant derivatives]\label{c5agbasic28:596}
Let \(k\) be a field of characteristic two, \(W\) a \(b\)-dimensional \(k\)-space, and \(\beta:W\otimes W\to W^{(2)}\) symmetric and bilinear, normalized by \(\beta(x,x)=x^{[2]}\) in compatible bases (coordinatewise squaring). For a field extension \(K/k\), let \(\delta\) be a \(k\)-derivation of \(K\), applied entrywise. If \(s\in W_K\) satisfies \(\beta(s,\delta s)=0\), then \(\delta s=0\).
\end{lemma}
\begin{proof}
The restricted-power operation on derivations is
the classical operation in Jacobson's derivation algebra
\cite[Section I.1, equations (7)--(8) and Theorem 1,
pp. 206--207]{C5B28Jacobson}. In the present characteristic its
needed instance is immediate from the product rule:
\(\delta^2(ab)=\delta^2(a)b+a\delta^2(b)\), because the two
cross terms cancel. Inductively every
\(D_i=\delta^{2^i}\) is a \(k\)-derivation.

Fix compatible bases and put \(v_i=D_i(s)\). Let
\(M:W_K\to W_K^{(2)}\) be \(v\mapsto\beta(s,v)\), viewed as
a matrix over \(K\). By hypothesis \(Mv_0=0\). Differentiate
this equality by \(D_0\). Since the coefficients of \(\beta\)
belong to \(k\), and since \(\beta(v_0,v_0)=v_0^{[2]}\), the
result is \(Mv_1=v_0^{[2]}\). If
\(Mv_i=v_{i-1}^{[2]}\), apply \(D_i\). Every derivation
annihilates coordinatewise squares, so the same product rule
gives
\[
                  Mv_{i+1}=v_i^{[2]}\qquad(i\geq0).
\]

If vectors \(u_1,\ldots,u_c\) over a field are linearly
independent, their coordinatewise squares are linearly
independent as well: a nonzero maximal minor is changed to its
nonzero square. This uses injectivity of Frobenius, not its
surjectivity. Suppose now \(v_0\ne0\). Inductively, if
\(v_0,\ldots,v_i\) are independent and
\(\sum_{j=0}^{i+1}a_jv_j=0\), application of \(M\) gives
\(\sum_{j=1}^{i+1}a_jv_{j-1}^{[2]}=0\). All coefficients
\(a_1,\ldots,a_{i+1}\) vanish by the minor argument, and then
\(a_0=0\). Thus arbitrarily many independent vectors would lie
in the \(b\)-dimensional space \(W_K\), a contradiction.
Therefore \(v_0=\delta s=0\). The proof applies when \(k\) or
\(K\) is imperfect; for \(b=0\) the conclusion is immediate.
\end{proof}

\begin{theorem}[Sign-fixed schemes and the two zeros]\label{c5agbasic29:601}
For a nonzero unital commutative ring \(R\), the semiring \(G(R)\) adjoins an external zero \(\tau\) to the supported copy of \(R\): \(\tau\) is neutral for addition and absorbing for multiplication. Its supported zero is \(e=0_R\). The fixed-point scheme of sign on \(\mathbb A^d_{\mathbb Z}\) is
\[
 F_d=\operatorname{Spec}\mathbb Z[x_1,\ldots,x_d]/(2x_1,\ldots,2x_d).
\]
For \(d>0\) it is not flat over \(\mathbb Z\). Its characteristic-zero
fiber is the origin, whereas its characteristic-two fiber is the
whole affine space. Consequently the reduction of
\(\operatorname{Fix}_{G(\mathbb Z)}(-1)=\{\tau,e\}\) is a proper subset
of \(\operatorname{Fix}_{G(\mathbb F_2)}(-1)=G(\mathbb F_2)\). For a commutative ring \(A\) and \(d>0\), its base change to \(A\) is flat over \(A\) precisely when the ideal \(2A\) is generated by an idempotent.
\end{theorem}
\begin{proof}
For a ring \(A\), an \(A\)-point fixed by sign is a tuple
\((a_1,\ldots,a_d)\) with \(a_i=-a_i\), equivalently
\(2a_i=0\) for every \(i\). These equations are functorial and
give the displayed representing scheme. Over a field in which
\(2\) is invertible the quotient ring is the field itself; over
a field of characteristic two every equation vanishes.

As an \(A\)-module the coordinate ring of its base change has
the following explicit decomposition, indexed by monomials:
\[
 A[x_1,\ldots,x_d]/(2x_1,\ldots,2x_d)
 \simeq A\oplus\bigoplus_{\substack{\nu\in\mathbb N^d\\|\nu|>0}}
                  (A/2A)x^\nu.
\]
Indeed, the defining ideal consists exactly of polynomials whose
constant coefficient is zero and whose other coefficients belong
to \(2A\). For \(A=\mathbb Z\) and \(d>0\), the nonzero class
of \(x_1\) is killed by \(2\); a flat module over a domain is
torsion free, since tensoring the injection given by a nonzero
scalar preserves injectivity
\cite[Tag 0538, Lemma 15.22.9 and proof]{Stacks}. Thus the scheme
is not flat over \(\mathbb Z\).

For general \(A\) and \(d>0\), the decomposition shows that
flatness is equivalent to flatness of \(A/2A\): a direct summand
of a flat module is flat, and a direct sum of flat modules is flat.
The quotient \(A/2A\) is finitely presented. A finitely presented
flat module is projective
\cite[Tag 00NX, Lemma 10.78.2, equivalences (1)--(3) and proof]
{Stacks}. Therefore, if it is flat, the quotient sequence splits
and \(2A\) is a direct summand of the \(A\)-module \(A\).
Let \(p:A\to2A\) be the corresponding projection and put
\(e'=p(1)\). Then \(p(a)=ae'\) and \(p^2=p\) imply
\((e')^2=e'\), while \(2A=Ae'\). Conversely, such an idempotent
decomposes \(A=Ae'\oplus A(1-e')\); hence
\(A/2A\simeq A(1-e')\) is projective and flat. This argument
also covers the zero base ring.

Finally, the action of sign fixes the external zero \(\tau\)
in every \(G(R)\). A supported element is fixed exactly when its
amplitude \(a\in R\) satisfies \(2a=0\). In \(\mathbb Z\)
this gives just the supported zero \(e\), whereas in
\(\mathbb F_2\) every supported amplitude is fixed. Reduction
sends \(\tau\) to \(\tau\) and \(e\) to \(e\), and misses
the supported element of amplitude \(1\). The asserted inclusion
is therefore strict; the two different zeros have not been
identified.
\end{proof}

\begin{theorem}[Flatness in a split graded tensor decomposition]\label{c5agbasic29:602}
Let \(K\) be a commutative ring and let \(A,B,C\) be nonnegatively graded commutative \(K\)-algebras with \(A_0=B_0=C_0=K\). Let \(\psi:A\to B\) and \(\varphi:B\to C\) be graded \(K\)-algebra maps, with \(\varphi\) surjective, and let \(u:C\to B\) be a graded \(K\)-linear section of \(\varphi\). Put \(A_+=\bigoplus_{n>0}A_n\) and define the graded \(A\)-linear map \(v:A\otimes_K C\to B\) by \(v(a\otimes c)=\psi(a)u(c)\).

Assume that \(v\) is an isomorphism. Then:
\begin{align*}
 B\text{ is flat over }A
 &\quad\Longleftrightarrow\quad C\text{ is flat over }K,\\
 B\text{ is flat over }K
 &\quad\Longleftrightarrow\quad
 A\text{ and }C\text{ are flat over }K,\\
 C\text{ is flat over }B
 &\quad\Longleftrightarrow\quad A=K.
\end{align*}
Moreover, all homogeneous components of \(B\) are projective over \(K\)
if and only if all homogeneous components of both \(A\) and \(C\) are
projective over \(K\).
\end{theorem}
\begin{proof}
The assumption identifies \(B\), as an
\(A\)-module, with \(A\otimes_K C\). If \(C\) is flat over
\(K\), then for every \(A\)-module \(N\) the identity
\[
 N\otimes_A(A\otimes_K C)\simeq N\otimes_K C
\]
proves that \(B\) is flat over \(A\). Conversely, base change
along the degree-zero augmentation \(A\to K\) sends this module
to \(C\), so flatness of \(B\) over \(A\) implies flatness of
\(C\) over \(K\). This is the base-change argument of
\cite[Tag 00HI, Lemma 10.39.7 and proof]{Stacks}.

The decompositions \(A=K\oplus A_+\) and
\(C=K\oplus C_+\) show that both \(A\) and \(C\) occur as
\(K\)-module direct summands of \(A\otimes_K C\). Thus
\(K\)-flatness of \(B\) forces both to be flat. The converse
follows because a tensor product of flat modules is flat: its
tensor functor is the composite of the two exact tensor functors.

For the third equivalence put \(I=\ker(\varphi)\). It is
homogeneous and \(I_0=0\). Applying \(-\otimes_B B/I\) to
\(0\to I\to B\to B/I\to0\) gives
\[
 \operatorname{Tor}_1^B(B/I,B/I)\simeq I/I^2.
\]
If \(C=B/I\) is flat over \(B\), then \(I=I^2\).
Induction on positive degree proves \(I=0\): after all degrees
less than \(n\) vanish, the degree-\(n\) component of \(I^2\)
vanishes because both factors in each homogeneous product have
strictly positive degree. Hence \(\varphi\) is an isomorphism
and \(u=\varphi^{-1}\).

For \(a\in A_n\) with \(n>0\), let
\(c=\varphi(\psi(a))\in C_n\). Since \(u(1)=1\),
\[
 v(a\otimes1)=\psi(a)=v(1\otimes c).
\]
Injectivity of \(v\) yields \(a\otimes1=1\otimes c\).
In the direct sum
\(A\otimes_K C=\bigoplus_{i,j\geq0}A_i\otimes_K C_j\)
these terms lie in the different summands \((n,0)\) and
\((0,n)\), respectively. Thus \(a=0\), under the canonical
identification \(A_n\otimes_K K=A_n\). Consequently \(A=K\).
Conversely, if \(A=K\), then \(v=u\) is an isomorphism of
\(K\)-modules; its left inverse \(\varphi\) is its inverse,
so \(C\simeq B\) as \(B\)-modules and is flat.

Finally, in every degree there is a finite direct sum
\[
 B_n\simeq\bigoplus_{i+j=n}A_i\otimes_K C_j.
\]
The tensor product of two projective modules is projective:
express each as a direct summand of a free module, and tensor
the two split decompositions. This gives one implication. For
the other, \(A_n=A_n\otimes_K C_0\) and
\(C_n=A_0\otimes_K C_n\) are summands of \(B_n\).

Compare the graded splitting setup and flatness questions on
cote~23, scans~96--98, footer pages~95--97 \cite{GrothCote23}. The proof above uses the asserted
isomorphism \(v\) itself, with no finite-generation or
finite-rank assumption on the homogeneous pieces. In particular,
flatness of \(A\) over \(K\) alone does not force the quotient
\(C\) to be \(B\)-flat; the exact condition under these
hypotheses is \(A=K\), as proved above.
\end{proof}

\begin{theorem}[Absolute Frobenius flat only at the generic point]\label{c5agbasic29:603}
Let \(p\) be a prime, let \(z_1,z_2,\ldots\) be algebraically independent over \(\mathbf F_p\), and put
\[
D=\mathbf F_p[z_i^2,z_i^3\mid i\geq1],\qquad
P_i=(z_i^2,z_i^3)D,\qquad
S=D\setminus\bigcup_{i\geq1}P_i,\qquad R=S^{-1}D.
\]
This is a one-dimensional noetherian domain whose maximal ideals are \(S^{-1}P_i\) and whose local rings there are
\(L_i[z_i^2,z_i^3]_{(z_i^2,z_i^3)}\), where
\(L_i=\operatorname{Frac}(\mathbf F_p[z_j^2,z_j^3\mid j\ne i])\).

For the absolute
Frobenius homomorphism
\(F_R:R\to R\), \(a\mapsto a^p\), the flat locus in the target
spectrum is exactly \(\{(0)\}\).  It is not open and contains no
nonempty open subset.
\end{theorem}
\begin{proof}
We first give the full ring-construction proof, over
an arbitrary coefficient field \(k\), with the same definitions of \(D,P_i,S,R\).

All rings embed in a polynomial ring, so \(D\) and \(R\) are domains.
The homomorphism setting \(z_i=0\) has kernel \(P_i\) and has a domain
as target, so \(P_i\) is prime and \(S\) is multiplicatively closed.
A nonzero polynomial in \(D\) uses only finitely many variables; for
every other index it does not belong to \(P_i\).  Thus a nonzero
element belongs to only finitely many of the \(P_i\).

We need a prime-avoidance argument for this infinite family.
For a nonzero \(f\in D\) put \(B(f)=\{i:f\in P_i\}\), a finite set.
If \(f,g\in D\) and \(j\) occurs in neither polynomial, then
\[
 B(f+z_j^2g)=B(f)\cap B(g).
\]
For \(i\ne j\) this follows by taking coefficients of the independent
variable \(z_j\) after setting \(z_i=0\).  For \(i=j\) the image is the
nonzero polynomial \(f\), so neither side contains \(j\).
Suppose an ideal \(I\subset D\) is not contained in any \(P_i\) and
contains a nonzero \(f\).  For each \(i\in B(f)\) choose \(g_i\in I\)
outside \(P_i\).  Applying the identity successively with unused
indices produces an element of \(I\) outside every \(P_i\).
It lies in \(I\cap S\).  Hence every ideal disjoint from \(S\) is
contained in some \(P_i\).

Each \(S^{-1}P_i\) is maximal.  Indeed, every nonzero class modulo
\(P_i\) is represented by a nonzero \(h\) using only variables other
than \(z_i\).  The element \(h+z_i^2\) belongs to \(S\): modulo \(P_i\)
it is \(h\), and modulo any other \(P_j\) it is a polynomial in \(z_i\)
whose coefficient of \(z_i^2\) is \(1\).  Its image modulo \(P_i\) is
\(h\), so \(h\) becomes invertible in \(R/S^{-1}P_i\).
The prime-avoidance argument now shows that these are all the
maximal ideals.  They are distinct, since \(z_i^2\in P_i\) but
\(z_i^2\notin P_j\) for \(j\ne i\).

Localizing \(D\) at \(P_i\) inverts all nonzero elements in the
other-variable subring.  It gives exactly the displayed local
cusp ring over \(L_i\), which is noetherian and one-dimensional.
To prove that \(R\) itself is noetherian, let \(I\subset R\) be a
nonzero ideal and choose \(0\ne f\in I\).  Only finitely many maximal
ideals contain \(f\).  At each such maximal ideal choose finitely
many elements of \(I\) that generate its localization.  Let \(J\) be
the ideal generated by these elements and \(f\).  Then \(I_{\mathfrak m}
=J_{\mathfrak m}\) for every maximal ideal \(\mathfrak m\), including
those not containing \(f\), where both are the unit ideal.
An \(R\)-module that is zero at every maximal ideal is zero: a
nonzero element would have a proper annihilator contained in a
maximal ideal and would remain nonzero there.  Apply this to
\(I/J\).  Thus \(I=J\) is finitely generated.

The local cusp ring has maximal ideal generated minimally by
\(z_i^2,z_i^3\): their classes are linearly independent modulo its
square, because no monomial of degree \(2\) or \(3\) occurs in that
square.  Its embedding dimension is \(2\) and its dimension is \(1\),
so it is not regular, in every characteristic.  The remaining
local ring is the fraction field, which is regular.  Finally a
nonempty principal open \(D_R(f)\) with \(f\ne0\) contains all but
finitely many maximal ideals, so \(\{(0)\}\) cannot be open.

Now specialize to \(k=\mathbb F_p\) and prove the exact
Frobenius-flatness claim directly.

Frobenius has inverse image \(\mathfrak q\) on every prime
\(\mathfrak q\), because \(a^p\in\mathfrak q\) if and only if
\(a\in\mathfrak q\).  At the generic point its source and target
are fields, so its target is a vector space and therefore a flat
module over the source.

At \(\mathfrak m_i\) put
\(T=L_i[z^2,z^3]_{(z^2,z^3)}\), \(x=z^2\), \(y=z^3\), and
\(\mathfrak n=(x,y)\).  Let
\(N=\ker(T^2\to T)\) for the \(T\)-linear map \((a,b)\mapsto ax+by\).
Because \(x,y\) form a basis of \(\mathfrak n/\mathfrak n^2\) over
\(L_i\), every element of \(N\) has both entries in \(\mathfrak n\).
If the \(T\)-module \(T\) defined by restriction along Frobenius were
flat, tensoring this sequence would say that every relation
between \(x^p,y^p\) comes from \(N\otimes_{T,F_T}T\).
The image of this module in \(T^2\) has both coordinates in
\(F_T(\mathfrak n)T\subset\mathfrak n\).
But \(z^p\in T\) for every prime \(p\geq2\), because every integer
at least \(2\) belongs to the semigroup generated by \(2,3\).
The vector \((z^p,-1)\) is a relation:
\[
 z^p x^p-y^p=z^{3p}-z^{3p}=0.
\]
Its second coordinate is a unit.  It cannot belong to that image,
which contradicts flatness.  Hence Frobenius is nonflat at every
maximal ideal, completing the exact determination of the locus. Each nonzero element involves finitely many numerator variables. Its principal open therefore contains all but finitely many cusp points, so the generic singleton contains no nonempty open.

The historical comparison is Hochster's infinite-tensor
cusp construction \cite[Proposition 1 and Example 1]
{C5B29Hochster1973}. The construction above is self-contained,
and the explicit relation replaces an appeal to Kunz's criterion.
\end{proof}

\begin{lemma}[Computing a flat localization and annihilating the torsion ideal]\label{c5agbasic29:605}
Let \(L\) be a number field, let \(\mathcal O_L\) be its ring of integers and choose \(0\ne b\in\mathcal O_L\).

Let \(B=R[z_1,\ldots,z_m]/I\) be an explicitly presented algebra
of finite type over \(R=\mathcal O_L[1/b]\). Its torsion ideal
\(T=\ker(B\to B\otimes_RL)\) is killed by a nonzero element
of \(\mathcal O_L\). A flat localization can be obtained by clearing denominators
in a monic Gr\"obner basis over \(L\), together with certificates
that this basis generates the original ideal and that all its
\(S\)-polynomials reduce to zero. A power of that denominator
annihilates \(T\). For a finitely presented algebra over any Noetherian integral domain, a nonzero denominator admits a free standard-monomial basis after localization and a power of it annihilates the original torsion ideal.
\end{lemma}
\begin{proof}
First let \(R=\mathcal O_L[1/b]\).
The algebra \(B\) is Noetherian, so the kernel
\(T\) is a finitely generated ideal of \(B\).
For a generator \(t\in T\), the localization
criterion for \(B\to B\otimes_R L\) gives a
nonzero \(c_t\in R\) with \(c_t t=0\).
The product of these finitely many elements
kills \(T\). Multiplying by a sufficiently
large power of \(b\) clears its denominator
and gives a nonzero annihilator in
\(\mathcal O_L\). After inverting this
annihilator, the algebra is torsion-free
over a Dedekind domain and hence is flat
\cite[Tag 0AUW, Lemma 15.22.11 and its proof]{Stacks}.

We now give the effective certificate and,
at the same time, prove the asserted generalization.
Let \(A\) be a Noetherian integral domain with
fraction field \(K\), and let
\[
             B=A[z_1,\ldots,z_m]/(f_1,\ldots,f_s).
\]
Choose an ordinary global monomial order.
Over \(K\), take a finite monic Gr\"obner
basis \(G=(g_1,\ldots,g_r)\) of the extended
ideal. Retain the polynomial identities
\[
 g_i=\sum_j u_{ij}f_j,\qquad
 f_j=\sum_i v_{ji}g_i,                              \tag{1}
\]
and, for every pair of members of \(G\),
the complete zero-remainder reduction of
its \(S\)-polynomial by \(G\). A field
Gr\"obner-basis algorithm can track the
first identities, and division gives the
second and the reduction certificates.
All lists and all coefficient sets are finite.

Choose \(0\ne d\in A\) whose inversion makes
the coefficients of \(G\), (1), and the
reduction certificates belong to \(A[1/d]\).
Then (1) proves equality of the original
extended ideal and the ideal generated by
\(G\) over \(A[1/d]\). Its leading coefficients
are still one. Let \(\mathcal S\) be the
monomials not divisible by any leading
monomial of \(G\). Division by a monic
polynomial is valid over this coefficient
ring, and terminates because the monomial
order is a well-order compatible with
multiplication. It expresses every class
as a finite \(A[1/d]\)-linear combination
of \(\mathcal S\). If such a combination
represents zero, its image over \(K\)
is a relation among the field standard
monomials. Their independence makes
every coefficient zero in \(K\), and
therefore in \(A[1/d]\), since the latter
injects into \(K\). Thus
\[
 B[1/d]\ \cong\ \bigoplus_{\mu\in\mathcal S}A[1/d]\mu
                                                              \tag{2}
\]
as modules. This is a free module, possibly
of infinite rank, so it is flat and torsion-free.

For the original torsion ideal
\(T=\ker(B\to B\otimes_A K)\), (2) implies
\(T[1/d]=0\). Since \(T\) is a finitely
generated \(B\)-ideal, each generator is
killed by some power of \(d\), and the
maximum of the finitely many exponents
kills them all. Thus \(d^N T=0\) for
some \(N\geq0\). There is no assertion
that \(d\) itself annihilates \(T\).
In the arithmetic case, every coefficient
in the finite certificates is an algebraic
number, so exact number-field arithmetic
and an integral basis compute a common
nonzero algebraic-integer denominator.
Saturation or ideal-contraction computations
compute generators of \(T\), if an explicit
annihilating exponent is required; alternatively,
one can test successive powers against those
generators once they have been computed.
For a completely arbitrary Noetherian domain,
(1)--(2) assert existence and a finite
certificate, not an algorithm for unspecified
or noncomputable coefficient operations.

The generic-freeness comparison is
\cite[Tag 051R, Lemma 10.118.1 and its proof]{Stacks}.
The historical monic-basis reference
\cite[Section 3, Definitions 3.8--3.10,
Propositions 3.11 and 3.13, and Remark 3.12,
pp. 744--747]{C5B29HaimanSturmfels2004}
works there with a separated local coefficient
ring and an adic order; the argument above
uses a global order and ordinary division.
\end{proof}

\begin{proposition}[The exact domain of the universal incidence factorization]\label{c5agbasic31:639}
Let \(T\) be finite, let \(\mathcal F\) be a nonempty finite family of
subsets of \(T\), and let \(k\) be a field. Index the rows and columns
of \(E\) by \(\mathcal F\), and put
\[
 E_{A,C}=\mathbf1_{\{A\subseteq C\}}.
\]
For every function \(f:2^T\to k\), let \(g:\mathcal F\to k\) be its
upper incidence inverse, characterized by
\[
 f(A)=\sum_{\substack{C\in\mathcal F\\A\subseteq C}}g(C)
 \qquad(A\in\mathcal F).
\]
Then the identity
\[
 \bigl(f(A\cup B)\bigr)_{A,B\in\mathcal F}
   =E\operatorname{diag}(g)E^{\mathsf T}
\]
holds for every \(f\) if and only if \(\mathcal F\) is closed under
unions.
\end{proposition}
\begin{proof}
Order \(\mathcal F\) by a linear extension of inclusion. Then \(E\)
is upper triangular with every diagonal entry equal to one, so the
displayed equations determine \(g\) uniquely over every field.
The \((A,B)\)-entry of the matrix on the right is
\[
 \sum_{\substack{C\in\mathcal F\\A\subseteq C,\ B\subseteq C}}g(C)
 =\sum_{\substack{C\in\mathcal F\\A\cup B\subseteq C}}g(C).
\]
If \(\mathcal F\) is union-closed, its inversion equation at
\(A\cup B\) identifies this sum with \(f(A\cup B)\).

Conversely, suppose \(A,B\in\mathcal F\) but
\(U=A\cup B\notin\mathcal F\). Define \(f(U)=1\) and \(f(V)=0\)
for every other subset \(V\) of \(T\). Its restriction to
\(\mathcal F\) is zero, so its unique incidence inverse is zero.
The proposed right-hand matrix is therefore zero, whereas its
left-hand \((A,B)\)-entry is \(1\ne0\). This contradicts the
universal identity and proves the converse.
\end{proof}
For union-closed families this is the setting of Lindstr\"om's
semilattice determinant identity \cite{C5B31Lindstrom1969}; the
calculation above proves the criterion and its converse directly.

\begin{proposition}[An interlacing indicator determinant]\label{c5agbasic31:641}
Let \(n\ge k\ge0\), and let
\(u_0>\cdots>u_{k-1}\) and
\(\lambda_0>\cdots>\lambda_{n-1}\) be real numbers. Assume
\(u_i\ne\lambda_j\) whenever \(0\le i,j<k\), and set
\[
 C_{ij}=\mathbf1_{\{u_i>\lambda_j\}},\qquad 0\le i,j<k.
\]
Then \(\det C\in\{0,1\}\), and \(\det C=1\) precisely when
\[
 \lambda_i<u_i\quad(0\le i<k),\qquad
 u_{i+1}<\lambda_i\quad(0\le i<k-1).
\]
For \(k=0\), the determinant is the empty determinant, equal to one,
and the inequalities are vacuous.
\end{proposition}
\begin{proof}
The empty case has the asserted value. For \(k>0\), the decreasing
order of the \(\lambda_j\) makes each row a string of initial zeros
followed by ones. Let \(\tau_i\in\{0,\ldots,k\}\) be the number
of initial zeros in row \(i\). Since the \(u_i\) decrease,
\[
 0\le\tau_0\le\tau_1\le\cdots\le\tau_{k-1}\le k.
\]
A value \(\tau_i=k\) gives a zero row, and repeated thresholds give
identical rows. In either case the determinant vanishes. Otherwise
there are \(k\) distinct thresholds in \(\{0,\ldots,k-1\}\), in
increasing order, so \(\tau_i=i\) for every \(i\). In that case
\(C\) is upper triangular with diagonal entries one and determinant
one. Finally \(\tau_i=i\) says \(u_i>\lambda_i\) and, when
\(i>0\), \(u_i<\lambda_{i-1}\); the strict second inequality uses
the excluded equalities. These are exactly the stated inequalities.
The unused \(\lambda_j\) with \(j\ge k\) impose no additional
condition on this \(k\)-by-\(k\) matrix.
\end{proof}

\begin{proposition}[The ordered highest-weight determinant]\label{c5agbasic31:642}
Let \(A\) be a nonzero unital complex algebra, let \(n\ge0\), and
let \(u\) be a central polynomial variable. Given \(E_{ij}\in A\),
define
\[
 \operatorname{qdet}_E(u)=
 \sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
 \prod_{j=0}^{n-1}
 \bigl((u-j)\delta_{\sigma(j),j}+E_{\sigma(j),j}\bigr),
\]
with the product ordered in increasing \(j\). This polynomial is
monic of degree \(n\), with value one when \(n=0\).
Let \(M\) be a left \(A\)-module, let \(v\in M\), and suppose
\[
 E_{aa}v=\nu_av\quad(\nu_a\in\mathbb C),\qquad
 E_{ab}v=0\quad(a<b).
\]
Then in \(M[Y]\),
\[
 \operatorname{qdet}_E\!\left(Y+\frac{n-1}{2}\right)v
 =\prod_{j=0}^{n-1}
   \left(Y+\nu_j+\frac{n-1}{2}-j\right)v.
\]
No commutator relations among the \(E_{ij}\) are assumed, and no
centrality assertion about \(\operatorname{qdet}_E(u)\) is made.
\end{proposition}
\begin{proof}
Every term has degree at most \(n\). A term can contribute to degree
\(n\) only by selecting \(u\) from all \(n\) factors, which requires
\(\sigma(j)=j\) for every \(j\). Thus the leading coefficient is
\(1_A\ne0\). This also covers \(n=0\) by the empty-product convention.

For a nonidentity permutation, let \(j\) be its largest moved index.
Every index greater than \(j\) is fixed. Bijectivity then forces
\(\sigma(j)<j\): no larger value is available, and \(j\) itself is
not its image. In a left-module action the factors to the right of
the \(j\)-th factor act first. They are diagonal factors, so their
product sends \(v\) to a scalar polynomial times \(v\). The next
factor is \(E_{\sigma(j),j}\), which annihilates that vector by the
hypothesis \(\sigma(j)<j\). Every nonidentity summand therefore
acts as zero on \(v\). The identity summand acts by
\(\prod_{j=0}^{n-1}(u-j+\nu_j)\). Substituting
\(u=Y+(n-1)/2\) proves the formula. The same reasoning includes
\(v=0\), without any nonvanishing assumption on the vector.
\end{proof}

\space
\section{Tor transitions and derived Koszul towers}
\label{sec:known-completion-towers}
\emph{Methods: Artin--Rees, dimension shifting and truncation in the
derived category.}

\begin{lemma}[Uniform vanishing in the Tor tower]
\label{known-tor-strict-pro-zero}
Let $A$ be Noetherian, let $I\subset A$ be an ideal, and let $M$ be a finite
$A$-module. For each $p>0$ there is an integer $c>0$ such that the natural map
\[
 \operatorname{Tor}^A_p(M,A/I^n)\longrightarrow
 \operatorname{Tor}^A_p(M,A/I^{n-c})
\]
is zero for every $n\ge c$. In particular, the shift $c$ is independent of $n$.
\end{lemma}
See \cite[Lemma 15.28.3, Tag 0911]{Stacks}.

\begin{lemma}[Koszul powers in the pro-derived category]
\label{known-koszul-powers-pro-derived}
Let $A$ be Noetherian and let $f_1,\ldots,f_r\in A$. Put
$K_n^\bullet=K_A^\bullet(f_1^n,\ldots,f_r^n)$ in cohomological degrees
$-r,\ldots,0$, for $n\ge1$. For $m\ge n$ use the usual Koszul power map
$K_m^\bullet\to K_n^\bullet$: on the $i$th one-element factor it is
multiplication by $f_i^{m-n}$ in degree $-1$ and the identity in degree zero.
The augmentations induce a canonical isomorphism of pro-objects in $D(A)$,
\[
 \{K_n^\bullet\}_n\xrightarrow{\ \sim\ }
 \{A/(f_1^n,\ldots,f_r^n)\}_n.
\]
In particular, for every $n$ there is $m\ge n$ such that
$K_m^\bullet\to K_n^\bullet$ factors in $D(A)$ through the augmentation
$K_m^\bullet\to A/(f_1^m,\ldots,f_r^m)$.
\end{lemma}
See \cite[Lemma 15.96.1, Tag 0921; Situation 15.93.15, Tag 0BKC]{Stacks}.

\subsection{Coherent modules on proper completions}

\begin{proposition}[Coherent modules on a proper formal completion]
\label{known-ag-proper-formal-completion}
Let $A$ be a Noetherian ring complete for the $I$-adic topology, and let
$X$ be proper over $\operatorname{Spec}A$. Put
$X_n=X\times_{\operatorname{Spec}A}\operatorname{Spec}(A/I^{n+1})$.
Completion induces an equivalence
\[
 \operatorname{Coh}(X)\ \simeq\ \operatorname{Coh}(\widehat X).
\]
Here the category on the right is described by coherent modules
$\mathcal F_n$ on $X_n$, with compatible isomorphisms
$\mathcal F_{n+1}|_{X_n}\simeq\mathcal F_n$. For a coherent module
$\mathcal F$ on $X$ and every $p\geq0$, the formal-functions comparison is
the natural isomorphism
\[
 H^p(X,\mathcal F)^{\wedge}_I
 \ \xrightarrow{\ \sim\ }
 \varprojlim_n H^p(X_n,\mathcal F|_{X_n}).
\]
It is a homeomorphism for the $I$-adic and inverse-limit topologies.
\end{proposition}
See \cite[Proposition 30.25.4, Tag 088C; Theorem 30.20.5, Tag 02OC;
Section 30.23, Tag 0EHN, and Tag 0880]{Stacks}.
\space
\section{Two elementary properties of spectra}
\noindent\textbf{Methods.} Unit invariance of vanishing sets and the maximal-ideal criterion for a closed subset to be nonempty.

\begin{proposition}[Spectra of maps that are surjective up to units]
\label{c2agbasic02:spec-up-to-units}
Let \(\varphi:R\to S\) be a homomorphism of commutative rings.
Suppose that for each \(s\in S\) there are \(r\in R\) and
\(u\in S^\times\) such that \(s=u\varphi(r)\). Then the map
\[
 \operatorname{Spec}(S)\longrightarrow\operatorname{Spec}(R),
 \qquad \mathfrak q\longmapsto\varphi^{-1}(\mathfrak q),
\]
identifies \(\operatorname{Spec}(S)\) homeomorphically with its image,
where the image has the subspace topology.
\end{proposition}

This is EGA~I, Corollary~1.2.4, p.~84
\cite{C2AGBasic02EGAI}. Multiplication by a unit does not change a
vanishing set; the corollary applies this observation to arbitrary
subsets of the target ring. No finiteness or Noetherian hypothesis is used.

\begin{proposition}[An open neighborhood of a Jacobson-radical vanishing set]
\label{c2agbasic02:jacobson-neighbourhood}
Let \(R\) be a commutative ring and let
\(I\subseteq\operatorname{Jac}(R)\) be an ideal. If an open subset
\(U\subseteq\operatorname{Spec}(R)\) contains \(V(I)\), then
\(U=\operatorname{Spec}(R)\).
\end{proposition}

See EGA~I, Proposition~1.1.15, p.~83
\cite{C2AGBasic02EGAI}. The set \(V(I)\) contains every maximal ideal.
\space
\section{Uniform finite presentations in an inverse tower}
\emph{Methods: liftable block matrices, Schanuel's lemma, semilocal
residue matrices, and explicit nonclosed ideals.}

Grothendieck's letter to Dieudonn\'e of August 1967, Montpellier
cote~37, scan~93 (his p.~92), records the obstruction of
unbounded relation counts. Scans~97--98 give the accompanying
numerator and finite-projective arguments. The theorem below treats
ordinary finitely presented modules and prescribed ordinary base changes.
Bhargav Bhatt's nearby effectivity statements concern perfect complexes
with derived base change (Lemma~4.2) and finite projectives
(Lemma~4.11, published p.~433) \citep{BhattAlgebraization}.
The elementary ingredients used here are Schanuel's split-pullback
identity (Stacks Tag~00O3), nilpotent Nakayama (00DV), Chinese remainder
(00DT), and the Jacobson-radical unit criterion (0AME) \citep{Stacks}.
The infinite example below is an idealization.

The proof first makes generator tuples compatible by liftable block
operations, then does the same for relation tuples. For adic kernels,
nilpotence avoids the first doubling. Over a semilocal ring, changes
of tuples lift invertibly and avoid both doublings.

\begin{theorem}[Uniform finite presentations]
\label{theorem-uniform-adic-presentations}
Let $A=\varprojlim_n A_n$ for a countable tower of surjective maps of commutative rings. Suppose $M_{n+1}\otimes_{A_{n+1}}A_n\simeq M_n$ with specified compatible identifications. A finitely presented $A$-module $N$ with isomorphisms $N\otimes_A A_n\simeq M_n$ respecting the transitions exists if and only if there are fixed $p,q\geq0$ and presentations
\[
 A_n^p\longrightarrow A_n^q\longrightarrow M_n\longrightarrow0
 \qquad(n\geq0).
\]
The presentation matrices at different orders can be unrelated. In general $2q$ generators and $2(p+q)$ relations suffice. For $A_n=A/I^{n+1}$ with any ideal $I$, one can take $q$ generators and at most $2(p+q)$ relations. For this adic tower with $A$ semilocal, $p$ relations suffice. The canonical inverse limit of the $M_n$ need not be finitely presented even if $A$ is local, $I$ is principal and $p=q=1$.
\end{theorem}

\begin{proof}
\begin{lemma}[{Stabilizing two generating tuples}]
\label{c6adic:compatible-tuples} 

Use row tuples to describe generators. If \(v,w\) are two generating tuples of length \(r\) in the same \(R\)-module, choose matrices \(C,D\) such that
\[
w=vC,\qquad v=wD.
\]
The following invertible block operations take one padded tuple to the other:
\[
(v,0)\longmapsto(v,w)\longmapsto(0,w)\longmapsto(w,0).
\]
The first operation adds the first block multiplied by \(C\) to the second; the second subtracts the second block multiplied by \(D\) from the first; the last exchanges blocks. Each is a product of an elementary block matrix and a fixed permutation. Such a product lifts to an invertible matrix along any surjective homomorphism of rings, by lifting the entries in its elementary factors. This last assertion does not require the kernel to be in the Jacobson radical.

Now consider a surjective inverse system \(L_n\) of \(A_n\)-modules, each generated by at most \(r\) elements. Choose a generating tuple \(v_n\) of length \(r\) at every level, padding with zero where necessary. We construct compatible generating tuples \(g_n\) of length \(2r\), each of the form
\[
g_n=(v_n,0)E_n,
\]
where \(E_n\) is a product of the above liftable elementary factors and permutations. Start with \(E_0=1\). The reduction of \(v_{n+1}\) is another generating tuple of \(L_n\), since both the module and ring maps are surjective. A liftable block matrix takes its padded tuple to \((v_n,0)\); multiplying by \(E_n\) and lifting all factors defines \(E_{n+1}\). Thus the resulting tuples are compatible. The countability of the tower is used in this successive construction.

This lemma uses only surjectivity of the transition maps of \(L_n\). It does not assert \(L_{n+1}\otimes A_n=L_n\), which will generally fail for the relation modules below.

\end{lemma}

\par\medskip\noindent\textbf{Compatible generators and compatible relations.}\quad 

At each level, choose the \(q\)-tuple \(v_n\) from one of the assumed presentations, with kernel generated by at most \(p\) elements. Apply the stabilization construction to \(M_n\). This produces compatible surjections
\[
f_n:A_n^{2q}\twoheadrightarrow M_n
\]
whose generating tuples are obtained from \((v_n,0)\) by invertible matrices. Hence their kernels \(K_n\) are generated by at most \(p+q\) elements: before the invertible change of coordinates, that kernel is the original relation module plus a free module of rank \(q\).

The transition maps \(K_{n+1}\to K_n\) are surjective. To see the point directly, put \(J_n=\ker(A_{n+1}\to A_n)\), take a relation at level \(n\), and lift its coefficient vector to \(A_{n+1}^{2q}\). Its image under \(f_{n+1}\) lies in \(J_nM_{n+1}\), by the specified base-change isomorphism. Write this image as a finite sum of elements of \(J_n\) times elements of \(M_{n+1}\); lift those module elements through \(f_{n+1}\) and subtract the resulting vector in \(J_nA_{n+1}^{2q}\). The corrected vector is a relation lifting the prescribed one.

Apply the stabilization lemma a second time to the surjective system \(K_n\), using \(r=p+q\). We obtain \(2(p+q)\) compatible generators of these kernels. Their coefficient vectors define a matrix over
\[
\varprojlim A_n=A,
\]
since the source and target ranks are finite. Let
\[
N=\operatorname{coker}\bigl(A^{2(p+q)}\longrightarrow A^{2q}\bigr).
\]
Tensoring this finite presentation with \(A_n\) gives precisely \(\operatorname{coker}(K_n\to A_n^{2q})=M_n\). The resulting isomorphisms commute with the given transition isomorphisms, because the generators and relation matrices were chosen compatibly. This proves existence with the general bounds.

Conversely, an ordinary finite presentation of \(N\) remains right exact after tensoring with every \(A_n\), so its two ranks give the required common bounds. No flatness assertion is used or needed.

If \(q=0\), all modules are zero and the construction takes \(N=0\). Padding also handles \(p=0\); the general bound is only an upper bound and is not asserted minimal.

\par\medskip\noindent\textbf{The adic improvement.}\quad 

Suppose \(A\simeq\varprojlim A/I^{n+1}\). The kernel of \(A_{n+1}\to A_n\) is nilpotent. Given a generating \(q\)-tuple at level \(n\), lift its entries to \(M_{n+1}\). These lifts generate: the cokernel \(C\) of the resulting map satisfies \(C=J_nC\), hence \(C=J_n^mC=0\) for a sufficiently large \(m\). This is the nilpotent-ideal form of Nakayama's argument; finite generation of that cokernel is not required for this deduction. We therefore have compatible surjections
\[
A_n^q\twoheadrightarrow M_n.
\]

Their kernels need not retain the original \(p\)-generator bound. They do have a \(p+q\)-generator bound. Indeed, compare the chosen surjection with the given presentation of rank \(q\). If their kernels are \(K_n\) and \(L_n\), the pullback of the two surjections onto \(M_n\) splits over each of the free source modules and gives
\[
K_n\oplus A_n^q\simeq L_n\oplus A_n^q.
\]
Since \(L_n\) is generated by \(p\) elements, the right side is generated by \(p+q\), and its direct summand \(K_n\) has the same upper bound. This is Schanuel's comparison of two free presentations. The relation maps are again surjective by the preceding argument. Doubling a compatible relation frame now gives a matrix
\[
A^{2(p+q)}\longrightarrow A^q
\]
with the desired reductions.

\par\medskip\noindent\textbf{The semilocal adic improvement.}\quad 

We first verify the required generating-tuple fact rather than assuming it. Let \(R\) be a commutative semilocal ring, \(J=\operatorname{Jac}(R)\), and let \(M\) be a finitely generated module. Two generating tuples \(v,w\) of the same length \(r\) are related by an element of \(\operatorname{GL}_r(R)\).

The ring \(R/J\) is a finite product of fields. In each residue field, the two surjections from a vector space of dimension \(r\) to the residue of \(M\) are related by an invertible matrix. Combine these matrices over the product and lift their entries to \(R\). The lift \(H\) is invertible, since its determinant is a unit modulo the Jacobson radical. The tuple \(w-vH\) lies in \(JM\). Express its entries as combinations of \(v\) with coefficients in \(J\), say \(w-vH=vC\), where all entries of \(C\) lie in \(J\). Then
\[
w=v(H+C),
\]
and \(H+C\) is still invertible by its determinant modulo \(J\).

Every \(A_n\) is semilocal if \(A\) is. Moreover an invertible matrix over \(A_n\) lifts to one over \(A_{n+1}\) because the kernel is nilpotent: lift its entries and inverse, or use that its determinant is a unit modulo a nilpotent ideal and hence a unit. Starting at each level with the \(q\)-tuple in the given \(p\)-relation presentation, use the generating-tuple fact and matrix lifting to make the tuples compatible without adding generators. Each new tuple is an invertible change of a good \(q\)-tuple; its kernel therefore has \(p\) generators.

Apply the same generating-tuple fact to these relation modules, using their surjective transition maps. Lift the required invertible \(p\)-by-\(p\) matrices through the nilpotent ring kernels. The resulting compatible \(p\)-tuples of relations give
\[
A^p\longrightarrow A^q\longrightarrow N\longrightarrow0.
\]
This proves the claimed semilocal bound. In particular it avoids the unjustified inference that a relation module necessarily commutes with base change.

\par\medskip\noindent\textbf{A complete local example with a nonclosed principal ideal.}\quad 

Here is an explicit reconstruction of the warning about the inverse limit. Fix a field \(k\), write \(D=k[[t]]\), and put
\[
E=\{(e_i)_{i\ge1}\in\prod_{i\ge1}D:
\text{for every }n,\ e_i\in t^nD\text{ for all but finitely many }i\}.
\]
Thus \(E\) is the \(t\)-adic completion of a countable direct sum of copies of \(D\), and
\[
E/t^nE\simeq\bigoplus_{i\ge1}D/t^nD.
\]
This formula also proves separatedness and completeness of \(E\) directly. Give \(E\) the structure of a module over \(R=k[[u,t]]\) by making \(u\) act on its \(i\)-th coordinate as multiplication by \(t^i\). For a formal series \(f\), evaluation \(f(t^i,t)\) is well defined, and multiplication by these values preserves the defining decay condition. Set
\[
B=R\ltimes E,
\]
with \(E\) square zero. This ring is local, with maximal ideal \((u,t)\ltimes E\), and is complete and separated for the principal ideal generated by \((t,0)\).

Let \(a=(u,0)\). Its principal ideal is
\[
aB=uR\oplus uE,
\qquad
uE=\{(t^ic_i)_i:(c_i)_i\in E\}.
\]
Its closure is
\[
H=uR\oplus P,
\qquad
P=\prod_{i\ge1}t^iD\subset E.
\]
For the second equality, a coordinatewise necessary condition for being in the closure is divisibility by \(t^i\) in coordinate \(i\). Conversely, truncating any element of \(P\) to finitely many coordinates gives an element of \(uE\), and the truncations converge \(t\)-adically. The sequence \((t^i)_i\) belongs to \(P\) and not to \(uE\), since its divided sequence \((1)_i\) does not belong to \(E\). Thus \(aB\) is not closed.

Consider the compatible modules
\[
L_n=B/(a,t^{n+1})B
\]
over \(B_n=B/t^{n+1}B\). Each is the cokernel of multiplication by \(a\) on one copy of \(B_n\), so \(p=q=1\). The ordinary finitely presented module \(B/aB\) realizes them.

Their inverse limit is \(B/H\). We verify surjectivity of the natural map instead of inferring it from completeness of \(B\) alone. The ring part reduces to \(\varprojlim R/(u,t^n)=k[[t]]\). For the square-zero part,
\[
E/(uE+t^nE)\simeq
\bigoplus_{i\ge1}D/t^{\min(i,n)}D.
\]
A compatible inverse-limit element is a sequence of residue classes modulo \(t^i\) such that, for every \(n\), only finitely many coordinates are nonzero modulo \(t^{\min(i,n)}\). Choose in each coordinate the polynomial representative of degree less than \(i\). These representatives have valuations tending to infinity, hence form an element of \(E\). Its kernel is exactly \(P\). This proves the asserted quotient description of the limit.

Finally, \(H\) is not a finitely generated ideal. The quotient
\[
H/aB\simeq P/uE
\simeq\left(\prod_{i\ge1}D\right)/E
\]
is annihilated by \(u\) and by the square-zero ideal, and its reduction modulo \(t\) is
\[
\left(\prod_{i\ge1}k\right)/\left(\bigoplus_{i\ge1}k\right).
\]
This is infinite dimensional over \(k\): indicator functions of a countable collection of disjoint infinite subsets of the positive integers give linearly independent classes. Thus \(H/aB\) is not finitely generated, so neither is \(H\). A cyclic quotient \(B/H\) is finitely presented only if \(H\) is finitely generated. It follows that
\[
\varprojlim L_n\simeq B/H
\]
is not finitely presented, although all the stated local, principal-adic and one-generator/one-relation conditions hold.

\end{proof}
\space
\section{Generator bounds, closed relations, and formal sheaves}
\emph{Methods: lifting numerators, surjective relation towers,
closure of a finite relation module, residue-dimension stabilization,
and a diagonal torsion witness.}

A uniform presentation bound controls the existence of an ordinary
finitely presented realization. It does not require that realization to
be separated. This distinction can be expressed directly in the kernel
of a fixed free cover, and it remains visible on an affine formal
scheme.

\subsection{The finite-cover bound}

\begin{lemma}
\label{lemma-d11-finite-cover-bound}
Let \(A\) be a commutative ring and let
\(D(f_1),\ldots,D(f_m)\) cover \(\operatorname{Spec}(A)\).
If \(M_{f_i}\) is generated by \(p_i\) elements, then \(M\) is
generated by at most \(\sum_i p_i\) elements. In particular, a common
local bound \(p\) gives the bound \(mp\).
\end{lemma}

\begin{proof}
Choose the local generators as fractions and retain their numerators
\(u_{ij}\in M\). Since their denominators are powers of \(f_i\),
these numerators still generate \(M_{f_i}\). Let \(N\) be their
\(A\)-span and put \(Q=M/N\). Then \(Q_{f_i}=0\) for every \(i\).
For any \(z\in Q\), choose positive integers \(e_i\) with
\(f_i^{e_i}z=0\). The elements \(f_i^{e_i}\) generate the unit ideal:
a prime containing all of them would lie outside the given cover.
A linear combination equal to \(1\) therefore annihilates \(z\).
Thus \(Q=0\), proving the claimed count.
\end{proof}

No finite generation of \(M\) is assumed beforehand. This is the
quantitative form of the usual lifted-generators argument
\citep[Tag~00EO]{Stacks}. Applying it separately to relation modules
\(R_n\) on one fixed \(m\)-member cover proves the uniform bound \(mp\).
The argument itself does not choose relation generators compatibly as
\(n\) varies.

\subsection{Unbounded relations in the monomial system}

The monomial system in the letter of August 1967 gives a
different obstruction: its relation counts are unbounded.
Let
\[
B=k[X_0,X_1,X_2,\ldots],\qquad
A=B[[T]],\qquad A_n=B[T]/(T^{n+1}),
\]
and put
\[
J_n=(X_0,X_1T,\ldots,X_nT^n)\subset A_n,\qquad
M_n=A_n/J_n.
\]
Reduction carries \(J_{n+1}\) onto \(J_n\), so these cyclic
modules form a compatible system.

\begin{proposition}
\label{proposition-d11-monomial-obstruction}
The assertion that the classes \(X_iT^i\) are
\(B\)-linearly independent in \(J_n/TJ_n\) is false in general.
The corrected assertion is that the ideal \(J_n\) needs exactly
\(n+1\) generators. Consequently
there is no finitely presented \(A\)-module \(P\) whose
reductions are all the \(M_n\), even if \(P\) is not required
to be separated.
\end{proposition}

\begin{proof}
Let
\[
\mathfrak m_n=(T,X_0,X_1,\ldots)\subset A_n.
\]
Its residue field is \(k\). The displayed \(n+1\) monomials
span \(J_n/\mathfrak m_nJ_n\). They are linearly independent
over \(k\). Indeed, the monomial ideal
\(\mathfrak m_nJ_n\) is generated by
\[
X_iT^{i+1},\qquad X_jX_iT^i
\quad(0\le i\le n,\ j\ge0),
\]
with terms of \(T\)-degree greater than \(n\) omitted.
No \(X_iT^i\) is divisible by one of these monomials:
the generators of the second kind have polynomial-variable
degree two, while a generator of the first kind with the same
polynomial variable has strictly larger \(T\)-degree.
Distinct surviving monomials are linearly independent in the
monomial basis of \(A_n\). Hence
\[
\dim_k(J_n/\mathfrak m_nJ_n)=n+1.
\]
Every generating set of \(J_n\) therefore has at least \(n+1\)
elements, and the displayed set attains that bound.

If \(P\) had a finite presentation
\(A^p\to A^q\to P\to0\), reduction would give a free cover
\(A_n^q\to M_n\) whose kernel \(L_n\) has at most \(p\)
generators. Compare it with the cyclic cover
\(A_n\to M_n\), whose kernel is \(J_n\). Splitting the fiber
product of these covers in both directions gives
\[
J_n\oplus A_n^q\simeq L_n\oplus A_n.
\]
Thus \(J_n\), as a direct summand of the right side, would
have at most \(p+1\) generators for every \(n\). This
contradicts the equality just proved.
\end{proof}

The stronger claim that the classes \(X_iT^i\) are
\(B\)-linearly independent in \(J_n/TJ_n\) is false.
Already for \(n=1\), the class of \(X_1T\) is nonzero, but
\[
X_0[X_1T]=[T(X_0X_1)]=0
\quad\text{in }J_1/TJ_1.
\]
The residue vector space \(J_n/\mathfrak m_nJ_n\), rather
than the \(B\)-module \(J_n/TJ_n\), proves the required
minimality. This example excludes any finitely presented
realization because uniform relation bounds fail. The
closed-principal-ideal examples below have uniform one-relation
presentations and exclude only a separated finitely presented
realization. Neither argument, by itself, identifies all the
sheaf conventions of the proposed 1967 extension.

\subsection{The canonical limit and its closed relation module}

Let \(I\subset A\) be an ideal and assume
\[
A\xrightarrow{\sim}\varprojlim_n A/I^{n+1}.
\]
Write \(A_n=A/I^{n+1}\). Let \((M_n)\) be a compatible system with
\(M_{n+1}\otimes_{A_{n+1}}A_n\simeq M_n\), and suppose \(M_0\) has
\(q\) generators. Put \(M=\varprojlim_n M_n\).

\begin{lemma}
\label{lemma-d11-canonical-reductions}
There is a surjection \(A^q\to M\). Its reductions give surjections
\(A_n^q\to M_n\), and
\[
M/I^{n+1}M\xrightarrow{\sim}M_n
\]
for every \(n\). If \(K_n\) denotes the kernel at level \(n\), then
\(K_{n+1}\to K_n\) and \(K=\varprojlim K_n\to K_n\) are surjective,
and
\[
0\longrightarrow K\longrightarrow A^q\longrightarrow M
\longrightarrow0
\]
is exact. In particular, \(M\) is finitely generated, separated, and
complete, and \(K\) is closed in \(A^q\).
\end{lemma}

\begin{proof}
The transition maps of \(M_n\) are surjective. Lift \(q\) generators
of \(M_0\) successively to obtain elements of \(M\). At every level
the resulting map \(A_n^q\to M_n\) is surjective: its cokernel \(C\)
satisfies \(C=IC\), and \(I^{n+1}C=0\), so \(C=0\).

Right exactness of tensor product applied to
\(K_{n+1}\to A_{n+1}^q\to M_{n+1}\to0\) shows that the image of
\(K_{n+1}\) in \(A_n^q\) is \(K_n\). This proves surjectivity of
the relation transition maps; it does not identify their tensor
products with \(K_n\).

Given an element \((m_n)\in M\), choose a coefficient vector at
level \(0\). At the next level, any vector mapping to \(m_{n+1}\)
reduces to the previously chosen vector up to an element of \(K_n\).
Lift that difference to \(K_{n+1}\) and subtract it. Induction gives
compatible coefficient vectors, hence a vector in \(A^q\).
This proves surjectivity onto \(M\), and the kernel is
\(\varprojlim K_n\). The same successive-lifting argument makes
\(K\to K_n\) surjective.

Finally, suppose \(m\in M\) maps to zero in \(M_n\). Lift it to
\(a\in A^q\); the reduction of \(a\) lies in \(K_n\). Lift that
relation to \(k\in K\). Then \(a-k\in I^{n+1}A^q\), so
\(m\in I^{n+1}M\). The reverse inclusion is immediate. The
reduction isomorphisms identify \(M\) with its adic completion and
show that \(K\) is closed.
\end{proof}

If \(I\) is finitely generated, recovery of reductions and
completeness also hold without the finite generator hypothesis
\citep[Tag~09B8]{Stacks}. The direct argument above records the
finite free cover needed for the presentation question.

Suppose now that every \(M_n\) has a presentation with the fixed
ranks \(p,q\). Comparing its given \(q\)-generator cover with the
one just constructed yields
\[
K_n\oplus A_n^q\simeq L_n\oplus A_n^q,
\]
where \(L_n\) is generated by \(p\) elements. Indeed, the fiber
product of the two free covers splits over either free source.
Thus each \(K_n\) is generated by at most \(p+q\) elements.

\subsection{A precise criterion for ordinary algebraization}

\begin{proposition}
\label{proposition-d11-dense-relations}
Fix the free cover \(A^q\to M\) of
Lemma~\ref{lemma-d11-canonical-reductions}, with kernel \(K\).
The following conditions are equivalent:
\begin{enumerate}
\item There exists a finitely presented \(A\)-module \(P\), with
compatible isomorphisms \(P/I^{n+1}P\simeq M_n\).
\item There is a finitely generated submodule \(K'\subset K\)
whose image in every \(K_n\) is all of \(K_n\).
\item \(K\) is the closure in \(A^q\) of a finitely generated
submodule \(K'\).
\end{enumerate}
For any such \(K'\), the module \(A^q/K'\) is a realization.
By contrast, the canonical limit \(M=A^q/K\) is finitely presented
if and only if \(K\) itself is finitely generated.
\end{proposition}

\begin{proof}
The equivalence of the second and third conditions follows from
the description of \(K_n\) as the image of \(K\) in \(A_n^q\).
If the second holds, right exactness shows that
\(P=A^q/K'\) has precisely the required reductions.

For the converse, first observe that \(I\) lies in the Jacobson
radical of \(A\). For \(x\in I\) and \(a\in A\), the geometric
series in \(ax\) converges and inverts \(1-ax\). Also, every
finitely generated \(A\)-module \(P\) maps surjectively to
\(\widehat P=\varprojlim P/I^{n+1}P\). To see this, use generators
of \(P\) itself to define compatible free covers of its
reductions and repeat the coefficient-vector argument of
Lemma~\ref{lemma-d11-canonical-reductions}. The resulting map
from a finite free module to \(\widehat P\) factors through \(P\).

For a realization \(P\), its completion identifies with \(M\).
Lift the chosen \(q\) generators of \(M\) through the surjection
\(P\to M\). Their reductions generate \(P/IP\), hence they
generate \(P\) by Nakayama's lemma. This gives a surjection
\(A^q\to P\) whose composite with \(P\to M\) is the fixed cover.
Its kernel \(K'\) is finitely generated because \(P\) is finitely
presented. The same split fiber-product comparison proves this
assertion for any chosen finite free cover. Moreover \(K'\subset K\),
and reduction gives exactly the kernels \(K_n\). This proves the
second condition.

The final assertion is the usual kernel criterion for finite
presentation, again obtained by comparing finite free covers.
\end{proof}

Theorem~\ref{theorem-uniform-adic-presentations} supplies a finite
dense relation submodule under uniform presentation bounds. Its
stabilization argument gives at most \(2(p+q)\) generators for
\(K'\) in the adic case. The proposition identifies exactly why
this does not imply that the closed submodule \(K\) has finitely
many generators.

\begin{corollary}
\label{corollary-d11-separated-realization}
Every finitely generated realization \(P\) maps surjectively to
the canonical limit \(M\), with kernel
\(\bigcap_{n\ge1}I^nP\). Consequently a separated finitely
presented realization exists if and only if \(M\) is finitely
presented. A separate completeness assumption on a separated
finite realization is unnecessary.
\end{corollary}

\begin{proof}
Surjectivity was proved above, and the kernel of a module's
completion map is the displayed intersection. Thus separatedness
makes \(P\to M\) an isomorphism. Conversely, if \(M\) is finitely
presented, it is itself a separated realization.
\end{proof}

This is consistent with the closed-kernel criterion for a
quotient of a complete module \citep[Tag~031A]{Stacks}.

\subsection{A second semilocal proof by residue dimensions}

There is a useful alternative to the invertible-change-of-tuples
argument in Theorem~\ref{theorem-uniform-adic-presentations}.
Suppose \(A\) is semilocal, with residue fields
\(\kappa_1,\ldots,\kappa_s\). The geometric-series argument shows
that \(A\) and every \(A_n\) have the same maximal ideals.
Tensoring the split identity above with \(\kappa_i\) gives
\[
\dim_{\kappa_i}(K_n\otimes_A\kappa_i)
=\dim_{\kappa_i}(L_n\otimes_A\kappa_i)\le p.
\]
For each \(i\), these dimensions are nondecreasing in \(n\)
because \(K_{n+1}\to K_n\) is surjective. They therefore
stabilize, and finitely many residue fields allow one stage
\(n_0\) after which all of them are constant.

By the Chinese remainder theorem, choose a single \(p\)-tuple
in \(K_{n_0}\) spanning its reduction over every \(\kappa_i\).
Nakayama's lemma shows that it generates \(K_{n_0}\). Lift this
tuple to \(K=\varprojlim K_n\). At every later level the maps
\[
K_n\otimes_A\kappa_i\longrightarrow
K_{n_0}\otimes_A\kappa_i
\]
are isomorphisms of finite-dimensional vector spaces. The
lifted tuple therefore generates \(K_n\) at every maximal ideal,
and hence globally. Earlier levels follow by surjectivity.
Its span \(K'\) gives a realization with \(q\) generators and
\(p\) relations.

The residue-dimension proof with this relation bound also appears in
\citep[Theorem~1.1(iii)]{AstraNeonUniform2026v1}.

This proof uses stabilization of finitely many integer sequences.
The other semilocal proof uses transitivity of
\(\operatorname{GL}_r\) on generating tuples and lifting
invertible matrices through nilpotent kernels. Neither argument
assumes that relation modules commute with base change.

\subsection{Ordinary sheaves and their adic completions}

Assume from now on that \(I\) is finitely generated. Let
\(X=\operatorname{Spf}(A)\) have the space of primes containing
\(I\), with the topology induced from \(\operatorname{Spec}(A)\).
Transport the structure sheaves of \(\operatorname{Spec}(A_n)\)
to this common space and put
\[
\mathcal O_X=\varprojlim_n\mathcal O_{\operatorname{Spec}(A_n)},
\qquad
\mathcal F=\varprojlim_n\widetilde{M_n}.
\]
The finite-level sheaves are discrete on quasi-compact standard
opens; their limits carry the inverse-limit topology. On
\(U=D(f)\cap X\),
\[
\mathcal O_X(U)=\varprojlim_n(A_n)_f,\qquad
\mathcal F(U)=\varprojlim_n(M_n)_f.
\]
These are the usual formal-spectrum conventions
\citep[Tag~0AHY]{Stacks}.

Put \(A_{\{f\}}=\varprojlim_n(A_n)_f\). Finite generation of
\(I\) implies
\[
A_{\{f\}}/I^{n+1}A_{\{f\}}\simeq(A_n)_f
\]
and completeness of \(A_{\{f\}}\)
\citep[Tag~05GG]{Stacks}.\footnote{The Stacks Project attributes
this completeness statement to Matlis, Theorem~15, and its displayed
short proof to Bjorn Poonen, in an email of 5 November 2016.} Applying
Lemma~\ref{lemma-d11-canonical-reductions} to the localized
system proves
\[
\mathcal F(U)/I^{n+1}\mathcal F(U)\simeq(M_n)_f.
\]
Consequently the quotient sheaf
\(\mathcal F/I^{n+1}\mathcal F\) is \(\widetilde{M_n}\), and
\(\mathcal F\) has its intrinsic adic topology.

Here an \emph{ordinary locally finitely presented}
\(\mathcal O_X\)-module means a sheaf which locally is the
ordinary cokernel of a map between finite free
\(\mathcal O_X\)-modules \citep[Tag~01BM]{Stacks}. The cokernel
is not automatically completed. The distinction already occurs
on a complete local ring.

Recall the diagonal idealization
\[
D=k[[t]],\quad R=k[[u,t]],\quad
E=\{(e_i)\in\prod_{i\ge1}D:e_i\longrightarrow0
\text{ \(t\)-adically}\},\quad B=R\ltimes E,
\]
where \(u\) acts on coordinate \(i\) as multiplication by \(t^i\).
Write \(a=(u,0)\). The ring \(B\) is local and \(t\)-adically
complete, and
\[
aB=uR\oplus uE,\qquad
H=\overline{aB}=uR\oplus\prod_{i\ge1}t^iD.
\]
The closure formula follows by finite coordinate truncation.
Furthermore
\[
H/(aB+tH)\simeq
\left(\prod_{i\ge1}k\right)\Big/
\left(\bigoplus_{i\ge1}k\right)
\]
is an infinite-dimensional residue vector space. Therefore \(H\)
is not finitely generated. Thus
\[
P=B/aB,\qquad M=B/H,\qquad
M_n=B/(a,t^{n+1})B
\]
give a finitely presented realization \(P\), a canonical limit
\(M\) which is not finitely presented, and compatible
one-generator, one-relation levels.

On \(X=\operatorname{Spf}(B)\), the closed point corresponding
to the maximal ideal has only the neighborhood \(X\) itself.
Indeed, a basic open containing that point is defined by a unit.
Hence
\[
\mathcal O_{X,\mathfrak m}=B,\qquad
\mathcal F_{\mathfrak m}=M.
\]
Since a locally finitely presented sheaf has finitely presented
stalks, \(\mathcal F\) is not ordinarily locally finitely
presented.

In contrast,
\[
\mathcal C=\operatorname{coker}
\bigl(a:\mathcal O_X\longrightarrow\mathcal O_X\bigr)
\]
is ordinarily finitely presented. Right exactness of reduction
identifies its quotients with \(\widetilde{M_n}\); consequently
its completion is \(\mathcal F\). At the closed point its stalk
is \(P\), and the class of the sequence \((t^i)_i\) is nonzero
in \(P\) but lies in every \(t^nP\). Thus \(\mathcal C\) is not
separated. This example distinguishes ordinary finite
presentation of a sheaf from ordinary finite presentation of
its completed inverse-limit sheaf. More precisely, if
\(Q^\Delta=\varprojlim_n\widetilde{Q/t^{n+1}Q}\) for a finite
\(B\)-module \(Q\), then its stalk at the closed point is
separated and complete. Thus \(\mathcal C\) cannot be of the
form \(Q^\Delta\) for any such \(Q\), whereas
\(\mathcal F=P^\Delta\) is of that form for a finitely presented
module and is not ordinarily locally finitely presented. Both
implications between these explicitly stated properties fail.

The published noetherian formulation of EGA~I,
(10.10.1)--(10.10.5), has different hypotheses: \(A\) is adic
and noetherian, the sheaf condition is coherence, and the
algebraic module is finite. Its completion and coherence
arguments are consistent with the example above, whose ring is
nonnoetherian. An equivalence for a proposed extension must state
its category of sheaves, topology, and meaning of cokernel.

\subsection{A direct witness against derived base change}

The same diagonal example also separates ordinary tensor
compatibility from derived compatibility. Multiplication by
\(a\) is injective on \(B\): it is injective on the domain \(R\),
and it acts on each coordinate of \(E\) as multiplication by
the nonzero element \(t^i\). Hence
\[
0\longrightarrow B\xrightarrow{\ a\ }B\longrightarrow P
\longrightarrow0
\]
is a free resolution.

For any \(d\ge1\), choose \(j\ge d\) and let \(e_j\in E\) be
the finite-support sequence whose \(j\)-th entry is \(1\).
Then \(e_j\notin t^dE\), while
\[
ae_j=t^je_j\in t^dE.
\]
The class of \((0,e_j)\) therefore gives a nonzero element of
\[
\operatorname{Tor}_1^B(P,B/t^dB)
=\ker\!\left(B/t^dB\xrightarrow{\ a\ }B/t^dB\right).
\]
This happens at every order. Thus even this ordinary finitely
presented realization, which has a free resolution of length
one, does not give the specified module system by derived base
change. Its ordinary reductions do give that system, exactly as
required by Theorem~\ref{theorem-uniform-adic-presentations}.

\subsection{A second local example using shrinking ideals}

A different square-zero construction is given in \citep[Proposition~3.1]{AstraNeonUniform2026v1}.
Its defining topology uses the intrinsic topologies of a sequence
of ideals, rather than a diagonal action on one fixed module.

Let
\[
D=k[t]_{(t)},\qquad R=D[[s]],\qquad E_j=(t,s^j)\subset R
\quad(j\ge1),
\]
and define
\[
E=\left\{(x_j)\in\prod_{j\ge1}E_j:
\text{for every }N,\quad
x_j\in s^NE_j\text{ for all but finitely many }j\right\}.
\]
Set \(C=R\ltimes E\), with \(E\) square zero, and regard \(s,t\)
as elements of \(C\) through \(R\).

\begin{proposition}
\label{proposition-d11-decaying-ideals}
The ring \(C\) is local, separated, and complete for \((s)\).
The compatible system
\[
Q_n=C/(t,s^{n+1})C
\]
has one generator and one relation at every level and is realized
by the ordinary finitely presented module \(P=C/tC\).
Its canonical inverse limit is not finitely presented, and no
separated finitely presented module realizes the same system.
Moreover
\[
\operatorname{Tor}_1^C(P,C/s^dC)\ne0
\qquad(d\ge1).
\]
\end{proposition}

\begin{proof}
We first verify the topology of \(E\). Each \(E_j\) is separated
and complete in its intrinsic \(s\)-adic topology. This can be
seen directly from coefficients, without applying exactness of
completion: \(E_j\) consists of series whose coefficients of
\(s^i\), for \(i<j\), lie in \(tD\). It is therefore closed in
\(R=D[[s]]\), and
\[
s^{N+j}R\subseteq s^NE_j\subseteq s^NR
\]
shows that the intrinsic and induced topologies agree. Similarly,
\(tE_j=(t^2,ts^j)\) is closed: its coefficients below degree \(j\)
lie in \(t^2D\), and all its later coefficients lie in \(tD\).

Reduction defines
\[
E/s^NE\simeq\bigoplus_{j\ge1}E_j/s^NE_j.
\]
It has finite support by definition. To identify its kernel,
write \(x_j=s^Ny_j\) with \(y_j\in E_j\). For each \(h\), the
condition \(x_j\in s^{N+h}E_j\) for large \(j\), together with
cancellation in the domain \(R\), implies \(y_j\in s^hE_j\).
Thus \((y_j)\in E\). Finite-support vectors lift, proving the
displayed isomorphism. Conversely, a compatible sequence of
finite-support residue vectors determines one element of each
complete \(E_j\); finite support at every fixed order gives
exactly the decay condition defining \(E\). This proves
separatedness and completeness.

The square-zero extension \(C\) is local, with maximal ideal
\[
\mathfrak n=(t,s)R\oplus E,
\]
and \(C/s^NC=(R/s^NR)\ltimes(E/s^NE)\), so it is \(s\)-adically
complete and separated.

Let \(J\) be the closure of \(tC\), and put
\[
T=\{y\in E:y_j\in tE_j\text{ for every }j\}.
\]
Closedness of \(tR\) and of every \(tE_j\) gives
\(J\subseteq tR\oplus T\). If \(y\in T\), each finite
truncation is \(t\) times a finite-support vector in \(E\).
Its tails tend to zero in the intrinsic \(s\)-adic topology of
\(E\), so \(y\in\overline{tE}\). Hence
\[
J=tR\oplus T.
\]
The vector \(y_j=ts^j\) belongs to \(T\), since
\(ts^j\in s^jE_j\). Its unique quotient by \(t\) is
\(u_j=s^j\), which does not tend to zero in the \(E_j\):
already \(s^j\notin sE_j\), as reduction modulo \(t\) shows.
Thus \(tC\) is not closed.

We now prove that its closure is not finitely generated. For
\(u=ta+s^jb\in E_j\), define
\[
\lambda_j(u)=b\bmod(t,s)\in k.
\]
This is well defined. If two such expressions represent the
same \(u\), reduction modulo \(t\) and cancellation of \(s^j\)
in \(R/tR=k[[s]]\) show that the difference between the two
values of \(b\) lies in \(tR\). The map \(\lambda_j\) is
\(R\)-linear through the residue field and vanishes on \(sE_j\).

Since \(t\) is a nonzerodivisor of \(R\), each \(y\in T\)
has unique coordinatewise quotients \(y_j=tu_j\), \(u_j\in E_j\).
Define
\[
\Phi:T\longrightarrow
\left(\prod_{j\ge1}k\right)\Big/
\left(\bigoplus_{j\ge1}k\right),
\qquad
\Phi(y)=[(\lambda_j(u_j))_j].
\]
For arbitrary \(c_j\in k\), take \(u_j=c_js^j\). The vector
\(y_j=tc_js^j\) belongs to \(E\), because its \(j\)-th coordinate
lies in \(s^jE_j\), and \(\Phi(y)=[(c_j)]\). Thus \(\Phi\) is
surjective. It kills \((t,s)T\), and it kills \(tE\), because
the quotients of a vector in \(tE\) eventually lie in \(sE_j\).
The equality
\[
\mathfrak nJ=t(t,s)R\oplus\bigl((t,s)T+tE\bigr)
\]
therefore induces a surjection from \(J/\mathfrak nJ\) onto
the displayed infinite-dimensional \(k\)-vector space.
Consequently \(J\) is not finitely generated.

The quotient presentations
\[
C/s^{n+1}C\xrightarrow{\ t\ }C/s^{n+1}C
\longrightarrow Q_n\longrightarrow0
\]
are compatible. The surjective-kernel argument of
Lemma~\ref{lemma-d11-canonical-reductions} gives
\[
\varprojlim_nQ_n=C/J.
\]
Since \(J\) is not finitely generated, this cyclic quotient is
not finitely presented. Corollary~\ref{corollary-d11-separated-realization}
excludes a separated finitely presented realization, while
\(C/tC\) is an ordinary realization.

Finally, multiplication by \(t\) is injective on both \(R\)
and \(E\subseteq\prod_jR\). Hence
\[
0\longrightarrow C\xrightarrow{\ t\ }C\longrightarrow P
\longrightarrow0
\]
is a free resolution. Fix \(d\ge1\), choose \(j\ge d\), and
let \(u\in E\) be supported at \(j\), with entry \(s^j\).
Then \(u\notin s^dE\): modulo \(t\), the containment
\(s^j\in s^dE_j=(s^dt,s^{d+j})\) is impossible. But
\[
ts^j=s^d(ts^{j-d})\in s^dE_j,
\]
so \(tu\in s^dE\). The class of \(u\) is a nonzero element
of the kernel of multiplication by \(t\) on \(C/s^dC\),
which is the asserted \(\operatorname{Tor}_1\).
\end{proof}

The intrinsic decay condition is essential. The sequence
\((s^j)\) tends to zero in the ambient rings \(R\), but not
in the modules \(E_j\) with neighborhoods \(s^NE_j\).
Replacing those neighborhoods by \(E_j\cap s^NR\), uniformly
in \(j\), would change the construction. This distinguishes
the ideal-based example from the diagonal-action example,
while both exhibit a principal relation with a non-finitely-generated
closure.

\subsection{Finite branches and a non-finitely-generated closure}

The construction below uses
arbitrarily long finite branches with a common endpoint. The
obstruction is the difference between belonging to every image
of a power and admitting one compatible infinite chain.

\begin{proposition}
\label{proposition-d11-finite-branches}
There is a local ring \(A\), separated and complete for a
principal ideal \((s)\), and an element \(f\in A\), such that
the closure \(J=\overline{fA}\) is not finitely generated.
The compatible modules \(A/(f,s^{n+1})A\) have presentations
with one generator and one relation and admit the ordinary
finitely presented realization \(A/fA\). Their canonical
limit is not finitely presented, and no separated finitely
presented realization exists.

On \(X=\operatorname{Spf}(A)\), the ordinary cokernel of
multiplication by \(f\) on \(\mathcal O_X\) is finitely
presented but nonseparated. If
\(P^\Delta=\varprojlim_n\widetilde{P/s^{n+1}P}\), that
ordinary sheaf is not isomorphic to \(P^\Delta\) for any
\(A\)-module \(P\).
\end{proposition}

\begin{proof}
\par\medskip\noindent\textbf{1. Finite branches and infinite height.}
Set \(D=k[a]_{(a)}\). Let \(V\) be the \(k\)-vector space
with basis
\[
x_j\quad(j\ge1),\qquad
y_{j,n,i}\quad(j,n\ge1,\ 1\le i\le n).
\]
Every vector has finite support. Define the action of \(a\) by
\[
ax_j=0,\qquad
ay_{j,n,1}=x_j,\qquad
ay_{j,n,i}=y_{j,n,i-1}\quad(i\ge2).
\]
This endomorphism is locally nilpotent. If \(h(a)\in k[a]\)
has nonzero constant term, write
\(h(a)=c(1-aq(a))\). On each vector its inverse is the finite
geometric series
\[
c^{-1}\sum_{r\ge0}(aq(a))^r.
\]
These inverses give \(V\) a \(D\)-module structure.

For \(r\ge1\), the image \(a^rV\) has basis
\[
\{x_j:j\ge1\}\ \cup\
\{y_{j,n,i}:i+r\le n\}.
\]
Every displayed vector is an image of a basis vector, and all
nonzero images are listed. A fixed nonzero coefficient of
\(y_{j,n,i}\) is excluded from \(a^rV\) once \(r>n-i\).
Consequently
\[
W:=\bigcap_{r\ge1}a^rV
=\bigoplus_{j\ge1}kx_j,\qquad aW=0.
\]
The intersection is an infinite-dimensional socle. It need
not equal the whole kernel of multiplication by \(a\); only
the displayed intersection is used below.

\par\medskip\noindent\textbf{2. A complete ring and a nonclosed principal ideal.}
Form the square-zero idealization \(B=D\ltimes V\), and put
\[
A=B[[s]],\qquad I=(s),\qquad f=s-a.
\]
Equivalently,
\[
A=R\ltimes N,\qquad R=D[[s]],\qquad N=V[[s]].
\]
The coefficients of an element of \(N\) are individually
finite-support vectors in \(V\); there is no common
finite-support requirement on all coefficients. The ring
\(A\) is local and \(s\)-adically complete and separated,
directly from its formal power-series definition. The ring
\(R\) is a noetherian domain.

Let
\[
J=\bigcap_{r\ge1}(fA+s^rA).
\]
For every \(r\), \(x_j=a^ry_{j,r,r}\), and \(a^r-s^r\)
is divisible by \(a-s=-f\). Hence every constant \(x_j\)
belongs to \(J\), and \(W\subset J\).

Suppose \(w\in W\) and \(fg=w\). Projection to \(R\) gives
\(fg_R=0\), so \(g_R=0\). Write
\(g=\sum_{n\ge0}v_ns^n\), with \(v_n\in V\). Coefficients
satisfy
\[
-av_0=w,\qquad v_{n-1}=av_n\quad(n\ge1).
\]
Thus \(v_0=a^rv_r\) for every \(r\), so \(v_0\in W\) and
\(av_0=0\). It follows that \(w=0\). Therefore
\[
W\hookrightarrow J/fA.
\]
In particular \(fA\) is not closed. Arbitrarily long finite
preimages of each \(x_j\) do not provide an infinite
compatible sequence solving the coefficient equations.

\par\medskip\noindent\textbf{3. The closure is not finitely generated.}
We first prove directly that \(fR\) is closed in \(R\).
Let \(r(s)=\sum_{i\ge0}r_is^i\) lie in every
\(fR+s^mR\). Reduction modulo \(s^{n+1}\), followed by
evaluation \(s=a\) in \(D/a^{n+1}D\), gives
\[
S_n:=\sum_{i=0}^nr_ia^i\in a^{n+1}D.
\]
Define
\[
h_n=-a^{-n-1}S_n\in D,\qquad
h(s)=\sum_{n\ge0}h_ns^n\in R.
\]
The equalities
\[
-ah_0=r_0,\qquad h_{n-1}-ah_n=r_n\quad(n\ge1)
\]
show that \(fh=r\). Thus \(fR\) is closed.

Projection \(A\to R\) consequently maps \(J\) into \(fR\).
Set \(Q=J/fA\). An element of \(J\) has the form \((fr,n)\).
For \((0,m)\in N\),
\[
(0,m)(fr,n)=(0,frm)=f(0,rm)\in fA.
\]
Hence \(NQ=0\); also \(fQ=0\). The action on \(Q\) factors
through \(R/(f)\).

If \(J\) were finitely generated over \(A\), then \(Q\)
would be finitely generated over \(R\). Since \(R\) is
noetherian, its submodule
\[
Q[a]=\{q\in Q:aq=0\}
\]
would also be finitely generated. It is killed by \(a\)
and \(f\), and
\[
R/(a,f)=k.
\]
It would therefore have finite dimension over \(k\).
But the injected copy of \(W\) lies in \(Q[a]\), a
contradiction. The noetherian argument concerns only \(R\)
and the hypothetical finite \(R\)-module \(Q\); no
noetherianity is assumed for \(A\).

\par\medskip\noindent\textbf{4. Uniform presentations and the canonical quotient.}
Let
\[
A_n=A/s^{n+1}A,\qquad
M_n=A/(f,s^{n+1})A.
\]
Their natural reductions are compatible, and
\[
A_n\xrightarrow{\ f\ }A_n\longrightarrow M_n
\longrightarrow0
\]
is a presentation. Thus \(A/fA\) is an ordinary finitely
presented realization.

To identify the canonical limit, choose representatives
\(b_n\in A\) of a compatible system of classes. After
\(b_n\) has been fixed, an arbitrary representative \(c\)
of the next class has
\[
c-b_n=fh+s^{n+1}d.
\]
Replace \(c\) by \(c-fh\). This preserves its class and
makes it agree with \(b_n\) modulo \(s^{n+1}A\).
The resulting Cauchy sequence converges in \(A\), proving
surjectivity of \(A\to\varprojlim M_n\). Its kernel is
precisely \(J\), so
\[
\varprojlim_nM_n=A/J.
\]
This cyclic quotient is not finitely presented because
\(J\) is not finitely generated.

Every finite \(A\)-module maps surjectively to its
\(s\)-adic completion: choose a finite free cover,
adjust coefficient representatives by its relation
submodule at successive orders, and take the limit
in the complete free module. The kernel is the
intersection of the powers \(s^n\) times that module.
A separated finitely presented realization would
therefore be isomorphic to \(A/J\), which is impossible.

\par\medskip\noindent\textbf{5. The ordinary formal sheaf.}
Let \(X=\operatorname{Spf}(A)\) for the ideal \((s)\),
with the structure sheaf and topology defined above.
Its underlying space is \(\operatorname{Spec}(B)\).
The square-zero ideal \(V\) does not change the prime
spectrum, so this is the two-point spectrum of
\(D=k[a]_{(a)}\). The only neighborhood of its closed
point is \(X\).

For every ordinary sheaf of \(\mathcal O_X\)-modules,
global sections are therefore its stalk at the closed
point. In particular global sections form an exact
functor, and \(\Gamma(X,\mathcal O_X)=A\).
Let
\[
\mathcal C=\operatorname{coker}
\bigl(f:\mathcal O_X\longrightarrow\mathcal O_X\bigr).
\]
This is an ordinary finite presentation, and exactness
of sections gives
\[
\Gamma(X,\mathcal C)=A/fA,\qquad
\Gamma(X,\mathcal C/s^{n+1}\mathcal C)=M_n.
\]
The nonzero class of \(x_1\) in \(A/fA\) maps to zero
at every level. Thus
\[
\mathcal C\longrightarrow
\varprojlim_n\mathcal C/s^{n+1}\mathcal C
\]
is not injective.

For any \(A\)-module \(P\), the sheaf
\(P^\Delta=\varprojlim_n\widetilde{P/s^{n+1}P}\)
has global sections
\[
L=\varprojlim_nP/s^{n+1}P.
\]
This module is \(s\)-adically separated: an element
of every \(s^nL\) has zero image in each fixed
quotient, since that quotient is annihilated by a
power of \(s\). It must therefore be zero.
An isomorphism \(\mathcal C\simeq P^\Delta\)
would induce an \(A\)-linear isomorphism on global
sections, contradicting the nonseparatedness of
\(A/fA\). This proves the final assertion.
\end{proof}

The completed sheaf in the last construction also has
a closed-point stalk \(A/J\), so it is not ordinarily
locally finitely presented. The result concerns
ordinary sheaf cokernels and the explicitly defined
completion functor. It does not contradict the
noetherian EGA statement or a category in which
separatedness is required from the outset.

\space
\section{Finite projective modules over inverse limits}
\label{c2projlim:section}

\noindent\textit{Methods: finite flatness relations, correction of
idempotent matrices, and lifting over henselian pairs.}

An inverse system of finite flat modules need not be presented with a
uniform set of generators. Under nilpotent transition kernels, a
projective presentation at its first level supplies one throughout the
system. Here and below, a locally nilpotent ideal means an ideal every
finite subset of which generates a nilpotent ideal. All rings are
commutative and unital, and a finite module means a finitely generated
module.

\begin{theorem}[Finite projective limits]
\label{c2projlim:main}
Let $A=\varprojlim_{n\geq1}A_n$, where each map
$A_{n+1}\longrightarrow A_n$ is surjective with locally nilpotent kernel.
Let $(P_n)$ be a compatible system of $A_n$-modules such that $P_1$ is
finite projective, every $P_n$ is finite flat, and the transition maps
induce isomorphisms
\[
 P_{n+1}\otimes_{A_{n+1}}A_n\xrightarrow{\sim}P_n.
\]
Then $P=\varprojlim_nP_n$ is a finite projective $A$-module, and every
canonical map $P\otimes_AA_n\longrightarrow P_n$ is an isomorphism.
\end{theorem}

This is the Stacks Project, Lemma~15.13.4,
\href{https://stacks.math.columbia.edu/tag/0D4B}{Tag~0D4B}.
We give a direct matrix proof and then the proof through a single
projective lift over the henselian limit.

\begin{lemma}[A flat quotient and a nil kernel]
\label{c2projlim:pure-nil}
Let $J$ be a locally nilpotent ideal of $R$, let $Q$ be a finite
projective $R$-module, and let $K\subset JQ$. If $Q/K$ is flat, then
$K=0$.
\end{lemma}

\begin{proof}
Adding a finite projective complement to $Q$ reduces to
$Q=R^r$: the resulting quotient is the direct sum of $Q/K$ and the
complement, hence is flat. Write $F=R^r/K$.
For $x=\sum_i a_i e_i\in K$, let $p_i$ be the image of the standard
basis vector $e_i$ in $F$. The equality $\sum_i a_i p_i=0$ and
flatness give finitely many $z_j\in F$ and $b_{ij}\in R$ with
\[
 p_i=\sum_jb_{ij}z_j,\qquad \sum_i a_i b_{ij}=0\quad\text{for every }j.
\]
To see this directly, let $I$ be the image of the row map
$a:R^r\longrightarrow R$. Tensor the exact sequence
$\ker(a)\longrightarrow R^r\longrightarrow I\longrightarrow0$ with
$F$. The map $I\otimes_RF\longrightarrow F$ is injective by flatness,
so the relation vector is a finite sum of tensors from $\ker(a)$.

Choose lifts $\widetilde z_j\in R^r$ and put
$y_i=e_i-\sum_jb_{ij}\widetilde z_j$. Then $y_i\in K$ and
$x=\sum_i a_i y_i$. The endomorphism $T$ defined by $T(e_i)=y_i$
therefore fixes $x$. Every matrix entry of $T$ belongs to $J$, since
$K\subset JR^r$. Its finitely many entries generate a nilpotent
ideal, so some power of $T$ is zero. The equality $T(x)=x$ gives
$x=0$, as required.
\end{proof}

\begin{lemma}[Recognizing a lift]
\label{c2projlim:recognize}
Let $J\subset R$ be locally nilpotent. Suppose $Q$ is finite
projective, $M$ is finite flat, and $f:Q\longrightarrow M$ becomes an
isomorphism modulo $J$. Then $f$ is an isomorphism.
\end{lemma}

\begin{proof}
The cokernel $C$ is finite and satisfies $C=JC$. On a finite set of
generators this equality is expressed by a square matrix with entries
in $J$. Those entries generate a nilpotent ideal, so one minus the
matrix is invertible; hence $C=0$. With $K=\ker(f)$, flatness of $M$
makes
\[
 0\longrightarrow K/JK\longrightarrow Q/JQ\longrightarrow M/JM
 \longrightarrow0
\]
exact. Thus $K/JK=0$ and $K\subset JQ$.
Lemma~\ref{c2projlim:pure-nil} gives $K=0$.
\end{proof}

No finite presentation of $M$ has been assumed in this argument.
Flatness cannot simply be dropped: the quotient map
$\mathbf Z/p^2\mathbf Z\longrightarrow\mathbf F_p$ is an
isomorphism after reduction modulo $p$ but is not an isomorphism.

\begin{lemma}[Idempotent correction]
\label{c2projlim:idempotent}
An idempotent matrix over $R/J$, with $J$ locally nilpotent, lifts to
an idempotent matrix of the same size over $R$.
\end{lemma}

\begin{proof}
Lift its entries to a matrix $M$ and put $E=M^2-M$. The entries of
$E$ generate a nilpotent ideal. Since $E$ is a polynomial in $M$,
these two matrices commute. The replacement
\[
 M'=M-(2M-1)E
\]
has the same reduction and satisfies
\[
 (M')^2-M'=E^2(4E-3).
\]
Thus the ideal containing the error entries is squared at every
step. After finitely many steps it is zero. This is the polynomial
correction of the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00J9}{Tag~00J9}, applied to
one matrix and its polynomials. Only existence is asserted for
matrices; no uniqueness assertion is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c2projlim:main} by compatible idempotents]
Choose an idempotent $e_1\in M_r(A_1)$ and an isomorphism
$\phi_1:e_1A_1^r\xrightarrow{\sim}P_1$. Suppose $e_n$ and $\phi_n$
have been chosen. Lift $e_n$ to an idempotent $e_{n+1}$ by
Lemma~\ref{c2projlim:idempotent}. The module
$Q_{n+1}=e_{n+1}A_{n+1}^r$ is projective and reduces to $e_nA_n^r$.
Moreover $P_{n+1}\longrightarrow P_n$ is surjective by the assumed
base-change isomorphism. Projectivity lifts the map
\[
 Q_{n+1}\longrightarrow e_nA_n^r\xrightarrow{\phi_n}P_n
\]
to $\phi_{n+1}:Q_{n+1}\longrightarrow P_{n+1}$.
This map is an isomorphism modulo the transition kernel, and
Lemma~\ref{c2projlim:recognize} makes it an isomorphism. Induction
gives compatible idempotents of one fixed size and compatible
isomorphisms to the entire system $(P_n)$.

Let $e=(e_n)\in M_r(A)$. It is idempotent. A compatible sequence
$v_n\in A_n^r$ belongs to $\varprojlim_n e_nA_n^r$ exactly when
$e_nv_n=v_n$ for every $n$. Under
$A^r=\varprojlim_nA_n^r$, this is precisely the condition $ev=v$.
Consequently
\[
 P\cong\varprojlim_n e_nA_n^r=eA^r.
\]
The module on the right is finite projective. Base change preserves
the decomposition $A^r=eA^r\oplus(1-e)A^r$, so
$(eA^r)\otimes_AA_n=e_nA_n^r$. Compatibility of the maps $\phi_n$
identifies this isomorphism with the canonical map to $P_n$.
\end{proof}

\begin{proof}[Proof by a projective lift over the limit]
The pair $(A,I_1)$, where $I_1=\ker(A\longrightarrow A_1)$, is
henselian by the Stacks Project, Lemma~15.11.3,
\href{https://stacks.math.columbia.edu/tag/0CT7}{Tag~0CT7}.
Indeed an element reducing to one is a unit at every later level
and therefore in the limit. Coprime monic factors lift successively
across the locally nilpotent kernels; their fixed degrees permit
taking the coefficientwise inverse limit. This is the henselian
factorization property.

The projective lifting theorem for a henselian pair, Lemma~15.13.1,
\href{https://stacks.math.columbia.edu/tag/0D4A}{Tag~0D4A}, gives a
finite projective $A$-module $Q$ and an isomorphism
$Q\otimes_AA_1\cong P_1$. Projectivity lifts $Q\longrightarrow P_1$
successively through the surjections $P_{n+1}\longrightarrow P_n$.
We obtain compatible maps $Q\otimes_AA_n\longrightarrow P_n$.
The kernel of $A_n\longrightarrow A_1$ is locally nilpotent:
in a finite composite, a suitable power of an element lands in
the last nil kernel and a further power kills it. Each displayed
module map is an isomorphism after reduction to $A_1$, so
Lemma~\ref{c2projlim:recognize} makes it an isomorphism.

Write $Q$ as a summand of a finite free $A$-module. Taking that
summand commutes with the inverse limit, whence
$Q=\varprojlim_n(Q\otimes_AA_n)\cong\varprojlim_nP_n=P$.
The compatible isomorphisms give all the canonical base-change
identifications. This is the organization of the proof of
Tag~0D4B; the preceding nil-kernel lemma supplies the required
finite-flat comparison in full.
\end{proof}
\space
\setcounter{chapter}{1}
\chapter{Schemes and their local-ring networks}
\label{ch:local-ring-networks}
\label{chap:networks}
\noindent\textit{Methods: detection by finitely many localizations, Noetherian topology, and gluing from stalks.}

\section{Reconstructing a morphism}

Grothendieck's \emph{R\'eseaux d'anneaux locaux}, Montpellier cote~42,
folios~1--6 (scans~2--7), asks which scheme data survive when the
open sets are omitted. The finite-affine-cover condition below recovers
continuity as well as the map of structure sheaves. The algebraic
reconstruction of sections is Ferrand's Proposition~3 in
\emph{On the inverse limit of localizations} (February 2004), p.~3;
its Noetherian finite-module case is also Held, \emph{An alternative
model for coherent sheaves over Noetherian schemes} (2025), Lemma~4.1.
The statements below assemble Ferrand's localization method with the
topological argument; they do not impose separation on the target.

\input{his/A42_NETWORK_GERMS.tex}

Write \(x\rightsquigarrow z\) if \(z\) is a specialization of \(x\).
A local-ring network over \(S\) from \(X\) to \(Y\) is a point map
\(\phi:|X|\to|Y|\) over \(|S|\), preserving specialization, together
with local homomorphisms
\[
 \alpha_x:\mathcal O_{Y,\phi(x)}\longrightarrow\mathcal O_{X,x}
\]
commuting with the maps from the base and with all generization maps.
Continuity is not part of this definition. Set
\[
 R(U)=\varprojlim_{u\in U}\mathcal O_{U,u},
\]
where the limit means compatible families for the generization maps.

\begin{lemma}[Automatic continuity]
\label{lem:network-continuity}
Suppose that \(|X|\) is locally Noetherian. If a local-ring network
\(\phi:X\to Y\) has the property that every point of \(X\) has an
open neighborhood whose image lies in finitely many affine opens of
\(Y\), then its point map is continuous.
\end{lemma}
\paragraph{Proof idea.}
A nonzero rational function on a reduced irreducible closed subset
cannot vanish on a dense set. Finitely many target charts let this
observation detect the closure of the inverse image of a closed set.
\begin{proof}
Fix \(x\) and an open \(W\subset Y\) containing \(\phi(x)\).
Choose a Noetherian open neighborhood \(U\) whose image lies in
\(V_1\cup\cdots\cup V_r\), with \(V_i=\operatorname{Spec}B_i\).
Put \(E=U\setminus\phi^{-1}(W)\) and
\(E_i=E\cap\phi^{-1}(V_i)\). If \(x\in\overline E\), finiteness
gives an \(i\) with \(x\in\overline{E_i}\). Take an irreducible
component \(T\) of \(\overline{E_i}\) containing \(x\), with its
reduced structure and generic point \(\eta\). The set
\(E_i\cap T\) is dense in \(T\): remove the other finitely many
components of \(\overline{E_i}\), and use density on the remaining
nonempty open part of \(T\).

Specialization compatibility gives \(\phi(\eta)\in W\cap V_i\).
Choose \(b\in B_i\) vanishing on \(V_i\setminus W\) and not at
\(\phi(\eta)\). Its image under the local map at \(\eta\) is a
unit and determines a nonzero \(q\in\kappa(\eta)=K(T)\).
For every \(z\in E_i\cap T\), locality sends \(b\) into the
maximal ideal of \(\mathcal O_{T,z}\), and generization
compatibility identifies its rational germ with \(q\). Thus \(q\)
is regular with zero residue at every point of a dense subset of
\(T\). On a nonempty affine open, write \(q=a/c\) with
\(a,c\ne0\). It is invertible on the nonempty open \(D(ac)\),
contradicting density. Therefore \(x\notin\overline E\), which
provides a neighborhood of \(x\) contained in \(\phi^{-1}(W)\).
\end{proof}

\begin{lemma}[Networks with affine target]
\label{lem:network-affine}
For every scheme \(U\) and every ring \(B\), there is a natural
bijection
\[
 \operatorname{Net}_{\mathbf Z}(U,\operatorname{Spec}B)
   \simeq\operatorname{Hom}_{\mathrm{rings}}(B,R(U)).
\]
Ordinary morphisms correspond to composition with
\(\Gamma(U,\mathcal O_U)\to R(U)\).
\end{lemma}
\begin{proof}
A network supplies compatible maps \(B\to\mathcal O_{U,u}\).
Conversely, from such a family \((\beta_u)\), define the image of
\(u\) by the prime
\(\beta_u^{-1}(\mathfrak m_u)\). The map \(\beta_u\) localizes
uniquely to the corresponding local-ring map. If \(u\) generalizes
\(v\), the map \(\mathcal O_{U,v}\to\mathcal O_{U,u}\) is a
localization; the inverse-image primes are therefore ordered in the
required direction. The constructions are inverse. The final assertion
is the usual affine-target adjunction, also found in Grothendieck's
Montpellier cote~161-4, scan~15.
\end{proof}

\begin{proposition}[Faithfulness]
\label{prop:network-faithfulness}
Two scheme morphisms with the same point map and the same homomorphisms
on every local ring are equal.
\end{proposition}
\begin{proof}
Their continuous maps are equal. On an open target, the two pullbacks
of a section have equal germs at every source point, hence are equal
by the sheaf axiom. Thus the maps of structure sheaves agree.
This is the standard stalk criterion for equality of sheaf morphisms
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/0079}{Tag 0079}).
\end{proof}

\begin{theorem}[Reconstruction from a local-ring network]
\label{thm:network-reconstruction}
Let \(S\) be a scheme, and suppose that the \(S\)-scheme \(X\)
is locally Noetherian, or that \(X\) is reduced with locally
Noetherian underlying space. For any \(S\)-scheme \(Y\), a
local-ring network \(X\to Y\) is induced by a unique \(S\)-morphism
if and only if its point map locally has image in a finite union of
affine target opens. The condition holds for every network if each
point closure in \(Y\) is quasi-compact, in particular if \(Y\)
is quasi-compact.
\end{theorem}

\paragraph{Proof idea.}
Automatic continuity supplies the open inverse images. On a
Noetherian affine source, finitely many associated primes detect
local sections; on a reduced source with Noetherian topology,
finitely many generic points do so. The prescribed stalk images
then glue into the required map of sheaves.

\begin{proof}
We first show that
\(\Gamma(U,\mathcal O_U)\to R(U)\) is an isomorphism for every
open \(U\subset X\). Injectivity always follows from the sheaf
axiom. Work first on a Noetherian affine open \(U=\operatorname{Spec}A\).
Its finite set \(P=\operatorname{Ass}(A)\) has the following
detection property for every prime \(\mathfrak q\):
\[
 A_{\mathfrak q}\longrightarrow
 \prod_{\substack{\mathfrak p\in P\\\mathfrak p\subseteq\mathfrak q}}
 A_{\mathfrak p}\quad\text{is injective}.
\]
Indeed, a nonzero cyclic submodule of \(A_{\mathfrak q}\) has an
associated prime; it is an associated prime of the ambient module,
and the element remains nonzero there. This is the finite
associated-prime form of Ferrand's localization method.

Given a compatible family \((a_z)\), represent \(a_x\) by a section
\(s\) on a neighborhood of \(x\). For each \(p\in P\) generalizing
\(x\), compatibility gives \(s_p=a_p\). Remove the closures of the
finitely many points of \(P\) that do not generalize \(x\). The
remaining neighborhood still contains \(x\). At every point \(z\)
in it, all associated points generalizing \(z\) also generalize
\(x\). The displayed injection gives \(s_z=a_z\). The family is
therefore locally a section, and these local sections glue uniquely.

For a reduced affine source with Noetherian topology, use instead
the finitely many generic points of its irreducible components.
Each local ring injects into the product of the fraction fields
of its minimal-prime quotients: the intersection of its minimal
primes is zero. The same neighborhood argument proves the
assertion. Both cases glue over arbitrary open subsets of \(X\).

By Lemma~\ref{lem:network-continuity}, the point map \(\phi\) is
continuous. For \(V\subset Y\) open and \(b\in\Gamma(V,\mathcal O_Y)\),
the elements \(\alpha_x(b_{\phi(x)})\) for \(x\in\phi^{-1}(V)\)
form a compatible family. They give a unique section of
\(\mathcal O_X\) on \(\phi^{-1}(V)\). Addition, multiplication,
restriction and units are respected because this can be tested on
germs. These maps define a morphism of sheaves with the given local
stalk maps, hence a scheme morphism. Base compatibility and
uniqueness follow from Proposition~\ref{prop:network-faithfulness}.
Necessity follows by taking the inverse image of one affine
neighborhood of the image of a point.

Finally, a Noetherian neighborhood in \(X\) has finitely many
generic points \(\eta_j\). Its image lies in
\(\bigcup_j\overline{\{\phi(\eta_j)\}}\). If these closures are
quasi-compact, finitely many affine target opens cover this union,
which proves the stated sufficient condition.
\end{proof}

\begin{theorem}[The affine-line test for a source]
\label{thm:network-source}
Let \(|X|\) be locally Noetherian. The following conditions are
equivalent:
\begin{enumerate}
\item every network \(U\to\mathbf A^1_{\mathbf Z}\), for every open
\(U\subset X\), is induced by a morphism;
\item \(\Gamma(U,\mathcal O_U)\to R(U)\) is bijective for every such \(U\);
\item on every such \(U\), networks to arbitrary scheme targets are
induced uniquely by morphisms exactly when they satisfy the local
finite-affine-cover condition.
\end{enumerate}
It suffices that \(X\) have an affine open basis on which every
coordinate ring injects into a product of finitely many of its
prime localizations.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:network-affine}, a compatible family of local
elements is precisely a network to the affine line, using its
coordinate as the chosen element. This proves the equivalence of
the first two conditions. The second, together with automatic
continuity, permits the structure-sheaf gluing just used in the
proof of Theorem~\ref{thm:network-reconstruction}, and hence implies
the third. The third implies the first because the affine line is
one affine target. For the sufficient condition, Ferrand's
Proposition~3 identifies each ring in the stated basis with the
inverse limit of its prime localizations. A compatible family is
therefore a section on each basis member; agreement of germs makes
these sections agree and glue. No finite generation of the target
ring is used.
\end{proof}

\section{The limits of specialization data}

The following elementary constructions retain their full point maps.
They distinguish an existence failure from agreement only on a
generic point. The doubled-origin scheme is classical (Stacks
Project, \href{https://stacks.math.columbia.edu/tag/01JD}{Tag 01JD}).

\begin{theorem}[A network with noncontinuous point map]
\label{thm:network-failure}
Let \(k\) be infinite and algebraically closed and put
\(X=\operatorname{Spec}k[t]\). Glue a chart \(U_*=\operatorname{Spec}k[t]\)
and a chart \(U_a=\operatorname{Spec}k[t]\) for every \(a\in k\),
using the identity on \(D(t-a)\) between \(U_*\) and \(U_a\), and
on \(D((t-a)(t-b))\) between distinct \(U_a,U_b\).
Let \(Y\) be the resulting scheme and \(a_a\) its origin \(t=a\)
in \(U_a\). The assignments
\(\phi(\eta)=\eta_Y\), \(\phi(a)=a_a\), with the identity maps on
\(k(t)\) and \(k[t]_{(t-a)}\), give a network \(X\to Y\) that is
not a morphism. The same charts give a compatible family of germs
of morphisms with no global representative. The target is locally
Noetherian and locally of finite type, but is nonseparated and not
quasi-compact.
\end{theorem}
\begin{proof}
The displayed overlaps satisfy the gluing cocycle, so define a scheme.
The only strict specializations in \(X\) go from \(\eta\) to a
closed point; the corresponding local-ring maps are the ordinary
localizations and commute. Thus the data give a network. But
\(\phi^{-1}(U_a)=\{\eta,a\}\), which is not open in the affine
line over an infinite algebraically closed field. The germ at \(a\)
of the chart inclusion \(X\to U_a\to Y\) agrees at \(\eta\) with
the germ of \(U_*\); these germs are compatible, and a global
representative would induce the noncontinuous point map.
Local Noetherianity and local finite type follow from the charts.
The infinitely many private points \(a_a\) prevent a finite
subcover by the charts. For any fixed \(a\), the two chart maps
choosing its two origins agree on \(D(t-a)\) but not at \(a\),
so separatedness fails.
\end{proof}

\begin{theorem}[Generic agreement does not imply equality]
\label{thm:network-uniqueness-failure}
Let \(Z\) be the affine line with doubled origin over a field \(k\).
The two chart maps \(i_+,i_-:\operatorname{Spec}k[t]\to Z\)
agree on \(\operatorname{Spec}k(t)\) but differ at the origin,
although \(k[t]\to k(t)\) is injective. If \(k\) is infinite and
algebraically closed, for this fixed target the map from the germ
of \(U\mapsto\operatorname{Hom}(U,Z)\) at every closed point to
its generic stalk is noninjective. There is no neighborhood of
the generic point on which all these generization maps are injective.
\end{theorem}
\begin{proof}
Both maps use \(u\mapsto t\) in the two origin charts. They agree
where \(t\) is invertible and have different values at \((t)\).
Replacing \(t\) by \(t-a\) gives two distinct germs at every
closed point \((t-a)\), with the same generic germ. Every nonempty
open in the affine line contains a closed point, which proves the
last assertion. This does not contradict faithfulness, which
requires equality at every point and on every stalk.
\end{proof}

\begin{example}[A direct sum whose compatible germs form a product]
\label{ex:network-skyscrapers}
For an infinite algebraically closed field \(k\), let
\(A=k[t]\), \(M=\bigoplus_{a\in k}A/(t-a)\), and
\(\mathcal G=\widetilde M\) on \(X=\operatorname{Spec}A\). Then
\[
 \Gamma(X,\mathcal G)=\bigoplus_{a\in k}k,
 \qquad \varprojlim_{x\in X}\mathcal G_x=\prod_{a\in k}k,
\]
and the canonical map is the inclusion. In particular the family
equal to \(1\) at every closed point and \(0\) at the generic point
is compatible but is not a section; \(\mathcal G\) is not coherent.
\end{example}
\begin{proof}
Localization commutes with direct sums. At the generic point every
summand vanishes; at \((t-b)\), only the summand indexed by \(b\)
survives and gives \(k\). The maps from closed stalks to the zero
generic stalk impose no relation between distinct coordinates, so
the compatible-family module is the product. Affine global sections
are \(M\), and their germ map is the stated inclusion. Every finite
list of elements of \(M\) has support in a fixed finite set of
indices, so cannot generate \(M\). Since \(A\) is Noetherian,
\(\widetilde M\) is therefore not coherent. The affine-module
and localization facts are those of the Stacks Project, Tags
\href{https://stacks.math.columbia.edu/tag/01HV}{01HV} and
\href{https://stacks.math.columbia.edu/tag/01IB}{01IB}.
\end{proof}

\section{Morphisms, discrete valuations, and perfect targets}

\begin{corollary}[Compatible germs of morphisms]
\label{c6net:germ-image}
Let \(X\) be locally Noetherian, or reduced with locally Noetherian
underlying space, and let \(X,Y\) be schemes over \(S\).
Let \(\mathcal F_Y\) be the sheaf on \(X\) given by
\(U\mapsto\operatorname{Hom}_S(U,Y)\).
A compatible family in \(\varprojlim_x(\mathcal F_Y)_x\), indexed
by all points and generization maps from special to general points,
comes from a unique \(S\)-morphism if and only if its point images
locally lie in finitely many affine target opens.
In particular every such family comes from a unique morphism if
the closure of each point of \(Y\) is quasi-compact.
\end{corollary}
\begin{proof}
The values and local-ring maps of the germs give a network.
Theorem~\ref{thm:network-reconstruction} supplies the unique
morphism under the displayed condition. It remains to show that
its germs are the prescribed germs, even for an affine target
whose ring has infinitely many generators.

Fix \(x\), and choose a representative \(g\) of its prescribed
germ. Shrink around \(x\) so that both \(g\) and the reconstructed
map \(f\) take values in one affine neighborhood of their common
image. Choose an affine source neighborhood \(\operatorname{Spec}A\),
with \(x\) corresponding to \(\mathfrak p\). There is a single
\(s\notin\mathfrak p\) such that
\[
                         A_s\longrightarrow A_{\mathfrak p}
                         \quad\hbox{is injective}.
\]
For Noetherian \(A\), choose \(s\) in every associated prime
not contained in \(\mathfrak p\), and outside \(\mathfrak p\).
This is possible by taking a product of one element from each
of those finitely many primes. All associated primes surviving
in \(A_s\) are contained in \(\mathfrak p\), so every element
outside \(\mathfrak p\) is a nonzerodivisor on \(A_s\).
This proves the injection. In the reduced case, use the finitely
many minimal primes instead. The surviving minimal primes are
contained in \(\mathfrak p\), and their intersection in \(A_s\)
is zero, giving the same injection.

Every target-ring element has equal images in \(A_{\mathfrak p}\),
because the two local-ring maps at \(x\) agree. The single
injection makes their images equal already in \(A_s\),
simultaneously for all target-ring elements. Thus \(f\) and
\(g\) agree on this neighborhood. This verifies the actual germ
family. Necessity and the final assertion now follow from the
same reconstruction theorem.
\end{proof}

\begin{proposition}[Two boundaries for local-ring reconstruction]
\label{c6net:boundaries}
There are integral separated locally Noetherian schemes with
isomorphic networks for which one direction of the network
isomorphism is not induced by a scheme morphism. The other
direction can be a bijective flat monomorphism.
There is also an affine scheme with Noetherian underlying space
and a continuous network to \(\mathbb A^1\) not induced by a
morphism.
\end{proposition}
\begin{proof}
The first construction is the curve-localization example of
Temkin and Tyomkin, \S3.3.1 of \cite{C6TemkinTyomkin2017}.
Let \(k\) be infinite and algebraically closed, put
\(D=k[t]\) and \(K=k(t)\), and glue
\[
 U_a=\operatorname{Spec}D_{(t-a)},\qquad a\in k,
\]
along their common open generic point \(\operatorname{Spec}K\).
The resulting scheme \(Y\) is integral and locally Noetherian.
The localization maps define
\(g:Y\to\operatorname{Spec}D=\mathbb A_k^1\).
It is bijective, and is flat on each chart.
For \(a\ne b\) one has
\[
 D_{(t-a)}\otimes_DD_{(t-b)}=K,
\]
because every nonzero polynomial factors into linear factors,
and each such factor is invertible in at least one of the two
localizations. For equal indices the tensor product is
\(D_{(t-a)}\). These computations identify the diagonal of
\(g\) with an isomorphism on a covering of its target.
Thus \(g\) is a monomorphism, and in particular separated.
As \(\mathbb A_k^1\) is separated over \(k\), so is \(Y\).

The morphism \(g\) identifies all points, local rings and
generization maps, hence induces a network isomorphism. Its
inverse network is not continuous: the inverse image of the
open chart \(U_a\) would be \(\{\eta,a\}\), which is not
open in \(\mathbb A_k^1\). This proves the first assertion,
including the stated separation and flatness properties.

For the second construction set
\[
 N=\bigoplus_{a\in k}D/(t-a),\qquad B=D\oplus N,
 \qquad N^2=0,
\]
and take \(X=\operatorname{Spec}B\). Its underlying space is
that of \(\operatorname{Spec}D\), and is Noetherian. The
skyscraper calculation of Example~\ref{ex:network-skyscrapers}
gives \(N_{(t-a)}=k\) and \(N_{(0)}=0\).
Send every point of \(X\) to the origin of \(\mathbb A_k^1\).
At the closed point indexed by \(a\), send the target coordinate
to the element \(1\) in the nilpotent summand \(k\);
at the generic point send it to zero. A polynomial with nonzero
constant term maps to a unit, so these are local maps from the
local ring of the origin. They commute with generization,
because the nilpotent summand vanishes at the generic point.
The constant point map is continuous.

An inducing morphism would send the target coordinate to one
element \(b\in B\). Its generic image being zero forces its
\(D\)-component to be zero. Its \(N\)-component would then
have to have value one in every summand. This is impossible in
a direct sum, where each element has finite support. Thus this
continuous network has no inducing morphism.
\end{proof}

\begin{proposition}[Discrete valuation detection of a specialization]
\label{c6net:discrete-centres}
For a point \(\eta\) of an arbitrary scheme \(Y\), put
\(Z_\eta=\overline{\{\eta\}}_{\mathrm{red}}\).
Let \(D_Y(\eta)\) consist of \(\eta\) and those strict
specializations \(y\) for which a discrete valuation ring of
\(\kappa(\eta)\) dominates \(\mathcal O_{Z_\eta,y}\).
A strict specialization \(\eta\rightsquigarrow y\) occurs as
the image of comparable points under a network from a locally
Noetherian scheme if and only if \(y\in D_Y(\eta)\).
If every \(D_Y(\eta)\) is contained in finitely many affine
opens of \(Y\), every network to \(Y\) from a locally
Noetherian scheme is induced by a unique morphism.
\end{proposition}
\begin{proof}
Suppose \(x_0\rightsquigarrow x_1\) maps to
\(\eta\rightsquigarrow y\). Let
\(T=\overline{\{x_0\}}_{\mathrm{red}}\), and put
\[
 A=\mathcal O_{Z_\eta,y},\qquad B=\mathcal O_{T,x_1}.
\]
The ring \(B\) is a Noetherian local domain, not a field.
The local network maps induce a local injection \(A\hookrightarrow B\).
Indeed, composing the map at \(x_1\) with \(B\hookrightarrow
\kappa(x_0)\) agrees, by generization compatibility, with the
map through the residue field \(\kappa(\eta)\hookrightarrow
\kappa(x_0)\). Its kernel on \(\mathcal O_{Y,y}\) is exactly
the prime defining \(Z_\eta\), which proves the assertion.
The induced inclusion of fraction fields is
\(\kappa(\eta)\hookrightarrow\operatorname{Frac}B\).

There is a DVR \(V\) of \(\operatorname{Frac}B\) dominating
\(B\), by Stacks, Tag~00PH, Lemma~10.119.13 \cite{Stacks}.
Restrict its discrete valuation to \(\kappa(\eta)\).
This restriction is nontrivial: a nonzero element of
\(\mathfrak m_A\) has nonzero image in \(\mathfrak m_B\)
and consequently has positive value in \(V\).
Its value group is a nonzero subgroup of \(\mathbb Z\), so
its valuation ring is a DVR of \(\kappa(\eta)\).
It dominates \(A\), as the inclusion \(A\subseteq B\subseteq V\)
is local. This proves necessity.

Conversely, a DVR of \(\kappa(\eta)\) dominating \(A\)
gives the morphism
\[
 \operatorname{Spec}V\longrightarrow\operatorname{Spec}A
 \longrightarrow Z_\eta\longrightarrow Y
\]
whose generic and closed points map to \(\eta\) and \(y\).
Its source is Noetherian, so it realizes the required pair.

Finally choose a Noetherian open neighborhood in the source.
It has finitely many irreducible generic points \(x_j\), and
every point specializes from one of them. The necessity just
proved shows that its image lies in
\(\bigcup_jD_Y(\phi(x_j))\). The assumed finite affine
coverings give the local finite-affine-cover condition of
Theorem~\ref{thm:network-reconstruction}, which proves the last
assertion.
\end{proof}

\begin{corollary}[Networks with perfect target]
\label{c6net:perfect-targets}
Let \(Y\) be a perfect scheme of characteristic \(p>0\), and
let \(X\) be locally Noetherian. Every network \(X\to Y\)
comes from a unique morphism. On every nonempty connected
component \(C\) of \(X\), it has the form
\[
 C\longrightarrow\operatorname{Spec}\kappa(y)\longrightarrow Y
\]
for a unique point \(y\) and a unique ring homomorphism
\(\kappa(y)\to\Gamma(C,\mathcal O_C)\).
\end{corollary}
\begin{proof}
Every residue field of a perfect scheme is perfect. A perfect
field of characteristic \(p\) has no nontrivial discrete
valuation: the value of every nonzero element is divisible by
\(p^n\) for every \(n\), and thus must be zero.
Hence \(D_Y(\eta)=\{\eta\}\) for all \(\eta\), and
Proposition~\ref{c6net:discrete-centres} gives both reconstruction
and equality of image points on comparable source points.

On a Noetherian open in \(X\), each irreducible component
therefore has one image point. Intersecting components have
the same image. There are finitely many components, so the
point map is locally constant. A locally Noetherian space is
locally connected, and its connected components are open.
The image point is consequently constant on each \(C\).

Let that point be \(y\). Every element \(a\in\mathfrak m_y\)
has a \(p^n\)-th root still in \(\mathfrak m_y\), since the
local ring of a perfect scheme is perfect. Its image in a
source stalk \(\mathcal O_{X,x}\) belongs to
\(\mathfrak m_x^{p^n}\) for every \(n\), and is zero by
Krull intersection (Stacks, Tag~00IP, \cite{Stacks}). On an affine neighborhood of \(y\),
the pullbacks of all functions outside the prime of \(y\)
are units in every source stalk, hence globally on \(C\).
The resulting map from \(\mathcal O_{Y,y}\) to global
sections kills \(\mathfrak m_y\), giving the asserted
factorization. Its point and field homomorphism are unique.
\end{proof}

\begin{theorem}[The outgoing perfect scheme]
\label{c6net:outgoing-perfect}
Let \(X\) be locally Noetherian of characteristic \(p>0\).
For every nonempty connected component \(C\), set
\[
 R_C=\Gamma(C,\mathcal O_C),\qquad
 F_C=\varprojlim_{u\mapsto u^p}R_C.
\]
Projection to the first coordinate identifies \(F_C\) with
the perfect field \(\bigcap_{n\geq0}R_C^{p^n}\).
The universal morphism from \(X\) to a perfect scheme has target
\[
                     X_{\mathrm{per}}
          =\coprod_{C\in\pi_0(X)}\operatorname{Spec}F_C.
\]
In particular this receiving perfect scheme is locally Noetherian.
No quasi-compactness assumption on \(C\) or \(X\) is needed.
\end{theorem}
\begin{proof}
The Noetherian-ring perfect-core argument is due to Fontaine
and Jannsen, Lemma~6.0.1 of \cite{C6FontaineJannsen2021};
their following paragraph gives the outgoing universal perfect
scheme. The field criterion also follows from Tonini and
Zhang, Proposition~5.7 and the first assertion of
Theorem~6.23(2), over \(\mathbb F_p\)
\cite{C6ToniniZhang2019}. We give the combined local argument
explicitly, in particular to account for a component whose
global section ring need not be Noetherian.

Fix \(C\), write \(R=R_C\), and let
\(K=\bigcap_{n\geq0}R^{p^n}\).
Projection \(F_C\to R\) is injective. For a compatible
sequence \((a_j)\) with \(a_0=0\), fix a point \(x\).
All germs \(a_j\) are nilpotent in the Noetherian local ring
\(\mathcal O_{C,x}\). Its nilradical has a bounded
nilpotence exponent. As each fixed \(a_j\) is an arbitrarily
high Frobenius power of another such nilpotent germ, it is
zero. This holds at every point, hence every \(a_j\) is zero.
The image is visibly contained in \(K\).

To prove surjectivity onto \(K\), let \(a\in K\), and
choose global sections \(b_n\) with \(b_n^{p^n}=a\).
On a Noetherian affine open \(U\subset C\), choose \(N\)
such that the \(p^N\)-th power of its nilradical is zero.
For fixed \(j\) and \(n,m\geq j+N\), put
\[
 e=b_n^{p^{n-j-N}}-b_m^{p^{m-j-N}}\quad\hbox{on }U.
\]
Then \(e^{p^{j+N}}=a-a=0\), so \(e\) is nilpotent, and
\[
 b_n^{p^{n-j}}-b_m^{p^{m-j}}=e^{p^N}=0\quad\hbox{on }U.
\]
Thus the sections \(b_n^{p^{n-j}}\) eventually stabilize on
each Noetherian affine open. Their eventual values agree on
overlaps, by checking on Noetherian affine subopens of the
overlap and taking an index beyond both local bounds.
They therefore glue to a section \(a_j\) on all of \(C\),
with \(a_0=a\) and \(a_{j+1}^p=a_j\).
This gives the required compatible sequence without a global
nilpotence bound or a global stabilization index.

For \(a\in K\), any nonunit germ \(a_x\) has arbitrarily
deep Frobenius roots in \(\mathfrak m_x\). Hence
\(a_x\in\bigcap_n\mathfrak m_x^{p^n}=0\) by Krull
intersection. The zero-germ locus and the unit locus are
open and form a disjoint partition of \(C\). Connectedness
implies that \(a=0\), or that \(a\) is a global unit.
In the latter case each chosen root is a unit, so
\(a^{-1}\in K\). Thus \(K\) is a field. Frobenius on the
inverse limit is an isomorphism, with inverse the shift
\((a_0,a_1,\ldots)\mapsto(a_1,a_2,\ldots)\).
Consequently \(K\), identified with \(F_C\), is perfect.

The open connected components and the inclusions
\(F_C\hookrightarrow R_C\) define
\(q:X\to\coprod_C\operatorname{Spec}F_C\).
For any morphism \(f:X\to Y\) with perfect target,
Corollary~\ref{c6net:perfect-targets} gives on \(C\) a
unique point \(y\) and a field map
\(\kappa(y)\to R_C\). Since \(\kappa(y)\) is perfect,
this map has the unique compatible-root lift
\[
 \kappa(y)\longrightarrow F_C,\qquad
 a\longmapsto\bigl(f^\sharp(a),f^\sharp(a^{1/p}),
                       f^\sharp(a^{1/p^2}),\ldots\bigr).
\]
It defines a factorization through \(\operatorname{Spec}F_C\).
Any factorization has the same point \(y\), because \(C\)
is nonempty; injectivity \(F_C\hookrightarrow R_C\)
then gives uniqueness of its field map. Gluing over the open
components proves universality. Each component of the target
is the spectrum of a field, so the target is locally Noetherian.
\end{proof}

\section{Compatible germs of general sheaves and coherent modules}

\begin{theorem}[A local criterion for reconstructing a sheaf section]
\label{c6net:sheaf-reconstruction}
Let \(X\) be a locally Noetherian sober topological space, and let
\(\mathcal F\) be a sheaf of sets on \(X\).  Suppose that, for every
\(x\in X\), there is an open neighborhood \(W_x\) such that
\[
 \mathcal F_z\longrightarrow\mathcal F_x
 \quad\text{is injective whenever }
 z\in W_x\cap\overline{\{x\}}.
 \tag{H}\label{c6net:local-stalk-injectivity}
\]
The arrows here are the canonical maps from a special point to a
generization.  Then
\[
 \Gamma(X,\mathcal F)\longrightarrow
 \varprojlim_{\substack{x\in X\\\text{generizations}}}\mathcal F_x
\]
is bijective.  More precisely, for a compatible family
\((a_x)\) and a section \(s\in\mathcal F(U)\), the agreement locus
\[
             \{x\in U:s_x=a_x\}
\]
is open in \(U\).
\end{theorem}
\begin{proof}
We first work on a Noetherian open subspace.  We use the following
elementary openness criterion: a subset \(E\) of a Noetherian space
is open if its intersection with every irreducible closed subset
is either empty or contains a nonempty relatively open subset.
Indeed, let \(Z=\overline{X\setminus E}\), and write \(Z\) as a finite
union of its irreducible components.  The set \(X\setminus E\) is
dense in each component: remove the other components, and use
density in \(Z\).  If \(E\) met one component, the assumed criterion
would put a nonempty relatively open subset of that component in
\(E\), contrary to this density.  Thus \(E\cap Z=\varnothing\),
and \(E=X\setminus Z\) is open.  This is also the criterion of
the Stacks Project, Tag~0541.

Let \(E=\{x\in U:s_x=a_x\}\), where we may take \(U\) Noetherian.
An irreducible closed subset \(Y\subseteq U\) has a generic point
\(\eta\), by sobriety.  If \(\eta\notin E\), then \(E\cap Y\) is
empty: equality at a point of \(Y\) would give equality at its
generization \(\eta\).  If \(\eta\in E\), intersect \(Y\) with the
neighborhood in \eqref{c6net:local-stalk-injectivity} for \(\eta\).
For every point \(z\) in this intersection, \(s_z\) and \(a_z\)
have the same image in \(\mathcal F_\eta\), so injectivity gives
\(s_z=a_z\).  Thus \(E\cap Y\) contains a nonempty open subset of
\(Y\).  The criterion proves that \(E\) is open.

Each germ \(a_x\) has a local representative \(s\).  Its agreement
locus is an open neighborhood of \(x\), on which that representative
has all the prescribed germs.  These representatives agree on
overlaps, because sections of a sheaf are determined by their
germs, and therefore glue uniquely.  Finally cover a locally
Noetherian \(X\) by Noetherian opens.  The hypothesis and sobriety
restrict to those opens, and both the sections and the agreement
loci glue as just proved.
\end{proof}

The general sheaf proposition and its agreement-locus lemma occur
in Grothendieck's manuscript on networks of local rings; the
argument above includes the local-to-global passage and the
openness step explicitly.\footnote{A.~Grothendieck,
\emph{Réseaux d'anneaux locaux}, Montpellier cote~42, folio~3,
Proposition and Lemma~1; original manuscript image,
\url{https://grothendieck.umontpellier.fr/42.pdf}, scan~4.
For the topological criterion see the Stacks Project,
Lemma~5.16.5, Tag~0541,
\url{https://stacks.math.columbia.edu/tag/0541}.}

\begin{lemma}[A single denominator for a finite localization kernel]
\label{c6net:finite-kernel}
Let \(A\) be a ring, let \(M\) be an \(A\)-module, and let
\(\mathfrak p\in\operatorname{Spec}A\).  If
\[
                  K=\ker(M\longrightarrow M_{\mathfrak p})
\]
is finitely generated, there is \(f\notin\mathfrak p\) with
\(fK=0\) such that \(M_f\to M_{\mathfrak p}\) is injective.
For every \(\mathfrak q\supseteq\mathfrak p\) with
\(f\notin\mathfrak q\), the map
\(M_{\mathfrak q}\to M_{\mathfrak p}\) is injective as well.
In particular, these conclusions hold for finite modules over
Noetherian rings.
\end{lemma}
\begin{proof}
Choose generators \(m_1,\ldots,m_r\) of \(K\).  For each \(i\),
the equality \(m_i/1=0\) in \(M_{\mathfrak p}\) gives
\(s_i\notin\mathfrak p\) with \(s_im_i=0\).  Put
\(f=\prod_i s_i\), taking \(f=1\) if \(K=0\).
Then \(f\notin\mathfrak p\) and \(fK=0\).  If \(m/f^n\) maps to
zero in \(M_{\mathfrak p}\), its numerator belongs to \(K\);
hence it is already zero in \(M_f\).  Likewise, if
\(m/s\in M_{\mathfrak q}\) maps to zero, then
\(s\notin\mathfrak q\) implies \(s\notin\mathfrak p\), so
\(m\in K\).  Since \(f\) is a unit at \(\mathfrak q\), \(m/s=0\).
A submodule of a finite module over a Noetherian ring is finite,
which proves the last assertion.
\end{proof}

Grothendieck proves the ring case in Lemma~2 on folios~4--5 of
cote~42; the two module annotations on folio~4 indicate the module
extension.  The hypothesis in Lemma~\ref{c6net:finite-kernel}
isolates the finiteness actually used.  The Noetherian ring case
is also the Stacks Project, Tag~0BX1(2).\footnote{Montpellier
cote~42, scans~5--6,
\url{https://grothendieck.umontpellier.fr/42.pdf};
Stacks Project, Lemma~10.31.9(2),
\url{https://stacks.math.columbia.edu/tag/0BX1}.}

\begin{corollary}[Coherent sections from all stalks]
\label{c6net:coherent-sections}
Let \(X\) be a locally Noetherian scheme and let \(\mathcal G\)
be a coherent \(\mathcal O_X\)-module.  There is a canonical
isomorphism
\[
 \Gamma(X,\mathcal G)\xrightarrow{\ \sim\ }
 \varprojlim_{\substack{x\in X\\\text{generizations}}}\mathcal G_x.
\]
The same conclusion holds on every open subscheme of \(X\).
\end{corollary}
\begin{proof}
On a Noetherian affine neighborhood \(\operatorname{Spec}A\),
write \(\mathcal G=\widetilde M\) with \(M\) finite.
At \(\mathfrak p\), Lemma~\ref{c6net:finite-kernel} supplies
a distinguished open \(D(f)\) on which every specialization
\(\mathfrak q\supseteq\mathfrak p\) has an injective map
\(M_{\mathfrak q}\to M_{\mathfrak p}\).
Thus the underlying sheaf satisfies
\eqref{c6net:local-stalk-injectivity}, and
Theorem~\ref{c6net:sheaf-reconstruction} gives the required
bijection.  The canonical map is linear, so it is an isomorphism
of modules.  Every open subscheme remains locally Noetherian,
and the restricted module remains coherent.
\end{proof}

The affine assertion is a special case of Ferrand's stronger
result: an arbitrary module over an arbitrary ring is recovered
from all its prime localizations whenever finitely many of them
detect its elements.  For a finite module over a Noetherian ring,
its finitely many associated primes provide that detection.
The local-to-global coherent statement also appears in Held's
work.\footnote{D.~Ferrand, \emph{On the inverse limit of
localizations}, February~2004, Proposition~3, p.~3, and the final
paragraph of the introduction, p.~1,
\url{https://perso.imj-prg.fr/daniel-ferrand/wp-content/uploads/ferrand-pub/inv.lim.6.pdf}.
Ferrand identifies the original announcement as \emph{Sur les
modules qui sont limite projective de leurs localisés},
C.~R.~Acad.~Sci.~Paris, Sér.~A~262 (14 March 1966), 609--611.
R.~Held, \emph{An alternative model for coherent sheaves over
Noetherian schemes}, arXiv:2507.03139, Claim~3.1 and Lemma~4.1,
pp.~7--8, \url{https://arxiv.org/abs/2507.03139}.}

\begin{corollary}[Compatible sections of a separated scheme]
\label{c6net:separated-sections}
Let \(X\) be a locally Noetherian scheme, and let \(p:H\to X\)
be separated and locally of finite type.  Suppose that for each
\(x\in X\) a section
\[
                 s_x:\operatorname{Spec}\mathcal O_{X,x}\to H
\]
over \(X\) is given, compatibly with every generization.
There is a unique section \(s:X\to H\) inducing all the \(s_x\).
\end{corollary}
\begin{proof}
Let \(\mathcal F(U)=\operatorname{Hom}_X(U,H)\).
A morphism from a local spectrum to \(H\) extends to an open
neighborhood of its closed point, and two such extensions have
the same germ if their local-spectrum maps agree.  These are
precisely the existence and uniqueness assertions in
Stacks Tag~0BX6(2)(c) and (1)(c).
They apply because the source is locally Noetherian and the
target is locally of finite type over the arbitrary base \(X\).
Consequently
\[
 \mathcal F_x \xrightarrow{\ \sim\ }
 \operatorname{Hom}_X(\operatorname{Spec}\mathcal O_{X,x},H).
\]

We verify the injectivity hypothesis of
Theorem~\ref{c6net:sheaf-reconstruction}.
Choose an affine neighborhood \(\operatorname{Spec}A\) of \(x\),
with corresponding prime \(\mathfrak p\), and choose \(f\) by
Lemma~\ref{c6net:finite-kernel} for \(M=A\).
If \(z\in D(f)\cap\overline{\{x\}}\), then
\(\mathcal O_{X,z}\to\mathcal O_{X,x}\) is injective.
Suppose two germs in \(\mathcal F_z\) have the same image in
\(\mathcal F_x\).  Their maps on
\(\operatorname{Spec}\mathcal O_{X,z}\) have a closed equalizer,
since \(H\to X\) is separated.  Its defining ideal becomes zero
in \(\mathcal O_{X,x}\), so it is zero already.  The maps on the
local spectrum at \(z\) therefore agree, and the displayed
bijection makes the original germs equal.
Thus \(\mathcal F\) satisfies
\eqref{c6net:local-stalk-injectivity}.

The given local sections determine compatible germs in
\(\mathcal F\).  Theorem~\ref{c6net:sheaf-reconstruction} gives
a unique global \(X\)-morphism \(s:X\to H\); being an \(X\)-morphism
is exactly the section condition.
\end{proof}

The local-spectrum extension used here has no Noetherian
hypothesis on the base of the target morphism.\footnote{Stacks
Project, Lemma~29.43.4, Tag~0BX6, clauses (1)(c) and (2)(c),
including their proofs:
\url{https://stacks.math.columbia.edu/tag/0BX6}.
For the closed equalizer see the diagonal criterion for a separated
morphism, Tag~01KM,
\url{https://stacks.math.columbia.edu/tag/01KM}.}

\space
\section{Topological and sheaf-theoretic conventions}
\noindent\textbf{Methods.} Locally finite refinements, local sheaf identifications, and the refinement maps in \v{C}ech cohomology.

\begin{definition}[Paracompactness with the Hausdorff convention]
\label{c2agbasic02:paracompact}
A topological space \(X\) is called \emph{paracompact}
if it is Hausdorff and every open covering of \(X\) admits an open
refinement that is locally finite. Here a family is locally finite
when every point of \(X\) has a neighborhood meeting only finitely
many members of that family. A refinement is required to cover
\(X\), and each of its members is contained in a member of the
original covering.
\end{definition}

This is the convention of Dieudonn\'e, \S1, p.~66
\cite{C2AGBasic02Dieudonne}. His definition requires a separated
space and uses open coverings throughout; local finiteness is
stronger than merely requiring each point to belong to finitely
many members.

\begin{definition}[Locally constant sheaves of sets]
\label{known-ag-locally-constant-definition}
A sheaf of sets $\mathcal F$ on a topological space $X$ is locally
constant if each point has an open neighborhood $U$ for which
$\mathcal F|_U$ is isomorphic to a constant sheaf on $U$.
\end{definition}
See \cite[Definition 18.43.1, Tag 093Q]{Stacks}, applied to the site of
open subsets of $X$.

\begin{definition}[\v{C}ech cohomology over all open coverings]
\label{known-ag-cech-refinement-colimit}
Let $(X,\mathcal O_X)$ be a ringed space and let $\mathcal F$ be an
$\mathcal O_X$-module. For $p\geq0$, define
\[
 \check H^p(X,\mathcal F)
   =\varinjlim_{\mathcal U}\check H^p(\mathcal U,\mathcal F),
\]
where the transition maps are induced by refinement of open coverings.
The induced map on cohomology is independent of the choice of refinement
map. The colimit is filtered and may be taken over the set of coverings
whose members are distinct open subsets of $X$.
\end{definition}
See \cite[Section 20.15, Tag 09UY, definition of \v{C}ech cohomology]{Stacks}.

\begin{lemma}[Degree-zero \v{C}ech cohomology]
\label{known-ag-cech-degree-zero}
For a sheaf of abelian groups $\mathcal F$ on a topological space $X$,
restriction induces a natural isomorphism
\[
 \Gamma(X,\mathcal F)\xrightarrow{\ \sim\ }\check H^0(X,\mathcal F),
\]
with the target defined by refinement of open coverings. If $X$ is a
ringed space and $\mathcal F$ is an $\mathcal O_X$-module, this is an
isomorphism of $\Gamma(X,\mathcal O_X)$-modules.
\end{lemma}
See \cite[Lemma 20.9.2, Tag 01EG; Section 20.15, Tag 09UY]{Stacks}.

\subsection{Irreducibility and open coverings}

\begin{proposition}[Irreducibility and finite open coverings]
\label{c2agbasic02:irreducible-open-cover}
Let \(X\) be a topological space. Here irreducible
means nonempty and not expressible as the union of two proper closed
subsets.
\begin{enumerate}
\item The space \(X\) is irreducible if and only if it is nonempty
and every two nonempty open subsets of \(X\) meet.
\item Every nonempty open subset of an irreducible space is both
irreducible and dense in that space.
\item Suppose \(X=U_1\cup\cdots\cup U_n\), where \(n\geq1\)
and each \(U_i\) is a nonempty open subset. Then \(X\) is
irreducible if and only if every \(U_i\) is irreducible and
\(U_i\cap U_j\ne\varnothing\) for all \(i,j\).
\end{enumerate}
\end{proposition}

The open-set criterion and the finite-cover assertion are
Serre, FAC, II, \S1, no.~30, the paragraph before Proposition~2 and
Proposition~3, pp.~223--224 \cite{C2AGBasic02FAC}. Although that
section also discusses Noetherian spaces, Proposition~3 is stated
for an arbitrary topological space. We use the nonempty convention
of Stacks, Definition~5.8.1, Tag~004V
\cite{C2AGBasic02Stacks004V}; the irreducibility and density of a
nonempty open are also used explicitly in the proof of
Lemma~5.8.8, Tag~004U \cite{C2AGBasic02Stacks004U}.
Density follows directly from the open-set criterion, since every
nonempty open meets the given open subset.

\subsection{Constant sheaves on irreducible spaces}

\begin{proposition}[Constant sections and locally constant sheaves]
\label{known-ag-locally-constant-irreducible}
Let $X$ be a topological space and let $A$ be a set.
\begin{enumerate}
\item If $X$ is connected (in particular, nonempty), then the canonical map
$A \to \Gamma(X, \underline{A})$ is bijective.
\item If $X$ is irreducible, then every locally constant sheaf of sets
on $X$ is constant.
\end{enumerate}
\end{proposition}

\paragraph{Sources and the set-valued passage.}

This is a known result. Serre gives the abelian-group formulation in
\cite[II, section one, no.~$36$, Lemmas $1$ and $2$, p.~$229$]{C2AGBasic02FAC}.
The second assertion for sheaves of sets is covered directly by
\cite[Chapter $0$, sections $3.6.1$--$3.6.2$, p.~$33$; sets in section $3.7.1$]{C2AGBasic02EGAI};
there, a simple sheaf means a constant sheaf.

For the set-valued passage in the first assertion, a section of $\underline A$
is a locally constant map $f:X\to A$ \cite[Tag 006W]{Stacks}. Choose $x\in X$.
The fiber through $x$ is nonempty, open, and closed, so connectedness makes
it all of $X$. Hence every section is constant, and evaluation at $x$
recovers its unique value. If $A=\varnothing$, both section set and
coefficient set are empty, so the same bijectivity holds.

For the second assertion, apply the cited EGA theorem in the category of sets. If a
convention also admits the empty irreducible space, its only sheaf of sets
up to isomorphism has a singleton value on the sole open set, by the empty-cover
axiom, and is constant. The empty-open normalization required for arbitrary
presheaves is automatic for the sheaves in this statement.
\subsection{Operators and comparisons for \v{C}ech cohomology}
\label{known-ag-fac-condition-three}
The following statements are known results of Serre.  Throughout this
subsection, a cover is an open cover, cochains are ordinary ordered
\v{C}ech cochains, and all coefficient sheaves in the cohomological
statements are sheaves of abelian groups.  For a tuple
$s=(i_0,\ldots,i_p)$ put $U_s=U_{i_0}\cap\cdots\cap U_{i_p}$ and
\[
 \check C^p(\mathcal U,F)=\prod_{s\in I^{p+1}}F(U_s).
\]
The differential is the alternating sum of restrictions obtained by
omitting one index.  The notation $\check H^n(X,F)$ denotes the direct
limit over open covers, as in \cite[Chapter I, \S3, nos.~18, 20,
22, pp.~212--215]{C2AGBasic02FAC}; it is not used here to identify this
construction with a derived functor.
Rings have identity and modules are left modules, consistently with
\cite[Chapter I, \S1, no.~6, p.~203]{C2AGBasic02FAC}.

\begin{proposition}[Simplicial operators on cochains]
\label{known-ag-fac-simplicial-operators}
Let $\mathcal U=(U_i)_{i\in I}$ cover a topological space $X$, and set
$K_p(I)=\mathbb Z[I^{p+1}]$.  Suppose that a homomorphism
$h:K_p(I)\longrightarrow K_q(I)$ sends every tuple $s$ to a finite
integer linear combination of tuples whose vertices belong to $s$.
It induces an additive transpose
\[
 h^t:\check C^q(\mathcal U,F)\longrightarrow
       \check C^p(\mathcal U,F).
\]
More explicitly, if $h(s)=\sum_t n_{s,t}t$, then
$(h^ta)_s=\sum_t n_{s,t}a_t|_{U_s}$.  Transposition is additive in
$h$, reverses composition, and takes the identity to the identity.
The transpose of the alternating face boundary is the \v{C}ech
differential.
\end{proposition}

These statements are the construction and identities
in \cite[Chapter I, \S3, no.~19 and beginning of no.~20,
pp.~212--213]{C2AGBasic02FAC}.

\begin{proposition}[The refinement homotopy and its sign]
\label{known-ag-fac-refinement-homotopy}
Suppose that $\mathcal U=(U_i)_{i\in I}$ refines
$\mathcal V=(V_j)_{j\in J}$ and that $c,c':I\longrightarrow J$
both exhibit this refinement.  Write $\gamma_c,\gamma_{c'}$ for
the induced cochain maps from $\check C^\bullet(\mathcal V,F)$ to
$\check C^\bullet(\mathcal U,F)$.  For $p\geq0$ and a cochain
$a$ of degree $p+1$, set
\[
 (ha)_{i_0\ldots i_p}
 =\sum_{r=0}^p(-1)^r
 a_{c(i_0)\ldots c(i_r)c'(i_r)\ldots c'(i_p)}
       \big|_{U_{i_0}\cap\cdots\cap U_{i_p}}.
\]
The component from degree zero to degree minus one is zero.  With
these conventions,
\[
 dh+hd=\gamma_{c'}-\gamma_c.
\]
In particular the induced map on cohomology is independent of the
refinement function, although the cochain maps may differ.
\end{proposition}

This is
\cite[Chapter I, \S3, no.~21, Proposition~3 and its displayed
homotopy, p.~214]{C2AGBasic02FAC}, with the same ordering and sign.

\begin{proposition}[The double complex of two covers]
\label{known-ag-fac-two-coverings}
For open covers $\mathcal U=(U_i)_{i\in I}$ and
$\mathcal V=(V_j)_{j\in J}$ of $X$, put
\[
 A^{p,q}=\prod_{s\in I^{p+1},\ t\in J^{q+1}} F(U_s\cap V_t),
 \qquad p,q\geq0.
\]
The \v{C}ech coboundaries $d_1$ and $d_2$ in the separate indices
commute.  On bidegree $(p,q)$ the total differential is
$D=d_1+(-1)^p d_2$.  Horizontal cohomology in degree $p$ at fixed
$q$ is
\[
 H_h^p(A^{\bullet,q})
 \cong\prod_{t\in J^{q+1}}
       \check H^p(\mathcal U|_{V_t},F|_{V_t}).
\]
In horizontal degree zero, the induced vertical complex is
$\check C^\bullet(\mathcal V,F)$.  Interchanging the covers gives
the analogous vertical cohomology and
$\check C^\bullet(\mathcal U,F)$.
\end{proposition}

These are the construction and Proposition~2 of
\cite[Chapter I, \S4, no.~28, pp.~220--221]{C2AGBasic02FAC}.

\begin{proposition}[Additivity and global scalars]
\label{known-ag-fac-additivity}
Let $(X,\mathcal A)$ be a ringed space with a sheaf of unital rings $\mathcal A$, not necessarily commutative.  For every $n\geq0$, the assignment
$\mathcal F\longmapsto\check H^n(X,\mathcal F)$ is an additive
functor from sheaves of $\mathcal A$-modules to modules over
$\Gamma(X,\mathcal A)$.  It preserves finite direct sums.
The isomorphism
$\check H^0(X,\mathcal F)\cong\Gamma(X,\mathcal F)$ is natural
and $\Gamma(X,\mathcal A)$-linear.
\end{proposition}

See \cite[Chapter I, \S3, no.~22, Proposition~4, and no.~23,
pp.~215--216]{C2AGBasic02FAC}.  Only finite direct sums are asserted.

\begin{proposition}[Vanishing above cover dimension]
\label{known-ag-fac-cover-dimension}
Let $\mathcal U=(U_i)_{i\in I}$ be an open cover of $X$, and
let $n\geq0$.  Suppose that no $n+2$ pairwise distinct indices
have a nonempty common intersection.  Then, for every abelian
sheaf $F$,
\[
 \check H^q(\mathcal U,F)=0\qquad(q>n).
\]
\end{proposition}

This is \cite[Chapter I, \S3, no.~20, Proposition~2 and
Corollary, p.~214]{C2AGBasic02FAC}.  Here distinct members of an
indexed cover are counted by their indices.  If instead a cover
is recorded with repetitions and the dimension condition counts
distinct underlying open sets, the same conclusion uses removal
of repetitions and Serre's equivalence-of-covers identification
\cite[Chapter I, \S3, no.~22, p.~215]{C2AGBasic02FAC}.

\subsection{Small indexing and image cochains}

\begin{remark}[Small indexing and Serre's \v{C}ech-cohomology notation]
\label{c2agbasic08:cech-colimit-notation}
Let \(X\) be a topological space, let \(\tau(X)\) be its topology, and let
\(F\) be a sheaf of abelian groups on \(X\).  Consider the set
\[
 \operatorname{Cov}_0(X)
 =\left\{\mathcal U\subseteq\tau(X):
             \bigcup_{U\in\mathcal U}U=X\right\}.
\]
Declare two members equivalent when each refines the other.  The quotient
\(P(X)=\operatorname{Cov}_0(X)/{\sim}\), ordered from a coarser covering
to a finer covering, is a directed partially ordered set.  Every indexed
open covering is equivalent to the subfamily of \(\tau(X)\) consisting
of the open sets that occur in it.  Refinement maps on cohomology are
independent of the refinement function, and mutually refining coverings
give canonical inverse isomorphisms.  Thus, choosing representatives or
using those canonical identifications, the usual refinement colimit is
the small colimit
\[
 \check H^p(X,F)
   =\mathop{\operatorname{colim}}_{[\mathcal U]\in P(X)}
      \check H^p(\mathcal U,F),\qquad p\geq 0.
\]
This construction does not require a set of all arbitrarily
indexed coverings.  Serre denotes this colimit by \(H^p(X,F)\) in
\emph{Faisceaux alg\'ebriques coh\'erents}; here the accent of \(\check H\) distinguishes it from derived sheaf cohomology. \cite[I, \S3, no.~22 and footnote~2,
p.~215]{C2AGBasic02FAC} \cite[Tag 09UY]{Stacks}

Consequently, Serre's Proposition~4 in no.~53 says that, for an
irreducible algebraic curve \(V\) in FAC's classical sense and every
abelian sheaf \(F\) on its Zariski space,
\[
                 \check H^p(V,F)=0\qquad(p\geq 2).
\]
It is an assertion about the foregoing \v{C}ech theory; coherence of
\(F\) is not assumed. \cite[III, \S1, no.~53, Lemmas~3--4,
Proposition~4 and the following remark, pp.~245--246]{C2AGBasic02FAC}
Separately, if \(X\) is a Noetherian topological space of dimension one,
then its derived sheaf cohomology satisfies
\[
 H^p(X,F)=R^p\Gamma(X,F)=0\qquad(p\geq 2)
\]
for every abelian sheaf \(F\).  This is the dimension-one case of
Grothendieck's cohomological-dimension theorem, rather than a change in
the meaning of Serre's notation. \cite[Proposition~20.20.7,
Tag 02UZ]{Stacks}
\end{remark}

\begin{remark}[Serre's image-cochain sequence in degrees zero and one]
\label{c2agbasic08:cech-low-degree-exact-sequence}
Let \(X\) be a topological space and let
\[
                    0\longrightarrow F\longrightarrow G
                     \xrightarrow{\beta}H\longrightarrow 0
\]
be an exact sequence of sheaves of abelian groups on \(X\).  For an
open covering \(\mathcal U\), let
\[
\begin{gathered}
 C_0^\bullet(\mathcal U,H)
   =\operatorname{im}\bigl(
       \check C^\bullet(\mathcal U,G)
           \longrightarrow\check C^\bullet(\mathcal U,H)\bigr),\\
 H_0^q(X,H)
   =\mathop{\operatorname{colim}}_{\mathcal U}
        H^q\bigl(C_0^\bullet(\mathcal U,H)\bigr).
\end{gathered}
\]
The colimit is taken with respect to refinement.  The subscripted groups
depend on the given epimorphism \(\beta\); they are not defined here as
another notation for \(\check H^q(X,H)\).  The inclusion of image
cochains induces a bijection
\(H_0^0(X,H)\longrightarrow\check H^0(X,H)\) and an injection
\(H_0^1(X,H)\longrightarrow\check H^1(X,H)\).
Consequently the sequence
\[
\begin{gathered}
 0\longrightarrow\Gamma(X,F)\longrightarrow\Gamma(X,G)
   \longrightarrow\Gamma(X,H)\\
 \longrightarrow\check H^1(X,F)\longrightarrow\check H^1(X,G)
   \longrightarrow\check H^1(X,H)
\end{gathered}
\]
is exact.  There is no terminal surjectivity assertion in this display.
These statements hold for an arbitrary topological space. \cite[I, \S3,
no.~24, Propositions~5--6 and Corollaries~1--2,
pp.~216--217]{C2AGBasic02FAC}

In degree zero both \v{C}ech and derived cohomology are
\(\Gamma(X,-)\), and the canonical comparison
\(\check H^1(X,F)\longrightarrow H^1(X,F)\) is an isomorphism.
In particular, the vanishing of the derived group \(H^1(X,F)\)
suffices for the surjectivity of
\(\Gamma(X,G)\longrightarrow\Gamma(X,H)\).
The local lifting used here is the sheaf notion of surjectivity, which
does not assert surjectivity on every open set. \cite[I, \S3, no.~22,
Proposition~4, and no.~24, Lemma~1 and Corollary~2,
pp.~215--217]{C2AGBasic02FAC} \cite[Tags 007U and 09V1]{Stacks}

Now suppose that \(X\) is an algebraic variety in FAC's classical sense,
over an algebraically closed field, with its Zariski topology, and that
the kernel \(F\) is an algebraic coherent sheaf.  No coherence or
module-structure hypothesis on \(G\) or \(H\) is required for the
following assertion about the exact sequence of underlying abelian
sheaves.  For every covering \(\mathcal U\) by affine open subsets,
\[
             C_0^\bullet(\mathcal U,H)
                    =\check C^\bullet(\mathcal U,H).
\]
Here ``every'' includes an infinitely indexed affine covering: each
finite intersection occurring in its \v{C}ech complex is affine, and the map
\(\Gamma(W,G)\longrightarrow\Gamma(W,H)\) is surjective on each such
intersection \(W\).  Taking products gives the displayed equality in
each degree.  This is the termwise argument in FAC; the printed
Theorem~5 itself is stated for finite affine coverings. \cite[II, \S1,
no.~34, pp.~226--227; II, \S3, no.~42, Proposition~1, p.~234; no.~46, Corollary~2,
p.~239; no.~47, Theorem~5, pp.~239--240]{C2AGBasic02FAC}

Affine coverings are cofinal among all open coverings.  Thus for every
\(q\geq 0\) the map
\(H_0^q(X,H)\longrightarrow\check H^q(X,H)\) is an isomorphism, and
the associated sequence in \v{C}ech cohomology is long exact:
\[
\cdots\longrightarrow\check H^q(X,G)
 \longrightarrow\check H^q(X,H)
 \longrightarrow\check H^{q+1}(X,F)
 \longrightarrow\check H^{q+1}(X,G)\longrightarrow\cdots.
\]
It begins with the degree-zero terms displayed above. \cite[II, \S3,
no.~42, Theorem~1 and its corollary, p.~234; no.~47,
Corollaries~1--2, p.~240]{C2AGBasic02FAC}
\end{remark}
\space
\setcounter{chapter}{2}
\chapter{Local isomorphisms and fiber dimensions}
\label{ch:morphisms-and-fibers}
\emph{Methods: generic sheets, closed diagonals, Noetherian topology and
upper semicontinuity of fibre dimension.}

A local isomorphism identifies a neighborhood of each source point with
an open subscheme of the target. Its fibers are discrete. The first
criterion below uses the Noetherian topology of the target, with no
Noetherian hypothesis on its rings. The second assertion is a direct
consequence of Grothendieck--Dieudonn\'e's dimension theorems
\citep[Lemma~13.1.1, pp.~188--189; Theorem~13.1.3, p.~189]{EGAIVthree}.
The Montpellier formulation is in cote~58, scan~23 (archive footer~22).

\begin{proposition}[Quasi-compactness from generic fibers]
\label{prop:local-isomorphism-qc}
Let $f:P\to T$ be a separated local isomorphism of schemes whose target
has locally Noetherian underlying space. The following are equivalent:
$f$ is quasi-compact; every fiber over the generic point of an irreducible
component of $T$ is finite; every fiber of $f$ is finite.
If $\eta$ is the generic point of a target component containing $t$, then
$\#f^{-1}(t)\leq\#f^{-1}(\eta)$.
\end{proposition}
\begin{proof}
A quasi-compact discrete fiber is finite. Thus the first assertion implies
the third, which implies the second. Quasi-compactness can be checked over
affine opens of $T$ (Stacks Tag~01K4). Such an open is quasi-compact and
locally Noetherian, hence Noetherian as a space (Tag~04ZB). We may therefore
suppose that $T$ is Noetherian and has finitely many generic points
$\eta_1,\ldots,\eta_m$.

The local charts make $P$ locally Noetherian as a space. In a chart the
generic points of its components map to generic points of target
components. Conversely a point over an $\eta_i$ is generic in a chart and
therefore in $P$: an open neighborhood contains all generalizations of
its points. The generic points of $P$ are consequently exactly the points
of the finite union $\bigcup_i f^{-1}(\eta_i)$. Thus $P$ has finitely many
irreducible components.

Fix one such component $C$ with generic point $\xi$ over $\eta_i$, and
write $T_i=\overline{\{\eta_i\}}$. If $p,q\in C$ map to the same point
$t$, choose inverse chart sections $s_p,s_q$ over opens containing $t$.
Their common domain contains $\eta_i$, and both sections take it to
$\xi$, since each chart meeting $C$ contains its generic point. Their
equalizer is closed by separatedness of $f$. It contains $\eta_i$ and
therefore its closure in that common domain, including $t$. Hence $p=q$.
In a chart meeting $C$, the image of $C$ is exactly the intersection of
the chart image with $T_i$. This proves that $C\to T_i$ is a homeomorphism
onto an open subset. Every open subset of a Noetherian space is
quasi-compact (Tag~04ZA). Each $C$ is therefore quasi-compact, and their
finite union $P$ is quasi-compact. This proves the equivalences.

A point over $t\in T_i$ has a lift of $\eta_i$ in any of its charts.
Two charts through the same point agree near that point, so these lifts
coincide. If two points over $t$ give the same lift, the closed-equalizer
argument just used makes them equal. This injects the fiber at $t$ into
the fiber at $\eta_i$ and proves the inequality.
\end{proof}

\paragraph{The two hypotheses have separate roles.}
Over an infinite field, glue one extra affine line to an initial affine
line for each distinct closed point $a_n$, along the complement of $a_n$.
The resulting local isomorphism has one generic lift and at most two
points in every fiber. The cover by the initial line and all extra lines
has no finite subcover, since each extra line contributes its own second
origin. It is not separated. This disproves the criterion with
separatedness deleted.
For $R=k[x_1,x_2,\ldots]$, the open immersion
$\bigcup_nD(x_n)\hookrightarrow\operatorname{Spec}R$ is separated and has
at most one point in every fiber, but is not quasi-compact. Given finitely
many indices, the prime generated by their variables belongs to none of
those distinguished opens and does belong to an omitted one. This tests
the Noetherian-topology hypothesis.

\begin{proposition}[The generic lower bound for fiber components]
\label{prop:fibre-component-dimension}
Let $f:X\to Y$ be of finite type, with $Y$ integral and locally Noetherian.
Suppose that every irreducible component of $X$ dominates $Y$ and every
component of the generic fiber has dimension at least $d$.
Then every irreducible component of every nonempty fiber has dimension
at least $d$. Neither properness nor unibranchness is required.
\end{proposition}

\begin{proof}
Put $\delta(x)=\dim_x X_{f(x)}$, where dimension at a point means the
minimum of dimensions of its open neighborhoods. It is upper
semicontinuous by EGA~IV, Theorem~13.1.3 (Stacks Tag~02FZ), so
$\{\delta\geq d\}$ is closed in $X$.
The generic point $\xi$ of each source component lies over the generic
point of $Y$ by dominance and is generic in a component of the generic
fiber. A strictly larger irreducible subset of that fiber would have a
closure strictly containing the chosen component of $X$. Thus
$\delta(\xi)\geq d$, and the closed locus contains every source component.
It is all of $X$. At the generic point $z$ of any fiber component $Z$,
$\delta(z)=\dim Z$, which proves the assertion. This equality is dimension
at a point, not just local-ring dimension: over a field the formula is
$\dim_z Z=\dim\mathcal O_{Z,z}+\operatorname{trdeg}\kappa(z)$
(Stacks Tag~02FX).

There is also a componentwise proof using precisely EGA~IV,
Lemma~13.1.1. Over an affine target open, $X$ is Noetherian with finitely
many irreducible components. Give each its reduced structure and apply
that lemma to its dominant map to $Y$. Every component of a total fiber
is a component of one of this finite collection of component fibers,
which gives the same bound.
\end{proof}

\paragraph{Boundary examples.}
The proper map $\mathbb P^1_Y\amalg\operatorname{Spec}k\to Y=\mathbb A^1_k$,
with the second component over zero, has a zero-dimensional special-fiber
component despite a one-dimensional generic fiber; it violates dominance.
For $\mathbb P^1_Y\amalg Y\to Y$, every source component dominates, but
one-dimensional total generic-fiber dimension does not bound its
zero-dimensional component. The hypothesis must be componentwise.
\space
\section{Geometric conventions and conormal sequences}
\label{sec:known-geometric-conventions}
\emph{Methods: clopen spectra, flat Cartier quotients, relative Proj,
split conormal sequences, idempotent decompositions of Hopf algebras,
Grothendieck's immersion criterion at a section point, and
infinitesimal lifting obstructions.}

\begin{proposition}[Profinite affine spectra]
\label{c2knowngeom:profinite-spectrum}
For a ring \(R\), the following eight conditions on
\(X=\operatorname{Spec}R\) are equivalent:
\begin{enumerate}
\item \(X\) is a profinite topological space;
\item \(X\) is Hausdorff;
\item every connected component of \(X\) is a singleton;
\item every quasi-compact open subset of \(X\) is closed;
\item no two distinct prime ideals of \(R\) contain one another;
\item every prime ideal of \(R\) is maximal;
\item every prime ideal of \(R\) is minimal;
\item each principal open \(D(f)\), for \(f\in R\), is closed.
\end{enumerate}
\end{proposition}

\sourcecredit{See \citep[Lemma~10.26.5, Tag~04MG]{Stacks}.
Clopen principal opens separate distinct primes, while a
specialization gives a connected two-point subspace.  The
quasi-compactness of an affine spectrum then supplies the
profinite characterization.  No reducedness or Noetherian
assumption is imposed.}

\begin{definition}[Projective bundles and twists]
\label{known-stacks-01OB}
For a scheme \(S\) and a quasi-coherent \(\mathcal O_S\)-module
\(\mathcal E\), the associated projective bundle is
\[
 \pi:\mathbf P(\mathcal E)
 =\underline{\operatorname{Proj}}_S
       \bigl(\operatorname{Sym}_{\mathcal O_S}(\mathcal E)\bigr)
 \longrightarrow S.
\]
For each integer \(n\), the invertible sheaf
\(\mathcal O_{\mathbf P(\mathcal E)}(n)\) is the \(n\)th twist
of the structure sheaf. This convention allows arbitrary
quasi-coherent \(\mathcal E\).
\cite[Definition~27.21.1, Tag~01OB]{Stacks}
\end{definition}

\begin{definition}[A relative effective Cartier divisor]
\label{c2knowngeom:relative-cartier}
For a morphism \(f:X\to S\), a closed subscheme \(D\subset X\)
is a relative effective Cartier divisor if it is an effective
Cartier divisor on \(X\) and \(D\to S\) is flat.
\end{definition}

This is the convention of
\citep[Definition~31.19.2, Tag~062T]{Stacks}; it does not require
\(X\to S\) to be flat.

\begin{lemma}[Base change of a relative effective Cartier divisor]
\label{c2knowngeom:cartier-base-change}
Let \(X\to S\) be any morphism of schemes.  Suppose that
\(D\subset X\) is an effective Cartier divisor and is flat over
\(S\).  For every \(S'\to S\), the closed subscheme
\[
 D\times_S S'\ \subset\ X\times_S S'
\]
is an effective Cartier divisor.
\end{lemma}

\sourcecredit{See \citep[Lemma~31.19.1, Tag~056Q]{Stacks}.
Locally, the quotient by a nonzerodivisor is flat over the
base.  Its defining short exact sequence stays exact after
arbitrary base change, so the pulled-back equation remains a
nonzerodivisor.}

\subsection{Conormal sequences and regular immersions}
\label{c2knowngeom:conormal-permanence}

For an immersion \(Z\to X\), write \(\mathcal C_{Z/X}\)
for its conormal sheaf.  The regular, Koszul-regular,
\(H_1\)-regular, and quasi-regular conditions refer to the
corresponding local conditions on the defining ideal, as in
\citep[Definition~31.22.1]{Stacks}.

\begin{lemma}[Cancellation with a split conormal sequence]
\label{c2knowngeom:immersion-cancellation}
Let \(i:Z\to Y\) and \(j:Y\to X\) be immersions.
Suppose that \(j\) is locally of finite presentation and that
the canonical conormal sequence
\[
 0\longrightarrow i^*\mathcal C_{Y/X}
 \longrightarrow\mathcal C_{Z/X}
 \longrightarrow\mathcal C_{Z/Y}
 \longrightarrow0
\]
is exact and locally split on \(Z\).
\begin{enumerate}
\item If \(ji\) is quasi-regular, then \(i\) is quasi-regular.
\item If \(ji\) is \(H_1\)-regular, then \(i\) is \(H_1\)-regular.
\item If both \(j\) and \(ji\) are Koszul-regular, then \(i\)
is Koszul-regular.
\end{enumerate}
\end{lemma}

\sourcecredit{See \citep[Lemma~31.22.8, Tag~068Z]{Stacks}.
The splitting allows local generators of the outer defining
ideal to be extended to generators for the composite.
Truncating the resulting sequence gives the three conclusions.
Finite presentation of \(j\) supplies the required finite
generation of its ideal.}

\begin{lemma}[Three local criteria in the Noetherian case]
\label{c2knowngeom:noetherian-immersion-criteria}
Let \(Z\xrightarrow{i}Y\xrightarrow{j}X\) be immersions,
with \(X\) locally Noetherian.  Fix \(z\in Z\), and put
\(y=i(z)\).  The following conditions are equivalent:
\begin{enumerate}
\item \(i\) is regular near \(z\), and \(j\) is regular near \(y\);
\item \(i\) and \(ji\) are regular near \(z\);
\item \(ji\) is regular near \(z\), and
\[
 0\longrightarrow i^*\mathcal C_{Y/X}
 \longrightarrow\mathcal C_{Z/X}
 \longrightarrow\mathcal C_{Z/Y}
 \longrightarrow0
\]
is split exact on a neighborhood of \(z\).
\end{enumerate}
\end{lemma}

\sourcecredit{This is \citep[Lemma~31.22.9, Tag~0690]{Stacks}.
At the relevant Noetherian local rings, a splitting permits
compatible minimal generating sets.  Regularity of the
combined sequence passes to its initial segment and to the
remaining sequence in the quotient.}

\subsection{Reduction and quasi-affine modules}

\begin{lemma}[Functorial reduction]
\label{known-ag-reduction-functorial}
For a scheme $X$, let $i_X:X_{\mathrm{red}}\hookrightarrow X$ be the
closed subscheme defined by its nilradical sheaf. Every morphism of schemes
$f:X\to Y$ has a unique morphism
$f_{\mathrm{red}}:X_{\mathrm{red}}\to Y_{\mathrm{red}}$ such that
\[
 i_Y\circ f_{\mathrm{red}}=f\circ i_X.
\]
This assignment preserves identities and composition.
\end{lemma}
See \cite[Tags 0356 and 01HP]{Stacks}.

\begin{proposition}[Morphisms and passage to reductions]
\label{c2agbasic02:reduced-morphism-properties}
Let \(f:X\to Y\) be a morphism of schemes, and let
\(f_{\mathrm{red}}:X_{\mathrm{red}}\to Y_{\mathrm{red}}\) be its
induced morphism of reductions.
\begin{enumerate}
\item The morphism \(f\) is surjective if and only if
\(f_{\mathrm{red}}\) is surjective. It is universally injective
\(\textup{(radicial)}\) if and only if \(f_{\mathrm{red}}\) is
universally injective.
\item If \(f\) is an immersion, a closed immersion, or an open immersion,
then \(f_{\mathrm{red}}\) has the same property.
\item Suppose that each point of \(X\) has an open neighborhood on
which the restriction of \(f\) is an immersion into \(Y\). Then the
same assertion holds for \(f_{\mathrm{red}}\).
\item If \(f\) is a local isomorphism, meaning that every point of
\(X\) has an open neighborhood whose restriction maps by an open
immersion into \(Y\), then \(f_{\mathrm{red}}\) is a local isomorphism.
\end{enumerate}
\end{proposition}

These assertions are EGA~I, Proposition~5.1.6, p.~129;
the local terminology is defined in 4.5.1--4.5.2, pp.~126--127
\cite{C2AGBasic02EGAI}. Reduction leaves the underlying spaces and
residue fields unchanged, while the relevant stalk homomorphisms
pass to quotients by their nilradicals. For the equivalence of
``radicial'' and ``universally injective'', see also
Stacks, Lemma~29.10.2, Tag~01S4 \cite{C2AGBasic02Stacks01S4}.

\begin{lemma}[Modules on a quasi-compact open of an affine scheme]
\label{known-ag-quasi-affine-modules}
Let $U\subset\operatorname{Spec}A$ be a quasi-compact open subset,
let $\mathcal F$ be an $\mathcal O_U$-module, and put
$M=\Gamma(U,\mathcal F)$. The following conditions are equivalent:
\begin{enumerate}
\item $\mathcal F$ is quasi-coherent;
\item there is a finite cover $U=\bigcup_iD(f_i)$ such that, on every
  $D(f_i)$, the restriction of $\mathcal F$ is associated to an
  $A_{f_i}$-module;
\item $\mathcal F\simeq\widetilde N|_U$ for some $A$-module $N$;
\item for every $f\in A$ with $D(f)\subset U$, the canonical map
  $M_f\to\Gamma(D(f),\mathcal F)$ is an isomorphism.
\end{enumerate}
Under these conditions the canonical map
$\widetilde M|_U\to\mathcal F$ is an isomorphism.
\end{lemma}
See \cite[Tags 0EHM, 01I7 and 01I9]{Stacks}.

\subsection{Diagonals and pointwise universal openness}

The following statements apply to schemes without a separatedness assumption. For a scheme $X$, $|X|$ denotes its underlying space. Fiber-product identifications are canonical.

\begin{proposition}[Five diagonal and graph identities]
\label{known-ag-ega-diagonal-identities}
All products in this statement are over a fixed scheme $S$.
For $S$-morphisms $f:T\to X$ and $g:T\to Y$,
\[
 (f,g)=(f\times_Sg)\circ\Delta_{T/S}.
\]
Under the permutation of factors identifying
$(X\times_SY)\times_S(X\times_SY)$ with
$(X\times_SX)\times_S(Y\times_SY)$, the diagonal of $X\times_SY$
is identified with $\Delta_{X/S}\times_S\Delta_{Y/S}$.
For every change of base $S'\to S$, the pullback of $\Delta_{X/S}$
is $\Delta_{X_{S'}/S'}$.
For an $S$-morphism $u:X\to Y$, its graph morphism is
$\Gamma_u=(1_X,u):X\to X\times_SY$, and its pullback is
$\Gamma_{u_{S'}}$.  Finally,
\[
 (u\times_Su)\circ\Delta_{X/S}=\Delta_{Y/S}\circ u.
\]
See \cite[5.3.1.2, 5.3.2, 5.3.4, 5.3.12 and 5.3.15,
pp.~132--134]{C2AGBasic02EGAI}, respectively.
\end{proposition}

\begin{definition}[Openness and universal openness along a subset]
\label{known-ag-ega-open-along-definition}
Let $f:X\to S$ be a morphism of schemes and $E\subset |X|$.
For $S'\to S$, write $E_{S'}\subset |X_{S'}|$ for the inverse
image of $E$.  The morphism $f$ is \emph{open along $E$} if,
for every $x\in E$ and every open neighborhood $U\subset X$ of
$x$, the set $f(U)$ is a neighborhood of $f(x)$.
It is \emph{universally open along $E$} if, for every morphism
$S'\to S$, the base change $X_{S'}\to S'$ is open along
$E_{S'}$.  Equivalently, one says that $f$ is (universally) open
at every point of $E$.
These are the pointwise definitions of
\cite[14.1.1, p.~200, and 14.3.3, p.~204]{EGAIVthree}
applied to all points of $E$.
\end{definition}

\begin{proposition}[Base change and images for pointwise universal openness]
\label{known-ag-ega-open-along-properties}
Let $f:X\to S$ be a morphism of schemes and $E\subset |X|$.
\begin{enumerate}
\item Universal openness along $E$ is preserved by arbitrary base
change, with the inverse image of $E$ as the new subset.
\item The morphism $f$ is universally open if and only if it is
universally open along $|X|$.
\item If $g:Z\to X$ is an $S$-morphism and $Z\to S$ is
universally open, then $f$ is universally open along the image
of the map $|g|:|Z|\to|X|$.
\end{enumerate}
See \cite[14.3.3, p.~204, and 14.3.4(i)--(ii), p.~205;
also 14.1.2(iii), pp.~200--201]{EGAIVthree}.
\end{proposition}

\begin{proposition}[Extension across fiberwise closure]
\label{known-ag-ega-open-fibre-closure}
Let $f:X\to S$ be a morphism of schemes and let
$E\subset Z\subset |X|$.  Suppose $f$ is universally open
along $E$.  If, for every algebraically closed field $k$ and
every morphism $\operatorname{Spec}(k)\to S$, the inverse
image $E_k$ is dense in $Z_k$, then $f$ is universally open
along $Z$.
In fact it suffices that, for every $s\in S$,
\[
 Z_s\subset\overline{E_s}^{\,|X_s|}.
\]
Thus the ordinary fiberwise closure condition is sufficient
without a geometric pointwise density test.  The cited source
is the fiberwise closedness of the universal-openness locus in
\cite[14.1.4, p.~201, and 14.3.3.1(ii), pp.~204--205]
{EGAIVthree}.  Geometric density implies the displayed
ordinary-fiber condition under the continuous surjective
projection from a geometric fiber.
\end{proposition}

\begin{proposition}[Flatness from geometric reducedness and universal openness]
\label{known-ag-ega-open-reduced-flat}
Let $f:X\to S$ be locally of finite type, with $S$ locally
noetherian.  Let $x\in X$ and $s=f(x)$.  Suppose that
\begin{enumerate}
\item $\mathcal O_{S,s}$ is reduced;
\item $X_s$ is geometrically reduced at $x$;
\item $f$ is universally open at the generic points of every
irreducible component of $X_s$ containing $x$.
\end{enumerate}
Then $f$ is flat at $x$.
More generally, let $\mathcal F$ be a coherent
$\mathcal O_X$-module with $\operatorname{Supp}(\mathcal F)=X$.
Keep the same base reducedness and universal-openness
hypotheses, and suppose that
$\mathcal F_s=\mathcal F\otimes_{\mathcal O_S}\kappa(s)$
is geometrically reduced at $x$ in the sense of EGA.
Then $\mathcal F$ is flat over $S$ at $x$.
The assertions are \cite[15.2.3 and 15.2.2,
pp.~226--227]{EGAIVthree}.

Here the module terminology is that of
\cite[3.2.2, p.~40, and 4.6.22, p.~74]{c2ag05EGAIVtwo}.
A finite module over a noetherian ring is reduced when it has
no embedded associated primes and its localization at each
associated prime has length one.  Reducedness at a point
means this condition for the stalk module.
A coherent sheaf on a locally noetherian $k$-scheme is
geometrically reduced at $x$ if, after every finite purely
inseparable extension $k'/k$, it is reduced at every point
over $x$.
\end{proposition}

\subsection{Section points and differential smoothness}

\begin{proposition}[A finite nonflat group scheme]
\label{c3aux:finite-group-control}
Let \(k\) be any field, let \(D=k[\epsilon]/(\epsilon^2)\), and put
\[
 B=D[e]/(e^2-e,\epsilon e),\qquad
 S=\operatorname{Spec}D,\qquad G=\operatorname{Spec}B.
\]
Then the following assertions hold.
\begin{enumerate}
\item The maps fixing \(D\) and given by
\[
 \Delta(e)=e\otimes1+1\otimes e-2e\otimes e,
 \qquad c(e)=0,\qquad \sigma(e)=e
\]
make \(G\) a commutative finite \(S\)-group scheme of finite presentation.
\item The unit section is open and closed and is a regular immersion of
codimension zero. The structural morphism is smooth at the unit point,
but is nonflat and nonsmooth at the other point over the same point of \(S\).
\item One has \(\Omega^1_{B/D}=0\). If
\(I=\ker(B\otimes_D B\xrightarrow{\mu}B)\), then \(I^2=I\) and
\[
 \operatorname{gr}_I(B\otimes_D B)\cong B
 \quad\text{concentrated in degree zero}.
\]
\item In the terminology of EGA, \(G\to S\) is differentially smooth,
although it is not smooth.
\end{enumerate}
\end{proposition}

This is the example of Grothendieck, with the collaboration of Dieudonn\'e,
in \cite[IV\(_4\), Remark~17.12.8, p.~89]{EGAIVfour}, written in
a quotient presentation. In that source's notation, \(E=D\oplus k\) is the
product ring, \(e''=e\), and \(e'=1-e\); its two coproduct formulas are
exactly the formulas below.

\paragraph{Proof outline.}
We decompose the algebra into its two components. The idempotent
formula then verifies the group law, while the component maps locate
the failure of flatness and identify the diagonal ideal.

\begin{proof}
Evaluation on the two idempotent components gives the \(D\)-algebra
isomorphism
\[
 B\xrightarrow{\sim}D\times k,
 \qquad d+ae\longmapsto(d,\overline d+a)
 \quad(d\in D,\ a\in k).
\]
Its inverse sends \((d,b)\) to \(d+(b-\overline d)e\).
Thus \(B\) is finite as a \(D\)-module; its displayed presentation is finite.

For commuting idempotents, put \(Q(x,y)=x+y-2xy\). Then \(Q(x,y)\) is
idempotent: it is the sum of the orthogonal idempotents
\(x(1-y)\) and \((1-x)y\). If \(\epsilon x=\epsilon y=0\), then
\(\epsilon Q(x,y)=0\), so \(\Delta\) respects both defining relations.
Coassociativity follows from the polynomial identity
\[
 Q(Q(x,y),z)
 =x+y+z-2xy-2xz-2yz+4xyz
 =Q(x,Q(y,z)).
\]
The equalities \(Q(0,x)=Q(x,0)=x\) give the counit identities, and
\(Q(e,e)=2e-2e^2=0\) gives both antipode identities. Symmetry of \(Q\)
gives commutativity of the group. These calculations are valid in every
characteristic.

Under \(B\cong D\times k\), the counit is projection onto \(D\).
Its section identifies \(S\) with an open and closed component of \(G\).
Near its image the section is an isomorphism, so it is defined by the
empty regular sequence and has codimension zero. The structural morphism
is the identity on this component and is therefore smooth there.
At the other point its local ring map is \(D\to k\). Tensoring the injection
\((\epsilon)\hookrightarrow D\) with \(k\) gives
\[
 (\epsilon)\otimes_D k\cong k
 \xrightarrow{\,0\,}D\otimes_D k\cong k.
\]
This map is not injective. Hence \(D\to k\) is not flat and cannot be smooth.
Both points lie over the unique point of \(S\).

The module of relative differentials is generated by \(de\) with relations
\((2e-1)de=0\) and \(\epsilon\,de=0\). Since
\[
 (2e-1)^2=1,
\]
it is zero. For the diagonal calculation, put
\(e_1=e\otimes1\), \(e_2=1\otimes e\), and
\(q=e_1+e_2-2e_1e_2\). The four idempotent components give
\[
 B\otimes_D B\cong D\times k\times k\times k,
 \qquad \mu(d,a,b,c)=(d,c).
\]
Therefore \(I\) is the sum of the two off-diagonal factors. More explicitly,
\[
 I=(e_1-e_2)=(q),\qquad
 (e_1-e_2)^2=q,\qquad q(e_1-e_2)=e_1-e_2,\qquad q^2=q.
\]
Thus \(I^n=I\) for every \(n\geq1\), proving the associated-graded assertion.
The diagonal is itself open and closed.

Finally, the group scheme is locally of finite presentation and is smooth
at every point of its unit section. The group-scheme criterion in
\cite[IV\(_4\), Example~17.12.7, pp.~88--89]{EGAIVfour}
therefore gives differential smoothness in EGA's terminology. This is
also the conclusion explicitly stated for this example in Remark~17.12.8.
\end{proof}

The special fiber is \(\operatorname{Spec}(k\times k)\), hence is smooth
even in characteristic two. Its nonidentity point does not lift to an
\(S\)-section: a lift would send \(e\) to \(1+a\epsilon\), whose product with
\(\epsilon\) is \(\epsilon\neq0\). Thus translation by that fiber point
cannot transport smoothness from the unit to the other point of the
total space. The example disproves an implication from quasi-regularity
of a chosen section to smoothness at every point of the same fiber;
it does not contradict a criterion restricted to the point on the section.

\begin{corollary}[Smoothness at a section point]
\label{c3aux:section-point-criterion}
Let \(f:X\to S\) be locally of finite presentation, let
\(u:S\to X\) be a section, and let \(s\in S\). The following
conditions are equivalent:
\begin{enumerate}
\item \(f\) is smooth at \(u(s)\);
\item \(u\) is a regular immersion in a neighborhood of \(s\);
\item \(u\) is a quasi-regular immersion in a neighborhood of \(s\).
\end{enumerate}
These conditions do not imply smoothness at every point of the fiber
\(X_s\).
\end{corollary}

\begin{proof}
We apply Grothendieck's immersion criterion
\cite[IV, fourth part, Theorem~17.12.1, pp.~85--86]{EGAIVfour} with
\(Y=S\), \(j=u\), \(y=s\), and \(x=j(y)=u(s)\).
The composite \(f\circ u\) is the identity, hence is smooth.
A section is locally a closed immersion in affine neighborhoods of
its image: the corresponding map of coordinate rings is a retraction.
Thus conditions (a), (c), and (c\(^{\prime}\)) of that criterion give
the three equivalences. The point \(x\) is the image of the section
throughout this argument.
The last assertion follows from
Proposition~\ref{c3aux:finite-group-control}: the unit is regular,
whereas the other point of its fiber is not even flat over the base.
\end{proof}

There is also a simple example over a field. In
\(X=\operatorname{Spec}(\mathbf C[a,b]/(ab))\), take the section of
\(X\to\operatorname{Spec}\mathbf C\) at \((1,0)\).
On \(D(a)\) its ideal is generated by the non-zero-divisor \(a-1\)
in \(\mathbf C[a,a^{-1}]\), so the section is regular.
The point \((0,0)\) is not smooth. Indeed, the map sending \(a,b\)
to \(t\) modulo \(t^2\) cannot lift modulo \(t^3\), since any lift
would have
\[
 (t+\alpha t^2)(t+\beta t^2)=t^2\ne0
 \quad\text{in }\mathbf C[t]/(t^3),
\]
contradicting \(ab=0\). This obstruction isolates the missing
relation between the tested point and the section, independently of
any failure of flatness over a nonreduced base.

\subsection{Roots, projective bundles and identity components}

We keep track of global units when lifting line-bundle classes. This
distinguishes the Picard-group calculation from the groupoid with a
specified power isomorphism. We then use fiberwise projective-space
cohomology and base change to treat arbitrary bases. For identity
components we follow Grothendieck's generic-point construction and
Noetherian induction in FGA, Expos\'e~236, Theorem~1.1(i) and
Lemma~1.2 \cite{C3FGA236}. That argument already allows noncommutative
group schemes for the identity-component locus.

\begin{example}[Nonunique root classes over a square-zero thickening]\label{c3agbasic15:root-counterexample}
For an arbitrary first-order thickening \(X\hookrightarrow X'\) and an
integer \(n\) invertible on \(X\), the square on Picard groups formed
by restriction and multiplication by \(n\) need not be cartesian.
Even in characteristic zero, two distinct lift classes can have the
same restriction and the same \(n\)th power.
\end{example}

\begin{proof}
Fix an algebraically closed field \(k\) of characteristic zero, an
elliptic curve \(E/k\), and a nonzero class
\(\alpha\in H^1(E,\mathcal O_E)\). Choose a finite affine cover
\((U_i)\) and an additive cocycle \((a_{ij})\) representing \(\alpha\).
Put \(X=E\times\mathbf G_m\). We construct \(X'\) by gluing
\[
 U_i\times\mathbf G_m\times\operatorname{Spec}k[\epsilon]/(\epsilon^2)
 \quad\text{by}\quad t_j=t_i(1+\epsilon a_{ij}).
\]
The cocycle identity makes this gluing well defined. Its reduction is
\(X\), and its square-zero ideal is
\(I=\epsilon\mathcal O_X\simeq\mathcal O_X\).

The projection onto \(E\) is affine. Computing with the chosen affine
cover gives
\[
 H^1(X,I)=H^1(E,\mathcal O_E)\otimes_k k[t,t^{-1}],
 \qquad \Gamma(X,\mathcal O_X)=k[t,t^{-1}].
\]
The latter ring has units exactly \(ct^j\), where \(c\in k^*\) and
\(j\in\mathbf Z\). Constants lift to units on \(X'\), while the
boundary of \(t\) in \(H^1(X,I)\) is \(\alpha\), up to the harmless
choice of sign for the boundary map. Thus its image is precisely the
additive subgroup \(D=\mathbf Z\alpha\), not the vector subspace
\(k\alpha\).

The unit exact sequence identifies
\[
 \ker\bigl(\operatorname{Pic}(X')\to\operatorname{Pic}(X)\bigr)
 \simeq H^1(X,I)/\mathbf Z\alpha
\]
\cite[Tag 0C6R]{Stacks}. For every integer \(n>1\), the class
of \(\alpha/n\) in this quotient has exact order \(n\). The resulting
nontrivial line-bundle class and the trivial class have equal
restrictions and equal \(n\)th powers, as required.
\end{proof}

\begin{proposition}[Classes and specified roots across a thickening]\label{c3agbasic15:root-lifting}
Let \(X\subset X'\) be a first-order thickening with ideal \(I\), let
\(r:\operatorname{Pic}(X')\to\operatorname{Pic}(X)\) be restriction,
and let
\[
 D=\operatorname{im}\bigl(\Gamma(X,\mathcal O_X^*)
                    \longrightarrow H^1(X,I)\bigr).
\]
For every \(n\geq1\) invertible on \(X\), the homomorphism
\[
 \begin{gathered}
 \operatorname{Pic}(X')\longrightarrow
 \{(a,b)\in\operatorname{Pic}(X')\times\operatorname{Pic}(X):r(a)=nb\},\\
 u\longmapsto(nu,r(u))
 \end{gathered}
\]
is surjective and its kernel is canonically \(D/nD\). Consequently the
square on classes is cartesian exactly when \(D=nD\), in particular
when every global unit on \(X\) lifts to \(X'\).

If a line bundle \(A\) on \(X'\), a line bundle \(B\) on \(X\), and an
isomorphism \(B^{\otimes n}\simeq A|_X\) are specified, the groupoid of
lifts is equivalent to a point. Its objects are line bundles \(C\)
with compatible identifications \(C|_X\simeq B\) and
\(C^{\otimes n}\simeq A\), and its morphisms respect both
identifications. This last assertion holds for any nilpotent closed
thickening and any integer invertible on its reduction.
\end{proposition}

\begin{proof}
The exact sequence \(1+I\simeq I\) gives
\[
 \Gamma(X,\mathcal O_X^*)\longrightarrow H^1(X,I)
 \longrightarrow\operatorname{Pic}(X')\xrightarrow r
 \operatorname{Pic}(X)\longrightarrow H^2(X,I).
\]
Write \(V=H^1(X,I)\). Multiplication by \(n\) is an automorphism of
\(V\) and of \(H^2(X,I)\). Given \((a,b)\) in the displayed target,
the obstruction to lifting \(b\) is killed by \(n\), and hence is
zero. Choose a lift \(c\). Then \(a-nc\in\ker r=V/D\). This quotient
is \(n\)-divisible, so we may change \(c\) by an element of \(\ker r\)
to arrange \(nc=a\). This proves surjectivity. The kernel is
\((V/D)[n]\); its canonical identification with \(D/nD\) sends
\([v]\) to \(nv\bmod nD\). Changing \(v\) by \(d\in D\) changes
\(nv\) by \(nd\), and the inverse sends \(d\bmod nD\) to
\([n^{-1}d]\). This proves the statement about classes. The same
cohomological mechanism appears, with the appropriate proper-flat
Picard hypotheses, in Grothendieck's FGA, Expos\'e~236, Lemma~2.6
\cite{C3FGA236}.

For specified roots we work locally on affine opens of \(X'\). We
trivialize \(A\) and \(B\) and lift the unit describing their specified
power identification. Such a lift exists on an affine square-zero
thickening. It defines a local root with the required two
identifications. Between two such local objects, a morphism reducing
to the specified identification of \(B\) can be lifted locally; its
failure to respect the power identification is a unit \(1+h\), with
\(h\in I\). Multiplying the morphism by the unique unit
\(1+h/n\), or its inverse according to the direction of the error,
corrects it. Uniqueness follows from
\((1+x)^n=1+nx\). These unique local isomorphisms agree on overlaps,
even when those overlaps are not affine, and satisfy the cocycle
condition. Descent glues the local objects and proves both existence
and uniqueness up to unique compatible isomorphism.

For a nilpotent ideal, we filter the thickening by its powers and
apply the square-zero argument at each step. Invertibility of \(n\)
lifts across a nilpotent ideal. If a local nilpotence convention is
used, we perform this construction locally and glue by the same
uniqueness. Thus the specified-root groupoid is equivalent to a point
in the stated generality.
\end{proof}

\begin{proposition}[Picard groups of projective bundles]\label{c3agbasic15:projective-picard}
Let \(S\) be connected, where connected includes nonempty, and let
\(\mathcal E\) be finite locally free of rank \(n+1\), with \(n\geq1\).
For the projective bundle of rank-one quotients
\(\pi:\mathbf P(\mathcal E)\to S\), the homomorphism
\[
 \operatorname{Pic}(S)\oplus\mathbf Z
 \longrightarrow\operatorname{Pic}(\mathbf P(\mathcal E)),\qquad
 ([\mathcal N],d)\longmapsto
 [\pi^*\mathcal N\otimes\mathcal O_{\mathbf P(\mathcal E)}(d)]
\]
is an isomorphism. More generally, for any scheme \(S\) and any finite
locally free \(\mathcal E\) of locally varying positive rank, put
\(U=\{s:\operatorname{rk}(\mathcal E_s)\geq2\}\). Then
\[
 \operatorname{Pic}(\mathbf P(\mathcal E))
 \simeq\operatorname{Pic}(S)\oplus H^0(U,\underline{\mathbf Z}).
\]
\end{proposition}

\begin{proof}
We give the arbitrary-base argument. For a line bundle \(L\) and a
point \(s\) in the rank-at-least-two locus, its restriction to the
projective-space fiber is uniquely \(\mathcal O(d_s)\). Fix this
integer near \(s\) and put \(F=L(-d_s)\). On that fiber,
\(H^0(F_s)=\kappa(s)\) and every higher cohomology group is zero.
The morphism \(\pi\) is proper of finite presentation and \(F\) is
finitely presented and flat over the base. Cohomology and base change
therefore gives a neighborhood of \(s\) on which \(\pi_*F\) is a
line bundle and its formation commutes with base change. The
evaluation map \(\pi^*\pi_*F\to F\) is an isomorphism on the fiber.
Its nonisomorphism locus is closed, and its image on the base is
closed by properness; after shrinking the neighborhood it is empty.
Thus \(F\simeq\pi^*\pi_*F\) there. We have used the fiber calculations
and the arbitrary-base form of base change in
\cite[Tags 0BXJ, 01XT, 0B9S]{Stacks}.

It follows that \(s\mapsto d_s\) is locally constant. If \(S\) is
connected this is a single integer \(d\), and
\(\mathcal N=\pi_*(L(-d))\) is the required line bundle. The identity
\(\pi_*\mathcal O=\mathcal O_S\) and the projection formula prove
uniqueness of \(\mathcal N\); fiberwise uniqueness proves uniqueness
of \(d\). This is the usual projective-space case of Noohi's
Theorem~4.2; his alternative argument in \S6 is explicitly attributed
to Angelo Vistoli \cite{C3NoohiPicardStack}.

On an arbitrary base the rank-one locus and \(U\) are open and closed.
On the rank-one locus \(\mathbf P(\mathcal E)\simeq S\). On \(U\),
the degree is an arbitrary locally constant integer function; its
open-and-closed level sets permit us to form the corresponding twists
and to glue the normalized pullback line bundles. The rank-one locus
contributes no relative integer. This gives precisely the stated
direct sum, including bases with infinitely many components and
locally varying ranks.
\end{proof}

\begin{proposition}[Projective automorphisms and scalar twists]\label{c3agbasic15:projective-automorphisms}
In the connected constant-rank situation of
Proposition~\ref{c3agbasic15:projective-picard}, let
\[
 \Gamma_{\mathcal E}=\{[\mathcal N]\in\operatorname{Pic}(S):
                    \mathcal E\otimes\mathcal N\simeq\mathcal E\}.
\]
It is a subgroup, and there is an exact sequence of groups
\[
\begin{split}
1\longrightarrow\Gamma(S,\mathcal O_S^*)
&\longrightarrow\operatorname{Aut}_{\mathcal O_S}(\mathcal E)\\
&\longrightarrow\operatorname{Aut}_S(\mathbf P(\mathcal E))
\longrightarrow\Gamma_{\mathcal E}\longrightarrow1.
\end{split}
\]
The first map is scalar multiplication, and every element of
\(\Gamma_{\mathcal E}\) is annihilated by \(n+1\). For finite locally
free \(E,F\) of equal locally constant rank at least two over any
scheme, isomorphisms \(\mathbf P(E)\to\mathbf P(F)\) are classified by
pairs \((L,F\simeq E\otimes L)\), modulo isomorphism of \(L\) compatible
with the displayed isomorphism.
\end{proposition}

\begin{proof}
Let \(f:\mathbf P(E)\to\mathbf P(F)\) be a base-preserving
isomorphism. On every fiber its pullback preserves the ample generator
of the Picard group. Proposition~\ref{c3agbasic15:projective-picard}
therefore gives a uniquely determined line-bundle class \(L\) and an
isomorphism
\[
 f^*\mathcal O_{\mathbf P(F)}(1)
 \simeq\mathcal O_{\mathbf P(E)}(1)\otimes\pi^*L.
\]
Pushing forward, using \(\pi_*\mathcal O_{\mathbf P(E)}(1)=E\), yields
\(F\simeq E\otimes L\). Conversely this isomorphism and the universal
rank-one quotient construct \(f\). The two constructions are inverse:
the evaluation map defining the universal quotient recovers the
original morphism. Changing its auxiliary line-bundle isomorphism
changes the pair exactly by an isomorphism of \(L\). These statements
use the natural projective-bundle direct-image identifications
\cite[Tag 01XX]{Stacks} and hold locally for every rank, so
also on an arbitrary base with locally varying rank.

Now take \(F=E=\mathcal E\). The possible classes \(L\) are exactly
\(\Gamma_{\mathcal E}\); tensoring and inverting the isomorphisms
shows that it is a subgroup. Composition of projective automorphisms
tensors the associated line classes, so the class map is a group
homomorphism. With the quotient convention for \(\mathbf P\), we
send a linear automorphism \(u\) to the projective automorphism
induced by \(u^{-1}\); this fixes the usual contravariance and makes
the preceding arrow a homomorphism. Its image is exactly the kernel
of the class map, by the classification with \(L\simeq\mathcal O_S\).
Two such linear automorphisms give the same projective map precisely
when their ratio is multiplication by a global unit, again by the
classification of pairs. Every stabilizing class supplies a pair
and hence a projective automorphism, proving surjectivity at the
right. Finally determinants of
\(\mathcal E\simeq\mathcal E\otimes L\) give
\(\det\mathcal E\simeq\det\mathcal E\otimes L^{\otimes(n+1)}\),
so \(L^{\otimes(n+1)}\simeq\mathcal O_S\).
\end{proof}

\begin{proposition}[Spreading the identity component]\label{c3agbasic15:generic-identity}
Let \(S\) be locally Noetherian and let \(G\to S\) be a group scheme
locally of finite type. For every generic point \(\eta\) of an
irreducible component of \(S\), there are an open neighborhood
\(U\) of \(\eta\) and an open subgroup scheme \(H\subset G_U\), of
finite type over \(U\), whose fibers are geometrically connected and
satisfy \(H_u=(G_u)^0\) for every \(u\in U\). No flatness,
separatedness or commutativity hypothesis on \(G\to S\) is imposed.
\end{proposition}

\begin{proof}
We first shrink to a Noetherian affine neighborhood on which \(\eta\)
is the only generic point. The local ring \(A=\mathcal O_{S,\eta}\)
is Artinian; we keep this ring, rather than replacing it by its
residue field, to retain the nilpotents of the base. The identity
component of the closed fiber of \(G_A\) is open and closed,
quasi-compact, and geometrically connected. These familiar
group-scheme facts hold for arbitrary groups over a field
\cite[Tag 0B7R]{Stacks}. Since an Artinian local base has
only one point, the corresponding open-and-closed subscheme
\(H_A\subset G_A\) is stable under the group operations. It is of
finite type and hence of finite presentation over \(A\).

We spread out this quasi-compact open subscheme to an open subscheme
\(V\subset G_U\) of finite type, after shrinking around \(\eta\).
Here the limit argument is used only inside a finite union of affine
opens of \(G\) covering \(H_A\): that union is of finite presentation
over the Noetherian base. Quasi-compact opens and their finite
presentation data descend over the affine inverse system of
neighborhoods of \(\eta\); the resulting morphism is an open
immersion after shrinking
\cite[Tags 01ZM, 0EUU]{Stacks}. Thus this step requires no
global quasi-compactness of \(G\).

We can shrink further to make \(V\) a subgroup. The identity section
lies in \(V\) near \(\eta\). In \(V\) and in \(V\times_U V\), the
loci whose inverse or product lies outside \(V\) are closed. Their
images on \(U\) are constructible, since these domains are of finite
type over a Noetherian base. They avoid \(\eta\), so their closures
do not contain that generic point. Removing these closures makes
inverse and multiplication restrict to \(V\). The group identities
are inherited from \(G\). We denote this open subgroup by \(H\).

Its generic fiber is geometrically connected. The spreading theorem
for geometric connectedness of a finite-type morphism now gives an
open neighborhood on which all its fibers are geometrically
connected \cite[Tag 055G]{Stacks}. In any fiber an open
subgroup containing the identity contains the identity component:
its cosets are open, so it is also closed. Since \(H_u\) is itself
connected and contains the identity, it is contained in that
component. The two inclusions prove \(H_u=(G_u)^0\). This is
Grothendieck's construction in FGA, Expos\'e~236, Lemma~1.2, including
its prescribed generic point \cite{C3FGA236}.
\end{proof}

\begin{proposition}[Finite stratification of identity components]\label{c3agbasic15:identity-stratification}
Under the preceding hypotheses, the subset
\[
 G^0=\bigcup_{s\in S}|(G_s)^0|\subset|G|
\]
is quasi-compact over \(S\). Every quasi-compact open subscheme of
\(S\) has a finite stratification by locally closed subschemes
\(S_i\) such that \((G_{S_i})^0\) is an open subgroup scheme of
finite type over \(S_i\), with geometrically connected fibers.
The first assertion concerns the indicated subset with its subspace
topology; it does not assert the existence of a global subgroup
scheme with that underlying set.
\end{proposition}

\begin{proof}
Restrict to a quasi-compact open of \(S\), which is Noetherian. We
argue by Noetherian induction. Apply
Proposition~\ref{c3agbasic15:generic-identity} at its finitely many
generic points. After removing the other components in each such
neighborhood, their union is a dense open subset on which the
identity-component locus is an open subgroup of finite type with
geometrically connected fibers. These subgroups agree on overlaps
because their underlying open subsets are the same fiberwise locus.
On the proper closed complement, use the induction hypothesis, with
its induced reduced closed-subscheme structure. This gives finitely
many locally closed strata; adjoining the dense open stratum gives
the required finite stratification.

The identity component meeting the rational identity section
commutes with field extension, and more generally the corresponding
fiberwise connected-component subset commutes with base change
\cite[Tag 055M]{Stacks}. The subsets just constructed are
therefore exactly the original locus on each stratum. Each stratum
is quasi-compact, and its finite-type subgroup has quasi-compact
underlying space. Their finite union is quasi-compact in \(|G|\).
This proves quasi-compactness over every quasi-compact open of the
base and hence the first assertion. It is the Noetherian-induction
argument of FGA, Expos\'e~236, Theorem~1.1(i) \cite{C3FGA236}.
\end{proof}

\subsection{Components, power maps and openness}

We distinguish openness of a component locus inside a group scheme from
openness of its structure morphism. For the first question we use
Grothendieck's constructibility and specialization arguments in FGA,
Expos\'e~236, Theorem~1.1 and Lemma~1.4 \cite{C3FGA236}. For the
second we keep the density of power kernels as an explicit hypothesis.
Our two criteria for components through a section are the corresponding
results of EGA~IV, 15.6.4 and 15.7.9 \cite{EGAIVthree}.

\begin{proposition}[Proper components through a section]\label{c3agbasic16:proper-component}
Let \(S\) be locally Noetherian, let \(f:X\to S\) be proper, and let
\(e:S\to X\) be a section. Write \(X_s^0\) for the connected component
of \(X_s\) containing \(e(s)\), and put
\(X^0=\bigcup_{s\in S}|X_s^0|\). Then \(X^0\) is closed in \(X\),
and its reduced induced closed subscheme is proper over \(S\).

More generally, let \(f:X\to S\) be separated and of finite type,
with \(S\) locally Noetherian, and fix \(s\in S\). Let \(Z\subset|X|\)
be locally constructible and universally submersive over its image.
Suppose that, for every generalization \(s'\) of \(s\), the subset
\(Z_{s'}\) is one geometrically connected connected component of
\(X_{s'}\), and that \(Z_s\) is proper over \(\kappa(s)\).
There is an open neighborhood \(U\) of \(s\) such that
\(Z\cap|X_U|\) is closed in \(X_U\) and proper over \(U\).
Here properness of a closed subset means properness of its reduced
induced closed subscheme. Universal submersiveness means that, after
every base change, the topology on the image is the quotient topology
of the indicated subset.
\end{proposition}

\begin{proof}
We first recall the mechanism of the general assertion, which is
EGA~IV, Proposition~15.7.9, with Definitions~15.7.1 and~15.7.8
\cite[pp.~242, 245--247]{EGAIVthree}. We localize the base at
\(s\) and pass to its faithfully flat completion. The proper-component
lifting theorem, EGA~III, 5.5.1--5.5.2 \cite[p.~159]{C3EGAIIIone},
separates a proper open
and closed part \(X_0\subset X\) whose closed fiber is \(Z_s\).
Every fiber of \(Z\) is connected. Thus the two parts of \(Z\)
cut out by \(X_0\) and its complement are saturated. Submersiveness
makes their images open in the image of \(Z\); the part containing
the closed point of the local base has the whole image. Consequently
\(Z\subset X_0\), and we have reduced to a proper ambient scheme.

In that proper case it remains to show that the constructible subset
\(Z\) is stable under specialization. We test a specialization
\(x'\leadsto x\) by a complete discrete valuation ring and pull back
to the resulting base. There is now a section through \(x'\) and
\(x\). The hypotheses survive this base change. The same component
lifting theorem gives an open and closed part \(X'\) with special
fiber \(Z_s\), and the saturated-part argument puts \(Z\) in
\(X'\). The section is connected and meets \(X'\) at its generic
point, so its special point also lies in \(X'\), hence in \(Z_s\).
This proves closedness. Properness follows from that of the ambient
scheme, and faithfully flat descent and the localization argument
give the asserted neighborhood. This is the proof of the cited
criterion; Proposition~5.5.1 is the open-special-fiber form of
the component-lifting input used in that proof.

For the first assertion, \(X^0\) is locally constructible because
\(f\) is of finite presentation \cite[Tag 055P]{Stacks}.
The component through a rational section point is geometrically
connected and commutes with field extension
\cite[Tags 055L--055M]{Stacks}. Also \(X^0\) contains the section:
after any base change that section is a continuous right inverse
to the map onto the base. It therefore makes \(X^0\) universally
submersive over \(S\). All its fibers are proper, being closed in
proper fibers. Applying the general criterion at every \(s\) proves
the assertion. EGA~IV, Proposition~15.6.8, states this application,
even when only the relevant component fibers are proper.
\end{proof}

\begin{proposition}[A neighborhood of a reduced component]\label{c3agbasic16:component-neighbourhood}
Let \(f:X\to Y\) be locally of finite type, with \(Y\) locally
Noetherian, and let \(e:Y\to X\) be a section. Let \(X_y^0\) be
the connected component of \(X_y\) through \(e(y)\), and let
\(X^0=\bigcup_y|X_y^0|\). If \(X_y^0\) is geometrically reduced
and \(f\) is universally open at every point of \(X_y^0\), then
\(X^0\) is a neighborhood of \(X_y^0\) in \(X\).
\end{proposition}

\begin{proof}
We explain the local finite-presentation reduction, so that no
global quasi-compactness or flatness is being added. Fix
\(x\in X_y^0\). A finite chain of intersecting irreducible components,
and affine neighborhoods along the chain, gives a connected
quasi-compact open \(V\subset X_y^0\) containing both \(x\) and
\(e(y)\). We can lift \(V\) to a quasi-compact open \(W\subset X\)
with \(W_y=V\), and shrink the base to an affine neighborhood of
\(y\) over which the section lies in \(W\). This is the reduction
in EGA~IV, 15.6.4 \cite[pp.~237--238]{EGAIVthree}.

We may replace the base by its reduction: this is a universal
homeomorphism, and the component subsets commute with this base
change \cite[Tag 055M]{Stacks}. Over the reduced base, universal
openness and the geometrically reduced fiber imply that \(W\to Y\)
is flat at every point of \(V\), by EGA~IV, Corollary~15.2.3.
The flat locus is open \cite[Tag 05IM]{Stacks}. We choose a
quasi-compact open \(W'\) inside it containing \(V\), and shrink
the base once more to retain the section. Then \(W'\to Y\) is
flat and of finite presentation, and its entire fiber at \(y\)
is \(V\), which is geometrically reduced and connected.
The flat finite-presentation component lemma makes \((W')^0\)
a neighborhood of \(V\) \cite[Tag 055Q]{Stacks}; equivalently
we may use EGA~IV, 15.6.5. Its fiber components through the section
are contained in those of \(X\). We obtain a neighborhood of
\(x\) in \(X^0\), and varying \(x\) proves the assertion.
This is the full scope of EGA~IV, 15.6.4, also recorded after
FGA, Corollary~1.7 \cite{C3FGA236}.
\end{proof}

\begin{proposition}[The torsion-component open subgroup]\label{c3agbasic16:torsion-open}
Let \(S\) be locally Noetherian and let \(f:G\to S\) be a
commutative group scheme locally of finite type. Put
\(G^0=\bigcup_{s\in S}|G_s^0|\), where \(G_s^0\) is the identity
component. Then
\[
 G^\tau=\{x\in G:[n](x)\in G_{f(x)}^0
                       \text{ for some }n\geq1\}
\]
is an open subgroup scheme of \(G\). Its formation commutes with
arbitrary base change between locally Noetherian schemes.
\end{proposition}

\begin{proof}
We use the constructibility and quasi-compactness of \(G^0\) from
FGA, Theorem~1.1(i) and Lemma~1.2 \cite{C3FGA236}, or the finite
stratification proved in Proposition~\ref{c3agbasic15:identity-stratification}.
These results apply to locally finite-type groups without requiring
global quasi-compactness or separatedness.

For a section \(a:S\to G\), put
\(T_a=\{s:a(s)\in G_s^\tau\}\). Suppose \(s\in T_a\). The
powers of \(a(s)\) lie in finitely many translates of \(G_s^0\),
so a single quasi-compact open \(W\subset G\) contains them all.
Every power of \(a(s')\), for a generalization \(s'\) of \(s\),
lies in \(W\). The quasi-compact fiber \(W_{s'}\) meets only
finitely many components of \(G_{s'}\). Thus \(a(s')\) has
finite order in the component group, and \(s'\in T_a\).

To check local constructibility, work on a Noetherian affine base
and an irreducible closed subset with generic point \(\eta\).
If \(\eta\in T_a\), choose \(n\) such that
\([n]a(\eta)\in G^0\). The constructible inverse image of \(G^0\)
under \([n]a\) then contains a dense open part of that closed
subset, contained in \(T_a\). If \(\eta\notin T_a\), stability
under generalization shows that the whole closed subset misses
\(T_a\). The Noetherian constructibility criterion now applies.
Together with stability under generalization, it proves that
\(T_a\) is open.

We apply this to the diagonal section of \(G\times_S G\to G\).
The base \(G\) is locally Noetherian. Identity components commute
with field extension, so its set \(T_a\) is exactly \(G^\tau\).
This proves openness. Fiberwise, torsion in the commutative
component group is closed under multiplication and inversion;
the open subscheme therefore is a subgroup scheme. The same
field-extension observation identifies its inverse image under
every stated base change with the corresponding open subscheme.
This is Grothendieck's argument for FGA, Theorem~1.1(ii),
pp.~225--226.
\end{proof}

\begin{proposition}[Orders and primary component loci]\label{c3agbasic16:component-orders}
In the situation of Proposition~\ref{c3agbasic16:torsion-open}, put
\[
 \nu(x)=\min\{n\geq1:[n](x)\in G_{f(x)}^0\},\qquad x\in G^\tau.
\]
Every point of \(G^\tau\) has a neighborhood on which \(\nu\)
has finite image and all its level sets are constructible.
Let \(p(s)\) be the characteristic exponent of \(\kappa(s)\),
where every positive integer is prime to \(1\) and the only
power of \(1\) is \(1\). Define
\[
 \begin{split}
 G^\sigma&=\{x\in G^\tau:(\nu(x),p(f(x)))=1\},\\
 G^\rho&=\{x\in G^\tau:\nu(x)\text{ is a power of }p(f(x))\}.
 \end{split}
\]
Both subsets are locally constructible. If \(G^0\) is closed in
\(G\), then \(G^\tau\) is open and closed and \(G^\rho\) is
closed. If in addition \(p(s)\) is constant on \(S\), then
\(G^\sigma\) is closed.
\end{proposition}

\begin{proof}
On a quasi-compact open \(U\subset G^\tau\), put
\(E_n=U\cap[n]^{-1}(G^0)\). These subsets are constructible and
cover \(U\). The constructible topology of the Noetherian scheme
\(U\) is compact \cite[Tag 0901]{Stacks}; thus finitely many
\(E_{n_i}\) cover \(U\). Every value of \(\nu\) divides
\(N=\operatorname{lcm}(n_i)\), so there are only finitely many
values. Moreover
\[
 \{\nu=n\}\cap U
   =E_n\setminus\bigcup_{\substack{d\mid n\\d<n}}E_d
\]
is constructible. This is the level-set argument of FGA,
Lemma~1.4, with the local finite bound made explicit.

On \(\{\nu=n\}\), membership in \(G^\sigma\) excludes the
closed characteristic loci \(V(q)\) for primes \(q\mid n\).
For \(G^\rho\), order \(1\) is always allowed; an order
\(q^a>1\) is allowed exactly over \(V(q)\), and an order with
two different prime divisors is never allowed. The finite bound
therefore proves both constructibility assertions.

Suppose now that \(G^0\) is closed. If \(x'\) specializes to
\(x\) and \([n]x'\in G^0\), then \([n]x\in G^0\).
Thus \(G^\tau\) is stable under specialization and is closed.
For \(G^\rho\), order \(1\) stays order \(1\). An order
\(p^a>1\) can specialize only to an order dividing \(p^a\),
and characteristic \(p\) persists under specialization. Hence
\(G^\rho\) is specialization-stable and closed. When the
characteristic exponent is constant, an order prime to it
specializes to a divisor with the same property, proving
closedness of \(G^\sigma\). We use here the equivalence between
closedness and specialization-stability for locally constructible
subsets of a locally Noetherian space. These are precisely the
closedness conclusions of FGA, Theorem~1.1(ii)--(iv).
\end{proof}

\begin{proposition}[Openness of the primary locus]\label{c3agbasic16:primary-open}
Let \(S\) be locally Noetherian and let \(G\to S\) be a
commutative group scheme locally of finite type. Suppose every
residue field has the same characteristic exponent \(p\), equal
to \(1\) or a prime. If \([n]:G\to G\) is open for every
positive integer \(n\) prime to \(p\), then
\[
 G^\rho=\{x\in G:[p^h](x)\in G_{f(x)}^0
                            \text{ for some }h\geq0\}
\]
is open in \(G\).
\end{proposition}

\begin{proof}
By the preceding proposition we need only check stability under
generalization. First let \(x\in G_y^0\), and choose a
quasi-compact open \(U\subset G^\tau\) containing the entire
component \(G_y^0\). Such a choice is possible because that
component is quasi-compact. The order function has finite image
on \(U\); let \(m\) be the least common multiple of the prime-to-\(p\)
parts of those orders.

Multiplication by \(m\) is surjective on \(G_y^0\). We can check
this after extending to an algebraic closure. The reduced
identity component is then a smooth connected group, and the
differential of \([m]\) is multiplication by the nonzero scalar
\(m\). Thus \([m]\) is \emph{\'etale} there; its image is an
open subgroup, hence the whole connected group. This gives the
required topological surjectivity even if \(G_y^0\) is nonreduced
\cite[Proposition~1.26 and Corollary~1.39]{C3MilneAG2017}.

Consequently \(x\in[m](U)\). This image is open, so every
generalization \(x'\) of \(x\) can be written \([m](z)\) for
some \(z\in U\). The order of its component is
\(\nu(z)/\gcd(\nu(z),m)\), a power of \(p\). Thus
\(x'\in G^\rho\). Finally, if \(x\in G^\rho\), choose
\(h\) with \([p^h]x\in G^0\). Every generalization of
\([p^h]x\) is in \(G^\rho\), by what we just proved; hence
every generalization of \(x\) is also in \(G^\rho\). This is
FGA, Theorem~1.1(iv), including the proof's choice of a
neighborhood of the \emph{whole} identity component.
\end{proof}

\begin{example}[A primary locus whose structure map is not open]\label{c3agbasic16:primary-not-open-over-base}
Let \(k\) have characteristic \(p>0\), let \(R=k[[t]]\), and put
\(S=\operatorname{Spec}R\). The ideal \((tx,x^p-x)\subset R[x]\)
is a Hopf ideal for the additive law, and
\[
 G=\operatorname{Spec}\bigl(R[x]/(tx,x^p-x)\bigr)
\]
is a finite commutative group scheme. Its generic fiber is trivial
and its special fiber is the constant group \(\mathbf Z/p\mathbf Z\).
Thus \(G^0=e(S)\), \(G^\rho=G\), and every geometric identity
component is trivial, so contains no \(\mathbf G_a\). Every
\([n]\) with \((n,p)=1\) is an automorphism. Nevertheless
\(G\to S\) is not open: the nonempty open \(D(x)\) maps to
the closed point of \(S\).

More generally, for any scheme \(S\) in characteristic \(p\) and
any closed subscheme \(Z\subset S\), there is a finite commutative
group scheme whose underlying scheme is
\[
 S\amalg\coprod_{a\in\mathbf F_p^*}Z.
\]
Its primary locus is the whole group, all prime-to-\(p\) power
maps are automorphisms, and its structure map is open exactly
when \(|Z|\) is open in \(S\).
\end{example}

\begin{proof}
On \(S=\operatorname{Spec}A\), write \(Z=\operatorname{Spec}(A/J)\)
and take the closed subgroup of the constant group \(\mathbf F_p\)
defined by
\[
 A[x]/(Jx,x^p-x).
\]
Indeed \(\Delta(jx)=jx\otimes1+1\otimes jx\), and
\(\Delta(x^p-x)=(x^p-x)\otimes1+1\otimes(x^p-x)\).
The counit and inverse also preserve the ideal. Since the
differences of distinct elements of \(\mathbf F_p\) are units,
the Chinese remainder theorem identifies this algebra with
\(A\times\prod_{a\ne0}A/J\). The construction commutes with
restriction and glues on any base. Multiplication by an integer
prime to \(p\) permutes the nonzero labels and fixes the zero
copy; multiplication by \(p\) is zero. The asserted group and
primary-locus properties follow.

Each copy of \(Z\) is an open and closed part of \(G\). If the
structure map is open, its image \(|Z|\) is open in \(S\).
Conversely, if \(|Z|\) is open, every open subset of a copy of
\(Z\) has open image in \(S\), as does every open subset of the
identity copy. Their disjoint union therefore maps openly.
Taking \(J=(t)\) gives all the stated properties of the displayed
DVR example. FGA, Remark~1.9, supplies related specialization
examples; we use the explicit algebra above for this full
arbitrary-base construction.
\end{proof}

\begin{proposition}[Universal openness from dense kernels]\label{c3agbasic16:dense-kernels}
Let \(S\) be locally Noetherian and let \(G\to S\) be a
commutative group scheme locally of finite type. Let \(n>1\)
and suppose \([n]:G\to G\) is universally open. Set
\(G^{(n^h)}=[n^h]^{-1}(G^0)\) as a subset. If on every geometric
fiber the union
\[
 \bigcup_{h\geq0}\left|\ker([n^h]:G_{\bar s}\to G_{\bar s})\right|
\]
is dense in \(\bigcup_{h\geq0}G^{(n^h)}_{\bar s}\), then
\(G\to S\) is universally open along
\(\bigcup_{h\geq0}G^{(n^h)}\).

More generally, let \(S\) be any scheme, \(G\) any group scheme,
and \(u:G\to G\) any universally open group endomorphism. Let
\(Z\subset|G|\) contain the union of the kernels of all iterates
of \(u\). If this union is dense in \(Z\) on every geometric
fiber, then \(G\to S\) is universally open along \(Z\).
No commutativity, finiteness, separatedness or Noetherian
hypothesis is imposed in this second assertion.
\end{proposition}

\begin{proof}
We prove the second assertion. Put \(K_h=\ker(u^h)\), including
\(K_0=e(S)\). Its map to \(S\) is the base change of the
universally open map \(u^h\) along the identity section. Thus
\(K_h\to S\) is universally open.

After an arbitrary base change, take \(z\) in the inverse image
of \(Z\), lying over \(s\), and an open neighborhood \(W\)
of \(z\). On a geometric fiber above \(s\), density supplies
a point of \(W\cap K_h\) for some \(h\). Therefore the image
of \(W\cap K_h\) in the new base is an open neighborhood of
\(s\), contained in the image of \(W\). This proves openness
at \(z\) after every base change. The first assertion follows
with \(u=[n]\) and the indicated union as \(Z\).
This is the kernel-and-density argument in the proof of FGA,
Corollary~1.5 \cite[pp.~227--228]{C3FGA236}; the general
endomorphism formulation follows from the argument itself.
\end{proof}

\begin{proposition}[Characteristic restrictions on power-torsion density]\label{c3agbasic16:torsion-density-characteristic}
The density hypothesis of Proposition~\ref{c3agbasic16:dense-kernels}
cannot in general be omitted. Over an algebraically closed field
of characteristic \(p>0\), the group \(\mathbf G_m\) has no
additive subgroup and \([p]\) is finite locally free, hence
universally open. Nevertheless every \(\ker[p^h]\) has only
the identity as its underlying point, while
\(G^{(p^h)}=G\). Thus a density assertion without a restriction
on the integer is false.

When \(n\) is invertible and geometric identity components have
no additive subgroup, the classical structure theorem for
connected commutative algebraic groups gives the required density
of \(n\)-primary torsion. The prime-to-characteristic hypothesis
is essential to that general argument. FGA, Corollary~1.5,
already includes the hypothesis that \(n\) is invertible.
More precisely, on a positive-dimensional split torus over an
algebraically closed field of characteristic \(p>0\), the union
of the \(n^h\)-torsion points is dense if and only if \(n\) has
a prime factor different from \(p\).
\end{proposition}

\begin{proof}
We separate the density assertion from the necessity of density
for a structural-openness conclusion. We then prove the
prime-to-characteristic assertion through the torus and abelian
parts, and finish with the exact torus boundary.

For \(\mathbf G_m\), the map \([p]\) corresponds to
\(k[z,z^{-1}]\to k[z,z^{-1}]\), \(z\mapsto z^p\); the target
is free of rank \(p\) over the image. Moreover
\(z^{p^h}-1=(z-1)^{p^h}\). Thus all its power-kernel supports
are the identity, and they are not dense in the positive-dimensional
torus. This example concerns density; its structure morphism to
a field is itself open.
There is no additive subgroup: a morphism of algebraic groups
\(\mathbf G_a\to\mathbf G_m\) corresponds to a unit of
\(k[x]\), hence is constant and therefore trivial.

For an actual failure of the conclusion when density is deleted,
take a characteristic-zero field \(k\), \(R=k[[t]]\), and the
additive group scheme
\[
 H=\operatorname{Spec}R[x]/(tx).
\]
The ideal \((tx)\) is a Hopf ideal. Multiplication by \(2\) is
an automorphism, hence universally open. The generic fiber is
trivial and the special fiber is \(\mathbf G_a\); both are
connected, so \(H^0=H\) and \(H^{(2^h)}=H\). Every power
kernel is the identity section, whose special-fiber support is
not dense. The nonempty open \(D(x)\) maps only to the closed
point of \(\operatorname{Spec}R\), so the structure morphism is
not open. This proves that density is a necessary hypothesis
in the general statement.

Now work over an algebraically closed field \(k\), with \(n>1\)
prime to its characteristic. For a connected commutative group
of finite type, passing to the reduced group does not change
its topological space or its \(k\)-points; the reduced group
is smooth \cite[Proposition~1.26 and Corollary~1.39]{C3MilneAG2017}.
The Barsotti--Chevalley theorem writes it as an extension of an
abelian variety by a connected affine group. In the absence of
\(\mathbf G_a\), the latter is a torus: its commutative affine
decomposition is a torus times a connected unipotent group, and
a nontrivial such unipotent group contains \(\mathbf G_a\)
\cite[Theorem~8.27, Corollaries~16.15 and~14.55]{C3MilneAG2017}.
We apply the affine decomposition only to this affine kernel.

On a torus, \(n\)-primary torsion is dense: in one variable an
infinite set of distinct roots of unity cannot be the zero set
of a nonzero Laurent polynomial; induction on the variables
proves the product assertion. On an abelian variety \(A\) of
dimension \(g\), let \(B\) be the reduced Zariski closure of
the \(n\)-primary torsion. It is a subgroup: translations by
torsion points preserve the closure, and then closedness extends
this property to translations by every point of the closure;
inversion preserves it as well. If \(B\) has \(c\) components
and \(\dim B^0=d\), each component contains at most
\(n^{2hd}\) points killed by \(n^h\), whereas \(A[n^h]\)
has \(n^{2hg}\) points \cite[I, Theorem~7.2 and Remark~7.3,
pp.~33--34]{C3MilneAV}. Hence
\(n^{2hg}\leq c n^{2hd}\) for every \(h\), forcing \(d=g\)
and \(B=A\).

In an extension \(0\to T\to E\to A\to0\) by a torus,
every point of \(A[n^h]\) lifts to \(E[n^h]\): lift it
arbitrarily and correct the lift by an \(n^h\)-division point
of its multiple in \(T\). The closure of the torsion in \(E\)
therefore contains \(T\) and maps onto \(A\). We use that the
image of a homomorphism of algebraic groups is closed
\cite[Proposition~1.68]{C3MilneAG2017}. Thus the closure is all
of \(E\). For a component killed by \(n^r\), the same correction
using surjectivity of \([n^r]\) on the identity component gives
an \(n\)-primary torsion point in that component. Translation
then proves density there. This gives density in the union of
all the component loci used in
Proposition~\ref{c3agbasic16:dense-kernels}, as in FGA's proof.

Finally write \(n=p^a m\) with \((m,p)=1\). On geometric
points of a split torus, \(n^h\)-torsion is exactly
\(m^h\)-torsion. If \(m=1\), its union is the identity. If
\(m>1\), the one-variable roots form an infinite set. Every
finite tuple of such roots belongs to a common \(m^h\)-torsion
group, so the Laurent-polynomial argument proves density on
the whole torus. This proves the claimed exact boundary and
does not assert an error in FGA's invertible-integer corollary.
\end{proof}

\subsection{Specialization of components and fiber dimension}
\label{c3agbasic17:section}

We keep the component notation of
Proposition~\ref{c3agbasic16:component-orders}. Thus the characteristic
exponent is \(1\) in characteristic zero, \(G^0\) is the fiberwise
identity-component locus, and \(G^\sigma\) and \(G^\rho\) use the
characteristic exponent of the particular fiber. We first examine three
specializations, then establish the dimension criterion needed for the
openness argument. No separatedness or quasi-compactness of a group over
its base is implicit in the statements below.

\begin{example}[A group with many origins]
\label{c3agbasic17:many-origins}
Let \(k\) be a field and \(S=\operatorname{Spec}k[t]\). Glue copies
\(S_n\) of \(S\), indexed by \(n\in\mathbf Z\), by the identity
on their common open \(D(t)\). The maps
\[
 S_m\times_S S_n\longrightarrow S_{m+n},\qquad S_n\longrightarrow S_{-n},
\]
which are the identity on \(S\), define a commutative group scheme
\(G\to S\), with unit chart \(S_0\). It is locally isomorphic to
\(S\to S\). Every fiber away from zero is trivial; the fiber at zero
is the constant discrete group \(\mathbf Z\). As subsets,
\[
 G^0=G^\tau=S_0,
\]
which is open and dense but not closed. This example does not decide
whether either locus is always closed for separated groups.

Grothendieck also identifies this example with the closure of the neutral
section, an open subgroup of the Picard prescheme of a family of conics
degenerating to two intersecting lines. This is the historical realization stated in FGA, Remark~1.9.

More generally, we may replace \(\mathbf Z\) by any discrete abelian
group \(H\). For every nonempty proper subset \(B\subsetneq H\),
the union of the common \(D(t)\) and the special points indexed by
\(B\) is open and dense but not closed. In particular, the
torsion-component locus is not closed whenever \(H\) has an element
of infinite order.
\end{example}

\begin{proof}
The product charts cover \(G\times_S G\). On their overlaps, at
least one chart index changes only on \(D(t)\), where all target
charts agree. Thus multiplication and inversion glue. The group
identities hold on each chart, so they hold on the glued scheme.
The description of the fibers follows directly from the gluing.
At zero, the identity component of a discrete group is its identity,
and the torsion components are its torsion elements. This gives the
asserted equality when \(H=\mathbf Z\).

For general \(H\), the subset associated with \(B\) is the union
of the open charts \(S_b\), for \(b\in B\). It contains the
common punctured line, dense in every chart; it is therefore dense in
\(G\). Since it omits a special point, it is proper and hence is
not closed. Apply this to the torsion subgroup of \(H\), which
contains zero and is proper when an infinite-order element exists.
We also justify the Picard realization stated in
\cite[Remark~1.9, p.~229]{C3FGA236}. We construct the conic
family, identify an étale degree-zero part of its Picard
space, and recover the charts from vertical divisors. Take
\[
 X=\{XY=tZ^2\}\subset\mathbf P^2_S,\qquad f:X\longrightarrow S.
\]
On the charts \(X\ne0\) and \(Y\ne0\), its coordinate
algebra is a polynomial algebra over \(k[t]\). On \(Z\ne0\)
it is \(k[t,x,y]/(xy-t)\), free over \(k[t]\) on the
monomials \(1,x^i,y^j\) with \(i,j\geq1\). Thus \(f\)
is flat, projective and of finite presentation, with section
\([1:0:0]\). After any base change, its hypersurface sequence
remains exact:
\[
 0\longrightarrow\mathcal O_{\mathbf P^2}(-2)
 \longrightarrow\mathcal O_{\mathbf P^2}
 \longrightarrow\mathcal O_X\longrightarrow0.
\]
The projective-space cohomology calculation
\cite[Tag~01XT]{Stacks} makes the first term acyclic and
the middle term have only the base ring in degree zero.
Consequently \(f_*\mathcal O_X=\mathcal O_S\) universally
and all geometric fibers have \(H^1(\mathcal O)=H^2(\mathcal O)=0\).

The Picard functor \(P=\operatorname{Pic}_{X/S}\) is therefore
an algebraic space locally of finite presentation
\cite[Tags~0D2C and~0DNI]{Stacks}. It is smooth because the
fibers are curves \cite[Tag~0DPK]{Stacks}. Its relative
tangent space at the identity of a geometric fiber is
\(H^1(X_{\bar s},\mathcal O)\): this follows from the
square-zero units sequence \(1+\epsilon\mathcal O\) and
the section-rigidified description of the Picard functor
\cite[Tags~0C6R and~0D28]{Stacks}. Translation gives the
same zero tangent space at every point. Hence \(P\to S\)
is smooth of relative dimension zero, and is étale.
This argument does not require the reducible special fiber
to be integral and does not assert separatedness of \(P\).

Total degree is \(\chi(L)-\chi(\mathcal O_X)=\chi(L)-1\)
on every geometric fiber. Euler characteristic is locally
constant in a flat proper finitely presented family
\cite[Tag~0B9T]{Stacks}; thus total degree zero defines an
open and closed subgroup \(P^{\mathrm{tot},0}\subset P\).
At \(t\ne0\) the conic is smooth with a rational point,
and its degree-zero Picard group is trivial. At zero the
fiber is the union \(D_1\cup D_2\) of two projective lines
meeting once. A line bundle is determined by its two
degrees: the scalar gluing their fibers at the node can be
absorbed by an automorphism on one component. Its Euler
characteristic is the sum of the two degrees plus one.
Thus the degree-zero geometric Picard group is
\(\{(-a,a):a\in\mathbf Z\}\).

The vertical divisor \(D_1=\{X=t=0\}\) is Cartier on
the total surface. Near the node, \(xy=t\) makes its
ideal \((x)\); on \(Y\ne0\) its ideal is \((t)\).
The divisor is empty on \(X\ne0\). Moreover
\(D_1+D_2=\operatorname{div}(t)\), and the two components
meet transversely once. It follows that
\(\mathcal O_X(aD_1)\) has multidegree \((-a,a)\) on
the special fiber and is trivial over \(D(t)\).
These line bundles define maps \(S_a\to P^{\mathrm{tot},0}\)
which agree on \(D(t)\), and hence a homomorphism
\(G\to P^{\mathrm{tot},0}\).

Both sides are étale over \(S\), so this morphism is
étale. It is bijective on every geometric fiber by the
degree calculations. Hence it is universally injective
and surjective, and is an isomorphism
\cite[Tag~05W5]{Stacks}. In particular this open Picard
subgroup is a scheme. The neutral chart is dense in it;
as this subgroup is reduced and open and closed in \(P\),
it is exactly the closure of the neutral section, also
with its scheme-theoretic closed structure.
\end{proof}

\begin{example}[Coalescing additive kernels]
\label{c3agbasic17:additive-kernel}
Let \(V\) be a discrete valuation ring of characteristic \(p>0\),
with uniformizer \(t\), and put \(S=\operatorname{Spec}V\).
The kernel of \(a\mapsto a^p-ta\) on \(\mathbf G_{a,S}\) is
\[
 G=\operatorname{Spec}V[x]/(x^p-tx).
\]
It is finite locally free of rank \(p\). Its generic fiber is
finite étale and becomes the constant group
\(\mathbf Z/p\mathbf Z\); its special fiber is the connected
scheme \(\operatorname{Spec}\kappa[x]/(x^p)\). Consequently
\(G^0=G^\sigma=e(S)\) as subsets. This subset is closed and is
not open. After adjoining \(u\) with \(u^{p-1}=t\), we have
\[
 x^p-u^{p-1}x=\prod_{a\in\mathbf F_p}(x-au),
\]
so the \(p\) sections meet in the special fiber.

The same conclusions hold for \(x^q-tx\), where
\(q=p^h\) and \(h\geq1\): the rank is \(q\), the geometric
generic component group is the elementary abelian group
\((\mathbf Z/p\mathbf Z)^h\), and the special fiber is
connected. The identity locus remains closed and non-open.
\end{example}

\begin{proof}
In characteristic \(p\), the polynomial \(x^q-tx\) is additive.
Its monic equation makes its coordinate algebra free with basis
\(1,x,\ldots,x^{q-1}\). On the generic fiber its derivative is
\(-t\), which is invertible, and on the special fiber the equation
is \(x^q\). Over an extension containing \(u\) with
\(u^{q-1}=t\) and the constants \(\mathbf F_q\), its roots are
exactly \(au\), for \(a\in\mathbf F_q\). These roots form
the additive group of \(\mathbf F_q\).

The identity section is closed because the group is separated.
The finite algebra over \(V\) has just one point in its special
fiber, and every generic point specializes to that point. Since
\(q>1\), there is a generic point outside the identity section.
An open set containing the special point would contain that
generalization, so the identity section is not open. The
prime-to-\(p\) part of the generic component group is trivial,
which gives \(G^\sigma=G^0\). This proves all the assertions
and recovers the \(q=p\) example of
\cite[Remark~1.9, pp.~229--230]{C3FGA236}.

The positive-exponent condition in the generalization is necessary.
If one permits \(h=0\), then \(q=1\) and the equation is
\((1-t)x=0\). As \(1-t\) is a unit, the kernel is the trivial
group and its identity locus is open. \end{proof}

\begin{example}[Mixed characteristic and the two primary loci]
\label{c3agbasic17:mixed-characteristic}
Let \(V\) be a discrete valuation ring of mixed characteristic
\((0,p)\), put \(S=\operatorname{Spec}V\), and set
\[
 \begin{split}
 H&=\mu_{p,S}=\operatorname{Spec}V[z]/(z^p-1),\\
 C&=(\mathbf Z/p\mathbf Z)_S,\qquad G=H\times_S C.
 \end{split}
\]
This group is finite locally free and separated. Its geometric
generic fiber is \((\mathbf Z/p\mathbf Z)^2\). In the special
fiber, \(H\) is infinitesimal and connected and \(C\) remains
constant. If \(\eta\) and \(s\) are the generic and closed
points of \(S\), the fiberwise characteristic conventions give
\[
 G^\rho=e(S)\cup G_s,\qquad
 G^\sigma=e(S)\cup G_\eta.
\]
The first subset is closed but not open; the second is open but
not closed. Thus this example exhibits failure of openness of
\(G^\rho\) and failure of closedness of \(G^\sigma\) in mixed
characteristic. It does not exhibit a failure of closedness of
\(G^\rho\).
\end{example}

\begin{proof}
Over the generic field, the characteristic exponent is \(1\),
so all torsion is prime to it and its primary part is the identity.
Over the special field the component group is the constant
\(\mathbf Z/p\mathbf Z\), whose primary part is the whole
group and whose prime-to-\(p\) part is trivial. This proves
the two displayed formulas.

A special point in a nonidentity \(C\)-summand has generic
generalizations outside \(e(S)\); they are not in \(G^\rho\).
Thus \(G^\rho\) is not open. It is closed because both
\(e(S)\) and \(G_s\) are closed. Flatness over the trait makes
the generic fiber dense in every \(C\)-summand. Its closure
therefore meets the special points omitted by \(G^\sigma\),
so \(G^\sigma\) is not closed. It is open: it is the union of
the entire identity \(C\)-summand and the generic fibers of
the other summands.

These are precisely the two directions in
\cite[Remark~1.9, p.~230]{C3FGA236}. In fact Proposition~\ref{c3agbasic16:component-orders} keeps
\(G^\rho\) closed whenever \(G^0\) is closed, without an
equal-characteristic assumption.
\end{proof}

\begin{proposition}[Fiber dimension along a section]
\label{c3agbasic17:dimension-semicontinuity}
Let \(S\) be any scheme and \(G\to S\) a group scheme locally
of finite type. Then \(s\mapsto\dim G_s\) is a finite,
nonnegative, upper semicontinuous integer-valued function.
More generally, the same conclusion holds for a locally finite-type
morphism \(f:X\to S\) with a section \(e\) satisfying
\(\dim_{e(s)}X_s=\dim X_s\) for every \(s\). If the morphism
is locally of finite presentation, this function is also locally
constructible.
\end{proposition}

\begin{proof}
Here \(\dim_x X_s\) means the dimension of arbitrarily small
open neighborhoods of \(x\) in the fiber, not the dimension
of its local ring. Chevalley's semicontinuity theorem states that
\(x\mapsto\dim_x X_{f(x)}\) is upper semicontinuous for a
locally finite-type morphism
\cite[Theorem~13.1.3, pp.~189--190]{EGAIVthree}.
Composing with the continuous section gives the general assertion.
This value is finite because the fiber is of finite type near
the point of the section. Under local finite presentation,
\cite[Proposition~9.9.1(i), pp.~88--90]{EGAIVthree} makes
the source function locally constructible; its pullback by a
scheme morphism remains locally constructible.

For a group over a field, all connected components have the same
finite dimension, and the local fiber dimension at every point
equals that number. One may pass to an algebraic closure and use
translations; the identity component is geometrically irreducible
and of finite type. These facts are
\cite[VI~A, Proposition~2.4 and Corollary~2.4.1;
VI~B, Lemma~1.5]{C3SGA3VI}. Thus the unit section satisfies
the required equality. This is exactly the section criterion of
\cite[VI~B, Proposition~4.1]{C3SGA3VI}; the arbitrary base
has not been replaced by a Noetherian base.
\end{proof}

\begin{proposition}[Dimension and openness on the identity component]
\label{c3agbasic17:dimension-openness}
Let \(S\) be locally Noetherian and \(G\to S\) a group scheme
locally of finite type. If the structure morphism is universally
open at every point of \(G^0\), then \(s\mapsto\dim G_s\)
is locally constant. More generally, for a group scheme locally
of finite presentation over an arbitrary scheme, the fiber
dimension is locally constant if and only if the structure
morphism is universally open at every point of \(G^0\).
\end{proposition}

\begin{proof}
We use the precise criterion of
\cite[VI~B, Proposition~4.2]{C3SGA3VI}. We give its mechanism,
including the stronger assertion about \(G^0\) as a subset,
which will be needed below. The two fiber hypotheses of that
criterion hold here: all local fiber dimensions equal the fiber
dimension, and the identity components are geometrically
irreducible. Neither commutativity nor separatedness over \(S\)
is needed.

First suppose that the morphism is universally open along
\(G_s^0\). For a generalization \(t\) of \(s\), apply
\cite[Proposition~14.3.13, pp.~208--209]{EGAIVthree} at the
generic point of \(G_s^0\). Its dimension inequality gives
\(\dim G_t\geq\dim G_s\). Proposition~\ref{c3agbasic17:dimension-semicontinuity}
gives the reverse inequality. The equality locus for
\(\dim G_s\) is locally constructible and contains every
generalization of \(s\), so it contains a neighborhood of
\(s\). This proves local constancy.

Conversely, suppose that the dimension is locally constant.
Dimension and the identity component commute with extension of
the residue field, so this assumption persists after every base
change. We may therefore work on any such base. We show that,
for an open neighborhood \(V\) of a point of \(G_s^0\),
the image of \(V\cap G^0\) contains a neighborhood of \(s\).
Every such \(V\) contains the generic point \(\eta_s\)
of \(G_s^0\).

Shrink to an affine base near \(s\). Choose an affine open
\(U\) containing the unit \(e(s)\), and shrink the base
so that the section lies in \(U\). Then \(U\to S\) is of
finite presentation. For each fiber, \(U\cap G_t^0\) is
nonempty and irreducible, and is precisely the connected
component of \(U_t\) containing its unit. Hence
\(U\cap G^0\) is locally constructible by
\cite[Proposition~9.7.12, p.~83]{EGAIVthree}.
Replace \(V\) by an affine neighborhood of \(\eta_s\)
inside \(V\cap U\). Chevalley's constructibility theorem
then makes the image of \(V\cap G^0\) locally constructible.

Let \(t\) be a generalization of \(s\), and let \(\eta_t\)
be the generic point of \(G_t^0\). Its closure \(Z\) in
\(G\), with the reduced induced structure, contains \(e(s)\):
it contains \(e(t)\), and the section specializes \(e(t)\)
to \(e(s)\). Put \(d=\dim G_s=\dim G_t\). Chevalley's
semicontinuity theorem applied to \(Z\to S\) gives
\[
 \dim_{e(s)}Z_s\geq \dim_{\eta_t}Z_t=d.
\]
Since \(Z_s\subset G_s\), a component of \(Z_s\) through
\(e(s)\) has dimension \(d\) and must be \(G_s^0\).
Thus \(\eta_s\) lies in the closure of \(\eta_t\), and
\(\eta_t\in V\cap G^0\). The constructible image contains
all generalizations of \(s\), hence a neighborhood of \(s\).

This proves that \(G^0\), as a subset, is universally open
over the base. This is the added clause~(iii) of the revised
Proposition~4.2, explicitly credited there to O.~Gabber. It
implies universal openness of \(G\) at every point of \(G^0\).
The argument proves the arbitrary-base, locally finite-presentation
equivalence. Over a locally Noetherian base, local finite type
already implies local finite presentation, giving the first
assertion. We require openness on the entire identity component;
openness solely at the unit point is not the corrected criterion.
\end{proof}

\begin{proposition}[The reduced prime-to-characteristic locus]
\label{c3agbasic17:sigma-reduced-open}
Let \(S\) be locally Noetherian, and let \(G\to S\) be a
commutative group scheme locally of finite type. Suppose that
all residue fields have the same characteristic exponent \(p\),
equal to \(1\) or a prime. If \(G^0\) is closed and
\(G\to S\) is universally open along \(G^\sigma\), then
the reduced induced closed subscheme on \(G^\sigma\) is
universally open over \(S\).
\end{proposition}

\begin{proof}
We separate the two liftings in the valuative argument of
\cite[Theorem~1.1(iii), pp.~224, 226--227]{C3FGA236}.
Proposition~\ref{c3agbasic16:component-orders} makes
\(G^\sigma\) and \(G^\rho\) closed. These fiberwise loci
commute, as subsets, with base change. Since \(G^0\subset
G^\sigma\), Proposition~\ref{c3agbasic17:dimension-openness}
also gives locally constant dimension and the stronger universal
openness of the subset \(G^0\).

Let \(Z\) be the reduced closed subscheme on \(G^\sigma\).
It is locally of finite type over \(S\). By the pointwise
trait criterion
\cite[Proposition~14.3.6, pp.~205--206]{EGAIVthree}, we need
to lift every generic generalization after every trait base
change, at every point of the special fiber of \(Z\).
Write the trait as \(T\), with points \(\eta,s\), and let
\(x\in G_s^\sigma\). Universal openness of \(G\to S\)
at \(x\) gives a generic generalization in \(G_T\).
After a further dominating trait, we may realize this
specialization by a section \(g\) through a point above
\(x\). This is the usual discrete-valuation realization of
a specialization in a locally Noetherian scheme
\cite[Proposition~7.1.9, p.~141]{c2ag05EGAII}, applied to
\(G_T\). A generalization constructed after this change maps
back to the required generalization, so it suffices to work
with this section.

Because \(G^\tau\) is open, \(g(\eta)\) has finite
component order. If \(p=1\), then \(G^\sigma=G^\tau\)
and the generic generalization already belongs to \(Z\).
Suppose \(p>1\), and write
\[
 \nu(g(\eta))=p^h m,\qquad (m,p)=1.
\]
Choose integers \(a,b\) with \(ap^h+bm=1\) and put
\(g_1=[ap^h]g\), \(g_2=[bm]g\). Then
\(g=g_1+g_2\), with \(g_1(\eta)\in G^\sigma\) and
\(g_2(\eta)\in G^\rho\). Closedness gives the same
memberships at \(s\). Since \(g(s)\) and \(g_1(s)\)
belong to \(G_s^\sigma\), we obtain
\[
 g_2(s)\in G_s^\sigma\cap G_s^\rho=G_s^0.
\]

The stronger subset assertion established in
Proposition~\ref{c3agbasic17:dimension-openness} supplies a
generalization \(z\in G_\eta^0\) of \(g_2(s)\).
Translation by the section \(g_1\) sends \(z\) to a
generalization of \(g(s)\) lying in \(G_\eta^\sigma\).
This proves the trait criterion for \(Z\to S\). Its base
changes need not be reduced: their underlying spaces are the
inverse images of \(G^\sigma\), which is exactly what the
criterion uses. No hypothesis on openness of power maps has
been introduced. The second lifting is justified by the
revised SGA~3 criterion, rather than by an unstated section
inside \(G^0\).
\end{proof}

\begin{proposition}[Density in prime-to-characteristic torsion components]
\label{c3agbasic17:torsion-density}
Let \(k\) be algebraically closed of characteristic exponent
\(p\), and let \(G\) be a commutative group scheme locally
of finite type over \(k\). Let \(n>1\) be prime to \(p\).
If \(G^0\) contains no subgroup scheme isomorphic to
\(\mathbf G_a\), then
\[
 \bigcup_{h\geq0}|\ker[n^h]|
 \quad\hbox{is dense in}\quad
 \bigcup_{h\geq0}[n^h]^{-1}(G^0).
\]
\end{proposition}

\begin{proof}
This is the density assertion explicitly used in
\cite[proof of Corollary~1.5, p.~228]{C3FGA236}. We give the
structural argument in full: first the identity component,
then its torsion-component translates.

The reduced group \(E=(G^0)_{\mathrm{red}}\) is smooth,
connected and of finite type; it has the same points and
underlying topology as \(G^0\)
\cite[Proposition~1.26 and Corollary~1.39]{C3MilneAG2017}.
The Barsotti--Chevalley theorem expresses \(E\) as an
extension of an abelian variety \(A\) by a smooth connected
affine group \(N\). As \(N\) is commutative, its affine
structure theorem separates a torus from a connected
unipotent group. A nontrivial connected unipotent group
contains \(\mathbf G_a\); thus the hypothesis forces
\(N=T\) to be a torus
\cite[Theorem~8.27, Corollaries~16.15 and~14.55]{C3MilneAG2017}.
The affine theorem is applied only to \(N\).

On \(\mathbf G_m\), the union of the \(n^h\)-torsion
points is infinite, so no nonzero Laurent polynomial vanishes
on it. Induction on the number of variables proves density
on a torus; each finite tuple of such roots is killed by a
common power of \(n\).

For \(A\) of dimension \(g\), let \(B\) be the reduced
closure of its \(n\)-primary torsion. It is a subgroup:
translation by a torsion point preserves the closure, and
then, for a point \(b\) in the closure, the closed set of
\(a\) with \(a+b\in B\) contains the torsion and therefore
contains \(B\). Inversion is treated in the same way.
Let \(c\) be the number of components of \(B\) and
\(d=\dim B^0\). The connected reduced proper group \(B^0\)
is an abelian variety. If a component of \(B\) meets
\(A[n^h]\), that intersection is a coset of \(B^0[n^h]\).
The prime-to-characteristic torsion count therefore gives
\[
 n^{2hg}=\#A[n^h]\leq c\,n^{2hd}
 \qquad(h\geq0)
\]
\cite[I, Theorem~7.2 and Remark~7.3, pp.~33--34]{C3MilneAV}.
Letting \(h\) grow gives \(d=g\), and hence \(B=A\).

In \(0\to T\to E\to A\to0\), every point of
\(A[n^h]\) lifts to \(E[n^h]\): lift it arbitrarily and
subtract an \(n^h\)-division point in \(T\) of its
\(n^h\)-multiple. The closure of the torsion in \(E\)
contains \(T\) and has closed image in \(A\)
\cite[Proposition~1.68]{C3MilneAG2017}. That image contains
the dense torsion of \(A\), so it is all of \(A\); the
closure is therefore \(E\).

Finally, take a component whose class is killed by \(n^r\)
and choose \(g\) on it. Multiplication by \(n^r\) is
surjective on \(E(k)\), by the torus and abelian variety
cases. Choose \(a\in E(k)\) with
\([n^r]a=[n^r]g\). The point \(g-a\) is actual
\(n\)-primary torsion. Translating the dense torsion of
\(G^0\) by this point gives density on the chosen component.
The union of these components is exactly the stated union
of inverse images, proving the assertion even when \(G\)
has infinitely many components.
\end{proof}

\begin{corollary}[Openness on prime-to-characteristic components]
\label{c3agbasic17:component-openness}
Let \(S\) be locally Noetherian and let \(G\to S\) be a
commutative group scheme locally of finite type. Suppose that
all residue fields have the same characteristic exponent
\(p\), equal to \(1\) or a prime. Let \(n>1\) be prime
to \(p\), assume that \([n]:G\to G\) is universally
open, and assume that every geometric identity component
contains no subgroup scheme isomorphic to \(\mathbf G_a\).
Then \(G\to S\) is universally open along
\[
 \bigcup_{h\geq0}G^{(n^h)},\qquad
 G^{(n^h)}=[n^h]^{-1}(G^0),
\]
and \(s\mapsto\dim G_s\) is locally constant.

If every \([n]\) with \(n>1\) prime to \(p\) is
universally open, then \(G\to S\) is universally open
along \(G^\sigma\). If also \(G^0\) is closed, the
reduced induced closed subscheme on \(G^\sigma\) is
universally open over \(S\).

For the fixed-\(n\) conclusion and the local constancy
of dimension, equal characteristic is unnecessary: it
suffices that \(n\) is invertible on \(S\).
\end{corollary}

\begin{proof}
On each geometric fiber, invertibility of \(n\) permits
Proposition~\ref{c3agbasic17:torsion-density}. Every iterate
\([n^h]\) is universally open. Its kernel, being the
base change by the unit section, is universally open over
the base. Proposition~\ref{c3agbasic16:dense-kernels}
therefore makes \(G\to S\) universally open along the
displayed union. It contains \(G^0\), so
Proposition~\ref{c3agbasic17:dimension-openness} gives local
constancy of dimension. This argument only uses invertibility
of \(n\) on the base, and hence proves the final clause too.

In equal characteristic, every point of \(G^\sigma\)
has a finite component order prime to \(p\). If that order
is greater than one, take it for \(n\); if the order is
one, choose any \(n>1\) prime to \(p\). Thus the
fixed-\(n\) loci, as \(n\) varies, cover \(G^\sigma\).
The preceding argument proves openness at all those points.
When \(G^0\) is closed,
Proposition~\ref{c3agbasic17:sigma-reduced-open} gives
the final reduced-locus assertion.

All these conclusions are already in
\cite[Corollary~1.5 and proof, pp.~227--228]{C3FGA236}.
Its first sentence explicitly assumes an invertible integer;
the fixed-\(n\) clause is not a new removal of a hypothesis
from Grothendieck's statement.
\end{proof}

\subsection{Local properness, openness and smoothness}
\label{c3agbasic18:section}

We use Grothendieck's local properness and openness arguments in FGA,
Expos\'e~236, Lemma~1.3, Remark~1.6 and Corollaries~1.8 and~1.10
\cite{C3FGA236}, together with their precise forms in EGA~IV,
written with Dieudonn\'e \cite{EGAIVthree}.
For a morphism which is only locally of finite type, we make the
finite-type reduction around the whole marked proper component.
We then explain the descent needed when the marking is available
only étale locally.

\begin{proposition}[Properness near a marked component]
\label{c3agbasic18:proper-component-neighbourhood}
Let \(S\) be locally Noetherian, let \(f:X\to S\) be separated
and locally of finite type, and let \(e:S\to X\) be a section.
For \(t\in S\), let \(X_t^0\) be the connected component of
\(X_t\) containing \(e(t)\), and put
\[
 X^0=\bigcup_{t\in S}|X_t^0|.
\]
Fix \(s\in S\). If \(X_s^0\) is proper over \(\kappa(s)\),
there is an open neighborhood \(U\subset S\) of \(s\) such
that \(X^0\cap|X_U|\) is closed in \(X_U\). Its reduced
induced closed subscheme is proper over \(U\).
The finite-type neighborhood used in the argument can be chosen
around the entire proper component even when \(X\) is only
locally of finite type.

The same conclusion holds if the section is available only
after a surjective étale base change, provided the selected
geometric components agree under the two projections of the
overlap. In this assertion \(X^0\) denotes the descended
family of selected components.
\end{proposition}

\paragraph{Proof outline.}
We first place the proper special component in a finite-type
open subscheme. Over a henselian local base we lift it to a
proper open and closed subscheme, and descend that subscheme
to an étale neighborhood. Separatedness makes the resulting
proper open also closed in the original \(X\). We can therefore
apply the proper marked-component result without losing any
part of a neighboring selected component.

\begin{proof}
We work over an affine neighborhood of \(s\). The proper
component \(C=X_s^0\) is quasi-compact, so finitely many affine
opens of \(X\) cover it. Their union \(V\) is quasi-compact.
Since \(X\to S\) is separated and locally of finite type,
\(V\to S\) is separated and of finite type, hence of finite
presentation over the Noetherian base
\cite[Tag 01TX]{Stacks}. After shrinking the base we also
have \(e(S)\subset V\). The component \(C\) is open and
closed in \(V_s\): locally Noetherian spaces are locally
connected, and \(V_s\) contains the whole component.

Put \(A=\mathcal O_{S,s}^{\,h}\). Its residue field is
\(\kappa(s)\). The proper-component lifting lemma for a
henselian pair gives an open and closed subscheme
\(P_h\subset V_A\), proper over \(A\), whose closed fiber
is \(C\) \cite[Tags 04GN and 0CT9]{Stacks}.
We use here the induced component scheme; properness is
unchanged by passing to its reduction. The inverse image of
\(P_h\) under the section contains the closed point of the
local base and is open, so the section factors through \(P_h\).

The henselization is the limit of affine étale neighborhoods
of \(s\). Finite-presentation descent, followed by descent of
the open-immersion and properness properties, therefore gives
an affine étale neighborhood \(T\to S\) and a proper
open subscheme \(P\subset V_T\) inducing \(P_h\).
These applications are made to the quasi-compact,
quasi-separated finite-presentation schemes just constructed,
as required by the limit statements
\cite[Tags 01ZM, 081D, 0EUU and 081F]{Stacks}.
We shrink \(T\) around its selected point so that the section
factors through \(P\).

We now return to the original ambient scheme \(X_T\).
The \(T\)-morphism \(P\to X_T\) is proper because \(P\to T\)
is proper and \(X_T\to T\) is separated
\cite[Tag 01W6]{Stacks}. Indeed, it factors as its closed
graph followed by the proper projection
\(P\times_T X_T\to X_T\).
Since this morphism is also an open immersion, \(P\) is open
and closed in \(X_T\). Each connected component of a fiber
of \(X_T\) meeting the section is consequently contained
in \(P\), and is exactly the component selected by the
section in the corresponding fiber of \(P\).

Proposition~\ref{c3agbasic16:proper-component}, applied to
the proper morphism \(P\to T\), shows that the union \(E_T\)
of these components is closed in \(P\), with proper reduced
induced subscheme. It is also closed in \(X_T\).
This is the proper case of Grothendieck's argument in
\cite[Lemma~1.3, p.~225]{C3FGA236}; its precise general
criterion is \cite[15.7.8--15.7.9, pp.~245--247]{EGAIVthree}.

Let \(U\) be the open image of \(T\to S\). We may use a
quasi-compact such neighborhood, so \(T\to U\) is fpqc.
Formation of the component through a section commutes with
arbitrary base change \cite[Tags 055L--055M]{Stacks}.
Thus \(E_T\) is the inverse image of \(X^0\cap|X_U|\).
Closedness descends along the surjective flat quasi-compact
map \(X_T\to X_U\) \cite[Tag 02JY]{Stacks}.
Let \(Z\) be the reduced induced closed subscheme of \(X_U\)
with that support. Its pullback to \(T\) is the reduced
closed subscheme on \(E_T\), because an étale base change
of a reduced scheme is reduced. This pullback is proper over
\(T\), and properness is fpqc local on the base
\cite[Tag 02L1]{Stacks}. Hence \(Z\to U\) is proper.

Finally suppose the marking is given only after a surjective
étale map. We apply the argument just given on an affine
étale neighborhood of a point over \(s\). The hypothesis
on both projections says that the two inverse images of its
selected component locus agree on the overlap. The resulting
closed subset therefore descends. The two reduced closed
subschemes also agree: their pullbacks are reduced and have
the same support. We again descend properness fpqc locally.
This proves the asserted étale-local version, without
requiring a global section.
\end{proof}

\begin{proposition}[Component loci in characteristic zero]
\label{c3agbasic18:characteristic-zero}
Let \(S\) be locally Noetherian with all residue fields of
characteristic zero, and let \(G\to S\) be a commutative
group scheme locally of finite type. Then
\[
 G^\tau=G^\sigma\quad\text{is open in }G,
 \qquad G^0=G^\rho.
\]
If \(G\to S\) is separated and every \(G_s^0\) is proper
over \(\kappa(s)\), then \(G^0\) is closed in \(G\), its
reduced induced closed subscheme is proper over \(S\), and
\(G^\tau\) is open and closed in \(G\).

Independently, suppose that \([n]:G\to G\) is universally
open for every \(n>1\). Then \(G^0\) is open in \(G\).
If, in addition, every geometric identity component contains
no subgroup scheme isomorphic to \(\mathbf G_a\), then
\(G^\tau\to S\) is universally open. If moreover \(S\)
is reduced, \(G^\tau\to S\) is smooth.
\end{proposition}

\begin{proof}
We connect the earlier results exactly as in Grothendieck's
Corollary~1.10 \cite[p.~230]{C3FGA236}.
The characteristic exponent is \(1\). Every positive component
order is prime to \(1\), and the only power of \(1\) is \(1\).
The two equalities follow from the definitions, while
Proposition~\ref{c3agbasic16:torsion-open} gives openness
of \(G^\tau\).

Under the separatedness and proper-component hypotheses,
Proposition~\ref{c3agbasic18:proper-component-neighbourhood}
applies to the unit section at every point of the base.
Closedness and properness of the reduced locus are local
on the base, so \(G^0\) is closed and proper in the stated
sense. Proposition~\ref{c3agbasic16:component-orders} then
makes \(G^\tau\) closed as well as open.

For the separate power-map assertion we apply
Proposition~\ref{c3agbasic16:primary-open} with exponent \(1\);
the map \([1]\) is the identity, and all the other required
maps are open by hypothesis. Thus \(G^\rho=G^0\) is open.
When the geometric identity components contain no
\(\mathbf G_a\), Corollary~\ref{c3agbasic17:component-openness}
makes \(G\to S\) universally open along \(G^\sigma=G^\tau\).
Since \(G^\tau\) is an open subscheme of \(G\), its structure
morphism is universally open. This step uses no properness
or closedness assumption on \(G^0\).

Cartier's characteristic-zero smoothness theorem says that
every fiber of \(G\to S\) is smooth
\cite[Tag 047N]{Stacks}. Suppose now that \(S\) is reduced.
At each point of \(G^\tau\), the geometric reducedness and
universal-openness hypotheses of
Proposition~\ref{known-ag-ega-open-reduced-flat} hold, so the
structure morphism is flat there. It is locally of finite
presentation over the locally Noetherian base
\cite[Tag 01TX]{Stacks}. Flatness and smoothness of the
fiber give smoothness at the point
\cite[Tag 01V9, equivalence of (1) and (2)]{Stacks}.
This proves the final assertion.
\end{proof}

\begin{remark}[Universal openness, traits and a historical qualification]
\label{c3agbasic18:valuative-openness}
Let \(f:X\to S\) be locally of finite presentation.
It is universally open if and only if generalizations lift
after every base change: for every \(S'\to S\), every
\(x'\in X_{S'}\), and every generalization \(s_1'\) of
the image of \(x'\), there is a generalization of \(x'\)
mapping to \(s_1'\).
Over a locally Noetherian base this yields the valuative
test by traits: a failure of the required lifting can be
detected after a suitable base change by the spectrum of
a discrete valuation ring.

In particular, a vertical irreducible component in a locally
Noetherian base change obstructs universal openness. Here
vertical means that the component is contained over a proper
closed subset of a corresponding irreducible component of the
base. An open neighborhood of its generic point then has
image which is not a neighborhood of the image point.
The generalization-lifting criterion is the precise statement
when a simpler component formulation needs additional hypotheses.

Under their stated hypotheses,
Proposition~\ref{c3agbasic17:sigma-reduced-open} and
Corollary~\ref{c3agbasic17:component-openness} give the proved
universal-openness statements for the prime-to-characteristic
component locus. In FGA, Remark~1.6, the parenthetical
suggestion that the full torsion-component locus is
\emph{most often} universally open concerns
\(\operatorname{Pic}_{X/S}^{\tau}\). It is tentative and supplies no theorem about the full torsion locus here.
\end{remark}

\paragraph{Proof of the criterion and explanation of the qualification.}
We use \cite[Tags 01U1 and 040F]{Stacks} and work locally
with affine opens in the source and target.
An open morphism of schemes lifts generalizations. Conversely,
for a locally finitely presented morphism, images of
quasi-compact opens are locally constructible. Lifting
generalizations makes those images stable under generalization,
and the constructible-set criterion makes them open.
The argument applies after every base change, proving the
equivalence with universal openness.

For clarity, the exact trait test over a locally Noetherian
base is the following. For every \(T=\operatorname{Spec}R\to S\),
where \(R\) is a discrete valuation ring with closed point
\(t\) and generic point \(\eta\), each point of \((X_T)_t\)
must admit a generalization in \((X_T)_\eta\). Equivalently,
every irreducible component of \(X_T\) must dominate \(T\).
These are the pointwise and global forms of
\cite[Proposition~14.3.6 and Corollary~14.3.7,
pp.~205--206]{EGAIVthree}.
In proving sufficiency, we first test finite-type base changes
of the locally Noetherian base, realize a specialization by
a trait, and project a lift back to that base change.
The finite-presentation limit criterion then gives arbitrary
base changes. Thus the DVR specialization lemma
\cite[Tag 054F]{Stacks} is used in its locally Noetherian
setting, rather than applied to an arbitrary non-Noetherian
base change.

We also spell out the vertical-component obstruction.
Let \(\xi\) be the generic point of such a component \(C\).
Inside an affine Noetherian neighborhood of \(\xi\), we
remove the other finitely many irreducible components.
The remaining open neighborhood of \(\xi\) lies in \(C\).
Its image misses the generic point of the indicated base
component, although that generic point is a generalization
of \(f(\xi)\). The image is therefore not a neighborhood
of \(f(\xi)\). The exact converse component test, when
needed, is \cite[Proposition~14.3.2, p.~204]{EGAIVthree}.

Finally, \cite[Remark~1.6, p.~228]{C3FGA236} discusses the Picard
scheme and proves no assertion for its full torsion locus
in that parenthesis. The prime-to-characteristic conclusion
comes from Corollary~1.5 and the preceding proved results.
We do not use the tentative parenthesis in an argument.

\begin{corollary}[Smoothness along an open part of a smooth fiber]
\label{c3agbasic18:smooth-fibre}
Let \(f:X\to S\) be locally of finite type, with \(S\)
locally Noetherian. Let \(s\in S\), and let \(U\subset X_s\)
be open. Suppose that \(f\) is universally open along \(U\),
that \(X_s\) is smooth over \(\kappa(s)\), and that
\(\mathcal O_{S,s}\) is reduced. Then \(f\) is flat and
smooth at every point of \(U\).
It suffices that \(X_s\) be smooth at the points of \(U\).
\end{corollary}

\begin{proof}
We fix \(x\in U\). Every generic point of an irreducible
component of \(X_s\) containing \(x\) belongs to \(U\),
because \(U\) is open in the fiber. Hence \(f\) is universally
open at all those generic points. Smoothness of the fiber
at \(x\) implies geometric reducedness there, so
Proposition~\ref{known-ag-ega-open-reduced-flat}, namely
\cite[Corollary~15.2.3, pp.~226--227]{EGAIVthree},
gives flatness at \(x\).

The morphism is locally of finite presentation
\cite[Tag 01TX]{Stacks}. The pointwise smoothness criterion
\cite[Tag 01V9]{Stacks}, whose algebraic proof is
\cite[Tag 00TF]{Stacks}, now gives smoothness at \(x\).
We used smoothness of \(X_s\) only at the chosen point;
thus the final weaker hypothesis suffices.
This is the argument underlying
\cite[Corollary~1.8 and its preceding paragraph, p.~229]{C3FGA236},
where Grothendieck explicitly explains that the flatness
criterion is independent of a group structure.
\end{proof}

\subsection{The open identity component}
\label{c4agbasic19:identity-section}

Grothendieck's identity-component criterion in FGA,
Expos\'e~236, Corollary~1.7 \cite{C3FGA236}, follows from
the component-neighborhood and pointwise flatness criteria of
EGA~IV \cite[15.6.4 and 15.2.3]{EGAIVthree}.
The latter criteria do not require a commutative group.

\begin{corollary}[Openness and smoothness of the identity component]
\label{c4agbasic19:identity-component}
Let \(S\) be locally Noetherian and let \(G\to S\) be a group
scheme locally of finite type. Write \(G^0\) for the union
of the connected components of the fibers containing their
identity elements. Suppose that \(G\to S\) is universally
open at every point of \(G^0\), and that every fiber \(G_s\)
is smooth over \(\kappa(s)\). Then \(G^0\) is open in \(G\).
If \(S\) is reduced, the induced morphism \(G^0\to S\) is smooth.
\end{corollary}

\begin{proof}
Apply the component-neighborhood criterion to the identity
section at each \(s\). The smooth fiber is geometrically
reduced, so the union of the selected components contains
a neighborhood of each \(G_s^0\). Their union is open.
This is also Proposition~\ref{c3agbasic16:component-neighbourhood}.
If \(S\) is reduced, apply the pointwise flatness criterion
at a point of \(G_s^0\). The generic points of the fiber
components through that point still lie in the open
component \(G_s^0\), where universal openness holds.
The reduced local base and the smooth fiber therefore give
flatness; local finite presentation and the smooth-fiber
criterion give smoothness. Equivalently, apply
Corollary~\ref{c3agbasic18:smooth-fibre}.
\end{proof}

The reduced-base hypothesis is necessary. The editors' note~(31)
to Bertin's SGA~3, Expos\'e~VI~B, Corollary~4.4
\cite{C3SGA3VI} gives
\(A=k[\epsilon]/(\epsilon^2)\) and the additive subgroup
\(G=\operatorname{Spec}A[x]/(\epsilon x)\).
Its geometric fiber is an affine line, hence smooth and connected.
After any base change \(A\to R\), quotienting by the nilpotent
\(\epsilon\) identifies the underlying projection with
\(\mathbb A^1_{R/\epsilon R}\to\operatorname{Spec}(R/\epsilon R)\);
thus \(G\to\operatorname{Spec}A\) is universally open.
Nevertheless, for \(B=A[x]/(\epsilon x)\), the class of \(x\)
lies in \(\ker(\epsilon:B\to B)\) but not in \(\epsilon B\),
contradicting the equality required for a flat \(A\)-module.
Thus \(G\) is not flat over \(A\).

\subsection{Reduction and rational sections}
\label{c4agbasic19:reduction-section}

The two-factor reduction comparison is due to Grothendieck
and Dieudonn\'e \cite[I, 5.1.7--5.1.8, p.~129]{C2AGBasic02EGAI}.
The same nil-ideal construction gives the following
set-indexed formulation whenever the ambient product exists.

\begin{proposition}[Products of reductions]
\label{c4agbasic19:products-reductions}
Let \((X_i\to S)_{i\in I}\) be a nonempty set-indexed
family whose product \(P=\prod_{S,i\in I}X_i\) exists
as a scheme. Both products
\[
 Q=\prod_{S,i\in I}(X_i)_{\mathrm{red}},
 \qquad
 \prod_{S_{\mathrm{red}},i\in I}(X_i)_{\mathrm{red}}
\]
exist and are canonically the same scheme. The natural
map \(Q\to P\) is a closed immersion and a universal
homeomorphism. Consequently \(Q_{\mathrm{red}}\) and
\(P_{\mathrm{red}}\) are canonically isomorphic.
\end{proposition}

\begin{proof}
For the projection \(p_i:P\to X_i\), let
\(\mathcal I_i\subset\mathcal O_P\) be the image of the
pullback of the nilradical ideal of \(X_i\), and put
\(\mathcal I=\sum_{i\in I}\mathcal I_i\).
Pullbacks, images and arbitrary sums of quasi-coherent
modules on a scheme are quasi-coherent, so \(\mathcal I\)
defines a closed subscheme \(Q\subset P\).
Every element of a stalk of \(\mathcal I\) is a finite
sum of multiples of nilpotents. It is therefore nilpotent:
if the summands have respective nilpotence exponents
\(n_1,\ldots,n_r\), the power of exponent
\(1+\sum_j(n_j-1)\) of their sum is zero.
This argument also applies after any base change.
Thus \(Q\to P\) is universally a surjective closed
immersion, hence a universal homeomorphism.

A morphism \(T\to P\) factors through \(Q\) exactly when
every composite \(T\to X_i\) kills the nilradical of
\(X_i\), or equivalently factors through
\((X_i)_{\mathrm{red}}\). This proves the first product
property without any finiteness assumption on \(I\).
Every map from a reduced scheme to \(S\) factors through
\(S_{\mathrm{red}}\) \cite[Tag 0356]{Stacks}. Since
\(I\ne\varnothing\), the resulting structural map of a
compatible family factors through \(S_{\mathrm{red}}\)
by using any one factor. The factorization is unique
because \(S_{\mathrm{red}}\to S\) is a monomorphism.
This proves the second product property.
Finally, quotienting a ring by a nil ideal does not
change its reduced quotient; apply this locally on \(P\).
\end{proof}

Serre identifies regular functions with the intersection
of the local rings in FAC, II, \S1, no.~36, p.~230
\cite{C2AGBasic02FAC}; EGA gives this identity for integral
preschemes \cite[I, (8.2.1.1), p.~165]{C2AGBasic02EGAI}.
The same local-representative argument works with arbitrary
torsion-free quasi-coherent coefficients.

\begin{proposition}[Rational sections as intersections of stalks]
\label{c4agbasic19:rational-sections}
Let \(X\) be an integral scheme with generic point \(\eta\),
let \(U\subset X\) be nonempty open, and let \(\mathcal F\)
be a torsion-free quasi-coherent \(\mathcal O_X\)-module.
Let \(E\subset U\) have the property that every point
of \(U\) has a specialization in \(E\). Then, inside
\(\mathcal F_\eta\),
\[
 \Gamma(U,\mathcal F)=\bigcap_{x\in E}\mathcal F_x.
\]
In particular, inside the function field \(R(X)\),
\[
 \Gamma(U,\mathcal O_X)=\bigcap_{x\in U}\mathcal O_{X,x}.
\]
\end{proposition}

\begin{proof}
On an affine open \(\operatorname{Spec}(A)\subset X\),
the module \(M\) representing \(\mathcal F\) is torsion
free, so \(M\) and its localizations inject into
\(M\otimes_A\operatorname{Frac}(A)\)
\cite[Tags 0AXR and 0AXS]{Stacks}.
An affine cover therefore identifies every stalk, and
the sections on every nonempty open, with submodules
of \(\mathcal F_\eta\).
If \(x\) is a specialization of \(y\), the
generalization map gives
\(\mathcal F_x\subset\mathcal F_y\) inside this common
generic stalk. An element in the displayed intersection
thus lies in \(\mathcal F_y\) for every \(y\in U\).

Choose around each \(y\) a local section representing
this germ. On every nonempty overlap two such sections
have the same generic germ. The injectivity just proved
makes them equal there, so they glue to a section on
\(U\). The converse inclusion follows by taking germs.
No coherence, finite-generation or separatedness
hypothesis was used.
\end{proof}

\subsection{Finite covers and their fundamental groups}
\label{c4agbasic19:covers-section}

The comparison over \(\mathbf C\) is the Riemann
existence theorem. We use Mich\`ele Raynaud's
exposition from Grothendieck's unpublished notes in
SGA~1, XII \cite{C2AGBasic02SGA1XII}.
Grothendieck had already explained the descent that
removes normality in FGA, Expos\'e~190, \S3,
pp.~308--309 \cite{C4FGA190}; the subsequent discussion
on pp.~309--310 concerns topological invariance.
For a scheme which is not separated, its analytification
is understood by gluing analytic open charts, and need
not have a Hausdorff underlying space.

\begin{theorem}[Riemann existence]
\label{c4agbasic19:riemann-existence}
Let \(X\) be a scheme locally of finite type over
\(\mathbf C\). Analytification is an equivalence
between schemes finite étale over \(X\) and analytic
spaces finite étale over \(X^{\mathrm{an}}\).
Equivalently, these are the finite topological covering
spaces of \(X(\mathbf C)\).
\end{theorem}

\begin{proof}[Proof idea and source]
This is SGA~1, XII, Theorem~5.1, pp.~332--336
\cite{C2AGBasic02SGA1XII}, with exactly the stated
locally finite-type scope. Full faithfulness identifies
the connected components which describe morphisms
between finite covers. Essential surjectivity is local
on \(X\), so one reduces to an affine scheme.
Nilpotent invariance, effective descent from the
normalization, and extension from a regular open
reduce to the regular case; compactification,
resolution and analytic extension of finite covers
finish the argument. Full faithfulness glues the
local algebraizations on arbitrary overlaps.
Thus neither quasi-compactness nor separatedness is
added to the theorem. A finite topological cover
has the unique analytic structure obtained by pulling
back the charts of \(X^{\mathrm{an}}\).
\end{proof}

\begin{corollary}[Profinite comparison]
\label{c4agbasic19:complex-fundamental-group}
Let \(X\) be a connected scheme locally of finite
type over \(\mathbf C\), and let \(x\in X(\mathbf C)\).
For the corresponding geometric point \(\bar x\),
there is a canonical isomorphism
\[
 \widehat{\pi_1^{\mathrm{top}}(X(\mathbf C),x)}
 \ \xrightarrow{\ \sim\ }\ \pi_1(X,\bar x).
\]
\end{corollary}

\begin{proof}
The preceding equivalence identifies the two fiber
functors at \(x\). Finite topological covers are finite
monodromy sets, so their fiber-functor automorphism
group is the profinite completion of the topological
fundamental group. This is precisely SGA~1, XII,
Corollary~5.2, p.~337 \cite{C2AGBasic02SGA1XII}.
\end{proof}

The arithmetic comparison below applies the
geometrically connected exact sequence of the
Stacks Project \cite[Tag 0BTX]{Stacks} after making
the field of definition of one geometric component
explicit. The descent of a finite clopen partition,
including the purely inseparable step, is part of
the argument.

\begin{proposition}[The stabilizer of a geometric component]
\label{c4agbasic19:component-stabilizer}
Let \(k\) be a field with algebraic closure \(\bar k\),
and let \(X\) be a connected quasi-compact
quasi-separated \(k\)-scheme. Suppose that
\(X_{\bar k}\) has finitely many connected components,
all open and closed. Choose
\(\bar x\in X(\bar k)\), let \(C\) be its geometric
connected component, and let \(H\subset G_k\) be the
stabilizer of \(C\), where
\(G_k=\pi_1(\operatorname{Spec}(k),\operatorname{Spec}(\bar k))\).
Then \(H\) is open, it is the image of
\(\pi_1(X,\bar x)\to G_k\), and there is a short
exact sequence
\[
 1\longrightarrow\pi_1(C,\bar x)
 \longrightarrow\pi_1(X,\bar x)
 \longrightarrow H\longrightarrow1.
\]
In particular this holds for every connected
finite-type \(k\)-scheme.
\end{proposition}

\begin{proof}
Let \(k^s\subset\bar k\) be a separable closure.
The map \(X_{\bar k}\to X_{k^s}\) is a universal
homeomorphism, so it identifies their clopen
components. Put \(A=\Gamma(X,\mathcal O_X)\).
Flat base change for the quasi-compact
quasi-separated scheme \(X\) gives
\[
 \Gamma(X_{k^s},\mathcal O)=A\otimes_k k^s
\]
\cite[Tag 02KH]{Stacks}.
The finitely many idempotents of the component
partition lie in \(A\otimes_k L\) for a finite
Galois extension \(L/k\) in \(k^s\).
Their idempotent, orthogonality and sum-to-one
identities already hold there by faithful flatness.
Thus the partition descends to \(X_L\).
The Galois action on its components factors through
\(\operatorname{Gal}(L/k)\), so the stabilizer \(H\)
is open.

This action is transitive. Otherwise the idempotent
of a nonempty proper union of orbits would be
Galois invariant and would descend to a nontrivial
idempotent of \(A\), contradicting connectedness
of \(X\). This is the clopen form of Galois descent
\cite[Tag 038B]{Stacks}, applied over the separable
closure, after the purely inseparable step above.

Set \(k'=(k^s)^H\). The idempotent of the chosen
component is \(H\)-invariant, hence lies in
\(A\otimes_k k'\). It defines an open and closed
subscheme \(X'\subset X_{k'}\) whose base change
to \(\bar k\) over \(k'\) is \(C\).
Viewed as a \(k\)-scheme, \(X'\) maps to \(X\).
After base change over \(k\) to \(\bar k\), its
source is the disjoint union of the conjugates
of \(C\), one for each coset of \(H\).
Transitivity identifies these, once each, with
all the components of \(X_{\bar k}\).
The map is therefore an isomorphism after this
faithfully flat base change and hence an isomorphism
\cite[Tag 02L4]{Stacks}.

Consequently \(X\) has the \(k'\)-structure \(X'\),
which is geometrically connected. The scheme \(X'\)
is quasi-compact and quasi-separated, being clopen
in \(X_{k'}\). Apply the geometrically connected
exact sequence \cite[Tag 0BTX]{Stacks} to \(X'/k'\).
The chosen embedding \(k'\subset\bar k\) identifies
\(G_{k'}\) with \(H\subset G_k\); this gives the
asserted sequence and the asserted image.
For finite-type \(X/k\), geometric components are
finite and clopen because \(X_{\bar k}\) is Noetherian.
\end{proof}

\begin{proposition}[Surjectivity from the structure sheaf]
\label{c4agbasic19:pushforward-surjectivity}
Let \(f:X\to S\) be a morphism of connected schemes.
If the natural map
\[
 \mathcal O_S\longrightarrow f_*\mathcal O_X
\]
is an isomorphism, then, for every geometric point
\(\bar x\) of \(X\) with image \(\bar s\), the map
\[
 \pi_1(X,\bar x)\longrightarrow\pi_1(S,\bar s)
\]
is surjective. This includes the quasi-compact
quasi-separated case and, in particular, the proper
case, with the same structure-sheaf condition.
\end{proposition}

\begin{proof}
We use Grothendieck's argument in FGA,
Expos\'e~182, Lemma~4, p.~212 \cite{C4FGA182}.
Let \(p:S'\to S\) be a connected finite étale
cover and put \(X'=X\times_S S'\), with projection
\(q:X'\to X\). The algebra
\(\mathcal E=p_*\mathcal O_{S'}\) is finite locally
free, and \(q_*\mathcal O_{X'}=f^*\mathcal E\).
The finite locally free projection formula gives
\[
 \mathcal E\otimes_{\mathcal O_S}f_*\mathcal O_X
 \xrightarrow{\ \sim\ } f_*f^*\mathcal E
\]
\cite[Tag 01E8]{Stacks}.
For degree zero this is checked on an open set
where \(\mathcal E\) is finite free: direct image
commutes with finite direct sums. The natural map
\(\mathcal E\to f_*f^*\mathcal E\) is an algebra
homomorphism, and the displayed module isomorphism
and the hypothesis make it an algebra isomorphism.
Consequently
\[
 \Gamma(S',\mathcal O_{S'})
 \ \simeq\ \Gamma(X',\mathcal O_{X'})
\]
as rings. A disconnection of the nonempty scheme
\(X'\) would give a nontrivial idempotent on the
right and hence on the left, contradicting
connectedness of \(S'\).
Every connected finite étale cover therefore
stays connected after pullback. The connected-cover
criterion \cite[Tag 0BN6]{Stacks} proves surjectivity.
\end{proof}

\section{Finite covers, tame specialization, and infinitesimal quotients}

Grothendieck's Stein-factorization arguments connect finite covers on a
proper family to covers on its base.  We first make this connection
explicit, then recall the tame specialization theorems and their
applications to curves.  The last part treats the infinitesimal
geometry of quotient and Picard functors.

\begin{lemma}[Detecting an unramified cover after pullback]
\label{c4agbasic20:detect-etale}
Let \(f:X\to S\) be quasi-compact, quasi-separated and universally
closed, and suppose that the natural map
\(\mathcal O_S\to f_*\mathcal O_X\) is an isomorphism.  Let
\(p:T\to S\) be finite and unramified.  If
\(X\times_S T\to X\) is étale at every point lying over a point
\(t\in T\), then \(p\) is étale at \(t\).  In particular this applies
when \(f\) is proper; if the entire pullback is étale, then \(p\) is
étale.
\end{lemma}
\begin{proof}
The argument combines the étale local description of a finite
unramified morphism with flat base change and descent of idempotents;
see \cite[Tags 04HJ, 02KH and 025G]{Stacks}.  The structure-sheaf
identity survives étale base change by the quasi-compact and
quasi-separated hypotheses.  Moreover \(f\) is surjective: its closed
image cannot omit a nonempty open subset, since the identity of
structure sheaves would then identify its nonzero structure sheaf
with the zero sheaf.

Étale locally about \(s=p(t)\), write \(T\) as a finite disjoint union
of closed subschemes of \(S\), and consider the summand containing the
chosen lift of \(t\).  Denote its ideal by \(I\).  Its pullback
\(Z\hookrightarrow X\) is a closed immersion étale at all points over
\(s\).  The complement of its étale locus is closed in \(Z\), hence
has closed image in \(S\).  Removing that image makes
\(Z\hookrightarrow X\) both closed and étale, hence an open and closed
immersion.  Let \(e\in\Gamma(X,\mathcal O_X)\) be its characteristic
idempotent.  It descends to an idempotent on \(S\), defining an open
and closed subscheme \(S_0\) with \(Z=X\times_S S_0\).  Since the
fiber at \(s\) is nonempty, \(s\in S_0\).  On \(S_0\), the ideal
\(I\) pulls back to zero.  The injection
\(\mathcal O_{S_0}\to f_*\mathcal O_{X_{S_0}}\) implies \(I|_{S_0}=0\).
Thus the selected closed immersion is the identity near \(s\), and
\(p\) is étale at \(t\).
\end{proof}

\begin{theorem}[A geometrically trivial Stein component]
\label{c4agbasic20:local-stein}
Let \(S\) be locally Noetherian and let \(f:X\to S\) be proper with
\(\mathcal O_S\simeq f_*\mathcal O_X\).  Let \(h:X'\to X\) be finite,
and write \(X'\to T\to S\) for the Stein factorization of \(fh\).
For \(t\in T\) over \(s\in S\), let \(C\) be the corresponding open
and closed connected component of \(X'_s\).  Suppose that \(h\) is
étale along \(C\), and that \(C\to X_s\) becomes a disjoint union of
copies of \(X_{\overline s}\) after extension to an algebraic closure
of \(\kappa(s)\).  Then some open neighborhood \(V\) of \(t\) in
\(T\) is étale over \(S\), and
\[
 X'\longrightarrow X\times_S T
\]
is an isomorphism over \(V\).

In particular, the conclusion holds if the restriction \(C\to T_s\)
factors through \(\operatorname{Spec}\kappa(t)\) and the resulting
comparison \(C\to X_s\times_{\kappa(s)}\kappa(t)\) is an isomorphism.
\end{theorem}
\begin{proof}
This is Grothendieck's local theorem
\cite[Theorem 11 and Lemma 3, pp.\ 211--214]{C4FGA182}.  The
geometric-triviality formulation keeps track of the possibly
nonreduced Artinian algebra of functions on the fiber.  Here is its
local mechanism.

Pass to the strict henselization of \(S\) at \(s\).  Formation of the
Stein algebra commutes with this flat base change.  The finite Stein
scheme decomposes into local factors, and these give the open and
closed pieces of \(X'\) above the connected components of its closed
fiber.  The factors arising from \(C\) have closed fiber isomorphic
to \(X_s\): a connected, geometrically trivial finite étale cover
over a separably closed residue field has degree one.  This is also
the Artinian formulation in Grothendieck's Lemma 3.

On each such piece the nonétale locus has proper image in the local
base and misses its closed point.  It is therefore empty.  We have a
finite étale morphism to \(X\).  The latter is connected because its
ring of functions is the local base ring, so its degree is constant;
the degree-one closed fiber makes the morphism an isomorphism.
Taking functions identifies the selected Stein factor with the
base.  These conclusions descend to an étale neighborhood of
\(s\).  Finally, étaleness of \(T\to S\) and the isomorphism of the
finite comparison morphism hold on an open neighborhood of
\(t\): the nonisomorphism locus has closed image under the proper
map to \(T\).  This gives \(V\).

For the last assertion, surjectivity of
\(X_{\overline s}\to\operatorname{Spec}\overline{\kappa(s)}\) is
faithfully flat.  Étaleness of \(C\to X_s\) therefore implies that
the finite extension \(\kappa(t)/\kappa(s)\) is separable.  The
displayed residue-field product becomes a disjoint union of copies
after algebraic closure, so the first assertion applies.  The stated
factorization is a hypothesis; it does not follow merely from the
choice of a clopen Stein component.
\end{proof}

\begin{corollary}[Descent of fiberwise trivial finite covers]
\label{c4agbasic20:descend-covers}
Under the hypotheses on \(S\) and \(f\) of
Theorem~\ref{c4agbasic20:local-stein}, let \(h:X'\to X\) be finite
étale and let \(X'\to T\to S\) be its Stein factorization.  The
following conditions are equivalent:
\begin{enumerate}
\item \(T\to S\) is finite étale and
\(X'\to X\times_S T\) is an isomorphism;
\item every geometric fiber cover of \(h\) is trivial;
\item for every \(s\) and every connected component \(C\subset X'_s\)
corresponding to \(t\in T_s\), the map \(C\to T_s\) factors through
\(\operatorname{Spec}\kappa(t)\) and
\(C\to X_s\times_{\kappa(s)}\kappa(t)\) is an isomorphism.
\end{enumerate}
Consequently a finite étale cover of \(X\) descends to a finite étale
cover of \(S\) precisely when its geometric fiber covers are trivial.
The descending cover, together with the pullback identification, is
unique up to a unique compatible isomorphism.
\end{corollary}
\begin{proof}
Grothendieck gives the fiberwise descent theorem in
\cite[Theorem 11, Corollary 1, p.\ 214]{C4FGA182}.  Apply
Theorem~\ref{c4agbasic20:local-stein} at every point of \(T\) to obtain
the first condition from either of the other conditions.  Conversely,
the fibers of \(f\) are geometrically connected by Stein
factorization \cite[Tag 03H2]{Stacks}.  Base change by a finite étale
cover of \(S\) therefore gives exactly the components and residue
field products in the third condition, and gives trivial geometric
fiber covers.  Finally, for a finite étale \(W\to S\), flat base
change identifies the Stein factor of \(X\times_S W\to S\) with
\(W\).  Applying this identity to an identified descending cover
proves the asserted uniqueness.
\end{proof}

\begin{corollary}[The function fields of a trivial Stein component]
\label{c4agbasic20:stein-fields}
In Theorem~\ref{c4agbasic20:local-stein}, suppose in addition that
\(S,X,X'\) are integral.  Write
\(K=K(S)\), \(L=K(X)\) and \(L'=K(X')\).  There is a finite
separable extension \(K'/K\) inside \(L'\) such that
\[
 L\otimes_K K'\simeq L'.
\]
Thus \(L\) and \(K'\) are linearly disjoint over \(K\), and their
compositum is \(L'\).
\end{corollary}
\begin{proof}
This is \cite[Theorem 11, Corollary 2, p.\ 214]{C4FGA182}.
The Stein scheme \(T\) is integral and finite over \(S\); take
\(K'=K(T)\).  The selected geometrically trivial component has
positive étale degree, so \(h\) maps an open subset onto a nonempty
open subset of the integral scheme \(X\).  Thus \(h\) is dominant;
\(f\) is surjective by its structure-sheaf identity, and \(T\)
is dominant over \(S\).  Its nonempty open subset \(V\) is étale
over \(S\), so \(K'/K\) is separable.  Restrict the comparison
isomorphism to \(\operatorname{Spec}L\), the generic point of
\(X\).  The finite scheme obtained from \(X'\) has coordinate
ring \(L'\), since \(X'\) is integral and finite dominant over
\(X\); the other side has coordinate ring \(L\otimes_K K'\).
This gives the displayed tensor-product identity and both
remaining claims.
\end{proof}

\begin{proposition}[The product formula with one proper factor]
\label{c4agbasic20:product}
Let \(X,Y\) be connected schemes of finite type over a field \(k\),
with at least one of them proper.  Choose an algebraic closure
\(\overline k\), points \(\overline x\in X(\overline k)\) and
\(\overline y\in Y(\overline k)\), and put
\(G_k=\operatorname{Gal}(k^{\mathrm s}/k)\).  Then
\[
 \pi_1(X\times_kY,(\overline x,\overline y))
 \simeq
 \pi_1(X,\overline x)\times_{G_k}\pi_1(Y,\overline y).
\]
In particular the map to the ordinary product of fundamental groups
is injective, and it is an isomorphism when \(k\) is algebraically
closed.  If \(H_X,H_Y\subset G_k\) stabilize the chosen geometric
components, the connected components of \(X\times_kY\) are indexed
by \(H_X\backslash G_k/H_Y\).  The arithmetic image on the component
indexed by \(g\) is \(H_X\cap gH_Yg^{-1}\), with the corresponding
choices of geometric points.
\end{proposition}
\begin{proof}
The proper-factor product theorem is due to Grothendieck
\cite[Theorem 11, Corollary 5, p.\ 215, and its erratum]{C4FGA182}.
We spell out the component and arithmetic clauses using
Proposition~\ref{c4agbasic19:component-stabilizer}.

First suppose \(k\) algebraically closed, and take \(X\) proper.
Reduction does not change finite étale covers.  We may therefore
assume \(X\) reduced, hence geometrically reduced.  The proper
homotopy sequence for \(X\times_kY\to Y\) has kernel the image of
\(\pi_1(X)\); see \cite[Expos\'e X, 1.4]{C4SGA1IX_X_XIII}.
Projection to \(X\) is a left inverse on that image, so it is
injective there.  Consequently the two projections give an
injective map to \(\pi_1(X)\times\pi_1(Y)\).  To see surjectivity,
lift an element of \(\pi_1(Y)\) through the homotopy sequence, then
adjust its \(\pi_1(X)\)-coordinate using the kernel.  This proves
the geometric formula.  The same reasoning applies to each pair of
geometric components.

The geometric components of \(X\) and \(Y\) form the transitive
\(G_k\)-sets \(G_k/H_X\) and \(G_k/H_Y\).  Their products are
geometrically connected.  The diagonal orbits on the product of
these two finite sets are the stated double cosets; the stabilizer
of the pair represented by \(g\) is
\(H_X\cap gH_Yg^{-1}\).  Descent of the finite clopen partition
identifies these orbits with the connected components over \(k\).
For clarity, geometric fundamental groups inject in these
arithmetic sequences.  A finite étale cover of a selected
geometric component descends to a finite separable extension of
\(k\), after descending the component itself.  Extend it by
trivial covers on the other clopen components and compose with
the finite étale change of field.  Its geometric pullback contains
the original cover as an open and closed summand.  Hence an element
of the geometric fundamental group killed in the arithmetic group
acts trivially on every finite geometric cover, and is trivial.
Purely inseparable extension to \(\overline k\) does not change
finite étale covers; compare \cite[Tag 0BTX]{Stacks}.
For the component containing the selected pair, the arithmetic
exact sequence therefore has kernel the product of the two
geometric fundamental groups and quotient \(H_X\cap H_Y\).  The fiber
product on the right has the same kernel and quotient.  The map
induced by the projections is the geometric isomorphism on kernels
and the identity on the quotient, hence is an isomorphism.  The
other components give the conjugated formula in the statement.
\end{proof}

\begin{theorem}[Generators for a smooth proper curve]
\label{c4agbasic20:curve-generators}
Let \(C\) be a smooth proper connected curve of genus \(g\) over an
algebraically closed field.  Its étale fundamental group has
topological generators \(a_1,b_1,\ldots,a_g,b_g\) satisfying
\[
 \prod_{i=1}^{g}[a_i,b_i]=1.
\]
In characteristic zero this is the full profinite presentation.
\end{theorem}
\begin{proof}[Proof idea]
Grothendieck proves this in
\cite[Expos\'e X, Theorem 2.6, pp.\ 272--273]{C4SGA1IX_X_XIII};
see also \cite[Theorem 12, Corollary 3, p.\ 217]{C4FGA182}.
In characteristic zero, spread out to a subfield admitting an
embedding in \(\mathbb C\), use invariance under algebraically
closed extension, and apply Riemann existence and the usual surface
group presentation.  In positive characteristic, lift the smooth
proper curve to a complete discrete valuation ring of mixed
characteristic and use surjectivity of specialization.  The
generators and relation descend, whereas a full presentation in
positive characteristic is not asserted.
\end{proof}

\begin{theorem}[Finite generation for proper schemes]
\label{c4agbasic20:proper-finite-generation}
For every proper connected scheme \(X\) over an algebraically closed
field, \(\pi_1(X)\) is topologically finitely generated.
\end{theorem}
\begin{proof}[Proof idea]
This is Grothendieck's theorem
\cite[Expos\'e X, Theorem 2.9 and proof, pp.\ 273--274]{C4SGA1IX_X_XIII}.
Chow's lemma and normalization give a proper surjective cover by a
normal projective scheme.  Effective descent of finite covers,
in the form of Expos\'e IX, Corollary 5.2, reduces finite generation
to the connected components of that cover.  Hyperplane sections
then reduce the dimension: their inverse images in connected
finite étale covers remain connected, so they surject on
fundamental groups.  The curve case is
Theorem~\ref{c4agbasic20:curve-generators}.  This argument includes
singular, reducible and nonreduced proper schemes.
\end{proof}

\begin{definition}[Tame fundamental group for a fixed boundary]
\label{c4agbasic20:tame-definition}
Let \(X\) be locally Noetherian and let \(U\subset X\) be connected,
open and dense.  Suppose that the local ring at every prime divisor
contained in \(X\setminus U\) is a discrete valuation ring.  Let
\(\mathrm{FEt}^{t}_{U/X}\) be the full category of finite étale
covers of \(U\) whose induced finite separable algebras at these
discrete valuation rings are tamely ramified.  For a geometric
point \(\overline u\) of \(U\), define
\[
 \pi_1^t(U/X,\overline u)
   =\operatorname{Aut}\bigl(Y\longmapsto Y_{\overline u}\bigr),
 \qquad Y\in\mathrm{FEt}^{t}_{U/X}.
\]
\end{definition}

This is the Galois-category construction of
\cite[Expos\'e XIII, 2.1.1--2.1.3, pp.\ 372--374]{C4SGA1IX_X_XIII},
with the codimension-one convention of \cite[Tag 0BSE]{Stacks}.
Equivalently, it is the quotient of \(\pi_1(U,\overline u)\) by the
closed normal subgroup generated by the images of wild inertia at
the specified divisors.  Indeed, a finite continuous
\(\pi_1(U)\)-set is tame precisely when those wild inertia groups
act trivially.  This condition is preserved by finite limits,
finite sums and quotients, giving the required Galois subcategory.
The boundary \(X\) and this codimension-one convention are part of
the definition.

\begin{theorem}[Tame specialization]
\label{c4agbasic20:tame-specialization}
Let \(S\) be locally Noetherian, let \(f:X\to S\) be smooth and
proper with geometrically connected fibers, and let \(D\) be a
divisor with normal crossings relative to \(S\).  Put
\(U=X\setminus D\).  A specialization
\(\overline s_1\leadsto\overline s_0\) gives, up to inner
automorphism, a surjection
\[
 \operatorname{sp}^{t}:
 \pi_1^t(U_{\overline s_1}/X_{\overline s_1})
 \longrightarrow
 \pi_1^t(U_{\overline s_0}/X_{\overline s_0}).
\]
It is an isomorphism if \(\operatorname{char}\kappa(\overline s_0)=0\),
and it induces an isomorphism on maximal prime-to-\(p\) quotients
if that characteristic is \(p>0\).  In particular these assertions
apply when \(D\) is a smooth relative effective Cartier divisor.
For a specialization of boundary points staying on the same set of
local boundary components, the image of an inertia subgroup is an
inertia subgroup at the special point.
\end{theorem}
\begin{proof}[Proof idea and inertia qualification]
The specialization construction and its quotient properties are
Grothendieck's tame specialization theorem, as developed by
Mich\`ele Raynaud from his notes in
\cite[Expos\'e XIII, 2.8--2.10, pp.\ 389--391]{C4SGA1IX_X_XIII};
the smooth-divisor case already appears in
\cite[Theorem 14, p.\ 219]{C4FGA182}.  Over a strictly local base,
tame covers of the closed fiber extend uniquely in the relative
tame category.  Restriction to a geometric generization is fully
faithful, and is an equivalence on finite groups of order prime
to the residue characteristic.  The fiber functors give the
displayed homomorphism and its stated properties.

For inertia, use the local Kummer description
\cite[Expos\'e XIII, 5.6--5.6.1, pp.\ 433--434]{C4SGA1IX_X_XIII}.
If the local boundary indices form the same set \(I\) at the two
points, each tame local group has one Kummer factor for each
\(i\in I\); specialization projects each factor onto its
prime-to-special-characteristic factor.  The local map is
surjective, and its images in the global groups are precisely the
inertia subgroups.  The unchanged-index-set hypothesis is needed
for this surjectivity.  \end{proof}

\begin{theorem}[A punctured curve and its tame generators]
\label{c4agbasic20:punctured-curve}
Let \(C\) be a smooth proper connected curve of genus \(g\) over an
algebraically closed field of characteristic \(p\geq0\).  Remove
distinct points \(a_1,\ldots,a_n\), and put
\(U=C\setminus\{a_1,\ldots,a_n\}\).  The group \(\pi_1^t(U/C)\)
has topological generators
\(x_1,y_1,\ldots,x_g,y_g,\sigma_1,\ldots,\sigma_n\), where
\(\sigma_j\) generates an inertia subgroup at \(a_j\), and
\[
 \prod_{i=1}^{g}[x_i,y_i]\prod_{j=1}^{n}\sigma_j=1.
\]
In characteristic zero this is the full profinite presentation.
For \(p>0\), it is the presentation of the maximal prime-to-\(p\)
quotient in the category of pro-prime-to-\(p\) groups.  Thus any
finite group of order prime to \(p\), generated by specified
elements satisfying this relation, occurs as a connected Galois
cover of \(U\) with those images of the generators and with
inertia above each \(a_j\) generated by the prescribed
\(\sigma_j\).  In characteristic zero the order restriction
is absent.
\end{theorem}
\begin{proof}[Proof idea]
This is \cite[Expos\'e XIII, Corollary 2.12 and proof,
pp.\ 392--394]{C4SGA1IX_X_XIII}; compare
\cite[Corollary to Theorem 14, pp.\ 219--220]{C4FGA182}.
Over \(\mathbb C\), Riemann existence identifies the finite covers
with those of the punctured oriented surface, with small loops
around the punctures giving the inertia generators.  In mixed
characteristic, lift the smooth proper curve and the marked points
to a complete discrete valuation ring.  Tame specialization
preserves these inertia generators, is surjective, and is an
isomorphism on the prime-to-\(p\) quotient.  The finite-group
assertion is exactly the resulting quotient classification.
\end{proof}

\begin{proposition}[The torsor of lifts of a quotient]
\label{c4agbasic20:quotient-lifts}
Let \(X\to B\) be a morphism of algebraic spaces over a scheme and
let \(\mathcal F\) be quasi-coherent on \(X\).  Let
\(T\hookrightarrow T'\) be a square-zero thickening of schemes over
\(B\), with ideal \(\mathcal J\), and let
\[
 0\longrightarrow\mathcal K\longrightarrow\mathcal F_T
   \longrightarrow\mathcal Q\longrightarrow0
\]
be a quasi-coherent quotient flat over \(T\).  On the common space
of open subspaces of \(X_T\) and \(X_{T'}\), let \(\mathcal L\)
be the sheaf of quotient lifts flat over \(T'\), identifying
quotients with the same kernel.  Put
\[
 \mathcal A=\mathcal{H}om_{\mathcal O_{X_T}}
   (\mathcal K,\mathcal Q\otimes_{\mathcal O_T}\mathcal J),
\]
viewed here as a sheaf on those open subspaces.  It acts simply
transitively on \(\mathcal L\) wherever a lift exists.  If lifts
exist locally for this topology, \(\mathcal L\) is an
\(\mathcal A\)-torsor, with class
\[
 c(\mathcal Q)\in H^1_{\mathrm{Zar}}(X_T,\mathcal A).
\]
This class vanishes exactly when a global lift exists; when it
vanishes, the global lifts form a torsor under
\(H^0(X_T,\mathcal A)\).  The analogous statement holds on the
small étale site, with its own local-existence hypothesis and
\(H^1_{\mathrm{et}}\).
\end{proposition}
\begin{proof}
Grothendieck gives the scheme statement and the difference-of-lifts
construction in \cite[Proposition 5.1 and Corollary 5.2,
pp.\ 269--270]{C4FGA221}.  We give the construction also for
algebraic spaces in the scope of \cite[Tag 082M]{Stacks}.

Fix one lift \(q_0:\mathcal F_{T'}\to\mathcal Q'_0\) with kernel
\(\mathcal K'_0\).  Flatness over \(T'\) gives
\[
 \mathcal K'_0/\mathcal J\mathcal K'_0\simeq\mathcal K,
 \qquad
 \mathcal J\mathcal Q'_0\simeq
 \mathcal Q\otimes_{\mathcal O_T}\mathcal J.
\]
The first identity follows by tensoring the quotient sequence with
\(\mathcal O_T\), using the vanishing of the first Tor of
\(\mathcal Q'_0\).  For a second lift \(q_1\), its restriction to
\(\mathcal K'_0\) lands in \(\mathcal J\mathcal Q'_1\) and kills
\(\mathcal J\mathcal K'_0\).  It therefore gives a morphism
\(\mathcal K\to\mathcal Q\otimes\mathcal J\), the difference
between the lifts.

Conversely let \(P\) be the inverse image of \(\mathcal K\) in
\(\mathcal F_{T'}\).  Given
\(\phi:\mathcal K\to\mathcal Q\otimes\mathcal J\), take as new
kernel
\[
 \ker\bigl(P\longrightarrow\mathcal Q\otimes\mathcal J,
           \ v\longmapsto q_0(v)+\phi(\overline v)\bigr).
\]
Here \(q_0(P)\subset\mathcal J\mathcal Q'_0\) is identified with
\(\mathcal Q\otimes\mathcal J\).  The map
\(\mathcal J\mathcal F_{T'}\to\mathcal J\mathcal Q'_0\) is
surjective.  Thus the new quotient reduces to \(\mathcal Q\), and
its multiplication map
\(\mathcal Q\otimes\mathcal J\to\mathcal J\mathcal Q'\) is an
isomorphism.  The square-zero flatness criterion
\cite[Tag 08MQ]{Stacks} makes it flat over \(T'\).  All kernels and
quotients are quasi-coherent, as can be checked on an étale affine
cover.  This construction is inverse to taking the difference of
two lifts, and differences add.

The construction commutes with restriction and étale pullback.
Quasi-coherent quotients descend, so it yields the stated actions
on both sites.  On either chosen site, locally chosen lifts have
additive differences on overlaps; these form the torsor cocycle.
Its vanishing permits gluing, and the difference between global
gluings is a global section of \(\mathcal A\).  No finite
presentation of \(\mathcal K\) is assumed, and the internal Hom
sheaf is not asserted to be quasi-coherent; in particular the two
cohomology groups are not identified without further hypotheses.
\end{proof}

\begin{proposition}[The cotangent functor of the Quot space]
\label{c4agbasic20:quotient-cotangent}
Let \(X\to B\) be of finite presentation and \(\mathcal F\)
quasi-coherent.  Let \(Q=\operatorname{Quot}_{\mathcal F/X/B}\)
parametrize quasi-coherent quotients of finite presentation, flat
over the base and with proper support.  Suppose that \(Q\) is an
algebraic space, as holds when \(X\to B\) is separated.  If
\(g:T\to Q\) corresponds to
\(0\to\mathcal K\to\mathcal F_T\to\mathcal G\to0\), then every
quasi-coherent \(\mathcal O_T\)-module \(\mathcal M\) has a natural
isomorphism
\[
 \operatorname{Hom}_{\mathcal O_T}(g^*\Omega_{Q/B},\mathcal M)
 \simeq
 \operatorname{Hom}_{\mathcal O_{X_T}}
       (\mathcal K,\mathcal G\otimes_{\mathcal O_T}\mathcal M).
\]
For a point \(x:\operatorname{Spec}k\to Q_b\), this identifies
\(T_{Q_b,x}\) with
\(\operatorname{Hom}_{\mathcal O_{X_k}}(\mathcal K,\mathcal G)\).
\end{proposition}
\begin{proof}
The tangent formula and its split-thickening method are due to
Grothendieck \cite[Corollary 5.3 and following discussion,
p.\ 270]{C4FGA221}.  The algebraic-space convention and
representability assertion are \cite[Tags 09TR and 09TU]{Stacks};
throughout, \(X_T=X\times_B T\).

Set \(T[\mathcal M]=\operatorname{Spec}_T(\mathcal O_T\oplus
\mathcal M)\).  The retraction to \(T\) supplies a distinguished
lift of \(g\).  By the universal property of differentials, all
its lifts to \(T[\mathcal M]\) are parametrized by the Hom group
on the left; see \cite[Tag 061C]{Stacks}.  On the quotient side,
the distinguished lift is the pullback of \(\mathcal G\).
Proposition~\ref{c4agbasic20:quotient-lifts} identifies its quotient
lifts with the Hom group on the right.  We must verify that these
lifts remain in the Quot functor for arbitrary \(\mathcal M\).

For finite presentation, work on affines with a square-zero ring
extension \(A'\to A\), an \(A'\)-algebra \(R'\), and a lifted
module \(G'\) flat over \(A'\).  Its reduction \(G\) is finitely
presented over \(R=R'/JR'\).  Lift finitely many generators to
\((R')^n\to G'\).  The cokernel has zero reduction and hence is
zero, since \(J^2=0\).  If \(P\) is the kernel, flatness of
\(G'\) over \(A'\) identifies \(P/JP\) with the kernel of
\(R^n\to G\).  Lift finitely many generators of this latter
kernel; the same square-zero Nakayama argument shows that they
generate \(P\).  Thus \(G'\) is finitely presented.  This is the
flat first-order lifting criterion of \cite[Tag 08VU]{Stacks}.

The support has the same underlying closed subset as before.
Because \(X_{T[\mathcal M]}\to T[\mathcal M]\) is of finite
presentation, properness of this closed support is unchanged by
the nilpotent thickening; equivalently use the reduced closed
subspace and \cite[Section 75.7, Lemma 75.7.1]{Stacks}.  Thus all
the constructed lifts have proper support as well.  The two
descriptions of the same lifts, with the same distinguished
origin, give the natural isomorphism.  Taking \(T=\operatorname{Spec}k\)
and \(\mathcal M=k\) gives the tangent-space formula.
\end{proof}

\begin{proposition}[The formal Picard functor and its tangent modules]
\label{c4agbasic20:formal-picard}
Let \(\Lambda\) be Noetherian and \(f:X\to S=\operatorname{Spec}\Lambda\)
flat.  Suppose that
\(\mathcal O_T\to f_{T,*}\mathcal O_{X_T}\) is an isomorphism for
every finite-type \(S\)-scheme \(T\).  Let \(\mathcal A_\Lambda\)
be the category of \(\Lambda\)-algebras of finite length as
\(\Lambda\)-modules, and let \(\operatorname{Pic}_{X/S}\) denote
the fppf Picard sheaf.  Then
\[
 A\longmapsto\operatorname{Pic}_{X/S}(\operatorname{Spec}A)
 \quad(A\in\mathcal A_\Lambda)
\]
is strictly prorepresentable.  For every finite-length \(A\)-module
\(M\) and every class \(\xi\) over \(A\), its lifts to the split
extension \(A\oplus M\) form canonically the additive group
\[
 H^1(X_A,\mathcal O_{X_A}\otimes_A M),
\]
with origin the pullback of \(\xi\).  In particular dual numbers
give \(H^1(X_A,\mathcal O_{X_A})\).
\end{proposition}
Here strict prorepresentability means representation by an inverse
system in \(\mathcal A_\Lambda\) with surjective transition maps.
Equivalently one uses a complete separated linearly topologized
\(\Lambda\)-algebra whose open quotients belong to
\(\mathcal A_\Lambda\), with continuous homomorphisms to discrete
test algebras.  This algebra may have several local components;
Noetherianity is not part of the assertion.  These are
Grothendieck's conventions in \cite[Sections A.2--A.5]{C4FGA195}.
\begin{proof}
Grothendieck's formal Picard proposition is
\cite[Proposition C.3.1]{C4FGA195}.  Its early relative Picard
convention is Zariski-local.  For the fppf sheaf in the present
statement, we supply the passage from relative classes to line
bundles before using the Grothendieck--Levelt criterion
\cite[Theorem B.1, pp.\ 377--378]{C4FGA195}, with Levelt's
proof and correction \cite[Section 4, Proposition 2, p.\ 135]{Levelt1969LeftExact}
\cite[pp.\ 1--3]{Levelt1970Correction}.  This criterion states that
preservation of finite products and the two local \v{C}ech equalizer
tests, for finite free extensions and for inclusions with quotient
of length one, suffice for strict prorepresentability.  The
length-one test implies the residual-trivial minimal test in Levelt's
condition (M). Indeed, let \(A\subset B\) be a minimal inclusion, with
\(A\) local Artinian with maximal ideal \(\mathfrak m\), and all residue
extensions trivial. The subalgebra \(A+\mathfrak mB\) is not \(B\), since
otherwise \(B/A=\mathfrak m(B/A)\), contradicting Nakayama; by minimality it
equals \(A\). Since \(\mathfrak mB\) is nilpotent, it is contained in
\(\mathfrak m\); hence \(\mathfrak mB=\mathfrak m\). Writing
\(k=A/\mathfrak m\), the algebra \(C=B/\mathfrak m\) is therefore a minimal
proper finite extension of \(k\) with trivial residue fields. If \(C\) is
reduced, it is a product of copies of \(k\), and minimality forces
\(C=k\times k\). Otherwise choose a nonzero square-zero element \(x\) in its
radical; minimality forces \(C=k+kx\simeq k[\epsilon]/(\epsilon^2)\). In
either case \(\operatorname{length}_A(B/A)=\dim_k(C/k)=1\), also when \(B\)
is not local. The converse fails: for a quadratic field extension \(L/K\),
the inclusion \(K\oplus L\epsilon\subset L[\epsilon]\), \(\epsilon^2=0\), is
minimal with quotient of length one and nontrivial residue extension, and it
is not flat; this is why Levelt's correction passes through categories with
fixed residue fields.

Write \(F(A)=\operatorname{Pic}_{X/S}(\operatorname{Spec}A)\).
For every finite-length \(\Lambda\)-algebra \(A\), the functions
hypothesis and low-degree Leray give an exact sequence
\begin{equation}\label{c4agbasic20:picard-obstruction}
 0\longrightarrow\operatorname{Pic}(A)
 \longrightarrow\operatorname{Pic}(X_A)
 \longrightarrow F(A)
 \xrightarrow{\delta_A}H^2_{\mathrm{fppf}}(A,\mathbb G_m).
\end{equation}
Indeed \(f_*\mathbb G_m=\mathbb G_m\), and the relative Picard
sheaf is \(R^1f_*\mathbb G_m\); see
\cite[Tags 0B9K, 03P8 and 0732]{Stacks}.  It is enough here to
work on the small fppf sites over \(A\): affine objects in their
covers are of finite presentation over \(A\), hence of finite
type over \(\Lambda\).  Thus the assumed functions identity
applies to all the covers and their finite fiber products used
in this argument.  Since an Artinian ring is a finite product of
local rings, \(\operatorname{Pic}(A)=0\).

We first show that finitely many relative classes over finite
\(A\)-algebras can be represented by line bundles after one
finite étale faithfully flat extension of \(A\).  Work first
with \(A\) local.  Grothendieck's comparison theorem for smooth
commutative group schemes (\emph{Le groupe de Brauer III},
Theorem~11.7) identifies
\(H^2_{\mathrm{fppf}}(-,\mathbb G_m)\) with
\(H^2_{\mathrm{et}}(-,\mathbb G_m)\); the precise comparison is
also stated in \cite[Remark 6.6.3, p.\ 187]{C4PoonenRationalPoints}.
For a finite \(b:\operatorname{Spec}D\to\operatorname{Spec}A\),
vanishing of higher finite direct images gives
\[
 H^2_{\mathrm{et}}(D,\mathbb G_m)
 \simeq H^2_{\mathrm{et}}(A,b_*\mathbb G_m).
\]
By locality of cohomology each of the finitely many obstructions
vanishes on an étale cover of \(A\).  Choose an affine member
meeting its unique point.  An étale algebra of finite presentation
over an Artinian ring is finite: its reduction modulo the
nilpotent maximal ideal is finite-dimensional, and lifting
generators then iterating through that ideal proves finiteness.
It is faithfully flat.  Tensoring these finitely many covers
gives a common finite étale faithfully flat extension.  Finite
direct-image base change identifies its effects with pullback
of the original obstructions.  The needed facts are
\cite[Tags 03QP, 03P1 and 0959]{Stacks}.
Equation~\eqref{c4agbasic20:picard-obstruction} then gives the
line-bundle representatives.  For a nonlocal Artinian base,
perform this construction on its finitely many local factors.

Now suppose \(A\hookrightarrow B\), with \(A\) local Artinian
and \(B/A\) of length one.  Put \(\mathfrak m=\mathfrak m_A\),
\(k=A/\mathfrak m\), and \(C=B/\mathfrak mB\).  We have
\(\mathfrak mB=\mathfrak m\): the length-one condition gives
\(\mathfrak mB\subset A\), and this ideal cannot contain a
unit of \(A\), since otherwise Nakayama would give \(B=0\).
Consequently
\begin{equation}\label{c4agbasic20:picard-milnor-square}
 A=B\times_C k.
\end{equation}
The map \(B\to C\) has nilpotent kernel, and \(k\to C\) is
finite faithfully flat.  Every flat base change of \(A\) preserves
this fiber-product square, its surjective leg and its nilpotent
kernel.  Flatness of \(X_A\) over \(A\)
preserves this fiber-product square on every affine open.
Milnor patching for finite projective modules
\cite[Tags 08KH and 0D2J]{Stacks} therefore glues line bundles
on \(X_B\) and \(X_k\) with an identified restriction to
\(X_C\).  The patched module has rank one because its
restriction to the nilpotent closed fiber does.  The affine
construction commutes with localization, so it glues on an
arbitrary \(X_A\).

We claim
\begin{equation}\label{c4agbasic20:picard-square}
 F(A)\simeq F(B)\times_{F(C)}F(k).
\end{equation}
First prove injectivity.  If a class restricts to zero on
both sides, the common finite étale extension \(A'\) just
constructed makes it a line bundle \(L\) on \(X_{A'}\).
Write \(B'=B\otimes_A A'\), \(C'=C\otimes_A A'\),
and \(k'=k\otimes_A A'\).  Its restrictions to \(X_{B'}\)
and \(X_{k'}\) are actually trivial, by the injectivity of
\(\operatorname{Pic}(X_D)\to F(D)\) for Artinian \(D\).
The discrepancy between their trivializations is a unit on
\(X_{C'}\), hence a unit of \(C'\).  It lifts to a unit of
\(B'\) because the kernel of \(B'\to C'\) is nilpotent.  Correcting
one trivialization makes the gluing map the identity, so
\(L\) is trivial.  Faithfully flat sheaf descent gives the
original class zero.  The same argument applies to the square after every finite étale
base change of \(A\), component by component; in particular it
applies after the flat base change \(A'\otimes_A A'\).

For surjectivity, take compatible classes over \(B\) and \(k\).
After one common finite étale extension \(A'\) they are line
bundles.  Their restrictions to \(X_{C\otimes_A A'}\) are
isomorphic, again by
\eqref{c4agbasic20:picard-obstruction}.  Patch them to a line
bundle over \(X_{A'}\), hence to a class \(\alpha'\in F(A')\).
The two pullbacks of \(\alpha'\) to \(A'\otimes_A A'\)
have the same restrictions to both sides of the base-changed
square.  The injectivity already proved forces them to agree.
The fppf sheaf condition descends \(\alpha'\) to \(F(A)\).
This proves~\eqref{c4agbasic20:picard-square} without assuming
that the initial relative classes were global line bundles.

If \(\beta\in F(B)\) has equal pullbacks to
\(F(B\otimes_A B)\), its reduction in \(F(C)\) descends to
\(F(k)\), since \(C/k\) is faithfully flat.  Equation
\eqref{c4agbasic20:picard-square} then gives a preimage in
\(F(A)\).  Injectivity follows from the same equation and
the injectivity of \(F(k)\to F(C)\).  Thus the length-one
\v{C}ech equalizer test holds.  The nonzero finite free test and
finite products follow directly from the fppf sheaf property.
The stated criterion proves strict prorepresentability.

Finally put \(A'=A\oplus M\).  On the common small étale
site of \(A'\) and \(A\), the units sequence has additive
kernel \(M\).  This kernel has zero positive cohomology on
the affine base.  Together with the smooth-group comparison,
this gives
\[
 H^2_{\mathrm{fppf}}(A',\mathbb G_m)
 \simeq H^2_{\mathrm{fppf}}(A,\mathbb G_m);
\]
see \cite[Tags 03SI and 03P2]{Stacks}.  Applying
\eqref{c4agbasic20:picard-obstruction} to both algebras
identifies \(\ker(F(A')\to F(A))\) with
\(\ker(\operatorname{Pic}(X_{A'})\to\operatorname{Pic}(X_A))\).
The ideal of \(X_A\) in \(X_{A'}\) is
\(\mathcal I=\mathcal O_{X_A}\otimes_A M\).  The square-zero
units sequence \cite[Tag 0C6R]{Stacks} and the splitting,
which lifts global units, identify this last kernel with
\(H^1(X_A,\mathcal I)\).  For any \(\xi\), translation by
its pullback along the split projection identifies its fiber
with this kernel and specifies the asserted origin.  This
also proves functoriality in \(M\), without requiring a
global line bundle representing \(\xi\).
\end{proof}

\begin{remark}[The published correction to the Picard hypothesis]
\label{c4agbasic20:picard-erratum}
The published erratum to Grothendieck's formal Picard theorem replaces
the parenthetical hypothesis ``proper'' by ``proper and separable'';
see \cite[Proposition C.3.1, p.\ 384, and erratum, p.\ 301]{C4FGA195}.
Proposition~\ref{c4agbasic20:formal-picard} uses the full
base-change identity for functions, so this parenthetical reduction
does not enter its proof.
\end{remark}

\subsection{Picard descent with a section after a cover}
\label{c4agbasic21:picard-section}

Grothendieck describes the relative Picard equalizer after a cover
admitting a section in FGA, Expos\'e~232, Remark~2.6, and explains
rigidification in Remark~2.5 \cite{C4FGA232}.
For algebraic spaces, the section argument is given in
\cite[Tags 0D25 and 0D28]{Stacks}.

\begin{proposition}[A Picard equalizer after a covering]
\label{c4agbasic21:picard-cech}
Let \(f:X\to B\) be a morphism of algebraic spaces over a scheme.
Let \(\mathrm{Pic}_{X/B}\) denote the fppf sheafification, on schemes
over \(B\), of \(T\mapsto\mathrm{Pic}(X_T)\).
Assume that the natural map
\(\mathcal O_U\to f_{U,*}\mathcal O_{X_U}\) is an isomorphism
for every scheme \(U\to B\).
Let \(T\to B\) be a scheme and \(p:T'\to T\) a surjective
fppf morphism of schemes such that \(X_{T'}\to T'\) has a section.
Writing \(T''=T'\times_TT'\), the following is an equalizer:
\[
 \mathrm{Pic}_{X/B}(T)\longrightarrow
 \mathrm{Pic}(X_{T'})/\mathrm{Pic}(T')
 \mathrel{\substack{\longrightarrow\\[-0.6ex]\longrightarrow}}
 \mathrm{Pic}(X_{T''})/\mathrm{Pic}(T'').
\]
The two right-hand maps are induced by the projections.
Thus each relative class over \(T\) is represented over \(T'\)
by a line bundle on \(X_{T'}\).
If \(X_T\) is a scheme and \(X_T\to T\) is surjective fppf,
one may choose \(T'=X_T\), using the diagonal as the section
of \(X_T\times_T X_T\to X_T\).
\end{proposition}

\begin{proof}
Here and in the quotient notation, \(\mathrm{Pic}(V)\) maps
to \(\mathrm{Pic}(X_V)\) by pullback. If \(X_V\to V\)
has a section \(\sigma\), this pullback is split injective.
Every line bundle can be normalized by tensoring it with
\(f_V^*(\sigma^*\mathcal L)^{-1}\), so that its restriction
along \(\sigma\) has a chosen trivialization.
An automorphism of a line bundle is multiplication by a unit.
The functions hypothesis identifies these units with units on
the base; an automorphism preserving the chosen trivialization
is therefore the identity.

For this sheaf verification, fix such a base \(V\) with its
section and an fppf covering \(\{V_i\to V\}\) carrying
compatible classes of rigidified line bundles.
For trivializations \(\alpha_i:\mathcal O_{V_i}\to
\sigma^*\mathcal L_i\), an isomorphism \(\varphi_{ij}\)
on an overlap is normalized by scaling it with the inverse
of the base unit represented by
\(\alpha_j^{-1}\circ\sigma^*\varphi_{ij}\circ\alpha_i\).
The normalized isomorphisms are unique and satisfy the cocycle
condition. Effective descent along the fppf covering
\(\{X_{V_i}\to X_V\}\) then
shows that their isomorphism classes form a sheaf. This identifies
the canonical quotient
\(\mathrm{Pic}(X_V)/\mathrm{Pic}(V)\) with
\(\mathrm{Pic}_{X/B}(V)\), as in Tag 0D28.
Apply this to \(T'\) and to either pullback section over \(T''\).
The identifications are induced by the canonical maps to the
Picard sheaf, hence commute with both projections, regardless
of the choice of section. The required equalizer is now the
fppf sheaf condition for \(\mathrm{Pic}_{X/B}\).
The final assertion follows from the indicated diagonal.
\end{proof}

\subsection{Classical products and their associated schemes}
\label{c4agbasic21:products-section}

Serre's coordinate criterion and product constructions
\cite[II, \S1, nos.~31--33 and 35, pp.~225--228]{C2AGBasic02FAC}
give the classical part of the next comparison.
Haiman describes the equivalence with reduced schemes through
their closed points and regular functions
\cite[Proposition~7.10 and Theorem~9.1]{C4HaimanVarieties}.

\begin{proposition}[Products of classical algebraic sets]
\label{c4agbasic21:classical-products}
Let \(k\) be algebraically closed, and let
\(T\subset k^n\) and \(T'\subset k^m\) be locally closed
algebraic sets. If \(X\) and \(X'\) are their associated
reduced \(k\)-schemes, then \(X\times_kX'\) is reduced.
Its closed points, with the induced topology and the sheaf of
regular functions obtained by evaluation, form the classical
algebraic set \(T\times T'\subset k^{n+m}\).
The scheme product may also contain nonclosed points.
The classical product topology is at least as fine as the
product of the two Zariski topologies, and can be strictly finer.

Regular maps into \(T\times T'\) are exactly pairs of regular
maps into the factors. Projections, and sections obtained by
fixing a \(k\)-point in one factor, are regular.
For regular maps \(g:T\to V\) and \(h:T'\to V'\),
the product map \(g\times h\) is regular; if both maps are
isomorphisms, so is their product.
Conversely, for arbitrary set maps \(g,h\) between such
classical algebraic sets, if \(T,T'\) are nonempty,
regularity of \(g\times h\) implies regularity of both factors,
and an isomorphism \(g\times h\) implies that both factors
are isomorphisms.
\end{proposition}

\begin{proof}
On affine open charts the scheme product has coordinate algebra
\(A\otimes_kA'\), with \(A,A'\) reduced and finitely generated
over \(k\). An algebraically closed field is perfect, so this
tensor product is reduced \cite[Tag 00I4]{Stacks}.
Every closed point has residue field \(k\), and its two
projections identify it with a pair of classical points.
The product equations give exactly \(T\times T'\) inside
the ambient affine space.
On a principal open, a section of the structure sheaf is
represented by the same localized polynomial fraction as a
classical regular function. The Nullstellensatz and reducedness
identify equality of these fractions with equality as functions.
Restriction to locally closed pieces and gluing prove the
asserted comparison of spaces with their function sheaves;
this is also the closed-point construction in Haiman's theorem.
For instance, \(\mathbb A^2_k\) has its generic point in addition
to its closed points.

The coordinate projections are continuous, so the classical
Zariski topology contains the product topology.
For strictness, in \(k\times k\) the diagonal is closed in the
classical affine-plane topology. Every product of two nonempty
Zariski opens of the affine line meets the diagonal, because
both opens are cofinite in the infinite field \(k\). The
diagonal is therefore dense, but proper, in the product topology.

Serre's coordinate criterion says that a map to a locally
closed algebraic set is regular precisely when all its coordinate
functions are regular. Applied to the two coordinate blocks,
it proves the assertion about maps into the product, and
therefore those about projections, fixed-point sections and
products of regular maps.
For the converse, choose \(t\in T\), \(t'\in T'\).
The composite of \(x\mapsto(x,t')\), \(g\times h\), and the
projection to \(V\) equals \(g\); the other fixed-point section
recovers \(h\). Thus a regular product has regular factors.
A bijective product of maps from nonempty sets has bijective
factors. Its inverse is \(g^{-1}\times h^{-1}\), to which
the same argument applies, since \(V,V'\) are then nonempty.
This proves the isomorphism assertion.
\end{proof}

The nonemptiness restriction is needed in the converses.
If \(T'=\varnothing=V'\), every product \(g\times 1_{T'}\)
is the unique isomorphism of empty varieties, whatever the set
map \(g\) is. For an explicit nonregular \(g:k\to k\), take
\(g(0)=1\) and \(g(x)=0\) for \(x\ne0\); a constant map
\(\mathbb A^1_k\to\operatorname{Spec}k\) supplies a regular
but noninvertible factor.

\subsection{Finite presentations in a topos}
\label{c4agbasic21:approximation-section}

We use Deligne's locally filtered colimits as recalled by
Illusie \cite[I, 2.2.5]{c3as001j-illusie1}.
For an object \(U\) of the topos, a constant complex on
\(\mathcal T/U\) means the constant sheaf associated to an
ordinary complex of modules. Local cofinality of a full
subcategory means that every object admits a map to an object
of that subcategory after a covering of its base.

\begin{proposition}[Illusie's finite-presentation approximation]
\label{c4agbasic21:finite-approximation}
Let \(A\) be a ring, viewed also as a constant ring object
of a Grothendieck topos \(\mathcal T\), and let
\(u:E\to F\) be a map of cochain complexes of \(A\)-modules.
For \(U\in\mathcal T\), let \(L_u(U)\) be the comma category
whose objects are commutative squares
from an ordinary map \(v:C\to D\) of complexes of
degreewise finitely presented \(A\)-modules to \(u(U)\).
Morphisms are maps of these arrow diagrams over \(u(U)\);
restriction along \(V\to U\) gives the local indexing category
\(L_u\). Equivalently, the source diagrams are constant on
\(\mathcal T/U\) and map to \(u|_U\).
\begin{enumerate}
\item The category \(L_u\) is locally filtered, and its
tautological local system has colimit \(u\), degree by degree.
\item If \(E^q=F^q=0\) for \(q>a\), the full subcategory
\(L_u^{\leq a}\) of diagrams vanishing above \(a\) is
locally cofinal and has the same colimit.
\item Assume in addition that \(A\) is Noetherian and
\(H^q(\operatorname{Cone}(u))=0\) for all \(q\geq b\).
Inside \(L_u^{\leq a}\), the full subcategory of diagrams
\(v\) with \(H^q(\operatorname{Cone}(v))=0\) for all
\(q\geq b\) is locally cofinal.
\end{enumerate}
In particular these categories give the systems of finite
presentations with the three asserted properties.
\end{proposition}

\begin{proof}
This is Illusie's Lemma~2.2.6, Remark~2.2.6.1 and
Lemmas~2.2.7--2.2.9
\cite[I, pp.~28--37]{c3as001j-illusie1}.
We describe the finite-data constructions, including the
refinements responsible for the last assertion.

The zero diagram gives an object of each fiber.
Direct sum gives a common successor of two diagrams.
The degreewise cokernel of the difference of two parallel
maps equalizes them and remains finitely presented in each
degree: the image being killed is finitely generated.
Thus each \(L_u(U)\) is filtered.
A section in degree \(q\) is represented by a free disk with
one generator in degrees \(q,q+1\), mapped to the section
and its differential. For a section of \(E\), use the same
disk in the target with its image under \(u\); for a section
of \(F\), use zero source.
If a representative maps to zero, quotient by the
subdiagram generated by that element, its differential and
its image under the arrow. This imposes only finitely many
relations in every affected degree. These constructions give
local surjectivity and local injectivity of the degreewise
colimit map, hence the claimed isomorphism after sheafification.
When \(u\) vanishes above \(a\), quotient a diagram by its
subcomplex in degrees \(>a\). Its map to \(u\) factors
through this quotient, proving the second assertion.

For the last assertion start with \(v:C\to D\) over \(U\),
with structure maps \(\alpha:C\to E|_U\) and
\(\beta:D\to F|_U\).
The following are Illusie's two extension operations.
All the additional modules \(M\) are finite free, and
all lifts into sheaves are taken after a covering.

First, suppose that \(H^{q+1}(u)\) is injective.
The kernel of \(H^{q+1}(v)\) is finitely generated.
Choose cycles \(c:M\to Z^{q+1}(C)\) generating it and
\(t:M\to D^q\) with \(dt=vc\).
Choose \(s:M\to E^q|_U\) with \(ds=\alpha c\).
Then \(\delta=us-\beta t\) is a cycle.
Adjoin \(M\) in degree \(q\) to \(C\) and \(D\),
with outgoing differentials \((c,d)\) and \((0,d)\).
The new map in that degree and its structure maps are
\[
 \begin{pmatrix}1&0\\t&v\end{pmatrix},
 \qquad (s,\alpha),\qquad(\delta,\beta).
\]
Incoming differentials have zero component in \(M\).
The displayed identities ensure that these are chain maps.
The quotient arrow is the identity on \(M\) placed in
degree \(q\); in degree \(q+1\) the kernel has been killed,
while the image of the cohomology map is unchanged.

Second, suppose \(H^q(u)\) is surjective and \(H^{q+1}(v)\)
is injective. The cone exact sequence makes
\(H^q(D)\to H^q(\operatorname{Cone}(v))\) surjective.
Choose \(t:M\to Z^q(D)\) whose classes generate this
last module, then \(s:M\to Z^q(E|_U)\) lifting their
images. Now \(\delta=us-\beta t=d\epsilon\) for a map
\(\epsilon:M\to F^{q-1}|_U\).
Adjoin \(M\) to \(C^q\), with zero outgoing differential
on \(M\); adjoin the identity disk \(M\to M\) in degrees
\(q-1,q\) to \(D\).
Define the new arrow in degree \(q\) by the same matrix
as above, and in degree \(q-1\) by \(x\mapsto(0,vx)\).
Use \((s,\alpha)\) on the source, and
\((\epsilon,\beta),(\delta,\beta)\) on the two affected
target degrees. These formulas again give chain maps.
The added disk is acyclic; the chosen generators make
the new \(H^q(v)\) surjective, and \(H^{q+1}(v)\) is
unchanged.

Noetherianity makes the cone cohomology and the kernels
in these operations finitely generated.
Starting with the automatic injectivity in degree \(a+1\),
perform the second operation for \(q=a,a-1,\ldots,b\).
After a step with \(q>b\), perform the first operation
with index \(q-1\), so that \(H^q(v)\) becomes injective
without losing surjectivity. Higher degrees are unaffected.
The result has \(H^q(v)\) bijective for \(q>b\) and
surjective for \(q=b\), which is precisely the required
cone vanishing. Only finitely many coverings and
extensions are used. If \(b>a\), the cone already
vanishes in the required degrees.
Every object thus locally maps to one in the indicated
full subcategory; this is the asserted local cofinality.
\end{proof}

Here cofinality concerns the specified comma category.
The construction supplies successors within that category;
it does not assert that every other presentation of \(u\)
as a filtered colimit contains such successors.
For example, in the topos of sets let \(A=k\) be a field and
index \(v_i:0\to k[0]\) by the nonnegative integers, taking
all strict transition maps to be zero. Their colimit is the
zero arrow \(0\to0\), whose cone is acyclic. With \(a=b=0\),
however, every individual cone has nonzero \(H^0=k\).
The subsystem satisfying that vanishing is empty.

\begin{lemma}[Free modules and locally filtered colimits]
\label{c4agbasic21:free-local-colimit}
Let \(L\) be a locally filtered category over a Grothendieck
topos \(\mathcal T\). Let \((S_i)\) and \((A_i)\) be local
inductive systems of sets and rings indexed by \(L\), and set
\[
 S=\varinjlim_L S_i,\qquad A=\varinjlim_L A_i.
\]
The canonical map of \(A\)-modules
\[
 \varinjlim_L A_i^{(S_i)}\longrightarrow A^{(S)}
\]
is an isomorphism.
\end{lemma}

\begin{proof}
This is Illusie's Lemma~2.2.10
\cite[I, pp.~37--38]{c3as001j-illusie1}.
A local section of the free module is locally a finite
linear combination of basis sections. Represent its finitely
many coefficients and basis sections at local indices and
pass to one common successor; this proves local surjectivity.
An equality in the free-module sheaf is locally witnessed
by finitely many defining additive, scalar and
basis-identification relations. Represent this finite data
at a common local index, then pass to a further successor
where its finitely many required equalities hold.
The two sums are equal there. This proves local injectivity.
Sheafification gives the isomorphism, and the construction
respects the action of the colimit ring \(A\).
\end{proof}

\section{Quotients, refinements, and Hilbert polynomials}

\begin{theorem}[Group spaces over a normal curve]\label{c4agbasic22:group-space-curve}
Let \(T\) be a locally Noetherian normal scheme of dimension one.
A separated group algebraic space locally of finite type over \(T\) is a scheme.
\end{theorem}
Anantharaman's Theorem~4.B and its normal-base proof in Section~4.2
of \cite{C4Anantharaman1973} prove this statement; Raynaud states it
as Theorem~3.3.1 of \cite{C4Raynaud1970} and refers to Anantharaman
for the complete proof. Schematic closure of the generic fiber and
gluing reduce the argument to flat groups over a trait. A finite
extension of the fraction field, followed by normalization, reduces
finite-type pieces to smooth almost homogeneous spaces. Raynaud's
ample-divisor method makes these pieces quasi-projective and gives
the finite-set affine-neighborhood property needed for effective
descent. Suitable finite-type open subgroups and their translated
pieces then cover the locally finite-type group. Flatness of the
original group space is not a hypothesis.

\begin{proposition}[Rank and flatness for a finite relation]\label{c4agbasic22:finite-rank}
Let \((U,R,s,t,c)\) be a groupoid scheme over \(S\), with \(s,t\)
finite locally free and \((t,s)\) an equivalence relation. Assume that
every nonempty closed subset of \(U\) contains a point whose equivalence
class is contained in an affine open. Let \(q:U\to M\) be its represented
quotient. For every integer \(n\geq0\), \(q\) has constant degree \(n\)
if and only if \(s\) does. For every structure map \(S\to T\),
\(U\to T\) is flat if and only if \(M\to T\) is flat.
\end{proposition}
\begin{proof}
The effective quotient theorem, \cite[Tag~07S6]{Stacks}, makes \(q\)
finite locally free and surjective and identifies \(R\) with
\(U\times_M U\). Thus \(s\) is a base change of \(q\); ranks of finite
locally free modules are preserved by base change and detected by a
surjective base change. This proves the rank assertion, including the
vacuous empty case when \(n=0\). Flatness of \(M/T\) implies flatness of
\(U/T\) by composition. Conversely, flatness of \(U/T\) descends along
the faithfully flat map \(q\), by \cite[Tag~02JZ]{Stacks}.
These are the rank and flatness arguments of FGA~212,
Corollaries~5.4--5.5 \cite{C4FGA212}.
\end{proof}

\begin{proposition}[A proper flat groupoid with finite inertia]\label{c4agbasic22:proper-groupoid}
Let \(S\) be locally Noetherian and \((U,R,s,t,c)\) a groupoid scheme
over \(S\). Suppose that \(U/S\) is separated and locally of finite type,
that \(s,t\) are proper and flat, and that
\((t,s):R\to U\times_S U\) is finite. There is an algebraic space
\(M\), locally of finite type over \(S\), and a surjective proper open
map \(q:U\to M\). Its underlying topological space is the orbit quotient
of \(|U|\), its geometric fibers are the geometric orbits, and
\[
 R\longrightarrow U\times_M U
\]
is surjective. If \((t,s)\) is an equivalence relation, it is effective,
and \(q\) is faithfully flat and locally of finite presentation.
\end{proposition}
\begin{proof}
Let \(\mathcal X=[U/R]\). Flatness and local finite presentation of
the two projections make this an algebraic stack, and
\(U\to\mathcal X\) is a representable proper flat surjection:
after pullback along \(U\to\mathcal X\), it is a projection \(R\to U\).
The stabilizer is the pullback of the finite arrow map along the diagonal
of \(U/S\). Hence the inertia of \(\mathcal X\) is finite.
The finite-inertia quotient theorem gives a coarse space
\(\pi:\mathcal X\to M\), a separated quasi-compact universal
homeomorphism, with \(M/S\) locally of finite type
\cite[Tags~06FI, 06PR, 0DUT, 0DUX]{Stacks}.
These are the modern coarse-space inputs; see also
\cite[Theorem~6.12]{C4Rydh2013}.

The composite \(q\) is universally closed and quasi-compact.
It is locally of finite type, and it is separated because \(U/S\)
is separated. Therefore \(q\) is proper. The atlas map is open, and
\(\pi\) is a homeomorphism on underlying spaces, so \(q\) is open.
The same description, after extension to algebraically closed fields,
identifies its fibers with the orbits. Two geometric points of \(U\)
with the same image in \(M\) have isomorphic images in \(\mathcal X\);
such an isomorphism is an arrow of \(R\). This proves surjectivity of
\(R\to U\times_M U\), since points can be tested after algebraic closure
of residue fields. The quotient topology follows from the open
surjection \(q\).

When the relation is an equivalence relation, the inertia is trivial,
so \(\mathcal X\) is an algebraic space
\cite[Tag~04SZ]{Stacks}. Its coarse map is then an isomorphism.
The atlas \(q\) is faithfully flat and locally of finite presentation,
and the definition of the quotient stack gives
\(R=U\times_M U\).
\end{proof}

\begin{proposition}[The quasi-projective refinements]\label{c4agbasic22:quasiprojective-quotient}
In Proposition~\ref{c4agbasic22:proper-groupoid}, suppose in addition
that \(U/S\) is quasi-projective. If \(S\) is Noetherian, then \(M\)
is a quasi-projective scheme in either of the following cases:
the groupoid is an equivalence relation, or its finite inertia is flat.
Over a locally Noetherian base, these conclusions hold locally on the
base and in particular \(M\) is a scheme.
\end{proposition}
\begin{proof}
In the equivalence-relation case \(q\) is proper and faithfully flat.
If the inertia is flat, it is also of finite presentation; the coarse
map is an fppf gerbe by \cite[Remark~6.13]{C4Rydh2013}.
Thus \(q\) is again flat, and the preceding proposition makes it
proper and surjective.

We give the Hilbert-scheme argument for any proper flat surjection
\(q:U\to M\) in this situation. The graph
\(U\to U\times_S M\) is proper: its source is proper over \(M\)
and its target is separated over \(M\), because \(U/S\) is separated.
Being a proper monomorphism, this graph is a closed immersion.
It defines a proper flat family of closed subschemes of \(U\), and hence
a classifying map \(j:M\to\operatorname{Hilb}_{U/S}\).
Choose a relatively very ample line bundle on \(U\). Since \(M\) is
Noetherian and quasi-compact, only finitely many Hilbert polynomials
occur. The relevant finite union \(H\) of Hilbert schemes is
quasi-projective over \(S\).

The map \(j:M\to H\) is a monomorphism. Indeed, if two maps
\(a,b:T\to M\) give the same closed family \(Z\subset U\times_S T\),
then \(Z\to T\) is faithfully flat and the two maps to \(M\) agree
after this base change, since both are the restriction of \(q\).
They therefore agree on \(T\). The map \(j\) is of finite type, hence
quasi-finite and separated. The quasi-finite form of Zariski's main
theorem makes it quasi-affine. Consequently \(M\) is a scheme and is
quasi-projective over the quasi-projective scheme \(H/S\).
This argument can be applied on every Noetherian affine open of a
locally Noetherian base.

The quasi-projective Hilbert components are supplied by
FGA~221, Section~4(a), pp.~266--267 \cite{C4FGA221}.
The construction follows the Hilbert-family method in
\cite[Theorem~6.8 and its proof; Theorem~6.9]{C4Nitsure2005}, which
attributes its detailed proof to Altman and Kleiman.
\end{proof}
FGA~212, Theorem~6.1, assumes quasi-projectivity of \(U/S\) and also
asserts schematicity; its published erratum, p.~301, restricts the
given quasi-projectivity proof to the equivalence-relation case
\cite{C4FGA212}. Proposition~\ref{c4agbasic22:proper-groupoid} records
the coarse-space conclusions under the weaker separated hypothesis.
Lieblich's Remark~3.3.2 \cite{C4Lieblich2006} proves the corresponding
proper-flat-cover refinement over a field, or with a finite flat
quasi-projective cover, and describes the general relative assertion
as an expectation. The proof above supplies the stated two refinements;
it makes no schematicity assertion for general nonflat finite inertia.

\begin{proposition}[A dense scheme quotient]\label{c4agbasic22:dense-quotient}
Let \(S\) be Noetherian and \((U,R,s,t,c)\) a groupoid scheme over \(S\).
Suppose that \(U/S\) is of finite type, \(s,t\) are flat and of finite
type, and \((t,s):R\to U\times_S U\) is quasi-finite. There are a
dense invariant open \(V\subset U\), a scheme \(M\) of finite type over
\(S\), and a surjective open map \(q:V\to M\) whose topological quotient
and geometric fibers are the orbits. Moreover,
\(R|_V\to V\times_M V\) is surjective. If the groupoid is an
equivalence relation, \(q\) may be chosen faithfully flat and of finite
presentation, with \(R|_V=V\times_M V\).
\end{proposition}
This is FGA~212, Theorem~6.2 \cite{C4FGA212}. The following proof
uses the finite-inertia coarse-space construction.
\begin{proof}
The stabilizer over \(U\) is quasi-finite and of finite type. It is
finite over a dense open; take the largest such open \(U_0\).
This locus is invariant, because arrows identify stabilizers by
conjugation and finiteness descends under flat base change
\cite[Tags~03I1, 06QQ]{Stacks}. The stack \([U_0/R|_{U_0}]\) has
finite inertia, so has a finite-type coarse algebraic space \(M_0\).
It is quasi-separated: the arrow map is quasi-compact, and the
finite-inertia coarse-space construction preserves this property
\cite[Tags~0DUT, 0DUX, 0DUY]{Stacks}.
Choose a dense open subscheme \(M\subset M_0\)
\cite[Tag~06NH]{Stacks}. Its inverse image \(V\) is open, invariant,
and dense, since the atlas-to-coarse map is open and surjective.
The orbit, topology, and arrow-surjectivity assertions follow exactly
as in Proposition~\ref{c4agbasic22:proper-groupoid}.
For an equivalence relation the quotient stack has trivial inertia,
so it is its own coarse space, and the restricted atlas is fppf.
All schemes here are Noetherian and the atlas is quasi-compact, so it
is of finite presentation.
\end{proof}

\begin{proposition}[Artinian group quotients in two standard cases]\label{c4agbasic22:artinian-standard}
Let \(A\) be an Artinian ring, \(S=\operatorname{Spec}A\), and
\(u:F\to G\) a homomorphism of finite-type \(S\)-group schemes.
Assume \(F/S\) flat and \(\ker u/S\) finite. Suppose also that
\(G/S\) is flat or \(u\) is a monomorphism. Then the right-action
quotient \(Q=G/F\) is a finite-type scheme. The quotient map is open
and surjective, its geometric fibers are the orbits, and
\(G\times_S F\to G\times_Q G\) is surjective.
If \(u\) is a monomorphism, \(q\) is fppf, the last map is an
isomorphism, \(Q\) represents the fppf quotient sheaf, and its formation
commutes with arbitrary base change. If \(G/S\) is flat, formation of
the quotient in locally ringed spaces commutes with flat base change.
\end{proposition}
\begin{proof}
For local Artinian \(A\) and flat \(G\), use SGA~3, VI~A,
Theorem~3.2 and Sections~4.6--4.7, especially Proposition~4.7.1
\cite{C3SGA3VI}. If \(u\) is a
monomorphism, it is a closed immersion by VI~B, Corollary~1.4.2;
VI~A, Theorem~3.3.2 applies without flatness of \(G\).
Inversion identifies its left-quotient convention with the right
quotient here. The fppf sheaf description gives arbitrary base change
in the monomorphism case. The flat base-change assertion in the other
case is the invariant-functions construction of VI~A, Section~4.6,
and its group-quotient application in Proposition~4.7.1.
An Artinian ring is a finite product of local Artinian rings; apply
these statements to the open and closed factors and take their finite
disjoint union. The geometric orbit statement is preserved by this
decomposition and by extension of residue fields.
\end{proof}

\begin{proposition}[The full Artinian finite-kernel quotient]\label{c4agbasic22:artinian-full}
Let \(A\) be Artinian and \(u:F\to G\) a homomorphism of finite-type
group schemes over \(S=\operatorname{Spec}A\). Assume only that
\(F/S\) is flat and \(\ker u/S\) is finite. Then a finite-type scheme
quotient \(q:G\to Q\) exists. It is open and surjective, its geometric
fibers are the orbits, and \(G\times_S F\to G\times_Q G\) is
surjective. It is a categorical quotient among algebraic spaces,
and its formation as such commutes with flat base change.
\end{proposition}
\begin{proof}
Work first over a local Artinian ring with residue field \(k\).
The stack \(\mathcal X=[G/F]\) is algebraic; its inertia is finite
because its stabilizers are conjugates of \(\ker u\).
The finite-inertia theorem gives a coarse algebraic space \(M\),
uniformly categorical, with \(\mathcal X\to M\) a universal
homeomorphism \cite[Tag~0DUT]{Stacks}.
The atlas-to-coarse map is open and surjective, with the required
orbit and arrow properties. The space \(M\) is Noetherian and
quasi-separated, by finite type and the quasi-compact action relation.

Over \(k\), Proposition~\ref{c4agbasic22:artinian-standard} gives
the homogeneous scheme \(H=G_k/F_k\). Equivalently, one can first
divide \(F_k\) by its kernel and then divide \(G_k\) by the resulting
closed subgroup. Thus \(H\) is separated over \(k\), and
\(\mathcal X_k\to H\) is an fppf gerbe: the remaining inertia over
the field is flat. The invariant map \(G_k\to M\) descends to
\(j:H\to M\).

Both \(\mathcal X_k\to H\) and \(\mathcal X_k\to M\) are universal
homeomorphisms; the latter is the composite of the nilpotent thickening
\(\mathcal X_k\to\mathcal X\) with the coarse map. After every
base change \(T\to M\), their maps on underlying spaces show that
\(H\times_M T\to T\) is a homeomorphism. Hence \(j\) is a universal
homeomorphism. It is separated because \(H/A\) is separated, and
it is of finite type because \(H/A\) is of finite type and
\(M/A\) is quasi-separated. It is therefore proper and quasi-finite,
and hence finite.

For an affine open \(W\subset H\), the image \(j(W)\) is open in
\(M\) and has inverse image exactly \(W\). The map
\(W\to j(W)\) is finite and surjective. A Noetherian algebraic space
with a finite surjective affine scheme cover is affine
\cite[Tag~07VP]{Stacks}. These opens cover \(M\), so \(M\) is a
scheme; put \(Q=M\). Uniform categoricality gives the asserted flat
base-change property. The finite product decomposition of an arbitrary
Artinian ring completes the proof.
\end{proof}
FGA~212, Theorem~7.2 \cite{C4FGA212}, states this full scope.
The editorial pointer in SGA~3, V, note~1, refers to VI~A, 3.2--3.3.
Those passages separately handle flat \(G\) and monomorphic \(u\);
the preceding coarse-space argument also treats their remaining case.

\begin{proposition}[Flatness and a normal subgroup]\label{c4agbasic22:normal-subgroup}
In Proposition~\ref{c4agbasic22:artinian-standard}, assume \(u\)
is a monomorphism. Then \(G/S\) is flat if and only if \(Q/S\)
is flat. Formation of \(Q\) commutes with arbitrary base change.
If \(F\) is normal in \(G\), there is a unique group scheme structure
on \(Q\) for which \(q\) is a homomorphism.
\end{proposition}
\begin{proof}
The map \(q\) is faithfully flat. One implication for flatness follows
by composition and the other by faithfully flat descent. Base change
follows from the fppf quotient sheaf description. For normal \(F\),
the quotient sheaf is a sheaf of groups; its multiplication, inverse,
and identity are represented by unique scheme morphisms. Their group
identities and the homomorphism property follow from Yoneda, or after
the fppf cover \(G\to Q\). This is FGA~212, Corollary~7.3
\cite{C4FGA212}; compare SGA~3, VI~A, 3.3.2(v) \cite{C3SGA3VI}.
\end{proof}

\begin{proposition}[Factorization of a field-group homomorphism]\label{c4agbasic22:group-factorization}
For any homomorphism \(u:F\to G\) of finite-type group schemes over
a field \(k\), there is a factorization \(F\to F'\to G\) in which
the first map is the fppf quotient by the closed normal subgroup
\(\ker u\), and the second is a closed immersion. The scheme quotient
\(G/F=G/F'\) exists.
\end{proposition}
\begin{proof}
Every scheme over \(k\) is flat. Apply the monomorphism case to
\(K=\ker u\hookrightarrow F\): its kernel is trivial, even when
\(K\) itself has positive dimension. This gives the group scheme
\(F'=F/K\). The induced map \(F'\to G\) is a monomorphism,
as can be checked after lifting two sections fppf locally to \(F\).
It is quasi-compact, and hence is a closed immersion by SGA~3,
VI~B, Corollary~1.4.2 \cite{C3SGA3VI}. The quotient by this
flat closed subgroup exists by the monomorphism case again.
Its quotient sheaf is also the quotient by \(F\), since
\(F\to F'\) is an fppf epimorphism. This is FGA~212,
Corollary~7.4 \cite{C4FGA212}.
\end{proof}

Throughout the next two statements, paracompact spaces are Hausdorff.
\begin{lemma}[A locally finite shrinking]\label{c4agbasic22:shrinking}
For an open cover \(X=\bigcup_{i\in I}U_i\) of a paracompact space,
there are a locally finite open cover \((V_j)_{j\in J}\), a map
\(\alpha:J\to I\), and an open cover \((W_j)_{j\in J}\) such that
\(\overline{W_j}\subset V_j\subset U_{\alpha(j)}\) for every \(j\).
\end{lemma}
\begin{proof}
Choose a locally finite refinement \((V_j)\), with its refinement map.
Paracompact Hausdorff spaces are normal, and the point-finite shrinking
theorem supplies closed sets \(F_j\subset V_j\) covering \(X\).
By normality choose \(W_j\) with
\(F_j\subset W_j\subset\overline{W_j}\subset V_j\).
The \(W_j\) cover because the \(F_j\) do. These are Dieudonn\'e's
Theorems~1 and~6 \cite{C4Dieudonne1944}; see also
Hirzebruch, Section~2.8 \cite{C4Hirzebruch} and Serre's use of the
shrinking in FAC, no.~25 \cite{C2AGBasic02FAC}.
\end{proof}

\begin{lemma}[Refining prescribed intersections]\label{c4agbasic22:intersection-refinement}
Let \(X=\bigcup_{i\in I}U_i\) be an open cover of a paracompact space,
and let \(p\geq0\). For every ordered \((p+1)\)-tuple, with repetitions
allowed, suppose an open cover
\(U_{i_0}\cap\cdots\cap U_{i_p}=\bigcup_k T_{i_0\ldots i_p,k}\)
is specified. There are open neighborhoods \(N_x\) of every \(x\in X\)
and a map \(\gamma:X\to I\) with \(N_x\subset U_{\gamma(x)}\),
such that each nonempty intersection
\(N_{x_0}\cap\cdots\cap N_{x_p}\) lies in one of the specified
\(T_{\gamma(x_0)\ldots\gamma(x_p),k}\).
\end{lemma}
\begin{proof}
Choose \(V_j,W_j,\alpha\) as in the preceding lemma. For each \(x\),
shrink an open neighborhood \(N_x\) so that:
if \(x\in V_j\), then \(N_x\subset V_j\); if \(x\in W_j\),
then \(N_x\subset W_j\); and if \(N_x\) meets \(W_j\), then
\(N_x\subset V_j\). To obtain the last condition, exclude
\(\overline{W_j}\) whenever \(x\notin V_j\). Local finiteness makes
all these requirements finite near \(x\).
For every ordered tuple \((j_0,\ldots,j_p)\) with
\(x\in\bigcap_a V_{j_a}\), shrink \(N_x\) further into one member of
the prescribed cover indexed by \((\alpha(j_0),\ldots,\alpha(j_p))\).
There are only finitely many such tuples, including repetitions.

Choose \(\tau(x)\) with \(x\in W_{\tau(x)}\) and put
\(\gamma=\alpha\tau\). If \(\bigcap_a N_{x_a}\ne\varnothing\),
then \(N_{x_0}\) meets each \(W_{\tau(x_a)}\), so
\(x_0\in\bigcap_a V_{\tau(x_a)}\). The tuple requirement imposed
on \(N_{x_0}\) puts the whole intersection into the required member.
This is the neighborhood argument of FAC, no.~25, and
Hirzebruch's Lemma~2.9.2 \cite{C2AGBasic02FAC,C4Hirzebruch}, with
the ordered tuple requirements retained explicitly.
\end{proof}
Lurie's Lemma~7.2.3.5 \cite{C4LurieHTT} gives the corresponding
refinement for distinct chosen indices with distinct images under the
refinement map. The ordered tuples with repetitions above are handled
by retaining all the finite tuple requirements in the neighborhood
argument.
The formulation is equivalent to the vanishing-refinement form of
Hirzebruch's lemma. One direction applies the result to neighborhoods
where each prescribed section of a zero-stalk presheaf vanishes.
For the converse, for each tuple \(a\) form the presheaf which is
\(\mathbb Z\) on a nonempty open \(B\subset U_a\) contained in no
prescribed member, and zero otherwise, with identity or zero
restrictions. Its stalks vanish. The direct sum over all tuples also
has zero stalks, because its sections have finite support. Apply the
vanishing-refinement lemma to the cochain whose tuple component is
the distinguished generator. Its vanishing on a refined intersection
means exactly that the intersection is empty or lies in a prescribed
member. This also explains why repeated indices cause no exception.

\begin{proposition}[Euler characteristic for linear arrows]\label{c4agbasic22:euler-linear}
Let \(X\) be proper over a field \(k\), and let
\(0\to\mathcal F_1\to\mathcal F_2\to\mathcal F_3\to0\)
be an exact sequence of sheaves of \(k\)-vector spaces. Suppose each
\(\mathcal F_i\) underlies a coherent \(\mathcal O_X\)-module with
its induced \(k\)-action. Then
\(\chi(X,\mathcal F_2)=\chi(X,\mathcal F_1)+\chi(X,\mathcal F_3)\).
The arrows need only be \(k\)-linear.
\end{proposition}
\begin{proof}
Proper coherent cohomology is finite-dimensional, and it vanishes in
sufficiently large degrees. Cohomology of the underlying abelian
sheaf agrees with coherent-module cohomology, so the exact sequence
of sheaves of \(k\)-vector spaces gives a finite long exact sequence
of finite-dimensional \(k\)-vector spaces. The alternating sum of
their dimensions is zero, which is the formula.
The linear-arrow argument is already explicit in FAC, no.~79,
Lemma~1 and Proposition~1 \cite{C2AGBasic02FAC}; proper finiteness
extends its projective setting, using \cite[Tags~03FD, 0BEI, 08AA]{Stacks}.
For the module-linear version see EGA~III, Proposition~2.5.2
\cite{C3EGAIIIone}.
\end{proof}

\begin{proposition}[Degree of the Hilbert polynomial]\label{c4agbasic22:hilbert-degree}
For a coherent sheaf \(\mathcal F\) on \(\mathbf P^n_k\), over any
field, the Hilbert polynomial is zero if \(\mathcal F=0\). If
\(\mathcal F\ne0\), its degree is exactly
\(\dim\operatorname{Supp}\mathcal F\).
\end{proposition}
\begin{proof}
Write \(e=\dim\operatorname{Supp}\mathcal F\). The leading term is
\[
 \frac{1}{e!}\sum_{\dim Z=e}
 \operatorname{length}_{\mathcal O_{\mathbf P^n,\eta_Z}}
       (\mathcal F_{\eta_Z})\deg(Z)\,t^e,
\]
where \(Z\) runs through the top-dimensional irreducible components
of the support. Every displayed multiplicity and projective degree
is positive. Thus the leading coefficient is positive, including
\(e=0\); the zero sheaf is immediate. The formula follows by
additivity and a prime filtration of a graded module presenting
\(\mathcal F\); factors of smaller-dimensional support contribute
lower-degree polynomials. This argument works over every field.
Compare FAC, no.~81, Proposition~6 \cite{C2AGBasic02FAC}, whose
hyperplane proof uses an infinite field. The complete support-degree
statement appears in EGA~IV, Proposition~5.3.1 \cite{c2ag05EGAIVtwo},
over an Artinian local base, and in Hartshorne's Section~1, p.~263
\cite{C4HartshorneHilbert1966}, over any field.
The leading-term method above is also given by
\cite[Tags~0BEN, 0BEV, 0AYT]{Stacks}.
\end{proof}

\begin{proposition}[The constant term and arithmetic genus]\label{c4agbasic22:arithmetic-genus}
Let \(i:X\hookrightarrow\mathbf P^n_k\) be a closed immersion,
including a nonreduced closed subscheme, and let \(P\) be the Hilbert
polynomial of \(i_*\mathcal O_X\). Then
\(P(0)=\chi(X,\mathcal O_X)\), independently of the embedding.
Serre's arithmetic-genus convention in FAC denotes this integer
itself. For pure dimension \(p\), the classical convention satisfies
\(\chi(X,\mathcal O_X)=1+(-1)^p p_a(X)\).
\end{proposition}
\begin{proof}
The Hilbert polynomial equals
\(\chi(\mathbf P^n_k,i_*\mathcal O_X(t))\) for every integer \(t\),
not only sufficiently large ones; see EGA~III, Theorem~2.5.3(i)
\cite{C3EGAIIIone}. A closed immersion is affine, so pushforward
preserves the cohomology of \(\mathcal O_X\). Evaluation at \(t=0\)
therefore gives the asserted intrinsic integer, without any reducedness
assumption. The terminology and sign conversion are FAC, no.~80,
Proposition~5 and Remarks~1--3 \cite{C2AGBasic02FAC}.
For the polynomial and affine-cohomology steps compare
\cite[Tags~08AC, 08AD, 089W]{Stacks}; its Tag~0BYG records the
classical sign convention for proper smooth varieties.
\end{proof}

\section{Cohomology, sparse equations and Frobenius lifts}

Markman's genus-four ideal construction is described in
\cite[Example 8.2.3, pp.~52--54]{C4Markman2025}.
The following obstruction concerns its ideal sheaf itself.
\begin{proposition}[The cyclic genus-four ideal seed]\label{c4agbasic23-501}
Let \(X=\operatorname{Jac}(C)\) be the complex principally polarized genus-four
Jacobian in that construction, with \(\int_Xc_1(\Theta)^4=24\).
Let the cyclic translation group \(G\) have order \(d+1\), and let \(Z\) be the
specified reduced invariant union of \(d+1\) translates of \(W_2\), in the
specified general position, and \(2d(d+1)\) isolated reduced points disjoint
from those surfaces. Put \(Y=X/G\) and \(F_d=I_Z(\Theta)\).
For \(d\geq3\), the invariant group \(\operatorname{Ext}^2(F_d,F_d)^G\) has
dimension greater than the dimension of
\[
 \bigoplus_{q=0}^{2}H^{q+2}(Y,\Omega_Y^q).
\]
Consequently a degree-two semiregularity map with this target cannot be
injective. This is the \(a_3=1\) ideal seed of Example 8.2.3; its
partial-normalization complex and the Orlov transform of an external square
are separate objects.
\end{proposition}
\begin{proof}
Twisting cancels in self-Ext. We give \(\operatorname{Ext}^2(F_d,F_d)\) the
action obtained by this identification with \(\operatorname{Ext}^2(I_Z,I_Z)\)
and the canonical equivariance of \(I_Z\); no linearization of \(\Theta\) is needed.
Write \(Q\) for the isolated points. The sequence
\(0\to I_Z\to\mathcal O_X\to\mathcal O_Z\to0\) gives
\[
 \operatorname{Ext}^2(I_Z,I_Z)\longrightarrow
 \operatorname{Ext}^3(\mathcal O_Z,I_Z)\longrightarrow H^3(X,I_Z).
\]
For \(z\in Q\), regularity of the four-dimensional local ring gives
\(\operatorname{Ext}^j(k_z,\mathcal O_X)=0\) for \(j<4\), and hence
\[
 \operatorname{Ext}^3(k_z,I_Z)
   \simeq\operatorname{Ext}^2(k_z,k_z)
   \simeq\bigwedge^2T_zX.
\]
These six-dimensional spaces form a direct summand \(V\) of the middle
group. Its map to \(H^3(X,I_Z)\) is zero: by naturality the map factors
through \(\operatorname{Ext}^2(\mathcal O_X,k_z)=H^2(X,k_z)=0\) on each
summand. Thus the inverse image of \(V\) in the first group surjects onto \(V\).
Taking \(G\)-invariants is exact over \(\mathbb C\). Translation acts freely
on \(Q\), so there are \(2d\) orbits, each contributing six dimensions to
\(V^G\). Therefore
\[
 \dim\operatorname{Ext}^2(F_d,F_d)^G\geq12d>28.
\]
For the abelian fourfold \(Y\), \(h^{q+2}(\Omega_Y^q)=
\binom4q\binom4{q+2}\), whose sum for \(q=0,1,2\) is \(6+16+6=28\).
\end{proof}

\begin{proposition}[Quasi-compactness from finite fibers]\label{c4agbasic23-502}
Let \(f:P\to T\) be separated, flat, locally of finite presentation and
locally quasi-finite. Assume that the underlying topological space of \(T\)
is locally Noetherian and every fiber is a finite scheme over its residue
field. Then \(f\) is quasi-compact. In particular this holds for a separated
étale morphism with finite fibers over a locally Noetherian scheme.
\end{proposition}
\begin{proof}
Work over an affine open of \(T\). For the fiber-degree function, Stacks
\cite[Tags 086R and 07RY]{Stacks} supplies upper-level openness and finite
locally closed stratification when the degrees are bounded; neither input
requires quasi-compactness of \(f\). Every point specializes from a generic
point of one of the finitely many irreducible components of \(T\).
Upper-level openness therefore bounds its fiber degree by the degree at
one of those generic points. All these degrees are finite by hypothesis.
Apply the cited stratification. The inverse image of each stratum is finite
locally free over it. Every locally closed subspace of a Noetherian space
is quasi-compact, so these inverse images are quasi-compact. Their finite
union is \(P\). The conclusion is local on the affine opens of \(T\).
\end{proof}

The sparse encodings below use the Boolean-to-polynomial method of
Milovanov \cite[pp.~77--78]{C4Milovanov2019}, with cyclotomic coordinates
and a fixed base field. Prime selection uses the prime number theorem in
a fixed arithmetic progression, for example
\cite[\S2, p.~2]{C4Rudnick2015}. All ensuing counting and multiplicity
assertions follow from the explicit constructions.

\begin{theorem}[Binary sparse encoding and repeated roots]\label{c4agbasic23-503}
Let \(\Phi\) be a CNF formula of width at most three on \(n\geq1\) declared
variables, with \(m\geq1\) clauses; unit and empty clauses are allowed.
Put \(M=m+n\), and let \(S\) be its number of satisfying assignments.
Choose distinct primes \(\ell_i\equiv1\pmod8\) and a different odd prime
\(q\) with \(\operatorname{ord}_q(2)\geq M\). Set
\[
 D=\prod_i\ell_i,\quad N=Dq,\quad B=X^N-1,\quad
 C_a(U)=\sum_{v\in R_a}U^v,\quad
 \Gamma_a(U)=\sum_{v=0}^{a-1}U^v,
\]
where \(R_a\) is the set of nonzero quadratic residues modulo \(a\).
Put \(y_i=Y^{D/\ell_i}\). Form one test for each clause by multiplying its
literal violations: \(1-C_{\ell_i}(y_i)\) for a positive literal and
\(C_{\ell_i}(y_i)\) for a negative literal. Append the \(n\) guards
\(\Gamma_{\ell_i}(y_i)\), and denote the resulting tests by
\(P_0,\ldots,P_{M-1}\). The empty product is one. Over \(\mathbb F_2\) put
\[
 g=\sum_{j=0}^{M-1}X^{Dj}P_j(X^q),\qquad
 E=\sum_{h=0}^{q-1}X^{Dh},\qquad
 H=E+(1+E)g,\qquad T=H^4+XB^2.
\]
The primes can be chosen deterministically with polynomial bounds in
\(n+m\); with those choices these polynomials have polynomial-size sparse
descriptions with binary exponents. The counting and multiplicity
assertions below hold for every admissible choice of the primes.
The finite étale scheme \(Z=V(B,H)\) is the reduced
repeated-root locus of \(T\). Its geometric points are \(KS\) primitive
\(N\)th roots, where
\[
 K=(q-1)\prod_i\frac{\ell_i-1}{2}.
\]
Every repeated root of \(T\) has multiplicity two, every other root is
simple, and every closed point of \(Z\) has degree
\(L=\operatorname{ord}_N(2)=
\operatorname{lcm}(\operatorname{ord}_q(2),\operatorname{ord}_{\ell_i}(2))\),
with \(L\mid K\).
\end{theorem}
\begin{proof}
At a nontrivial \(\ell_i\)th root \(\zeta\), Frobenius permutes \(R_{\ell_i}\),
because \(2\) is a square modulo \(\ell_i\). Thus \(C_{\ell_i}(\zeta)\in\mathbb F_2\).
The residue and nonresidue periods have sum \(-1=1\), and are constant on
the corresponding two exponent cosets. Hence exactly half of the
nontrivial roots give each Boolean value. The guard \(\Gamma_{\ell_i}\) is
one at \(1\) and zero at every other \(\ell_i\)th root.

For \(\alpha^N=1\) set \(\beta=\alpha^D\) and \(\zeta=\alpha^q\).
If \(\beta=1\) then \(E(\alpha)=1\) and \(H(\alpha)=1\).
Otherwise \(\beta\) has order \(q\), \(E(\alpha)=0\), and
\[
 H(\alpha)=\sum_{j=0}^{M-1}P_j(\zeta)\beta^j.
\]
All coefficients lie in \(\mathbb F_2\). The minimal polynomial of \(\beta\)
has degree \(\operatorname{ord}_q(2)\geq M\), so this sum vanishes exactly
when every test vanishes. The guards force every variable coordinate to
be nontrivial; the clause tests then express precisely satisfaction of
\(\Phi\), including unit and empty clauses. The Chinese remainder
decomposition \(\mu_N\simeq\mu_q\times\prod_i\mu_{\ell_i}\) shows that
each satisfying assignment has exactly \(K\) preimages. Each has order \(N\).
Since \(N\) is odd, \(B\) is squarefree; its quotient by \(H\) is therefore
finite étale. Frobenius orbits of primitive \(N\)th roots have length \(L\).
The orders at the \(\ell_i\) divide \((\ell_i-1)/2\), and the order at \(q\)
divides \(q-1\), proving \(L\mid K\).

In characteristic two, \(T'=B^2\). Thus a repeated root of \(T\) must be a
root of \(B\), and there \(T=H^4\). At a common root \(\alpha\), the term
\(XB^2\) has exact order two because \(\alpha\ne0\) and \(B\) has a simple
zero; \(H^4\) has order at least four. Hence the multiplicity is exactly
two, and all other roots are simple.

Finally, the first \(n\) primes in the fixed class \(1\pmod8\) have
polynomial size. Primes of order less than \(M\) divide
\(\prod_{1\leq j<M}(2^j-1)\); the number of distinct such primes is
\(O(M^2)\). Searching a polynomial interval therefore finds the required
\(q\), even after excluding the variable primes. Trial division and
modular powering suffice for a deterministic polynomial-time search.
Each clause expands at most three polynomial-size factors. The tag and
guard factors have polynomially many terms; multiplying the fixed
number of displayed polynomials preserves this bound. Although \(N\)
may be large, its binary length is polynomial.
\end{proof}

\begin{theorem}[A prime-to-characteristic normalization]\label{c4agbasic23-504}
 Retain the formula and test conventions of
Theorem~\ref{c4agbasic23-503}, but fix any prime \(p\) and choose
distinct \(\ell_i,q\equiv-1\pmod{4p}\) with \(\operatorname{ord}_q(p)\geq M\).
Over \(\mathbb F_p\) set
\[
 C_a(U)=-\sum_{v\in R_a}U^v,\qquad
 \Gamma_a(U)=a^{-1}\sum_{v=0}^{a-1}U^v,
\]
and define the clause tests and \(g\) with these polynomials. Put
\[
 W=(1-\Gamma_q(X^D))C_q(X^D),\qquad
 A=(1-W+Wg)\bmod B,\qquad
 K_*={q-1\over2}\prod_i{\ell_i-1\over2}.
\]
For fixed \(p\), the primes can be chosen deterministically with polynomial
bounds in \(n+m\), giving \((A,B)\) polynomial construction size.
For every admissible choice one has \(A(1)=1\), and the common roots
are \(K_*S\) distinct primitive \(N\)th roots.
The integer \(L=\operatorname{ord}_N(p)\) divides \(K_*\), which is prime
to \(p\). The homogeneous degree-\(N\) equations
\[
 V^NA(X/V)=0,\qquad X^N-V^N=0
\]
define a finite étale scheme in \(\mathbb P^1\) with \((K_*/L)S\) closed
points, all of degree \(L\). It is empty for \(S=0\) and geometrically
disconnected whenever \(K_*S>1\).
\end{theorem}
\begin{proof}
For \(a\equiv-1\pmod{4p}\), quadratic reciprocity gives \((p/a)=1\):
for odd \(p\), the reciprocity sign and \((-1/p)\) cancel, and for \(p=2\)
one has \(a\equiv7\pmod8\). Thus the two quadratic periods at nontrivial
\(a\)th roots lie in \(\mathbb F_p\). Since \(a\equiv3\pmod4\), their sum is
\(-1\) and product \((a+1)/4=0\) in \(\mathbb F_p\); they are \(0\) and \(-1\).
Negation interchanges the residue cosets, so each value occurs
\((a-1)/2\) times. Therefore \(C_a\) takes Boolean values with equal fibers.
The normalized guard is one at \(1\) and zero at the other roots.

At an \(N\)th root \(\alpha\), \(W\) is zero when \(\alpha^D=1\) and selects
exactly \((q-1)/2\) nontrivial \(q\)-coordinates otherwise. If \(W=0\) then
\(A=1\); if \(W=1\) then \(A=g\). The same minimal-polynomial argument as
above, now over \(\mathbb F_p\), makes \(g=0\) equivalent to all \(M\) tests
being zero. This proves the claimed count and primitive-order condition.
It also gives \(A(1)=1\). Frobenius orders divide the half-orders because
\(p\) is a square at every chosen prime. Moreover each half-order is
\(-1\pmod p\), hence \(p\nmid K_*\). The least common multiple of the
Frobenius orders is \(L\) and divides the product of the half-orders,
so \(L\mid K_*\).

The polynomial \(B\) is squarefree, and its projective homogenization has
no zero at \(V=0\). Consequently the common zero scheme is finite
étale, with precisely the stated Frobenius orbit lengths.
Prime selection uses the fixed progression \(-1\pmod{4p}\) and excludes
the prime divisors of \(\prod_{1\leq j<M}(p^j-1)\), again only \(O_p(M^2)\)
primes. All expansions have polynomial size for fixed \(p\); reduction
modulo \(X^N-1\) merely reduces binary exponents modulo \(N\) and combines
equal monomials. The empty and disconnected cases follow from the
geometric-point count.
\end{proof}

\begin{proposition}[Degree two along smooth ample sections]\label{c4agbasic23-505}
Let \(X/\mathbb F_q\) be smooth connected projective of dimension
\(n\geq4\), let \(Y\subset X\) be a smooth ample divisor, and let
\(\ell\ne p=\operatorname{char}\mathbb F_q\). Restriction gives a
geometric-Frobenius-equivariant isomorphism
\[
 H^2_{\mathrm{et}}(\overline X,\mathbb Q_\ell)
   \simeq H^2_{\mathrm{et}}(\overline Y,\mathbb Q_\ell),
\]
identifies the characteristic polynomials, and its eigenvalues have
complex absolute value \(q\). It also identifies the two geometric
N\'eron--Severi groups after tensoring with \(\mathbb Q_\ell\), compatibly
with cycle classes. If \(X\) is a product of curves and abelian varieties,
Tate's divisor and zeta-pole-order assertions transfer to \(Y\) after a
finite-field extension defining generators of both N\'eron--Severi
groups. The same conclusions hold for every tower of smooth ample
sections ending in dimension at least three.
\end{proposition}
\begin{proof}
Apply the global Lefschetz theorem
\cite[XIV, Corollary 4.6]{C4SGA2Global} to the affine complement of the
ample divisor, with the smooth-depth input. It gives the comparison in
degrees \(i<n-1\), so in degree two. Restriction is defined over
\(\mathbb F_q\), hence is Frobenius-equivariant. Purity is Deligne's
theorem \cite[Theorem 1.6]{C4DeligneWeilI}.

Here is the Picard comparison needed independently of Tate's conjecture.
Work over the algebraic closure, and write \(Y_r\) for the successive
infinitesimal neighborhoods. The kernel and obstruction groups for
\(\operatorname{Pic}(Y_{r+1})\to\operatorname{Pic}(Y_r)\) are controlled
by \(H^1(Y,\mathcal O_Y(-rY))\) and
\(H^2(Y,\mathcal O_Y(-rY))\). By Serre duality and Serre vanishing, both
are zero for all sufficiently large \(r\), since \(\dim Y\geq3\).
The finitely many preceding additive groups are killed by \(p\).
Successively taking \(p\)th tensor powers therefore kills all the finitely
many lifting obstructions and all the kernel groups. Thus the kernel
and cokernel of
\(\operatorname{Pic}(\widehat X_Y)\to\operatorname{Pic}(Y)\) are killed
by a fixed power of \(p\).
The effective Lefschetz theorem
\cite[XII, Corollary 3.4]{C4SGA2Global} algebraizes a formal line bundle
on a neighborhood of \(Y\). The complement of such a neighborhood is
finite: a positive-dimensional proper closed subset must meet an ample
divisor. Regularity of \(X\) extends a line bundle uniquely across this
codimension-at-least-two complement by Cartier divisors. Consequently
\(\operatorname{Pic}(X)\to\operatorname{Pic}(Y)\) has kernel and cokernel
killed by a power of \(p\).
The map on the reduced \(\operatorname{Pic}^0\) groups is an isogeny:
the degree-one Lefschetz isomorphism identifies their rational Tate
modules, and its kernel has no positive-dimensional abelian part
because all its prime-to-\(p\) torsion is detected by the
fundamental-group surjection of XII.3.5. Passing
to component groups gives the required rational N\'eron--Severi
isomorphism. Cycle classes commute with restriction.

Tate proved the divisor assertion for products of curves and abelian
varieties \cite[Theorems 3--4, pp.~143--144]{C4Tate1966}.
After the stated finite extension, the invariant part of degree two on
\(X\), its divisor classes, and the corresponding groups on \(Y\) are
identified. This transfers the divisor assertion. The cohomological
zeta formula and weights show that the factor with a pole at
\(t=q^{-1}\) comes from degree two only; thus the pole-order assertion
transfers as well. Repeating the argument at each step proves the
tower statement.
\end{proof}

\begin{proposition}[Original-field torsors on a generic hyperplane]\label{c4agbasic23-506}
Let \(X\) be normal integral projective of dimension at least two over an
algebraically closed field \(k\), with a fixed projective embedding.
Let \(\Omega\) be an algebraic closure of the hyperplane parameter-space
function field and let \(Y_\Omega\) be the geometric generic hyperplane.
If \(G\) is a commutative affine finite-type \(k\)-group scheme whose reduced
identity component is unipotent, then
\[
 H^1_{\mathrm{fppf}}(X,G)\longrightarrow
 H^1_{\mathrm{fppf}}(Y_\Omega,G_\Omega)
\]
is injective on the original \(k\)-classes.
\end{proposition}
\begin{proof}
We first treat the elementary factors. Connected finite étale covers
of \(X\) remain connected on an ample hyperplane section by
\cite[XII.3.5 and its normal-case remark]{C4SGA2Global}; apply this
after algebraically closed extension. It detects torsors under every
finite constant group.

Suppose \(\operatorname{char}k=p>0\). A fixed nonzero rational differential
regular on \(X_{\mathrm{sm}}\) remains nonzero on the geometric generic
hyperplane. Indeed, the smooth incidence variety of \((x,H)\) is
integral. If the restriction vanished generically, it would vanish
identically there. At a smooth point where the form is nonzero,
hyperplanes through that point realize all tangent hyperplanes, and
some tangent hyperplane is not annihilated by the form because
\(\dim X\geq2\). This contradicts identical vanishing.
An \(\alpha_p\) torsor yields, from local equations \(z^p=b_i\), the glued
form \(db_i\) on the smooth locus. A zero form makes each \(b_i\) a \(p\)th
power in \(k(X)\); normality makes its unique root regular, and these
roots trivialize the torsor. For a \(\mu_p\) torsor the identical argument
uses \(d\log b_i\) for units, and normality makes both the root and its
inverse regular. The incidence argument therefore detects all
original-field \(\alpha_p\) and \(\mu_p\) classes.

For \(\mathbb G_a\), let \(W\) be the kernel in the finite-dimensional
\(k\)-space \(H^1(X,\mathcal O_X)\). It is stable under semilinear
Frobenius. Its nilpotent part contains a nonzero Frobenius-killed
vector unless it is zero; such a vector would give a nonzero
\(\alpha_p\) torsor, already excluded. On its bijective part, \(F-1\) is
finite étale of degree \(p^{\dim W}\): in coordinates it is
\(A(x_i^p)-(x_i)\) with \(A\) invertible, has Jacobian \(-1\), and is finite
by the leading \(p\)th-power equations. If this part were nonzero,
it would have a nonzero fixed vector over \(k\). Artin--Schreier then
gives a nonzero \(\mathbb Z/p\) torsor in the kernel. Constants over
both \(k\) and \(\Omega\) are surjective under \(u\mapsto u^p-u\), so its
vanishing after restriction in \(H^1(\mathcal O)\) would force its
vanishing as a torsor, a contradiction. Hence \(W=0\).

In characteristic zero, \(\operatorname{Pic}^0(X)\) is proper by
Grothendieck \cite[2.1(ii)]{C3FGA236}. The kernel of restriction to
\(\operatorname{Pic}^0(Y_\Omega)\) has no positive-dimensional abelian
part, since its prime torsion would contradict the preceding
fundamental-group surjection and Kummer theory. Thus that kernel is
finite; finite-type group schemes in characteristic zero are smooth,
so its tangent space is zero. The tangent map on Picard schemes is
restriction on \(H^1(\mathcal O)\), as the transition functions
\(1+\epsilon a_{ij}\) show. This handles \(\mathbb G_a\).

The smooth unipotent component has a finite filtration by
\(\mathbb G_a\)'s \cite[XVII.4.1.1--4.1.3]{C4SGA3XVII}.
The finite commutative quotient has a composition series with factors
finite constant cyclic groups, \(\alpha_p\), and \(\mu_p\); compare the
finite-group reduction in \cite[proof preceding Corollary 3.3.4]{C4CotnerZavyalov2024}.
This citation supplies the classification step, not a stronger
hyperplane theorem under different hypotheses.
It remains to pass across an extension \(0\to H\to G\to Q\to0\).
A class of \(H^1(X,G)\) vanishing on \(Y_\Omega\) maps to zero in
\(H^1(X,Q)\) by induction, so it comes from \(H^1(X,H)\).
On \(Y_\Omega\) this lift is the boundary of a section of \(Q\).
Since \(Y_\Omega\) is proper integral and \(Q\) is affine, the section
is constant in \(Q(\Omega)\). The surjection of finite-type group
schemes \(G\to Q\) is surjective on points over the algebraically
closed field \(\Omega\), so that boundary is zero. Injectivity for
\(H\) now finishes the induction. No step replaces the source by its
scalar extension to \(\Omega\).
\end{proof}

The quadratic relation between cup products and pro-\(p\) relators is
used by McCallum and Sharifi \cite[\S1, equations (4)--(5); Theorems
8.2 and 9.1]{C4McCallumSharifi2003}. We spell out the additional
bounded-denominator and inverse-limit argument required here.
\begin{proposition}[Cup generation forces a companion pole]\label{c4agbasic23-507}
Let \(p\) be odd and \(P=H\rtimes\Gamma\), where \(H\) is free pro-\(p\)
and \(\Gamma=\langle\gamma\rangle\simeq\mathbb Z_p\). Let an involution
\(c\) preserve \(H\) and fix \(\gamma\). Suppose
\[
 \Lambda=\mathbb Z_p[[\Gamma]],\quad R=\Lambda[1/p],\qquad
 H^{\rm ab}=U\oplus T,
\]
where \(c=-1\) on \(U\), \(c=1\) on \(T\), \(U\) is finitely generated over
\(\Lambda\), \(U[1/p]\) is free of finite rank over \(R\), and \(T\) is finite
free over \(\mathbb Z_p\). For a commuting finite action of order prime
to \(p\), assume each even character component \(T_e[1/p]\) is cyclic
over \(R\). Denote its common monic characteristic and minimal
polynomial for \(\gamma\) by \(q_e(z)\).
Let \(\chi(\gamma)=u\in1+p\mathbb Z_p\), \(\chi(c)=-1\), and let \(H\)
act trivially on these coefficient twists. Assume that for every
\(n\geq1\) the even part of
\[
 H^2(P_n,\mathbb Z/p^n(2)),\qquad P_n=H\rtimes\Gamma^{p^n},
\]
is generated by cups of \(c\)-even classes in
\(H^1(P_n,\mathbb Z/p^n(1))\). A cofinal diagonal in the subgroup and
coefficient levels also suffices.
Then, for every root \(\alpha\) of every nonzero \(q_e\), at least one
odd--odd companion numerator has nonzero restriction to
\[
 D_\alpha=(1+T_1)(1+T_2)-\alpha=0
\]
in the bounded-denominator coordinates of an \(R\)-basis of \(U[1/p]\).
Repeated roots are allowed. The later arithmetic pole-separation
application may in addition supply rank one in each odd character;
that extra condition is not used in this implication.
\end{proposition}
\begin{proof}
Here is the companion construction and the relevant integral control.
Pass to the class-two quotient of the free pro-\(p\) group and kill
the brackets with an input from \(T\). Since \(2\) is a unit, its
completed logarithm has the integral law
\(x*y=x+y+\frac12[x,y]\). The remaining central part is
\(N=\widehat{\bigwedge}^2_{\mathbb Z_p}U\).
The \(c\)-minus part gives the canonical \(\Gamma\)-equivariant section
of \(U\), while the plus part gives an extension
\[
 0\longrightarrow N\longrightarrow E\longrightarrow T\longrightarrow0.
\]
Choose a cyclic vector \(v\) of \(T_e[1/p]\) and a lift \(y\in E[1/p]\).
The element \(C_e=q_e(\gamma)y\in N[1/p]\) is its companion numerator.
Changing a lift changes it by \(q_e(\gamma)N[1/p]\).
The action of \(\gamma\) on a two-variable coordinate of \(N\) is
multiplication by \((1+T_1)(1+T_2)\).

A basis of \(U[1/p]\) and finite generation give an integer \(a\) with
\(p^a\Lambda^r\subset U\subset p^{-a}\Lambda^r\) after identifying the
rational modules. The completed exterior square consequently has
uniformly bounded denominators in those coordinates. Enlarge the
coefficient field to a finite extension \(L/\mathbb Q_p\) containing
\(\alpha\) and the character values, with ring of integers \(\mathcal O\).
Continuity on \(T\) gives \(\alpha-1\in\mathfrak m_{\mathcal O}\).
The change of variables
\[
 S=(1+T_1)(1+T_2)-\alpha,\qquad
 T_2={S+\alpha\over1+T_1}-1
\]
is an integral formal change of variables. If all the coordinates of
\(C_e\) vanish on \(D_\alpha\), formal division therefore gives
\(C_e=(\gamma-\alpha)A\) with the same bounded-denominator property.
Antisymmetry is preserved. Write \(q_e(z)=(z-\alpha)r(z)\).
Cyclicity implies \(w=r(\gamma)v\ne0\), even when \(\alpha\) is a
multiple root. The lift \(r(\gamma)y-A\) of \(w\) is killed by
\(\gamma-\alpha\). Thus the extension splits equivariantly over
the eigenline \(W=Lw\).

The lattice \(T_{\mathcal O}\cap W\) is saturated and hence a direct
summand as an \(\mathcal O\)-module. Choose a section \(s:T_{\mathcal O}
\to E_L\) agreeing with that split lift on this lattice. One fixed
power \(p^b\) clears its denominators and all the central coordinates
used below. For \(\delta\in\Gamma\) put
\(\beta_\delta(t)=\delta s(t)-s(\delta t)\); it vanishes on \(W\).

Let \(f,g\) be even degree-one cocycles at any diagonal level.
Averaging under \(c\) shows that they vanish on \(\Gamma^{p^n}\) and
on the \(T\)-part, and are additive on \(U\). Put \(\psi=f\wedge g\).
Writing \(\log h=x+s(t)+z\), the class-two law gives the cochain
\[
 k(h)=-{p^b\over2}f(h)g(h)-\psi(p^bz(h)),\qquad
 dk=p^b(f\smile g)\quad\hbox{on }H.
\]
Extend it by \(k(h\delta)=k(h)\). The remaining two-cocycle has
value \(-\psi(p^b\beta_\delta(t(h')))\); under the
Hochschild--Serre edge map it vanishes on \(W\).
The fixed exponent \(b\) depends on the chosen splitting and
coordinates, not on the level or on \(f,g\).

Both \(H\) and \(\Gamma^{p^n}\) have \(p\)-cohomological dimension one.
The even part of the edge isomorphism is therefore
\[
 H^2(P_n,\mathcal O/p^n(2))^+
 \simeq H^1\bigl(\Gamma^{p^n},
       \operatorname{Hom}(T,\mathcal O/p^n)(2)\bigr).
\]
Set \(V=\operatorname{Hom}(T,\mathcal O)(2)\), with \(\gamma\) acting
by \(B\). The right side is
\[
 V\big/\bigl(p^nV+(B^{p^n}-1)V\bigr).
\]
Corestriction, expressed by the value of a cocycle on the specified
generator, is the quotient transition map; it introduces no additional
factor of \(p\). Continuity gives \(B^{p^n}\to1\), so these quotients
have inverse limit \(V\). Their restriction to the primitive eigenline
lattice has inverse limit \(W^*(2)\), a nonzero \(L\)-space after
inverting \(p\), on which \(\gamma\) has eigenvalue \(u^2/\alpha\).
But cup generation and the preceding cochain calculation say that
\(p^b\) times every class restricts to zero at every level. Passing to
the inverse limit would annihilate that nonzero rational space by
\(p^b\), a contradiction. This proves nonvanishing. The same argument
works on any cofinal diagonal.
\end{proof}

\begin{proposition}[The low-degree pro-\(p\) comparison]\label{c4agbasic23-508}
Let \(S\) be a connected normal affine scheme, \(G=\pi_1^{\text{ét}}(S)\),
and \(P\) its maximal pro-\(p\) quotient. For every finite \(p\)-primary
local coefficient module \(A\) whose action factors through \(P\),
\[
 H^1(P,A)\simeq H^1_{\text{ét}}(S,A),\qquad
 H^2(P,A)\hookrightarrow H^2_{\text{ét}}(S,A).
\]
The maps preserve cup products and commute with finite external
automorphisms. If a character summand of the target in degree two
is generated by cups of degree-one classes, the injection is an
isomorphism on that summand and group cohomology has the same
generation property.
\end{proposition}
\begin{proof}
First compare \(G\) with the étale site. A finite local system is
trivialized by a finite étale cover
\cite[Tag 0DV5]{Stacks}. Over the inverse system of pointed connected
finite étale covers, every degree-one torsor class becomes zero
after a further such cover. Affineness and finite-presentation
descent, or the qcqs continuity theorem
\cite[Tag 09YQ]{Stacks}, justify this assertion for the inverse limit
without any Noetherian assumption on \(S\). The low-degree
Cartan--Leray sequence thus identifies \(H^1(G,A)\) with
\(H^1_{\text{ét}}(S,A)\) and injects \(H^2(G,A)\) into
\(H^2_{\text{ét}}(S,A)\). This is the degree-one and degree-two
argument of \cite[Theorem 14.9 and Remark 14.10]{C4MilneLEC}, with
the cited continuity theorem supplying the arbitrary affine scope.

Let \(N=\ker(G\to P)\). Since \(N\) acts trivially on \(A\),
\(H^1(N,A)=\operatorname{Hom}_{\mathrm{cont}}(N,A)\).
A nonzero \(G\)-equivariant homomorphism has a closed normal kernel
\(N'\) and would make \(G/N'\) an extension of the pro-\(p\) group \(P\)
by the nonzero finite \(p\)-group \(N/N'\). This is a pro-\(p\) quotient
of \(G\) on which \(N\) acts nontrivially, contradicting maximality of
\(P\). Hence \(H^1(N,A)^P=0\). Inflation--restriction gives
\(H^1(P,A)\simeq H^1(G,A)\) and injectivity in degree two.
Functoriality gives the cup and automorphism assertions. A cup in
the target lifts using the degree-one isomorphism; injectivity then
gives precisely the stated conclusion on a cup-generated summand.
No assertion about all higher cohomology is needed.
\end{proof}

\begin{theorem}[The stable summand of a Frobenius lift]\label{c4agbasic23-509}
Let \(\mathcal X\) be proper and flat of finite type over \(\mathbb Z_p\),
and let \(\varphi\) be a \(\mathbb Z_p\)-endomorphism reducing to absolute
Frobenius. For every \(\ell\ne p\) and \(a\geq1\) there are natural
\(G_{\mathbb Q_p}\)-equivariant isomorphisms
\[
 H^i(\mathcal X_{\overline{\mathbb F}_p},\mathbb Z/\ell^a)
 \simeq\mathop{\rm colim}_{\varphi^*}
 H^i(\mathcal X_{\overline{\mathbb Q}_p},\mathbb Z/\ell^a).
\]
The left action factors through the unramified quotient.
With integral \(\ell\)-adic coefficients it identifies with the
canonical summand \(eH^i\) of generic-fiber cohomology, where
\(e=\lim_{n\to\infty}(\varphi^*)^{n!}\).
In particular rational special-fiber cohomology is a
\(G_{\mathbb Q_p}\)-stable direct summand of generic-fiber cohomology.
\end{theorem}
\begin{proof}
We use the tilting, inverse-limit and algebraic--adic comparison
theorems of Scholze \cite[\S\S5--7 and Theorem 9.7]{C4Scholze2012},
and Huber's proper formal-completion comparison
\cite[Remark 4.6(iv)(d), p.~544]{C4Huber1994}.
We describe their application, including the integral limit step.

The morphism \(\varphi\) is finite. It is proper, and its non-quasi-finite
locus is closed and misses the special fiber. A nonempty proper
closed subset over \(\mathbb Z_p\) cannot have image consisting only
of the generic point. Thus that locus is empty, and proper
quasi-finite implies finite. On the formal completion the underlying
topological map is the identity, so every formal affine open is
stable under pullback.
For such an affine with \(p\)-torsion-free ring \(A\), put
\[
 A_\infty=\widehat{\mathop{\rm colim}_{\varphi}A},\qquad
 B=(A/p)^{\rm perf}.
\]
Then \(A_\infty\) is \(p\)-torsion-free and \(A_\infty/p=B\).
The uniqueness of strict \(p\)-rings identifies it with \(W(B)\).
For \(C=\widehat{\overline{\mathbb Q}_p}\) define
\[
 D_B=(W(B)\otimes_{\mathbb Z_p}\mathcal O_C)^{\wedge}_p,
 \qquad R_B=D_B[1/p].
\]
Flatness over the valuation ring and the perfectness of \(B\) give
the Frobenius isomorphism \(D_B/p^{1/p}\simeq D_B/p\).
The perfectoid criterion of \cite[5.1--5.3]{C4Scholze2012} makes
\(R_B\) perfectoid; its tilt is
\[
 \bigl(B\otimes_{\mathbb F_p}\mathcal O_{C^\flat}\bigr)^{\wedge}
     [1/\varpi].
\]
Use the integral closures of the displayed rings of definition as
the plus rings. Theorem 5.2 and Lemma 5.3 identify
\(D_B^a\) with \((R_B^\circ)^a\), so
\(\mathfrak m_C R_B^\circ\subset D_B\).
Since \(\mathfrak m_C^2=\mathfrak m_C\), their common residual
ideal is \(\mathfrak m_C R_B^\circ=\mathfrak m_C D_B\);
the residual image of \(D_B\) is
\(B\otimes_{\mathbb F_p}\overline{\mathbb F}_p\).
If an element modulo this ideal satisfies a monic equation over
that image, lift the coefficients to \(D_B\). The error belongs to
the same ideal, hence to \(D_B\), and can be absorbed into the
constant coefficient. Thus the image of the integral closure is
exactly the integral closure of the residual image. The same
argument applies on the tilted side, with the same perfect
residual algebra. Lemma 6.2 of the source therefore identifies
the chosen plus rings under tilting.
For a formal principal open the condition is
\(|f|=1\), equivalently \(|[\bar f]|=1\); rational localization gives
the completed base change of \(W(B_{\bar f})\).
These identifications therefore glue on a finite formal affine cover.

Properness identifies the generic adic space with the generic
fiber of its formal completion. The finite transition maps and the
affine completed-colimit description give the tilde-limit of the
\(\varphi\) tower in the sense of Definition 7.14.
Indeed a compatible family of bounded valuations defines a valuation
on the direct-limit ring. Every value is represented at a finite level,
where powers of \(p\) are cofinal towards zero; the resulting valuation
is therefore continuous and extends uniquely to the completion by
\(p\)-adic Cauchy approximation. This gives the bijection on points.
Approximation of numerators and denominators gives the dense maps
\(\mathop{\rm colim}_i k(x_i)\to k(x)\) on residue fields.
The argument of Proposition 7.16 then gives the underlying-space
homeomorphism required by Definition 7.14.
After tilting, it is the perfected constant characteristic-\(p\)
model of the special fiber. Apply Huber's comparison first to that
proper Noetherian model over \(\mathbb F_p[[u]]\), and only then
extend scalars to \(C^\flat\). This avoids applying a Noetherian
comparison to \(\mathcal O_{C^\flat}\) itself. Algebraic perfection
is a universal homeomorphism and does not change the algebraic
étale topos. For the completed adic perfection, the corresponding
étale-topos comparison is Corollary 7.19.
Scholze's tilting equivalence (7.12), cohomological continuity
(7.18--7.19), algebraic--adic comparison (9.7), and proper base
change now give the displayed isomorphism for \(\mathbb Z/\ell^a\).
Every construction is functorial in \(C\) and its tilt, so the Galois
action on the special side is the action on the residue field.

Here the word ``variety'' in the statement of Theorem 9.7 causes
no restriction on the proper finite-type scheme under study.
For the finite constant coefficients used here, first discard
nilpotents, which do not change either étale site. For a finite
closed decomposition \(X=Y\cup Z\) there is, on both sites, the
geometric-stalk exact sequence
\[
0\longrightarrow\Lambda_X\longrightarrow
i_*\Lambda_Y\oplus j_*\Lambda_Z\longrightarrow
k_*\Lambda_{Y\cap Z}\longrightarrow0.
\]
Closed-immersion direct image has no higher direct images, and
analytification preserves these finite closed unions and
intersections. The associated long exact sequences, induction on
the number of irreducible components and on the dimension of
their proper intersections, extend the comparison from reduced
irreducible proper varieties to every proper finite-type scheme
needed above.

For completeness let \(M_i=H^i(\mathcal X_{\overline{\mathbb Q}_p},
\mathbb Z_\ell)\) and \(T=\varphi^*\). These are finitely generated
\(\mathbb Z_\ell\)-modules. On every finite quotient of \(M_i\), the
powers \(T^{n!}\) stabilize to the idempotent projecting onto the
eventual image on which \(T\) is invertible. Compatibility gives
an idempotent \(e\) on \(M_i\), commuting with Galois, and
\[
 \mathop{\rm colim}_{T}(M_i/\ell^aM_i)
       \simeq eM_i/\ell^aeM_i.
\]
One must also control the coefficient exact sequences
\[
 0\to M_i/\ell^aM_i\to
 H^i(\mathcal X_{\overline{\mathbb Q}_p},\mathbb Z/\ell^a)
 \to M_{i+1}[\ell^a]\to0.
\]
The transition on the last terms from level \(a+b\) to \(a\) is
multiplication by \(\ell^b\). Bounded torsion in \(M_{i+1}\) makes
this system uniformly pro-zero, also after the exact filtered
colimit under \(T\). The first terms have surjective transitions.
Taking the inverse limit of the finite-coefficient comparison
therefore gives \(H^i(\mathcal X_{\overline{\mathbb F}_p},
\mathbb Z_\ell)\simeq eM_i\), as claimed.
\end{proof}

\begin{theorem}[Tate splitting at every prime]\label{c4agbasic23-510}
Let \(X\) be proper flat of finite type over \(\mathbb Z\), equipped
with commuting endomorphisms \(\psi_q\), one for each rational prime,
reducing to absolute Frobenius modulo \(q\). For every \(p\) and
\(\ell\ne p\),
\[
 H^i(X_{\overline{\mathbb F}_p},\mathbb Q_\ell)
   \simeq\bigoplus_j V_{p,i,j}\otimes\mathbb Q_\ell(-j),
\]
where each \(V_{p,i,j}\) has finite image and is semisimple.
Thus geometric Frobenius is semisimple with eigenvalues \(\xi p^j\),
where \(\xi\) is a root of unity and \(j\in\mathbb Z\).
After a finite extension of \(\mathbb F_p\) these groups are sums
of integral Tate twists. The bounded derived representation
\(R\Gamma_c(X_{\overline{\mathbb F}_p},\mathbb Q_\ell)\) also splits
noncanonically into these groups in their respective degrees.
If \(R_{X,S}\) is the finite product, at the omitted bad primes,
of the local zeta factor divided by the generic Artin--Tate
local factor, all its factors are cyclotomic integral-Tate factors,
including at bad primes.
\end{theorem}
\begin{proof}
Borger proves that the generic compactly supported cohomology of a
separated finite-type \(\Lambda\)-scheme over \(\mathbb Z\) has abelian
Galois action and becomes a sum of integral Tate twists over a
finite cyclotomic extension \cite[6.1--6.2]{C4BorgerLambda}.
His smooth-proper qualification concerns the conductor bound,
not these assertions. Since the action is abelian, the isotypic
Tate spaces for the finite-index subgroup are preserved by the
whole group. Twisting each by the corresponding inverse Tate
character leaves a finite-image representation, which is
semisimple in characteristic zero. Theorem~\ref{c4agbasic23-509}
identifies each special-fiber group with an unramified direct
summand of this representation. It has exactly the asserted form.

Finite-dimensional continuous representations of
\(G_{\mathbb F_p}\simeq\widehat{\mathbb Z}\) are represented by
their invertible Frobenius operators. The corresponding
finite-length \(\mathbb Q_\ell[t,t^{-1}]\)-modules have
\(\operatorname{Ext}^r=0\) for \(r\geq2\), since this ring is a
principal ideal domain. To keep this argument inside the continuous
subcategory, consider a Yoneda two-extension and its intermediate
kernel \(K\). Ambient vanishing of \(\operatorname{Ext}^2\) lifts the
extension of \(K\) by the left endpoint to an extension of the adjacent
finite module by that endpoint. The lifted module remains finite
dimensional, and its eigenvalues are those of its subobject and
quotient. They are \(\ell\)-adic units, so it admits a lattice stable
under Frobenius and its inverse; the powers have compact closure
and define a continuous \(\widehat{\mathbb Z}\)-action.
Thus the Yoneda two-extension vanishes inside the continuous
subcategory too. Higher extensions vanish by the same reduction.
Successive
truncation triangles of a bounded complex therefore split.
This proves the derived assertion, without a canonical splitting.

For \(V/\mathbb F_p\) write
\(Z(V,t)=\exp(\sum_{a\geq1}\#V(\mathbb F_{p^a})t^a/a)\).
The cohomological trace formula
\cite[XV, \S3, no.~2, equation (1)]{C4SGA5Trace}
expresses it as the alternating product of the Frobenius
characteristic polynomials. The displayed eigenvalues and the
same generic Artin--Tate description give the conclusion for
the ratio at each omitted prime and hence for \(R_{X,S}\).
\end{proof}

\begin{example}[A nontrivial bad-factor correction]\label{c4agbasic23-511}
For \(r\geq1\), the scheme
\(X=\mu_{p^r}=\operatorname{Spec}\mathbb Z[t]/(t^{p^r}-1)\) is finite
flat and proper, with commuting Frobenius lifts \(\psi_q(t)=t^q\).
Its generic geometric \(H^0\) has dimension \(p^r\), its special
geometric \(H^0\) at \(p\) has dimension one, and the generic inertia
invariants have dimension \(r+1\). The ratio of the local
zeta factor to the generic inertia-invariant factor is
\((1-t)^r\). In particular the three dimensions for \(\mu_p\) are
\(p,1,2\), and the correction is \(1-t\).
\end{example}
\begin{proof}
The defining polynomial is monic, proving finite freeness.
The power maps commute, and modulo \(q\) they are the absolute
Frobenius. The generic fiber has \(p^r\) distinct geometric points.
The special fiber at \(p\) is supported at one point; nilpotents
do not change its étale cohomology. Local inertia orbits on the
generic roots are indexed by their exact orders \(p^j\), \(0\leq j\leq r\).
Indeed \(\Phi_{p^j}(1+z)\) is Eisenstein for \(j\geq1\), giving total
ramification of the corresponding local cyclotomic extension;
see \cite[Proposition 6.2 and Proposition 7.55]{C4MilneANT}.
The singleton cases for \(p=2\) give the same count.
Frobenius fixes each orbit. Thus the actual factor is
\((1-t)^{-1}\) and the inertia-invariant factor is \((1-t)^{-r-1}\).
Their quotient has the claimed direction and value.
Consequently Theorem~\ref{c4agbasic23-510} does not identify
special cohomology with the generic cohomology or its inertia
invariants, and does not remove this finite correction.
\end{proof}

\begin{proposition}[A vertical blowup cannot lift Frobenius]\label{c4agbasic23-512}
Let \(E\subset\mathbb P^2_{\mathbb F_p}\) be a smooth geometrically
connected plane curve of degree \(d\geq3\), and set
\(\mathcal B=\operatorname{Bl}_E(\mathbb P^2_{\mathbb Z_p})\).
This scheme is proper and flat with generic fiber
\(\mathbb P^2_{\mathbb Q_p}\), and for \(\ell\ne p\) its third special
Betti number is \((d-1)(d-2)\). It has no \(\mathbb Z_p\)-endomorphism
lifting absolute Frobenius. In particular a vertical elliptic
blowup, for which \(d=3\) and this number is two, cannot furnish a
proper counterexample to Theorem~\ref{c4agbasic23-510}.
More generally, any proper flat model with some rational generic
cohomology group zero and the corresponding special group nonzero
admits no such Frobenius lift.
\end{proposition}
\begin{proof}
Locally the center has the regular sequence \((p,F)\), where \(F\)
lifts a defining equation of \(E\). The two blowup charts have
equations \(F=pu\) and \(p=Fv\). The Rees algebra is a subalgebra
of a polynomial algebra over the integral ambient scheme;
thus the blowup is integral and hence flat over the DVR.
Its generic fiber is unchanged. Its special fiber is the reduced
union of \(D=\mathbb P^2\) and the exceptional
\(P=\mathbb P(N_{E/\mathbb P^2_{\mathbb Z_p}})\), a projective-line
bundle over \(E\), meeting along a section isomorphic to \(E\).

The constant-sheaf Mayer--Vietoris sequence for this union is
exact on geometric stalks. The restriction \(H^2(P)\to H^2(E)\)
is surjective, split by pullback from the bundle base.
Since \(H^3(D)=H^3(E)=0\), the sequence gives
\[
 H^3(\mathcal B_{\overline{\mathbb F}_p},\mathbb Q_\ell)
   \simeq H^3(P,\mathbb Q_\ell)
   \simeq H^1(E,\mathbb Q_\ell)(-1).
\]
The last equality is the projective-bundle formula. The plane
curve genus is \((d-1)(d-2)/2\), yielding the stated dimension.
The generic projective plane has zero third cohomology, so
Theorem~\ref{c4agbasic23-509} excludes a Frobenius lift. Its
direct-summand conclusion gives the general obstruction as well.
The base-change inputs here are the constant-coefficient cases
of \cite[XII.5.1--5.2; XVI.2.1]{SGA4}.
\end{proof}

\begin{proposition}[The hypersurface Betti number]\label{c4agbasic23-513}
Let \(X\) be a smooth hypersurface of degree \(d\geq3\) in
\(\mathbb P^{d-1}\) over any field \(k\), and choose
\(\ell\ne\operatorname{char}k\). The primitive middle Betti number
and total geometric étale Betti number are
\[
 b_{d-2}^{\rm prim}={ (d-1)^d+(-1)^d(d-1)\over d},\qquad
 B=d-1+{ (d-1)^d+(-1)^d(d-1)\over d}.
\]
Here primitive means quotient by the ambient middle class when
it exists. As \(d\to\infty\), \(B=\exp(\Theta(d\log d))\).
The formulas hold for every smooth member, independently of
its coherent Frobenius scalar.
\end{proposition}
\begin{proof}
This is the hypersurface calculation in
\cite[\S1.3, Corollary 1.12; \S1.6]{C4HuybrechtsHypersurfaces}.
For a smooth degree-\(\delta\) hypersurface of dimension \(n\),
the tangent sequence gives
\[
 c(T_X)={(1+h)^{n+2}\over1+\delta h},\qquad
 \chi(X)=n+2+{(1-\delta)^{n+2}-1\over\delta}.
\]
Lefschetz and duality identify every nonmiddle Betti number
with the ambient one. Subtracting the \(n+1\) ambient contribution
from this Euler characteristic, with the middle sign,
gives the primitive number. Substitute \(n=d-2\), \(\delta=d\).
The author treats arbitrary characteristic by smooth lifting
and smooth proper comparison; the displayed Chern calculation
therefore gives the same geometric étale numbers over \(k\).
Finally \(\log((d-1)^d/d)=\Theta(d\log d)\), and the remaining
terms do not change this order of growth.
\end{proof}

\begin{proposition}[A torus compact at a real place]\label{c4agbasic23-514}
Let \(K\) be a number field and let \(T/K\) be a torus compact at
one real place \(v_0\). Then
\[
 H^2(K,T)\simeq\bigoplus_v H^2(K_v,T),\qquad
 H^2(K_{v_0},T)=0.
\]
In particular, for \(K=\mathbb Q\) and character lattice
\(L=X^*(T)\) on which complex conjugation is \(-1\),
\[
 \operatorname{Sha}^2(\mathbb Q,T)=0,\qquad H^2(\mathbb R,T)=0,\qquad
 H^2(\mathbb Q,T)\simeq\bigoplus_vH^2(\mathbb Q_v,T),
\]
where \(\operatorname{Sha}^2\) is the kernel of localization at all places.
\end{proposition}
\begin{proof}
Let \(G\) be the finite image of the Galois action on the lattice
\(L\). Compactness at \(v_0\) means that the corresponding involution
\(c\) acts as \(-1\); it is central in \(G\), and \(L^G=0\).
Restriction \(H^1(G,L)\to H^1(\langle c\rangle,L)\) is injective.
Indeed adjust a cocycle trivial on \(\langle c\rangle\) so its
value on \(c\) is zero. Comparing its values on \(cg\) and \(gc\)
gives \(2f(g)=0\), so \(f(g)=0\) because \(L\) is torsion-free.
Continuous cocycles of the absolute Galois group factor through
this finite action: the kernel of the action has no nonzero
continuous homomorphism to a discrete torsion-free lattice.
Thus localization at \(v_0\) already detects \(H^1(K,L)\) and
\(\operatorname{Sha}^1(K,L)=0\).
Global duality \cite[I, Theorem 4.20 and Corollary 4.21,
pp.~65--66]{C4MilneADT} identifies the kernel and cokernel of
localization in \(H^2(T)\) with the dual obstructions supplied by
\(\operatorname{Sha}^1(K,L)\) and \(H^0(K,L)\); both vanish.
Over \(\mathbb R\), \(T\) is a product of \(r\) norm-one circles. In the
exact sequence \(1\to T\to(\operatorname{Res}_{\mathbb C/\mathbb R}
\mathbb G_m)^r\to\mathbb G_m^r\to1\), the adjacent groups
\(H^1(\mathbb R,\mathbb G_m^r)\) and \(H^2(\mathbb C,\mathbb G_m^r)\)
vanish. Hence \(H^2(\mathbb R,T)=0\), proving the last assertion.
\end{proof}

\begin{proposition}[Incomplete Euler factors and a filtration]\label{c4agbasic23-515}
Let \(V\) be a finite-dimensional \(\ell\)-adic representation,
unramified at \(p\), with a finite Galois-stable filtration. Then
\[
 \det(1-\operatorname{Frob}_pT\mid V)
  =\prod_j\det(1-\operatorname{Frob}_pT\mid\operatorname{gr}_jV).
\]
Whenever complex local factors and an Euler product absolutely
convergent in a right half-plane are defined, the incomplete
\(L\)-function \(L^S(V,s)\), with every ramified place in the finite
set \(S\), depends only on the Grothendieck-group class of \(V\).
Every zero-location assertion about this function has the same
dependence. These local factors do not determine extension
classes or period matrices in mixed Tate or Artin--Tate objects.
\end{proposition}
\begin{proof}
In a basis adapted to the filtration, Frobenius is block
triangular, and its diagonal blocks are the graded actions.
Taking determinants proves the local equality, the multiplicativity
method of \cite[XV, \S3, no.~1, Proposition 1(a)]{C4SGA5Trace}.
Rohrlich discusses the same semisimplification principle for
compatible systems in \cite[\S3.7, p.~59]{C4RohrlichRootNumbers}.
Absolute
convergence gives equality of the incomplete products in the
given half-plane. Any meromorphic continuations, when present,
then coincide by uniqueness. This argument asserts neither
existence of continuation nor exactness of inertia invariants
at omitted ramified places. A triangular determinant contains
no information about its off-diagonal extension entries.
\end{proof}

\begin{theorem}[An arithmetic cohomological-dimension gap]\label{c4agbasic23-516}
There is an excellent Dedekind domain \(R\) of characteristic zero
with \(2\in R^\times\), whose fraction field \(K\) is algebraic over
\(\mathbb Q\), such that
\[
 \operatorname{cd}_2K=1,\qquad
 \operatorname{cd}_2U=2
 \quad\hbox{for every nonempty affine open }U\subset\operatorname{Spec}R.
\]
For every nonempty open \(U\), \(\operatorname{Pic}(U)/2\) is an
infinite-dimensional \(\mathbb F_2\)-space. No residue field is
orderable, and
\[
 \sup_{x\in U}\bigl\{\operatorname{cd}_2\kappa(x)
                  +\dim\mathcal O_{U,x}\bigr\}=1.
\]
Here cohomological dimension refers to all two-primary torsion
étale coefficients.
\end{theorem}
\begin{proof}
We first give the quadratic class-group step. Let \(F\) be totally
imaginary, put \(C_F=\operatorname{Pic}(\mathcal O_F[1/2])/2\), and
assume \(r=\dim C_F>0\). For any finite set \(S\) of finite primes
containing the dyadic primes we shall construct a quadratic
\(L/F\) which is unramified inert at every prime in \(S\), for which
\(C_F\to C_L\) is injective and \(\dim C_L\geq2r\).

By class field theory, \(V=C_F\) is the Galois group of the maximal
elementary abelian two-extension \(M/F\) unramified at finite
primes and split at dyadic primes
\cite[V, Theorems 3.5--3.6, p.~158]{C4MilneCFT}.
Over each prime of \(S\), choose one prime of \(M\) and prescribe
there the unit squareclass of the unramified quadratic extension;
prescribe \(1\) at every other prime over it. The unramified
quadratic class is a unit also dyadically: lift an irreducible
residual polynomial \(z^2-z+\bar c\) and use the unit
discriminant \(1-4c\). Local squareclasses are open, so weak
approximation gives \(b\in M^\times\), a unit at these primes,
with the prescribed classes. Choose a \(V\)-invariant ray modulus
\(\mathfrak m\) supported there and sufficiently deep to preserve
them under congruence to one.

The associated ray class field \(E/M\) is Galois over \(F\).
Apply Chebotarev to the Artin image of \([(b)]\) inside
\(\operatorname{Gal}(E/M)\subset\operatorname{Gal}(E/F)\)
\cite[V, Theorem 3.23, p.~164]{C4MilneCFT}.
There is a prime \(\mathfrak p\notin S\) of \(F\), completely split
in \(M\), and a prime \(\mathfrak P\) of \(M\) above it having ray
class \([(b)]\). Consequently
\[
 \mathfrak P=(\eta),\qquad \eta/b\equiv1\pmod{\mathfrak m}.
\]
The generator \(\eta\) is integral because its principal ideal
is the integral prime ideal \(\mathfrak P\).
The conjugate squareclasses \(\sigma\eta\), \(\sigma\in V\), are
independent: at \(\sigma\mathfrak P\) precisely that radicand
has odd valuation. Thus
\[
 \widetilde N=M(\sqrt{\sigma\eta}:\sigma\in V),\qquad
 \operatorname{Gal}(\widetilde N/F)=\mathbb F_2[V]\rtimes V.
\]
The splitting permutes the labeled square roots; independence
makes their algebra a field and guarantees that these
permutations obey the group law.

Here is the finite-group quotient used next. Put
\(G=(V\oplus V)\rtimes\mathbb F_2\), with the last factor
interchanging the two copies, \(H=V\oplus V\), and
\(\Sigma(x,y;\epsilon)=x+y\).
Its kernel is \(A_0\simeq\mathbb F_2\oplus V\), with
\((b,u)\) representing \((u,u;b)\). The section
\(v\mapsto(v,0;0)\) acts by
\(v\cdot(b,u)=(b,u+bv)\). Hence the map
\[
 \mathbb F_2[V]\longrightarrow A_0,\qquad e_g\longmapsto(1,g)
\]
is equivariant and surjective. Quotienting \(\widetilde N/F\)
by its kernel gives \(N/F\) with group \(G\) and \(\Sigma\)-quotient
\(M/F\). Set \(L=N^H\).

Outside dyadic primes and \(\mathfrak p\), the radicands are
units of odd residue characteristic, so their extensions are
split or unramified. They are unramified dyadically by
construction. At \(\sigma\mathfrak P\) inertia is generated by
\(e_\sigma\); its image is conjugate to the interchange element
\(\tau\), and intersects \(H\) trivially. Thus \(N/L\) is unramified
at every finite prime.
For \(\mathfrak q\in S\) let \(v\in V\) be its Frobenius in \(M/F\).
If \(v=0\), exactly one conjugate radicand is the prescribed
unramified nonsquare at the chosen completion. Its Frobenius
maps to \((1,g)\in A_0\), so \(\mathfrak q\) is inert in \(L/F\)
and its prime in \(L\) splits in \(N/L\). This applies to every
dyadic prime. If \(v\ne0\), its decomposition group in \(M/F\)
has order two. Exactly the radicands indexed by \(g,g+v\) are
nonsquares there, so Frobenius over \(M\) maps to \((0,v)\in A_0\).
For a Frobenius lift \(z=(b,u;v)\) over \(F\), the identity
\[
 z^2=(0,bv;0)
\]
forces \(b=1\). Again \(\mathfrak q\) is unramified inert in \(L/F\).
There are no real places to treat.

The elementary abelian extension \(N/L\), unramified and
dyadically split, gives a quotient \(C_L\twoheadrightarrow H\).
Extension of ideals is the transfer map under reciprocity
\cite[V, Proposition 3.18 and following diagram, p.~162]{C4MilneCFT}.
Directly in \(G\) this transfer is
\[
 \operatorname{Ver}(x,y;\epsilon)=(x+y,x+y).
\]
It factors through \(\Sigma\); in particular the additional
ramified quadratic character in \(G^{\rm ab}\) is killed.
The composite \(C_F\to C_L\to H\) is therefore the injective
diagonal \(v\mapsto(v,v)\). The quotient \(H\) has dimension
\(2r\), proving the quadratic step in full.

Start now with \(F_0=\mathbb Q(\sqrt{-35})\) and
\(w=(1+\sqrt{-35})/2\), so \(w^2-w+9=0\).
Minkowski's bound \cite[Theorem 4.3, pp.~70--71]{C4MilneANT},
\((2/\pi)\sqrt{35}<4\), leaves only the primes
of norms two and three to consider. The prime two is inert
and principal. For the primes \(P=(3,w)\) and
\(\bar P=(3,w-1)\) one has \((w)=P^2\), whereas
\[
 N(x+yw)=(x+y/2)^2+35y^2/4
\]
never equals three. Hence \(C_{F_0}\simeq\mathbb Z/2\).
Enumerate the rational primes, beginning with two. At stage
\(n\) apply the quadratic step to all primes above the first
\(n+1\) rational primes. We obtain \(F_{n+1}/F_n\) quadratic,
injective class maps, and dimensions at least doubling.
Put \(K=\bigcup_nF_n\) and
\(R=\bigcup_n\mathcal O_{F_n}[1/2]\).

At each fixed rational prime splitting and ramification stop
after a finite stage. Thus there are finitely many primes of
\(R\) above it and bounded ramification indices. The nonzero
localizations of \(R\) are valuation rings with a discrete value
group, hence DVRs. Each nonzero element lies in finitely many
maximal ideals, since its finite-stage norm has only finitely
many rational prime divisors. To prove Noetherianity, choose
\(0\ne a\in I\) for a nonzero ideal \(I\). At the finitely many
maximal ideals containing \(a\), choose \(b_j\in I\) of minimum
valuation. Then \((a,b_j)\) and \(I\) have identical localizations
at every maximal ideal, so they are equal. Thus \(R\) is
Noetherian and Dedekind. It is excellent by
\cite[Tag 07QS, Proposition 15.53.3(4)]{Stacks}.

Let \(T/K\) be finite. A class in \(\operatorname{Br}(T)[2]\)
and the relation that its double is zero descend to
\(\beta\in\operatorname{Br}(E)[2]\) for a number field \(E\)
containing some \(F_n\), with \(T=EK\).
Only finitely many local invariants are nonzero. Increase \(n\)
until their underlying rational primes are scheduled. At each
such place \(v\) of \(F_n\), every later completion of \(F_m\) has
degree \(2^{m-n}\) over \((F_n)_v\). For a place \(w\) of \(E\) and
any prolongation \(w_m\) to \(EF_m\), the tower formula gives
\[
 v_2([(EF_m)_{w_m}:E_w])
 \geq m-n-v_2([E_w:(F_n)_v]).
\]
One sufficiently large \(m\) therefore makes all these degrees
even, uniformly over all prolongations. Local invariant
restriction multiplies by the degree, including for non-Galois
extensions \cite[III.2.1, equation (29)]{C4MilneCFT}.
All archimedean places are complex. Brauer--Hasse--Noether
\cite[VIII, Theorem 4.2]{C4MilneCFT} kills \(\beta\) at that stage.
Thus \(\operatorname{Br}(T)[2]=0\) for every finite \(T/K\).
Pass to the fixed field of a maximal pro-two subgroup.
Kummer theory and continuity make its \(H^2(-,\mathbb F_2)\)
zero, so \cite[Tag 0DV9]{Stacks} gives
\(\operatorname{cd}_2K\leq1\) for all two-primary torsion
coefficients. A DVR uniformizer at an odd prime has odd
valuation and is not a square in \(K\), proving equality.

Invertible modules and their isomorphisms descend along the
ring union, so \(\operatorname{Pic}(R)/2=\mathop{\rm colim}C_{F_n}\)
is infinite-dimensional. Removing finitely many closed points
quotients this group by finitely many divisor classes. Every
nonempty open \(U\) retains an infinite-dimensional
\(\operatorname{Pic}(U)/2\) and hence nonzero
\(H^2(U,\mu_2)\) by Kummer theory.
Each closed residue field is a union of finite fields with
eventually quadratic transitions; its absolute Galois group
has trivial pro-two subgroup, so its two-cohomological
dimension is zero. The generic field contains the imaginary
quadratic \(F_0\) and the closed residue fields have odd positive
characteristic; none is orderable.

Finally apply \cite[X, Corollary 4.4]{SGA4}, checking explicitly
its hypothesis X.4.2(ii). A closed strict localization of the
one-dimensional integral scheme \(U\) is a strictly henselian
DVR with separably closed residue field of odd characteristic.
Its fraction field has two-cohomological dimension one by
X.2.2(i), equal to its dimension. At a generic point, and on
zero-dimensional irreducible closed pieces, the corresponding
field is separably closed and has dimension zero. Nilpotents
do not change these fields or their étale topoi. Therefore
all required strict-local inequalities hold, and X.4.4 gives
\(\operatorname{cd}_2U\leq\operatorname{cd}_2K+\dim U=2\).
The Kummer lower bound proves equality. At the generic point
the final displayed supremum has value \(1+0\), and at each
closed point value \(0+1\), completing the proof.
\end{proof}

\section{Cohomological dimension, normalization and arithmetic opens}
Throughout this section, cohomological dimension is the bound for all
primary torsion sheaves on the small étale site. For fields it is
Galois cohomological dimension. Every passage from constructible
coefficients to arbitrary torsion coefficients below specifies the
quasicompact quasiseparated setting where continuity is used.

\begin{theorem}[A wild mixed-characteristic affine counterexample]\label{c4agbasic24:517}
Let \(k=\overline{\mathbb F}_2\), let \(W(k)\) be its Witt ring, and set
\[
 A=W(k)[[t]],\qquad U=\operatorname{Spec} A[1/t].
\]
Then \(A\) is a complete excellent regular local ring of dimension two,
but \(H^3(U,\mathbb F_2)\ne0\) and \(\operatorname{cd}_2(U)=3\). Here \(\operatorname{cd}_2\) is étale cohomological dimension for two-primary torsion coefficients.
\end{theorem}
\begin{proof}
This calculation assembles Gabber--Orgogozo's cohomological-dimension
theorems and Kato's ramification calculation in the precise henselian
form recorded by Suzuki.
Put
\[
\begin{gathered}
 R_0=\operatorname{Spec}A[1/2],\quad
 V=\operatorname{Spec}A[1/(2t)],\quad\\
 B=k[[t]],\quad E=k((t)),\quad C=\operatorname{Frac}W(k),\\
 \quad D=(A_{(2)})^h,\quad L=\operatorname{Frac}D.
\end{gathered}
\]
Thus \(D\) is the henselization of the indicated DVR, with residue
field \(E\). Write \(\Lambda=\mathbb F_2\); in characteristic zero
it identifies with every tensor power of \(\mu_2\).
The regular parameters of \(A\) are \(2,t\), and complete Noetherian
local rings are excellent. Gabber--Orgogozo
\cite[Theorems 1.2 and 6.1]{C4B24GO} give
\[
 \operatorname{cd}_2R_0,\operatorname{cd}_2V\leq2,
 \qquad \operatorname{cd}_2L=2.
\]
The characteristic-two dimension invariant of \(E\) is one.
Henselian invariance and the characteristic-two field bound also give
\(\operatorname{cd}_2D=\operatorname{cd}_2E\leq1\).
For the closed point \(z=U\setminus V\), henselian excision and
localization therefore identify
\(H^3_z(U,\Lambda)=H^2(L,\Lambda)\), and give an exact sequence
\[
 H^2(V,\Lambda)\longrightarrow H^2(L,\Lambda)
 \longrightarrow H^3(U,\Lambda)\longrightarrow0.             \tag{24.517.1}
\]
These are bounds for all two-primary torsion sheaves: for such a
sheaf the restrictions to \(D,L,V\) have no cohomology above
degrees \(1,2,2\), respectively. The same support and localization
sequences consequently give \(H^q(U,F)=0\) for \(q>3\).
Thus the upper bound concerns \(\operatorname{cd}_2U\), not only
the cohomology of the constant sheaf.

At the point \(R_0\setminus V=(t)\), whose residue field is \(C\),
two is invertible. Codimension-one purity gives
\[
 H^2(R_0,\Lambda)\longrightarrow H^2(V,\Lambda)
 \longrightarrow H^1(C,\Lambda)\longrightarrow0.
\]
The symbol \(\{t,u\}\) lifts the class of
\(u\in C^\times/C^{\times2}\). Every class in the image of the
first arrow of (24.517.1) is consequently of the form
\(a+\{t,u\}\), with \(a\in H^2(R_0,\Lambda)\).

For \(m\geq1\), let \(U^mH^2(L,\Lambda)\) be generated by symbols
whose first entry is in \(1+2^mD\), and put \(U^0=H^2\).
The absolute ramification index is one and the critical index is two.
Kato's calculation, in \cite[Proposition 6.1.2(1),(3)]{C4B24Suzuki},
identifies
\[
 \operatorname{gr}^0H^2(L,\Lambda)=E^\times/E^{\times2},
 \qquad \operatorname{gr}^1H^2(L,\Lambda)=\Omega_E^1,
\]
by \(v\mapsto\{\widetilde v,2\}\) and
\(x\,d\log y\mapsto\{1+2\widetilde x,\widetilde y\}\).
Suzuki's Propositions 8.1.4, 8.2.1(1),(3), and 8.2.3 show that
\(H^2(R_0,\Lambda)\to H^2(L,\Lambda)\) is injective and strict,
with graded images \(B^\times/B^{\times2}\) and \(\Omega_B^1\).
Here \(A\) is regular, excellent and henselian, its residue field is
perfect, it contains the second roots of unity, and its unique prime
over two has regular quotient \(B\), as those results require.

Suppose \(a+\{t,u\}\in U^1\). Write \(u=2^eu_0\), and divide
\(u_0\) by a square of a Teichm\"uller unit so that
\(u_0\in1+2W(k)\). In grade zero the symbol contributes \(t^e\),
whereas \(a\) contributes a unit of \(B\). The \(t\)-valuation
forces \(e\) to be even. Removing its square puts the symbol in
\(U^1\); strictness then puts \(a\) there too. If \(u=1+2b\),
its grade-one contribution is \(\bar b\,d\log t\), with
\(\bar b\in k\). The grade-one image in question is therefore contained in
\[
 \Omega_B^1+k\,d\log t=B\,dt+k\,t^{-1}dt.
\]
The class \(c=\{1+2/t,t\}\) instead has image \(t^{-2}dt\),
which is outside this subspace. Since \(k\) is perfect, \(t\) is a
two-basis and the ordinary absolute differential modules really are
\(B\,dt\) and \(E\,dt\). Thus \(c\) is not in the image in
(24.517.1); its boundary is a nonzero class of \(H^3(U,\Lambda)\).
Together with the all-sheaf upper bound this proves equality.
\end{proof}

\begin{proposition}[Original-field \(\mu_p\) torsors survive a geometric generic hyperplane]\label{c4agbasic24:518}
Let \(X\) be a normal integral projective scheme of dimension at least two over an algebraically closed field \(k\) of characteristic \(p>0\). Choose a very ample invertible sheaf \(L\) and let \(Y_\Omega\) be the geometric generic hyperplane section, where \(\Omega\) is an algebraic closure of the function field of \(|L|\). Then restriction \(H^1_{\mathrm{fppf}}(X,\mu_p)\to H^1_{\mathrm{fppf}}(Y_\Omega,\mu_p)\) is injective. This is a map on torsor classes defined over the original field \(k\); it does not assert injectivity after tensoring an additive cohomology group with \(\Omega\). This is the multiplicative order-p case of the injectivity for finite commutative group schemes over the original field.
\end{proposition}
\begin{proof}
This is Grothendieck's Corollary 4 in the Montpellier Picard notes,
cote 57, scan 99, printed page 98. The next page gives the
logarithmic-differential method used below
\cite[scans 99--100, printed pp.~98--99]{GrothCote57}.
We expand its normality and generic-incidence steps.

Properness, geometric integrality and algebraic closedness identify
\(H^0(X,\mathcal O_X)^\times=k^\times\). Kummer theory identifies
\(H^1_{\mathrm{fppf}}(X,\mu_p)\) with \(\operatorname{Pic}(X)[p]\).
Choose a pair \((M,\phi:M^{\otimes p}\simeq\mathcal O_X)\).
In local frames, \(\phi\) is given by units \(u_i\) satisfying
\(u_i/u_j=g_{ij}^p\). Hence \(du_i/u_i\) agree and give a
rational differential \(\omega\), regular on the smooth locus.

If \(\omega=0\), then \(u_i=a_i^p\) in \(k(X)\): for a
function field over the perfect field \(k\), the kernel of
\(d:k(X)\to\Omega^1_{k(X)/k}\) is \(k(X)^p\).
Both \(a_i\) and \(a_i^{-1}\) are integral over the local normal
rings where \(u_i\) is a unit. They are therefore units there.
Uniqueness of a \(p\)-th root in a field gives
\(a_i/a_j=g_{ij}\), so the local frames divided by these units
trivialize the pair. Thus a nontrivial torsor yields \(\omega\ne0\).

Take a smooth point \(x\) where \(\omega_x\ne0\). Since
\(\dim X\geq2\), a hyperplane in \(T_xX\) can be chosen on
which \(\omega_x\) remains nonzero. Very ampleness realizes it as
the tangent space of a hyperplane section smooth at \(x\).
On the universal incidence variety over the hyperplane parameter
space, the relative restriction of \(\omega\) is consequently
nonzero on a nonempty open subset. The incidence variety is
integral and dominates the parameter space, so its geometric
generic fiber retains this nonzero relative differential.
Bertini's irreducibility theorem makes that fiber integral.
If the restricted torsor were trivial, its local defining units
would be \(p\)-th powers, and its relative logarithmic differential
would be zero. This contradicts the preceding nonvanishing.
The argument applies to each class over \(k\) itself, exactly as
asserted; it does not tensor an additive cohomology group.
\end{proof}

\begin{proposition}[A uniform first-cohomology bound for arbitrary finite monodromy]\label{c4agbasic24:519}
Let \(k\) be algebraically closed of characteristic \(p>0\), let \((A,\mathfrak m)\) be a complete normal Noetherian local k-algebra of dimension two with residue field \(k\), and put \(U=\operatorname{Spec}A\setminus\{\mathfrak m\}\). Fix a projective regular resolution \(X\to\operatorname{Spec}A\), an isomorphism over \(U\), whose reduced exceptional divisor \(D=\bigcup_i C_i\) has strict normal crossings. Fundamental groups and local-system cohomology are étale, with compatible geometric basepoints; tameness along \(D\) includes separability of residual extensions. There is a constant \(C_A\) such that, for every prime \(\ell\) and every finite-dimensional \(\mathbb F_\ell\)-local system \(M\) on \(U\), whatever its monodromy,
\[
 \dim_{\mathbb F_\ell}H^1(U,M)\leq C_A\dim_{\mathbb F_\ell}M.
\]
One can take \(C_A=2\delta-b+1\) for a reduced parameter curve of the normal surface, with delta invariant \(\delta\) and \(b\) branches. The same bound holds for every finite coefficient field of characteristic \(\ell\).
\end{proposition}
\begin{proof}
The assertion follows from the
functorial curve construction already proved in
Proposition~\ref{c2boundarymain:localsurface}, with empty boundary.
That construction is credited there to
\cite[Part I, equal-characteristic surface argument]{c2boundarymain:targetv2}.
Its inputs from the literature are Katz's equivalence of special covers
\cite[1.3.1, 1.3.3, Theorem 1.4.1]{c2boundarymain:katz},
Beauville--Laszlo patching \cite{c2boundarymain:bl,c2boundarymain:stacksbl},
Grothendieck existence \cite[5.1.3--5.1.7]{c2boundarymain:ega},
and the tame-curve theorem \cite[XIII, Corollary 2.12]{c2boundarymain:sga1}.
We spell out the numerical consequence, which is not contained in
the bare assertion of finite generation.

Choose a reduced parameter curve \(A/\varpi A\), with
normalization \(\prod_{j=1}^b k[[t_j]]\), and write
\(\delta=\dim_k(\prod_jk[[t_j]]/(A/\varpi A))\).
For sufficiently large \(N\) prime to \(p\), the conductor
contains \((t_j^N)_j\). A lift \(y\) makes \(A\) finite free over
\(k[[\varpi]][[y]]\). The cited construction algebraizes the
formal local curve together with its functorially extended annular
cover to a finite flat curve \(C\to\mathbb P^1_{k[[\varpi]]}\).
The normalization of its special fiber is the disjoint union of
\(b\) projective lines. Its only singularity is over zero, with
completed local ring \(A/\varpi A\), hence delta invariant
\(\delta\). Over infinity there are \(b\) distinct smooth
sections, given in the tame coordinates by \(u=v_j^N\).
The normalization sequence on the special fiber gives
\[
 \chi(\mathcal O_{C_0})=b-\delta,
 \qquad p_a(C_0)=\delta-b+1.
\]
Flat proper Euler-characteristic invariance gives the same arithmetic
genus on the generic fiber. The component lemma used in
Proposition~\ref{c2boundarymain:localsurface} makes its geometric
generic fiber integral: reduced special multiplicities eliminate
ramification of its constant field, and the algebraically closed
residue field eliminates the unramified part. Thus the smooth
projective normalization \(\widetilde C\) of that fiber has genus
\(g\leq\delta-b+1\). Its omitted infinity divisor consists of
\(b\) geometric points.

For clarity, the conclusion about fundamental groups uses the
functorial construction on every finite \emph{\'etale} cover of
the punctured surface, not a prime-to-\(p\) truncation.
Normalization, Katz extension, nilpotent lifting, patching of
finite algebras and algebraization preserve products and quotient
maps. A connected cover gives a connected geometric generic curve
by the same component argument. The resulting functor of Galois
categories therefore gives a surjection
\[
 \pi_1^{\mathrm{tame}}(\widetilde C\setminus\{b\text{ points}\})
 \twoheadrightarrow\pi_1(U).
\]
SGA 1, XIII.2.12 gives \(2g+b\) generators and the product relation;
as \(b\geq1\), the last inertia generator can be eliminated.
Consequently \(\pi_1(U)\) has at most
\(2g+b-1\leq2\delta-b+1\) topological generators.

For any prime \(\ell\) and finite \(\mathbb F_\ell\)-module \(M\)
with continuous action of this group, a continuous one-cocycle is
determined by its values on those generators: the cocycle identity
determines it on the generated dense subgroup, and continuity
determines the rest. Hence \(\dim Z^1\leq(2\delta-b+1)\dim M\),
and the quotient \(H^1\) has the same upper bound. Degree-one
étale cohomology of a finite local system equals this continuous
group cohomology by the classification of its torsors. This proves
the full assertion.

The same constant works over every finite extension
\(F/\mathbb F_\ell\). Restriction of scalars preserves the underlying
cochain complex and multiplies both its cohomology dimension and
its coefficient rank by \([F:\mathbb F_\ell]\). Dividing the
prime-field bound by this common factor gives
\(\dim_F H^1(U,M)\leq C_A\dim_F M\).
For the existence of a uniform constant alone, one can also apply
Theorem~\ref{c6localpi:finite-generation} directly: evaluation of a
continuous cocycle at a fixed finite generating set injects
\(Z^1(\pi_1(U),M)\) into the corresponding finite product of \(M\).
This second argument requires no assertion that a cohomology class
factors through a tame quotient.
\end{proof}

\begin{theorem}[Persistent sharp arithmetic curve counterexamples]\label{c4agbasic24:520}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. There exists an excellent Dedekind domain \(R\) of characteristic zero with \(2\) invertible and fraction field \(K\) algebraic over \(\mathbb Q\), with \(\operatorname{cd}_2(K)=1\), such that every nonempty affine open \(U\subset\operatorname{Spec}R\) satisfies \(\sup_{x\in U}(\operatorname{cd}_2\kappa(x)+\dim\mathcal O_{U,x})=1\) but \(\operatorname{cd}_2(U)=2\). Every residue field is nonorderable. Thus the generic-field upper bound and equality with the displayed pointwise supremum fail persistently, even at the smallest positive generic dimension. The general curve bound \(\operatorname{cd}_p(R)\le\operatorname{cd}_p(K)+1\) cannot always be improved by passing to a nonempty localization. On arbitrary Noetherian integral curves, the exact condition for eventual equality is simultaneous surjectivity of the Milnor residue maps on all finite separable normalizations after one localization.
\end{theorem}
\begin{proof}
The excellent arithmetic example, including its persistent
\(\operatorname{Pic}/2\) obstruction and the all-coefficient upper
bound, is Theorem~\ref{c4agbasic23-516}. At its generic point the
displayed pointwise expression is \(1+0\), and at each closed
point it is \(0+1\). This proves the claimed strict inequality on
every nonempty affine open.

We give a precise form and proof of the last assertion. Let \(R\)
be any Noetherian one-dimensional domain, let \(p\) be invertible
in \(R\), and put \(K=\operatorname{Frac}R\) and
\(n=\operatorname{cd}_pK<\infty\). In fact \(n\geq1\): a closed
point of the Dedekind normalization supplies a discrete valuation,
and the henselian valuation bound SGA 4, X.2.2 gives this inequality.
Write \(B\) for the integral
closure of \(R\) in \(K\). The condition is that there exists
\(0\ne a\in R\) such that, for every finite separable \(L/K\)
containing \(\mu_p\), the map
\[
 K_n^M(L)/p\longrightarrow
 \bigoplus_{y\in(\operatorname{Spec}(B_a)_L)^{(1)}}
                  K_{n-1}^M(\kappa(y))/p                       \tag{24.520.1}
\]
is onto. Here \((B_a)_L\) denotes normalization in \(L\).
Equivalently one may require all finite separable extensions, by
the implication from the resulting cohomological bound below.
This condition is equivalent to eventual equality on all sufficiently
small nonempty affine opens. If \(p=2\), enlarge \(a\) once to
clear the denominators in an expression \(-1=\sum u_i^2\) in
\(K\); every residue field of \(R_a\) is then nonorderable.
Such an expression exists because \(\operatorname{cd}_2K\) is finite.

First suppose the ring is Dedekind, say \(D\). The henselization
of each local DVR has fraction field algebraic over \(K\).
SGA 4, X.2.2 therefore gives
\(\operatorname{cd}_p\kappa(y)\leq n-1\); when \(p=2\)
the same theorem excludes orderable residue fields.
Strict localizations are DVRs with separably closed residue field,
whose fraction fields have \(p\)-cohomological dimension one.
Thus the explicit strict-local hypothesis X.4.2(ii) holds, and
X.4.4 gives \(\operatorname{cd}_pD\leq n+1\).
For a finite separable normalization \(Y_L\), finite pushforward
is exact. If \(\operatorname{cd}_pD\leq n\), it follows that
\(H^{n+1}(Y_L,\mu_p^{\otimes n})=0\), and
Proposition~\ref{c4agbasic24:522} proves (24.520.1).

Conversely assume (24.520.1). Let \(F\) be a constructible
\(\mathbb F_p\)-sheaf on \(Y=\operatorname{Spec}D\).
Choose a finite Galois extension \(L/K\) containing \(\mu_p\)
and trivializing its generic fiber \(M\). After removing finitely
many closed points, on an open \(j:V\to Y\) the sheaf is locally
constant and the normalization \(f:Y_L\to Y\) is finite \emph{\'etale}.
For \(G=\operatorname{Gal}(L/K)\), a surjection
\(\mathbb F_p[G]^r\to M\) gives a map
\(P=j_!f_{V*}\mathbb F_p^r\to F\), onto on \(V\).
Let \(N\) be its kernel, \(I\) its image and \(Q\) its cokernel.
The sheaf \(Q\) is supported on finitely many closed points, so
\(H^q(Y,Q)=0\) for \(q>n-1\). Also \(H^{n+2}(Y,N)=0\).
The two exact sequences show that \(H^{n+1}(Y,F)\) is a quotient
of \(H^{n+1}(Y,P)\). Finite base change and extension by zero give
\(P=f_*j'_!\mathbb F_p^r\), where \(j':V_L\to Y_L\).
The omitted closed points again have cohomological dimension at
most \(n-1\), whence
\[
 H^{n+1}(Y,P)=H^{n+1}(Y_L,\mathbb F_p)^r=0.
\]
The last equality follows from (24.520.1) and
Proposition~\ref{c4agbasic24:522}, since \(\mu_p\) is constant
on the normal ring \(D_L\). Devissage and filtered constructible
limits give the assertion for all \(p\)-primary torsion sheaves.
This proves the Dedekind criterion. It is inherited by every open:
the residue map for an open is the projection onto the remaining
closed-point summands.

Return to arbitrary \(R\). Krull--Akizuki says that \(B\) is
Dedekind, with finite fibers and finite residue extensions over
\(R\) \cite[Tags 00PG and 09IG]{Stacks}. The map
\(\nu:\operatorname{Spec}B\to\operatorname{Spec}R\) is integral
and onto; \emph{it need not be finite}. Integral pushforward on
étale sheaves is exact and satisfies arbitrary base change
\cite[Tags 04C2 and 0EYP]{Stacks}. For any constructible
\(\mathbb F_p\)-sheaf \(F\), the unit is injective and gives
\[
 0\longrightarrow F\longrightarrow\nu_*\nu^*F
   \longrightarrow Q\longrightarrow0,
 \qquad Q_{\bar\eta}=0.                                    \tag{24.520.2}
\]
Injectivity follows by applying the conservative pullback along
the surjection \(\nu\); its pullback is split by the adjunction
counit. Generic vanishing follows from integral base change.

Every closed residue field of \(R_a\) has cohomological dimension
at most \(n-1\): choose a point above it in \(B_a\), apply the
Dedekind bound to that residue field, and use invariance under
finite field extension, with the possible real exception already
removed. A torsion sheaf \(Q\) with zero generic stalk on a
Noetherian curve has \(H^q(Q)=0\) for \(q>n-1\).
Indeed write \(Q=\mathop{\rm colim}Q_i\) with constructible
\(Q_i\). The finite generic stalk of each \(Q_i\) maps to zero
at some later stage; the corresponding constructible image is
supported at finitely many closed points. Every cohomology class
therefore dies in degree \(q>n-1\). The passage to the limit is
valid on this coherent étale site
\cite[Tags 03SA and 03Q5]{Stacks}.

Equation (24.520.2) now proves
\(\operatorname{cd}_pB_a\leq n\Rightarrow
\operatorname{cd}_pR_a\leq n\). The reverse implication follows
from exact integral pushforward for arbitrary sheaves on \(B_a\).
Thus the two bounds are equivalent on each such localization.
A good open of \(\operatorname{Spec}B\) omits finitely many
points; their images in \(\operatorname{Spec}R\) are finitely
many closed points, which can all be removed by one element.
Conversely restriction of normalization is normalization. These
facts transport the Dedekind criterion to arbitrary \(R\),
without a finite-normalization or dense-normal-open assumption.
Finally Proposition~\ref{c4agbasic24:527} supplies, after a further
shrinking, the lower bound on every remaining nonempty open.
This proves exactly the eventual-equality equivalence.
\end{proof}

\begin{proposition}[A field-relative affine bound beyond finite type]\label{c4agbasic24:521}
For a scheme \(T\), \(\operatorname{cd}_\ell(T)\) denotes the least bound for étale cohomology of all ell-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(k\) be a field, let \(\ell\ne\operatorname{char}k\), and suppose
\(c=\operatorname{cd}_{\ell}k<\infty\).  Let \(R\) be a \(k\)-algebra domain
whose fraction field \(K\) has finite transcendence degree \(t\) over \(k\).
We do not assume that \(R\) is noetherian or finitely generated.  Then
\[
\operatorname{cd}_{\ell}(\operatorname{Spec}R)\le c+t.
\]
In particular, if \(k\) is algebraically closed, \(K\) is algebraic over
\(k(t)\), and \(R\) is a Dedekind subring of \(K\) with fraction field \(K\),
then \(R\) contains \(k\), its \(\ell\)-cohomological dimension is at most
one, and \(\operatorname{Pic}(R)/\ell=0\).
\end{proposition}
\begin{proof}
Write \(R=\mathop{\rm colim}R_i\), where \(R_i\) runs through
its finitely generated \(k\)-subalgebras. Each is a domain of
dimension at most \(t\). Artin's affine theorem
\cite[XIV, Corollary 3.2]{SGA4}, followed by Hochschild--Serre
over a separable closure of \(k\), gives
\(\operatorname{cd}_\ell(\operatorname{Spec}R_i)\leq t+c\).
A constructible torsion sheaf on \(\operatorname{Spec}R\)
descends to one finite stage, and its cohomology is the filtered
colimit of the cohomology at later stages
\cite[Tags 09YU and 09YQ]{Stacks}. Thus the same uniform bound
holds for every constructible \(\ell\)-primary sheaf on the
limit. Every torsion sheaf is a filtered colimit of constructible
ones on this quasicompact quasiseparated scheme, and cohomology
commutes with that colimit \cite[Tags 03SA and 03Q5]{Stacks}.
This gives the assertion for all coefficients without a
Noetherian hypothesis on \(R\).

For the last assertion, every normalized discrete valuation
\(v\) of \(K\) vanishes on \(k^\times\): that multiplicative
group is divisible, whereas the only divisible subgroup of
\(\mathbb Z\) is zero. Consequently \(k\) belongs to every
local DVR of the Dedekind ring \(R\), and hence to their
intersection \(R\). If \(R\) is a field this is immediate.
The first assertion, with \(c=0,t=1\), gives the dimension
bound. The Kummer injection
\(\operatorname{Pic}(R)/\ell\hookrightarrow H^2(R,\mu_\ell)\)
then proves the claimed vanishing.
\end{proof}

\begin{proposition}[The top-degree Milnor residue obstruction]\label{c4agbasic24:522}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(R\) be a Dedekind domain, let \(p\in R^\times\) be prime, and
put \(K=\operatorname{Frac} R\) and \(n=\operatorname{cd}_p(K)<\infty\). Suppose that \(R\) is not a
field, so \(n\geq1\). For each finite separable extension \(L/K\), let
\(R_L\) be the integral closure of \(R\) in \(L\), and put \(Y_L=\operatorname{Spec} R_L\).
Then \(R_L\) is a finite \(R\)-algebra and a Dedekind domain. Write
\(Y_L^{(1)}\) for its closed points and \(\partial_y\) for the tame
residue in Milnor \(K\)-theory at the discrete valuation of \(y\).
There is a canonical isomorphism
\[
 H^{n+1}(Y_L,\mu_p^{\otimes n})\simeq
 \operatorname{coker}\left[
 K_n^M(L)/p\xrightarrow{(\partial_y)_y}
 \bigoplus_{y\in Y_L^{(1)}}K_{n-1}^M(\kappa(y))/p
 \right].
\]
Here \(K_0^M(E)=\mathbb Z\). No excellence hypothesis is imposed.
\end{proposition}
\begin{proof}
We first check finiteness, since excellence is not among the
hypotheses. Choose a \(K\)-basis \(b_1,\ldots,b_r\) of \(L\)
whose members are integral over \(R\), by clearing denominators
in their monic equations. For \(z\in R_L\), each
\(\operatorname{Tr}_{L/K}(zb_i)\) is integral over \(R\) and
belongs to \(K\); normality puts it in \(R\). Separability
makes the trace pairing nondegenerate. Therefore \(R_L\)
is contained in the finite free trace-dual lattice to
\(\sum Rb_i\), and is a finite \(R\)-module because \(R\)
is Noetherian. Its local rings are one-dimensional normal
Noetherian local domains, hence DVRs. Thus it is Dedekind.

Finite extension does not increase the finite value
\(\operatorname{cd}_pK=n\). At a closed point of \(Y_L\),
the henselian fraction field is algebraic over \(L\).
The henselian DVR theorem \cite[X, Theorem 2.2]{SGA4} implies
\(\operatorname{cd}_p\kappa(y)\leq n-1\). In the case \(p=2\)
it also rules out an orderable residue field. In particular
\(n\geq1\) when the original ring is not a field.

For a finite set \(Z\) of closed points, codimension-one purity
gives
\[
 H^{n+1}_Z(Y_L,\mu_p^{\otimes n})
   =\bigoplus_{y\in Z}H^{n-1}(\kappa(y),\mu_p^{\otimes(n-1)}),
\]
and the next support group is zero by the preceding residue-field
bound. This purity statement for a DVR with \(p\) invertible
uses the tame inertia calculation after strict henselization:
the punctured strict trait has \(p\)-cohomology in degrees zero
and one, with degree one \(\mathbb Z/p(-1)\). It requires no
excellence hypothesis. Taking localization sequences and the
filtered limit over finite \(Z\) gives
\[
 H^n(L,\mu_p^{\otimes n})\longrightarrow
 \bigoplus_yH^{n-1}(\kappa(y),\mu_p^{\otimes(n-1)})
 \longrightarrow H^{n+1}(Y_L,\mu_p^{\otimes n})
 \longrightarrow H^{n+1}(L,\mu_p^{\otimes n})=0.
\]
Voevodsky's norm-residue theorem
\cite[Theorem 6.16]{C4B24Voevodsky} identifies the first two
terms with the indicated Milnor groups. These identifications
respect residues: on a symbol of units and one uniformizer the
cohomological residue is the symbol of the residue units, and
on a symbol of units alone it is zero. The symbol relations give
the compatibility for every class. For degree zero the
identification is \(K_0^M(E)/p=\mathbb Z/p\).
The displayed exact sequence is therefore precisely the asserted
canonical cokernel description.
\end{proof}

\begin{proposition}[A principal quotient controls the punctured affine bound]\label{c4agbasic24:523}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \((B,\mathfrak m)\) be a strictly henselian noetherian local ring
of dimension \(d\), let \(p\) be invertible in \(B\), and let
\(t\in\mathfrak m\). If \(B/tB\) is quasi-excellent, then
\[
 \operatorname{cd}_p\bigl(\operatorname{Spec} B[1/t]\bigr)\leq d.
\]
No quasi-excellence hypothesis on \(B\) is imposed.
\end{proposition}
\begin{proof}
Put \(C=\varprojlim B/t^mB\). The pair \((B,tB)\) is henselian.
The Fujiwara--Gabber comparison theorem in the arbitrary-torsion
form proved by Bhatt--Mathew
\cite[Theorem 6.11]{C4B24BhattMathew} gives, for every torsion
étale sheaf \(F\) on \(\operatorname{Spec}B[1/t]\),
\[
 R\Gamma(B[1/t],F)\simeq R\Gamma(C[1/t],F|_{C[1/t]}).
\]
This comparison is the henselian-pair completion comparison, not
an assertion that the original ring is already quasi-excellent.

The Noetherian ring \(C\) is \(t\)-adically complete, with
\(C/tC=B/tB\). It is local: \(tC\) is in its Jacobson radical
and its quotient is local. The quotient is henselian, and the
complete pair is henselian, so \(C\) is henselian with the same
separably closed residue field as \(B\). Its maximal-ideal
completion is that of \(B\), since reduction modulo every power
of that maximal ideal commutes with the \(t\)-adic completion.
Consequently \(\dim C=\dim B=d\).
The lifting theorem of Nishimura--Nishimura and Gabber, in
Kurano--Shimomoto's detailed presentation
\cite[Theorem 5.1]{C4B24KuranoShimomoto} applies to the complete
pair and says that \(C\) is quasi-excellent.

Gabber's affine theorem over a quasi-excellent strictly local
base, \cite[Expos\'e XV, Corollary 1.2.2]{C4B24ILO},
now bounds \(\operatorname{cd}_p C[1/t]\) by \(d\).
The theorem for constructible sheaves extends to all torsion
sheaves by constructible approximation and cohomological
continuity on this affine scheme. The comparison above transports
that bound to \(B[1/t]\). If this localization is empty, the
same assertion is immediate.
\end{proof}

\begin{proposition}[An affine bound over an arithmetic curve]\label{c4agbasic24:524}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(F\) be a number field, let \(p\) be a prime, and let
\(S=\operatorname{Spec}\mathcal O_F[1/p]\). Suppose that \(p\) is odd or that
\(F\) is totally imaginary. Let \(f:T\to S\) be an affine, flat
morphism of finite type whose generic fiber has dimension at
most \(e\). Then
\[
 \operatorname{cd}_p(T)\leq e+2.
\]
The scheme \(T\) need not be integral or normal.
\end{proposition}
\begin{proof}
We use two results from the literature: arithmetic duality over the
number-ring curve, and Gabber's relative affine theorem.
For \(S=\operatorname{Spec}\mathcal O_F[1/p]\), arithmetic
duality gives \(\operatorname{cd}_pS\leq2\)
\cite[II, Theorem 3.1, Corollaries 3.2--3.4, and Proposition 2.3]{C4MilneADT}.
Here is the top-degree point in that consequence. For a finite
locally constant sheaf \(L\) on an open \(j:V\to S\),
duality identifies \(H_c^3(V,L)\) with the dual of its global
dual sections and makes \(H_c^q(V,L)=0\) for \(q>3\).
Restriction of dual sections to a completion at any omitted
place above \(p\) is injective, since it is detected at the
generic point. Local duality makes the corresponding
\(H^2(F_v,L)\to H_c^3(V,L)\) surjective. The compact-support
localization sequence gives \(H^q(V,L)=0\) for \(q>2\).
Equivalently the same argument applies to \(j_!L\) on \(S\).
A constructible sheaf is obtained from such a sheaf and sheaves
on finitely many closed points, whose residue fields have
\(p\)-cohomological dimension one. Devissage and filtered
limits finish the all-sheaf assertion. The hypothesis on \(p\)
and \(F\) is exactly what removes the real-place two-primary
terms in the duality sequence.

Use the dimension function on \(S\) with value one at the
generic point and zero at closed points. Flatness gives no
vertical irreducible components of \(T\), and the dimension
formula over this excellent regular curve bounds the dimensions
of all fibers by \(e\). For a constructible \(p\)-primary sheaf
\(F'\) on \(T\), the relative affine theorem
\cite[Expos\'e XV, Theorem 1.1.2]{C4B24ILO}
therefore gives
\[
 \delta_S(R^bf_*F')\leq e+1-b.
\]
In particular \(R^bf_*F'=0\) for \(b>e+1\), while
\(Q=R^{e+1}f_*F'\) has zero generic stalk.
Such a sheaf on the Noetherian curve \(S\) has
\(H^a(S,Q)=0\) for \(a>1\). To see this without assuming that
the direct image is constructible, express it as a filtered
colimit of constructible sheaves. Each finite generic stalk
dies at some later stage, whose constructible image is
supported at finitely many closed points. Their cohomology
vanishes above one; continuity proves the assertion.

In the Leray spectral sequence the rows \(b\leq e\) have
\(a\leq2\), and the last row \(b=e+1\) has \(a\leq1\).
Every term of total degree above \(e+2\) is zero.
Filtered constructible approximation on the quasicompact
quasiseparated scheme \(T\) proves the same statement for
arbitrary \(p\)-primary torsion coefficients. Neither normality
nor integrality of \(T\) has been used.
\end{proof}

\begin{proposition}[Dedekind overrings inherit the generic upper bound]\label{c4agbasic24:525}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(D\) be a Dedekind domain, let \(p\in D^\times\) be prime,
and let \(K=\operatorname{Frac} D\) have finite \(p\)-cohomological dimension \(n\).
Suppose \(\operatorname{cd}_p(\operatorname{Spec} D)\leq n\). Then every ring
\(D\subset E\subset K\) satisfies
\[
 \operatorname{cd}_p(\operatorname{Spec} E)\leq n.
\]
Every such \(E\) is a Dedekind domain or a field. It need not be a
localization of \(D\) at a multiplicative subset.
\end{proposition}
\begin{proof}
Krull--Akizuki \cite[Tag 00PG]{Stacks} makes every overring
\(E\subset K\) Noetherian. It is normal because it is an
overring of a Dedekind domain: if a nonzero prime \(q\) of
\(E\) contracts to \(r\), then \(r\ne0\) (write a nonzero
element of \(q\) as \(a/b\) with \(a,b\in D\)). The local
ring \(E_q\) contains the DVR \(D_r\). Its uniformizer is
not a unit in \(E_q\), and the only overrings of a DVR in its
fraction field are that DVR and the field. Thus \(E_q=D_r\).
Every localization at a nonzero prime is a DVR; if there are no
such primes, \(E=K\). The same observation makes contraction
injective on nonzero primes and identifies their residue fields.

For a finite separable \(L/K\), normalization gives
\(D_L\subset E_L\subset L\). The finiteness assertion of
Proposition~\ref{c4agbasic24:522} applies to both rings, and the
preceding local argument again identifies the closed points of
\(E_L\) with a subset of those of \(D_L\), with identical
DVRs. By the Dedekind criterion proved in
Theorem~\ref{c4agbasic24:520}, the residue map for \(D_L\)
is onto whenever \(L\) contains \(\mu_p\). The residue map
for \(E_L\) is its projection onto the remaining summands, so
is onto as well. The converse direction of that criterion
gives \(\operatorname{cd}_pE\leq n\). The field case is the
definition of \(n\). The argument uses overrings directly and
does not identify them with localizations at multiplicative sets.
\end{proof}

\begin{theorem}[The cyclotomic arithmetic Dedekind domain]\label{c4agbasic24:526}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Fix a prime \(p\) and a number field \(F\) containing \(\mu_p\); if \(p=2\),
assume \(i\in F\). Let \(K=F_{\mathrm{cyc}}\) be its cyclotomic
\(\mathbb Z_p\)-extension, and put \(R=\mathcal O_K[1/p]\). Then \(R\) is an excellent
Dedekind domain, \(\operatorname{cd}_p(K)=1\), and every residue field at a closed point
of \(\operatorname{Spec} R\) has \(p\)-cohomological dimension zero. The same assertions
hold after replacing \(K\) by any finite extension \(L/K\) and \(R\) by its
normalization \(R_L=\mathcal O_L[1/p]\).
\end{theorem}
\begin{proof}
We use the elementary local degrees of the cyclotomic tower and
the local-invariant proof of Brauer--Hasse--Noether; compare
\cite[VII, Theorem 7.1, Proposition 7.2 and Lemma 7.3;
III, Theorem 2.1; VIII, Theorem 4.2]{C4MilneCFT}.
Write \(K=\bigcup F_m\), with successive degrees \(p\).
At a finite prime \(v\nmid p\), the tower is unramified and its
Frobenius is the image of the positive integer \(Nv>1\) in the
torsion-free \(\mathbb Z_p\)-part of the cyclotomic character.
It is nonzero: a positive rational integer greater than one is
not a \(p\)-adic root of unity. Its closed generated subgroup
is therefore open in \(\mathbb Z_p\). Thus there are only
finitely many primes over \(v\), with ramification index one,
and their residue degrees are eventually multiplied by \(p\)
at each step. At primes above \(p\), the cyclotomic extension
is eventually totally ramified, so the local degrees likewise
grow through unbounded powers of \(p\).

It follows that the integral closure
\(R=\bigcup\mathcal O_{F_m}[1/p]\) has finite character:
a nonzero element at one finite stage belongs to only finitely
many maximal ideals in the union. At each such ideal the
localization is an unramified union of DVRs with the same
uniformizer, and is again a DVR. These assertions also prove
Noetherianity directly. Given a nonzero ideal \(I\), choose
\(0\ne a\in I\). At each of the finitely many maximal ideals
containing \(a\), choose an element of \(I\) attaining its
least valuation. Those finitely many elements together with
\(a\) generate \(I\), since they generate after localization
at every maximal ideal. Hence \(R\) is Dedekind. A
characteristic-zero Dedekind domain is excellent
\cite[Tag 07QS]{Stacks}.

Every finite extension \(L/K\) has the form \(F'K\) for a
number field \(F'\subset L\), by choosing finitely many
algebraic generators over \(K\). After shifting the finite
base, this is the cyclotomic \(\mathbb Z_p\)-extension of
\(F'\). The same argument applies to
\(R_L=\mathcal O_L[1/p]\), and it is also the finite
normalization of \(R\), by
Proposition~\ref{c4agbasic24:522}'s trace-lattice argument.
At every closed point the residue field is a union of finite
fields with eventually degree-\(p\) transitions. Its absolute
Galois group has trivial pro-\(p\) subgroup, and hence
\(p\)-cohomological dimension zero.

For any such finite \(L/K\), a \(p\)-torsion Brauer class
descends to a finite number-field stage. It has only finitely
many nonzero local invariants. The unbounded local
\(p\)-power degrees just proved kill all of them at a single
later stage, since restriction multiplies each invariant by
the local degree, including for non-Galois extensions.
All archimedean places are complex under the hypotheses.
Brauer--Hasse--Noether therefore gives
\(\operatorname{Br}(L)[p]=0\).
Apply this to all finite extensions and pass by continuity to
the fixed field of a maximal pro-\(p\) subgroup. Since
\(\mu_p\subset F\), Kummer theory identifies its
\(H^2(-,\mathbb F_p)\) with its \(p\)-torsion Brauer group.
The cohomological criterion \cite[Tag 0DV9]{Stacks} gives
\(\operatorname{cd}_pK\leq1\), and the same for every \(L\).
A uniformizer at a prime away from \(p\), chosen at a finite
stage, still has valuation one in the unramified union. It
cannot be a \(p\)-th power. Kummer theory proves the lower
bound one and finishes the proof for \(K\) and for \(L\).
\end{proof}

\begin{proposition}[A generic cohomology class survives shrinking]\label{c4agbasic24:527}
For a scheme \(T\), \(\operatorname{cd}_\ell(T)\) denotes the least bound for étale cohomology of all ell-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(T\) be a noetherian integral scheme with fraction field \(K\), and suppose \(n=\operatorname{cd}_\ell(K)<\infty\). Every nonempty open \(W\subseteq T\) contains a nonempty affine open \(U\) such that
\[
\operatorname{cd}_\ell(U')\geq n
\qquad\text{for every nonempty open }U'\subseteq U.
\]
No excellence assumption is needed.
\end{proposition}
\begin{proof}
If \(n=0\), any nonempty affine open works, since the nonzero
constant sheaf has nonzero degree-zero cohomology.
For \(n>0\), there is a finite discrete \(\mathbb F_\ell\)-module
\(M\) of the absolute Galois group of \(K\) with
\(H^n(K,M)\ne0\). Indeed continuous cohomology commutes with
filtered unions of finite modules; devissage by multiplication
by \(\ell\) reduces a nonzero top-degree class to coefficients
killed by \(\ell\). A finite Galois extension trivializes the
action on \(M\). Spreading its equations and finite \emph{\'etale}
structure extends \(M\) to a finite locally constant sheaf
\(F\) on a nonempty affine open of \(W\).
Continuity towards the generic point
\cite[VII, Theorem 5.7]{SGA4} extends a chosen nonzero class to
\(H^n(U,F)\) after shrinking \(U\) once more.
Its restriction to any nonempty open \(U'\subset U\) cannot
vanish, because its generic restriction is the original
nonzero class. Thus \(\operatorname{cd}_\ell U'\geq n\).
No step uses finite normalization or excellence.
\end{proof}

\begin{proposition}[Quadratic descent with finite two-cohomological dimension]\label{c4agbasic24:528}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(f:T'\to T\) be a torsor under the constant group \(\mathbb Z/2\), and suppose \(\operatorname{cd}_2(T)<\infty\). Then \(\operatorname{cd}_2(T)=\operatorname{cd}_2(T')\).
\end{proposition}
\begin{proof}
Put \(a=\operatorname{cd}_2T'\). Exact finite \emph{\'etale}
pushforward \cite[Tag 04C2]{Stacks} gives \(a\leq\operatorname{cd}_2T<\infty\).
Let \(F\) be any two-primary torsion sheaf on \(T\), and let
\(F^\varepsilon\) be its twist by the sign character of the
given \(\mathbb Z/2\)-torsor. Torsor descent gives two short
exact sequences
\[
 0\longrightarrow F\longrightarrow f_*f^*F
       \longrightarrow F^\varepsilon\longrightarrow0,
 \qquad
 0\longrightarrow F^\varepsilon\longrightarrow f_*f^*F
       \longrightarrow F\longrightarrow0.                 \tag{24.528.1}
\]
On an \emph{\'etale} trivialization of the torsor, the first
sequence is diagonal inclusion into \(F\oplus F\) followed
by difference; the second is antidiagonal inclusion followed
by sum. Interchanging the two sheets changes difference and
antidiagonal by a sign, exactly the descent datum of the twist.
The sequences are locally split and exact for arbitrary
two-primary sheaves, without division by two.

The middle term has no cohomology in degrees above \(a\).
For \(q>a\), the two long exact sequences therefore give
\[
 H^q(T,F)\simeq H^{q+1}(T,F^\varepsilon)
             \simeq H^{q+2}(T,F).
\]
Iterating reaches a degree above the finite value
\(\operatorname{cd}_2T\), where the group is zero.
Thus \(H^q(T,F)=0\) for every \(q>a\) and every two-primary
\(F\), proving the reverse inequality. This is the
two-periodic cyclic-group argument \cite[I, \S3, Proposition 3.4, p.~81]{C4MilneCFT}
on the \emph{\'etale} topos;
it does not assume that \(T\) is quasicompact or quasiseparated,
nor use a constructible-colimit reduction on an arbitrary scheme.
\end{proof}

\begin{proposition}[Eventual generic equality over a field]\label{c4agbasic24:529}
For a scheme \(T\), \(\operatorname{cd}_\ell(T)\) denotes the least bound for étale cohomology of all ell-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(X\) be an integral affine scheme essentially of finite type over a field \(k\), and let \(\ell\neq\operatorname{char}k\). Suppose \(n=\operatorname{cd}_\ell(\operatorname{Frac} X)<\infty\). Every nonempty open \(W\) of \(X\) contains a nonempty affine open \(U\) such that
\[
 \operatorname{cd}_\ell(U')=n
 \quad\hbox{for every nonempty affine open }U'\subset U.
\]
If \(\operatorname{cd}_\ell(k)<\infty\), the upper bound \(\operatorname{cd}_\ell(V)\leq n\) holds for every affine open \(V\) of \(X\), before shrinking.
\end{proposition}
\begin{proof}
Put \(K=\operatorname{Frac}X\) and
\(t=\operatorname{trdeg}_kK\). The field-dimension theorem
\cite[X, Theorem 2.1]{SGA4} says that, when
\(\operatorname{cd}_\ell k<\infty\),
\(n=\operatorname{cd}_\ell k+t\). Every affine open \(V\) of
\(X\) is a \(k\)-algebra with fraction field \(K\), so
Proposition~\ref{c4agbasic24:521} gives
\(\operatorname{cd}_\ell V\leq n\), even before shrinking.
Proposition~\ref{c4agbasic24:527} supplies the simultaneous lower
bound after a further shrinking inside the prescribed \(W\).

The remaining case of that same field theorem is
\(\ell=2\), with \(k\) orderable and \(K\) nonorderable;
then \(\operatorname{cd}_2 k(i)<\infty\) and
\(n=t+\operatorname{cd}_2 k(i)\). Choose an affine open inside
\(W\) and invert the finitely many denominators in an expression
\(-1=\sum u_j^2\) in \(K\). Every residue field of the resulting
scheme is nonorderable. SGA 4, X.3.2 and X.4.4 now imply finite
two-cohomological dimension there and on every affine subopen:
the strict-local condition holds for schemes essentially of
finite type over a field. More explicitly these strict
localizations are the strict localizations of a finite-type
model, so X.3.2 applies; the residue condition and X.4.4 then
give a finite bound.

For any such affine open \(V\), the finite \emph{\'etale}
quadratic torsor \(V_{k(i)}\to V\) has cohomological dimension
at most \(t+\operatorname{cd}_2k(i)=n\), by the first part over
\(k(i)\). If the base change splits, apply that argument to
its two components. Proposition~\ref{c4agbasic24:528}, with
the finiteness just checked, gives \(\operatorname{cd}_2V\leq n\).
The generic-class lower bound once again proves eventual equality.
All shrinking and equation arguments use finitely many elements,
so apply to an essentially finite-type affine model as stated.
\end{proof}

\begin{proposition}[A normal real quadric with infinite cohomological dimension]\label{c4agbasic24:530}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. The unqualified generic-field assertion suggested in cote~31, scan~85 \cite{GrothCote31}, that an integral affine noetherian scheme \(T\) with \(\ell\) invertible satisfies \(\operatorname{cd}_\ell(T)\leq\operatorname{cd}_\ell(\operatorname{Frac} T)\) is false even when \(T\) is excellent and normal. More precisely, for
\[
T=\operatorname{Spec}\bigl(\mathbb R[x,y,z]/(x^2+y^2+z^2)\bigr),\qquad \ell=2,
\]
we have \(\operatorname{cd}_2(T)=+\infty\) and \(\operatorname{cd}_2(\operatorname{Frac} T)=2\).
\end{proposition}
\begin{proof}
Artin's exact counterexample and its cohomological dimensions
are already given in \cite[X, Example 4.5]{SGA4}. We include the
elementary geometric and field checks. The archived page
\cite[cote 31, scan 85, printed p.~84, item 1]{GrothCote31}
places its displayed generic-field inequality among conjectures,
with a marginal question about sufficiently small opens. It
calls the affine integral scheme ``good'' without defining that
qualification on this page. The counterexample here refutes the
unqualified general inequality in the present statement; it is
not presented as a defect in a proved theorem or as a resolution
of every possible meaning of that qualification.

The rank-three quadratic polynomial is irreducible over
\(\mathbb R\); a factorization would be a product of two linear
forms and have rank at most two. The quotient is therefore a
two-dimensional domain. A hypersurface is Cohen--Macaulay, so
it satisfies \(S_2\). The Jacobian criterion shows that its
only singular point is the origin, of codimension two; thus
it satisfies \(R_1\), and Serre's criterion makes it normal.
Being of finite type over a field, it is excellent.

In its fraction field, \(-1=(y/x)^2+(z/x)^2\), so the field is
nonorderable. After adjoining \(i\), it has transcendence
degree two over the algebraically closed field \(\mathbb C\),
and hence two-cohomological dimension two by SGA 4, X.2.1.
Finite-extension invariance of the finite cohomological
dimension for a nonorderable field gives
\(\operatorname{cd}_2K=2\).
Let \(j:\operatorname{Spec}\mathbb R\to T\) be the origin.
Finite pushforward is exact, and
\[
 H^q(T,j_*\mathbb F_2)=H^q(\mathbb R,\mathbb F_2)
                      =H^q(\mathbb Z/2,\mathbb F_2)
                      =\mathbb F_2
\]
for every \(q\geq0\). The last equality follows from the
periodic cyclic-group resolution, whose differentials vanish
with these coefficients. Thus \(\operatorname{cd}_2T=\infty\).
\end{proof}

\begin{proposition}[Strictly local approximation for every intermediate ring]\label{c4agbasic24:531}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. Let \(B\) be a quasi-excellent strictly henselian noetherian local
domain, let \(p\) be an invertible prime, and write
\(K=\operatorname{Frac} B\) and \(d=\dim B\). Every intermediate ring
\(B\subset T\subset K\) satisfies
\[
 \operatorname{cd}_p(\operatorname{Spec} T)\leq d.
\]
The ring \(T\) need not be noetherian or integrally closed.
\end{proposition}
\begin{proof}
Write \(T\) as the filtered union of its finitely generated
\(B\)-subalgebras \(T_i\). Each is an integral finite-type
\(B\)-scheme with fraction field \(K\). A henselian
quasi-excellent local ring is universally catenary
\cite[Expos\'e XIV, Proposition 1.3.2]{C4B24ILO}. Gabber's theorem over
a quasi-excellent strictly local base
\cite[Expos\'e XV, Corollary 1.2.2]{C4B24ILO}
gives the bound \(d\) for \(\operatorname{Spec}T_i\): its
generic transcendence degree over \(B\) is zero, so the
dimension function in that theorem is bounded by \(d\).
Equivalently the dimension formula for this universally
catenary base gives the required bound on each finite-type
birational model.

A constructible torsion sheaf on \(\operatorname{Spec}T\)
descends to a stage by \cite[Tag 09YU]{Stacks}; its cohomology
is the filtered colimit of the subsequent cohomologies by
\cite[Tag 09YQ]{Stacks}. The uniform bound \(d\) therefore
holds for all constructible \(p\)-primary sheaves on the
limit. This affine limit is quasicompact and quasiseparated.
Tags 03SA and 03Q5 extend the result to all torsion sheaves.
No assertion that \(T\) itself is Noetherian, normal or
quasi-excellent enters this passage.
\end{proof}

\begin{proposition}[Arithmetic dimension two beyond Noetherianity]\label{c4agbasic24:532}
For a scheme \(T\), \(\operatorname{cd}_p(T)\) denotes the least bound for étale cohomology of all p-primary torsion sheaves; for a field it denotes Galois cohomological dimension. For an integral scheme \(T\) with fraction field \(K\) and \(n=\operatorname{cd}_p(K)<\infty\), say that eventual equality holds if every nonempty open \(W\subset T\) contains a nonempty affine open \(U\) such that \(\operatorname{cd}_p(U')=n\) for every nonempty affine open \(U'\subset U\). Let \(R\) be a characteristic-zero domain whose fraction field \(K\) is
algebraic over \(\mathbb Q\), and let \(p\) be invertible in \(R\). If \(p=2\),
suppose that \(K\) is not orderable. Then
\[
 \operatorname{cd}_p(\operatorname{Spec} R)\leq2.
\]
No noetherian hypothesis is needed for this upper bound. If \(R\) is
noetherian and \(\operatorname{cd}_p(K)=2\), then eventual equality holds for \(\operatorname{Spec} R\).
\end{proposition}
\begin{proof}
Write \(R=\mathop{\rm colim}R_i\), with \(R_i\) finitely
generated domains over \(\mathbb Z[1/p]\). Their fraction
fields \(F_i\) are number fields. If \(p=2\), fix one
expression \(-1=\sum (a_j/b_j)^2\) in \(K\) and require
every \(R_i\) in a cofinal system to contain all its numerators
and nonzero denominators. Each \(F_i\) is then nonorderable,
and hence totally imaginary; the denominators need not be
units of \(R\).

The finite-type ring \(R_i\) is excellent, so its normalization
\(\widetilde R_i\) in \(F_i\) is finite. It contains
\(\mathcal O_{F_i}[1/p]\), because algebraic integers are
integral over \(R_i\). The resulting finite-type birational
morphism of normal one-dimensional schemes to
\(\operatorname{Spec}\mathcal O_{F_i}[1/p]\) is an open
immersion: its nonzero local rings are the corresponding DVRs,
and Zariski's main theorem gives the assertion. Thus
\(\operatorname{Spec}\widetilde R_i\) is an arithmetic open
whose cohomological dimension is at most two by arithmetic
duality, in exactly the odd-prime or totally imaginary case
verified in the proof of Proposition~\ref{c4agbasic24:524}.

For the finite normalization map \(\nu\) and a constructible
\(p\)-primary sheaf \(F\) on \(\operatorname{Spec}R_i\),
the unit \(F\to\nu_*\nu^*F\) is injective. Its cokernel is
supported at finitely many closed points, since the finite
normalization is an isomorphism on a dense open. Those residue
fields are finite, so have \(p\)-cohomological dimension one.
Exact finite pushforward and the long exact sequence give
\(H^q(R_i,F)=0\) for \(q>2\). Constructible devissage and
filtered limits give \(\operatorname{cd}_pR_i\leq2\).

Constructible descent and cohomological continuity for the
affine limit, followed by approximation of arbitrary torsion
sheaves \cite[Tags 09YU, 09YQ, 03SA and 03Q5]{Stacks}, give
\(\operatorname{cd}_pR\leq2\) without Noetherianity.
If \(R\) is Noetherian with generic cohomological dimension
two, every affine open has the same arithmetic hypotheses and
therefore the same upper bound. The generic-class argument of
Proposition~\ref{c4agbasic24:527} supplies the matching lower
bound on every sufficiently small nonempty open inside any
prescribed one. This is the stated eventual equality.
\end{proof}

\section{Cohomological dimension on arithmetic and local models}
Throughout this section, \(\operatorname{cd}_p(X)\) concerns all étale
\(p\)-primary torsion sheaves. For an integral scheme with fraction field
\(K\) and finite \(n=\operatorname{cd}_p(K)\), \emph{eventual equality}
means that every nonempty open \(W\) contains a nonempty affine open \(U\)
such that every nonempty affine \(U'\subset U\) has cohomological
dimension \(n\). Upper bounds on one open will always be distinguished
from the bounds on all its smaller affine opens required by this definition.

For a field of characteristic different from \(p\), put
\(d_p(E)=\operatorname{cd}_p(E)\). In characteristic \(p\), use Kato's
convention: \(d_p(E)\) is the least \(d\) for which
\(\Omega_E^{d+1}=0\) and \(H_p^{d+1}(E')=0\) for every finite
extension \(E'/E\), where
\(H_p^i(E)=H^1_{\mathrm{et}}(E,\Omega^{i-1}_{E,\log})\).
Write \(\delta(E)=\log_p[E:E^p]\), allowing infinity, and take its
supremum at the generic points for a characteristic-\(p\) scheme.
These are the conventions of Gabber--Orgogozo \cite[Introduction and
\S2]{C4B24GO}. Their field theorem, Kato's complete-valuation theorem,
Gabber's affine Lefschetz theorem, and the norm-residue theorem are cited and used below.

We will repeatedly use a normalization observation. If \(B\) is a
strictly henselian local domain with \(p\) invertible and fraction field
\(K\), every unit of \(B\) has \(p^r\)-th roots in \(B\) for all \(r\).
Consequently every discrete valuation of \(K\) is zero on \(B^\times\).
For \(b\) in the maximal ideal, a negative valuation of \(b\) would give
the same negative valuation to the unit \(1+b\). Thus every such valuation
ring contains \(B\). The Mori--Nagata theorem represents the normalization
of any noetherian domain in \(K\) as an intersection of discrete valuation
rings; hence that normalization contains \(B\), whether or not it is
finite or noetherian. We use the local proof and the global theorem in
EGA \(0_{\mathrm{IV}}\), 23.2.7--23.2.8
\cite{C4B25EGAZeroIV1}. For a normal noetherian model the same conclusion
uses just its height-one valuation rings \cite[Tag 031T]{Stacks}.

\begin{theorem}[Eventual equality on a strictly local surface]\label{c4agbasic25:533}
Let \(B\) be a strictly henselian noetherian local domain of dimension
two, and let \(p\) be invertible in \(B\). Suppose that for some
nonzero \(t\) in its maximal ideal the ring \(B/tB\) is quasi-excellent.
Then eventual equality holds for \(\operatorname{Spec} B\) and for every nonempty affine open
subscheme of \(\operatorname{Spec} B\).

In particular this applies to every regular strictly henselian
two-dimensional local ring of equicharacteristic zero. For the
Nagata--Gabber ring in Proposition~\ref{c4agbasic25:547},
every nonempty affine open of \(\operatorname{Spec} B[1/(Ft)]\) has
\(p\)-cohomological dimension two, even though
\(\operatorname{cd}_p(\operatorname{Spec} B[1/F])=3\) for the chosen prime of that example.
\end{theorem}
\begin{proof}
Gabber's strict-local field theorem gives \(\operatorname{cd}_p(K)=2\),
without quasi-excellence of \(B\). The stronger open-subscheme lower
bound says that every nonempty proper open of \(\operatorname{Spec}B\)
has cohomological dimension at least two; these are Orgogozo's
Corollary 4.1.3 and Theorem 6.1 \cite{C4B25Orgogozo18B}.
The principal-quotient completion bound
\ref{c4agbasic24:523} gives \(\operatorname{cd}_p(B[1/t])\leq2\).
Since the closed point has been removed, \(\dim B[1/t]\leq1\).

Normalize \(B[1/t]\). Krull--Akizuki makes the result a Dedekind domain
or a field, and exact integral pushforward gives the same upper bound
\cite[Tags 09IG and 04C2]{Stacks}. The simultaneous residue criterion
\ref{c4agbasic25:534} makes this upper bound hereditary on opens of the
normalization. The all-coefficient normalization comparison proved in
\ref{c4agbasic25:548} then gives the upper bound on every affine open of
\(D(t)\). When \(p=2\), strict henselianity supplies a square root of
\(-1\), so all the residue fields in this comparison are nonorderable.
Every nonempty open of the original integral scheme meets \(D(t)\).
Choose an affine open inside that intersection and use the uniform lower
bound. This proves the claimed quantifiers, including those for every
initial affine open of \(\operatorname{Spec}B\).

For a regular surface in equicharacteristic zero, a regular parameter
has a characteristic-zero DVR as quotient. Such a DVR is excellent
\cite[Tag 07QS, Lemma 15.53.3(4)]{Stacks}. In the construction of
\ref{c4agbasic25:547}, the open \(D(Ft)\) is contained in \(D(t)\),
whereas the complete calculation there gives dimension three on \(D(F)\).
\end{proof}

\begin{theorem}[A simultaneous Milnor residue criterion]\label{c4agbasic25:534}
Let \(R\) be a nonfield Dedekind domain, let \(p\in R^\times\) be prime, let \(K=\operatorname{Frac}R\), and suppose \(n=\operatorname{cd}_p(K)<\infty\). For a finite separable \(L/K\), write \(R_L\) for the integral closure of \(R\) in \(L\), and \(\partial_y\) for the tame Milnor K-theory residue at a closed point \(y\) of \(\operatorname{Spec}R_L\); \(K_0^M(E)=\mathbb Z\). The following are equivalent:
\begin{enumerate}
\item \(\operatorname{cd}_p(\operatorname{Spec} R)\leq n\).
\item For every finite separable \(L/K\) containing a primitive
\(p\)th root of unity, the residue homomorphism
\[
 K_n^M(L)/p\longrightarrow
 \bigoplus_{y\in(\operatorname{Spec} R_L)^{(1)}}K_{n-1}^M(\kappa(y))/p
\]
is surjective.
\end{enumerate}
Consequently eventual equality for this Dedekind domain holds if and only if there
is a nonzero \(a\in R\) for which condition (2) holds simultaneously
with \(R_L\) replaced by \(R_L[1/a]\). For \(n=1\), condition (2) is
\(\operatorname{Pic}(R_L)/p=0\). This extends the finite-separable
version of Proposition~\ref{c4agbasic26:552} without
excellence.
\end{theorem}
\begin{proof}
First, \(R_L\) is finite over \(R\). Choose a \(K\)-basis of \(L\)
consisting of integral elements. Nondegeneracy of the separable trace
pairing places every integral element in the trace-dual of the finite
\(R\)-lattice spanned by that basis: the traces belong to \(R\), since
they are integral and \(R\) is normal. This dual is a finite module, and
\(R\) is noetherian. In particular \(R_L\) is a Dedekind domain.

The discrete-valuation inequality \ref{c4agbasic25:541} gives
\(\operatorname{cd}_p\kappa(y)\leq n-1\). For \(p=2\), a finite
cohomological dimension field has no ordering, and the residue field of
a valuation on it cannot be ordered: an ordering of the residue field
extends to the valued field. Thus the same inequality applies in this
case. In particular \(n\geq1\). The strict-local field bound and the
dimension estimate of SGA 4, X, 4.4 give the preliminary bound
\(\operatorname{cd}_p(R)\leq n+1\), and likewise on these normalizations
\cite[Corollary 4.1.3]{C4B25Orgogozo18B}\cite[X, 4.4]{SGA4}.

For \(Y=\operatorname{Spec}R_L\), purity for a DVR and the norm-residue
isomorphism identify
\[
 H^{n+1}(Y,\mu_p^{\otimes n})
 =\operatorname{coker}\!\left(
 K_n^M(L)/p\longrightarrow
 \bigoplus_{y\in Y^{(1)}}K_{n-1}^M(\kappa(y))/p\right).
\]
This is the full residue calculation of \ref{c4agbasic24:522}, including
compatibility with the tame residue on a symbol of units and one
uniformizer. The norm-residue theorem is the input
\cite[Theorem 6.16]{C4B24Voevodsky}; no excellence enters the DVR
calculation. If \(\operatorname{cd}_p(R)\leq n\), exact finite
pushforward gives the vanishing on \(Y\), proving necessity.

For sufficiency, let \(\mathcal F\) be a constructible
\(\mathbb F_p\)-sheaf on \(X=\operatorname{Spec}R\).
Choose a finite Galois \(L/K\), containing \(\mu_p\), that trivializes
its generic stalk. On a sufficiently small dense open \(V\), the finite
normalization \(f:Y\to X\) is étale and a finite sum of its regular
permutation sheaves surjects onto \(\mathcal F|_V\).
Extension by zero gives a map \(\mathcal P\to\mathcal F\), with
\(\mathcal P=f_*j'_!\mathbb F_p^r\), whose cokernel is supported on
finitely many closed points. Write \(\mathcal N\) for its kernel and
\(\mathcal I\) for its image. The preliminary bound kills
\(H^{n+2}(X,\mathcal N)\), and the closed-point bound kills the
cokernel's cohomology in degrees above \(n-1\). Therefore
\(H^{n+1}(X,\mathcal F)\) is a quotient of
\(H^{n+1}(X,\mathcal P)\). The finite closed complement of \(V\)
has the same residue-field bound, so the latter group equals
\(H^{n+1}(Y,\mathbb F_p)^r\). It vanishes by the residue hypothesis,
because \(\mu_p\) is constant on \(Y\). Constructible approximation,
filtered-colimit continuity, and successive multiplication-by-\(p\)
sequences extend the bound to all \(p\)-primary torsion sheaves.

Deleting closed points simply removes summands from the target of the
residue map. Its surjectivity is therefore hereditary on open subschemes.
The generic-class lower bound \ref{c4agbasic24:527} proves eventual
equality after the one simultaneous localization in the statement.
Conversely, an affine open witnessing eventual equality contains a
nonempty principal open of \(X\), where necessity applies. At \(n=1\)
the residue map is the valuation map to the divisor group; its cokernel
modulo \(p\) is \(\operatorname{Pic}(R_L)/p\). This also gives the
stated finite-separable Picard criterion without excellence.
\end{proof}

\begin{proposition}[Cyclotomic Picard groups and the Iwasawa invariant]\label{c4agbasic25:535}
Fix a prime \(p\) and a number field \(F\) containing \(\mu_p\), and assume \(i\in F\) when \(p=2\). Let \(K=F_{\mathrm{cyc}}\) be its cyclotomic \(\mathbb Z_p\)-extension, with finite layers \(F_n\), and let \(R=\mathcal O_K[1/p]\). Write \(C_K=\varinjlim_n\operatorname{Cl}(\mathcal O_{F_n})\), with extension-of-ideals maps, let \(A_K\) be its p-primary part, and let \(\mu(K)\) be the Iwasawa mu invariant of the torsion \(\mathbb Z_p[[T]]\)-module \(A_K^\vee\). For every nonempty
open \(U\subset\operatorname{Spec} R\),
\[
 H^2(U,\mu_p)\simeq\operatorname{Pic}(U)/p.
\]
If \(\mu(K)=0\), these groups are zero. If \(\mu(K)>0\), they have infinite
dimension over \(\mathbb F_p\), even after deleting any finite set of closed
points. The assertions hold for every finite extension \(L/K\) as well.
\end{proposition}
\begin{proof}
Put \(\Lambda=\mathbb Z_p[[T]]\) and \(M=A_K^\vee\).
The relevant Iwasawa input includes the assertion that \(M\) has no
nonzero finite \(\Lambda\)-submodule, not merely that it is finitely
generated and torsion. We use Sharifi's Theorems 2.2.13 and 3.2.15,
with the adjoint calculation 2.6.14 and the class-group limits in
3.2.6--3.2.16 \cite{C4B25SharifiIwasawa}.
If \(\mu(M)=0\), the structure theorem makes \(M\) finitely generated
over \(\mathbb Z_p\). Its \(p\)-power torsion is a finite
\(\Lambda\)-submodule, hence zero. Thus \(M\) is finite free over
\(\mathbb Z_p\), and \(A_K\) is \(p\)-divisible. If \(\mu(M)>0\),
the elementary module contains a summand \(\Lambda/(p^a)\).
Its subgroup killed by \(p\) is infinite dimensional over
\(\mathbb F_p\); the finite errors in a pseudo-isomorphism cannot
remove this property. Since
\(M[p]=(A_K/pA_K)^\vee\), the latter quotient is infinite dimensional.
The prime-to-\(p\) part of \(C_K\) is \(p\)-divisible in either case.

Let \(D_p\subset C_K\) be the subgroup generated by primes above \(p\).
After a finite starting layer these primes are totally ramified and no
longer split. Their divisor direct limit under extension is a finite
sum of copies of \(\mathbb Z[1/p]\). Its image therefore satisfies
\(D_p=pD_p\subset pC_K\). The class-group localization sequence gives
\[
 \operatorname{Pic}(R)/p
 = (C_K/D_p)/p(C_K/D_p)=C_K/pC_K=A_K/pA_K.
\]
The Dedekind property and the finiteness of the complement of any
nonempty open follow from \ref{c4agbasic24:526}. Deleting finitely many
closed points quotients the Picard group by finitely many classes.
This preserves both vanishing modulo \(p\) and infinite dimension
modulo \(p\) in the respective cases above.

For completeness, the divisor sequence of étale sheaves on any such
open \(U\), with generic inclusion \(j\), is
\[
 0\longrightarrow\mathbb G_m\longrightarrow j_*\mathbb G_{m,K}
 \longrightarrow\bigoplus_{x\in U^{(1)}}i_{x*}\mathbb Z
 \longrightarrow0.
\]
Here \(R^1j_*\mathbb G_m=0\) by Hilbert 90, while the divisor sheaf
has vanishing first cohomology: this holds for each finite sum, and
filtered-colimit continuity gives it for the direct sum. Consequently
\(H^2(U,\mathbb G_m)\) injects into \(\operatorname{Br}K\).
The cyclotomic Brauer calculation in \ref{c4agbasic24:526} gives
\(\operatorname{Br}K[p]=0\). Kummer theory now identifies
\(H^2(U,\mu_p)\) with \(\operatorname{Pic}(U)/p\).

A finite extension \(L/K\) descends to a finite number-field layer.
After enlarging that layer, \(L\) is its cyclotomic
\(\mathbb Z_p\)-extension. The same proof applies with its own
class-group module and invariant \(\mu(L)\).
\end{proof}

\begin{proposition}[Arithmetic approximation in finite transcendence degree]\label{c4agbasic25:536}
Let \(R\) be a characteristic-zero domain, let \(p\) be invertible
in \(R\), and suppose
\(d=\operatorname{trdeg}_{\mathbb Q}\operatorname{Frac}R<\infty\).
No noetherian hypothesis is imposed. If \(p\) is odd, then
\[
 \operatorname{cd}_p(\operatorname{Spec} R)\leq d+2.
\]
If \(p=2\) and \(K=\operatorname{Frac}R\) is not orderable, there
is a nonzero \(a\in R\) such that
\[
 \operatorname{cd}_2\bigl(\operatorname{Spec} R[1/a]\bigr)\leq d+2.
\]
The same bounds apply to every affine open of the indicated scheme.
\end{proposition}
\begin{proof}
Write \(R\) as the filtered union of its finitely generated
\(\mathbb Z[1/p]\)-subalgebras \(R_i\). They are torsion-free, hence
flat over \(\mathbb Z[1/p]\), and their generic relative dimensions
are at most \(d\). For odd \(p\), the arithmetic relative affine
bound \ref{c4agbasic24:524} gives \(\operatorname{cd}_p(R_i)\leq d+2\).
Descent of constructible coefficients and étale cohomological
continuity give the same assertion on \(R\); dévissage handles
arbitrary \(p\)-primary torsion coefficients.

For \(p=2\), write \(-1\) as a finite sum of squares in \(K\) and
invert a common nonzero denominator \(a\). Include that expression
in every finite-type approximant to \(R[1/a]\), so every residue
field of each approximant is nonorderable. These approximants have
finite two-cohomological dimension: finite-type field bounds and
the strict-local field estimates give the finite bound through
SGA 4, X, 2.1 and 4.4 \cite{SGA4}.
The constant étale double cover adjoining \(i\) is flat over
\(\mathbb Z[i,1/2]\). Its relative affine bound is \(d+2\).
The finite-cohomological-dimension quadratic descent theorem
\ref{c4agbasic24:528} transfers this bound to the approximant.
This step uses the established finite bound to terminate the
high-degree periodicity; it does not follow from the existence of
the double cover alone. Continuity gives the claimed bound on
\(R[1/a]\).

The coordinate ring of any nonempty affine open of the indicated
scheme is again a subring of \(K\) with the same fraction field.
For \(p=2\) it contains the chosen sum-of-squares certificate.
The identical argument therefore gives the stated hereditary bounds.
\end{proof}

\begin{example}[A real residue obstructs a mixed-characteristic bound]\label{c4agbasic25:537}
Put \(T=\mathbb Z[x,y]/(x^2+y^2)\), \(P=(x,y)\), \(Q=(2,x-1,y-1)\), and \(A=(T\setminus(P\cup Q))^{-1}T\). Then \(A\) is an excellent semilocal domain, \(3\) is a unit, and \(2\) is nonzero and not a unit. Its residue fields at the two maximal ideals are \(\mathbb Q\) and \(\mathbb F_2\), its fraction field is \(\mathbb Q(i)(x)\), and \(\operatorname{cd}_2(A)=\infty\), \(\operatorname{cd}_2(\operatorname{Frac}A)=3\), while \(\delta(V(2))=1\). Thus the proposed bound \(\operatorname{cd}_2(A)\le\max(\operatorname{cd}_2(\operatorname{Frac}A),\delta(V(2))+3)\) fails even for an excellent ring.
\end{example}
\begin{proof}
The primitive polynomial \(x^2+y^2\) is irreducible over
\(\mathbb Q\), so \(T\) is a domain and its fraction field is
\(\mathbb Q(i)(x)\), with \(i=y/x\). The two primes \(P,Q\)
are incomparable. Prime avoidance shows that the localization has
exactly their extensions as maximal ideals. Its residue fields are
respectively \(\mathbb Q\) and \(\mathbb F_2\). Since \(3\)
belongs to neither prime it is a unit; \(2\) is nonzero and belongs
to the second maximal ideal. Excellence is preserved by finite-type
formation over \(\mathbb Z\) and localization \cite[Tag 07QS]{Stacks}.

A sheaf on the closed point with residue field \(\mathbb Q\) may be
pushed forward exactly, preserving its cohomology. The orderability
of \(\mathbb Q\) gives \(\operatorname{cd}_2\mathbb Q=\infty\),
so \(\operatorname{cd}_2(A)=\infty\). On the other hand, the
totally imaginary number field \(\mathbb Q(i)\) has two-cohomological
dimension two, and SGA 4, X, 2.1 gives
\(\operatorname{cd}_2\mathbb Q(i)(x)=3\)
\cite[I, \S4]{C4MilneADT}\cite[X, 2.1]{SGA4}.

The reduced characteristic-two fiber comes from
\(\mathbb F_2[x,y]/((x+y)^2)\) and has a unique generic point,
with residue field \(\mathbb F_2(x)\). Its two-rank is one.
Thus \(\delta(V(2))=1\), and the proposed right side is
\(\max(3,1+3)=4\), whereas the left side is infinite.
\end{proof}

\begin{theorem}[Geometrically unibranch and semilocal models]\label{c4agbasic25:538}
Let \(B\) be a quasi-excellent strictly henselian Noetherian local domain, let \(p\in B^\times\) be prime, and put \(K=\operatorname{Frac}B\) and \(d=\dim B\). Let \(R\subset K\) be a noetherian domain with \(\operatorname{Frac} R=K\) and
\(p\in R^\times\). Suppose that \(\operatorname{Spec} R\) has a nonempty
geometrically unibranch open subscheme. Then eventual equality holds for
\(\operatorname{Spec} R\). In particular, eventual equality holds for every semilocal
noetherian model \(R\) of this field, without a normality assumption
and in every dimension.
\end{theorem}
\begin{proof}
Choose a nonempty principal geometrically unibranch open of
\(\operatorname{Spec}R\). Its normalization is an integral universal
homeomorphism, without a finiteness hypothesis; hence it induces an
equivalence on small étale sites \cite[Tags 0GIQ and 04DZ]{Stacks}.
The normalization observation above puts \(B\) in this normalization,
and also in the normalization of every smaller affine model open.
The intermediate-ring estimate \ref{c4agbasic24:531} gives an upper
bound \(d\) on all of them. Gabber's field theorem gives
\(\operatorname{cd}_p(K)=d\)
\cite[Corollary 4.1.3]{C4B25Orgogozo18B}.
The uniform generic-class lower bound \ref{c4agbasic24:527}, after
one more shrinking inside any prescribed nonempty open, gives
eventual equality.

Here is the semilocal reduction in arbitrary dimension. Let
\[
 T=\prod_{\mathfrak m\in\operatorname{Max}R}
       \widehat{R_{\mathfrak m}}.
\]
This is a finite product of noetherian rings and a faithfully flat
\(R\)-algebra. Flatness follows from localization and completion;
faithfulness follows because every proper ideal is detected at a
maximal ideal. Every minimal-prime quotient of a factor is a
complete noetherian local domain, hence Japanese by EGA
\(0_{\mathrm{IV}}\), 23.1.5. Apply 23.2.4(ii) to this faithfully
flat algebra. It gives a finite birational algebra
\(R\subset C\subset\overline R\) for which
\(\operatorname{Spec}\overline R\to\operatorname{Spec}C\) is
radicial. It is also integral and surjective, so it is a universal
homeomorphism \cite[23.1.5 and 23.2.1--23.2.5]{C4B25EGAZeroIV1}.
Clear denominators of the finitely many generators of \(C\) in
\(K\). For some nonzero \(a\in R\), one has
\(C[1/a]=R[1/a]\). The finite birational algebra \(C\) has thus
been constructed over the original semilocal ring \(R\), before
any localization. If \(p\) was not initially a unit, now invert it
as well, replacing \(a\) by \(pa\). Normalization commutes with
localization, and the resulting principal open has a normalization
inducing an equivalence of étale sites. The first argument applies
directly. Eventual equality is unaffected by passing to this dense
principal open. This proves the unrestricted semilocal specialization.
\end{proof}

\begin{theorem}[All noetherian models of the specified surface fields]\label{c4agbasic25:539}
Let \(B\) be a strictly henselian noetherian local domain of dimension
two, let \(p\) be invertible in \(B\), and suppose that some nonzero
\(t\) in its maximal ideal has quasi-excellent quotient \(B/tB\).
Put \(K=\operatorname{Frac} B\). Then eventual equality holds for every noetherian domain
\(R\subset K\) with \(\operatorname{Frac} R=K\) and \(p\in R^\times\).
The domain \(R\) need not be normal, excellent, local, or of finite
type over a subring of \(B\).

In particular, this covers every noetherian model of the fraction
field of every regular strictly henselian local surface of
equicharacteristic zero, including the Nagata--Gabber example.
\end{theorem}
\begin{proof}
By \ref{c4agbasic25:533}, \(\operatorname{cd}_p(K)=2\), and the
normalization \(D\) of \(B[1/t]\) is Dedekind or a field with
\(\operatorname{cd}_p(D)\leq2\). The normalization observation at the
start of this section places \(B\) in the normalization \(\overline R\)
of the arbitrary model. Choose one nonzero \(a\in R\) so that both
\(t\) and \(t^{-1}\) belong to \(R[1/a]\); when \(p=2\), include
a square root of \(-1\) as well. Then
\(E=\overline R[1/a]\) contains \(D\).

The Dedekind overring theorem and its cohomological consequence
\ref{c4agbasic24:525} make \(E\) Dedekind or a field, with
\(\operatorname{cd}_p(E)\leq2\). The integral surjection
\(\operatorname{Spec}E\to\operatorname{Spec}R[1/a]\) implies
\(\dim R[1/a]\leq1\). If this dimension is zero, the model open
is the field \(K\), and the assertion follows immediately.
Otherwise the normalization of every affine open of this model
open remains an overring of \(D\). The same overring bound applies,
and the all-coefficient comparison of \ref{c4agbasic25:548} transfers
it to the affine open itself. The square root of \(-1\) chosen above
excludes orderable residues when needed.

Finally, the generic-class argument \ref{c4agbasic24:527} gives a
lower bound two on all smaller affine opens after one further
shrinking inside any prescribed nonempty open. This proves eventual
equality. The equicharacteristic-zero specialization follows by
choosing a regular parameter as in \ref{c4agbasic25:533}. The proof
uses the Dedekind overring theorem; it does not require an arbitrary
overring to be a localization of its starting Dedekind domain.
\end{proof}

\begin{proposition}[A completely split prime forces arithmetic dimension two]\label{c4agbasic25:540}
Let \(K_\infty/F\) be a \(\mathbb Z_p\)-extension of a number field, with \(F\)
totally imaginary if \(p=2\). Suppose that some finite prime of \(F\)
not dividing \(p\) splits completely in \(K_\infty/F\). Then
\(\operatorname{cd}_p(K_\infty)=2\). Every noetherian subring \(R\subset K_\infty\)
with fraction field \(K_\infty\) and with \(p\) invertible satisfies eventual equality.
The integral closure of \(\mathcal O_F[1/p]\) in \(K_\infty\) is not
noetherian.
\end{proposition}
\begin{proof}
Choose a compatible sequence of primes above the completely split
prime in the finite layers. Their valuation rings form a directed
union \(V\) with fraction field \(K_\infty\). All ramification
indices and residue degrees are one, so \(V\) has value group
\(\mathbb Z\) and the original finite residue field. It is a DVR:
a nonzero ideal has an element of minimum integral valuation, which
generates it. The residue field has \(p\)-cohomological dimension
one, and \ref{c4agbasic25:541} gives
\(\operatorname{cd}_p(K_\infty)\geq2\). The number-field upper
bound, restriction to its absolute Galois subgroup, and the
totally imaginary hypothesis when \(p=2\), give the reverse
inequality \cite[I, \S4]{C4MilneADT}. The model assertion follows
from \ref{c4agbasic24:532}, or from \ref{c4agbasic25:544} with
transcendence degree zero.

Let \(S\) be the integral closure of \(\mathcal O_F[1/p]\) in
\(K_\infty\). Complete splitting supplies infinitely many distinct
maximal ideals over the chosen prime. A fixed nonzero element of
that base prime belongs to all of them. The integral extension
has dimension one. If \(S\) were noetherian, its quotient by this
element would be a zero-dimensional noetherian ring, hence Artinian,
and would have only finitely many prime ideals. This is a contradiction.

Concrete completely split primes arise in anticyclotomic towers.
The group-theoretic reason is that in
\(\Gamma\rtimes\langle\sigma\rangle\), with
\(\Gamma\simeq\mathbb Z_p\) and \(\sigma\) acting by inversion,
every \(\sigma\gamma\) has square one. An unramified procyclic
decomposition group meeting that coset therefore intersects
\(\Gamma\) trivially. This is the splitting argument in
Hajir--Maire, Proposition 3.1 and Corollary 3.2, and in
Hubbard--Washington, Lemma 1; the latter's Theorem 2 supplies
associated positive-invariant examples
\cite{C4B25HajirMaire,C4B25HubbardWashington}.
The splitting implication used here is independent of that additional
invariant calculation. \end{proof}

\begin{proposition}[The lower bound for an arbitrary discrete valuation]\label{c4agbasic25:541}
Let \(F\) be a discretely valued field, \(V\) its valuation ring, and \(E\) its residue field. If \(\ell=2\), suppose that \(E\) is not orderable. Then
\[
d_\ell(F)\geq1+d_\ell(E).
\]
Neither \(V\) nor \(F\) is assumed excellent or henselian.
\end{proposition}
\begin{proof}
Let \(\widehat F\) be the completion. We first recall precisely the
completion comparison being used. If \(\operatorname{char}F\ne\ell\),
the henselization is a separable algebraic extension of \(F\), and
the henselization and completion have the same finite separable
extension theory. Thus
\(\operatorname{cd}_\ell(F)\geq
\operatorname{cd}_\ell(\widehat F)\); this is the completion
argument in SGA 4, X, 2.2.1 \cite{SGA4}.

In equal characteristic \(\ell\), the corresponding inequality
\(d_\ell(F)\geq d_\ell(\widehat F)\) is the arbitrary-DVR
lemma of Gabber--Orgogozo, \S3.3 \cite{C4B24GO}. Its scope matters
here. The differential ranks satisfy
\(\delta(F)\geq\delta(\widehat F)\), while each \(d_\ell\)
lies between the corresponding rank and that rank plus one. If the
ranks differ, this proves the inequality. When they agree and are
finite, a nonzero top \(H_\ell\)-class after a finite extension of
\(\widehat F\) can be transferred to a Laurent-series field with
the same finite residue extension. Lift that residue extension to
a finite extension of \(F\). The source's completion-surjectivity
lemma for top differential cohomology pulls the nonzero class back.
This gives the inequality also in the equal-rank case. Infinite rank
already forces infinite dimension. These are the \S3.3 argument and
its stated differential-cohomology input, which require no excellence
of the original valuation ring.

The completed DVR is excellent and henselian. If its residue
characteristic is different from \(\ell\), SGA 4, X, 2.2 gives
\(d_\ell(\widehat F)=1+d_\ell(E)\), under the stated
nonorderability condition at two. In residue characteristic \(\ell\),
use Kato's complete-valuation theorem, as stated and imported in
Gabber--Orgogozo, Theorem 2.3.1. The equality there has the same
form, including the infinite case. Combining it with the completion
inequality proves the result for the original discrete valuation.
\end{proof}

\begin{proposition}[Normal models of a strictly local field]\label{c4agbasic25:542}
Let \(B\) be a quasi-excellent strictly henselian noetherian local
domain, let \(p\) be invertible in \(B\), and put \(K=\operatorname{Frac} B\) and
\(d=\dim B\). Every noetherian normal domain \(R\subset K\) with
\(\operatorname{Frac} R=K\) contains \(B\) and satisfies
\[
 \operatorname{cd}_p(\operatorname{Spec} R)\leq d=\operatorname{cd}_p(K).
\]
Consequently eventual equality holds for all these normal models, in every
dimension. It also holds for every one-dimensional noetherian
domain with fraction field \(K\), without a normality assumption.
\end{proposition}
\begin{proof}
Every discrete valuation of \(K\) is nonnegative on \(B\), by the
unit-root argument at the beginning of the section. A normal
noetherian domain is the intersection of its height-one DVRs
\cite[Tag 031T]{Stacks}. Hence \(B\subset R\), which also shows
that \(p\) is automatically a unit in the normal model.
The intermediate-ring estimate \ref{c4agbasic24:531} applies to
\(B\subset R\subset K\) and gives the upper bound \(d\).
To recall its scope, approximate \(R\) by finite-type \(B\)-subalgebras.
Their generic relative dimensions are zero; the strictly local
relative affine bound followed by coefficient descent and continuity
gives the bound on \(R\). Gabber's strict-local field theorem
gives \(\operatorname{cd}_p(K)=d\)
\cite[Corollary 4.1.3]{C4B25Orgogozo18B}.

Every affine open of the normal model is again normal and contains
\(B\), so the upper bound holds on all of them. The lower-bound
spreading argument \ref{c4agbasic24:527} proves eventual equality.
For a one-dimensional model without normality, first invert \(p\)
if necessary. Krull--Akizuki makes its normalization a Dedekind
domain; the normal case and \ref{c4agbasic25:548} give eventual
equality for the model. Passing to this dense principal open
suffices for eventual equality on the original scheme.
\end{proof}

\begin{theorem}[A uniform affine bound in mixed characteristic]\label{c4agbasic25:543}
Let \(A\) be an excellent henselian local domain of mixed characteristic
\((0,p)\), of dimension \(d\), with residue field \(k\). For every affine open
\(U\subset\operatorname{Spec} A\),
\[
 \operatorname{cd}_p(U)\leq2d-1+d_p(k)
       \leq2d-1+\delta(k)+\operatorname{cd}_p(k).
\]
For \(d=1\) this is the fraction-field bound. For \(d=2\) the first bound is attained when \(k=\overline{\mathbf F}_2\), \(A=W(k)[[t]]\) and \(U=\operatorname{Spec} A[1/t]\): here \(W(k)\) is the Witt ring, \(d_2(k)=0\), and \(H^3(U,\mathbf F_2)\ne0\), so \(\operatorname{cd}_2(U)=3\). For nonempty \(U\subset D(p)\), the sharper equality is \(\operatorname{cd}_p(U)=d+d_p(k)\).
\end{theorem}
\begin{proof}
Put \(s=d_p(k)\) and \(r=\delta(k)\). We may suppose these are
finite. The differential description gives
\(r\leq s\leq r+1\) and
\(s\leq r+\operatorname{cd}_p(k)\)
\cite[\S2.1--\S2.2]{C4B24GO}. It remains to prove the first
upper bound. An open containing the closed point is all of
\(\operatorname{Spec}A\); henselian invariance and characteristic-\(p\)
cohomology give it dimension at most one. We therefore consider
a proper affine open. For \(d=1\) this is the fraction field, and
Gabber--Orgogozo's field theorem gives \(1+s\).

For \(d=2\), the set \(Z=U\cap V(p)\) is finite and closed in
\(U\). Indeed, a prime strictly between a characteristic-\(p\)
height-one prime and the closed point does not exist. At such a
point \(z\), the quotient \(A/\mathfrak p_z\) is an excellent
henselian one-dimensional local domain, so its fraction field
has \(p\)-dimension \(1+s\). Henselian excision reduces local
cohomology with support at \(z\) to a henselian curve. Its
normalization is finite, and its punctured spectrum is a finite
union of generic fields whose \(p\)-cohomological dimensions
are at most \(2+s\), by the field theorem and passage to algebraic
extensions. Its closed characteristic-\(p\) residue has étale
\(p\)-cohomological dimension at most one. The local support
sequence therefore vanishes above \(3+s\), for every coefficient
sheaf. On \(U[1/p]\), Gabber--Orgogozo, Theorem 6.1, gives the
bound \(2+s\). The localization sequence yields
\(\operatorname{cd}_p(U)\leq3+s\).

Assume \(d\geq3\), and put \(N=2d-1+s\). We use the support and
Leray method of SGA 4, X, 4.1 \cite{SGA4}. Induction on dimension
gives the following support estimates. A constructible sheaf with
zero generic stalk is supported on a proper closed subset. Its
characteristic-zero components of dimension \(e<d\) are affine
opens in the excellent henselian local domains \(A/\mathfrak p\)
and have bound \(2e-1+s\). A characteristic-\(p\) closed affine
part has bound one. The closed-union exact sequence combines these
bounds: intersections of distinct characteristic-zero components
have smaller dimension, and an intersection with the
characteristic-\(p\) part has bound one. Thus a generic-zero
sheaf has cohomological bound \(N-2\). The same assertion for
arbitrary generic-zero sheaves follows by constructible
approximation: a finite generic stalk is killed at a later stage,
whose constructible image has proper closed support.

Let \(i:\operatorname{Spec}K\to U\) be the generic inclusion,
and let \(G\) be a finite \(\mathbb F_p\)-module on \(K\).
At a characteristic-zero point of height \(h\), the stalk of
\(R^bi_*G\) vanishes for \(b>h\), by the strict-local field
theorem. At a characteristic-\(p\) point \(y\) of height \(h\),
the rank formula is
\[
 \delta(\kappa(y))=d-h+r.
\]
Here one uses the Cohen and finite-extension rank calculations of
Gabber--Orgogozo, \S2.1 and \S4, together with excellence and the
dimension formula \cite{C4B24GO}. Separably closed residue extension
preserves this rank. The strictly local fraction-field bound then
gives \(h+\delta(\kappa(y))=d+r\). Consequently
\(R^bi_*G=0\) for \(b>d+r\).

For \(1\leq b\leq d-1\), every characteristic-zero component of
the support of \(R^bi_*G\) has dimension at most \(d-b\).
The preceding closed-support argument, applied to constructible
images and then to their colimit, gives
\[
 \operatorname{cd}(U,R^bi_*G)
 \leq\max\{2(d-b)-1+s,2\}\leq N-b-1.
\]
For \(d\leq b\leq d+r\) its support is entirely on the affine
characteristic-\(p\) part. The bound is then one, and
\(N-b-1\geq d-2+s-r\geq1\). In the spectral sequence
\[
 H^a(U,R^bi_*G)\Longrightarrow H^{a+b}(K,G),
\]
every possible incoming differential to \(H^q(U,i_*G)\), for
\(q>N\), has a source in degree \(q-b-1>N-b-1\), hence zero.
There are no outgoing differentials from the zero-th row. The
abutment is zero because the field theorem gives
\(\operatorname{cd}_p(K)=d+s\leq N\). Thus
\(H^q(U,i_*G)=0\) for \(q>N\).
For a constructible sheaf \(\mathcal F\), the kernel and cokernel
of \(\mathcal F\to i_*i^*\mathcal F\) are generic-zero and have
bound \(N-2\). Their two exact sequences reduce the same vanishing
to the case just proved. Continuity and \(p\)-primary dévissage
finish the proof for all coefficients.

For the sharp example, \ref{c4agbasic24:517} gives the complete
Witt-surface calculation, using Suzuki's nearby-cycle descriptions
and Kato's symbol filtration \cite{C4B24Suzuki}. In particular the
class represented by \(\{1+2/t,t\}\) has the nonzero differential
image \(t^{-2}dt\), and produces
\(H^3(\operatorname{Spec}W(\overline{\mathbb F}_2)[[t]][1/t],
\mathbb F_2)\ne0\). Here \(s=0\); the established bound is three,
so equality holds. Finally, for nonempty \(U\subset D(p)\),
Gabber--Orgogozo, Theorem 6.1, gives the sharper equality
\(\operatorname{cd}_p(U)=d+s\), with the same excellent henselian
hypotheses \cite{C4B24GO}.
\end{proof}

\begin{proposition}[Models of maximal arithmetic cohomological dimension]\label{c4agbasic25:544}
Let \(R\) be a noetherian characteristic-zero domain, let \(p\) be
invertible in \(R\), and put \(K=\operatorname{Frac}R\). If
\[
 \operatorname{cd}_p(K)=\operatorname{trdeg}_{\mathbb Q}K+2<\infty,
\]
then eventual equality holds for \(\operatorname{Spec} R\). In particular it holds for
\emph{every} noetherian model whose fraction field is finitely
generated over \(\mathbb Q\) and whose \(p\)-cohomological dimension is
finite. Excellence, normality and finite type of the model
are unnecessary.
\end{proposition}
\begin{proof}
The upper bound in \ref{c4agbasic25:536} is exactly the assumed generic
dimension, on the whole model for odd \(p\), and after one principal
shrinking for \(p=2\). Finite two-cohomological dimension implies
nonorderability, so that shrinking is available. The upper bound
holds on every smaller affine open. Inside any prescribed nonempty
open, \ref{c4agbasic24:527} supplies a further affine open on all of
whose affine subopens a top generic class remains nonzero. This
proves equality with all its quantifiers.

If \(K\) is finitely generated over \(\mathbb Q\), the
transcendence-degree theorem SGA 4, X, 2.1 gives
\(\operatorname{cd}_p(K)=\operatorname{trdeg}_{\mathbb Q}K+2\)
for odd \(p\). At two, pass to \(K(i)\), use the totally imaginary
number-field case and that theorem, then use finite-extension
invariance for finite two-cohomological dimension to return to
\(K\) \cite[X, 2.1]{SGA4}\cite[I, \S4]{C4MilneADT}.
If a model in the final specialization does not initially invert
\(p\), invert it first, which is permitted by eventual equality.
\end{proof}

\begin{theorem}[Eventual equality and all finite-extension Iwasawa invariants]\label{c4agbasic25:545}
Fix a prime \(p\) and a number field \(F\) containing \(\mu_p\), and assume \(i\in F\) when \(p=2\). Let \(K=F_{\mathrm{cyc}}\) be its cyclotomic \(\mathbb Z_p\)-extension, with finite layers \(F_n\), and let \(R=\mathcal O_K[1/p]\). Write \(C_K=\varinjlim_n\operatorname{Cl}(\mathcal O_{F_n})\), with extension-of-ideals maps, let \(A_K\) be its p-primary part, and let \(\mu(K)\) be the Iwasawa mu invariant of the torsion \(\mathbb Z_p[[T]]\)-module \(A_K^\vee\). The following conditions are equivalent:
\begin{enumerate}
\item Some nonempty affine open \(U\subset\operatorname{Spec} R\) has \(\operatorname{cd}_p(U)\leq1\).
\item Every nonempty affine open \(U\subset\operatorname{Spec} R\) has \(\operatorname{cd}_p(U)=1\).
\item For every finite extension \(L/K\), the cyclotomic class-group
      invariant satisfies \(\mu(L)=0\).
\end{enumerate}
Consequently eventual equality for this excellent one-dimensional domain holds
if and only if (iii) holds. If (iii) fails, every nonempty affine open
of \(\operatorname{Spec} R\) has \(p\)-cohomological dimension exactly two.
\end{theorem}
\begin{proof}
The arithmetic-domain theorem \ref{c4agbasic24:526} gives
\(\operatorname{cd}_p(K)=1\), an excellent Dedekind model \(R\),
residue fields of \(p\)-cohomological dimension zero, and infinitely
many closed points. The preliminary curve bound is consequently
two on every nonempty affine open, as in the proof of
\ref{c4agbasic25:534}.

Assume the first condition and normalize that affine open in a finite
extension \(L/K\). The normalization is finite by the separable
trace argument, and exact finite pushforward gives cohomological
dimension at most one. But \ref{c4agbasic25:535} would give an
infinite-dimensional \(H^2(-,\mu_p)\) if \(\mu(L)>0\).
Thus \(\mu(L)=0\) for every finite extension.

Conversely, suppose all those invariants vanish. Proposition
\ref{c4agbasic25:535} gives \(\operatorname{Pic}(R_L)/p=0\)
for every finite \(L/K\), and after every finite deletion of
closed points. The \(n=1\) case of the simultaneous residue
criterion \ref{c4agbasic25:534} gives an upper bound one on every
affine open of \(\operatorname{Spec}R\). That criterion uses generic
permutation modules, extension by zero, and constructible
approximation, so this is a bound for all \(p\)-primary coefficients.

It is a lower bound as well. On any nonempty affine open choose
two distinct closed points and let \(j\) be their open complement.
The exact sequence
\[
 0\longrightarrow j_!\mathbb F_p\longrightarrow\mathbb F_p
 \longrightarrow i_{1*}\mathbb F_p\oplus i_{2*}\mathbb F_p
 \longrightarrow0
\]
has on global sections the diagonal map
\(\mathbb F_p\to\mathbb F_p^2\), whose nonzero cokernel
injects into \(H^1(U,j_!\mathbb F_p)\). Hence the dimension is one.
The second condition implies the first immediately.

If some finite extension has positive invariant, its finite
normalization of every affine open has nonzero degree-two
cohomology by \ref{c4agbasic25:535}. Exact pushforward transfers
this nonvanishing to a sheaf on the given open. The preliminary
upper bound is two, so every such open has dimension exactly two.
Together with \(\operatorname{cd}_p(K)=1\), this proves the
eventual-equality assertion and its failure alternative.
\end{proof}

\begin{proposition}[Semilocal Dedekind domains]\label{c4agbasic25:546}
Let \(R\) be a semilocal Dedekind domain, let \(p\) be invertible in
\(R\), and suppose \(\operatorname{cd}_p(\operatorname{Frac} R)<\infty\). Then
\[
 \operatorname{cd}_p(\operatorname{Spec} R)\leq\operatorname{cd}_p(\operatorname{Frac} R),
\]
and eventual equality holds. Neither henselianity nor excellence is assumed.
\end{proposition}
\begin{proof}
The field case is immediate. Otherwise put
\(n=\operatorname{cd}_p(K)\geq1\). For every finite separable
\(L/K\), its integral closure \(R_L\) is finite by the trace-dual
argument of \ref{c4agbasic25:534}; hence it is a semilocal Dedekind
domain. List its maximal ideals as \(\mathfrak m_1,\ldots,
\mathfrak m_s\). Chinese remaindering supplies an element
\(\pi_i\in\mathfrak m_i\setminus\mathfrak m_i^2\) congruent to
one modulo every other maximal ideal. It also lifts each nonzero
residue-field element at \(\mathfrak m_i\) to a global unit,
with residue one at the other maximal ideals.

Given a Milnor symbol in degree \(n-1\) over
\(\kappa(\mathfrak m_i)\), lift its entries in this way. The
symbol consisting of \(\pi_i\) followed by these lifted units
has the prescribed tame residue at \(\mathfrak m_i\) and zero
residue at every other maximal ideal. Symbols generate Milnor
\(K\)-groups. For \(n=1\), the elements \(\pi_i\) themselves
give the basis of the valuation target modulo \(p\).
Thus every residue map in \ref{c4agbasic25:534} is surjective,
proving the global upper bound and eventual equality. The argument
uses neither henselianity nor excellence.
\end{proof}

\begin{proposition}[An excellent affine counterexample to generic and pointwise bounds]\label{c4agbasic25:547}
There is an excellent regular affine scheme \(U\) with no orderable residue fields and with fraction field of \(\ell\)-cohomological dimension two such that \(\sup_{u\in U}(\operatorname{cd}_\ell\kappa(u)+\dim\mathcal O_{U,u})=2\) but \(\operatorname{cd}_\ell(U)=3\). Hence both the generic-field upper bound and the proposed equality with the pointwise supremum, even after taking a supremum over affine opens, fail. In the Nagata--Gabber construction below, \(U=\operatorname{Spec}B[1/F]\).
\end{proposition}
\begin{proof}
We give the Nagata construction and Gabber's cohomological
calculation in the form of Orgogozo, Exposé XVIIIB, \S1--\S2
\cite{C4B25Orgogozo18B}. Fix \(k=\overline{\mathbb Q}\),
\(W=k[t]_{(t)}\), \(K_0=k(t)\), and a series
\(\varphi\in tk[[t]]\) transcendental over \(K_0\). One may take
\(\varphi=\exp(t)-1\): a polynomial relation would be a finite
linear combination of distinct exponentials with polynomial
coefficients, which is impossible by their growth on the positive
real axis after embedding \(k\) in \(\mathbb C\).
Let \(f=(y-\varphi)^\ell\), and choose polynomial approximations
\(f_n\in W[y]\) modulo \(t^n\). With an indeterminate \(F\), put
\[
 D=\bigcup_{n\geq0}W[y]\left[\frac{F-f_n}{t^n}\right]
       \subset K_0[y,F].
\]
Evaluation \(F\mapsto f\) is injective by transcendence. It
defines a flat map \(D\to k[[t]][y]\). Here are the checks for
the formal flatness criterion of \S1.2 of the cited source.
Modulo \(t\) the map is an isomorphism with \(k[y]\), and the
same holds modulo \(t^n\) using the defining approximations.
After inverting \(t\), factor the map
\(K_0[y,F]\to k((t))[y]\) through \(K_0[y,G]\), with
\(F=G^\ell\). The first map is finite free. The second sends
\(G\) to \(y-\varphi\); after the coordinate change
\(z=y-G\), it is a localization of \(K_0[z]\) to its fraction
field, followed by the field extension \(K_0(\varphi)\subset
k((t))\). It is flat. These verifications give the required
flatness before inverting \(t\).

Localize \(D\) at the inverse image of \((t,y)\). The resulting
local ring \(A\) maps faithfully flatly to \(k[[t]][y]_{(t,y)}\),
and is noetherian by faithfully flat descent. Its completion is
\(k[[t,y]]\); hence \(A\) is regular of dimension two.
The sequence \((t,F)\) is regular, since modulo \(t\) its second
entry is \(y^\ell\). After inverting \(t\), \(F\) is an
indeterminate and \(A[1/t]/F\) is a domain. As \(t\) is a
nonzerodivisor on \(A/F\), that quotient is a domain as well,
and its punctured spectrum is regular. Now let \(B=A^h\).
It is a regular strictly henselian surface with residue field \(k\)
and completion \(\widehat B=k[[t,y]]\). The divisor
\(C=V(F)\) is reduced; its punctured spectrum is regular.
Elkik's comparison of punctured connected components, in
\S2.3 of the cited account, identifies its components with those
of the completed divisor. The latter is defined by
\((y-\varphi)^\ell\) and has one component. Thus \(C\) is
integral. Also \(B/tB\) is the henselization of
\(k[y]_{(y)}\), so it is an excellent DVR. This supplies the
parameter required by \ref{c4agbasic25:533}.

Set \(X=\operatorname{Spec}B\), let \(x\) be its closed point,
and put \(T=X\setminus\{x\}\), \(U=X\setminus C=D(F)\).
For \(\Lambda=\mathbb Z/\ell\mathbb Z\), purity and localization
give
\[
 H^1(C\setminus\{x\},\Lambda(-1))
 \xrightarrow{\operatorname{Gys}(F)}H^3(T,\Lambda)
 \longrightarrow H^3(U,\Lambda)\longrightarrow0.
\]
Indeed \(C\setminus\{x\}\) is the fraction field of a
one-dimensional strictly local domain, and has
\(\ell\)-cohomological dimension one. In the completion write
\(G=y-\varphi\); then \(F=G^\ell\). Compatibility of Gysin
maps with cycle multiplicities gives
\(\operatorname{Gys}(F)=\ell\operatorname{Gys}(G)=0\)
with coefficients \(\Lambda\). The completion comparisons on
both source and target are isomorphisms, by the Fujiwara--Gabber
comparison used in \S2.4.3 of Orgogozo's account. Thus the original
Gysin map is zero as well. Purity at the closed point of the
regular strictly local surface gives
\[
 H^3(U,\Lambda)=H^3(T,\Lambda)=\Lambda(-2)\ne0.
\]
Gabber's general bound \(2\dim B-1=3\) for opens of a strictly
local noetherian scheme gives the opposite inequality
\cite[Exposé XVIII A, Theorem 1.1, formula (1.1.1)]{C4B25ILO18A}.
Consequently \(\operatorname{cd}_\ell(U)=3\).
The formulas used here are those of the published 2014 account.

It remains to check the asserted properties of this affine open.
It is regular and one-dimensional: its closed point of height two
has been removed, while the height-one prime \((t)\) survives
because \(F\bmod t=y^\ell\ne0\). Thus its ring is a
characteristic-zero Dedekind domain, which is excellent
\cite[Tag 07QS, Lemma 15.53.3(4)]{Stacks}. Its residue fields
contain \(k\), so none is orderable. Gabber's field theorem gives
\(\operatorname{cd}_\ell\operatorname{Frac}B=2\)
\cite[Corollary 4.1.3]{C4B25Orgogozo18B}.
Every other point of \(U\) comes from a height-one prime
\(\mathfrak q\) of \(B\). The domain \(B/\mathfrak q\) is
one-dimensional and strictly henselian; its fraction field has
\(\ell\)-cohomological dimension one by the same theorem.
At that point \(\dim\mathcal O_{U,u}=1\). Hence every point
contributes two to the displayed supremum, including the generic
point, which contributes \(2+0\). The actual cohomological
dimension is three. Taking a supremum over affine opens cannot
repair the proposed equality, since \(U\) itself is such an open.
\end{proof}

\begin{theorem}[Normalization and eventual equality for arbitrary curves]\label{c4agbasic25:548}
Let \(R\) be any one-dimensional noetherian domain, let \(p\) be
invertible in \(R\), let \(K=\operatorname{Frac} R\) with \(n=\operatorname{cd}_p(K)<\infty\),
and let \(B\) be the normalization of \(R\) in \(K\). Then eventual equality holds
for \(\operatorname{Spec} R\) if and only if it holds for \(\operatorname{Spec} B\).
Equivalently, it holds if and only if there is a nonzero \(a\in R\)
such that for every finite separable \(L/K\) containing \(\mu_p\), the tame residue map \(K_n^M(L)/p\to\bigoplus_{y\in(\operatorname{Spec}B_L[1/a])^{(1)}}K_{n-1}^M(\kappa(y))/p\) is surjective, where \(B_L\) is the integral closure of \(B\) in \(L\). In particular,
eventual equality holds for every semilocal one-dimensional noetherian domain.
No finiteness of \(B\) over \(R\) and no excellence is required.
\end{theorem}
\begin{proof}
By Krull--Akizuki, \(B\) is a Dedekind domain and
\(\nu:\operatorname{Spec}B\to\operatorname{Spec}R\) is an
integral surjection with finite fibers and finite residue extensions
\cite[Tag 09IG]{Stacks}. It need not be finite. Integral pushforward
is exact on all abelian étale sheaves and satisfies arbitrary base
change \cite[Tags 04C2 and 0EYP]{Stacks}.

When \(p=2\), finite generic cohomological dimension makes \(K\)
nonorderable. Clear denominators in a finite sum-of-squares
expression for \(-1\) and work on the resulting principal open.
All its residue fields are then nonorderable. At any closed point
\(x\), choose a point \(y\) of the normalization over it. The
DVR inequality \ref{c4agbasic25:541} and finite-extension
invariance give
\(\operatorname{cd}_p\kappa(x)
 =\operatorname{cd}_p\kappa(y)\leq n-1\).
For odd \(p\) no preliminary real-residue shrinking is needed.

We prove the upper-bound comparison on this working curve.
For a constructible \(\mathbb F_p\)-sheaf \(\mathcal F\), the
unit \(\mathcal F\to\nu_*\nu^*\mathcal F\) is injective:
after pullback it has the counit as a left inverse, and pullback
by the surjection is exact and conservative. Its cokernel
\(\mathcal Q\) has zero generic stalk by integral base change.
We claim \(H^q(R,\mathcal Q)=0\) for \(q>n-1\), without
asserting that \(\mathcal Q\) is constructible. Express it as a
filtered colimit of constructible sheaves. A given finite generic
stalk is killed at a later stage, since the generic colimit is zero.
The image of that transition is constructible with zero generic
stalk, hence has finite closed support. Its cohomology above
\(n-1\) vanishes by the residue-field bound. Cohomological
continuity therefore kills every class in the colimit in those
degrees, proving the claim.

If \(\operatorname{cd}_p(B)\leq n\), exact integral pushforward
and the preceding short exact sequence now give
\(H^q(R,\mathcal F)=0\) for \(q>n\).
Constructible approximation and \(p\)-primary dévissage give the
same bound for all coefficients. In the other direction, exact
integral pushforward directly implies
\(\operatorname{cd}_p(B)\leq\operatorname{cd}_p(R)\).
The comparison applies to each corresponding affine open and its
normalization.

Suppose first that eventual equality holds on \(\operatorname{Spec}B\).
A good affine open has finite closed complement there. Its image
in \(\operatorname{Spec}R\) is a finite closed set. Choose a
nonzero \(a\in R\) vanishing on that set and including the
real-residue precaution above. The open \(\operatorname{Spec}B[1/a]\)
is inside the good open. The residue criterion
\ref{c4agbasic25:534} makes its upper bound hereditary on every
smaller affine open. For an affine open of \(\operatorname{Spec}R[1/a]\),
its normalization is the corresponding open of \(\operatorname{Spec}B[1/a]\),
and the all-coefficient comparison transfers that upper bound.
The generic-class lower bound \ref{c4agbasic24:527}, after a
further shrinking inside any prescribed open, gives eventual equality.

Conversely, a good affine model open contains a nonempty principal
open \(\operatorname{Spec}R[1/a]\). Exact integral pushforward
gives \(\operatorname{cd}_p(B[1/a])\leq n\). The residue
criterion makes this bound hereditary, and generic spreading
gives eventual equality on \(\operatorname{Spec}B\).
It also identifies this assertion with the one simultaneous
Milnor-residue condition in the statement. Finally, if \(R\) is
semilocal, finite fibers make \(B\) semilocal; apply
\ref{c4agbasic25:546} and the established equivalence.
\end{proof}

\section{Local bounds and arithmetic equality}

For a prime \(\ell\), cohomological dimension on a scheme refers to all
\(\ell\)-primary torsion sheaves on its small étale site. A Noetherian
domain \(A\), with fraction field \(K\) of finite \(\ell\)-cohomological dimension
\(c\), has \emph{eventual equality} if every nonempty open \(W\) of
\(\operatorname{Spec}A\) contains a nonempty affine open \(V\) such that every
nonempty affine open \(V'\subset V\) has \(\operatorname{cd}_\ell V'=c\).

\begin{proposition}[Equality from the field formula]\label{c4agbasic26:549}
Let \(A\) be a Noetherian domain over a field \(k\), let
\(\ell\ne\operatorname{char}k\), and put \(K=\operatorname{Frac}A\).
If
\[
 \operatorname{cd}_\ell K
 =\operatorname{cd}_\ell k+\operatorname{trdeg}_kK<\infty,
\]
then \(A\) has eventual equality. No finite-type or excellence hypothesis
on \(A\) is required.
\end{proposition}
\begin{proof}
Write \(c\) for the displayed number. The affine bound proved in
Proposition~\ref{c4agbasic24:521}, by approximation and the affine
Lefschetz theorem, gives \(\operatorname{cd}_\ell V\le c\) for every
nonempty affine open \(V\) of \(\operatorname{Spec}A\): its coordinate ring
is again a \(k\)-domain with fraction field \(K\). If \(c=0\), this is already
the required equality. If \(c>0\), the generic-class argument of
Proposition~\ref{c4agbasic24:527} spreads a nonzero degree-\(c\) field
class over an affine open contained in any prescribed \(W\).
Its restriction to every smaller nonempty affine open is nonzero,
because it is still nonzero at the generic point. Thus every such open
has dimension at least \(c\), as well as at most \(c\).
The continuity input is \cite[Theorem 59.51.3, Tag 09YQ]{Stacks}.
\end{proof}

\begin{corollary}[A nonexcellent affine obstruction]\label{c4agbasic26:550}
For every prime \(\ell\), there is a strictly local Noetherian domain \(B\)
of dimension two,
of characteristic zero with algebraically closed residue field \(k\),
and a nonempty affine open \(U\subset\operatorname{Spec}B\) such that
\(U\) is excellent of dimension one and
\(\operatorname{cd}_\ell U=3\).
Consequently the affine-open bound
\(\dim B+\delta_\ell(k)+\operatorname{cd}_\ell k=2\) fails here,
where \(\delta_\ell(k)=0\) in characteristic different from \(\ell\).
For the dominant affine finite-type open immersion
\(f:U\to Y=\operatorname{Spec}B\), the generic relative dimension is zero,
the closed fiber \(U_0\) is empty, and \(U'=U\) has dimension one.
Both proposed bounds
\[
 \max\{\dim U_0,\dim U'+1\}=2,
 \qquad \dim Y+0=2
\]
are therefore strictly smaller than \(\operatorname{cd}_\ell U\).
We use \(\dim\varnothing=-\infty\) in the maximum.
\end{corollary}
\begin{proof}
Fix \(\ell\) and take the Nagata--Gabber surface constructed in
Proposition~\ref{c4agbasic25:547}, following Orgogozo's exposition
\cite[\S2 and 4.1.4]{C4B25Orgogozo18B}.
There \(U=\operatorname{Spec}(B[1/F])\) is the excellent affine curve
with the stated cohomological dimension. The element \(F\) belongs to
the maximal ideal, so this open misses the closed point and has empty
closed fiber. An open immersion of Noetherian schemes is of finite
type; the displayed principal open is affine and dominant.
The residue field is algebraically closed of characteristic zero,
so both residue contributions in the first proposed bound vanish.
The two numerical comparisons follow.
\end{proof}

\begin{proposition}[The Picard criterion in generic dimension one]\label{c4agbasic26:552}
Let \(A\) be an excellent Dedekind domain, let \(\ell\in A^\times\) be
prime, and assume \(\operatorname{cd}_\ell K=1\) for
\(K=\operatorname{Frac}A\). For a nonempty affine open
\(V\subset\operatorname{Spec}A\), let \(V_L\) be its normalization in a
finite extension \(L/K\). Then
\[
 \operatorname{cd}_\ell V\le1
 \quad\Longleftrightarrow\quad
 \operatorname{Pic}(V_L)/\ell=0
 \text{ for every finite }L/K.
\]
Moreover \(A\) has eventual equality if and only if there is one
\(0\ne a\in A\) such that
\[
 \operatorname{Pic}(A_L[1/a])/\ell=0
 \quad\text{for every finite }L/K,
\]
where \(A_L\) is the integral closure of \(A\) in \(L\).
\end{proposition}
\begin{proof}
The normalizations are finite, by excellence. Every finite extension
\(L/K\) has \(\ell\)-cohomological dimension at most one; a purely
inseparable part does not change the étale topos.
For the regular curve \(V_L\), the divisor sequence and Hilbert 90 give
the injection \(H^2(V_L,\mathbb G_m)\hookrightarrow
H^2(L,\mathbb G_m)\). More explicitly, the quotient of
\(\mathbb G_m\) by its inclusion into the generic direct image is the
sum of the closed-point valuation sheaves \(\mathbb Z\); their
degree-one cohomology is zero. The first higher generic direct image
of \(\mathbb G_m\) is zero by Hilbert 90, which gives the injection.
The target has no \(\ell\)-torsion. The Kummer sequence consequently gives
\[
 H^2(V_L,\mu_\ell)=\operatorname{Pic}(V_L)/\ell.
\]
The finite-normalization criterion of
Theorem~\ref{c4agbasic25:534}, with generic dimension one, now
gives the equivalence. Its hypotheses on closed residue fields also
hold: the DVR lower bound of Proposition~\ref{c4agbasic25:541}
forces their \(\ell\)-dimension to be zero. At \(\ell=2\) an orderable
residue would make the fraction field of the regular DVR orderable,
by the completion argument in Theorem~\ref{c4agbasic26:559},
contrary to \(\operatorname{cd}_2K=1\).
The criterion uses arbitrary torsion coefficients, not only \(\mu_\ell\);
its permutation-sheaf d\'evissage and finite-direct-image argument
apply to these normalizations.

If eventual equality holds, choose a principal nonempty open inside
an affine open on which equality holds. The equivalence just proved
gives the single element \(a\). Conversely suppose such an \(a\) exists.
On a Dedekind scheme, restriction of Picard groups to a nonempty
open is surjective, since the divisor classes of the deleted closed
points generate its kernel. Thus the same vanishing holds after any
further localization, with the same initial \(a\) for all extensions.
The equivalence gives the upper bound one on all these affine opens.
The generic-class lower bound
\ref{c4agbasic24:527}, applied inside any prescribed nonempty open,
makes equality hold on every smaller nonempty affine open.
\end{proof}

\begin{proposition}[The doubled strictly local trait]\label{c4agbasic26:553}
Let \(k\) be algebraically closed, let \(\ell\ne\operatorname{char}k\),
put \(A=k[[t]]\), and let \(Y=\operatorname{Spec}A\) with generic point
\(\eta=\operatorname{Spec}k((t))\). Glue two copies of \(Y\) along \(\eta\)
to obtain \(X\). The resulting morphism \(X\to Y\) is finite type,
dominant and integral as a scheme, with generic relative dimension
zero and closed fiber consisting of two reduced points. It is
nonseparated, and
\[
 \operatorname{cd}_\ell X=2,
 \qquad H^2(X,\mathbb Z/\ell)
       \simeq H^1(\eta,\mathbb Z/\ell)
       \simeq\mathbb Z/\ell(-1).
\]
In particular, the proposed general bounds
\(\max\{\dim X_0,\dim X'+1\}=1\) and
\(2\dim Y-1+0=1\), where \(X'=X\setminus X_0=\eta\), fail for this
nonaffine morphism.
\end{proposition}
\begin{proof}
The two affine charts are strictly local and therefore have exact
global-sections functors on their étale sites. Their intersection
\(\eta\) has \(\ell\)-cohomological dimension one, by the strictly
henselian DVR calculation \cite[X, Theorem 2.2]{SGA4}.
Mayer--Vietoris, for arbitrary \(\ell\)-primary torsion sheaves, gives
the upper bound two. For constant \(\mathbb Z/\ell\) it identifies
\(H^2(X,\mathbb Z/\ell)\) with \(H^1(\eta,\mathbb Z/\ell)\).
The latter is \(\mathbb Z/\ell(-1)\): the units of \(k[[t]]\) are
\(\ell\)-divisible and the valuation of \(t\) is one.
The remaining geometric assertions follow directly from the gluing.
In particular the two origins have the same generic specialization,
so the diagonal is not closed. The Mayer--Vietoris sequence used here
is \cite[Lemma 59.50.1]{Stacks}.
\end{proof}

\begin{theorem}[Relative bounds over a strictly local base]\label{c4agbasic26:554}
Let \(Y\) be strictly local and Noetherian, let \(f:X\to Y\) be of finite
type, and let \(\ell\) be invertible on \(Y\). For \(x\in X\), with
\(y=f(x)\), put
\[
 \Delta(x)=\dim\overline{\{y\}}
            +\operatorname{trdeg}_{\kappa(y)}\kappa(x),
 \qquad D=\sup_{x\in X}\Delta(x).
\]
Write \(X_0\) for the closed fiber and \(X'=X\setminus X_0\).
If \(Y\) is quasi-excellent and \(X\) is affine, then
\[
 \operatorname{cd}_\ell X\le D
       \le\max\{\dim X_0,\dim X'+1\}.
\]
For arbitrary \(X\) and \(Y\) as above, without quasi-excellence,
\[
 \operatorname{cd}_\ell X\le2D.
\]
When \(Y\) is quasi-excellent this gives
\(\operatorname{cd}_\ell X\le2\max\{\dim X_0,\dim X'+1\}\).
If \(X\) and \(Y\) are integral and \(f\) is dominant of generic relative
dimension \(d\), then \(D=\dim Y+d\). Thus the affine quasi-excellent
bound is \(\dim Y+d\), and the general bound is \(2\dim Y+2d\).
The doubled trait of Proposition~\ref{c4agbasic26:553} attains the
last bound, so a universal subtraction of one is impossible.
\end{theorem}
\begin{proof}
First suppose \(x\) specializes to \(z\), with images \(y\) and \(w\) in \(Y\).
Apply the dimension inequality for a finite-type inclusion of domains
\cite[Lemma 10.113.1, Tag 02IJ]{Stacks} to the two reduced closures,
locally at \(z\) and \(w\). If
\(c=\dim\mathcal O_{\overline{\{x\}},z}\), it gives
\[
 c\le\dim\mathcal O_{\overline{\{y\}},w}
   +\operatorname{trdeg}_{\kappa(y)}\kappa(x)
   -\operatorname{trdeg}_{\kappa(w)}\kappa(z).
\]
Concatenating chains of specializations in \(Y\) shows
\(\dim\mathcal O_{\overline{\{y\}},w}
+\dim\overline{\{w\}}\le\dim\overline{\{y\}}\).
Consequently
\[
                    c\le\Delta(x)-\Delta(z).             \tag{*}
\]
In particular the maximum of \(\Delta\) occurs at generic points
of irreducible components. In the integral dominant case its value
is \(\dim Y+d\).

Suppose next that \(Y\) is quasi-excellent. A henselian local
quasi-excellent scheme is excellent, by
\cite[XIV, Proposition 1.3.2]{C4B24ILO} and
\cite[Lemma 15.111.6(1), Tag 0C2F]{Stacks}; its function
\(y\mapsto\dim\overline{\{y\}}\) is a dimension function.
The induced dimension function on \(X\) is \(\Delta\).
Gabber's affine Lefschetz theorem, in the strictly local formulation
of Pilloni--Stroh \cite[XV, Corollary 1.2.2]{C4B24ILO}, therefore
gives \(\operatorname{cd}_\ell X\le D\) when \(X\) is affine.
The stated theorem first treats constructible finite coefficients;
filtered colimits and d\'evissage give all \(\ell\)-primary torsion
coefficients.

Here is the comparison with the dimensions of the two strata.
It suffices to consider a generic point \(x\) of a component \(Z\) of \(X\).
If its image is the closed point, then
\(\Delta(x)=\dim Z\le\dim X_0\).
Otherwise put \(R=\mathcal O_Y/\mathfrak p_y\),
\(e=\dim R\ge1\), and
\(r=\operatorname{trdeg}_{\kappa(y)}\kappa(x)\).
On a suitable affine neighborhood in \(Z\), relative Noether
normalization becomes finite and dominant over
\(\mathbb A^r_{R[1/b]}\) after inverting a nonzero \(b\) in the
maximal ideal of \(R\). This neighborhood lies in \(X'\).
Since \(R\) is a catenary local domain, \(\dim R[1/b]=e-1\).
For completeness, the upper inequality follows from the dimension
formula; for the lower one, extend \(b\) to a system of parameters
and take a prime minimal over the other \(e-1\) parameters and
avoiding \(b\). Such a prime has height \(e-1\).
Thus \(\dim X'\ge e-1+r=\Delta(x)-1\), as required.

It remains to prove the general bound without quasi-excellence.
For every point \(y\) of \(Y\), its reduced closure is a strictly local
Noetherian domain. Orgogozo's field theorem
\cite[XVIII B, Theorem 6.1]{C4B25Orgogozo18B} gives
\(\operatorname{cd}_\ell\kappa(y)=\dim\overline{\{y\}}\).
At two these fields contain a square root of \(-1\): the base is
strictly henselian and two is invertible. The finitely generated
field formula then gives
\[
                   \operatorname{cd}_\ell\kappa(x)=\Delta(x).
\]
We apply Artin's local criterion
\cite[X, Theorem 4.1]{SGA4} with the function \(\varphi(x)=2\Delta(x)\).
At a proper specialization \(x\leadsto z\), consider the components
of the strict localization at \(z\) of the closure of \(x\).
Each is a strictly local domain of dimension at most
\(c=\dim\mathcal O_{\overline{\{x\}},z}\); the same field theorem
bounds its generic \(\ell\)-dimension by \(c\).
Since \(c\ge1\), inequality (*) yields
\[
 c<2c\le\varphi(x)-\varphi(z).
\]
At a point itself the residue-field dimension is
\(\Delta(x)\le\varphi(x)\). These are exactly the generic and
strict-local inequalities of Artin's criterion. It follows that
cohomology of every \(\ell\)-primary torsion sheaf vanishes above
\(\sup\varphi=2D\). No separatedness assumption on \(f\) enters this
criterion. The remaining conclusions follow from the preceding
dimension comparisons and the doubled-trait calculation.
\end{proof}

\begin{proposition}[The canonical cyclotomic model]\label{c4agbasic26:555}
Let \(p\) be odd, put
\(K_p=\mathbb Q(\mu_{p^\infty})\) and
\(R_p=\mathbb Z[\mu_{p^\infty},1/p]\).
Then \(R_p\) has eventual equality at \(p\) if and only if
the cyclotomic Iwasawa invariant
\(\mu(F^{\mathrm{cyc}}/F)\) is zero for every number field \(F\).
\end{proposition}
\begin{proof}
For \(F=\mathbb Q(\mu_p)\), one has
\(K_p=F^{\mathrm{cyc}}\) and \(R_p=\mathcal O_{K_p}[1/p]\).
Theorem~\ref{c4agbasic24:526} therefore makes \(R_p\) an excellent
Dedekind domain, in particular Noetherian. Theorem~\ref{c4agbasic25:545} identifies eventual equality with
vanishing of the cyclotomic \(\mu\)-invariant for every finite
extension \(L/K_p\). Its class-group input is the adjoint theorem
and the absence of finite \(\Lambda\)-submodules in
\cite[Theorems 2.6.14 and 3.2.15]{C4B25SharifiIwasawa}, as used
in Proposition~\ref{c4agbasic25:535}.

Assume first eventual equality. For any number field \(F\), the
extension \(L=FK_p\) of \(K_p\) is finite and
\([L:F^{\mathrm{cyc}}]\) divides \(p-1\).
Extension and norm on the direct limits of the \(p\)-primary class
groups have composite multiplication by this degree.
Since this multiplication is invertible on a \(p\)-primary group,
the class-group limit for \(F^{\mathrm{cyc}}\) is a direct summand
of the one for \(L\). The latter is \(p\)-divisible, by the preceding
criterion, so the former is \(p\)-divisible as well.
The same Iwasawa adjoint calculation gives
\(\mu(F^{\mathrm{cyc}}/F)=0\).

Conversely every finite extension \(L/K_p\) descends to
\(L=EK_p\) for a number field \(E\); enlarge \(E\) inside \(L\) to
contain \(\mu_p\). Then \(EK_p=E^{\mathrm{cyc}}\).
The assumed vanishing for all number fields gives the required
vanishing for every such \(L\), and
Theorem~\ref{c4agbasic25:545} proves eventual equality.
\end{proof}

For a field \(F\), write \(d_\ell(F)=\operatorname{cd}_\ell(F)\) when
\(\operatorname{char}F\ne\ell\). In characteristic \(\ell\) we use
Gabber--Orgogozo's convention for Kato dimension: \(d_\ell(F)\) is the
least \(d\) such that \(\Omega_F^{d+1}=0\) and
\(H_\ell^{d+1}(F')=0\) for every finite extension \(F'/F\), where
\(H_\ell^i(F')=H^1_{\mathrm{et}}(F',\Omega_{F',\log}^{i-1})\).
It is infinite if no such \(d\) exists. These conventions and finite
extension invariance are recalled in \cite[\S\S2.1--2.2]{C4B24GO}.

\begin{lemma}[Dimension along a local chain]\label{c4agbasic26:556}
Let \((A,\mathfrak m,k)\) be a Noetherian local domain of dimension \(d\)
with fraction field \(K\). At \(\ell=2\), assume that every residue field
of \(A\) is nonorderable. Then
\[
                         d_\ell(K)\ge d+d_\ell(k).
\]
\end{lemma}
\begin{proof}
The assertion is immediate for \(d=0\). Choose a maximal chain of
length \(d\) and let \(\mathfrak p\) be its first nonzero prime.
Then \(\operatorname{ht}\mathfrak p=1\) and
\(\dim A/\mathfrak p=d-1\); neither assertion requires catenarity.
The normalization of \(A_{\mathfrak p}\) in \(K\) is a Dedekind domain,
and the residue field of a localization above its closed point is
finite over \(\kappa(\mathfrak p)\), by the Krull--Akizuki theorem
in \cite[Lemma 10.120.18, Tag 09IG]{Stacks}.
This gives a DVR \(V\) with fraction field \(K\) and residue field
\(k'\) finite over \(\kappa(\mathfrak p)\). Finiteness of the
normalization as a module is not needed.

The DVR lower bound, Proposition~\ref{c4agbasic25:541}, and finite
extension invariance give
\[
 d_\ell(K)\ge1+d_\ell(k')
            =1+d_\ell(\kappa(\mathfrak p)).
\]
In characteristic \(\ell\) this is the Kato-dimension statement of
\cite[\S\S2.2--2.3 and 3.3]{C4B24GO}; in the other characteristic
it is the ordinary valuation bound. At two, nonorderability passes
to the finite residue extension. Apply the induction hypothesis
to \(A/\mathfrak p\) and combine the inequalities.
The argument also applies when the residue dimension is infinite.
\end{proof}

\begin{theorem}[A local lower bound without excellence]\label{c4agbasic26:557}
Let \((A,\mathfrak m,k)\) be a Noetherian local domain with fraction
field \(K\), and let \(\ell\ne\operatorname{char}K\). At \(\ell=2\)
assume only that \(k\) is nonorderable. Then
\[
 \operatorname{cd}_\ell K\ge\dim A+d_\ell(k)
                      \ge\dim A+\operatorname{cd}_\ell k.
\]
Neither henselianity nor quasi-excellence of \(A\) is required.
\end{theorem}
\begin{proof}
The henselization \(A^h\) is Noetherian, local and faithfully flat over
\(A\), with the same dimension and residue field. Choose a minimal
prime \(\mathfrak q\) for which
\(B=A^h/\mathfrak q\) has dimension \(\dim A\).
Flatness makes \(\mathfrak q\cap A=(0)\). Since henselization is
ind-étale, \(L=\operatorname{Frac}B\) is an algebraic separable
extension of \(K\). Thus \(G_L\) is a closed subgroup of \(G_K\) and
\(\operatorname{cd}_\ell K\ge\operatorname{cd}_\ell L\).

We spell out the nonreal condition needed at two. In a henselian
local ring with nonorderable residue field of characteristic different
from two, write \(-1\) as a sum of squares in the residue field and
choose a nonzero summand. Lift the other summands and apply Hensel's
lemma to the remaining variable, whose derivative is a unit.
This writes \(-1\) as a sum of squares in the ring itself.
If the residue characteristic is two, Hensel's lemma gives a root
\(u\) of \(u^2+u+2=0\), since zero is a simple residue root. Then
\((2u+1)^2=-7\), so \(-1=(2u+1)^2+1+\cdots+1\), with six unit
squares. In either case every residue field of the henselian ring
is nonorderable. This applies to \(B\).

Lemma~\ref{c4agbasic26:556} now gives
\(d_\ell(L)\ge\dim B+d_\ell(k)\), and
\(d_\ell(L)=\operatorname{cd}_\ell L\) by the characteristic
assumption. This proves the first inequality.
If \(\operatorname{char}k\ne\ell\), the second follows by definition.
Otherwise the characteristic-\(\ell\) field theorem gives
\(\operatorname{cd}_\ell k\le1\). If \(d_\ell(k)=0\), its defining
conditions include perfectness and the vanishing of the
Artin--Schreier groups over all finite extensions; the field
cohomological-dimension-zero criterion then gives
\(\operatorname{cd}_\ell k=0\). If \(d_\ell(k)>0\), it is at least
one and the inequality again follows.
The characteristic-\(\ell\) and Kato inputs are
\cite[\S2.1]{C4B24GO} and \cite[X, \S1]{SGA4}.
\end{proof}

\begin{corollary}[The residue \(p\)-rank margin]\label{c4agbasic26:558}
For a characteristic-\(p\) field \(F\), put
\(\delta(F)=\log_p[F:F^p]\), interpreted as infinity when the
\(p\)-rank is infinite. For a characteristic-\(p\) scheme take the
supremum at the generic points of its irreducible components.
Let \(A\) be a Noetherian domain in which \(p\) is nonzero and is not
a unit, and put \(K=\operatorname{Frac}A\). Then
\[
                         \operatorname{cd}_p K\ge1+\delta(V(p)).
\]
No quasi-excellence assumption is needed.
\end{corollary}
\begin{proof}
The characteristic of \(K\) is zero: in a domain of positive
characteristic a nonzero prime integer would be invertible.
If \(\mathfrak p\) is a generic point of \(V(p)\), the principal ideal
theorem gives \(\operatorname{ht}\mathfrak p=1\).
Normalize and localize \(A_{\mathfrak p}\) as in
Lemma~\ref{c4agbasic26:556}. The resulting DVR has fraction field
\(K\) and residue field \(k'\) finite over \(\kappa(\mathfrak p)\).
The valuation lower bound gives
\[
 \operatorname{cd}_pK\ge1+d_p(k')\ge1+\delta(k')
                         =1+\delta(\kappa(\mathfrak p)).
\]
The last equality is the invariance of \(p\)-rank under finite field
extensions \cite[\S2.1]{C4B24GO}. At two these residue fields are
automatically nonorderable, since their characteristic is two.
Taking the supremum proves the result, including infinite \(p\)-rank.
\end{proof}

\begin{theorem}[The real and equal-characteristic exceptions]\label{c4agbasic26:559}
For a Noetherian local domain \((A,\mathfrak m,k)\) with fraction
field \(K\), the inequality
\[
               \operatorname{cd}_\ell K\ge\dim A+\operatorname{cd}_\ell k
\]
holds outside the following two possible exceptions:
\begin{enumerate}
\item \(\ell=\operatorname{char}K>0\);
\item \(\ell=2\), the residue field \(k\) is orderable, and
\(\operatorname{vcd}_2(k)=\operatorname{cd}_2(k(i))\) is finite.
\end{enumerate}
If \(A\) is regular, the second exception is unnecessary.
The real-residue exception cannot in general be restricted to real
closed residue fields, and the regularity hypothesis in the last
assertion cannot be discarded. The equal-characteristic exception
remains necessary even for complete regular local rings.
\end{theorem}
\begin{proof}
Theorem~\ref{c4agbasic26:557} covers all odd primes different from
\(\operatorname{char}K\) and all nonorderable residue fields at two.
Suppose therefore that \(k\) is orderable. Its characteristic is zero,
and two is a unit in \(A\). If \(\operatorname{cd}_2(k(i))=\infty\),
the finite étale algebra \(A[i]\) is local, since its closed fiber
is the field \(k(i)\). Take a minimal-prime quotient \(B\) of dimension
\(\dim A\). It is a finite local domain over \(A\) with residue field
\(k(i)\), and its fraction field is finite over \(K\).
The preceding theorem gives infinite two-cohomological dimension
for this fraction field, hence also for \(K\) by subgroup monotonicity.

If \(A\) is regular, its completion is a regular complete local ring
of equal characteristic zero. The Cohen structure theorem identifies
it with \(k[[t_1,\ldots,t_d]]\)
\cite[Theorem 10.160.8 and Lemma 10.160.10, Tag 0323]{Stacks}.
This power-series ring embeds in an iterated Laurent-series field
over the ordered field \(k\). Ordering a Laurent series by its first
nonzero coefficient, successively in the variables, orders that
field. The injection \(A\hookrightarrow\widehat A\) embeds \(K\)
in an orderable field, so \(K\) is orderable and
\(\operatorname{cd}_2K=\infty\).

For a nonregular example take
\[
 A=\bigl(\mathbb Q[x,y]/(x^2+y^2)\bigr)_{(x,y)}.
\]
It is an excellent one-dimensional local domain, with residue
field \(\mathbb Q\) and fraction field \(\mathbb Q(i)(x)\).
The residue field is orderable and is not real closed.
Its virtual two-dimension is two, whereas the fraction field has
two-dimension three, by the number-field theorem
\cite[Theorem 4.10]{C4MilneADT} and the field transcendence formula.
The proposed lower bound has infinite right side and finite left
side. Replacing \(\mathbb Q\) by \(\mathbb R\) gives fraction field
\(\mathbb C(x)\) of two-dimension one and shows the same failure
with real closed residue field.

Finally, for \(A=\mathbb F_p[[t]]\) and \(\ell=p\), both
\(\mathbb F_p\) and \(\mathbb F_p((t))\) have ordinary
\(p\)-cohomological dimension one. The upper bound is the
characteristic-\(p\) field theorem; nontrivial constant-field
Artin--Schreier extensions give the lower bound in both cases.
The proposed inequality would read \(1\ge2\).
This example is complete, excellent, regular and henselian.
\end{proof}

\begin{proposition}[A sheaf on a single-divisor complement]\label{c4agbasic26:560}
Let \(k\) be separably closed, let \(A=k[[x,y]]\), let
\(\ell\ne\operatorname{char}k\), and put \(U=\operatorname{Spec}A[1/x]\).
Set
\[
 D_1=V(y)\cap U,\quad D_2=V(y-x)\cap U,
 \qquad j:U\setminus(D_1\cup D_2)\hookrightarrow U.
\]
Then
\[
 \operatorname{cd}_\ell U=2,
 \qquad H^2(U,j_!\mathbb Z/\ell)\simeq\mathbb Z/\ell(-1).
\]
\end{proposition}
\begin{proof}
Both \(D_a\) are closed copies of \(\operatorname{Spec}k((x))\).
They are disjoint, since their intersection would require \(x=0\).
Writing \(\Lambda=\mathbb Z/\ell\) and \(i_a:D_a\hookrightarrow U\),
the open--closed sequence is
\[
 0\longrightarrow j_!\Lambda\longrightarrow\Lambda_U
 \longrightarrow i_{1*}\Lambda\oplus i_{2*}\Lambda
 \longrightarrow0.
\]
The scheme \(\operatorname{Spec}A\) and its regular divisor \(V(x)\)
are strictly local. Absolute purity and localization therefore give
\(H^1(U,\Lambda)\simeq\Lambda(-1)\) and \(H^2(U,\Lambda)=0\).
Here we use Gabber's theorem in Riou's exposition
\cite[XVI, Theorem 3.1.1 and Corollary 3.1.3, pp.~323--324]{C4B26Riou}.
Under compatible Kummer identifications, the class of \(x\)
restricts to the corresponding generator on each \(D_a\).
Thus the map in degree one is the diagonal
\[
 \Lambda(-1)\longrightarrow\Lambda(-1)\oplus\Lambda(-1).
\]
The long exact sequence identifies \(H^2(U,j_!\Lambda)\) with
its cokernel, which is \(\Lambda(-1)\).
The affine bound of Theorem~\ref{c4agbasic26:554}, applied over
the complete regular strictly local surface \(\operatorname{Spec}A\),
gives the upper bound two for all torsion coefficients. The
nonzero group just computed proves equality.
\end{proof}

\section{Cyclic coefficients on surface resolutions}

The calculations below use Gabber's absolute purity theorem, with the
regular-divisor and normal-crossings consequences proved by Riou
\cite[XVI, 3.1.1, 3.1.3--3.1.4, pp.~323--325]{C4B26Riou}.
Their scope is regular schemes over \(\mathbb Z[1/n]\); the complete
local schemes used here need not be of finite type over their
coefficient fields.

\begin{proposition}[Twisted determinants on resolution covers]\label{c4agbasic26:561}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local
\(k\)-algebra of dimension two, with algebraically closed coefficient
and residue field \(k\) of characteristic \(p>0\).
Let \(Y\to\operatorname{Spec}R\) be a projective regular resolution,
an isomorphism over \(U=\operatorname{Spec}R\setminus\{\mathfrak m\}\),
whose reduced exceptional fiber is a smooth connected curve \(C\) of
genus \(g\). If \(Y_t\to Y\) is a connected finite étale cover of
degree \(t\), set \(C_t=Y_t\times_YC\) and \(U_t=Y_t\setminus C_t\).
Then \(C_t\) is smooth and connected, with
\(g_t=g(C_t)=1+t(g-1)\).

For \(n\ge1\) prime to \(p\) and a locally constant sheaf \(\mathcal M\)
of free rank-one \(\mathbb Z/n\)-modules on \(Y_t\), one has
\[
                  |H^1(U_t,\mathcal M|_{U_t})|\le n^{2g_t+1}.
\]
For \(n=1\) the group is trivial. The order of the monodromy image
of \(\mathcal M\) may be divisible by \(p\).
In particular, for \(q=p^f\) and a continuous field character
\(\chi:\pi_1(U_t)\to\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\)
factoring through \(\pi_1(Y_t)\),
\[
 |H^1_{\mathrm{cont}}(\pi_1(U_t),\mathbb F_q^*(\chi))|
       \le(q-1)^{2g_t+1}\le q^{(2g+3)t}.
\]
This bounds the semilinear determinant classes for fixed \(\chi\),
modulo \(\mathbb F_q^*\)-conjugacy, independently of
\(|\operatorname{im}\chi|\), including when that order is divisible
by \(p\).
\end{proposition}
\begin{proof}
Proper henselian comparison for finite étale covers
\cite[Lemma 58.9.1, Tag 0A48]{Stacks}, together with invariance
under nilpotents in the closed fiber, makes \(C_t\) connected.
It is a finite étale degree-\(t\) cover of \(C\), so
Riemann--Hurwitz \cite[Tags 0C1B--0C1D]{Stacks} gives the genus.
In particular an existing cover with \(g=0\) has \(t=1\).

Assume \(n>1\) and write \(j:U_t\hookrightarrow Y_t\), \(i:C_t\hookrightarrow Y_t\).
Trivialize \(\mathcal M\) étale locally on \(Y_t\) and use
functoriality of the regular-divisor purity isomorphism. It gives
\[
 j_*j^*\mathcal M=\mathcal M,
 \qquad R^1j_*j^*\mathcal M=i_*(\mathcal M|_{C_t}(-1)).
\]
No restriction on the degree of the trivializing cover is used.
Leray therefore supplies
\[
 0\longrightarrow H^1(Y_t,\mathcal M)
 \longrightarrow H^1(U_t,j^*\mathcal M)
 \longrightarrow H^0(C_t,\mathcal M|_{C_t}(-1)).
\]
The last group has at most \(n\) elements, since a section on a
connected curve is determined by one geometric stalk.
Proper base change and strict-local acyclicity give
\[
 H^1(Y_t,\mathcal M)=H^1(C_t,\mathcal M|_{C_t});
\]
the exact inputs are \cite[Tags 095T and 03QO]{Stacks}.

The full profinite group \(\pi_1(C_t)\) has at most \(2g_t\)
topological generators, by \cite[X, Theorem 2.6, pp.~272--273]{C4SGA1IX_X_XIII}.
Grothendieck's argument specializes surjectively from a smooth
proper characteristic-zero lift; it concerns the full group.
For a finite module \(M\) of order \(n\), a continuous crossed
homomorphism is determined by its values on those generators:
\(z(ab)=z(a)+a z(b)\) determines it on the generated dense subgroup,
and continuity determines the rest. There are at most
\(n^{2g_t}\) choices, and passing to cohomology only decreases
their number. The degree-one torsor interpretation of cohomology
proves the first bound.

For the determinant take the cyclic module of order \(q-1\)
defined by \(\chi\) on \(Y_t\). A semilinear representation with
this field part has the form \(\rho(\gamma)=(A_\gamma,\chi(\gamma))\),
and \(z(\gamma)=\det A_\gamma\) satisfies
\[
 z(\gamma\eta)=z(\gamma)\chi(\gamma)(z(\eta)).
\]
Conjugation by a matrix of determinant \(a\) changes this cocycle to
\(a^{-1}z(\gamma)\chi(\gamma)(a)\); every \(a\in\mathbb F_q^*\) is
a determinant. The invariant is therefore a class in the stated
twisted \(H^1\). Finally
\(2g_t+1=2t(g-1)+3\le(2g+3)t\) proves the second estimate.
For \(q=2\) the coefficient group is trivial.
\end{proof}

\begin{proposition}[Radially tame cyclic coefficients in degree two]\label{c4agbasic26:562}
Retain the complete normal surface and one-curve regular resolution
\((R,Y,C,U)\) of Proposition~\ref{c4agbasic26:561}, and put
\(g=g(C)\), \(\delta=-C^2>0\) and \(\Gamma=\pi_1(U)\).
A finite étale cover, or finite monodromy representation, on \(U\)
is \emph{radially tame} if its normalization over \(Y\) is tamely
ramified at the generic point of \(C\).
For a connected degree-\(t\) radially tame cover \(U_H\to U\), its
normalization \(Y_H\) is regular and its reduced exceptional fiber
is one smooth connected curve \(C_H\). There are integers \(e,u\)
with \(t=eu\), with \(e\) prime to \(p\), such that \(e\) is the radial
ramification index, \(C_H\to C\) is finite étale of degree \(u\), and
\[
 g(C_H)-1=u(g-1),\qquad C_H^2=-u\delta/e.
\]

Let \(\mathcal M\) be a finite locally constant sheaf on \(U\) with
cyclic fibers of order \(n\) prime to \(p\), and assume its monodromy
is radially tame. For a geometric fiber \(M\) one has
\[
 |H^2(U,\mathcal M)|\le n^{2g+1},\qquad
 |H^2_{\mathrm{cont}}(\Gamma,M)|\le n^{2g+1}.
\]
For \(n=1\) both groups are trivial. The entire monodromy image may have order divisible by \(p\).
For a cover \(U_H\) as above and a radially tame field character
\(\chi:H=\pi_1(U_H)\to\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\),
where \(q=p^f\), this gives
\[
 |H^2_{\mathrm{cont}}(H,\mathbb F_q^*(\chi))|
       \le(q-1)^{2g(C_H)+1}\le q^{(2g+3)t}.
\]
These are bounds for scalar obstruction classes with the specified
field character. They do not assert degree-two inflation through
a radial tame quotient.
\end{proposition}
\begin{proof}
We first verify the geometry of the cover. Excellence makes its
normalization finite over \(Y\). Abhyankar's lemma
\cite[Lemma 58.31.5, Tag 0EYG]{Stacks} identifies it étale
locally along \(C\) with disjoint unions of the charts \(z=s^e\),
with \(e\) prime to \(p\) and \(z\) an equation of \(C\).
Those charts are regular, their reduced boundaries are smooth,
and the boundary maps are étale. The normalization is integral
and proper over the henselian local base. Its Stein algebra is
a finite domain over \(R\), hence local, and its residue field is
\(k\). Connectedness of the fibers of the Stein morphism therefore
makes the reduced closed fiber connected. Since its smooth
components are disjoint, it is one smooth connected curve \(C_H\).
The ramification index is constant along it. If \(u\) is the
degree of \(C_H\to C\), the charts give \(t=eu\) and
\(\pi^*C=eC_H\). Riemann--Hurwitz gives the genus formula;
the projection formula for intersections gives
\(e^2C_H^2=tC^2\), proving the last formula.

We may assume \(n>1\). Write \(j:U\hookrightarrow Y\) and
\(i:C\hookrightarrow Y\). We claim that
\[
 \mathcal M_0=i^*j_*\mathcal M,\qquad
 \mathcal M_1=i^*R^1j_*\mathcal M
\]
are finite locally constant on \(C\), with stalks respectively the
tame-inertia invariants and coinvariants of \(M\), the latter with
the residue \((-1)\) twist. Both stalks have order at most \(n\),
and \(R^bj_*\mathcal M=0\) for \(b\ge2\).

Here is the local calculation. At a geometric point of \(C\), let
\(A\) be the strict henselization of the regular local ring of \(Y\),
and let \(z\) cut out \(C\). For every \(a\) prime to \(p\) put
\[
 A_a=A[s]/(s^a-z),\qquad U_a=\operatorname{Spec}A_a[1/s].
\]
The ring \(A_a\) and its quotient by \(s\) are regular and strictly
henselian. Purity and localization, with a constant finite
prime-to-\(p\) group \(B\), give
\[
 H^0(U_a,B)=B,\quad H^1(U_a,B)=B(-1),\quad
 H^b(U_a,B)=0\quad(b\ge2).
\]
Under \(U_{ab}\to U_a\), the degree-one map is multiplication by
\(b\), as the parameter becomes a \(b\)th power in the Kummer class.
Abhyankar's lemma makes \(\mathcal M\) constant at a finite stage.
In the filtered limit of this tower all higher cohomology
therefore vanishes: degree one is killed by further transition
degrees divisible by \(n\), and higher degrees already vanish.
The Cartan--Leray sequence for the tower identifies local
cohomology with that of
\(I=\prod_{\lambda\ne p}\mathbb Z_\lambda(1)\).
The tower construction is described in
\cite[Theorem 14.9 and Remark 14.10, pp.~96--97]{C4MilneLEC};
the required continuity is \cite[Theorem 59.51.3, Tag 09YQ]{Stacks}.

For prime-to-\(p\) coefficients, this procyclic group's cohomology
is computed by \([M\xrightarrow{\sigma-1}M]\) in degrees zero
and one and is zero above one. Indeed, on each primary summand
the complementary prime-to-that-prime factor has exact invariants,
while the procyclic prime-primary factor has the usual two-term
resolution. Equivalently a proposed value of a crossed
homomorphism on \(\sigma\) becomes continuous on a cyclic quotient
whose order is sufficiently divisible by the action order and
the exponent of \(M\). Its coboundaries are \((\sigma-1)M\).
The Kummer charts and their inertia action descend to étale
neighborhoods of points of \(C\). The construction is compatible
with étale base change, so the resulting invariant and
coinvariant sheaves are locally constant there. This proves
the claim, including lissity and higher vanishing.

Proper base change over the strictly henselian base gives
\[
 H^a(Y,R^bj_*\mathcal M)
       =H^a(C,i^*R^bj_*\mathcal M)
\]
for every \(a,b\); nilpotents in the closed fiber have no effect
\cite[Tags 095T and 03QO]{Stacks}.
Thus \(H^2(U,\mathcal M)\) has a filtration with subquotients of
\(H^2(C,\mathcal M_0)\) and \(H^1(C,\mathcal M_1)\).
For a finite locally constant prime-to-\(p\) sheaf \(\mathcal A\)
on \(C\), with fiber \(A_0\), the full \(2g\)-generator argument above
gives \(|H^1(C,\mathcal A)|\le|A_0|^{2g}\).
For degree two choose a connected finite étale cover
\(v:C_1\to C\) trivializing it. The trace
\(v_*v^*\mathcal A\to\mathcal A\) is a surjection: locally it
is the sum from a nonempty finite direct sum. Its kernel is
locally constant, and has zero \(H^3\), since a smooth proper
curve has torsion cohomological dimension at most two.
Consequently
\[
 H^2(C_1,(A_0)_{C_1})\twoheadrightarrow H^2(C,\mathcal A).
\]
The source has order \(|A_0|\). These inputs are precisely
\cite[Tags 03SH, 03QP, 03RQ; Theorem 59.83.10 in Tag 03SB]{Stacks}.
No division by the cover degree is used.
The two curve estimates prove the bound \(n^{2g+1}\).

Finally \(H^2_{\mathrm{cont}}(\Gamma,M)\to H^2(U,\mathcal M)\)
is injective. To see this, take the directed system of connected
finite Galois étale covers of \(U\). At a finite stage the
coefficients become constant; every degree-one class is then
killed by its finite étale torsor and a Galois refinement.
The filtered degree-one term is zero. Taking the compatible
Cartan--Leray sequences gives the continuous-group sequence,
whose five-term edge map is the desired injection. Filtered
cohomology commutes here because the schemes are quasi-compact
and quasi-separated and the transition maps are finite; continuous
cochains factor through finite quotients. Thus this argument
does not require a countable cofinal family of covers.
Apply the same proof to \((Y_H,C_H)\) and use
\(2g(C_H)+1=2u(g-1)+3\le(2g+3)t\) to finish.
\end{proof}

\begin{proposition}[Extension of a specified tame-band lifting gerbe]\label{c4agbasic26:563}
In the one-curve surface situation of
Proposition~\ref{c4agbasic26:562}, let \((Y_H,C_H,U_H)\) be the
regular model of a connected radially tame cover.
Let \(q=p^f\), \(n=q-1>1\), and let
\(\chi:\pi_1(U_H)\to\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\)
be a radially tame field character. Put
\(a=|\operatorname{im}\chi|\) and \(\nu=f/a\).
Let \(V\to U_H\) be its connected cyclic degree-\(a\) cover,
and let \(Y_V\to Y_H\) be its normalization, with unique smooth
boundary \(C_V\) and radial inertia order \(e_\chi\).
Let \(\mathcal M=\mathbb F_q^*(\chi)\) be the resulting finite
cyclic étale band. Suppose a class in
\(H^2(\pi_1(U_H),\mathcal M)\) is realized by a finite-image
representation into
\(\operatorname{PGL}_r(\mathbb F_q)\rtimes
\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\) with field part
\(\chi\), and retain its specified lifting gerbe \(\mathcal G_U\)
for the corresponding general-linear semidirect product.

The band extends to \(X_e=\sqrt[e_\chi]{(Y_H,C_H)}\), and the
specified gerbe extends with its band to
\[
 X_{en}=\sqrt[n]{(X_e,D_e)}
                  \simeq\sqrt[e_\chi n]{(Y_H,C_H)},
\]
where \(D_e\) is the reduced root divisor.
The map \(Y_V\to X_e\) is a representable finite étale cyclic
torsor of degree \(a\). Its base change to \(X_{en}\) is
\[
                         X_n=\sqrt[n]{(Y_V,C_V)}.
\]
Hence the pulled-back scalar \(\mu_n\)-gerbe over \(X_n\) carries
the actual deck identifications, including their order-\(a\)
cocycle. This does not require a splitting of that coherence
or a separately chosen gerbe with the same geometric Brauer class.
Here \(\sqrt[m]{(Z,D)}\) classifies a line bundle with section
whose \(m\)th power is \((\mathcal O_Z(D),1_D)\); its reduced root
divisor is the zero divisor of that section.
\end{proposition}
\begin{proof}
The Kummer charts from Abhyankar's lemma identify the cyclic
cover along the boundary with \(z=w^{e_\chi}\).
The divisor equality \(C_H\times_{Y_H}Y_V=e_\chi C_V\) gives,
from \(\mathcal O(C_V)\) and its section, a canonical map to
\(X_e\). On those charts it identifies
\([Y_V/\operatorname{im}\chi]\) with \(X_e\); the identification
on the dense open and the root universal property make the
local identifications agree. Thus \(Y_V\to X_e\) is the asserted
torsor, including its possibly \(p\)-divisible unramified degree.
The associated band extends to \(X_e\). Pullback of the root
divisor is \(C_V\), so root formation gives exactly the displayed
base change \(X_n\). Choose \(\operatorname{Frob}^{\nu}\) as generator
of \(\operatorname{im}\chi\subset\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\).
It acts on the scalar group by the \(p^\nu\)-power automorphism.

We construct the gerbe extension with its descent data.
Choose regular étale root charts of \(X_e\) that trivialize
\(\chi\), and hence its associated band; the torsor \(Y_V\to X_e\)
provides this trivialization. On a strict localization of a chart with
its regular boundary removed, the constant prime-to-\(p\)
coefficient group has \(H^2=0\), by the local purity calculation
in Proposition~\ref{c4agbasic26:562}.
The degree-two fundamental-group comparison is injective there,
so the restricted finite scalar lifting obstruction vanishes.
It admits a continuous lift into the finite general-linear
group, hence an actual finite étale object of \(\mathcal G_U\).
Such an object and its defining finite-presentation data descend
to an étale neighborhood of the strict localization.
The finite-presentation and cohomological limit inputs are
\cite[Lemma 59.51.2, Tag 0EYL, and Theorem 59.51.3, Tag 09YQ]{Stacks}.
We have thus obtained an étale covering \(\{W_i\to X_e\}\)
and actual objects over \(W_i\cap U_H\).

On an overlap the isomorphisms of two such objects form a finite
étale torsor \(T_{ij}\) under the band. The band is unramified
on that overlap. At its strictly local boundary charts it is
constant of order \(n\), so every wild inertia group, being
pro-\(p\), acts trivially on this torsor. Its remaining inertia
has order dividing \(n\). After the \(n\)th root of the boundary,
Abhyankar's lemma \cite[Tag 0EYG]{Stacks} extends \(T_{ij}\)
uniquely to a finite étale torsor. This can be checked on the
regular scheme atlas of the root stack: the Kummer base change
kills the ramification, and purity extends the normalization
across the boundary.

The composition isomorphisms
\[
 T_{ij}\mathbin{\times}^{\mathcal M}T_{jk}\simeq T_{ik}
\]
extend uniquely as well. A finite étale cover of a normal
chart is its normalization in the generic finite algebra, so
any isomorphism on the dense open extends uniquely; the same
assertion descends through the étale atlas.
Associativity, identities and inverses extend because they
are identities between such morphisms and hold on the dense
open. Glue the trivial banded gerbes using these torsors and
their compositions. The resulting gerbe on \(X_{en}\) is
étale locally the classifying stack of the finite étale
band, hence algebraic, and restricts to the specified
\(\mathcal G_U\) with its original isomorphism torsors.
Pulling back along the actual cyclic torsor \(X_n\to X_{en}\)
supplies its deck two-action and the full order-\(a\) cocycle.
All of this coherence is inherited from that pullback.
\end{proof}

\begin{proposition}[The original divisorial tame quotient]\label{c4agbasic26:564}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local
\(k\)-algebra of dimension two, with \(k\) algebraically closed of
characteristic \(p>0\). Let \(D\subset\operatorname{Spec}R\) be a
nonempty reduced divisor, put \(U=\operatorname{Spec}R\setminus D\)
and \(G=\pi_1(U)\), and let \(Q\) be its quotient classifying covers
tame at the generic points of this original divisor \(D\).
Choose a proper log resolution \(\pi:Y\to\operatorname{Spec}R\)
which is an isomorphism over \(U\), whose reduced exceptional
fiber \(E\) is nonempty, and for which \(E+D'\) is strict normal
crossings, where \(D'\) is the strict transform of \(D\).
Let \(v\) be the number of components \(E_i\), let \(g_i\) be their
genera, let \(e\) count exceptional nodes, and put \(h=|E\cap D'|\).
For every \(n\ge1\) prime to \(p\), with trivial action on the
coefficient group, there are injections and a bound
\[
 H^2_{\mathrm{cont}}(Q,\mu_n(k))
 \hookrightarrow H^2_{\mathrm{cont}}(G,\mu_n(k))
 \hookrightarrow H^2(U,\mu_n),
 \qquad |H^2(U,\mu_n)|\le n^{v+2\sum_i g_i+e+h}.
\]
Thus constant central lifting classes are bounded by a fixed
power of the scalar order.
\end{proposition}
\begin{proof}
For \(n=1\) everything is trivial. Suppose \(n>1\) and set
\(\Lambda=\mathbb Z/n\). The components \(E_i\) are smooth proper
curves over \(k\). Each horizontal component \(D'_a\) is regular
and proper over the local base and has a finite closed fiber.
Two distinct horizontal components cannot meet: their meeting
would lie over the closed point and hence on \(E\), giving a
triple intersection on a regular surface with strict normal
crossings. Thus the nodes of the boundary number exactly \(e+h\).

With \(j:U\hookrightarrow Y\), Riou's normal-crossings purity
calculation \cite[XVI, Corollary 3.1.4, pp.~324--325]{C4B26Riou}
gives
\[
 \begin{aligned}
 R^0j_*\Lambda&=\Lambda_Y,\\
 R^1j_*\Lambda&=\bigoplus_i\Lambda_{E_i}(-1)
                         \oplus\bigoplus_a\Lambda_{D'_a}(-1),\\
 R^2j_*\Lambda&=\bigoplus_{x\text{ a boundary node}}\Lambda_x(-2),
 \qquad R^qj_*\Lambda=0\quad(q>2).
 \end{aligned}
\]
Proper base change and strict-local acyclicity
\cite[Tags 095T and 03QO]{Stacks} identify the cohomology of
\(Y\) and of each \(D'_a\) with that of their closed fibers.
The normalization--node exact sequence for the proper nodal
curve \(E\) gives
\[
 |H^2(Y,\Lambda)|=n^v,
 \qquad |H^1(E_i,\Lambda)|=n^{2g_i},
 \qquad H^1(D'_a,\Lambda)=0.
\]
Indeed the node sheaves have no positive cohomology, and each
smooth component has the usual curve cohomology
\cite[Lemma 59.69.1, Tag 03RQ]{Stacks}.
All Tate twists are constant here. The three terms of total
degree two in Leray consequently have orders
\(n^v\), \(n^{2\sum g_i}\) and \(n^{e+h}\).
The limiting terms are subquotients, proving the bound.
Choose an identification of \(\Lambda\) with \(\mu_n(k)\) to
obtain its stated form.

The second injection is the degree-two Cartan--Leray injection
proved in Proposition~\ref{c4agbasic26:562}: degree-one classes
are killed in the tower of finite étale covers.
For the first let \(N=\ker(G\to Q)\).
By the defining tameness condition, \(N\) is the closed normal
subgroup generated by the images of the wild inertia groups
at the original boundary valuations. Every such group is
pro-\(p\). A continuous homomorphism \(N\to\mu_n(k)\) is zero
on each of their \(G\)-conjugates, and therefore on their closed
generated subgroup \(N\). The five-term group-cohomology
sequence now makes inflation in degree two injective.
This uses normal generation by the wild groups and does not
identify \(N\) itself as a pro-\(p\) group.
\end{proof}

\section{Local characters, cohomology, and tame comparison}

All fundamental-group actions are continuous. Cohomology of profinite
groups means continuous cohomology with discrete coefficients.
A field character acts on \(\mathbb F_q^\times\) through field
automorphisms; scalar modules below retain this action.

\begin{lemma}[Horizontal characters and node residues]\label{c4agbasic27:565}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local
\(k\)-algebra of dimension two, with algebraically closed coefficient
and residue field \(k\) of characteristic \(p>0\). Let \(D\) be a
nonempty reduced divisor, and let \(\pi:Y\to\operatorname{Spec}R\)
be a proper log resolution, an isomorphism outside \(D\), with nonempty
reduced exceptional fiber \(E\) and strict normal-crossings divisor
\(E+D'\). Every irreducible horizontal component \(D'_a\) is
\(\operatorname{Spec}k[[z_a]]\), and meets \(E\) at a unique transverse
point \(x_a\). For \(n\) prime to \(p\), its secondary-residue map is,
after the usual Tate-twist identification, an isomorphism
\[
 H^1(k(D'_a),\mathbb Z/n)\xrightarrow{\partial_{x_a}}\mathbb Z/n.
\]
A horizontal character and its secondary residue therefore have the
same order.
\end{lemma}
\begin{proof}
The proper map \(D'_a\to D_a\) is birational. It has finite fibers:
a positive-dimensional fiber would be the whole irreducible curve
\(D'_a\), contrary to dominance. It is finite by
\cite[Lemma 37.44.1, Tag 02LS]{Stacks}.
The integral finite algebra over the complete local domain defining
\(D_a\) is local: a finite algebra over a henselian local ring is a
product of local algebras, and an integral algebra has only one factor.
It is complete, regular of dimension one, and has residue field \(k\).
Its coefficient-field structure identifies it with \(k[[z_a]]\).
Thus it has exactly one closed point, which lies over \(\mathfrak m\).
The normal-crossings hypothesis makes the intersection with \(E\)
transverse and excludes an exceptional node at that point.

Kummer theory identifies the residue character with a class in
\(k((z_a))^\times/k((z_a))^{\times n}\)
\cite[Section 59.28, Tag 03PK]{Stacks}. Every unit of \(k[[z_a]]\)
has an \(n\)-th root, by algebraic closedness of the residue field and
Hensel's lemma. The valuation modulo \(n\) is consequently an
isomorphism to \(\mathbb Z/n\); it is precisely the indicated residue.
\end{proof}

\begin{proposition}[Constant second cohomology on a local surface]\label{c4agbasic27:567}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local domain
of dimension two with algebraically closed residue field. Put
\(U=\operatorname{Spec}R\setminus\{\mathfrak m\}\) and
\(G=\pi_1(U)\). There is an integer \(b_R\) such that, for every
positive integer \(d\) invertible in \(R\), with trivial action,
\[
 |H^2_{\mathrm{cont}}(G,\mathbb Z/d)|
 \le |H^2_{\mathrm{et}}(U,\mathbb Z/d)|\le d^{b_R}.
\]
For every finite constant abelian group \(A\) whose order is invertible
in \(R\), the same bound is \(|A|^{b_R}\).
\end{proposition}
\begin{proof}
Resolve the surface and then its exceptional divisor, using
\cite[Theorem 54.14.5 and Lemma 54.15.6, Tags 0BGP and 0BIC]{Stacks}.
We obtain a regular proper \(Y\) over \(\operatorname{Spec}R\), equal to
\(U\) away from the closed point, whose reduced exceptional divisor
\(E=\bigcup_{i=1}^v E_i\) has strict normal crossings. If \(R\) is
regular, blow up its closed point to obtain the same situation.
Write \(g_i\) for the genus of \(E_i\), and \(e\) for the number of
nodes. These data are fixed independently of \(d\).

Let \(j:U\hookrightarrow Y\) and \(\Lambda=\mathbb Z/d\).
Gabber's absolute purity, in Riou's normal-crossings calculation
\cite[Theorem 3.1.1 and Corollary 3.1.4, pp.~323--325]{C4B26Riou},
gives
\[
\begin{aligned}
 R^0j_*\Lambda&=\Lambda, &
 R^1j_*\Lambda&=\bigoplus_i\Lambda_{E_i}(-1),\\
 R^2j_*\Lambda&=\bigoplus_{x\text{ node}}\Lambda_x(-2), &
 R^qj_*\Lambda&=0\quad(q>2).
\end{aligned}
\]
Here the sheaves on the closed strata are extended by their closed
immersions. Proper base change over the strictly henselian base
identifies \(H^a(Y,\Lambda)\) with \(H^a(E,\Lambda)\)
\cite[Theorem 59.91.11, Tag 095T]{Stacks}.
The normalization sequence of the proper nodal curve gives
\(H^2(E,\Lambda)=\Lambda(-1)^v\), while
\(|H^1(E_i,\Lambda)|=d^{2g_i}\)
\cite[Lemma 59.69.1, Tag 03RQ]{Stacks}.
The degree-two terms of Leray are consequently of orders
\(d^v,d^{2\sum g_i},d^e\). Each limiting term is a subquotient,
so \(b_R=v+2\sum_i g_i+e\) suffices.

For completeness, the comparison from group cohomology is injective
in degree two. In the tower of connected finite étale covers of \(U\),
every degree-one class with finite constant coefficients is killed by
its finite étale torsor. Thus the degree-one cohomology of the
universal profinite cover vanishes, and the low-degree
Cartan--Leray sequence gives the injection
\cite[Theorem 14.9 and Remark 14.10]{C4MilneLEC}.
Finally decompose \(A\) into cyclic groups and multiply the bounds.
\end{proof}

\begin{theorem}[Linear characteristic-\(p\) cohomology on a puncture]\label{c4agbasic27:569}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local ring
of dimension two and characteristic \(p>0\), with algebraically
closed residue field. Put \(W=\operatorname{Spec}R\setminus\{\mathfrak m\}\).
There is a constant \(c_R\) such that every locally constant sheaf
\(M\) of rank \(r\) over any finite field of characteristic \(p\)
satisfies
\[
 \dim H^1(W,M)\le c_Rr.
\]
The same assertion holds for an excellent strictly henselian normal
local surface ring with algebraically closed residue field, with
the constant supplied by its completion.
\end{theorem}
\begin{proof}
We first work over \(\mathbb F_p\). Let \(\mathcal E\) be the vector
bundle associated with \(M\), endowed with its Frobenius-linear
unit structure. Extend it reflexively across the closed point,
writing \(E=\Gamma(W,\mathcal E)\). This is a finite reflexive
\(R\)-module of rank \(r\), hence maximal Cohen--Macaulay on the
normal surface. Its Frobenius map extends over \(R\); its
linearization \(F^*E\to E\) is an isomorphism off \(\mathfrak m\).
Put \(H=H^2_{\mathfrak m}(E)\). The top \v{C}ech cohomology functor is
right exact and commutes with tensor products. The finite-length
kernel and cokernel of the linearization therefore give an
isomorphism
\[
 R\otimes_{F,R}H\xrightarrow{\sim}H.
\]
This argument does not require Frobenius to be flat.

Let \(H_{\mathrm{nil}}\) be the elements killed by some iterate of
Frobenius. The preceding isomorphism shows that
\(H_{\mathrm{nil}}\subset 0_H^*\), the tight closure of zero: for a
Frobenius-nilpotent element, the defining test multiplier can be
\(1\). Embed the Artinian module \(H\) into a finite direct sum of
copies of the injective hull \(I=E_R(k)\). Persistence of tight
closure under module maps shows that
\[
 J H_{\mathrm{nil}}=0,
 \qquad J=\operatorname{Ann}_R(0_I^*).
\]
Lyubeznik--Smith's theorem identifies the zero set of \(J\) with
the non-strongly-\(F\)-regular locus and proves compatibility with
localization
\cite[Theorem 7.1(1),(2),(5), pp.~23--24]{C4B27LyubeznikSmith}.
Its hypotheses hold because \(R\) is a quotient of a complete
regular local ring. The puncture is regular, so \(J\) is
\(\mathfrak m\)-primary or the unit ideal.

Write \(D_R(-)=\operatorname{Hom}_R(-,I)\),
\(P=D_R(H)=\operatorname{Hom}_R(E,\omega_R)\), and
\(N=D_R(H/H_{\mathrm{nil}})\). Grothendieck local duality and Matlis duality
\cite[Tags 0A81 and 08Z9]{Stacks}, together with the annihilation
just proved, give
\[
 JP\subset N\subset P.
\]
The module \(P\) is maximal Cohen--Macaulay of rank \(r\).
Choose once and for all a parameter ideal \(Q\subset\mathfrak mJ\).
Then
\[
 \mu_R(N)\le\operatorname{length}(P/\mathfrak mJP)
 \le\operatorname{length}(P/QP)
 =r\operatorname{length}(R/Q).
\]
For the first inequality use \(\mathfrak mJP\subset\mathfrak mN\)
and \(N\subset P\); for the last equality use the multiplicity
formula for a maximal Cohen--Macaulay module of rank \(r\).

Frobenius is injective on \(\bar H=H/H_{\mathrm{nil}}\). Every
Frobenius-fixed element \(z\) of \(\bar H\) belongs to its socle:
for \(a\in\mathfrak m\), a sufficiently large iterate satisfies
\(F^e(az)=a^{p^e}z=0\), whence \(az=0\). Fixed elements independent
over \(\mathbb F_p\) are independent over \(k\). Indeed, normalize
a shortest \(k\)-linear relation to make its first coefficient one,
apply Frobenius, and subtract; minimality forces every coefficient
to lie in \(\mathbb F_p\). Matlis duality now gives
\[
 \dim_{\mathbb F_p}H^{F=1}
 \le\dim_k\operatorname{Soc}(\bar H)=\mu_R(N)
 \le r\operatorname{length}(R/Q).
\]
The passage from \(H^{F=1}\) to \(\bar H^{F=1}\) is injective,
since a fixed nilpotent element is zero.

The Artin--Schreier sequence for the unit bundle identifies
\(H^1(W,M)\) with the fixed subspace of \(H^1(W,\mathcal E)=H\).
Here the necessary surjectivity on global sections can be checked
even though \(E\) need not be free. Choose generators and a matrix
\(C\) lifting the Frobenius images of those generators. The additive
polynomial map \(x\mapsto Cx^{[p]}-x\) has Jacobian \(-I\).
Over \(k\) its image is an open subgroup of the connected additive
group, hence all of it; Hensel's lemma lifts each solution to \(R\).
Thus \(F-1:E\to E\) is surjective. This proves the bound, with
\(c_R=\operatorname{length}(R/Q)\).
For \(\mathbb F_{p^f}\)-coefficients, restriction of scalars multiplies
both rank and cohomological dimension by \(f\).

Finally let \(R\) be only excellent and strictly henselian.
Completion induces a surjection on the fundamental groups of the
punctures. To see this, extend a connected finite étale cover to
the finite normalization of \(R\). It is a local normal domain,
because \(R\) is henselian, and its completion is a normal local
domain by excellence. The pulled-back cover remains connected.
Inflation in degree one is injective for every finite module, so
the completed bound descends to \(R\).
\end{proof}

\begin{corollary}[Killing bounded constant central classes]\label{c4agbasic27:571}
In the situation of Proposition~\ref{c4agbasic27:567}, for every
positive integer \(B\) there is one open normal subgroup
\(G_B\subset G\) such that restriction
\[
 H^2(G,\mathbb Z/d)\longrightarrow H^2(G_B,\mathbb Z/d)
\]
is zero for every \(d\le B\) invertible in \(R\), with trivial action.
The subgroup is independent of representation rank and coefficient
extension degree; its dependence on \(B\) is allowed.
\end{corollary}
\begin{proof}
There are only finitely many relevant classes, by
Proposition~\ref{c4agbasic27:567}. A normalized continuous cocycle
\(G\times G\to\mathbb Z/d\) factors through a finite quotient:
compactness supplies a common open normal subgroup on whose cosets
in both coordinates the cocycle is constant. Its restriction to the
kernel of that quotient is zero, since its value at \((1,1)\) is zero.
Intersect these finitely many kernels. This is the finite-quotient
continuity argument of \cite[II, Proposition 4.2]{C4MilneCFT}.
\end{proof}

\begin{proposition}[Finiteness on a strictly local open]\label{c4agbasic27:572}
Let \(R\) be a strictly henselian quasi-excellent Noetherian local
ring, let \(j:U\hookrightarrow\operatorname{Spec}R\) be an open
immersion, and let \(d\) be invertible in \(R\). For every
constructible sheaf \(\mathcal F\) of \(\mathbb Z/d\)-modules,
all \(H^q(U,\mathcal F)\) are finite. If \(U\) is nonempty and
connected, \(H^2(\pi_1U,\mathbb Z/d)\) is finite. For each fixed
\(B\), one open normal subgroup kills all these constant central
classes for \(d\le B\) invertible in \(R\).
There is no dimension restriction and no assertion of an exponent
uniform in \(d\).
\end{proposition}
\begin{proof}
The open immersion is of finite type because the base is Noetherian.
Gabber's constructibility theorem, as proved in Orgogozo's exposition
\cite[Expos\'e XIII, Theorem 1.1.1(i), pp.~261--263]{C4B27OrgogozoFinitude},
says that every \(R^qj_*\mathcal F\) is constructible.
On the small étale site of a strictly henselian local scheme, the
global-section functor is the closed geometric-stalk functor and is
exact. Indeed an étale neighborhood of that point has a section
over the base; this proves both the stalk identification and lifting
of a section across an epimorphism. Leray therefore identifies
\(H^q(U,\mathcal F)\) with the finite closed stalk of
\(R^qj_*\mathcal F\). The degree-two comparison injection is the same
finite-cover argument as in Proposition~\ref{c4agbasic27:567}.
Apply the finite-cocycle argument of Corollary~\ref{c4agbasic27:571}
to the finitely many classes for each of the finitely many \(d\).
\end{proof}

\begin{proposition}[Field-twisted lifting on an affine curve]\label{c4agbasic27:575}
Let \(X\) be a smooth connected affine curve over an algebraically
closed field of characteristic \(p>0\). If \(\mathcal M\) is a finite
locally constant sheaf of cyclic groups of order \(n\) prime to \(p\),
with geometric fiber \(M\) carrying its actual \(\pi_1(X)\)-action,
then
\[
 H^2_{\mathrm{et}}(X,\mathcal M)=0,
 \qquad H^2_{\mathrm{cont}}(\pi_1(X),M)=0.
\]
In particular, for \(q=p^f\), every continuous homomorphism
\[
 \rho:\pi_1(X)\longrightarrow
 \operatorname{PGL}_r(\mathbb F_q)\rtimes
 \operatorname{Gal}(\mathbb F_q/\mathbb F_p)
\]
with prescribed field projection \(\chi\) lifts over the same field
to \(\operatorname{GL}_r(\mathbb F_q)\rtimes
\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\), with projection \(\chi\).
No prime-to-\(p\) hypothesis is imposed on the order of either
monodromy group.
\end{proposition}
\begin{proof}
First take a sheaf of order \(\ell\ne p\). Its automorphism group
is \(\mathbb F_\ell^\times\), so a finite étale cover of degree dividing
\(\ell-1\) trivializes it. On that cover, constant degree-two
cohomology vanishes by the affine-curve calculation
\cite[Lemma 59.69.3, Tag 03RR]{Stacks}. Restriction followed by
corestriction is multiplication by a number prime to \(\ell\), so
it is injective on the original degree-two group. The result follows
for order \(\ell\), then for every cyclic \(\ell\)-group by its
canonical filtration, and finally for \(\mathcal M\) by primary
decomposition. This also follows from the curve cohomology theorem
\cite[Proposition 14.12]{C4MilneLEC}; the argument makes clear why
wild order in the coefficient monodromy is harmless.

The group-to-étale comparison is injective in degree two by the
finite-cover argument used above, now after trivializing the finite
local system. For the last assertion, pull back the extension
\[
 1\longrightarrow\mathbb F_q^\times(\chi)
 \longrightarrow\operatorname{GL}_r(\mathbb F_q)\rtimes
       \operatorname{Gal}(\mathbb F_q/\mathbb F_p)
 \longrightarrow\operatorname{PGL}_r(\mathbb F_q)\rtimes
       \operatorname{Gal}(\mathbb F_q/\mathbb F_p)
 \longrightarrow1.
\]
The scalar kernel has precisely the field action \(\chi\). Its
continuous degree-two obstruction vanishes by the first assertion,
so a continuous section exists. Composing that section with the
pullback projection gives the required lift.
\end{proof}

\begin{proposition}[Crossed scalar characters over a Laurent field]\label{c4agbasic27:576}
Let \(K=\Omega((t))\), where \(\Omega\) is algebraically closed of
characteristic \(p>0\). Let \(q=p^f\), and let
\(\chi:G_K\to\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\)
be continuous with image of order \(a\mid f\). Put
\(q_x=p^{f/a}\) and \(M_\chi=\mathbb F_q^\times(\chi)\). Then
\[
 |H^1_{\mathrm{cont}}(G_K,M_\chi)|=q_x-1\le q-1.
\]
The extension cut out by \(\chi\) may be wild. For any fixed local
projective-semilinear homomorphism with field character \(\chi\),
its same-field linear lifts, when they exist, have at most \(q_x-1\)
\(\operatorname{GL}_r(\mathbb F_q)\)-conjugacy classes. The same bound
holds when the projective homomorphism is fixed only up to projective
conjugacy.
\end{proposition}
\begin{proof}
Write \(n=q-1\), let \(K'/K\) be the actual cyclic extension cut out
by \(\chi\), and choose its generator so that its coefficient action
is \(z\mapsto z^{q_x}\). The group \(M=\mathbb Z/n\) has cyclic
cohomology computed by the alternating maps
\[
 q_x-1,\qquad T=1+q_x+\cdots+q_x^{a-1}
                 =\frac{n}{q_x-1}.
\]
The kernels and images have the same respective orders, so
\(H^1(C_a,M)=H^2(C_a,M)=0\), even if \(p\mid a\).
The inflation--restriction sequence consequently gives
\[
 H^1(G_K,M_\chi)=H^1(G_{K'},M)^{C_a}.
\]
The complete discretely valued field \(K'\) has residue field
\(\Omega\) and contains the given coefficient field. It is therefore
\(\Omega((s))\) for a uniformizer \(s\). Kummer theory identifies
\(H^1(G_{K'},M)\) with \(K'^\times/K'^{\times n}\), and valuation
identifies the latter with \(\mathbb Z/n\): all units are
\(n\)-divisible. Deck transformations preserve valuation, whereas
the coefficient generator multiplies it by \(q_x\). The invariant
group has order \(q_x-1\), as asserted.

If one lift exists, differences of lifts are continuous crossed
characters with values in \(M_\chi\). Scalar conjugation identifies
coboundaries, and further conjugacies can only reduce the number of
classes. A projective conjugacy can itself be lifted to a linear
matrix, giving the same conclusion for a projectively specified map.
The cyclic-cohomology method is the standard two-periodic resolution
\cite[I, Section 3, Proposition 3.4]{C4MilneCFT}.
\end{proof}

\begin{theorem}[Arithmetic tame comparison at invertible primes]\label{c4agbasic27:579}
Let \(K\) be a number field, let \(S\) be a finite set of finite
places, and put \(X_0=\operatorname{Spec}\mathcal O_K\setminus S\).
Let \(D\) be any finite reduced divisor on \(X_0\), put
\(U=X_0\setminus D\), and let \(\pi=\pi_1^t(U/X_0)\) classify finite
étale covers of \(U\) tamely ramified along the original points of
\(D\). Let \(\mathcal L\) be the rational primes invertible on
\(X_0\); equivalently all places above \(\ell\in\mathcal L\) belong
to \(S\). For every finite discrete \(\pi\)-module \(M\) whose order
has prime divisors in \(\mathcal L\), and every \(q\ge0\),
\[
 H^q(\pi,M)\xrightarrow{\sim}H^q_{\mathrm{et}}(U,M).
\]
In the permitted-coefficient convention, the second tame homotopy
pro-group is zero:
\(\Pi_2^{t,\mathcal L}(U/X_0)=0\).
For \(K=\mathbb Q\) and \(D\) empty, the allowed primes are exactly
\(S\). If \(\mathcal L\) is empty, the assertion has only trivial
finite coefficients.
\end{theorem}
\begin{proof}
Fix \(\ell\in\mathcal L\) and a connected finite tame cover
\(Y\to U\). It is an open arithmetic curve in the normalization
of \(X_0\) in a number field, with all places above \(\ell\) removed.
Schmidt's Proposition~2.3 says that such a curve is a
\(K(\pi,1)\) for \(\ell\); Proposition~2.1(iii) says equivalently
that every positive-degree constant \(\mathbb Z/\ell\)-class is
killed in its finite pro-\(\ell\) covering tower
\cite[Propositions 2.1 and 2.3, pp.~4--6]{C4B27Schmidt}.
This is the actual arithmetic input, in addition to the general
cohomological criterion. For \(\ell=2\) and real places the proof
uses \(G_{S\cup S_\infty}(2)\), the group appropriate to the ordinary
étale site; it imposes no total-imaginarity restriction here.

Every such further pro-\(\ell\) cover is tame at the points above
\(D\): their residue characteristics differ from \(\ell\), and an
\(\ell\)-power ramification index is prime to those characteristics.
Composing with \(Y\to U\) preserves tameness. Thus the colimit of
positive-degree constant \(\mathbb Z/\ell\)-cohomology over the full
tame covering system is zero. Trivialize \(M\) at a finite level,
filter its primary parts by cyclic groups, and use the exact
cohomology sequences and filtered colimits. The same acyclicity
holds for every permitted \(M\).
Cartan--Leray for this covering system gives the displayed comparison
in every degree. No cofinality of one pro-\(\ell\) tower among all
tame covers is required: each class is killed after its own finite
level.
Finally the cohomological characterization of the permitted-prime
étale homotopy type, or its degree-two Hurewicz test after the
universal tame cover, shows that its second pro-group has no
nontrivial finite permitted quotient. This is the asserted zero
pro-group in the stated coefficient convention.
\end{proof}

\begin{proposition}[Tame linear cocycles over a formal disc]\label{c4agbasic27:580}
Let \(O=k[[t]]\), let \(e\) be prime to \(\operatorname{char}k\),
and suppose \(k\) contains a primitive \(e\)-th root \(\zeta\).
Let \(G=C_e\) act by \(\sigma(t)=\zeta t\) and trivially on \(k\).
For every \(n\ge1\), reduction induces a bijection
\[
 H^1(G,\operatorname{GL}_n(O))
   \xrightarrow{\sim}H^1(G,\operatorname{GL}_n(k)).
\]
Both pointed sets are the unordered \(n\)-tuples of residues modulo
\(e\); for \(n=1\) this is the group \(\mathbb Z/e\).
\end{proposition}
\begin{proof}
A cocycle is a semilinear \(G\)-action on a free \(O\)-module \(L\)
of rank \(n\), and changing the basis is exactly the cocycle
equivalence. The action on \(L/tL\) is diagonalizable, since
\(X^e-1\) has distinct roots in \(k\). Choose an eigenbasis
\(\bar v_i\) with eigenvalues \(\zeta^{a_i}\), and arbitrary lifts
\(w_i\in L\). The character projectors
\[
 v_i=\frac1e\sum_{j=0}^{e-1}\zeta^{-a_i j}\sigma^j(w_i)
\]
are legitimate on the underlying \(k[[t^e]]\)-module. They satisfy
\(\sigma(v_i)=\zeta^{a_i}v_i\) and reduce to \(\bar v_i\).
Nakayama's lemma makes \((v_i)\) an \(O\)-basis. Thus the cocycle is
represented by the constant diagonal matrix with entries
\(\zeta^{a_i}\). Conversely such a matrix always defines a cocycle.
Two such cocycles are equivalent precisely when their reductions
are conjugate, hence precisely when their multisets of characters
agree. This proves both the bijection and its classification.
\end{proof}

\begin{lemma}[Twisted scalar characters on punctured covers]\label{c4agbasic27:566}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local
surface with algebraically closed coefficient and residue field
\(k\) of characteristic \(p>0\). Put
\(\Gamma=\pi_1(\operatorname{Spec}R\setminus\{\mathfrak m\})\).
Let \(H\subset\Gamma\) be open of index \(t\), let \(q=p^f\), and
let
\[
 \chi:H\longrightarrow\operatorname{Gal}(\mathbb F_q/\mathbb F_p)
\]
be continuous. Put \(d=|\operatorname{im}\chi|\),
\(q_0=p^{f/d}\), and \(n=q-1\). Let \(A_V\) be the complete normal
cover algebra corresponding to \(\ker\chi\), of degree \(td\)
over \(R\). Write \(p_g(A_V)=\dim_kH^1(Y_V,\mathcal O_{Y_V})\)
for a regular resolution, and let \(v_V\) be the number of
exceptional components on its minimal regular resolution, with
\(v_V=0\) when \(A_V\) is regular. Then
\[
 \bigl|H^1_{\mathrm{cont}}(H,\mathbb F_q^\times(\chi))\bigr|
 \le(q_0+1)^{2p_g(A_V)+v_V}\le q^{c_Rt},
\]
for a constant independent of \(H,q,\chi,d\).
The coefficient action is the prescribed field action.
No tameness is assumed, and \(p\mid d\) is allowed.
In particular this bounds the twisted scalar determinant classes
of semilinear rank-\(r\) representations with fixed field character,
independently of \(r\).
\end{lemma}
\begin{proof}
If \(n=1\), the assertion is immediate. The uniform geometric
estimates used in the proof are established first.

\paragraph{Geometric estimates for all punctured covers.}
We first prove the geometric assertion needed in both scalar estimates.
Fix a complete excellent normal local surface \(R\), with algebraically
closed coefficient and residue field \(k\) of characteristic \(p>0\).
If \(A\) is the connected normal cover algebra of a finite étale cover
of its puncture, and \([\operatorname{Frac}A:\operatorname{Frac}R]=N\),
then
\[
 p_g(A)\le C_RN,\qquad v_{\min}(A)\le C_RN.
\]
There is also a resolution whose reduced exceptional divisor has
simple normal crossings, is equivariant for every given finite group
of \(R\)-automorphisms of \(A\), and has at most \(C_R'N\) components.
The constants are fixed before the cover is chosen.

\emph{The geometric genus.}
The normal surface ring is Cohen--Macaulay. Its continuous Jacobian
ideal is primary for the closed singular point. We use its expression
as a sum of K\"ahler differents of regular coefficient-plane
normalizations, and the inclusion of each K\"ahler different in the
Noether different
\cite[Section 3, formula (3.1), Lemma 3.1 and Example 3.3]{C4B27IyengarTakahashi}.
Choose finitely many generically separable normalizations
\(S_i=k[[x_i,y_i]]\subset R\) such that, writing their Noether
differents as \(\mathfrak N_i\), one has
\(J\subset\sum_i\mathfrak N_i\) for a fixed
\(\mathfrak m_R\)-primary ideal \(J\). Terms with zero different do
not contribute. Both \(R\) and \(A\) are finite free over each \(S_i\):
they are finite Cohen--Macaulay modules over the regular plane.

The trace pairing gives
\[
 \operatorname{Hom}_R(A,R)=A,\qquad
 \omega_A=\operatorname{Hom}_R(A,\omega_R).
\]
For the first equality, the trace pairing is an isomorphism at every
height-one prime because the cover is étale there, and both modules
are reflexive; the equality therefore extends across the closed
point. In particular it involves no division by \(N\).
Write \(\beta_i\in\omega_R=\operatorname{Hom}_{S_i}(R,S_i)\) for the
trace section. The Noether different is the image of
\(\varphi\mapsto\varphi(\beta_i)\), with
\(\varphi\in\operatorname{Hom}_R(\omega_R,R)\)
\cite[Lemma 49.6.7, Tag 0BVT]{Stacks}.
The rank-one identity
\[
 \varphi(\beta_i)\alpha=\varphi(\alpha)\beta_i
 \qquad(\alpha\in\omega_R)
\]
holds generically and hence in the torsion-free canonical module.
Trace transitivity and the preceding identification show that
\(\mathfrak N_i\omega_A\subset A\beta_i\).

Let \(\pi:Z\to\operatorname{Spec}A\) be a projective regular
resolution. The composite \(Z\to\operatorname{Spec}S_i\) is a local
complete intersection of virtual relative dimension zero: embed
\(Z\) in projective space over \(S_i\); a closed immersion of a
regular scheme into a regular scheme is regular. The relative
fundamental class
\cite[Lemma 48.29.2, Tag 0E9Z]{Stacks}
is a section of the relative dualizing line whose generic value
is the trace section. The trace identification is
\cite[Lemma 49.15.2, Tag 0BVI]{Stacks}.
It follows that
\[
 J\omega_A\subset\pi_*\omega_Z\subset\omega_A.
\]
The two-dimensional canonical vanishing theorem gives
\(R^1\pi_*\omega_Z=0\)
\cite[Situation 54.7.1 and Proposition 54.7.8, Tags 0AX8 and 0AXD]{Stacks}.
Duality identifies the finite-length quotient
\(\omega_A/\pi_*\omega_Z\) with the Matlis dual of
\(H^1(Z,\mathcal O_Z)\). Choose a parameter ideal \(Q\subset J\) of
\(R\). Since \(\omega_A\) is a maximal Cohen--Macaulay \(R\)-module
of rank \(N\), multiplicity for the parameter ideal gives
\[
 p_g(A)\le \operatorname{length}_R(\omega_A/Q\omega_A)
       =N\operatorname{length}_R(R/Q).
\]

\emph{A fixed algebraic model.}
Here is why estimates obtained on an algebraic surface apply to
every cover of this same complete ring. Write
\(R=k[[x_1,\ldots,x_e]]/I\). The formal Jacobian criterion over the
perfect field \(k\) identifies the nonvanishing locus of its
codimension-size minors with the regular locus. In this setting
the criterion can be checked directly: the \(p\)-monomials in the
\(x_i\) form a basis over the subring of \(p\)-th powers, so the
module of differentials is finite, with basis \(dx_i\). At a prime
\(\mathfrak q\) of the power-series ring, its residue field has
\(p\)-rank \(e-\operatorname{ht}\mathfrak q\). This follows by
localizing the free Frobenius module and comparing its rank with
the length modulo the \(p\)-th powers of a regular system of
parameters. The cotangent exact sequence consequently identifies
\(\mathfrak q/\mathfrak q^2\) with the kernel of the map to residue
field differentials. If the quotient is regular, generators of
its defining ideal have the required independent differentials.
Normality of the surface makes every nonclosed localization regular.

Put \(P=k[[x_1,\ldots,x_e]]\). The same conormal calculation
splits the presentation outside the closed point. Consequently
the finite cotangent-cohomology module
\[
 T^1(R/k)=\operatorname{coker}\bigl(
 \operatorname{Der}_k(P,P)\longrightarrow\operatorname{Hom}_P(I,R)
 \bigr)
\]
is supported there and has finite \(k\)-dimension.
The isolated-singularity algebraization theorem, in the precise
finite-\(T^1\) form of Mohring--van Straten
\cite[Theorem 1.3 and its proof, pp.~1320--1321]{C4B27MohringVanStraten},
therefore gives a fixed algebraic surface germ \((S,s)\) over \(k\)
with \(\widehat{\mathcal O}_{S,s}\simeq R\). The allowed formal
change of coordinates does not change this ring or its covers.
This is the algebraization method of Artin
\cite[Theorem 3.8, pp.~32--33]{C4B27ArtinApprox}.
Shrink \(S\) so that it is normal and smooth away from \(s\).
Let \(H=\mathcal O_{S,s}^{\,h}\), with maximal ideal \(\mathfrak n\);
its completion is \(R\). Artin's finite-algebra theorem
\cite[Theorem 3.11 and Lemmas 3.12 and 3.17, pp.~34--38]{C4B27ArtinApprox}
states that completion gives an equivalence between finite
\(H\)-algebras étale outside \(V(\mathfrak n)\) and finite
\(R\)-algebras étale outside the closed point.
It applies to the actual normal cover algebra \(A\), which is finite
because \(R\) is excellent. Thus \(A\) descends to a finite
\(H\)-algebra. Its normality, locality, degree and punctured étaleness
descend by faithful flatness. The finite presentation descends further
to an étale neighborhood of the fixed germ \((S,s)\).

Fix one projective regular resolution \(Y\to S\), an isomorphism
off \(s\), and its exceptional curve. Étale neighborhoods with the
same residue field preserve that curve, its intersection numbers,
and the canonical degrees. Completion is regular; base change of
the proper resolution preserves regularity, the exceptional
intersection data and its first coherent cohomology. Accordingly
the constants constructed below from this fixed resolution work
for every complete cover. The accuracy or étale neighborhood used
to descend a cover may depend on that cover; the resolution and its
numerical constants do not. If the base is regular, purity gives
no nontrivial connected punctured cover and the bounds are immediate.

\emph{The different and the exceptional core.}
Assume the fixed exceptional curve is nonempty. Its intersection
matrix is negative definite. Choose a positive integral cycle
\(D=\sum_i a_iE_i\) with \(c_i=-D\cdot E_i>0\). Such a cycle is
obtained by solving
\((-(E_i\cdot E_j))a=\mathbf1\) and clearing denominators:
positive definiteness and the nonpositive off-diagonal entries
force every coordinate of the solution to be positive.
Set
\[
 a=\sum_i a_i,\qquad b=K_Y\cdot D+a,\qquad c=3b+a.
\]
Normalize \(Y\) in a degree-\(N\) cover, resolve, and contract every
smooth rational \((-1)\)-curve mapped to a point of \(Y\)
\cite[Theorem 54.14.5 and Lemma 54.16.8, Tags 0BGP and 0C2M]{Stacks}.
The map descends after each contraction: its graph over the
contracted normal surface is proper and quasi-finite, hence finite
birational and an isomorphism. Denote the resulting map by
\(f:Z\to Y\). Write
\[
 C=f^*D=\sum_Fm_FF,\qquad
 K_Z-f^*K_Y=\sum_F\delta_FF.
\]
All \(m_F\) are positive. The second divisor is effective, since it
is the divisor of the nonzero determinant of the differential.
It is supported on the exceptional fiber. If \(F\) dominates
\(E_i\), then \(m_F=a_i e_F\), and \(\delta_F\) is the full different
exponent, including inseparable residual extensions
\cite[Lemma 49.12.6, Tag 0BWJ]{Stacks}.
That lemma is applied near the generic point where \(f\) is
quasi-finite. The full residue degrees satisfy
\(\sum_{F\mid E_i}e_F f_F=N\).
Adjunction gives \(K_Z\cdot F\ge-1\) on dominating components;
on a component \(Q\) mapped to a point it gives \(K_Z\cdot Q\ge0\),
since the only negative possibility was a contracted \((-1)\)-curve.
Projection now gives
\[
 -Na\le K_Z\cdot C
       =NK_Y\cdot D-\sum_i c_i\sum_{F\mid E_i}\delta_F f_F.
\]
In a Galois cover all \(e_F,\delta_F\) above a fixed \(E_i\)
coincide. Consequently
\(\sum_i c_i\delta_i/e_i\le b\).
For any cover, passage to its Galois closure and transitivity of
the different give the same individual bound
\(\delta_F/e_F\le b/c_i\). Put
\(\lambda=\max_i b/(a_ic_i)\).
At a point-mapped component \(Q\), with \(s_Q=-Q^2\), the equations
\[
 \sum_{F\ne Q}(F\cdot Q)m_F=s_Qm_Q,\qquad
 \sum_{F\ne Q}(F\cdot Q)\delta_F\ge s_Q\delta_Q
\]
give a maximum principle for \(\delta_F/m_F\). Every connected
exceptional block meets a dominating component; otherwise the
positive cycle \(C\) would be orthogonal to that negative-definite
block. A maximum exceeding \(\lambda\) would therefore propagate
from a point-mapped vertex to a dominating one, a contradiction.
Thus \(0\le\delta_F\le\lambda m_F\) on every component.

Call the dominating components and the point-mapped components of
positive canonical degree the core. The nonnegative sum
\[
 \sum_{\mathrm{dominating}\ F}m_F(K_Z\cdot F+1)
 +\sum_{\mathrm{point\text{-}mapped}\ Q}m_QK_Z\cdot Q\le Nb
\]
implies
\[
 \#\{\text{core components}\}\le N(b+a),\qquad
 \sum_{\mathrm{core}\ F}m_F(-F^2)\le Nc.
\]
Indeed adjunction bounds \(-F^2\) by \(K_Z\cdot F+2\) on
dominating components and by \(3K_Z\cdot F\) on the other core
components. Each noncore component is a smooth rational
\((-2)\)-curve. Mark such a component if it meets the core.
Since \(C\) is anti-nef, its intersection equations imply
\[
 \sum_{\text{marked }Q}m_Q
 \le\sum_{\substack{F\text{ core}\\Q\text{ noncore}}}(F\cdot Q)m_Q
 \le\sum_{\text{core }F}m_F(-F^2)\le Nc.
\]
Every noncore block has a mark: its intersection matrix is
invertible and a block without an attachment would force all its
weights to vanish.

\emph{Compressing the rational chains.}
For a noncore block its negative intersection matrix is \(2I-P\),
where \(P\) is symmetric, nonnegative and integral, with spectral
radius less than two. Multiple edges, cycles and four-arm stars
are excluded by their principal submatrices. Two trivalent
vertices are also excluded: give their joining path weight two
and its four adjacent leaves weight one to obtain eigenvalue two.
Thus each block is a path or has one trivalent vertex. If the
three arm lengths there are \(u\le v\le w\), eliminating the path
matrices yields
\[
 (u+1)^{-1}+(v+1)^{-1}+(w+1)^{-1}>1.
\]
The possibilities are \((1,1,h)\), or \((1,2,h)\) with
\(h=2,3,4\).

Let \(P_0\) consist of all marked and all trivalent vertices.
There are at most \(2Nc\) such vertices. We also need a weighted
bound. At an unmarked trivalent vertex of weight \(z\), stop each
arm at its first mark or at a virtual zero vertex just beyond an
unmarked leaf. If these stops have distances \(L_i\) and weights
\(w_i\), the harmonic equations for \(C\) give
\[
 z\left(\sum_iL_i^{-1}-1\right)=\sum_iw_i/L_i.
\]
For arms \((1,1,h)\), either this gives \(z=w_3\) or the
coefficient on the left is at least \(1/2\). For the remaining
possibilities that coefficient is at least \(1/30\).
First marks on different arms are distinct. Hence
\[
 \sum_{Q\in P_0}m_Q\le31Nc.
\]
Between vertices of \(P_0\), or between such a vertex and a
virtual zero endpoint, the weights form an integral arithmetic
progression. A nonconstant segment has length at most the sum
of its endpoint weights. Each endpoint occurs at most three
times, so all these lengths sum to at most \(93Nc\).
There are at most \(3Nc\) constant segments, and suppressing their
internal vertices leaves at most \(95Nc\) actual noncore vertices.

\emph{The cost of a long constant segment.}
Suppose a constant segment has \(h-1\) internal vertices and
common weight \(m\). Contract just that chain. Every positive
cycle \(T\) on it satisfies \(K_Z\cdot T=0\), and \(T^2\) is an
even negative integer; hence \(p_a(T)\le0\).
Artin's contraction criterion
\cite[Theorem 2.3]{C4B27ArtinContraction}
applies after a smooth projective compactification around the
chain. The contraction is a normal scheme contraction. The map
to \(Y\) descends by the graph argument above, because the chain
maps to one point. The contracted point is a rational double
point of type \(A_{h-1}\), whose complete local equation in every
characteristic is
\[
 B=k[[u,v,w]]/(uv-w^h)
\]
\cite[Proposition 0.4.8 and Theorem 0.4.13]{C4B27CDL}.
These contraction and classification theorems are the named
geometric inputs to this step.

Its resolution charts are
\[
 u=x^{i+1}y^i,\qquad v=x^{h-i-1}y^{h-i},\qquad w=xy
 \quad(0\le i<h).
\]
They follow inductively by blowing up \((u,w)\); adjacent charts
glue by \(x_{i+1}=y_i^{-1}\), \(y_{i+1}=x_i y_i^2\).
The exceptional valuations satisfy
\(v_j(u)=j,\ v_j(v)=h-j,\ v_j(w)=1\).
The dualizing generator \(\eta=du\wedge dw/u\) pulls back to
\(dx\wedge dy\), and the image of continuous two-forms is
\[
 (u,v,hw^{h-1})\eta.
\]
The pullback of a local regular base two-form is \(g\eta\) with
nonzero \(g\) in this ideal, since the descended map is generically
separable. On the middle component,
\[
 \delta_j=v_j(g)\ge\lfloor h/2\rfloor,\qquad
 h-1\le2\delta_j\le2\lambda m.
\]
If \(p\mid h\), the third generator vanishes and the same lower
bound follows from the first two. No identification of the
retained endpoint curves with coordinate branches is needed.
Since each retained endpoint in \(P_0\) touches at most three segments,
the sum of the common weights of constant segments is at most
\(93Nc/2\). Restoring their internal vertices adds at most
\(93\lambda Nc\). We obtain
\[
 v(Z)\le N(b+a)+(95+93\lambda)Nc.
\]
Further contractions to the minimal regular resolution decrease
the component count and preserve the geometric genus.

\emph{An equivariant normal-crossings refinement.}
The minimal regular resolution is unique. Indeed, resolve the
graph of two minimal resolutions and factor the two projections
into point blowups
\cite[Lemma 54.17.1, Tag 0C5R]{Stacks}.
On a common resolution minimal for the total number of blowups,
a last exceptional \((-1)\)-curve cannot be contracted by both
projections. Its image under the other has square at least
\(-1\); negative definiteness forces square \(-1\), and the
blowdown formula shows that no center met it. It is a smooth
rational \((-1)\)-curve on a minimal resolution, a contradiction.
Thus every automorphism lifts uniquely, and the lifts satisfy
the group identities without an assumption on the group order.

For completeness we give a bound for making the reduced
exceptional curve \(B\) simple normal crossings. Put
\(G=h^1(B,\mathcal O_B)\), let \(v\) be its number of irreducible
components, let \(c_0=h^0(B,\mathcal O_B)\), and let \(\delta\) be
the length of its normalization quotient. A point blowup with
exceptional curve \(F\) has
\[
 \pi_*\mathcal O(aF)=\mathcal O,\qquad
 \operatorname{length}R^1\pi_*\mathcal O(aF)=a(a-1)/2
 \quad(a\ge0),
\]
with no higher images
\cite[Lemmas 54.3.1, 54.3.2 and 54.3.4, Tags 0AGQ, 0AGR and 0AGS]{Stacks}.
If the current reduced boundary has multiplicity \(m\) at the
center, its reduced total transform is
\(B'=\pi^*B-(m-1)F\). The ideal sequence gives
\[
 h^1(B',\mathcal O_{B'})
 =h^1(B,\mathcal O_B)-(m-1)(m-2)/2.
\]
The number of connected components is unchanged. Centers with
\(m\ge3\) therefore number at most \(G\), and the sum of their
multiplicities is at most \(3G\).

At a multiplicity-two center the strict transform meets \(F\)
in a scheme of length two. Distinct tangent directions produce
two simple crossings. Otherwise there is at most one unresolved
child. If its strict transform still has multiplicity at least
two, the reduced total boundary there has multiplicity at least
three. The remaining case consists of two smooth branches tangent
with intersection multiplicity two. One further blowup gives a
point of total multiplicity at least three. Thus a succession
of multiplicity-two centers has length at most two.
The forest of infinitely near centers has at most \(\delta\)
initial roots; below a multiplicity-\(m\) center it has at most
\(m\) children. Deleting the high-multiplicity vertices leaves
at most \(\delta+3G\) paths of length at most two. Every finite
prefix consequently has at most
\[
 2\delta+7G\le9G+2v-2c_0
\]
centers, using
\(\delta=G-\sum_i g(\widetilde B_i)+v-c_0\).
This bound also proves termination. Blow up at each step the
entire finite invariant set of non-simple-crossing points.
Its centers are disjoint, so it has the same bound, with no
factor from the group order. Since \(G\le p_g(A)\), the bound
already proved is linear in \(N\). If \(A\) is regular, first
blow up its closed point; this single invariant center supplies
the required exceptional curve. This completes the geometric
estimates.

\paragraph{The scalar calculation.}
Put \(K=\ker\chi\) and \(M=\mathbb F_q^\times\).
Choose a generator of \(H/K=C_d\) acting on \(M\) by the power
\(q_0\). Its norm is the power
\((q_0^d-1)/(q_0-1)\), and its kernel equals the image of the
power \(q_0-1\). Thus \(H^1(C_d,M)=0\), by the cyclic resolution
\cite[Chapter I, Section 3, Proposition 3.4]{C4MilneCFT}.
Identify \(M\) with \(\mu_n(k)\). Inflation--restriction and
the torsor interpretation of degree-one cohomology give
\[
 H^1(H,M(\chi))
 \lhook\joinrel\longrightarrow
 \ker\bigl(q_0-\tau^*:H^1(U_V,\mu_n)\to H^1(U_V,\mu_n)\bigr).
\]
Here the deck-pullback convention is chosen to give the displayed
formula. The deck automorphism is \(k\)-linear, hence fixes
\(\mu_n(k)\); the scalar \(q_0\) comes from the coefficient action.

If \(A_V\) is regular, codimension-two purity gives
\(H^1(U_V,\mu_n)=0\). Otherwise use its minimal regular resolution
and let \(E\) be its connected reduced exceptional curve.
Uniqueness, proved above, lifts the cyclic action to this resolution.
Remove the finite invariant set of singular and intersection
points of \(E\). Codimension-two purity leaves \(H^1\) on the
regular surface unchanged. Divisor purity on the remaining
disjoint smooth components, and proper strict-local base change,
then give an equivariant exact sequence
\[
 0\longrightarrow H^1(E,\mu_n)
 \longrightarrow H^1(U_V,\mu_n)
 \longrightarrow J_n\longrightarrow0,\qquad
 J_n\subset(\mathbb Z/n)^{v_V}.
\]
The action on the ambient last group is the permutation of the
components. We use absolute purity and the localization triangle
\cite[Theorem 3.1.1 and Corollary 3.1.3, pp.~323--324]{C4B26Riou},
and proper base change
\cite[Theorem 59.91.11, Tag 095T]{Stacks}.

Let \(E^\nu\to E\) be normalization. Its components have genera
\(g_i\). Let \(G_E\) be the bipartite graph whose vertices are
components and singular points, with an edge for every branch.
The exact normalization sequence for \(\mu_n\), whose quotient
at a point with \(b\) branches is \((\mathbb Z/n)^b\) modulo the
diagonal, gives
\[
 0\longrightarrow H^1(G_E,\mathbb Z)\otimes\mathbb Z/n
 \longrightarrow H^1(E,\mu_n)
 \longrightarrow\prod_i\operatorname{Jac}(E_i^\nu)[n](k)
 \longrightarrow0.
\]
The graph incidence lattice is free. The component identification
is Kummer theory
\cite[Lemma 59.69.1, Tag 03RQ]{Stacks}.
Writing \(b_1=b_1(G_E)\), the structure-sheaf normalization
sequence gives
\[
 2\sum_i g_i+b_1\le2h^1(E,\mathcal O_E)\le2p_g(A_V).
\]
Indeed the normalization defect at a point is at least its branch
number minus one. The second inequality follows from
\(H^1(Y_V,\mathcal O_{Y_V})\twoheadrightarrow H^1(E,\mathcal O_E)\),
since coherent cohomology in degree two vanishes for this proper
surface modification over an affine base with fibers of dimension
at most one.

If \(T\) is a finite-order automorphism of an integral lattice
of rank \(b\), Smith normal form yields
\[
 |\ker(q_0-T:L/nL\to L/nL)|
 \le|\det(q_0-T)|\le(q_0+1)^b.
\]
Its complex eigenvalues are roots of unity. This applies to the
graph lattice and the exceptional permutation lattice; inclusion
gives the same bound on \(J_n\). For an abelian variety \(J\) of
dimension \(g\) with \(T^d=1\), the endomorphism \([q_0]-T\) is an
isogeny: multiplying it by
\([q_0]^{d-1}+[q_0]^{d-2}T+\cdots+T^{d-1}\) gives \([n]\).
The degree polynomial and its Tate-module interpretation give
\[
 |\ker([q_0]-T:J[n](k)\to J[n](k))|
 \le\deg([q_0]-T)
 =\left|\det(q_0-T\mid V_\ell J)\right|
 \le(q_0+1)^{2g}
\]
\cite[Theorem 10.9, Proposition 10.20 and Lemmas 10.21--10.22,
pp.~46--52]{C4B27MilneAV}.
The interpolation argument used for the degree polynomial has the
uniform degree bound \(2g\) supplied by Proposition 10.13.
The eigenvalue calculation takes place over characteristic zero;
it requires no semisimplicity in a characteristic dividing \(d\).
For any finite equivariant exact sequence, the kernel on the middle
term has order at most the product of the kernels on the outside
terms. Applying this to the two filtrations proves the first bound.
The geometric estimates give \(2p_g(A_V)+v_V\le C_Rtd\);
now \(q_0+1\le q_0^2\) and \(q_0^d=q\) give the final bound after
enlarging \(c_R\). Finally a semilinear determinant is a crossed
homomorphism into \(M(\chi)\), and change of basis changes it by
a coboundary. This proves the determinant assertion.
\end{proof}

\begin{proposition}[Curvewise conductors and linear first cohomology]\label{c4agbasic27:568}
Let \(S\) be a normal proper surface over an algebraically closed
field of characteristic \(p>0\), and let \(T\subsetneq S\) be closed.
Choose a geometric base point in \(S\setminus T\), and let
\(Q=Q(S,T)\) be its fundamental-group quotient imposing tameness
only at the original codimension-one components of \(T\).
There are a smooth projective surface \(\widetilde S\), an SNC
divisor \(B\), and a fixed effective integral divisor \(R_B\)
supported on \(B\), with the following properties.
\begin{enumerate}
\item For \(V=\widetilde S\setminus B\), pullback gives a surjection
\(\pi_1(V)\to Q\). Every finite-free local system over a finite
local coefficient ring of residue characteristic different from
\(p\), whose monodromy factors through \(Q\), has logarithmic
conductors bounded curvewise by \(R_B\). For a morphism
\(g:C\to\widetilde S\) from a smooth curve not contained in \(B\),
its largest logarithmic slope at \(x\in C\) is at most
\(\operatorname{mult}_x(g^*R_B)\).
\item There is a constant \(c_{S,T}\), independent of the finite
field \(\Lambda\) of characteristic different from \(p\) and of
the rank, such that
\[
 \dim_\Lambda H^1(Q,M)\le c_{S,T}\dim_\Lambda M
\]
for every finite-dimensional continuous \(\Lambda[Q]\)-module.
For an open subgroup \(H\subset Q\), the bound is
\(c_{S,T}[Q:H]\dim_\Lambda M\).
\item These bounds and the stated wild Lefschetz theorem do not
by themselves supply one finitely generated group surjecting to
\(Q\): its finite-coefficient choices depend on both rank and
the finite coefficient group.
\end{enumerate}
No additional exceptional-divisor tameness is imposed.
\end{proposition}
\begin{proof}
We first give the exceptional-conductor argument, including the
bound for covers that are wild above the original singularities.
All constants in this argument are chosen before the cover.

\emph{The normalized different.}
Fix an algebraic normal surface germ \((S_0,s)\), a projective
regular resolution \(Y\to S_0\) that is an isomorphism off \(s\),
and its exceptional curves \(E_i\). Choose a positive exceptional
cycle \(A=\sum_i a_iE_i\) with
\(c_i=-A\cdot E_i>0\). Negative definiteness of the intersection
matrix gives such a cycle as in Lemma~\ref{c4agbasic27:566}.
Let \(D\) be the strict transform of the reduced original
divisorial boundary, and set
\[
 C_A=(K_Y+D)\cdot A+\sum_i a_i.
\]
Normalize \(Y\) in a connected finite Galois cover of degree \(N\)
that is étale off the prescribed boundary and tame at its original
divisors. Resolve and contract the smooth rational \((-1)\)-curves
mapped to points of \(Y\). The map descends after each contraction
by its proper quasi-finite graph over the contracted normal surface.
Write \(f:Z\to Y\) for the resulting map and \(C=f^*A\).

The relative canonical divisor is effective, since its local
section is the nonzero determinant of the differential of a
generically separable map between regular surfaces. On a component
above \(E_i\), its coefficient is the different exponent
\(\delta_F\); this uses the full residue degree \(f_F\), including
its inseparable part
\cite[Lemma 49.12.6, Tag 0BWJ]{Stacks}.
Point-mapped components have zero intersection with \(C\).
By adjunction their canonical degrees are nonnegative after the
allowed contractions. On a component dominating an \(E_i\), the
canonical degree is at least \(-1\). Consequently
\[
 K_Z\cdot C\ge-\sum_i a_i\sum_{F\mapsto E_i}e_F
             \ge-N\sum_i a_i.
\]
At a strict transform of an original tame boundary component,
the different coefficient is \(e_F-1\) and the residual extension
is separable. The coefficient of the horizontal different pushed
down to that divisor is
\[
 \sum_F(e_F-1)f_F=N-\sum_F f_F\le N.
\]
There are no other horizontal ramification components. Their
intersection with \(C\) is therefore at most \(ND\cdot A\).
Intersecting the relative canonical formula with \(C\) gives
\[
 \sum_i c_i\sum_{F\mapsto E_i}\delta_Ff_F\le NC_A.
\]
Galois conjugacy makes \(\delta_F/e_F\) constant above each
\(E_i\), and \(\sum_F e_Ff_F=N\). Hence
\[
 \sum_i c_i\frac{\delta_i}{e_i}\le C_A,
 \qquad \frac{\delta_i}{e_i}\le\frac{C_A}{c_i}.
\]
This estimate retains possible inseparability of the residue
extensions. An arbitrary finite quotient is treated through its
Galois cover, which remains tame at the original divisors.

\emph{From the different to ramification groups.}
Let \(A_0\) be a complete DVR with uniformizer \(\pi\), and let
\(B_0\) be its integral closure in a finite separable extension
of its fraction field. Put \(v(\pi)=1\). We claim that
\[
 \pi^M\Omega_{B_0/A_0}=0
 \quad\Longrightarrow\quad c(B_0/A_0)\le2M,
\]
where \(c\) is the nonlogarithmic Abbes--Saito conductor.
Their complete-intersection presentation gives
\(B_0=A_0[X_1,\ldots,X_r]/(f_1,\ldots,f_r)\)
\cite[Lemma 7.1, p.~19 of the author version]{C4B27AbbesSaito}.
If \(J=(\partial f_i/\partial X_j)\), annihilation of the
differential module gives an integral matrix \(H\) over \(B_0\)
with \(JH=\pi^MI\). One first obtains a scaled left inverse
from the presentation; over the fraction field it is also a
scaled right inverse. Polynomial lifts satisfy
\[
 JH-\pi^MI=\sum_i f_iH_i.
\]

Fix a rational \(a>2M\), and work in a complete algebraically
closed valued field containing the fraction field. On the tube
\(X^a=\{x:v(x_j)\ge0,\ v(f_i(x))\ge a\}\), the displayed
identity shows that every entry of \(J(x)^{-1}\) has valuation at
least \(-M\). Newton iteration
\(x_{n+1}=x_n-J(x_n)^{-1}f(x_n)\) stays in the tube. If
\(v(f(x_n))\ge a_n\), integral Taylor expansion gives
\[
 v(f(x_{n+1}))\ge2(a_n-M),\qquad
 a_n=2M+2^n(a-2M)\longrightarrow\infty.
\]
It converges to a zero \(\alpha\) with
\(v(x-\alpha)\ge a-M>M\). Distinct zeros have distance valuation
at most \(M\): otherwise Taylor expansion at one zero, followed
by its inverse Jacobian, would give
\(v(\alpha-\beta)\ge2v(\alpha-\beta)-M>v(\alpha-\beta)\).

After a finite splitting extension also containing the required
rational valuation parameters, the intersections of the tube
with the polydiscs \(v(x_j-\alpha_j)\ge a-M\) give a finite
disjoint admissible partition. They cover all geometric points,
and no piece contains two zeros. Every geometric component of
the tube contains a zero, by Abbes--Saito's component theorem.
Thus embeddings and geometric components correspond bijectively.
Their tube definition of ramification proves the claim for every
\(a>2M\)
\cite[Sections 3.1 and 6, Proposition 6.2(i), Definition 6.3
and Proposition 6.4, pp.~5--6 and 15--16]{C4B27AbbesSaito}.

For the finite flat complete intersection \(B_0/A_0\), its
different is the zeroth Fitting ideal of its differential module
and annihilates that module
\cite[Section 49.7 and Lemma 49.12.3, Tags 0BVV and 0BWG]{Stacks}.
If \(e\) and \(\delta\) are its ramification index and different
exponent, take \(M=\lceil\delta/e\rceil\). Therefore
\[
 c(B_0/A_0)\le2\lceil\delta/e\rceil.
\]
The logarithmic groups satisfy \(G^a_{\log}\subseteq G^a\)
\cite[Proposition 3.15(1), p.~8]{C4B27AbbesSaito}, so the same
upper bound controls their breaks. In particular the fixed number
\(2\lceil C_A/c_i\rceil\) controls every finite quotient and
every representation at \(E_i\), independently of rank.

\emph{The global pair and the curvewise bound.}
Choose a smooth projective resolution of the pointed component
of \(S\), followed by blowups so that the strict transforms of
the original divisorial boundary, the exceptional curves and the
inverse images of the remaining boundary points have SNC support
\(B\). Remove every exceptional curve, including those above
retained singularities. The resulting \(V\) is a dense smooth
open of \(S\setminus T\). A connected finite étale cover of a
connected normal scheme is integral and remains connected on a
nonempty open. Hence \(\pi_1(V)\to\pi_1(S\setminus T)\to Q\)
is surjective. Other connected components can be treated separately.

At a strict transform of the original boundary the logarithmic
break is zero. At an exceptional component above that boundary,
apply the preceding fixed-germ estimate. At a component above
a retained point, the local system extends over the proper inverse
image, so its break there is zero. There are finitely many relevant
germs and components. Choose integral numbers dominating these
fixed generic bounds, and let \(R_B\) be their divisor on
\(\widetilde S\).

A sufficiently high logarithmic ramification group acts trivially
on every finite monodromy quotient under consideration. It
therefore acts trivially on each such representation, without a
rank factor. Hu--Teyssier's smooth-SNC pullback theorem and
coherent-sheaf formulation now give
\[
 \operatorname{lc}_x(g^*\mathcal L)
 \le\operatorname{mult}_x(g^*R_B)
\]
\cite[Theorem 3.5, Remark 3.9, Definition 5.1 and
Proposition 5.8(3)]{C4B27HuTeyssierRam}.
Their finite-local-ring clause applies to finite free stalks:
slope projectors have direct-summand images, and reduction to
the residue field detects a nonzero such summand.
A constant curve outside \(B\) has slope zero; a curve lying
inside \(B\) has zero pullback of the extension by zero in the
coherent-bound convention. This proves the asserted curvewise
bound. It is a bound for the largest slope; the corresponding
Swan estimate is \(\operatorname{Sw}_x\le
\operatorname{rank}(\mathcal L)\operatorname{mult}_x(g^*R_B)\).

\emph{Cohomology and quantifiers.}
Hu--Teyssier's Betti theorem for this fixed smooth proper pair
gives a polynomial in the now fixed conductor parameter, times
the rank, uniformly over all finite coefficient fields of
characteristic different from \(p\)
\cite[Theorems 7.15 and 7.34, with the proof of 7.34]
{C4B27HuTeyssierBetti}.
Thus \(h^1(V,M)\le c_{S,T}\dim_\Lambda M\). Degree-one group
cohomology agrees with étale cohomology of the local system,
and inflation along \(\pi_1(V)\twoheadrightarrow Q\) is injective.
This proves the asserted bound. For \(H\subset Q\) open, apply
it to \(\operatorname{Ind}_H^Q M\), whose dimension is
\([Q:H]\dim_\Lambda M\), and use Shapiro.

Finally use wild Lefschetz with the one fixed coherent bound
\(\mathcal O_{R_B}\)
\cite[Theorem 5.12 and its proof; Theorems 1.4--1.5,
version 3]{C4B27HuTeyssierLefschetz}.
Its hyperplane-family size depends explicitly on
\(\lvert\operatorname{GL}_r(\Lambda)\rvert\). For that fixed
coefficient ring and rank bound, one of the chosen hyperplanes
preserves each permitted monodromy group. The theorem does not
choose one family simultaneously for all ranks and all finite
coefficient rings. The claimed limitation of this deduction
therefore follows from its exact quantifiers.
\end{proof}

\begin{theorem}[Characteristic-\(p\) cohomology with original-divisor tameness]\label{c4agbasic27:570}
Let \((R,\mathfrak m,k)\) be a complete normal local surface ring
with algebraically closed coefficient and residue field \(k\) of
characteristic \(p>0\), and let
\(D\) be a fixed reduced Weil divisor. Let \(Q_D\) be the quotient
of the fundamental group of
\(\operatorname{Spec}R\setminus(D\cup\{\mathfrak m\})\)
that requires tameness at the original height-one components of
\(D\). There is a constant \(c_{R,D}\) such that every continuous
finite-dimensional module over any finite field of characteristic
\(p\) satisfies
\[
 \dim H^1(Q_D,M)\le c_{R,D}\dim M.
\]
The same bound applies to the image of classes from a global tame
quotient with this fixed original divisor. It also holds for
excellent strictly henselian normal local surface rings of
characteristic \(p\) with algebraically closed residue field, by
completion.
\end{theorem}
\begin{proof}
If \(D\) is empty, apply Theorem~\ref{c4agbasic27:569}. Assume it
is nonempty. We first choose a reduced principal divisor containing
\(D\), with a choice depending only on \((R,D)\).
Let \(I_D\) be its radical ideal. Finite avoidance over the infinite
field \(k\) gives \(a_0\in I_D\) of valuation exactly one at each
component of \(D\). Thus \(a_0\notin K^p\), where
\(K=\operatorname{Frac}R\).
Since \(k\) is perfect, a Cohen presentation makes \(R\) finite over
\(R^p\). Hence \(\Omega_{R/k}\) is finite. The field differential
criterion \(\ker(d:K\to\Omega_{K/k})=K^p\) gives \(da_0\ne0\).
Choose a \(K\)-linear functional nonzero on \(da_0\) and clear
its denominators to obtain an \(R\)-linear map
\(\phi:\Omega_{R/k}\to R\) with \(h=\phi(da_0)\ne0\).
Only finitely many height-one primes contain \(h\).
Choose \(c\in I_D\) outside those primes which are not components
of \(D\), and choose \(\lambda\in k\) avoiding the finitely many
equations
\(a_0+\lambda^pc^p=0\) in their residue domains. Each equation
excludes at most one \(\lambda\). Then
\[
 a=a_0+(\lambda c)^p
\]
has valuation one along \(D\) and has no repeated height-one factor.
Indeed a repeated factor at \(P\) would imply
\(da=da_0\in P\Omega_{R/k,P}\), so \(h\in P\), contradicting the
choice outside \(D\); at \(D\) the perturbation has valuation at
least \(p>1\). Since \(R\) is Cohen--Macaulay, this also makes
\(R/aR\) reduced.

For every \(n\) prime to \(p\), put
\[
 R_n=R[s]/(s^n-a),\qquad G_n=\mu_n(k),\qquad
 W_n=\operatorname{Spec}R_n\setminus\{\mathfrak m_n\}.
\]
This is a finite free, complete local, normal domain over \(R\),
with residue field \(k\). It is Cohen--Macaulay; at a height-one
prime not dividing \(a\) it is étale over a DVR, and at a divisor
of \(a\) the equation is Eisenstein and gives a tame DVR.
These facts prove normality and regularity of \(W_n\).

We need a test ideal independent of \(n\). Choose a presentation
\(R=k[[x_1,\ldots,x_N]]/\allowbreak(f_1,\ldots,f_t)\), put \(c_0=N-2\),
and let
\[
 J_0=I_{c_0+1}\bigl(\operatorname{Jac}(f_1,\ldots,f_t,a)\bigr)
       +a I_{c_0}\bigl(\operatorname{Jac}(f_1,\ldots,f_t)\bigr)
       \subset R.
\]
This ideal is \(\mathfrak m\)-primary or the unit ideal. At a
height-one prime outside \(a=0\), regularity of \(R\) gives the
second summand; at a prime on \(a=0\), the reduced divisor is a
regular parameter in that DVR, giving the first summand.
The Jacobian minors of the presentation of \(R_n\) contain
\(J_0R_n\): the minors using the \(s\)-column contain
\(n s^{n-1}I_{c_0}(\operatorname{Jac}(f))\), and multiplication by
\(s\) supplies the second summand above.

The complete local Jacobian is the sum of the relative K\"ahler
differents over Noether normalizations
\cite[Section 3, (3.1), Examples 3.2--3.3]{C4B27IyengarTakahashi}.
A nonzero such different comes from a generically separable
normalization. The relative Jacobian theorem of Lipman--Sathaye,
in Hochster's test-element formulation
\cite[p.~207, theorem and proof]{C4B27Hochster}, then shows that
its nonzero elements are completely stable big test elements.
Consequently every element of \(J_0R_n\) annihilates the tight
closure of zero in the injective hull over \(R_n\), uniformly in
\(n\). This uses the relative theorem for finite algebras over a
regular ring; no finite-type hypothesis over \(k\) is imposed on
\(R_n\).

Work first with an \(\mathbb F_p\)-module \(M\) of rank \(r\).
Choose \(n\), prime to \(p\), divisible by the orders of the tame
inertia images in its finite monodromy group. This same \(n\)
kills the inertia of every affine torsor representing an
\(H^1(Q_D,M)\)-class. Indeed tame inertia in
\(M\rtimes\operatorname{im}(Q_D)\) has prime-to-\(p\) order;
its intersection with the additive \(p\)-group \(M\) is trivial,
so its order equals that of its linear projection.
Along the additional components of \(a=0\) the original sheaf and
torsors were already unramified. After the Kummer cover they
therefore extend to \(W_n\), by Abhyankar's lemma at each
height-one valuation and purity on the regular puncture
\cite[Expos\'e XIII, Propositions 5.1--5.2, pp.~427--430]{C4SGA1IX_X_XIII}.
Uniqueness of extension supplies the \(G_n\)-actions. Restriction
and corestriction, whose composite is the invertible scalar \(n\),
give an injection
\[
 H^1(Q_D,M)\hookrightarrow H^1(W_n,M_n)^{G_n}.
\]

Let \(E_n\) be the reflexive unit-module extension over \(R_n\),
and \(H_n=H^2_{\mathfrak m_n}(E_n)\). The argument of
Theorem~\ref{c4agbasic27:569}, now over \(R_n\), puts its
Frobenius-nilpotent part inside tight closure, annihilated by
\(J_0\). Use Matlis duality over the fixed ring \(R\), and put
\[
 P_n=\operatorname{Hom}_R(E_n,\omega_R),\qquad
 N_n=D_R(H_n/(H_n)_{\mathrm{nil}}).
\]
Then \(J_0P_n\subset N_n\subset P_n\). Averaging over \(G_n\)
is exact, since \(n\) is a unit. In particular
\[
 J_0P_n^{G_n}\subset N_n^{G_n}\subset P_n^{G_n},\qquad
 P_n^{G_n}=\operatorname{Hom}_R(E_n^{G_n},\omega_R).
\]
The invariant module \(E_n^{G_n}\) is reflexive of rank \(r\)
by generic Galois descent, hence maximal Cohen--Macaulay.
Thus \(P_n^{G_n}\) has rank \(r\), not \(nr\).
Choose a fixed parameter ideal \(Q\subset\mathfrak mJ_0\).
The same socle and generator calculation, with invariants commuting
with duality, gives
\[
 \dim_{\mathbb F_p}(H_n^{F=1})^{G_n}
 \le\mu_R(N_n^{G_n})
 \le r\operatorname{length}(R/Q).
\]
Artin--Schreier and the matrix Hensel argument of the preceding
proof identify this with a bound for
\(H^1(W_n,M_n)^{G_n}\). Neither the parameter ideal nor its length
depends on \(n\), \(M\), or a torsor class. This proves the theorem.
Restriction of scalars gives all finite fields of characteristic
\(p\). The image of global classes is a subspace of the same local
group. Finally excellence and henselianity give the completion
surjection used in the preceding theorem; tameness at the original
height-one valuations is preserved by this regular base change.
Inflation transfers the bound to the strictly henselian ring.
\end{proof}

\begin{proposition}[Linear cohomology on punctured proper surfaces]\label{c4agbasic27:573}
Let \(S\) be a proper scheme of dimension at most two over an
algebraically closed field of characteristic \(p>0\). Let \(T\)
be a finite closed subset having codimension at least two in each
irreducible component that it meets, and let \(U\) be a connected
component of \(S\setminus T\). There is a constant \(c_{S,T}\)
such that, for every finite field \(\Lambda\) and every finite-dimensional
continuous \(\Lambda[\pi_1(U)]\)-module \(M\),
\[
 \dim_\Lambda H^1(\pi_1(U),M)
       \le c_{S,T}\dim_\Lambda M.
\]
For an open subgroup \(H\subset\pi_1(U)\), the bound is
\(c_{S,T}[\pi_1(U):H]\dim_\Lambda M\).
The maximal prosolvable quotient of \(\pi_1(U)\) is topologically
finitely generated. This cohomological argument does not assert
the additional nonabelian-crown bound
\(\delta_F(A)\le |A|^c\), with one constant for every finite
quotient \(F\) and every nonabelian chief factor \(A\): here
\(\delta_F(A)\) counts the non-Frattini chief factors in the
\(F\)-equivalence class of \(A\). Thus the displayed estimate
alone makes no assertion of finite generation for the full group.
\end{proposition}
\begin{proof}
We give the coherent argument needed in coefficient characteristic
\(p\), including its uniformity in the rank. The Chern-class and
Riemann--Roch inputs are Langer's results on normal proper surfaces
\cite[Theorems 4.4--4.5 and Remark 4.6]{C4B27LangerNormalI}
\cite[Theorems 0.1 and 1.1; Lemma 1.8]{C4B27LangerNormalII}.
The fixed annihilator used below is supplied by Kimura's theorem
\cite[Theorem 1.1, Proposition 2.4 and Remark 2.5(1)]{C4B27Kimura}.

\emph{Unit reflexive sheaves.}
Suppose first that \(S\) is a normal proper integral surface,
and let \(E\) be a reflexive sheaf of rank \(r\) equipped with
\(F_S^{[*]}E\simeq E\). Frobenius multiplies its numerical first
Chern class by \(p\) and the degree of its second Chern character
by \(p^2\). Both are therefore zero. Langer's rank-linear
Riemann--Roch error gives
\[
                         |\chi(S,E)|\le C r.             \tag{1}
\]
We next obtain endpoint cohomology bounds independently of \(E\).

At each singular point, Kimura's theorem gives an ideal whose
radical is the maximal ideal and whose multiplication on every
maximal Cohen--Macaulay module factors through a free module.
Reflexive modules on the normal surface are maximal
Cohen--Macaulay. If multiplication by \(z\) factors through a
free module, its Frobenius pullback shows that \(z^p\) times the
identity on \(F_S^{[*]}E\) lands in the image of \(F_S^*E\).
Indeed, take reflexive hulls of the two pulled-back maps; the
middle free module remains unchanged. This is the defect
calculation in Langer's Lemma 1.8. Gluing fixed powers at the
finitely many singular points gives a coherent ideal \(I\),
independent of \(r\) and \(E\), such that
\[
                   I E\subset\operatorname{im}(F_S^*E\to E).
\]

Choose a smooth projective resolution \(\pi:Y\to S\)
principalizing \(I\), and write
\(I\mathcal O_Y=\mathcal O_Y(-A)\) with \(A\) effective.
For the bundle \(F=\pi^{[*]}E\), the ordinary Frobenius map,
checked at codimension-one DVRs and extended by reflexivity,
gives generically invertible injections
\[
                       F(-A)\longrightarrow F_Y^*F
                                 \longrightarrow F.       \tag{2}
\]
There is a fixed smooth very ample curve \(C\) on \(Y\) not
contained in the support of \(A\). Both maps remain generically
injective on \(C\). Pulling back a maximal-slope subsheaf under
the flat Frobenius on \(Y\), or on \(C\), gives
\[
 \mu_{\max,C}(F)\le0,\qquad
 \mu_{\max,C}(F^\vee)\le\frac{A\cdot C}{p-1}.             \tag{3}
\]
The identical inequalities hold for the restrictions to \(C\).
Only the elementary inequality
\(p\mu_{\max}(G)\le\mu_{\max}(F^*G)\) is used here.

The first inequality makes \(H^0(Y,F(-C))\) zero.
On \(C\), evaluation at one point is injective on the sections
of \(F|_C\), since a section vanishing there would yield a
positive-degree line subsheaf. Normality gives \(\pi_*F=E\).
Thus \(h^0(S,E)\le r\).
Put \(W=\pi^{[*]}\omega_S\), a fixed line bundle. Surface
duality and reflexive pullback give
\[
 H^2(S,E)^\vee=\operatorname{Hom}_S(E,\omega_S)
              \hookrightarrow H^0(Y,F^\vee\otimes W).
\]
Let \(\beta=A\cdot C/(p-1)+W\cdot C\). Choose fixed positive
integers \(m,t\) with \(mC^2>\beta\) and \(t>\beta\).
The slope bound makes
\(H^0(Y,F^\vee W(-mC))=0\). Each of the \(m\) successive
restrictions to \(C\) has maximal slope at most \(\beta\),
so evaluation at \(t\) distinct points bounds its section
space by \(tr\). The restriction sequences give
\(h^2(S,E)\le mtr\). Together with (1), this proves
\[
                  h^i(S,E)\le C_i r\qquad(0\le i\le2).   \tag{4}
\]

\emph{From coherent sheaves to local systems.}
Now use \(\mathbf F_p\) coefficients and let
\(j:U\hookrightarrow S\). The reflexive extension of
\(\mathcal O_U\otimes_{\mathbf F_p}M\) is such a unit sheaf
\(E\). On the small étale site of \(S\),
\[
        0\longrightarrow j_*M\longrightarrow E
          \xrightarrow{\varphi-1}E\longrightarrow0.       \tag{5}
\]
For surjectivity at a strict stalk, choose finitely many local
generators of \(E\) and a matrix for its semilinear map.
The equation on generators has the form
\(Cz^{[p]}-z=b\), with Jacobian \(-I\). Over the separably
closed residue field this additive étale map of affine space
is surjective: its image is an open subgroup of a connected
algebraic group. Hensel lifting gives the required solution.
For the kernel, trivialize the local system on a finite normal
cover; Frobenius-fixed functions are locally constant
\(\mathbf F_p\)-valued functions, and they extend across the
omitted codimension-two points. This identifies the kernel
with \(j_*M\).

The same additive argument makes \(\varphi-1\) surjective
on the finite-dimensional space \(H^0(S,E)\). Hence (5)
injects \(H^1(S,j_*M)\) into \(H^1(S,E)^{\varphi=1}\).
Frobenius-fixed vectors independent over \(\mathbf F_p\)
are independent over \(k\): subtract the Frobenius transform
of a shortest normalized \(k\)-linear relation. Therefore
(4) bounds this first group by \(C_1r\).

The low-degree Leray sequence for \(j\) has remaining term
\(H^0(S,R^1j_*M)\), supported at the finitely many omitted
points. Its strict-local stalks have rank-linear bounds by
Proposition~\ref{c4agbasic27:569}; these strict henselizations
have residue field \(k\), and its completion comparison
applies. This proves the characteristic-\(p\) assertion.
Restriction of scalars gives the same constant for every
finite field of that characteristic. In other characteristics
use Proposition~\ref{c4agbasic27:568} with the finite boundary
\(T\), so there are no original divisorial inertia conditions.

\emph{Finite normalization and descent.}
For general \(S\), reduction leaves its étale site unchanged.
Let \(X\to S_{\mathrm{red}}\) be the finite disjoint union
of the normalizations of its irreducible components. Apply
the normal case on its surface components. The components
of dimension at most one are proper, since \(T\) does not
meet them, and have finitely generated fundamental groups
\cite[Expos\'e X, Corollary 2.6 and Theorem 2.9]{C4SGA1IX_X_XIII}.
Evaluation on finitely many generators bounds their first
cohomology by a constant times \(r\).

Effective descent for the finite proper surjection
\(X_U\to U\) is SGA~1, IX, Theorem 4.7
\cite[Expos\'e IX, Theorem 4.7]{C4SGA1IX_X_XIII}.
A torsor class in the kernel of pullback on \(H^1\) has a
trivialization upstairs. Its two pullbacks differ by an
\(M\)-translation on \(X_U\times_U X_U\); the descent
classes form a subquotient of
\(H^0(X_U\times_U X_U,\operatorname{pr}^*M)\).
Evaluation at one geometric point per connected component
bounds this space by
\(r\#\pi_0(X_U\times_U X_U)\). This proves the assertion
also for nonnormal and non-pure-dimensional \(S\).
Degree-one étale cohomology is continuous group cohomology
for a locally constant sheaf. Shapiro, applied to the induced
module of dimension \([\pi_1(U):H]\dim M\), gives the
open-subgroup bound.

\emph{The prosolvable consequence.}
We record the elementary group argument, so that no
nonabelian-crown estimate is used for this conclusion.
Let \(G_0\) be a profinite group satisfying
\(\dim H^1(G_0,M)\le C\dim M\) for all finite-field
modules, and choose an integer \(d>C+1\). We prove by
induction that every finite solvable quotient \(G\) has
\(d\) generators. Choose a minimal nontrivial normal
subgroup \(N\); it is an elementary abelian group, hence
a simple \(\mathbf F_\ell[G/N]\)-module. Lift a generating
\(d\)-tuple of \(G/N\).

If the subgroup \(H\) generated by a lift is proper, then
\(HN=G\), and \(H\cap N\) is normal in \(G\): it is
normalized by \(H\), while \(N\) is abelian. Minimality
forces \(H\cap N=1\), so \(H\) is a complement to \(N\).
If no complement exists every lift generates \(G\).
Otherwise, relative to one splitting, complements are
parametrized by \(Z^1(G/N,N)\). Inflation twice gives
\[
 H^1(G/N,N)\hookrightarrow H^1(G,N)
                         \hookrightarrow H^1(G_0,N),
\]
and hence
\[
 |Z^1(G/N,N)|\le |N|^{C+1}<|N|^d.
\]
Each complement contains exactly one lift of the fixed
tuple, whereas there are \(|N|^d\) lifts in all. A generating
lift therefore exists. Finally the closed sets of generating
tuples for finite solvable quotients have the finite
intersection property: a finite list is dominated by its
joint finite solvable quotient. Compactness supplies a
\(d\)-tuple generating the maximal prosolvable quotient.
Applying this to \(G_0=\pi_1(U)\) finishes the proof.
\end{proof}

\begin{lemma}[Twisted second cohomology on punctured covers]\label{c4agbasic27:574}
Let \((R,\mathfrak m,k)\) be a fixed complete excellent normal local
surface algebra with algebraically closed coefficient and residue
field \(k\) of characteristic \(p>0\). Put
\(\Gamma=\pi_1(U_R)\), where
\(U_R=\operatorname{Spec}R\setminus\{\mathfrak m\}\).
Let \(H\subset\Gamma\) be open of index \(t\), let \(q=p^f\), and
let \(\chi:H\to\operatorname{Gal}(\mathbb F_q/\mathbb F_p)\) be
continuous. Write \(a=|\operatorname{im}\chi|\),
\(q_0=p^{f/a}\), and \(n=q-1\).
Let \(V=U_V\to U_H\) be the connected cyclic cover corresponding
to \(\ker\chi\); its complete normal cover algebra \(A_V\) has
degree \(ta\) over \(R\).
Let \(\mathcal M_\chi\) be the locally constant sheaf with fiber
\(\mathbb F_q^\times\) and its prescribed field action.
There is a deck-equivariant resolution of \(A_V\) whose reduced
exceptional divisor has simple normal crossings and
\(v_V=O_R(ta)\) components, such that
\[
 \begin{aligned}
 |H^2_{\mathrm{cont}}(H,\mathbb F_q^\times(\chi))|
 &\le |H^2_{\mathrm{et}}(U_H,\mathcal M_\chi)|\\
 &\le(q_0+1)^{4p_g(A_V)+3v_V}\le q^{c_Rt}.
 \end{aligned}
\]
Here \(p_g(A_V)=\dim_kH^1(Y,\mathcal O_Y)\) for a regular
resolution. The constant is independent of \(H,q,\chi,a\).
Neither the cover nor the field character is required to be tame
along the exceptional divisor, and \(p\mid a\) is allowed.
\end{lemma}
\begin{proof}
There is nothing to prove if \(n=1\). Otherwise fix
\(\mathbb F_q^\times=\mu_n(k)\). Choose the geometric deck-pullback
convention \(\tau\) so that the descent action on
\(H^j(V,\mu_n)\) is
\(\sigma=q_0(\tau^*)^{-1}\). Its invariants are therefore the
kernel of \(u=q_0-\tau^*\).
The geometric automorphism is \(k\)-linear and fixes the constant
roots of unity; \(q_0\) is the action on the coefficient module.

The geometric argument in Lemma~\ref{c4agbasic27:566} gives a
deck-equivariant simple-normal-crossings resolution \(Y\) with
\(v=v_V=O_R(ta)\) components and \(p_g(A_V)=O_R(ta)\).
It also covers the regular case by a single invariant blowup.
Let \(E=\bigcup_iE_i\) be its connected reduced exceptional curve,
let \(g_i\) be the genera, and let \(e\) be the number of nodes.
The normalization sequence gives
\[
 \sum_i g_i+e-v+1=h^1(E,\mathcal O_E)\le p_g(A_V),
 \qquad e\ge v-1.
\]

We use the equivariant version of the Leray calculation in
Proposition~\ref{c4agbasic27:567}, for \(j:V\hookrightarrow Y\).
Absolute purity and its normal-crossings exterior-algebra
description
\cite[Theorem 3.1.1 and Corollary 3.1.4, pp.~323--325]{C4B26Riou}
identify the three terms of total degree two on its second page
with
\[
 H^2(E,\mu_n),\qquad
 \bigoplus_iH^1(E_i,\mathbb Z/n),\qquad
 \bigoplus_{x\text{ node}}\mathbb Z/n(-1).
\]
Proper base change and the component normalization sequence
are equivariant
\cite[Theorem 59.91.11 and Lemma 59.69.1, Tags 095T and 03RQ]{Stacks}.
After fixing roots of unity, the first module is the reduction
of a permutation lattice of rank \(v\). The second is the
\(n\)-torsion of the product of the component Jacobians.
The third is the reduction of an integral lattice of rank \(e\).
An automorphism interchanging the branches at a node can introduce
a sign in the exterior-algebra identification; its action on
this lattice still has finite order.

We record why passage to the limiting terms loses no kernel
bound. If \(u\) is an endomorphism of a finite abelian group \(A\)
and \(B\subset A\) is stable, then the kernel--cokernel sequence
and \(|\ker(u|B)|=|\operatorname{coker}(u|B)|\) give
\[
 |\ker(u|A/B)|\le|\ker(u|A)|.
\]
The same is immediate for a stable subgroup, hence holds for
every stable subquotient. The determinant and isogeny bounds
proved in Lemma~\ref{c4agbasic27:566} thus apply to the limiting
pieces of this equivariant spectral sequence, even if its
differentials are nonzero. Kernel orders multiply as an upper
bound across a finite extension. It follows that
\[
 |\ker(u|H^2(V,\mu_n))|
 \le(q_0+1)^{v+2\sum_i g_i+e}
 \le(q_0+1)^{2p_g(A_V)+2v}.
\]
The last inequality follows from the preceding genus identity
and connectedness. This argument uses neither a splitting of
the Brauer group nor a division by the deck-group order.

The equivariant degree-one localization and normalization
filtration from Lemma~\ref{c4agbasic27:566}, applied to this SNC
model, gives
\[
 |\ker(u|H^1(V,\mu_n))|
 \le(q_0+1)^{v+2p_g(A_V)}.
\]
The group is finite, so its \(u\)-cokernel has the same order.
Apply Cartan--Leray to the actual cyclic cover \(V\to U_H\)
\cite[Theorem 14.9 and Remark 14.10]{C4MilneLEC}:
\[
 H^i(C_a,H^j(V,\mu_n))
 \Longrightarrow H^{i+j}(U_H,\mathcal M_\chi).
\]
For \(M=\mathbb F_q^\times\) with action \(q_0\), the norm is the
power \(n/(q_0-1)\); its image is the fixed subgroup of order
\(q_0-1\). Thus \(H^2(C_a,M)=0\).
For any finite cyclic module \(A\),
\[
 H^1(C_a,A)=\ker(\mathrm{Norm})/(\sigma-1)A
 \subset A/(\sigma-1)A.
\]
Since \(\sigma-1=(\tau^*)^{-1}u\), the latter group has the same
order as the \(u\)-cokernel. The terms of total degree two are
therefore bounded by
\((q_0+1)^{2p_g+2v}\), \((q_0+1)^{2p_g+v}\), and \(1\).
Their limiting subquotients give the claimed exponent
\(4p_g+3v\). Now \(p_g+v=O_R(ta)\),
\(q_0+1\le q_0^2\), and \(q_0^a=q\), proving the final inequality.

Finally the natural group-to-scheme comparison is injective
in degree two for these coefficients. First trivialize the
coefficient sheaf on a finite cover. Every degree-one class
at a finite stage is a finite étale torsor, so dies on a
further finite étale cover and then on its Galois closure.
The universal profinite cover thus has no degree-one
cohomology with the pulled-back coefficients. The low-degree
Cartan--Leray sequence gives
\[
 H^2_{\mathrm{cont}}(H,\mathbb F_q^\times(\chi))
 \lhook\joinrel\longrightarrow H^2(U_H,\mathcal M_\chi).
\]
This comparison does not impose a tameness hypothesis.
\end{proof}

\begin{proposition}[Central obstruction classes on a normal surface]\label{c4agbasic27:577}
Let \(S\) be a proper connected normal surface over an algebraically
closed field of characteristic \(p>0\), let \(T\subsetneq S\) be closed,
and put \(U=S\setminus T\). Let \(Q=Q(S,T)\) classify finite covers
of \(U\) tame at the original codimension-one components of \(T\).
There is an integer \(c=c(S,T)\) such that
\[
 |H^2(Q,A)|\le |A|^c
\]
for every finite continuous abelian \(Q\)-module \(A\) of order
prime to \(p\). In particular, if \(q=p^f\) and
\(d=\gcd(r,q-1)\), the obstructions to lifting homomorphisms
\(Q\to\operatorname{PSL}_r(\mathbb F_q)\) to
\(\operatorname{SL}_r(\mathbb F_q)\) take at most \(d^c\) values.
For \(Q\to\operatorname{PGL}_r(\mathbb F_q)\) and lifts to
\(\operatorname{GL}_r(\mathbb F_q)\), the bound is \((q-1)^c\).
For every fixed integer \(B\ge1\), one open normal subgroup
\(H_B\subset Q\) kills by restriction every class in
\(H^2(Q,\mathbb Z/d\mathbb Z)\), simultaneously for
\(1\le d\le B\) prime to \(p\), with trivial coefficient action.
\end{proposition}
\begin{proof}
We first prove the uniform field-coefficient bound needed for the
devissage. Let \(\Lambda\) be any finite field of characteristic
different from \(p\), and let \(M\) be a continuous finite-dimensional
\(\Lambda[Q]\)-module. Write \(G=\pi_1(U)\) and
\(N=\ker(G\to Q)\). The group \(N\) is the closed normal subgroup
generated by the images of the original wild inertia groups.
It acts trivially on \(M\). A continuous homomorphism from \(N\)
to the additive group of \(M\) kills every generating pro-\(p\)
subgroup and all its conjugates, and therefore vanishes. Thus
\(H^1(N,M)=0\), and inflation gives
\[
 H^2(Q,M)\lhook\joinrel\longrightarrow H^2(G,M).
\]
This is the low-degree inflation criterion
\cite[II, Proposition 1.34 and Remark 1.35, pp.~71--72;
Proposition 4.2, p.~87]{C4MilneCFT}.
Equivalently, a splitting of a pulled-back extension is zero on
\(N\), since its restriction is such a homomorphism, and descends
to \(Q\). No assertion that \(N\) itself is pro-\(p\) is needed.

Let \(\mathcal M\) be the local system on \(U\) corresponding to
\(M\). The Cartan--Leray sequences over finite connected Galois
covers give a second injection
\[
 H^2(G,M)\lhook\joinrel\longrightarrow H^2_{\mathrm{et}}(U,\mathcal M)
\]
\cite[Theorem 14.9, Remark 14.10 and Proposition 14.13,
pp.~96--98]{C4MilneLEC}.
Indeed, first trivialize the coefficient system on a finite cover.
Each degree-one class upstairs is a finite torsor and becomes zero
on a further finite cover. The direct limit of these degree-one
groups is therefore zero. In the five-term sequences it removes
the only possible kernel of inflation in degree two. Continuous
cochains with finite coefficients factor through finite quotients.
This argument requires no assertion that \(U\) is an étale
\(K(\pi,1)\).

Choose a smooth projective resolution \(\pi:Y\to S\), with further
blowups, for which the reduced inverse image of \(T\), together
with the exceptional curves, has simple normal crossings. Blow up
any remaining isolated points of \(T\), so that
\(B=(Y\setminus\pi^{-1}U)_{\mathrm{red}}\) is a divisor when
nonempty. Put \(V=\pi^{-1}U\) and \(h:V\to U\).
Here \(V\) includes the exceptional curves lying above retained
singular points of \(U\). The proper birational map to the normal
surface has geometrically connected fibers and is an isomorphism
away from a finite set \(\Sigma\subset U\). Proper base change gives
\[
 h_*h^*\mathcal M=\mathcal M,\qquad
 (R^1h_*h^*\mathcal M)_{\bar x}
   =M_{\bar x}\otimes_\Lambda H^1(Y_{\bar x},\Lambda)
\]
\cite[Theorem 59.91.11, Tag 095T]{Stacks}.
Only points of \(\Sigma\) contribute to the second sheaf.
If the reduced fiber has smooth components \(E_{x,j}\) and dual
graph \(\Gamma_x\), its normalization exact sequence gives
\[
 \dim_\Lambda H^1(Y_{\bar x},\Lambda)
   =2\sum_jg(E_{x,j})+b_1(\Gamma_x)=:\beta_x.
\]
Nilpotents do not change étale cohomology. For the nodal reduced
curve, the degree-zero normalization map is the vertex-to-edge
map of its graph; the normalized curves contribute \(2g(E_{x,j})\).
Thus \(\beta_x\) is independent of the finite field \(\Lambda\).
A zero-dimensional fiber contributes zero.

The Leray spectral sequence now yields
\[
 \dim_\Lambda H^2(U,\mathcal M)
 \le \dim_\Lambda H^2(V,h^*\mathcal M)
       +\left(\sum_{x\in\Sigma}\beta_x\right)\dim_\Lambda M.
\]
In fact, the only differential entering \(E_2^{2,0}\) is
\(d_2^{0,1}\). Its source has the indicated bound, and the quotient
is \(E_\infty^{2,0}\), a subspace of total degree two. This does
not use degeneration or vanishing of \(R^2h_*\).

At strict transforms of the original divisorial boundary the
local system \(h^*\mathcal M\) is tame. The exceptional-conductor
argument in Proposition~\ref{c4agbasic27:568} bounds its largest
logarithmic breaks at every other component of \(B\), independently
of the finite coefficient field and the rank. Exceptional curves
above \(U\) are inside \(V\), where the sheaf is locally constant.
The same fixed resolution used there may be enlarged by these
fixed blowups before choosing the conductor bound.
Hu--Teyssier's finite-field Betti theorem gives a constant \(b'\)
for this smooth proper compactification such that
\[
 \dim_\Lambda H^2(V,h^*\mathcal M)\le b'\dim_\Lambda M
\]
\cite[Theorems 7.15 and 7.34, including the proof of 7.34]
{C4B27HuTeyssierBetti}.
The proper smooth case covers \(B=\varnothing\).
Combining the two injections and the Leray estimate proves
\[
 \dim_\Lambda H^2(Q,M)\le c\dim_\Lambda M
\]
for an integer \(c\ge b'+\sum_x\beta_x\).
The same proof and Shapiro give \(c[Q:H]\dim_\Lambda M\) for
an open subgroup \(H\subset Q\).

A finite \(Q\)-module \(A\) of order prime to \(p\) has a
composition series whose factors are vector spaces over finite
prime fields of characteristic different from \(p\). Exactness
gives, for \(0\to A'\to A\to A''\to0\),
\[
 |H^2(Q,A)|\le |H^2(Q,A')|\,|H^2(Q,A'')|.
\]
Apply the field bound to each factor and multiply. Their orders
multiply to \(|A|\), proving the first assertion.

The kernels of \(\operatorname{SL}_r(\mathbb F_q)\to
\operatorname{PSL}_r(\mathbb F_q)\) and
\(\operatorname{GL}_r(\mathbb F_q)\to
\operatorname{PGL}_r(\mathbb F_q)\) are the central scalar groups
of orders \(d\) and \(q-1\). Pulling back these central extensions
gives their continuous degree-two obstruction classes. Such a
class vanishes precisely when a continuous lift exists
\cite[II, Example 1.18(b), pp.~65--66, and Proposition 4.2,
p.~87]{C4MilneCFT}. Applying the proved bound gives the two counts.

Finally there are only finitely many relevant integers \(d\le B\)
and finitely many classes for each. A normalized continuous
two-cocycle with finite trivial coefficients factors through a
finite quotient of \(Q\): compactness makes it constant on cosets
of one open normal subgroup in both variables. Its restriction
to that subgroup is zero, since its value at \((1,1)\) is zero.
Intersect these finitely many open normal subgroups, over all
classes and all such \(d\). This gives \(H_B\).
\end{proof}

\begin{theorem}[Linear first cohomology for the original tame quotient]\label{c4agbasic27:578}
Let \(S\) be a normal proper connected surface over an algebraically
closed field \(k\) of characteristic \(p>0\), and let \(T\subsetneq S\)
be closed. Put \(U=S\setminus T\), and let \(Q=Q(S,T)\) be the quotient
of \(\pi_1(U)\) classifying finite covers tame at the original
codimension-one points of \(T\). No additional tameness condition is
imposed on exceptional divisors of a resolution. There is a constant
\(C_{S,T}\) such that, for every finite field \(\Lambda\) and every
finite-dimensional continuous \(\Lambda[Q]\)-module \(M\),
\[
 \dim_\Lambda H^1(Q,M)\le C_{S,T}\dim_\Lambda M.
\]
For every open subgroup \(H\subset Q\),
\[
 \dim_\Lambda H^1(H,M)
       \le C_{S,T}[Q:H]\dim_\Lambda M.
\]
The maximal prosolvable quotient of \(Q\) is topologically finitely
generated. These conclusions do not include finite generation of the
full group \(Q\).
\end{theorem}
\begin{proof}
We supply the coherent estimate for coefficient characteristic \(p\),
including the uniform bound at singular boundary points. The inputs
from the literature are the root-stack and parabolic descriptions of Borne and
Borne--Vistoli \cite[Proposition 3 and Theorem 4]{C4B27Borne}
\cite[Theorem 6.1]{C4B27BorneVistoli}, the Noether-different
factorization of Iyengar--Takahashi \cite[Section 3]{C4B27IyengarTakahashi},
and the surface Riemann--Roch and Frobenius results used in
Proposition~\ref{c4agbasic27:573}. The index estimate below is proved
explicitly; the parabolic equivalence alone does not give that estimate.

Write \(D\) for the reduced divisorial part of \(T\), and first let
\(M\) have coefficients \(\mathbf F_p\) and dimension \(r\).
Choose a finite Galois cover of \(U\) trivializing \(M\), extend it
by normalization \(h:X\to S\), and form the canonical reflexive
lattice
\[
 E=(h_*\mathcal O_X\otimes_{\mathbf F_p}M)^G.
\]
It has rank \(r\). Its canonical semilinear Frobenius induces an
injection \(F_S^{[*]}E\to E\). Its cokernel \(\mathcal T\) is pure
of dimension one and supported on \(D\): at a closed point, the
depth lemma applied to the two reflexive modules rules out a
finite-length submodule. Outside \(D\), the reflexive Frobenius
map is an isomorphism.

\emph{The generic boundary calculation and its global gluing.}
At a generic point of \(D\), choose a prime-to-\(p\) Kummer
denominator \(n\) killing the inertia of the representation. A
homogeneous basis on the Kummer cover has weights \(-j\), with
\(0\le j<n\). An invariant basis vector is \(s^jv_j\), where
\(s^n=a\) is the local boundary equation. The ordinary Frobenius
map, followed by its reflexive hull, has diagonal exponents
\[
               c_j=\left\lfloor\frac{pj}{n}\right\rfloor,
                   \qquad 0\le c_j\le p-1.                 \tag{1}
\]
Thus \([\mathcal T]_1=\sum_i m_iD_i\), with
\(0\le m_i\le(p-1)r\). Its generic graded pieces are whole
character eigenspaces, repeated \(c_j\) times, rather than a
collection of chosen rank-one summands.

We describe how to extend those pieces over the fixed normalized
proper curves \(\overline D_i\). Extend the normal line of the
smooth part of \(D_i\) to a line bundle \(N_i\) on
\(\overline D_i\). On the gerbe of \(n\)-th roots of \(N_i\),
the character-\(j\) bundle, tensorized with the \(-j\)-th power
of the universal root, has trivial inertia and descends. This
description is independent of the local choice of a root:
transition functions satisfy the descent cocycle, and taking
the weight-zero part is exact because \(n\) is invertible in
\(k\). This is the graded-module construction in the cited
root-stack equivalences. Choose fixed rational trivializations
of the normal lines. A change of trivialization of order \(b\)
changes a descended lattice by an integral order bounded by
\(|b|+1\), because \(0\le j/n<1\). Hence these changes introduce
fixed divisors, independent of the denominator and the character.

The only remaining comparison points form a fixed finite set
\(\Sigma\): the singular points of \(S\), the singular and
intersection points of the boundary curves, and the isolated
points of \(T\). At one of them choose a fixed reduced equation
\(a\) containing the local divisorial boundary, as in
Theorem~\ref{c4agbasic27:570}. The finite normalization of
\(R/(a)\), where \(R\) is the completed local ring, has a fixed
conductor. Multiplying by that conductor compares any torsion-free
curve module with its normalized span. This comparison applies
simultaneously to the character spaces: exact weight projections
preserve the same conductor. Thus the descended bundles and the
generic Frobenius maps admit comparisons with fixed divisors.
To bound the sum of their singular index corrections we need the
following stronger calculation.

\emph{One total index bound at a singular boundary point.}
Choose \(x\in R\) separating on every component of the reduced
curve \(R/(a)\), so that
\(A_0=k[[x,a]]\subset R\) is finite. Since \(R\) is
Cohen--Macaulay, it is free of a fixed rank \(d_0\) over \(A_0\).
For \((n,p)=1\), set
\[
 A_n=k[[x,s]],\qquad a=s^n,\qquad R_n=R\otimes_{A_0}A_n.
\]
The ring \(R_n\) is Cohen--Macaulay and regular in codimension
one: away from \(a=0\) the extension is étale, and at its generic
points the equation is a tame root of a uniformizer. It is
therefore normal, and it is local with residue field \(k\).
Take \(n\) large enough to kill the original divisorial inertia.
The pulled-back local system extends over the punctured spectrum
of \(R_n\); its reflexive unit lattice \(E_n\) is free over
\(A_n\) of rank \(d_0r\).

The fixed Jacobian and Noether-different ideal constructed in
Theorem~\ref{c4agbasic27:570} supplies an integer \(K\),
independent of \(n\) and \(r\), such that
\[
          x^K\operatorname{coker}(F_{R_n}^*E_n\to E_n)=0. \tag{2}
\]
Here one uses the containment of the fixed ideal in the
\emph{sum} of Noether differents. Multiplication by such an
element factors the identity of every maximal Cohen--Macaulay
module through a free module, and its \(p\)-th power kills the
ordinary-to-reflexive Frobenius defect. This is the factorization
argument of Iyengar--Takahashi, followed by the reflexive-hull
calculation in Langer's Lemma 1.8. It does not assert that test
ideals commute with the Kummer base change.

Consider relative Frobenius
\(\alpha:F_{A_0}^*R\to R\), between free \(A_0\)-modules,
and let \(h(x,a)\) be its determinant. The separating choice
of \(x\) makes relative Frobenius an isomorphism at the generic
points of \(a=0\), so \(h(x,0)\ne0\). Its adjugate kills
the relative cokernel; after \(a=s^n\) the same assertion
uses \(h(x,s^n)\). Let \(B\) be the square matrix of
\[
 F_{A_n}^*E_n\longrightarrow F_{R_n}^*E_n\longrightarrow E_n.
\]
Combining the relative calculation with (2) gives
\(x^Kh(x,s^n)\operatorname{coker}B=0\). Consequently
\(x^KhB^{-1}\) has integral entries.

Put \(h_0=\operatorname{ord}_x h(x,0)\). Modulo \(s^{np}\),
the inverse of \(h(x,s^n)\) is the finite geometric expansion
in \(s^n\) of its nonzero constant term; it has at most \(p\)
terms and denominator bounded by \(x^{ph_0}\), up to a unit.
For one fixed \(L\), for instance \(K+ph_0\) after enlarging
it for the chosen unit convention,
\[
 B^{-1}\bmod s^{np}\ \in\
 x^{-L}\operatorname{Mat}_{d_0r}(A_n/(s^{np})).           \tag{3}
\]
This estimate is independent of the size of the matrix.

Choose a homogeneous \(A_n\)-basis of \(E_n\), by lifting a
homogeneous basis modulo \((x,s)\) and applying Nakayama.
On invariants, the map
\(F_{A_0}^*E\to(F_{A_n}^*E_n)^{\mu_n}\) is diagonal with
entries \(a^{c_j}\) from (1). Its quotient \(T_{\rm diag}\)
is free over \(k[[x]]\), of rank at most \((p-1)d_0r\).
The map induced by \(B\) sends this quotient to \(\mathcal T\)
and is an isomorphism after inverting \(x\). Its kernel is
zero because \(T_{\rm diag}\) is free. Purity makes
\(\mathcal T\) torsion-free over \(k[[x]]\), and implies
\(a^{p-1}\mathcal T=0\) from the generic calculation.
Using (3) modulo \(a^p\), and taking the exact \(\mu_n\)
invariants, therefore gives
\[
 T_{\rm diag}\subset\mathcal T\subset x^{-L}T_{\rm diag},
 \qquad
 \operatorname{length}_{k[[x]]}(\mathcal T/T_{\rm diag})
                    \le L(p-1)d_0r.                     \tag{4}
\]

Choose a single generic filtration by boundary component,
character and \(a\)-layer, and intersect it with both lattices.
Additivity of length shows that the sum of the indices of
\emph{all} corresponding graded lattices equals the length
in (4). If \(\overline R_0\) is the normalization of
\(R/(a)\), a quotient of normalized spans is a quotient of
\(\overline R_0\otimes_{k[[x]]}(L_1/L_0)\). Normalization
therefore multiplies the total bound by at most the fixed rank
of \(\overline R_0\) over \(k[[x]]\). There is no additional
factor for the number of characters or the coefficient rank.
This proves a summed \(O(r)\) bound at every point of \(\Sigma\).

\emph{The Euler characteristic of the boundary cokernel.}
Let \(P_{ij}\) be the descended whole-character bundles on
\(\overline D_i\) just constructed. The generic Frobenius
maps, extended with the fixed conductor and transition divisors,
are injections
\[
 F^*P_{ij}\longrightarrow
       P_{i,pj\bmod n}(B_i+c_jN_i),                      \tag{5}
\]
where \(B_i\) is fixed. Their ranks agree along the
multiplication-by-\(p\) orbits. The maximal-slope inequality
on a smooth curve gives
\[
 p\mu_{\max}(P_{ij})
       \le\mu_{\max}(P_{i,pj\bmod n})+C_i,
\]
with fixed \(C_i\), since \(0\le c_j\le p-1\).
Iterating around a character orbit yields
\(\mu_{\max}(P_{ij})\le C_i/(p-1)\), with no orbit-length
factor. The same bound, enlarged by fixed normal-line twists,
holds for all the finitely many layers in (1). Curve
Riemann--Roch bounds the Euler characteristic of each such
bundle above by a fixed constant times its rank. The sum of
these ranks is at most \((p-1)r\) on each fixed component.
Finally (4), the conductor comparison, and the one-filtration
argument bound the sum of the positive corrections at
\(\Sigma\). We obtain
\[
                         \chi(S,\mathcal T)\le C r.       \tag{6}
\]

\emph{Coherent cohomology of the canonical lattice.}
The first Chern class identity
\[
                  (1-p)c_1(E)=[\mathcal T]_1
\]
and (1) bound \(K_S\cdot c_1(E)\) in absolute value by
\(Cr\). The rank-linear Riemann--Roch error and the Frobenius
scaling of the second Chern character give
\[
 \chi(S,\mathcal T)
   =-(p^2-1)\operatorname{ch}_2(E)
          +\frac{p-1}{2}K_S\cdot c_1(E)+O(r).
\]
By (6), \(\operatorname{ch}_2(E)\ge-Cr\), and another
application of Riemann--Roch gives \(\chi(S,E)\ge-C'r\).
The constants depend only on the fixed surface and boundary.

For completeness the endpoint bounds continue to hold for
these lattices, although their Frobenius maps are no longer
isomorphisms along \(D\). The generic exponents (1) show
that the ideal \(\mathcal O_S(-(p-1)D)\), multiplied by
the ideal generated by the \(p\)-th powers of elements of
a fixed stable-MCM factorization ideal at the singular points,
sends \(E\) into the ordinary Frobenius image. Principalize
this fixed ideal on a smooth projective resolution \(Y\to S\).
For \(F=\pi^{[*]}E\) there is a fixed effective divisor \(A\)
with generically invertible injections
\[
                        F(-A)\longrightarrow F_Y^*F
                                     \longrightarrow F.
\]
The slope, restriction and duality argument in
Proposition~\ref{c4agbasic27:573}, applied to one fixed smooth
very ample curve and to \(\pi^{[*]}\omega_S\), gives
\(h^0(S,E)\le C_0r\) and \(h^2(S,E)\le C_2r\).
Together with the lower bound on \(\chi\), this proves
\[
                          h^1(S,E)\le C_1r.              \tag{7}
\]
Thus the boundary argument has supplied every extra input
needed beyond the endpoint proof already given there.

\emph{\'Etale cohomology and the local images.}
On the small étale site of \(S\), with \(j:U\hookrightarrow S\),
\[
 0\longrightarrow j_*M\longrightarrow E
       \xrightarrow{\varphi-1}E\longrightarrow0.          \tag{8}
\]
For surjectivity at a strict stalk, choose finitely many
generators of \(E\). The equation on them is
\(Cz^{[p]}-z=b\), with Jacobian \(-I\). Over the separably
closed residue field this additive étale map of affine space
has open subgroup image, hence is surjective; Hensel lifting
gives a solution. No freeness at the singular point is needed.
On the finite normal cover, Frobenius-fixed functions are
locally constant \(\mathbf F_p\)-valued functions extending
across the boundary. Taking kernels and then invariants
identifies the kernel with \(j_*M\), without claiming
exactness of invariants for the possibly wild group \(G\).

The same additive argument makes \(\varphi-1\) surjective
on \(H^0(S,E)\). Hence (8) injects \(H^1(S,j_*M)\) into
\(H^1(S,E)^{\varphi=1}\). Fixed vectors independent over
\(\mathbf F_p\) are independent over \(k\), by subtracting
the Frobenius transform of a shortest normalized relation.
Equation (7) therefore bounds \(H^1(S,j_*M)\) by \(C_1r\).

Apply the degree-one Leray sequence only to the classes
inflated from \(H^1(Q,M)\). Their finite torsors, together
with the representation, still have monodromy through \(Q\).
At a smooth point of a smooth boundary divisor the local
classes vanish: strict-local tame inertia is pro-prime-to-\(p\),
whose positive cohomology on finite \(\mathbf F_p\)-modules
vanishes. Their local images are consequently supported on
the fixed set \(\Sigma\). Theorem~\ref{c4agbasic27:570}
bounds each such tame image by a fixed constant times \(r\),
using one Kummer denominator for the representation and
torsor and the uniform invariant-Matlis bound. At isolated
omitted points use Proposition~\ref{c4agbasic27:569}.
The strict henselizations have residue field \(k\), so the
completion comparisons there apply. This argument concerns
these tame images, not all of \(R^1j_*M\), which can contain
additional wild classes. Inflation and Leray now prove the
required bound in characteristic \(p\).

Restriction of scalars gives the identical constant for any
finite field of characteristic \(p\). For other characteristics,
Proposition~\ref{c4agbasic27:568} gives the bound from its fixed
original-boundary conductor and the uniform Betti theorem.
Shapiro's lemma applied to the induced module proves the
open-subgroup estimate. Finally the elementary lifting and
compactness argument for finite solvable quotients proved in
Proposition~\ref{c4agbasic27:573} gives the prosolvable conclusion.
\end{proof}

\begin{proposition}[Infinitesimal Picard kernels and differential torsor invariants]\label{c5agbasic28:587}
Let \(Y\subset X\) be an effective Cartier divisor over a field, with \(H^0(X,\mathcal O_X)\to H^0(Y,\mathcal O_Y)\) an isomorphism. The tangent kernel of Picard restriction is \(H^1(X,\mathcal O_X(-Y))\). For smooth schemes over a perfect field of characteristic \(p>0\), the natural map \(H^1_{\mathrm{fppf}}(X,\alpha_p)\to H^0(X,\Omega_X^1)\) is injective and compatible with restriction; hence injectivity on global one-forms forces injectivity on these torsors. Consequently a configuration combining smoothness, isomorphism on global one-forms and noninjective \(\alpha_p\)-restriction cannot occur. This detects a conflict in the simultaneous conditions cited from Cotner--Zavyalov Example 3.4.6(ii), without turning an infinitesimal tangent class into a nonzero geometric Picard point: \(\alpha_p(k)=0\) while \(\alpha_p(k[\epsilon]/\epsilon^2)\) contains \(\epsilon\).
\end{proposition}
\begin{proof}
The infinitesimal Picard functor has tangent space
\(H^1(X,\mathcal O_X)\): a line bundle trivial modulo
\(\epsilon\) is described by transition functions
\(1+\epsilon a_{ij}\), and changing local trivializations changes
the additive cocycle \((a_{ij})\) by a coboundary. This description
is functorial in \(X\). The cohomology sequence of
\[
0\longrightarrow\mathcal O_X(-Y)\longrightarrow\mathcal O_X
 \longrightarrow\mathcal O_Y\longrightarrow0
\]
and the assumed isomorphism in degree zero therefore identify the
tangent kernel with \(H^1(X,\mathcal O_X(-Y))\).

The torsor injection is the height-one flat-cohomology description
of Artin and Milne \cite[Section 2, Proposition 2.4 and its proof,
pp. 116--118]{C5B28ArtinMilne}. Here is an explicit construction
of the needed special case.
The sequence of fppf sheaves
\[
0\longrightarrow\alpha_p\longrightarrow\mathbb G_a
 \xrightarrow{F}\mathbb G_a\longrightarrow0,
\qquad F(a)=a^p,
\]
is exact: adjoining a root of a monic polynomial \(T^p-a\)
is a finite faithfully flat cover. The comparison for quasi-coherent
cohomology, \cite[Tag 03DW, Proposition 35.9.3]{Stacks}, implies that
the extended \(\mathbb G_a\)-torsor is trivial on affine opens.
Consequently an \(\alpha_p\)-torsor has, on an affine open covering,
equations \(z_i^p=f_i\) and transition functions
\(z_j=z_i+g_{ij}\), where
\(f_j-f_i=g_{ij}^p\). The forms \(df_i\) agree on overlaps.
Changing a local presentation replaces \(f_i\) by
\(f_i+h_i^p\), so the glued form is well-defined. Addition of torsors
adds the forms, and pullback of torsors pulls them back.

If the glued form is zero, choose the affine opens to be integral
and normal, as is possible on a smooth scheme. In the fraction
field, \(df_i=0\) implies \(f_i=h_i^p\), by
\cite[Tag 031W, Lemma 10.158.2]{Stacks}; its hypothesis that the
base field is perfect is satisfied. The element \(h_i\) is integral
over the affine coordinate ring and belongs to that ring by
normality. Since the scheme is reduced, the equality
\((h_j-h_i-g_{ij})^p=0\) gives
\(h_j-h_i=g_{ij}\). The local sections \(z_i=h_i\) thus glue to a
section of the torsor. This proves injectivity, without assuming
that Frobenius is onto the global functions of an arbitrary smooth
scheme. The commuting restriction square proves the consequence
for global one-forms.

For the cited comparison, Cotner and Zavyalov's
Example 3.3.6 starts with a smooth projective geometrically connected
ambient scheme over a perfect field and an ample Cartier divisor
with the same constant field and nonzero negative-divisor
\(H^1\). Its proof constructs a nonzero Frobenius-nilpotent class in
the restriction kernel, and hence a nonzero
\(\alpha_p\)-torsor in that kernel. Example 3.4.6(ii) additionally
assumes a smooth divisor and an isomorphism on global one-forms;
its footnote leaves existence of such pairs open
\cite[Examples 3.3.6 and 3.4.6(ii), including their proofs]
{C4CotnerZavyalov2024}. The natural injection just proved shows that
these simultaneous additional assumptions are impossible.
The conditional conclusion in that example is consequently vacuous;
this comparison does not contradict its part (i) or the paper's
Lefschetz theorems. Finally, a field has no nonzero nilpotent element,
so \(\alpha_p(k)=0\), while \(\epsilon^p=0\) in
\(k[\epsilon]/(\epsilon^2)\). A nonzero tangent class is therefore
not a nonzero geometric point of this infinitesimal group scheme.
\end{proof}

\begin{proposition}[The root stack carried by a Kummer ramification datum]\label{c5agbasic28:589}
Let \(D_1,\ldots,D_m\) be effective Cartier divisors on \(S\), and let
\(n_i\) be positive integers invertible on \(S\), as imposed in 29/200--201.
The ramification datum of Example 2 has, over every étale \(T\to S\),
the category of representable finite étale covers of the iterated
root stack
\[
 \mathcal X_T=
 \sqrt[n_1]{(T,D_{1,T})}\times_T\cdots\times_T
 \sqrt[n_m]{(T,D_{m,T})}.
\]
Its realization sends a cover to its coarse space over \(T\).
The gerbe of roots of the line bundles \(\mathcal O(D_i)\) alone is
not this root stack: the equations and the represented Kummer schemes
in the manuscript retain the divisor sections, which are essential.
The root stack parametrizes line bundles with sections whose \(n_i\)th tensor powers are identified with \((\mathcal O_T(D_{i,T}),s_{D_{i,T}})\), including its canonical divisor section.
\end{proposition}
\begin{proof}
The description of a root stack as roots of a line
bundle together with its section is Cadman's Definition 2.2.1 and
Remark 2.2.2; his Definition 2.2.4 and Remark 2.2.5 give iteration
\cite{C5B28Cadman}. We check the comparison with the particular
manuscript datum, including its realization.

Work on an affine étale open \(T=\operatorname{Spec}A\) where the
divisors have equations \(a_i\). Put
\[
 W=\operatorname{Spec}A[t_1,\ldots,t_m]/
       (t_i^{n_i}-a_i\mid1\leq i\leq m),\qquad
 H=\prod_{i=1}^m\mu_{n_i}.
\]
The group acts by scaling the root coordinates, and
\(\mathcal X_T=[W/H]\). This follows by trivializing the root line
bundles; conversely, the associated character line bundles on
\([W/H]\), with the functions \(t_i\), give the universal roots.
It is the explicit chart of \cite[Lemma 2.3.1 and
Example 2.4.1]{C5B28Cadman}. The integers \(n_i\) are invertible,
so \(H\) is finite étale.

Pullback along the atlas \(W\to[W/H]\) identifies representable
finite étale covers of \([W/H]\) with finite étale schemes over
\(W\) endowed with compatible \(H\)-action. Indeed, the atlas
groupoid is \(H\times W\rightrightarrows W\), and its descent
isomorphism is exactly such an action, with the group law being
the descent cocycle. Effective descent for finite étale morphisms
then gives the converse, including morphisms of covers. This is
precisely the equivariant-cover category used for the represented
Kummer scheme in manuscript cote 29, sheets 200--201
\cite{GrothCote29}.

For a change of equation \(b_i=a_i\xi_i^{n_i}\), the chart map is
\(t_i\mapsto\xi_i t_i\). These maps compose by multiplication of
the \(\xi_i\), which is the change-of-equations groupoid in
Example 2 of those sheets. Thus the local equivalences respect
the specified gluing and give the claimed category for every
étale \(T\to S\). The reference is to the whole ramification datum,
including its represented Kummer schemes, rather than only to
the associated gerbe of the auxiliary groupoid.

A local equivariant cover \(V\to W\) has quotient stack
\([V/H]\), whose coarse space is the finite quotient \(V/H\).
For completeness, write \(V=\operatorname{Spec}B\) on the
chosen affine chart. The ring \(B\) is finite as an \(A\)-module,
since \(V\to W\to T\) is finite. The action of the
diagonalizable group \(H\) grades \(B\) by
\(\prod_i\mathbb Z/n_i\mathbb Z\); its invariant ring
\(B^H\) is the degree-zero direct summand. It is consequently
a finite \(A\)-module, without any Noetherian hypothesis on
\(A\), so \(V/H=\operatorname{Spec}B^H\) is finite over
\(T\). The manuscript's realization is this same colimit of
the action groupoid. It therefore glues to the coarse-space map over \(T\).
Cadman's coarse-space statement for the root stack itself is
\cite[Corollary 2.3.7 and proof]{C5B28Cadman}.

There is a specified forgetful morphism
\[
 \mathcal X_T\longrightarrow
 \prod_{i=1}^{m}{}_T\sqrt[n_i]{\mathcal O_T(D_{i,T})},
 \qquad
 (L_i,s_i,\phi_i)_i\longmapsto(L_i,\phi_i)_i,
\]
where the right side is the product over \(T\) of the gerbes
of roots of the indicated line bundles. Here
\(\phi_i:L_i^{\otimes n_i}\xrightarrow{\sim}
\mathcal O_T(D_{i,T})\) sends \(s_i^{\otimes n_i}\) to
the canonical divisor section on the left. On
\(T^\circ=T\setminus\bigcup_iD_{i,T}\), that section
canonically trivializes \(\mathcal O_T(D_{i,T})\), and the
nonvanishing \(s_i\) trivializes \(L_i\). Thus
\(\mathcal X_T|_{T^\circ}=T^\circ\), and the forgetful
morphism restricts to the section of the product gerbe defined
by those trivial roots. The gerbe still has the root-scaling
inertia \(\prod_i\mu_{n_i}\) along that section. These two stacks
are consequently different in general; when all root orders
are one, both constructions reduce to the base. This explains
why retaining the divisor sections is indispensable.
\end{proof}

\begin{proposition}[Lower semicontinuity of rectified depth on the fibers]\label{c5agbasic29:604}
Let \(f:X\to Y\) be locally of finite presentation and \(\mathcal F\) a finitely presented module flat over \(Y\). For \(x\in X_y\) define \(d(x)=\operatorname{depth}_{\mathcal O_{X_y,x}}((\mathcal F_y)_x)+\dim\overline{\{x\}}^{X_y}\), taking the depth of the zero stalk to be \(+\infty\). For every integer \(a\), the set \(\{x:d(x)\ge a\}\) is open in \(X\). The related equidimensional \((S_k)\)-openness assertion of IV 12.1.1(iv) has the qualification \(k\ge1\).
\end{proposition}
\begin{proof}
The assertion is local on \(X\) and on the base.
Indeed, in a scheme locally of finite type over a field,
the dimension of the closure of a point equals the
transcendence degree of its residue field; this is
unchanged on restricting to an open neighborhood
of that point.
After restricting to affine neighborhoods, embed \(X\)
as a closed subscheme of \(Z=\mathbb A^n_Y\), and
write \(i:X\hookrightarrow Z\). The module
\(\mathcal M=i_*\mathcal F\) is finitely presented
over \(\mathcal O_Z\): a finite presentation over
the finitely presented quotient defining \(X\)
gives one over the polynomial algebra. It remains
flat over \(Y\). The morphism \(Z\to Y\) is flat
and of finite presentation.

For \(x\in X_y\), put \(C=\mathcal O_{Z_y,x}\),
\(h=\dim C\), and \(M=\mathcal M_{y,x}\).
The ring \(C\) is a regular local ring, with
\(h\leq n\). Since \(X_y\hookrightarrow Z_y\)
is closed, the closures of \(x\) in these two
spaces have the same dimension, namely \(n-h\).
The depth of \(M\) over \(C\) is its depth
over the quotient \(\mathcal O_{X_y,x}\):
a sequence and its images act by exactly the
same multiplications, so the regular-sequence
conditions coincide. For \(M\ne0\), the
Auslander--Buchsbaum formula therefore gives
\[
 d(x)=\operatorname{depth}_C M+n-h
     =n-\operatorname{pd}_C M.                       \tag{1}
\]
This is also the regular-ambient calculation
of rectified depth in
\cite[IV, Definition 10.8.1 and Lemma 10.8.3,
with its complete proof]{EGAIVthree}.
The finite projective dimension here is at most \(h\).

For completeness, the vanishing test needed in
(1) detects the projective dimension exactly.
Let \(r=\operatorname{pd}_C M\). A minimal finite
free resolution of a nonzero finite module over
the regular local ring \(C\) has a nonzero last
term in degree \(r\); the matrices of its
differentials have entries in the maximal ideal.
After applying \(\operatorname{Hom}_C(-,C)\),
the last cokernel is nonzero by Nakayama's
lemma. Hence
\[
 \operatorname{Ext}^r_C(M,C)\ne0,\qquad
 \operatorname{Ext}^j_C(M,C)=0\quad(j>r).             \tag{2}
\]
For \(r=0\), the assertion is the nonvanishing
of the dual of a nonzero finite free module.
Consequently, for every integer \(a\),
\[
 d(x)\geq a
 \quad\Longleftrightarrow\quad
 \operatorname{Ext}^j_C(M,C)=0
 \text{ for every }j\in\{0,\ldots,n\}
 \text{ with }j>n-a.                               \tag{3}
\]
If \(M=0\), all the groups vanish and the
left side holds by the specified convention.
Thus (3) includes the zero stalk, \(a\leq0\),
and \(a>n\), without an exceptional case.

Apply the relative Ext-vanishing openness theorem
\cite[IV, Corollary 12.3.4 and its complete proof,
using Propositions 12.3.2--12.3.3]{EGAIVthree}
to \(Z\to Y\), \(\mathcal M\), and \(\mathcal O_Z\).
Its hypotheses are exactly satisfied: the
morphism is flat and locally of finite presentation,
and both modules are finitely presented and
flat over the base. For each of the finitely
many indices in (3), the locus where the
corresponding fiber Ext stalk vanishes is open
in \(Z\). Their intersection, restricted to
\(X\), is the required open set. This theorem
does not impose a Noetherian hypothesis on \(Y\).
Its proof constructs finite-rank free resolutions
after flat Noetherian approximation and applies
openness of fiber homology vanishing; these are the results cited and used here.

This proof supplies the Ext argument suggested
in the typescript
\cite[cote 100, scan 44, footer 43]{GrothCote100}. It also avoids the assertion
in the printed proof of EGA IV 12.1.3 that the
support components through a chosen generalization
must coincide with those through the specialized
point. That assertion is not valid in general. The openness conclusion itself
has just been proved with the original hypotheses.

Finally, the qualification \(k\geq1\) belongs
to the distinct assertion EGA IV 12.1.1(iv),
as specified by errata list 3. It does not impose
a restriction on the integer \(a\) here and
does not alter the fiber in the definition
of \(d(x)\).
\end{proof}

\begin{theorem}[Relative sections of group extensions via factor sets and cocycles]\label{c5agbasic30:618}
Let \(1\to H\to E\xrightarrow{q}\Gamma\to1\) be an extension of groups, or of topological groups in the continuous version. A section is a group homomorphism splitting \(q\). The solution groupoid below has sections extending a fixed partial section as objects, and conjugations by elements of \(H\) preserving that partial section as morphisms. Fix a subgroup \(\pi\subset\Gamma\) and a section
\(\alpha_0:\pi\to E|_\pi\), where \(E|_\pi=q^{-1}(\pi)\).  Choose an arbitrary set-theoretic lift
\(s:\Gamma\to E\) extending \(\alpha_0\), and put
\[
 \theta_\gamma(h)=s(\gamma)h s(\gamma)^{-1},\qquad
 t(\gamma,\delta)=s(\gamma)s(\delta)s(\gamma\delta)^{-1}\in H.
\]
No homomorphism or continuous lift is assumed in making this choice.
The whole solution groupoid, including the possibility that it is empty,
is the groupoid of functions \(c:\Gamma\to H\) satisfying
\[
 c|_\pi=1,\qquad
 c(\gamma)\theta_\gamma(c(\delta))t(\gamma,\delta)
       =c(\gamma\delta),
\]
modulo the action
\(c(\gamma)\mapsto h c(\gamma)\theta_\gamma(h^{-1})\)
of \(H^\pi=Z_H(\alpha_0(\pi))\).
In the topological case require that
\(\gamma\mapsto c(\gamma)s(\gamma)\) be continuous; if \(s\) is
continuous this is equivalent to continuity of \(c\).
Thus existence itself is expressed by explicit equations from the given
extension, without choosing a solution in advance.

If an extending section \(\alpha:\Gamma\to E\) exists, let
\(\gamma\cdot h=\alpha(\gamma)h\alpha(\gamma)^{-1}\) be the resulting action
on \(H\).  Then the groupoid of extending sections, with conjugations that
preserve \(\alpha_0\), is
\[
 \bigl[Z^1(\Gamma,H;\pi)/H^\pi\bigr],
 \quad
 Z^1(\Gamma,H;\pi)=
 \{c:\Gamma\to H:\ c(\gamma\delta)=c(\gamma)
       (\gamma\cdot c(\delta)),\ c|_\pi=1\}.
\]
Here \(h\in H^\pi\) acts by
\(c(\gamma)\mapsto h c(\gamma)(\gamma\cdot h^{-1})\).
If \(\pi\) is normal, this groupoid is canonically
\([Z^1(\Gamma/\pi,H^\pi)/H^\pi]\); its set of isomorphism classes is
\(H^1(\Gamma/\pi,H^\pi)\).  The identifications depend on the reference
section \(\alpha\); changing it twists the coefficient action.
\end{theorem}
\begin{proof}
Every set-theoretic lift \(\beta\) of \(\Gamma\) into \(E\)
is uniquely \(\beta(\gamma)=c(\gamma)s(\gamma)\). Multiplying
two such values gives
\[
 \beta(\gamma)\beta(\delta)
 =c(\gamma)\theta_\gamma(c(\delta))
       t(\gamma,\delta)s(\gamma\delta).
\]
Hence \(\beta\) is a homomorphism precisely when the displayed
factor-set equation of the statement holds. Its restriction
to \(\pi\) is \(\alpha_0\) precisely when \(c|_\pi=1\).
Conjugating \(\beta\) by \(h\in H\) changes \(c(\gamma)\) to
\(h c(\gamma)\theta_\gamma(h^{-1})\). This conjugation preserves
the fixed restriction if and only if
\(h\in Z_H(\alpha_0(\pi))\). Thus the correspondence identifies
objects, every conjugating morphism, and every automorphism.
It also identifies empty solution groupoids. In the continuous
case it imposes exactly continuity of \(cs\); continuity of
\(c\) is equivalent only when \(s\) is continuous. Changing
the auxiliary set lift merely rewrites the same \(\beta\),
so introduces no existence assumption or extra objects.

If a reference section \(\alpha\) exists, take \(s=\alpha\).
Then \(t=1\), and conjugation by \(\alpha\) is a genuine
action of \(\Gamma\) on \(H\). The equations become precisely
the relative cocycle equations, with the indicated action of
\(H^\pi\). In the continuous version the reference section,
like the other sections under consideration, is continuous.

Suppose now that \(\pi\) is normal. For \(n\in\pi\), a
relative cocycle satisfies
\[
 c(\gamma n)=c(\gamma),\qquad
 c(n\gamma)=n\cdot c(\gamma).
\]
But \(n\gamma=\gamma(\gamma^{-1}n\gamma)\), so the first
identity also makes the left side of the second equal to
\(c(\gamma)\). Every value of \(c\) therefore lies in
\(H^\pi\), and \(c\) is constant on cosets. The action of
\(\Gamma\) on \(H^\pi\) factors through \(\Gamma/\pi\):
normality preserves the centralizer and \(\pi\) acts trivially
there. The descended function is a cocycle, and inflation
is its inverse construction. Both operations preserve every
conjugating element of \(H^\pi\), not just isomorphism classes.
For topological groups the quotient map is open, and the
quotient topology gives exactly continuity of the descended
cocycle. This proves the quotient groupoid and its
\(H^1\) set of classes. Replacing \(\alpha\) by another
reference section changes the action by the corresponding
inner cocycle twist, so the stated dependence is retained.

The original references are Serre's Chapter~I, Sections~5.1 and~5.3 \cite{C5B30SerreGC2002};
compare Conrad's Lemma~7.1.1 for the cocycle and conjugacy calculation \cite{C5B30Conrad2014}. The
arbitrary relative factor-set formulation and its continuity
conditions are proved in full above.
\end{proof}

\begin{corollary}[Cyclic extension classes and twisted-conjugacy stabilizers]\label{c5agbasic30:620}
Let \(1\to H\to E\to\Gamma\to1\) be a group extension, let \(\pi\triangleleft\Gamma\) with \(\Gamma/\pi\simeq\mathbb Z\), and fix a section \(\alpha_0\) over \(\pi\) that has an extending section \(\alpha\) over \(\Gamma\). Put \(H^\pi=Z_H(\alpha_0(\pi))\), and identify this group with \(G'_L(L)\), the group of \(L\)-rational points of a specified group \(G'_L\) over a field \(L\). Let \(\sigma\) be the automorphism induced by the action of \(1\in\mathbb Z\) through \(\alpha\). Then the extending sections, up to conjugations preserving \(\alpha_0\), are classified by the \(\sigma\)-conjugacy classes \(G'_L(L)/(b\sim hb\sigma(h)^{-1})\). The automorphism group of the object represented by \(b\) is \(\{h\in G'_L(L):hb=b\sigma(h)\}\). This description uses the chosen reference section \(\alpha\).
\end{corollary}
\begin{proof}
Use the reference section to identify the relative section
groupoid with cocycles of \(\Gamma/\pi\) in \(H^\pi\), with
conjugators \(H^\pi\), as in
Theorem~\ref{c5agbasic30:618}. In particular this equivalence
retains all morphisms and automorphism groups. Write
\(K=H^\pi=G'_L(L)\) and identify the quotient with \(\mathbb Z\).

For any \(b\in K\), the element \((b,1)\) in the semidirect
product \(K\rtimes_\sigma\mathbb Z\) determines a unique
homomorphism from \(\mathbb Z\). Write its value as
\((c(n),n)\). The multiplication law says exactly
\(c(n+m)=c(n)\sigma^n(c(m))\), so every \(b\) gives a cocycle.
Explicitly
\[
 c(0)=1,\qquad
 c(n)=b\sigma(b)\cdots\sigma^{n-1}(b)\quad(n>0),\qquad
 c(-n)=\sigma^{-n}(c(n)^{-1})\quad(n>0).
\]
These formulas also prove uniqueness from \(c(1)=b\).
Conjugating a cocycle by \(h\in K\) changes its value at
\(1\) to \(h b\sigma(h)^{-1}\). Its stabilizer consists
exactly of the \(h\) satisfying \(h b=b\sigma(h)\), as
asserted. The coefficient action \(\sigma\) is the one
induced by the chosen \(\alpha\); no reference-independent
identification is claimed. Compare
\cite{C5B30SerreGC2002,C5B30Conrad2014}.
\end{proof}

\begin{proposition}[Proper free action maps are closed immersions (special case of Stacks 04XV)]\label{c5agbasic30:621}
Let \(G/S\) act on \(X/S\), and let \(j:G\times_S X\to X\times_S X\) be \(j(g,x)=(gx,x)\). If \(j\) is proper and a monomorphism, then it is a closed immersion. Thus the historical convention calling a closed immersion free is recovered by the modern condition that the action is both proper and free, with free meaning that \(j\) is a monomorphism. Trivial stabilizers on geometric points alone do not imply the action graph is a monomorphism.
\end{proposition}
\begin{proof}
For any test scheme \(T\), the fiber of \(j(T)\) over a pair
\((y,x)\) consists of the group elements carrying \(x\) to \(y\).
If two such elements \(g,h\) occur, their quotient \(h^{-1}g\)
fixes \(x\). Thus triviality of the stabilizer functor on every test
scheme is exactly the assertion that \(j\) is a monomorphism. The
proper-monomorphism theorem gives that a proper monomorphism of
schemes is a closed immersion; this is EGA~IV, 18.12.6, or Stacks
Tag~04XV \cite{EGAIV,Stacks}. Conversely, every closed immersion is
proper and a monomorphism. This proves the claimed equivalence of
the two conventions.

For the last assertion take a field \(k\) of characteristic
\(p>0\), and let \(\mathbb G_m\) act on \(\mathbb G_m\) by
\(\lambda\cdot x=\lambda^p x\). Its stabilizer at every geometric
point is the group scheme \(\mu_p\), whose only point over an
algebraically closed field is the identity. But with
\(T=\operatorname{Spec}(k[\epsilon]/(\epsilon^p))\), the element
\(1+\epsilon\) is a nonidentity element of \(\mu_p(T)\). It fixes
the section \(x=1\), so \(j(T)\) is not injective. Geometric points
alone therefore miss the infinitesimal stabilizer.

The typed Definition~0.8(iv) in the Mumford GIT typescript calls
the closed-immersion condition free. The insertion of
``monomorphism'' and the marginal ``proper and free'' amendment
are handwritten and are not assigned an author here
\cite[physical image~010, typed folio~0.15]{GrothCote100}.
\end{proof}

\begin{proposition}[Properness of a linearizable multiplicative-group action]\label{c5agbasic30:622}
Let \(k\) be a field, and let \(X\) be a separated scheme of finite type over \(k\) with a \(\mathbb G_m\)-action admitting an equivariant immersion into a projective space carrying a linear \(\mathbb G_m\)-action. The action map \(\mathbb G_m\times X\to X\times X\) is proper if and only if its geometric orbit relation is closed and all geometric stabilizers have dimension zero.
\end{proposition}
\begin{proof}
Write \(j(\lambda,x)=(\lambda x,x)\). If \(j\) is proper,
its image remains closed after every extension of the ground
field, and its fibers are proper. A positive-dimensional closed
subgroup of \(\mathbb G_m\) over an algebraically closed field is
\(\mathbb G_m\) itself, which is not proper. This proves necessity.

For sufficiency, use the valuative criterion for the separated
finite-type morphism \(j\): the DVR form of EGA~II,7.3.8 applies,
because all schemes in question are of finite type over a field
\cite[7.3.8--7.3.9]{c2ag05EGAII}. Consider a DVR \(R\), with
uniformizer \(\pi\), fraction field \(K\), and a test diagram
specified by sections \(x,y\in X(R)\) and
\(\lambda\in K^\times\) such that \(y_K=\lambda x_K\).
The linear representation of the split torus \(\mathbb G_m\)
is a direct sum of integer-weight spaces, over \(k\) itself.
Choose homogeneous coordinates with weights \(w_i\). Write
\(\lambda=u\pi^n\), where \(u\in R^\times\). Replacing \(x\)
by \(ux\) absorbs \(u\). If \(n=0\), the parameter extends to
\(R^\times\), and the required lift exists. If \(n<0\), interchange
\(x\) and \(y\) and replace \(\lambda\) by its inverse. It remains
to exclude \(n>0\).

Since invertible modules over a local ring are free, write the
projective coordinates of \(x\) as \((v_i)\), with \(v_i\in R\)
and at least one unit. Set
\[
 a=\min_{v_i\ne0}\bigl(\operatorname{val}(v_i)+nw_i\bigr).
\]
The unique extension of \(\lambda x_K\) to projective space is
represented by \((\pi^{-a}\pi^{nw_i}v_i)_i\); it equals \(y\)
because projective space is separated. Let \(I\) and \(J\) be
the supports of the reductions of \(x\) and \(y\), respectively.
For \(i\in I\) and \(j\in J\),
\[
 w_i\ge a/n,\qquad w_j\le a/n.
\]
After passing to an algebraic closure of the residue field, the
two reduced points belong to the same orbit. Indeed the generic
pair belongs to the orbit relation, its specialization belongs
to that closed geometric relation, and nonemptiness of the
action-map fiber is preserved by field extension. A diagonal
torus action preserves the support of homogeneous coordinates,
so \(I=J\). Every weight occurring in this common support must
therefore equal \(a/n\). Such a projective point is fixed by the
whole torus, contradicting the assumed zero-dimensional
geometric stabilizers. Thus \(n=0\) in every test. Existence and
uniqueness in the valuative criterion prove properness.

The entire equivalence is already stated as Lemma~0.5 in the
Mumford typescript. The available leaf contains its statement
and the beginning of a valuative proof; its continuation is
not claimed read. The full coordinate calculation above supplies
the proof under the exact hypotheses here
\cite[physical image~014, typed folio~0.19]{GrothCote100}.
\end{proof}

\begin{proposition}[Constant stabilizer dimension makes orbits closed]\label{c5agbasic30:623}
Let an algebraic group \(G\) act on an algebraic scheme \(X\) over an algebraically closed field. For every point \(x\), \(\dim(Gx)+\dim G_x=\dim G\). If the dimension of the stabilizer is locally constant on \(X\), then every geometric orbit is closed. For the closedness of a single geometric orbit it suffices that the stabilizer dimension be constant on its closure.
\end{proposition}
\begin{proof}
First take a geometric point and work over its algebraically
closed residue field. Over a perfect field the reduced subgroup
\(G_{\mathrm{red}}\) is smooth and has the same dimension and
the same geometric orbits as \(G\). The inverse image of a
scheme-theoretic stabilizer in \(G_{\mathrm{red}}\) has the same
underlying topological space as that stabilizer, hence the same
dimension. The orbit theorem gives the reduced orbit \(O\) its
locally closed scheme structure and makes
\(G_{\mathrm{red}}\to O\) faithfully flat, with fibers translates
of its stabilizer. The dimension formula therefore gives
\[
 \dim O+\dim G_x=\dim G.
\]
These are the reduced-group orbit assertions in Milne,
Propositions~1.65--1.66 and~7.4 \cite{C3MilneAG2017}; their
algebraic-scheme convention does not assume separatedness of
\(X\). The published correction to the proof of~1.65(a), choosing
the generic-flatness open before extension to an algebraic
closure, is understood.

The irreducible components of \(G_{\mathrm{red}}\) are translates
of its identity component and have a common dimension. The same
fiber dimension calculation shows that the orbit is pure of
dimension \(d=\dim G-\dim G_x\). Its closure is pure of dimension
\(d\), and the orbit is open dense in that closure. Consequently
every irreducible component of its boundary has dimension less
than \(d\).

If stabilizer dimension is locally constant on \(X\), the locus
where it has the value \(\dim G_x\) is both open and closed. It
contains the orbit, so it contains its closure. More generally,
assume directly only that it has this constant value on the
closure. Any geometric point \(z\) of the boundary then has an
orbit of dimension
\(\dim G-\dim G_z=d\), entirely contained in that boundary,
which is impossible by the strict dimension inequality. The
boundary is empty, proving both closedness assertions. The
same boundary argument is present in the first ten typed lines
of the historical leaf
\cite[physical image~024, typed folio~0.16bis]{GrothCote100}.
\end{proof}

\begin{proposition}[Proper orbit maps]\label{c5agbasic30:624}
Let an algebraic group \(G\) act on an algebraic prescheme \(X\) over an algebraically closed field, and let \(x\) be a rational point. The orbit map \(G\to X\), \(g\mapsto gx\), is proper if and only if the orbit is closed and the scheme-theoretic stabilizer \(G_x\) is proper.
\end{proposition}
\begin{proof}
If the orbit map is proper, its image is closed and its fiber
over \(x\), namely \(G_x\), is proper. Conversely assume those
two conditions, and give the orbit its reduced closed subscheme
structure \(O\subset X\). Put \(H=G_{\mathrm{red}}\cap G_x\).
The rational point \(x\) is closed in the finite-type
\(k\)-scheme \(X\), even when \(X\) is not separated. Thus
\(G_x\) is a closed subgroup of \(G\), and \(H\) is a closed
subscheme of the proper scheme \(G_x\); in particular \(H\)
is proper.

Here is the precise orbit-map input in the nonseparated ambient
case. The reduced group over the algebraically closed field is
smooth. Its orbit is locally closed by the orbit theorem.
Generic flatness on a nonempty open subset of each reduced
orbit component, followed by translation, makes
\(q:G_{\mathrm{red}}\to O\) flat everywhere: the translated
flatness opens contain every closed point of \(O\), hence cover
it because \(O\) is Jacobson. The same argument, or openness of
flat maps of finite presentation, proves surjectivity. The
scheme-theoretic identity
\[
 G_{\mathrm{red}}\times_k H
 \longrightarrow G_{\mathrm{red}}\times_O G_{\mathrm{red}},
 \qquad (g,h)\longmapsto(g,gh)
\]
is an isomorphism: on every test scheme its inverse sends
\((g,g')\) to \((g,g^{-1}g')\). Thus \(q\) is an fppf
\(H\)-torsor. This is the reduced-group scope of Milne~7.4;
its definition of algebraic scheme allows a nonseparated
ambient scheme \cite[1.65 and 7.4]{C3MilneAG2017}.

After the faithfully flat cover \(q\), the morphism \(q\)
becomes the projection from \(H\times G_{\mathrm{red}}\), which
is proper because \(H\) is proper. Properness is fpqc local on
the target, so \(q\) is proper (Stacks Tag~02L1
\cite{Stacks}). Its composite with the closed immersion
\(O\hookrightarrow X\) is proper.

Finally let \(f:G\to X\) be the original orbit map. It is of
finite type. It is separated because \(G\) is separated over
\(k\): its relative diagonal is a base change of the closed
diagonal of \(G/k\). The reduction map
\(G_{\mathrm{red}}\to G\) is a universal homeomorphism. After
any base change of \(X\), a closed subset of the resulting
source has the same image as its inverse image in the reduced
source. The latter image is closed by the properness just
proved. Hence \(f\) is universally closed and therefore proper.

The equivalence is already stated as the typescript's
Lemma~0.3. Its available leaf contains the forward implication
and the start of the converse; no missing continuation is
claimed read \cite[physical image~024, typed folio~0.16bis]{GrothCote100}.
\end{proof}

\begin{proposition}[Scheme-theoretic stabilizers (special case of Stacks 0235)]\label{c5agbasic30:625}
Let \(G/S\) act on \(X/S\), and let \(f:T\to X\) be an \(S\)-morphism. The functor assigning to a \(T\)-scheme \(T'\) the elements \(g\in G(T')\) with \(g f_{T'}=f_{T'}\) is represented by the equalizer of the two maps \(G\times_S T\rightrightarrows X\times_S T\), given by the action on \(f\) and by \(f\) itself. This equalizer is a group scheme over \(T\).
\end{proposition}
\begin{proof}
Let \(a:G\times_S X\to X\) be the action. On \(G\times_S T\)
consider
\[
 u(g,t)=(a(g,f(t)),t),\qquad v(g,t)=(f(t),t),
\]
as maps to \(X\times_S T\). Their equalizer exists in schemes:
it is the fiber product of \((u,v)\) with the diagonal of
\(X\times_S T\) over \(T\). Denote it by \(H\). For every
\(T\)-scheme \(T'\), the universal property of that fiber
product identifies \(H(T')\) with exactly
\[
 \{g\in G(T'):g f_{T'}=f_{T'}\}.
\]
The identity belongs to this set; the product of two elements
of the set belongs to it by the action identity; and if \(g\)
belongs to it, applying \(g^{-1}\) shows that \(g^{-1}\) also
belongs to it. These operations are natural in \(T'\).
Yoneda therefore supplies multiplication, identity and inverse
morphisms on \(H/T\), and all group identities follow by
testing them on every \(T'\). This proves representability
as a group scheme without adding a separatedness hypothesis
on \(X/S\). In particular no unjustified closedness assertion
about this equalizer is required.

This is the stabilizer construction of Stacks Tags~0234--0235
applied to the action groupoid and pulled back along \(f\)
\cite{Stacks}. The same Cartesian construction appears in
Definition~0.4 of the Mumford typescript
\cite[physical image~028, typed folio~0.4]{GrothCote100}.
\end{proof}

\begin{proposition}[Group laws and actions through represented functors (special case of Stacks 001P)]\label{c5agbasic30:626}
For a scheme \(G/S\), a group structure on the represented functor \(T\mapsto\operatorname{Hom}_S(T,G)\) is equivalent to morphisms for multiplication, identity and inverse satisfying the group diagrams. For schemes \(G,X/S\) with such a group structure, a functorial action on \(T\mapsto\operatorname{Hom}_S(T,X)\) is likewise equivalent to a morphism \(G\times_S X\to X\) satisfying the action diagrams.
\end{proposition}
\begin{proof}
Write \(h_Z(T)=\operatorname{Hom}_S(T,Z)\). Products of schemes
represent pointwise products, so
\(h_{G\times_S G}=h_G\times h_G\) and \(h_S\) is the terminal
functor. A natural multiplication, unit and inverse on \(h_G\)
are therefore, by the fully faithful Yoneda embedding, exactly
unique morphisms
\[
 m:G\times_S G\to G,\qquad e:S\to G,\qquad i:G\to G.
\]
For example, the natural multiplication corresponds to its
value on the pair of projections on the test scheme
\(G\times_S G\). Associativity of the natural operation says
that the two resulting natural maps from \(h_{G^3}\) to
\(h_G\) agree; faithfulness of Yoneda says exactly that the
two structural morphisms agree. The unit and inverse identities
are treated in the same way. Conversely structural morphisms
satisfying those diagrams give group operations on every
\(G(T)\), naturally under pullback.

Likewise a natural action \(h_G\times h_X\to h_X\) corresponds
uniquely to \(a:G\times_S X\to X\). Its two action identities
are precisely the unit and associativity diagrams, again by
faithfulness. These arguments use all test schemes, so they
include nonreduced schemes without any geometric-point
replacement. The general Yoneda proof and these definitions
are Stacks Tags~001P, 022S and 022Z \cite{Stacks}. The structural
definition and associativity diagram are also printed in
the historical typescript
\cite[physical image~032, typed folio~0.2]{GrothCote100}.
\end{proof}

\begin{lemma}[Detection of a proper commutative group by finite groups]\label{c5agbasic30:627}
Let \(k\) be algebraically closed of characteristic \(p\), let \(P\)
be a proper commutative group scheme of finite type over \(k\), and
let \(Q\subset P\) be a closed subgroup. If every homomorphism
from a finite commutative \(k\)-group scheme to \(P\) factors through
\(Q\), then \(Q=P\). Over any field of characteristic \(p>0\), an arbitrary finite-type group scheme \(P\) is detected by its finite subgroup schemes: a closed subgroup \(Q\) containing all such subgroup schemes is \(P\). For noncommutative \(P\) one tests all finite group schemes.
\end{lemma}
\begin{proof}
We first prove the asserted stronger positive-characteristic
statement, with no commutativity assumption. For every \(r\ge1\),
the relative Frobenius
\(F^r:P\to P^{(p^r)}\) is finite. Locally this follows because
a finitely generated \(k\)-algebra is finite over the subalgebra
generated by \(k\) and its \(p^r\)-th powers: monomials with
each exponent smaller than \(p^r\) generate. Thus its identity
fiber \(K_r=P[F^r]\) is a finite subgroup scheme and lies in
\(Q\).

Extend the ground field to an algebraic closure. At the identity
let \(A=\mathcal O_{P,e}\), let \(\mathfrak m\) be its maximal
ideal, and let \(J\subset A\) define \(Q\). The ideal of
\(K_r\) in this local ring is generated by the \(p^r\)-th
powers of elements of \(\mathfrak m\). The containment
\(K_r\subset Q\) consequently gives
\[
 J\subset( a^{p^r}:a\in\mathfrak m)
       \subset\mathfrak m^{p^r}\qquad(r\ge1).
\]
The Noetherian local Krull intersection theorem makes \(J=0\)
(Stacks Tag~00IP \cite{Stacks}). Coherence then gives an open
neighborhood of the identity on which \(Q\) and \(P\) coincide
as schemes. Translating this neighborhood by points of \(Q\)
shows that \(Q\) is an open subgroup; therefore it contains the
identity component \(P^0\) as a subgroup scheme. This
containment descends from the faithfully flat field extension.

The finite component quotient \(P/P^0\) is covered by a finite
subgroup \(F\subset P\) with
\(P=P^0F\), by Brion's Theorem~1.1
\cite[Theorem~1.1, complete reductions in Sections~2--3]{C5B30Brion2015}.
The hypothesis puts both \(P^0\) and \(F\) in \(Q\), hence
\(Q=P\). For the two typing steps in that source one
uses the finite complement with product equal to the group,
without asserting that it contains a positive-dimensional
kernel, and uses the pairing from the common faithfully flat
cover in Lemma~2.1. Neither repair changes the theorem imported.
If \(P\) is commutative, each finite subgroup is commutative,
and the factorization hypothesis of the first assertion applies
to its inclusion. This proves the first assertion in positive
characteristic as well.

For completeness, if the characteristic parameter in the first
assertion is zero, that assertion also holds. Cartier's theorem
makes every finite-type group scheme in characteristic zero
smooth. The identity component \(B=P^0\) is therefore an
abelian variety, since \(P\) is proper and commutative. Let
\(H=Q\cap B\), let \(g=\dim B\), \(d=\dim H^0\), and let
\(c\) be the finite number of components of \(H\). For any
prime \(\ell\), the finite commutative subgroup \(B[\ell^n]\)
lies in \(H\). Multiplication by the positive integer
\(\ell^n\) is finite étale of degree \(\ell^{2ng}\) on \(B\).
On each component of \(H\), its zero fiber is empty or a
translate of \(H^0[\ell^n]\). Consequently
\[
 \ell^{2ng}\le c\ell^{2nd}\qquad(n\ge1),
\]
which forces \(d=g\). The closed connected subgroup \(H^0\)
then equals the irreducible reduced variety \(B\), so \(B\subset Q\).
The cited standard inputs are Cartier's theorem and the
positive-order multiplication theorem for abelian varieties
(Stacks Tags~047N, 0H2U, 0BFG and 0BFH \cite{Stacks}); multiplication
by zero is not being used.

Every component of \(P\) contains a torsion point. Indeed, if
the component of \(x\in P(k)\) has order \(N\ge1\), then
\(Nx\in B(k)\). Surjectivity of \([N]:B\to B\) gives
\(y\in B(k)\) with \(Ny=Nx\). The point \(x-y\) is torsion,
and its finite cyclic subgroup factors through \(Q\). Since
\(Q\) already contains \(B\), it contains that whole component.
All components are obtained, and smoothness makes the
scheme-theoretic equality \(Q=P\) follow.
\end{proof}

\begin{lemma}[Boundary conventions for multiplication]\label{c5agbasic31:644}
Let \(E/\mathbb F_3\) be the elliptic curve
\(y^2z=x^3-xz^2\), with origin \((0:1:0)\). The map
\([0]:E\to E\) is not finite. Consequently the multiplication
theorem for arbitrary abelian varieties, asserting that \([d]\)
is finite locally free of degree \(d^{2\dim A}\), requires the
restriction \(d\ne0\).

The equivalence between \(A[n]\) being \(\acute{e}\)tale and \(n\)
being invertible in the base field requires \(\dim A>0\): the
zero-dimensional abelian variety \(A=\operatorname{Spec}\mathbb F_3\)
has \(A[3]=\operatorname{Spec}\mathbb F_3\), which is
\(\acute{e}\)tale.
\end{lemma}
\begin{proof}
The map \([0]\) factors through the origin. Its scheme-theoretic
fiber there is all of \(E\), of dimension one. A finite morphism
has finite, zero-dimensional fibers, so \([0]\) is not finite.
The same argument applies to every positive-dimensional abelian
variety.

Under the definition of an abelian variety as a proper geometrically
integral variety with a group structure, the one-point scheme
\(\operatorname{Spec}\mathbb F_3\) is allowed
\cite[Tag 03RO]{Stacks}. Its unique group law makes every
multiplication map the identity of that scheme. Every kernel is
again the one-point scheme, so \(A[3]\) is \(\acute{e}\)tale even
though \(3\) vanishes in the base field.

For \(d>0\), the usual multiplication theorem supplies finiteness,
local freeness and degree \(d^{2\dim A}\). For \(d<0\), write
\([d]=[-1]\circ[|d|]\); inversion is an automorphism, so the
same assertion holds with degree \(|d|^{2\dim A}=d^{2\dim A}\).
For a nonzero abelian variety, the differential of \([n]\) at the
identity is \(n\) times the identity on its nonzero tangent space.
Together with the positive multiplication theorem, this is the
\(\acute{e}\)taleness argument of Tag 0BFH, whose statement already
includes the nonzero hypothesis. The same hypothesis is needed in
Tag 03RP(6).
\end{proof}
\paragraph{Sources.}
The positive-order
multiplication theorem is cited, not proved here
\cite[Tags 0BFG, 0BFH, 03RP]{Stacks}.

\subsection{One finite target detecting every proper finite subgroup}
\begin{lemma}[Uniform target over arbitrary field extensions]
\label{c5agbasic31:629}
Let \(G_0\) be a finite group scheme over a field \(k\). There is a finite \(k\)-group scheme \(Q_0\) such that, for every field extension \(L/k\) and every proper closed subgroup \(J\subsetneq G_{0,L}\), there are distinct \(L\)-homomorphisms
\[
 u,v:G_{0,L}\rightrightarrows Q_{0,L},\qquad u|_J=v|_J.
\]
Neither perfectness nor separability of \(L/k\) is required. The target \(Q_0\) depends only on \(G_0/k\).
\end{lemma}
\begin{proof}
We use the connected--étale quotient \(\pi:G_0\to E_0=\pi_0(G_0)\), which is finite faithfully flat with finite étale target and is compatible with field extension. Its existence and these properties over an arbitrary field are the input of Edixhoven, van der Geer and Moonen, Lemma~4.44 and Proposition~4.45; a splitting over an imperfect field is not asserted \cite{C5B31EGMAV}. Quotients by a possibly nonnormal finite subgroup are supplied separately by Stacks Tag~03BM, the finite locally free equivalence-relation theorem \cite{Stacks}. The explicit target construction below uses both inputs in their stated scopes.

Write \(d=\dim_k k[G_0]\). Let
\[
 R_0=\operatorname{Aut}_k(E_0\amalg E_0),
\]
the finite étale group scheme of automorphisms of the finite étale scheme consisting of two copies of \(E_0\). After a finite separable splitting extension it is the constant symmetric group on twice the rank of \(E_0\), and finite étale descent constructs it over \(k\). Left translation on both copies gives a homomorphism \(r_0:E_0\to R_0\).

Fix \(L/k\), put \(G=G_{0,L}\), and let \(J_e\subset E_{0,L}\) be the scheme-theoretic image of \(J\). A closed subgroup of a finite étale group is again finite étale and open and closed. Suppose first that \(J_e\ne E_{0,L}\). Define \(\tau\in R_0(L)\) to interchange the two copies above \(J_e\) and to fix the two copies above its complement. Left translation by \(J_e\) preserves both pieces, so \(\tau\) commutes with \(r_0(J_e)\). It does not commute with the whole of \(r_0(E_{0,L})\): after a separable splitting extension, translate the identity in the first copy by an element outside \(J_e\) and compare the two orders of operations. Thus
\[
 r_0\pi,\qquad \tau(r_0\pi)\tau^{-1}:G\rightrightarrows R_{0,L}
\]
are different and agree on \(J\). Distinctness follows also before the splitting extension by faithful descent.

For completeness, in characteristic zero every finite group scheme over a field is étale. Here a direct finite-dimensional proof suffices. After algebraic closure, the identity component is a finite local group scheme with coordinate Hopf algebra \(A\), augmentation \(\varepsilon\), and maximal ideal \(I\). If \(I\ne0\), Nakayama gives \(I/I^2\ne0\). Choose \(x\in I\) and an augmentation derivation \(\delta:A\to k\) such that \(\delta(x)=1\). Then
\[
 D=(\operatorname{id}\otimes\delta)\Delta:A\to A
\]
is a derivation and \(\varepsilon(Dx)=1\). Choose \(r\ge1\) with \(x^r=0\). In the iterated Leibniz formula for \(D^r(x^r)\), every distribution of derivatives except one derivative on each of the \(r\) factors leaves an undifferentiated \(x\); its augmentation is zero. Therefore
\[
 0=\varepsilon\bigl(D^r(x^r)\bigr)=r!,
\]
a contradiction. Hence the identity component is reduced. Translation makes every geometric component reduced, and étaleness descends to the original field. This argument uses the Hopf algebra of the finite identity component, not an ordinary local ring of a positive-dimensional group. The general Cartier--Oort theorem is Theorem~3.20 of the same manuscript. Thus, in characteristic zero, the preceding étale case always applies and we may take \(Q_0=R_0\).

Now suppose \(\operatorname{char}k=p>0\). Let \(V_0\) be the vector group associated with the left regular representation on \(k[G_0]\). Choose an integer \(m\ge1\) with \(p^m\ge d\), and put
\[
 N_0=\ker\bigl(F^m:V_0\to V_0^{(p^m)}\bigr),\qquad
 Q_0=R_0\times(N_0\rtimes G_0).
\]
The kernel \(N_0\) is finite. It is stable under every linear automorphism from the \(G_0\)-action: the \(p^m\)-th power of a linear combination of coordinates whose \(p^m\)-th powers vanish is zero. Hence the semidirect product is a finite \(k\)-group scheme. If \(J_e\ne E_{0,L}\), insert the two homomorphisms already constructed into the first factor of \(Q_{0,L}\), using the identity element in the second factor.

It remains to consider \(J_e=E_{0,L}\). Put \(A=L[G]\). The free left action of \(J\) gives an equivalence-relation groupoid
\[
 J\times_LG\rightrightarrows G.
\]
Both arrows are finite locally free of rank \(h=\operatorname{rank}_LJ\), since the action arrow is the projection after an isomorphism. The relation map is a monomorphism because left translation is free. Tag~03BM therefore gives the quotient \(\operatorname{Spec}A^J\) and a finite locally free quotient map of rank \(h\). Since this finite base is Artinian, length or vector-space dimension yields
\[
 \dim_LA=h\dim_LA^J.
\]
Since \(J\) is a proper closed subgroup of \(G\), its defining ideal in \(A\) is nonzero, so \(h<d\) and \(\dim_LA^J>1\). In contrast, \(A^G=L\): applying the counit to regular-action invariance identifies any invariant function with its value at the identity. Choose \(w\in A^J\setminus L\). All these invariant-kernel and quotient assertions are compatible with field extension; no normality of \(J\) has been used.

The regular representation gives the nonzero cocycle
\[
 c:G\to V_{0,L},\qquad c(g)=g\cdot w-w,
 \qquad c(gh)=c(g)+g\cdot c(h),
\]
which vanishes on \(J\). Over an algebraic closure, each component of the finite scheme \(G\) has one underlying point. Surjectivity of \(J\to E_{0,L}\) means that \(J\) meets every component, so \(c\) vanishes on the geometric reduction of \(G\). Each coordinate of \(c\), as an element of \(A\), is consequently nilpotent. Every nilpotent element in a \(d\)-dimensional algebra has nilpotence index at most \(d\): if the least index is \(s\), the powers \(1,x,\ldots,x^{s-1}\) are linearly independent. Thus every coordinate of \(c\) has \(p^m\)-th power zero, and \(c\) factors through \(N_{0,L}\).

The two graphs
\[
 g\longmapsto(c(g),g),\qquad g\longmapsto(0,g)
\]
are homomorphisms \(G\rightrightarrows N_{0,L}\rtimes G\), agree on \(J\), and are distinct because \(w\notin A^G\). Insert them into the second factor of \(Q_{0,L}\). The exponent \(m\), the representation \(V_0\), and both finite factors of \(Q_0\) were fixed over \(k\) before \(L\) and \(J\) were chosen. This proves the claimed uniformity.
\end{proof}

\subsection{Affine tests for a universal categorical quotient}
\begin{proposition}[Affine tests with arbitrary scheme targets]
\label{c5agbasic31:630}
Let a group scheme \(G/S\) act on \(X/S\), and let \(\phi:X\to Y\) be invariant. The following conditions are equivalent: every base change of \(\phi\) to \(Y\) is a categorical quotient; the categorical universal property holds after every affine base change \(T\to Y\); and it holds universally on the members of an affine open covering of \(Y\). In every condition the targets of the universal property are arbitrary schemes: each invariant morphism factors uniquely through the quotient.
\end{proposition}
\begin{proof}
This is the affine-local gluing argument in Mumford's GIT typescript, Remark~(5), typed leaf~0.13, Montpellier cote~100, scan~6 \cite{GrothCote100}. The typed source is distinguished from the marginal annotations, whose hand is not assigned here.

The first condition implies the other two. Suppose the affine-base-change condition holds, let \(T\to Y\) be arbitrary, and let \(f:X_T\to Z\) be invariant. Choose an affine open cover \(T=\bigcup T_i\). The hypothesis gives unique factorizations \(h_i:T_i\to Z\) of \(f|_{X_{T_i}}\). Cover each possibly nonaffine overlap \(T_i\cap T_j\) by affine opens. On each such open the uniqueness clause identifies the two restrictions of \(h_i\) and \(h_j\). Hence they agree on the overlap and glue to \(h:T\to Z\). Any other factorization agrees with \(h\) on every affine \(T_i\), so equals it. No separation hypothesis on \(Z\), on \(T\), or on its overlaps is used.

Finally, suppose an affine open cover \(Y=\bigcup U_a\) has the stated universal property on each member. For any \(T\to Y\), apply it over the open cover \(T\times_YU_a\) and glue the resulting factorizations. Uniqueness on the pairwise overlaps follows from the same universal property over either \(U_a\). This proves the first condition. The argument also respects the structure morphisms in the relative category of schemes over the chosen base.
\end{proof}

\subsection{A closed-subset criterion for categorical quotients}
\begin{proposition}[Invariant closed subsets and arbitrary targets]
\label{c5agbasic31:631}
Let a group scheme \(G/S\) act on \(X/S\), and let \(\phi:X\to Y\) be invariant. Suppose
\[
 \mathcal O_Y=(\phi_*\mathcal O_X)^G,
\]
the image of every invariant closed subset is closed, and
\[
 \phi\left(\bigcap_iW_i\right)=\bigcap_i\phi(W_i)
\]
for every family of invariant closed subsets \(W_i\subset X\). Then \(\phi\) is a categorical quotient for maps to arbitrary schemes. If \(X\) is quasi-compact, the intersection identity need only be assumed for finite families.
\end{proposition}
\begin{proof}
Mumford's GIT typescript states this criterion in Remark~(6), typed leaf~0.13, and proves it on leaf~0.14; the complete passages are Montpellier cote~100, scans~6 and~008 \cite{GrothCote100}. We make explicit the uniqueness argument for a possibly nonseparated target.

The inclusion \(\mathcal O_Y\hookrightarrow\phi_*\mathcal O_X\) implies that the image of \(\phi\) is dense. Indeed, a nonempty open \(U\subset Y\) with empty inverse image would have zero structure sheaf, which is impossible for a nonempty scheme. Since \(X\) is invariant and closed in itself, its image is also closed. Thus \(\phi\) is surjective.

Suppose \(h_1,h_2:Y\to Z\) satisfy \(h_1\phi=h_2\phi\). Surjectivity first identifies their underlying continuous maps. Around any point of \(Y\), choose the inverse image \(U\) of an affine open of \(Z\) under this common map. The two ring maps defining \(h_1|_U\) and \(h_2|_U\) become equal in \(\Gamma(\phi^{-1}U,\mathcal O_X)\). The sheaf inclusion is injective on sections, so the ring maps are equal. Hence \(h_1=h_2\). The same proof applies after restricting to any open of \(Y\), since the sheaf inclusion and surjectivity restrict. This establishes uniqueness without using a closed diagonal of \(Z\).

Now let \(f:X\to Z\) be invariant and choose an affine open cover \(Z=\bigcup V_i\). Put
\[
 W_i=X\setminus f^{-1}(V_i),\qquad U_i=Y\setminus\phi(W_i).
\]
The \(W_i\) are invariant closed subsets and the \(U_i\) are open. Since \(\bigcap_iW_i=\varnothing\), the assumed intersection identity gives \(\bigcap_i\phi(W_i)=\varnothing\), so the \(U_i\) cover \(Y\). Moreover, \(f(\phi^{-1}U_i)\subset V_i\). The map to the affine scheme \(V_i\) is defined by a ring map into the invariant sections of \(\mathcal O_X\) on \(\phi^{-1}U_i\). The invariant-sheaf identity identifies these sections with \(\Gamma(U_i,\mathcal O_Y)\), yielding \(h_i:U_i\to V_i\subset Z\). On overlaps the just-proved uniqueness identifies \(h_i\) and \(h_j\). They therefore glue to a factorization of \(f\), and that factorization is unique. In the relative setting its compatibility with the base follows by the same uniqueness after composition with \(Z\to S\).

If \(X\) is quasi-compact, finitely many of the open subsets \(f^{-1}(V_i)\) cover it. Use only those indices. Every intersection in the argument is then finite, proving the final assertion.
\end{proof}

\subsection{Flat base change for geometric quotients}
\begin{proposition}[Flat base change and its necessary hypothesis]
\label{c5agbasic31:632}
Let an algebraic group \(G\) of finite type over a field \(k\) act on a \(k\)-scheme \(X\), and let \(\phi:X\to Y\) be invariant, quasi-compact and quasi-separated. A geometric quotient has geometric fibers equal to the geometric orbits, is universally submersive, and satisfies \(\mathcal O_Y=(\phi_*\mathcal O_X)^G\). If \(\phi\) is a geometric quotient and \(Y'\to Y\) is flat, then \(X\times_YY'\to Y'\) is a geometric quotient. The same assertion holds for a groupoid of schemes when both its object and arrow schemes have quasi-compact quasi-separated maps to the quotient. Flatness cannot be omitted, even for the constant group of order two acting on the affine line over \(\mathbb Z\).
\end{proposition}
\begin{proof}
This is the flat-base-change argument of Mumford's GIT typescript, Remark~(7), typed leaves~0.14--0.15, cote~100, scans~8 and~010 \cite{GrothCote100}. Its cohomological input is the degree-zero case of flat base change for quasi-coherent cohomology, Stacks Tag~02KH \cite{Stacks}.

Let \(a,p:G\times_kX\rightrightarrows X\) be action and projection, and put \(\psi=\phi a=\phi p\). Both \(\phi\) and \(\psi\) are quasi-compact and quasi-separated: for \(\psi\), this follows from those properties of \(\phi\) and from finite type of \(G/k\). Consequently their degree-zero direct images of the structure sheaves are quasi-coherent. The invariant-sheaf assertion is the exactness at the first two terms of
\[
 0\longrightarrow\mathcal O_Y\longrightarrow\phi_*\mathcal O_X
 \xrightarrow{\ a^*-p^*\ }\psi_*\mathcal O_{G\times_kX}.
\]
For a flat map \(f:Y'\to Y\), pullback preserves this kernel. Flat base change identifies the two pulled-back direct images with the corresponding direct images on \(Y'\). Thus the kernel on \(Y'\) is exactly \(\mathcal O_{Y'}\), proving the invariant-sheaf assertion there. Universal submersiveness is preserved by base change. The geometric-orbit condition is also preserved, since it is tested after passage to geometric points and extension to a common algebraically closed field. This proves the result for group actions. For a groupoid, use the same difference of pullbacks from its object and arrow schemes; the stated quasi-compactness and quasi-separatedness assumptions are exactly those needed for the two base-change isomorphisms.

For the failure without flatness, let the constant group \(\mathbb Z/2\mathbb Z\) act on \(\operatorname{Spec}\mathbb Z[x]\) by \(x\mapsto-x\). Its invariant ring is \(\mathbb Z[x^2]\), and
\[
 \operatorname{Spec}\mathbb Z[x]\longrightarrow\operatorname{Spec}\mathbb Z[x^2]
\]
is finite free of rank two and surjective, hence universally submersive. Its geometric fibers are the two-element or one-element orbits, also in characteristic two. This is a geometric quotient. After base change to \(\mathbb F_2\), the action becomes trivial, so its invariant ring is \(\mathbb F_2[x]\), whereas the base-changed quotient ring remains the proper subring \(\mathbb F_2[x^2]\). The invariant-sheaf condition fails. This final example is over \(\operatorname{Spec}\mathbb Z\), as the assertion explicitly allows; it does not purport to change the field hypothesis in the preceding positive statement.
\end{proof}

\subsection{Faithfully flat descent of quotient properties}
\begin{proposition}[Descent of universal and geometric quotients]
\label{c5agbasic31:633}
Let an algebraic group \(G\) of finite type over a field \(k\) act on a \(k\)-scheme \(X\), and let \(\phi:X\to Y\) be invariant, quasi-compact and quasi-separated. For a geometric quotient require geometric-orbit fibers, universal submersiveness, and \(\mathcal O_Y=(\phi_*\mathcal O_X)^G\); a universal quotient retains its stated property after every base change to \(Y\). If \(Y'\to Y\) is fpqc and the base-changed map is a universal categorical quotient, a geometric quotient, or a universal geometric quotient, respectively, then \(\phi\) has the corresponding property.
\end{proposition}
\begin{proof}
Mumford's GIT typescript records this faithfully flat descent in Remark~(8), typed leaf~0.15, cote~100, scan~10 \cite{GrothCote100}. We use fpqc descent of morphisms to arbitrary schemes and faithful descent of modules, in SGA~1, Expos\'e~VIII, Theorem~1.1 and Theorem~5.2, and the corresponding Stacks statements 023Q and 023T \cite{c2arith:SGA1,Stacks}. No separatedness of the target or affineness of overlaps is assumed.

First suppose \(\phi'\) is universally categorical. Fix \(T\to Y\), an arbitrary scheme \(Z\), and an invariant map \(f:X_T\to Z\). The fpqc cover \(T'=T\times_YY'\to T\) gives a unique factorization \(h':T'\to Z\). Its two pullbacks to \(T'\times_TT'\) agree by the categorical uniqueness after that base change. The fpqc sheaf property of the morphism functor descends \(h'\) to \(h:T\to Z\). The equality \(h\phi_T=f\) can be checked after the fpqc cover of \(X_T\), so holds before it. The same descent proves uniqueness. This is valid for every \(T\), hence proves universal categoricality. The common refinements in the sheaf argument are actual fiber products of the chosen covering sources over the base; they need not be affine.

Suppose next that \(\phi'\) is geometric. Surjectivity and the geometric-orbit condition descend: for a geometric point of \(Y\), lift it to a geometric point of the surjective cover after a common algebraically closed extension and apply the condition there. Equivalently, the action relation is surjective on each such geometric fiber, and surjectivity descends along a surjective base change.

Universal submersiveness also descends. For every \(T\to Y\), let \(A\subset T\) be a subset whose inverse image in \(X_T\) is open. Its inverse image \(A'\subset T'\) has open inverse image in \(X_{T'}\), so \(A'\) is open because \(\phi'\) is universally submersive. An fpqc morphism is universally submersive; therefore \(A\) is open. Together with surjectivity, this proves that \(\phi_T\) is a quotient map for every \(T\). The faithfully flat open-descent and quotient-topology statements used here are also given in Stacks Tags~03N0 and~02JY \cite{Stacks}.

It remains to descend the invariant sheaf. Let \(a,p\) be the action and projection and \(\psi=\phi a=\phi p\). By the same quasi-compact quasi-separated argument as above, set
\[
 \mathcal K=\ker\bigl(\phi_*\mathcal O_X
       \xrightarrow{a^*-p^*}\psi_*\mathcal O_{G\times_kX}\bigr),
\]
a quasi-coherent sheaf. Flat base change, Tag~02KH, identifies its pullback with \((\phi'_*\mathcal O_{X'})^G=\mathcal O_{Y'}\). Hence the natural map \(\mathcal O_Y\to\mathcal K\) is an isomorphism by faithful flatness. This proves the geometric quotient assertion. If \(\phi'\) is universally geometric, repeat this argument after every \(T\to Y\); its hypotheses and the fpqc covering are preserved by that base change. Thus \(\phi\) is universally geometric.
\end{proof}

\subsection{A free action with closed orbit relation that is not proper}
\begin{proposition}[The binary-form example in every odd characteristic]
\label{c5agbasic31:634}
Let \(k\) be algebraically closed of characteristic different from two. Let \(X\) consist of pairs \((F_1,F_4)\) of binary forms, where \(F_1\ne0\) and \(F_4=Q^2\) for a binary quadratic form \(Q\) of discriminant \(1\), with the smooth quasi-affine scheme structure constructed below. Let \(G=\operatorname{SL}_2\) act by \(F(v)\mapsto F(g^{-1}v)\). For \(F_1=\alpha X+\beta Y\), the map
\[
 \phi(F_1,F_4)=F_4(-\beta,\alpha):X\longrightarrow\mathbb A^1_k
\]
is a geometric quotient: its geometric fibers are the orbits, it is universally submersive, and its structure sheaf is the invariant direct-image sheaf. Every stabilizer group scheme is trivial, and the underlying orbit relation is closed in \(X\times_kX\), but the action map \(G\times_kX\to X\times_kX\) is not proper. In particular these assertions hold over \(\mathbb C\).
\end{proposition}
\begin{proof}
The example is Mumford's GIT typescript, Example~0.4, typed pages~0.18--0.19, cote~100, physical scans~16 and~014 \cite{GrothCote100}.  We retain its explicit degeneration and give the scheme, invariant-ring and stabilizer arguments over every algebraically closed field with \(2\) invertible. Here freeness means trivial scheme-theoretic stabilizers. The nearby historical definition with a printed closed-immersion clause and a handwritten monomorphism amendment is not identified with this convention.

Write \(Q=aX^2+bXY+cY^2\), and set
\[
 S=\operatorname{Spec}k[a,b,c]/(b^2-4ac-1).
\]
This is a smooth affine surface: the partial derivatives \(-4c,2b,-4a\) have no common zero on it. The involution \(Q\mapsto-Q\) acts freely, since its fixed subscheme would have \(a=b=c=0\), contrary to the defining equation. Let \(Z=S/\{\pm1\}\) be its affine quotient. Because two is invertible, this is a finite étale torsor under the constant group of order two, so \(Z\) is smooth.

This quotient is exactly the closed quartic-square locus with its asserted scheme structure. Indeed the coefficients of \(Q^2\) are
\[
 A=a^2,\quad B=2ab,\quad C=b^2+2ac,\quad D=2bc,\quad E=c^2.
\]
The even subalgebra of \(k[a,b,c]\) is generated by its quadratic monomials, and the invariants in the quotient ring are the images of that subalgebra, since the averaging projector is available. All these generators are recovered from the five quartic coefficients: besides \(a^2,ab,bc,c^2\), one has
\[
 ac=\frac{BD}{4}-4AE,
 \qquad b^2=1+4ac.
\]
The first identity uses \(b^2-4ac=1\). Thus the coefficient map identifies \(Z\) with a closed subscheme of the affine space of binary quartics. No division by three or six is used. Put \(V^\times=\mathbb A^2_k\setminus\{0\}\), the space of nonzero linear forms, and \(X=V^\times\times Z\). This proves smoothness and quasi-affineness, as well as the claimed realization by forms.

Let \(Q_0=XY\), let \(T\subset G\) be the diagonal torus, and set
\[
 w=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 N=T\amalg wT.
\]
Every discriminant-one quadratic splits into distinct linear factors; after rescaling the two factors, the corresponding change of variables has determinant one. Hence \(G\) acts transitively on the geometric points of \(S\). Its stabilizer at \(Q_0\) is scheme-theoretically \(T\). To see this over an arbitrary algebra, write \(g=\left(\begin{smallmatrix}r&s\\t&u\end{smallmatrix}\right)\). The transformed quadratic has coefficients \(-ut,ur+st,-sr\). Requiring it to equal \(XY\), together with \(ur-st=1\), gives \(2st=0\), \(ur=1\), and then \(s=t=0\). The orbit map is smooth: at the identity its differential maps the two off-diagonal tangent coordinates onto the two tangent coordinates of \(S\) at \(Q_0\), and equivariance gives the same conclusion everywhere. It is therefore a surjective fppf \(T\)-torsor. Passing from \(Q_0\) to \(Q_0^2\), the stabilizer becomes \(N\), since the two possible square roots are \(Q_0\) and \(-Q_0\), interchanged by \(w\). Thus \(G\to Z\) is an fppf \(N\)-torsor and
\[
 X\simeq G\times^N V^\times,
 \qquad [g,L]\longmapsto(gL,gQ_0^2).
\]
This description is descent along the explicit torsor, not an assumed existence theorem for an unspecified homogeneous space.

On the fiber \(V^\times\) over \(Q_0^2\), write \(L=\alpha X+\beta Y\). The torus has opposite weights on \(\alpha,\beta\), while \(w\) sends their product to its negative. Hence the invariant coordinate is
\[
 s=(\alpha\beta)^2.
\]
The map \(q:V^\times\to\mathbb A^1_s\) is surjective, and its geometric fibers are exactly the \(N\)-orbits: for nonzero \(s\), the two torus orbits with the two values of \(\alpha\beta\) are interchanged by \(w\); for \(s=0\), the two punctured coordinate axes are interchanged by \(w\). This remains true after extension to any algebraically closed field.

Moreover \(q\) is flat. Every local ring of \(V^\times\) is torsion-free as a \(k[s]\)-module because \(k[s]\) embeds by \(s\mapsto(\alpha\beta)^2\) into the domain \(k[\alpha,\beta]\); torsion-free modules over the principal ideal domain \(k[s]\) are flat. The map is of finite presentation, so flatness and surjectivity make it universally open and universally submersive. Under the fppf cover \(G\times V^\times\to X\), the proposed quotient pulls back to \(q\) after projection. Flatness descends under this cover. Thus \(\phi\) is also surjective, flat and of finite presentation, hence universally submersive.

We verify the invariant sheaf on the principal affine basis of \(\mathbb A^1_s\). For \(f(s)\ne0\), put \(h=f((\alpha\beta)^2)\). The punctured inverse image is covered by the two coordinate principal opens, and in the common fraction field
\[
 k[\alpha,\beta,h^{-1},\alpha^{-1}]
 \cap k[\alpha,\beta,h^{-1},\beta^{-1}]
 =k[\alpha,\beta,h^{-1}].
\]
This follows from unique factorization, since \(\alpha\) and \(\beta\) have no common irreducible factor; it also covers the case where one is already a unit after localizing at \(h\). Taking torus invariants gives \(k[\alpha\beta,f((\alpha\beta)^2)^{-1}]\), and taking the remaining involution gives \(k[s,f(s)^{-1}]\). Descent on \(G\times^NV^\times\) identifies \(G\)-invariant functions on \(\phi^{-1}D(f)\) with these \(N\)-invariant functions: a left-translation-invariant function on the \(G\) factor is determined by its restriction at the identity, and right \(N\)-descent is precisely \(N\)-invariance on the fiber. Hence
\[
 (\phi_*\mathcal O_X)^G=\mathcal O_{\mathbb A^1}.
\]
The displayed formula for \(\phi\) is \(G\)-invariant because the alternating form identifies a linear covector with its dual vector equivariantly under \(\operatorname{SL}_2\); on \(Q_0^2\) it is exactly \((\alpha\beta)^2\). The preceding fiber calculation therefore proves the geometric quotient assertion on all of \(X\).

Stabilizers are trivial as group schemes. Fppf locally move the quartic to \(Q_0^2\), so a stabilizer lies in \(N\) and fixes the unimodular pair \((\alpha,\beta)\). A diagonal element fixing it is the identity: locally either \(\alpha\) or \(\beta\) is a unit. An element in the other component has square \(-I\); if it fixed the pair, then \(2\alpha=2\beta=0\), impossible since two is invertible and the pair is unimodular. The argument works over arbitrary test algebras and descends from the fppf cover. Since geometric fibers are the orbits, the underlying orbit relation is \(|X\times_{\mathbb A^1}X|\), a closed subset of \(X\times X\).

Finally, the failure of properness is visible without a stabilizer calculation. In \(G\times X\), consider the closed subvariety specified by
\[
 g=\begin{pmatrix}0&-\lambda^{-1}\\\lambda&0\end{pmatrix},
 \qquad F_1=\lambda X+Y,
 \qquad F_4=X^2Y^2,
 \qquad \lambda\ne0.
\]
It is closed in the domain: impose \(r=u=0\), the coefficient equations \(\alpha=t\), \(\beta=1\), and the fixed quartic; the determinant equation then forces \(st=-1\), so \(t=\lambda\) is a unit. Its image under the action map is the punctured line of pairs
\[
 \bigl((-\lambda X+Y,X^2Y^2),(\lambda X+Y,X^2Y^2)\bigr),\qquad\lambda\ne0.
\]
The same expression with \(\lambda=0\) is a point of \(X\times X\) and lies in the closure, but not in this image. Thus the image of this closed subvariety is not closed. A proper morphism is closed, so the action map is not proper. This retains the complete complex example and its characteristic-not-two extension, including characteristic three.
\end{proof}

\subsection{Finite type of a reduced geometric quotient}
\begin{proposition}[Reduced finite-type source]
\label{c5agbasic31:635}
Let an algebraic group of finite type over a field \(k\) act on a reduced scheme \(X\) of finite type over \(k\). If \(\phi:X\to Y\) is a geometric quotient, with universal submersiveness included in the definition, then \(Y\) is of finite type over \(k\). In particular this holds when \(X\) is normal.
\end{proposition}
\begin{proof}
The normal-source assertion appears without its proof in Mumford's GIT typescript, typed leaf~0.9, cote~100, scan~22 \cite{GrothCote100}. The reduced-source result follows from Hashimoto's precise finite-type theorem, Theorem~2.3 and its quotient application Corollary~2.5 in \emph{``Geometric quotients are algebraic schemes'' based on Fogarty's idea} \cite{C5B31Hashimoto2003}. We supply the bridge to its hypotheses, which is needed because finite generation of an arbitrary invariant subring would not suffice.

The identity \(\mathcal O_Y=(\phi_*\mathcal O_X)^G\) implies that \(Y\) is reduced: every section of its structure sheaf embeds into sections on the reduced scheme \(X\). The quotient is surjective. We claim that \(\phi\) is universally open. Let \(T\to Y\) be any base change and let \(U\subset X_T\) be open. The geometric-orbit condition, stable under base change, identifies the saturation
\[
 \phi_T^{-1}\bigl(\phi_T(U)\bigr)=G_T\cdot U
\]
as subsets of \(X_T\). Indeed, after a common algebraically closed field extension, any two points in one geometric fiber are in the same orbit; this detects membership in the saturation. The action map \(G_T\times_TX_T\to X_T\) is open: it is the composite of the isomorphism \((g,x)\mapsto(g,gx)\) with the projection, and the latter is flat and locally of finite presentation. Here finite type of \(G/k\), and flatness over a field, suffice; smoothness or reducedness of \(G\) is not being added. Hence \(G_T\cdot U\) is open. Since \(\phi_T\) is submersive, \(\phi_T(U)\) is open. This proves universal openness.

Hashimoto's Theorem~2.3 states that if the base is noetherian, universally catenary and Nagata, the source is of finite type over the base, the target is reduced, and the morphism from source to target is surjective and universally open, then the target is of finite type. A field satisfies the base hypotheses. The preceding paragraphs verify every remaining hypothesis, so the theorem applies to \(\phi\).

The source omits the proof of Lemma~2.2.  The journal publication is from 2003; the arXiv version~2 was submitted in 2004. Its normalization, dimension-theoretic and finite-generation foundations are results from the earlier literature. This application neither assumes nor establishes an unrestricted finite-generation theorem for invariant rings.
\end{proof}

\subsection{The geometric condition left after universal categoricality}
\begin{proposition}[Universal orbit relation]
\label{c5agbasic31:636}
Let a group scheme \(G/S\) act on \(X/S\), and suppose \(\phi:X\to Y\) is a universal categorical quotient. Then \(\phi\) is a universal geometric quotient if and only if it is universally submersive and
\[
 G\times_SX\longrightarrow X\times_YX,\qquad(g,x)\longmapsto(gx,x),
\]
is universally surjective. The latter is the scheme-theoretic geometric-orbit convention in this statement. The invariant-sheaf identity is already supplied by universal categoricality. No finite-type hypothesis on \(G\) is imposed, and the orbit condition is not replaced by equality of rational-point orbits over one fixed algebraically closed field.
\end{proposition}
\begin{proof}
Mumford's GIT typescript, Remark~(3) on typed leaf~0.9, cote~100, scan~22, describes the remaining geometric conditions after universal categoricality \cite{GrothCote100}. The following argument makes the arbitrary-group and sheaf conventions explicit.

Universal categoricality first implies universal surjectivity of \(\phi\). If a point \(y\) were missing from its image, base change to \(T=\operatorname{Spec}k(y)\) would give an empty source and a nonempty quotient. The two inclusions \(T\to T\amalg T\) would then be distinct factorizations of the unique empty-source morphism, contradicting uniqueness. Apply the same argument after any base change.

Let \(T\to Y\) be arbitrary and \(U\subset T\) open. An invariant section of \(\mathcal O_{X_T}\) over \(X_U\) is exactly an invariant \(U\)-morphism \(X_U\to\mathbb A^1_U\). The categorical universal property supplies a unique factorization through \(U\). If categoricality is initially formulated for maps of schemes over \(S\), the factorization is a \(U\)-morphism because its composite with \(\mathbb A^1_U\to U\) equals the identity after \(X_U\to U\), and categorical uniqueness applies to these two maps to \(U\). Thus
\[
 \Gamma(U,\mathcal O_T)
   \simeq\Gamma(X_U,\mathcal O_{X_U})^G.
\]
These identifications commute with restriction, giving
\(\mathcal O_T=(\phi_{T*}\mathcal O_{X_T})^G\) for every \(T\). No quasi-compactness, quasi-separatedness, or commutation of invariants with an arbitrary tensor product is used.

The other two conditions in the statement are universal by their wording, so they persist on every \(T\). Combined with the preceding sheaf identity and surjectivity, they are precisely the asserted geometric-quotient conditions on every base change. This proves sufficiency. Necessity follows directly from the definition of a universal geometric quotient with the stated universally surjective action-relation convention.
\end{proof}

\subsection{A power-of-characteristic invariant complement}
\begin{proposition}[Haboush's invariant-quotient form]
\label{c5agbasic31:637}
Let \(G\) be semisimple over a field of characteristic \(p>0\), let \(V\) be a finite-dimensional representation, and let \(V_0\subset V\) be an invariant hyperplane such that \(G\) acts trivially on \(V/V_0\). There is an integer \(\nu\ge0\) for which \(\operatorname{Sym}^{p^\nu}V\) has a one-dimensional invariant complement to \(V_0\operatorname{Sym}^{p^\nu-1}V\). The same conclusion holds for a connected reductive group with trivial action on the indicated quotient. In characteristic zero the corresponding assertion holds in degree one by complete reducibility.
\end{proposition}
\begin{proof}
This is the invariant-quotient and power-of-characteristic form of Haboush's geometric reductivity theorem explained by Demazure, sections~2(b)--(c), printed pages~139--140 \cite{C5B31Demazure1976}. The corresponding conjectural formulation is visible in Mumford's GIT typescript, preface page~ii, cote~100, scan~36 \cite{GrothCote100}. The result is credited to them and is not presented as new.

Choose a nonzero equivariant quotient \(q:V\to k\) with kernel \(V_0\). As a vector in \(V^*\), \(q\) is nonzero and fixed by \(G\). Haboush's theorem supplies a homogeneous invariant
\[
 P\in k[V^*]^G=\bigl(\operatorname{Sym}V\bigr)^G,
 \qquad d=\deg P>0,\qquad P(q)\ne0.
\]
Over a nonalgebraically closed field this assertion can first be applied after algebraic closure. In each finite degree, invariants are the kernel of the difference between the coaction and the trivial coaction, so commute with field extension. The nonzero evaluation functional on invariants after extension is therefore already nonzero over \(k\); choose \(P\) over \(k\) in that degree.

Write \(d=p^\nu m\), with \(p\nmid m\), and put \(n=p^\nu\). Expand the polar expression on \(V^*\):
\[
 P(z+tq)=\sum_{j=0}^{d}t^{d-j}P_j(z).
\]
Each \(P_j\) is homogeneous of degree \(j\) and invariant, since \(q\) is fixed. Evaluation at \(z=q\) gives
\[
 P_j(q)=\binom djP(q).
\]
The coefficient \(\binom dn\) is nonzero modulo \(p\): in characteristic \(p\), the coefficient of \(z^n\) in
\((1+z)^d=(1+z^{p^\nu})^m\) is \(m\). Consequently the invariant \(P_n\in\operatorname{Sym}^nV\) has nonzero image under \(\operatorname{Sym}^nq\). Rescale it so that this image is \(1\).

A vector-space splitting of \(q\), used only to compute a kernel, shows
\[
 \ker(\operatorname{Sym}^nq)
     =V_0\operatorname{Sym}^{n-1}V.
\]
Thus \(kP_n\) is the required invariant complement. The argument works for every connected reductive \(G\) because that is the scope of Haboush's theorem. In characteristic zero, complete reducibility splits the original equivariant exact sequence in degree one.

The polar calculation of Demazure's exposition, printed pages~138--144 \cite{C5B31Demazure1976}, is carried out above. The proof of geometric reductivity in its section~3 uses the Steinberg representation, Weyl-dimension and Serre-vanishing foundations; those, and Haboush's theorem itself, are cited, not reproved here.
\end{proof}

\subsection{Rational optimal destabilization over a perfect field}
\begin{proposition}[Kempf's rational cocharacter and parabolic]
\label{c5agbasic31:638}
Let \(k\) be a perfect field and \(G/k\) reductive, acting through a linearized finite-dimensional projective representation. Every unstable \(k\)-rational point has a destabilizing one-parameter subgroup defined over \(k\), with Hilbert--Mumford weight \(\mu<0\) in the source convention. For a \(k\)-defined invariant length function in Kempf's sense one may choose an optimal cocharacter, and its instability parabolic is defined over \(k\). Here the length comes on a maximal-torus cocharacter lattice from a positive-definite integral quadratic form, invariant under the Weyl group and the relevant Galois action; an arbitrary real positive-definite form is not being allowed.
\end{proposition}
\begin{proof}
We use Kempf's geometric optimality theorem and rationality argument, Theorems~6--7 of the 1976 first preprint as reproduced with Ian Morrison's 2018 transcription \cite{C5B31Kempf2018}. The first-preprint edition and its transcription are kept distinct from the revised 1978 journal paper. Mumford's preceding rational-destabilizer question is recorded in the GIT typescript, preface pages~ii--iii, cote~100, scans~36 and~034 \cite{GrothCote100}.

Let \(V\) be the representation giving the linearization, and lift the rational projective point to a nonzero \(v\in V(k)\). For a nontrivial cocharacter \(\lambda\), decompose \(v\) into its \(\lambda\)-weight components and put
\[
 m(v,\lambda)=\min\{a:v_a\ne0\}.
\]
With the specified convention, \(\mu([v],\lambda)=-m(v,\lambda)\). The Hilbert--Mumford criterion supplies \(m(v,\lambda)>0\) for some geometric cocharacter when the point is unstable. In particular a nontrivial cocharacter exists; the empty-cocharacter boundary for a trivial reductive group does not arise.

The length \(\|\lambda\|\) is positive on nonzero cocharacters, conjugation invariant, and Galois invariant. Its quadratic form has integral values on the cocharacter lattice. Such a \(k\)-defined invariant length can be obtained from a \(k\)-defined maximal torus by averaging a positive-definite integral form over the finite group generated by the Weyl action and the finite Galois action on its character lattice. Existence of a maximal torus over a perfect field is a named structural input. Integral, or equivalently suitably rational and rescaled integral, norms are part of the hypothesis: this rationality is needed in the lattice-attainment step of geometric optimality.

Kempf's geometric theorem applied over an algebraic closure gives a nonempty set \(\Lambda_v\) of primitive cocharacters maximizing
\[
 B(v)=\max_{\lambda\ne0}\frac{m(v,\lambda)}{\|\lambda\|}>0.
\]
Every member defines the same parabolic \(P(v)\), and every maximal torus of \(P(v)\) contains exactly one member of \(\Lambda_v\). The conjugacy assertion in the theorem is part of this input. The ratios here have the fixed vector \(v\); the unbound-vector substitutions in the 2018 transcription are not used. The finite-state argument underlying attainment chooses a state that is actually realized by a translate and then conjugates its optimizing cocharacter back. It does not assert that a single cocharacter simultaneously maximizes the states of every translate.

Since \(v\) is \(k\)-rational and the length is Galois invariant,
\[
 m(v,\sigma\lambda)=m(v,\lambda),\qquad
 \|\sigma\lambda\|=\|\lambda\|
\]
for every \(\sigma\in\operatorname{Gal}(\bar k/k)\). Thus \(\Lambda_v\) is Galois stable. The common parabolic is consequently Galois stable and descends to a parabolic \(P(v)\) over \(k\); perfectness ensures that the algebraic closure used here is the separable closure for this descent. Choose a maximal torus \(T\subset P(v)\) defined over \(k\), using again the perfect-field structural theorem for linear algebraic groups. The unique element of \(\Lambda_v\cap X_*(T_{\bar k})\) is Galois fixed, hence descends to a \(k\)-cocharacter of \(T\). It is optimal and has \(m(v,\lambda)>0\), so \(\mu([v],\lambda)<0\). Its associated parabolic is the descended \(P(v)\).

The geometric optimality theorem, the Hilbert--Mumford criterion and the existence of rational maximal tori are cited, not proved here.
\end{proof}

\begin{theorem}[An integral double-point inequality for a very ample surface]\label{c5agbasic32:645}
Let \(X\) be a smooth projective integral surface over an algebraically closed field of arbitrary characteristic, and let \(H\) be very ample. Write \(d=H^2\). There is a finite unramified map \(f:X\to\mathbb P^4\), with \(f^*\mathcal O(1)=\mathcal O_X(H)\), for which
\[
 X\times_{\mathbb P^4}X=\Delta_X\amalg Z,
 \qquad \dim Z=0\text{ or }Z=\varnothing,
\]
and
\[
 d^2=10d+5K_X\cdot H+K_X^2-c_2(X)+\operatorname{length}(Z).
\]
The last length is even, including in characteristic \(2\). Thus
\(d^2\ge10d+5K_X\cdot H+K_X^2-c_2(X)\), with equality exactly when \(X\) admits a closed immersion in \(\mathbb P^4\) inducing \(H\). If equality fails, the excess is at least \(2\).
\end{theorem}
\begin{proof}
Choose the embedding \(X\subset\mathbb P^r\) defined by \(H\). If \(r\le4\), compose it with a linear inclusion and take \(Z=\varnothing\). Suppose \(r\ge5\). Centers of projection to \(\mathbb P^4\) form the Grassmannian \(G\) of projective \((r-5)\)-planes, of dimension \(5(r-4)\). The union of the projective tangent planes of \(X\) is the proper image of a projective-plane bundle over \(X\), and has dimension at most \(4\). Centers containing a fixed point have codimension \(5\) in \(G\). The incidence with this tangent union therefore has dimension at most \(\dim G-1\); its image is closed. A center outside it misses \(X\) and all tangent planes.

For distinct points \(x,y\in X\), their images under projection coincide exactly when the center meets the secant line \(\overline{xy}\). Centers meeting a fixed line have codimension at least \(4\): introduce the intersection point on the line, of dimension \(1\), and use the codimension-\(5\) condition of containing that point. The secant incidence over \(X\times X\setminus\Delta_X\) thus has dimension at most \(\dim G\). It has finitely many irreducible components. Discard the closures of the images of nondominant components. For each dominant component, the generic fiber has dimension zero; the fiber-dimension theorem gives a nonempty open subset of \(G\) where its fibers have dimension at most zero. Intersect these finitely many opens with the tangent-avoidance open. This argument uses no generic separability assertion and no claim that the secant incidence is proper.

Choose a center in the resulting open. Its projection \(f\) has injective differential at every geometric point, hence is unramified, and is proper because \(X\) is projective. An unramified morphism is locally quasi-finite; properness therefore makes \(f\) finite. Its diagonal is an open immersion by Tag 02GE and a closed immersion by separatedness \cite{Stacks}. Its complementary subscheme \(Z\) is consequently open and closed in the fiber product, and is proper and zero-dimensional by the secant incidence. Thus \(Z\) is finite. We also obtain the exact sequence of vector bundles
\[
 0\longrightarrow T_X\longrightarrow f^*T_{\mathbb P^4}
 \longrightarrow N_f\longrightarrow0,
\]
with \(N_f\) of rank \(2\), since the first map is injective on every fiber.

Apply refined intersection with the diagonal of \(\mathbb P^4\) to \(X\times X\). This diagonal is a regular immersion of codimension \(4\), with normal bundle \(T_{\mathbb P^4}\). On the component \(\Delta_X\), the inverse-image immersion has normal bundle \(T_X\), and the excess bundle is precisely \(N_f\). Its contribution is \(c_2(N_f)\cap[X]\), by the excess formula. At any point of \(Z\), the ambient \(X\times X\) is regular of dimension \(4\), and the four local equations pulled back from the target diagonal cut out a zero-dimensional scheme. They are a system of parameters in a Cohen--Macaulay local ring and hence a regular sequence. Thus the contribution there is its local length, including any nonreduced structure. These are the complete excess and expected-dimension calculations of Tags 0FV7, 0FBM and 0FEA, with their bivariant proper-pushforward compatibility \cite{Stacks}.

The pushforward cycle \(f_*[X]\) has class \(d h^2\) in \(\operatorname{CH}^2(\mathbb P^4)\), because its degree against \(h^2\) is \(H^2=d\). Proper compatibility of the diagonal intersection therefore gives
\[
 d^2=\deg c_2(N_f)+\operatorname{length}(Z).
\]
The tangent sequence and the Euler sequence give
\[
 c(N_f)=\frac{(1+H)^5}{1-K_X+c_2(X)}.
\]
Its degree-two term is \(10H^2+5HK_X+K_X^2-c_2(X)\), proving the numerical formula.

Interchanging the two factors gives an involution of \(Z\). A fixed geometric point would have \(x=y\), hence belong to the diagonal, which is disjoint from \(Z\). All closed points of this finite scheme over the algebraically closed field therefore occur in distinct pairs. The involution identifies the corresponding Artinian local rings, so their lengths agree. This proves evenness without dividing by the order of the involution.

Finally length zero is equivalent to \(Z=\varnothing\). Then the diagonal of \(f\) is an isomorphism, so \(f\) is a proper monomorphism and hence a closed immersion by Tag 04XV. Conversely, for any closed immersion inducing \(H\), the same diagonal/excess calculation has no off-diagonal component and gives equality. The nonzero excess is a positive even integer, completing the proof.
\end{proof}
\paragraph{Sources.}
Compare Catanese--Oguiso, Sections~2 and~5 and introductory formula~(II) \cite{C5B32CataneseOguiso2020}, whose formulation assumes ordinary double points. The present proof uses a finite off-diagonal scheme and its length, so it does not require generic ordinary-double-point singularities in a particular characteristic. The diagonal, excess, expected-dimension and proper-monomorphism inputs, and the bivariant constructions of Tags 0FBK, 0FBL and 0B75, are from \cite{Stacks}; the general construction of Chow theory is cited, not proved here.

\subsection{Integral discriminants and the equation line}
The methods used here are Demazure's integral elimination theory, the
tautological quotient of a projective bundle, and the relative Cartier
criterion.  Division in the universal coefficient ring controls reduction
in characteristics dividing the degree; the two transformation weights
then determine the relative discriminant line.

\begin{theorem}[Demazure's integral divided discriminant]\label{c6disc:integral}
Let \(N\geq1\), \(d\geq2\),
\(U=\mathbb Z[a_\alpha:|\alpha|=d]\), and
\(F=\sum_{|\alpha|=d}a_\alpha X^\alpha\).  Normalize the homogeneous
resultant by \(\operatorname{Res}(X_1^{d-1},\ldots,X_N^{d-1})=1\), and put
\[
 D=N(d-1)^{N-1},\qquad w=d(d-1)^{N-1},\qquad
 a_{N,d}=\frac{(d-1)^N-(-1)^N}{d}.
\]
The positive content of
\(\operatorname{Res}(\partial_1F,\ldots,\partial_NF)\) is exactly
\(d^{a_{N,d}}\).  Its quotient by this integer is a primitive polynomial
\(\operatorname{Disc}_{N,d}\in U\).  For a degree-\(d\) form \(f\) over
any ring \(R\), its evaluation \(\operatorname{Disc}(f)\in R\) commutes
with every change of coefficient ring and satisfies
\[
 \operatorname{Disc}(\lambda f)=\lambda^D\operatorname{Disc}(f),\qquad
 \operatorname{Disc}(f\circ g)=\det(g)^w\operatorname{Disc}(f)
\]
for every \(\lambda\in R\) and every matrix \(g\in M_N(R)\), including
singular matrices.  Over a field \(k\), the discriminant vanishes exactly
when \(f,\partial_1f,\ldots,\partial_Nf\) have a common nonzero zero over
a finite extension of \(k\).
\end{theorem}
This is Demazure's Lemma~11 and Definition~4, Proposition~11(a)--(c),(e),
and Proposition~12 in \S5, pp.~361--366
\cite{C5B32Demazure2012}.  His content computation uses the resultant
recursion and two integral specializations; the transformation formulas
are polynomial identities before specialization.  The common-zero
criterion is proved by elimination and includes characteristics dividing
\(d\).  In particular, division by \(d^{a_{N,d}}\) takes place in \(U\),
before evaluation in \(R\).

\begin{lemma}[The equation line in the quotient convention]\label{c6disc:equation}
Let \(S\) be a scheme, let \(E\) be locally free of rank \(N\geq0\),
let \(M\) be invertible, and let
\(\varphi:M\to\operatorname{Sym}^dE\), with \(d\geq0\).
For the quotient projective bundle \(\pi:\mathbb P(E)\to S\), the equation
map is
\[
 \pi^*M\otimes\mathcal O_{\mathbb P(E)}(-d)
       \longrightarrow\mathcal O_{\mathbb P(E)}.
\]
If \(\varphi\) is a locally split subbundle inclusion, its source maps
isomorphically to the ideal of a relative effective Cartier divisor
\(X\subset\mathbb P(E)\), allowing the empty divisor.
On \(\mathbb P^1_k\),
\(\operatorname{Hom}(\mathcal O(1),\mathcal O)=0\), while a nonzero
linear form gives a nonzero map \(\mathcal O(-1)\to\mathcal O\).
\end{lemma}
\begin{proof}
Compose \(\pi^*\varphi\) with the degree-\(d\) tautological evaluation
\(\operatorname{Sym}^d\pi^*E\to\mathcal O(d)\), and tensor by
\(\mathcal O(-d)\).  This is the quotient convention of the Stacks
Project, Tag~01OA \cite{Stacks}.  A locally split inclusion remains
nonzero on each residue fiber.  Thus its fiber equation is a nonzero
homogeneous polynomial over a field and cuts a Cartier divisor.
The locally principal clause of Tag~062Y(3) makes the equation locus a
relative effective Cartier divisor over the arbitrary base.  Its ideal
is invertible; the surjection from the displayed invertible source to
this ideal is therefore an isomorphism.  Finally
\(\operatorname{Hom}(\mathcal O(1),\mathcal O)
=H^0(\mathbb P^1_k,\mathcal O(-1))=0\), whereas
\(H^0(\mathbb P^1_k,\mathcal O(1))\) is the space of linear forms,
by Tag~01XT.
If \(N=0\), then \(\mathbb P(E)=\varnothing\), and the equation and ideal assertions hold on the empty scheme. If \(d=0\), then \(\operatorname{Sym}^0E=\mathcal O_S\); a locally split inclusion of the invertible \(M\) into \(\mathcal O_S\) is an isomorphism at every stalk. Its equation is a unit and its zero locus is the empty effective Cartier divisor. Over a nonempty base, a positive-degree invertible subbundle of \(\operatorname{Sym}^d(0)=0\) cannot exist. These cases concern only the equation map; the discriminant keeps its stated positive-rank, degree-at-least-two domain.

\end{proof}

\begin{proposition}[The integral relative discriminant line]\label{c5agbasic32:673}
Let \(S\) be an arbitrary scheme, let \(E\) be locally free of constant
rank \(N\geq1\), let \(M\) be invertible, and let
\(\varphi:M\to\operatorname{Sym}^dE\), with \(d\geq2\), define
\(X\subset\mathbb P(E)\) in the quotient convention.  With \(D,w\) as
in Theorem~\ref{c6disc:integral}, there is a canonical section
\[
 \delta_\varphi\in
 \Gamma\bigl(S,M^{-D}\otimes(\det E)^w\bigr)
\]
whose local scalar is the divided discriminant of the representing form.
Its formation commutes with arbitrary base change.  If \(\varphi\) is
a locally split subbundle inclusion, equivalently its form is nonzero
on every residue fiber, then \(X\to S\) is smooth if and only if
\(\delta_\varphi\) generates its line bundle at every point.
\end{proposition}
\begin{proof}
The two covariance identities give the transition functions of the
section.  The nonzero-fiber hypothesis then supplies flatness through
Lemma~\ref{c6disc:equation}, so that Demazure's field criterion detects
relative smoothness.

Choose local frames \(m\) of \(M\) and \(e=(e_1,\ldots,e_N)\) of
\(E\), and write \(\varphi(m)=F_e(e)\).  The local expression is
\[
 \operatorname{Disc}(F_e)\,m^{-D}
       \otimes(e_1\wedge\cdots\wedge e_N)^w.
\]
Replacing \(m\) by \(am\) multiplies the coefficient discriminant by
\(a^D\), canceled by the dual frame.  A change \(e'=eg\) gives the
inverse linear substitution in the representing polynomial and therefore
multiplies its discriminant by \(\det(g)^{-w}\), canceled by the
determinant frame.  The expressions glue.  Their integral polynomial
definition proves compatibility with arbitrary base change.

A map from an invertible module into a finite locally free module has
nonzero residue at a point exactly when one of its coordinates is a
unit in the local ring.  It is then a split inclusion locally.  This
proves the stated equivalence of hypotheses.  Under them,
Lemma~\ref{c6disc:equation} makes \(X\to S\) flat and locally of finite
presentation.  For \(N\geq2\), the projective hypersurface Jacobian
criterion and Theorem~\ref{c6disc:integral} identify nonsmooth geometric
fibers with zeros of the discriminant.  A flat morphism locally of
finite presentation is smooth exactly when its geometric fibers are
smooth, by Tag~01V8 and preservation of smoothness under base change
\cite{Stacks}, and a section of a line is a generator at a point exactly when
its residue is nonzero.  These facts give the equivalence.  For \(N=1\),
the equation has the form \(aT^d\), with \(a\) invertible under the
subbundle hypothesis.  Its locus is empty and its divided discriminant
is \(a\), by Demazure's \S5, Example~3, p.~362.
\end{proof}
The relative construction is Mordant's Definition--Proposition~6.2.7,
pp.~89--90, in the convention obtained by replacing his bundle by
\(E^\vee\) and his equation line by \(M^{-1}\)
\cite{C5B32Mordant2024}.  The nonzero-fiber qualification in the geometric
criterion is explicit here; the integral section itself exists for every
\(\varphi\).

\begin{example}[The zero equation]\label{c6disc:zero-equation}
For a nonempty scheme \(S\), a bundle \(E\) of rank \(N\geq1\), an
invertible \(M\), and \(d\geq2\), the zero map
\(M\to\operatorname{Sym}^dE\) has equation locus
\(X=\mathbb P(E)\), smooth over \(S\), but
\(\delta_\varphi=0\), which generates no stalk of its line.
\end{example}
\begin{proof}
Its equation map is zero, so its ideal is zero.  The projective bundle
is smooth, while the discriminant polynomial has positive degree
\(D=N(d-1)^{N-1}\), hence vanishes at the zero form.  At every point
of the nonempty base a free module of rank one over the nonzero local
ring cannot be generated by zero.
\end{proof}

\begin{proposition}[Linear equations and the rank-one boundary]\label{c6disc:boundaries}
A subbundle inclusion \(M\hookrightarrow E\) defines the smooth
relative hyperplane \(\mathbb P(E/M)\subset\mathbb P(E)\); for this
degree-one family the discriminant invariant can be taken to be \(1\).
If \(E\) has rank one and \(d\geq2\), a subbundle inclusion
\(M\hookrightarrow E^{\otimes d}\) defines the empty locus and its
divided discriminant generates \(M^{-1}\otimes E^{\otimes d}\).
\end{proposition}
\begin{proof}
An invertible quotient of \(E\) annihilates \(M\) exactly when it
factors through \(E/M\), proving the hyperplane identification by the
quotient functor, Tag~01OA.  The locally free quotient has rank
\(N-1\); its projective bundle is smooth, including the empty bundle
when \(N=1\).  This justifies the constant invariant for subbundle
linear equations.  In rank one a subbundle inclusion between two lines
is an isomorphism.  Its local coefficient \(a\) is a unit, the equation
is \(aT^d\), and Demazure's Example~3 gives
\(\operatorname{Disc}(aT^d)=a\), as used above.
\end{proof}

\begin{example}[A conic in characteristic two]\label{c6disc:conic}
For the ternary quadratic form
\(q=ax^2+by^2+cz^2+uxy+vxz+tyz\), the divided discriminant is
\[
 \operatorname{Disc}(q)=4abc-at^2-bv^2-cu^2+uvt.
\]
Consequently \(x^2+yz\) over \(\mathbb F_2\) defines a smooth conic
with divided discriminant \(1\), although its derivative resultant
vanishes.
\end{example}
\begin{proof}
The derivative resultant is
\[
 \det\begin{pmatrix}2a&u&v\\u&2b&t\\v&t&2c\end{pmatrix}
 =2(4abc-at^2-bv^2-cu^2+uvt).
\]
The coefficient content is exactly \(2\); its division is Demazure's
\S5, Example~6, p.~363 \cite{C5B32Demazure2012}.  For \(x^2+yz\) the
integer value is \(-1\), hence \(1\) in characteristic two.  Its
partials are \(0,z,y\).  Their only common projective zero over any
extension field is \([1:0:0]\), which is not on the conic.  Thus the
conic is geometrically smooth while the derivative resultant is zero.
\end{proof}

\begin{example}[The coefficient degree of a ternary cubic]\label{c6disc:cubic-degree}
For \(f_\lambda=\lambda(x^3+y^3+z^3)\) over \(\mathbb Q[\lambda]\),
\[
 \operatorname{Res}(\partial_xf_\lambda,\partial_yf_\lambda,
                         \partial_zf_\lambda)=3^{12}\lambda^{12},
 \qquad \operatorname{Disc}(f_\lambda)=3^9\lambda^{12}.
\]
The coefficient degree of the ternary-cubic discriminant is twelve;
a nonzero degree-six polynomial cannot be this invariant.
\end{example}
\begin{proof}
The three partials are \(3\lambda x^2,3\lambda y^2,3\lambda z^2\).
The normalized resultant of the coordinate squares is \(1\) and its
degree in each input is \(4\), so the resultant is
\((3\lambda)^{12}\).  Here \(a_{3,3}=3\), hence division by \(3^3\)
gives the second equality.  This is the diagonal specialization in
Demazure's \S5, Examples~1 and~3, pp.~359, 362; Saito repeats its
Fermat value in \S5.3, p.~17 \cite{C5B32Demazure2012,C5B32Saito2012}.
Already at \(\lambda=2\), degree six would predict a factor \(2^6\)
instead of the actual \(2^{12}\).
\end{proof}

\begin{proposition}[Saito's Weierstrass sign]\label{c6disc:weierstrass-sign}
Let \(F\) be a ternary cubic and let \(W_F\) be the associated
Weierstrass equation defined by the integral coefficient polynomials
of Artin, Rodriguez-Villegas, and Tate, formula~(1.6).  With their
classical Weierstrass discriminant \(\Delta(W_F)\) and Demazure's
resultant normalization,
\[
 \operatorname{Disc}(F)=-\Delta(W_F).
\]
For the Fermat cubic the two values are \(3^9\) and \(-3^9\).
There is no further scalar factor in this normalization.  An
identification of the discriminant line with a twelfth power of the
Hodge line, by itself, does not determine this sign.
\end{proposition}
This is Saito's equation~(5.3.2), with the model in~(5.3.1),
\S5.3, p.~17 \cite{C5B32Saito2012}.  The model's coefficients and
classical invariants are those of \cite[(1.3), (1.6), p.~2;
Theorem~1, p.~4]{C6ArtinRodriguezVillegasTate2005}.  Saito compares
the two generating sections on the smooth universal locus: their
ratio is a unit, necessarily \(\pm1\), and the Fermat specialization
fixes it.  In that specialization \((a_1,a_2,a_3,a_4,a_6)
=(0,0,9,0,-27)\), so
\[
 b_2=b_4=b_8=0,\qquad b_6=-27,\qquad c_4=0,
 \qquad c_6=8\cdot3^6,
 \qquad\Delta=-27b_6^2=-3^9.
\]
Together with Example~\ref{c6disc:cubic-degree}, this gives the
negative sign.  Both sides are universal integral coefficient
polynomials, so the equality specializes to every ring, including
characteristics two and three.

\begin{proposition}[Plane cubics, the Hodge line and the discriminant]\label{c5agbasic32:674}
In the quotient convention, let \(\pi:\mathbb P(E)\to S\) have \(\operatorname{rank}E=3\), and let a locally split inclusion \(\varphi:M\to\operatorname{Sym}^3E\) define \(p:X\to S\). Then \(\mathcal O_S\to p_*\mathcal O_X\) is an isomorphism. If \(p\) is smooth, its Hodge sheaf \(\Lambda=p_*\Omega^1_{X/S}\) is invertible and
\[
 \Lambda\simeq\det E\otimes M^{-1},\qquad
 M^{-12}\otimes(\det E)^{12}\simeq\Lambda^{12}.
\]
If, in addition, \(E\) has a filtration with successive quotients \(\mathcal O_S,L^2,L^3\), and an isomorphism \(\Omega^1_{X/S}\simeq p^*L^{-1}\) is given, then
\[
 M\simeq L^6,\qquad\Lambda\simeq L^{-1},\qquad
 \text{the discriminant line is }L^{-12}.
\]
No section of \(p\) is required.
\end{proposition}
\begin{proof}
The nonzero-fiber equation gives a relative effective Cartier divisor, by the argument in Proposition~\ref{c5agbasic32:673}. Its ideal is \(\pi^*M\otimes\mathcal O(-3)\), and therefore
\[
 0\longrightarrow\pi^*M\otimes\mathcal O(-3)
 \longrightarrow\mathcal O_{\mathbb P(E)}
 \longrightarrow i_*\mathcal O_X\longrightarrow0
\]
is exact. For a projective plane over an arbitrary ring, the standard affine-cover computation gives
\[
 \pi_*\mathcal O=\mathcal O_S,\qquad
 \pi_*\mathcal O(-3)=0,\qquad R^1\pi_*\mathcal O(-3)=0.
\]
These are exactly EGA~III.1, 2.1.12--2.1.15, with no Noetherian assumption on the base \cite{C3EGAIIIone}. To see the particular vanishing directly, the degree-\(-3\) \v{C}ech complex on the three standard coordinate opens decomposes by Laurent monomials. A monomial summand is contractible unless every exponent is negative, in which case it contributes only in \v{C}ech degree~2. No Laurent monomial with all exponents nonnegative has weight \(-3\), so degree-zero cohomology vanishes; the preceding contraction also proves the degree-one vanishing over any coefficient ring. The degree~0 weight-zero calculation is the coefficient ring itself. Trivializing \(E\) and gluing yields the displayed relative identities. The projection formula for the invertible \(M\), and then the long exact sequence, prove \(p_*\mathcal O_X=\mathcal O_S\) canonically.

Suppose \(p\) is smooth. In the quotient convention, the relative Euler sequence is
\[
 0\longrightarrow\Omega^1_{\mathbb P(E)/S}
 \longrightarrow\pi^*E\otimes\mathcal O(-1)
 \longrightarrow\mathcal O\longrightarrow0.
\]
Taking determinants gives
\(\det\Omega^1_{\mathbb P(E)/S}=\pi^*(\det E)\otimes\mathcal O(-3)\). The conormal sequence is short exact since \(X\) is smooth over \(S\):
\[
 0\longrightarrow p^*M\otimes\mathcal O_X(-3)
 \longrightarrow\Omega^1_{\mathbb P(E)/S}|_X
 \longrightarrow\Omega^1_{X/S}\longrightarrow0.
\]
The last term has rank one. Cancelling the first determinant yields
\[
 \Omega^1_{X/S}\simeq p^*(\det E\otimes M^{-1}).
\]
The Euler and conormal inputs are Tags~0FMH and 06AA, and the line-bundle projection formula is Tag~01E8 \cite{Stacks}. Applying \(p_*\), using the already proved \(p_*\mathcal O_X=\mathcal O_S\), identifies \(\Lambda\) with \(\det E\otimes M^{-1}\). With \(N=d=3\), both exponents in Proposition~\ref{c5agbasic32:673} are~12, proving the discriminant-line assertion.

Finally the filtration of \(E\) gives \(\det E\simeq L^5\). Pushing forward the specified isomorphism \(\Omega^1_{X/S}\simeq p^*L^{-1}\) and applying the same projection formula gives \(\Lambda\simeq L^{-1}\). Combine this with \(\Lambda\simeq L^5\otimes M^{-1}\) to obtain \(M\simeq L^6\), and take twelfth powers to obtain the asserted discriminant line. Every step uses only the canonical structure morphism and the stated line isomorphisms, with no choice of a section of the cubic.
\end{proof}
\paragraph{Sources.}
The cohomology of projective space over an arbitrary base is EGA~III.1, 2.1.5--2.1.15 \cite{C3EGAIIIone}; the Euler, conormal, relative Cartier and projection-formula statements are from \cite{Stacks}. The quotient convention and the cancellation of the equation line are given explicitly above.

\subsection{Geometric hypotheses in specialization and Picard restriction}

Here a Noetherian space is connected in dimension at least \(h\) if
the complement of every closed subset of dimension less than \(h\)
is connected. In the examples below those complements are nonempty.
Ordinary connectedness of a generic fiber and connectedness of its
geometric generic fiber must be distinguished.

\begin{example}[Ordinary generic connectedness does not specialize]
\label{c6spec:ordinary-generic}
For every integer \(h\geq1\), set
\[
 R=\mathbb Z_{(5)},\qquad
 D=R[T]/(T^2+1),\qquad X=\mathbb P_D^{h+1}.
\]
The base \(\operatorname{Spec}R\) is regular and geometrically
unibranch, \(X\) is integral and dominates it, and the structural
morphism \(f:X\to\operatorname{Spec}R\) is proper and universally
open. Its generic fiber is integral of dimension \(h+1\) and is
connected in dimension at least \(h\), but its special fiber is
disconnected. Thus these hypotheses do not imply specialization
of ordinary connectedness in dimension.
\end{example}
\begin{proof}
The monic polynomial \(T^2+1\) is irreducible over \(\mathbb Q\),
so \(D\) is a domain. Both \(2\) and \(T\) are units in \(D\);
the derivative \(2T\) is therefore a unit. Consequently \(D/R\)
is finite \(\acute{e}\)tale and faithfully flat of rank two. The
composite defining \(f\) is proper, smooth and surjective, hence
universally open. The regular local base is geometrically unibranch.
Projective space over the domain \(D\) is integral.

The generic fiber is \(\mathbb P_{\mathbb Q(i)}^{h+1}\), viewed
as a \(\mathbb Q\)-scheme. Every nonempty open subset of this
irreducible space is connected, which gives the asserted
connectedness-in-dimension bound. In contrast,
\[
 D/5D\simeq\mathbb F_5\times\mathbb F_5,
 \qquad
 X_{\mathbb F_5}\simeq
 \mathbb P_{\mathbb F_5}^{h+1}\amalg
 \mathbb P_{\mathbb F_5}^{h+1},
\]
because \(T^2+1=(T-2)(T+2)\) modulo \(5\). The geometric generic
fiber also has two components: \(\mathbb Q(i)\otimes_{\mathbb Q}
\overline{\mathbb Q}\simeq\overline{\mathbb Q}\times
\overline{\mathbb Q}\). In particular the example does not have
geometrically connected generic fiber.
\end{proof}

The literal ordinary-fiber assertion in SGA~2, XIII, Corollary~2.2
has precisely this problem \cite[XIII.2.2]{C4SGA2Global}.
Its first proof sentence invokes ordinary Zariski connectedness
without an adequate geometric generic-fiber hypothesis. This
example does not supply a proof of the separate geometric-fiber
variant; that variant requires its own hypotheses and argument.

\begin{example}[A flat pinching with disconnected special puncture]
\label{c6spec:flat-pinching}
Let \(k\) be algebraically closed, and put
\[
\begin{split}
 B&=k[u,v,z,(u+v)^{-1}],\qquad t=uv,\\
 \mathfrak a&=(u,v-1,z),\qquad
 \mathfrak b=(u-1,v,z),\qquad
 I=\mathfrak a\cap\mathfrak b,\qquad A=k+I\subset B.
\end{split}
\]
The morphism \(\operatorname{Spec}A\to\operatorname{Spec}k[t]\)
is dominant, flat and of finite type, with integral source and
geometrically integral generic fiber of dimension two. At the
identified point of its special fiber, the local spectrum has two
two-dimensional branches meeting only at the closed point. Its
punctured spectrum is disconnected, before and after completion.
\end{example}
\begin{proof}
The ideals \(\mathfrak a,\mathfrak b\) are comaximal and
\(B/I\simeq k\times k\). The ring \(A\) is the inverse image of
the diagonal copy of \(k\). Since \(v\) has residues \((1,0)\),
every element of \(B\) is a sum of an element of \(A\) and a
scalar multiple of \(v\). Thus \(B=A+Av\) is finite over \(A\).
The Artin--Tate argument makes \(A\) a finite-type \(k\)-algebra:
choose the finitely many coefficients expressing products of the
module generators and the chosen \(k\)-algebra generators of
\(B\). They generate a Noetherian \(k\)-subalgebra \(A_0\subset A\)
over which \(B\) is finite, and its submodule \(A\) is then finite
over \(A_0\). Also \(A\) is a domain, and \(t=uv\) is
transcendental over \(k\). Hence \(A\) is torsion-free, and
therefore flat, over the principal ideal domain \(k[t]\).

The inclusion \(tB\subset I\subset A\) gives
\(A[1/t]=B[1/t]\). For \(K=k(t)\) the generic fiber has coordinate
ring
\[
 A\otimes_{k[t]}K\simeq
 K[u,u^{-1},z,(u^2+t)^{-1}],
\]
using \(v=t/u\) and \(u+v=(u^2+t)/u\).
Every field extension of \(K\) leaves a localization of a
polynomial ring in two variables at nonzero elements, so this
fiber is geometrically integral of dimension two.

The special-fiber map has a nonzero kernel which must be retained:
\[
 \ker(A/tA\longrightarrow B/tB)=tB/tA
 \simeq B/A\simeq k.
\]
Multiplication by the nonzerodivisor \(t\) gives the displayed
isomorphism. The kernel is square-zero because \(t^2B\subset tA\),
and is annihilated by \(I\), so it is supported at the identified
point only. Moreover
\[
 B/tB\simeq C_1\times C_2,
 \quad C_1=k[v,v^{-1},z],\quad C_2=k[u,u^{-1},z].
\]
The image of \(A/tA\) is \(C_1\times_k C_2\), where both residue
maps evaluate at \((1,0)\). This ring is reduced. If
\(Q=(A/tA)_{I/tA}\), then
\[
 Q_{\mathrm{red}}\simeq
 k[v,z]_{(v-1,z)}\times_k k[u,z]_{(u-1,z)}.
\]
The two factors are regular local domains of dimension two. The
minimal primes of their fiber product are the two projection
kernels, whose sum is its maximal ideal. Removing the closed
point consequently leaves a disjoint union of two nonempty
punctured spectra. The square-zero kernel does not change this
underlying topological space.

In a fiber product \(R_1\times_k R_2\) of local rings with the
same residue field, its maximal ideal and its powers are
\(\mathfrak m_1\oplus\mathfrak m_2\) and
\(\mathfrak m_1^n\oplus\mathfrak m_2^n\). Therefore
\[
 \widehat{Q_{\mathrm{red}}}\simeq
 k[[v-1,z_1]]\times_k k[[u-1,z_2]].
\]
Exactness of completion on finite modules over a Noetherian ring
retains the same length-one square-zero kernel in \(\widehat Q\).
The displayed reduced completion again has two branches meeting
only at its closed point. Its puncture, and thus that of
\(\widehat Q\), is disconnected.
\end{proof}

This example addresses the local-specialization step in the
argument following SGA~2, XIII, Corollary~2.2. Geometric integrality
of a generic surface does not justify replacing an arbitrary
special local ring by its normalization while preserving the
claimed local connectedness.

\begin{example}[The morphism to projective space matters]
\label{c6spec:constant-hyperplane}
Choose a hyperplane \(H\subset\mathbb P_k^n\) and a point
\(q\notin H\). The constant morphism
\(f:\mathbb P_k^{h+1}\to\mathbb P_k^n\) with value \(q\)
has empty inverse image of \(H\), although its source is
integral, projective, of dimension \(h+1\), and connected in
dimension at least \(h\). In particular properness of the
morphism does not suffice for an unrestricted nonempty connected
hyperplane conclusion.
\end{example}
\begin{proof}
The defining linear form of \(H\) pulls back to a nonzero
constant section of the trivial line bundle; its zero scheme is
empty. The assertions about the source follow from irreducibility.
For a finite morphism, in contrast, \(f^*\mathcal O(1)\) is ample.
Choose a positive power which is very ample. The zero sets of a
section and of its power agree, and the latter is a hyperplane
section for the resulting embedding. The ample-section
connectedness conclusion therefore follows with the precise
component-dimension and connectedness bounds of that theorem;
compare SGA~2, XIII, Corollary~2.3 \cite{C4SGA2Global}.
This argument supplies no extension to a general proper morphism
whose image or Stein factor fails those necessary dimension
conditions.
\end{proof}

\begin{proposition}[Picard identity components along a smooth ample divisor]
\label{c6spec:picard-identity}
Let \(X\) be smooth connected projective of dimension \(n\) over
an algebraically closed field \(k\), and let \(Y\subset X\) be
a smooth ample divisor. If \(n\geq2\), the kernel of
\[
 \operatorname{Pic}^0(X)(k)\longrightarrow
 \operatorname{Pic}^0(Y)(k)
\]
is finite and \(p\)-primary when \(\operatorname{char}k=p>0\),
and is zero in characteristic zero. If \(n\geq3\), this map
is surjective. These are assertions on geometric points and
do not identify possibly nonreduced Picard schemes.
\end{proposition}
\begin{proof}
The reduced Picard identity components are abelian varieties;
the required properness is Grothendieck's Picard theorem
\cite[2.1(ii)]{C3FGA236}. SGA~2, XII, Corollary~3.5 gives
surjectivity of \(\pi_1(Y)\to\pi_1(X)\) for \(n\geq2\), and
an isomorphism for \(n\geq3\) \cite{C4SGA2Global}.
Here the stated depth bounds hold because \(X\) is smooth,
and the purity condition away from \(Y\) holds because those
local rings are regular. Thus no assertion based solely on
dimension for an arbitrary projective scheme is being used.

For every prime \(\ell\) invertible in \(k\), Kummer theory
identifies \(\operatorname{Pic}(X)[\ell^r]\) with
\(H^1(X,\mu_{\ell^r})\), and likewise for \(Y\); the global
units are constants and are divisible. Fundamental-group
surjectivity therefore excludes prime-to-characteristic torsion
from the restriction kernel. A positive-dimensional abelian
subvariety in the kernel would have nonzero \(\ell\)-torsion.
The kernel of the homomorphism of reduced Picard varieties is
thus finite; its group of geometric points is \(p\)-primary,
or zero in characteristic zero.

When \(n\geq3\), fundamental-group isomorphism also identifies
the \(\ell\)-adic Tate modules of the two Picard varieties.
Indeed the N\'eron--Severi groups are finitely generated and
their finite torsion contributes nothing to the inverse limit
under multiplication by \(\ell\). The two abelian varieties
have the same dimension, since the rank of their Tate modules
is twice their dimension. A homomorphism between them with
finite kernel is consequently an isogeny, and is surjective
on points over the algebraically closed field. Passing between
a Picard scheme and its reduction does not change these points.
\end{proof}

\begin{proposition}[Generic injectivity on Picard-tau points]
\label{c6spec:generic-picard-tau}
Let \(X\) be smooth projective over an algebraically closed
field, with every component of dimension at least two, and
fix a very ample linear system. There is a nonempty open
subset of its smooth-member parameter space such that, for
every member \(Y\) in that open,
\[
 \operatorname{Pic}^{\tau}(X)(k)\longrightarrow
 \operatorname{Pic}^{\tau}(Y)(k)
\]
is injective. Here \(\operatorname{Pic}^{\tau}\) consists of
classes with torsion N\'eron--Severi class. The kernel group
scheme can still be infinitesimal.
\end{proposition}
\begin{proof}
It suffices to work on each of the finitely many smooth
connected components. Write \(\Omega\) for an algebraic
closure of the parameter-space function field. The geometric
generic member \(Y_\Omega\) is smooth and integral. By the
preceding argument its Picard identity-component restriction
has finite kernel. Since \(\operatorname{Pic}^{\tau}(X)\)
has finitely many components, all proper translates of its
identity component, the full Picard-tau kernel is finite as
well.

Every geometric point in this finite kernel has some finite
order \(N\). The scheme \(\operatorname{Pic}^{\tau}(X)[N]\)
is finite over \(k\), so each of its geometric points is
defined over the algebraically closed original field \(k\).
Proposition~\ref{c4agbasic23-506}, applied to the finite
commutative group scheme \(\mu_N\), detects its nontriviality
on \(Y_\Omega\): Kummer theory identifies its original-field
torsor class with the corresponding \(N\)-torsion line bundle,
because the global units on \(X\) and \(Y_\Omega\) are
divisible constants. Thus the geometric generic kernel has
only its identity as a geometric point. This step treats
\(p\)-power torsion as well as prime-to-\(p\) torsion; an
\(\ell\)-adic argument alone would not suffice.

To obtain one open parameter set, let \(T\) be the
smooth-member parameter space and let \(\mathcal K\) be
the kernel of the relative restriction homomorphism from
\(\operatorname{Pic}^{\tau}(X)\times T\) to the relative
Picard scheme of the universal member. The latter is separated,
and the former is proper and of finite type; hence \(\mathcal K\)
is proper over \(T\). Its generic fiber is finite. Upper
semicontinuity of fiber dimension followed by proper
quasi-finite finiteness makes \(\mathcal K\) finite after
shrinking \(T\). On an affine open write its finite algebra
as \(\mathcal A\), with augmentation ideal \(\mathcal J\)
given by the identity section. The generic fiber has only
that geometric point, so \(\mathcal J\) is nilpotent there.
Some \(\mathcal J^N\) vanishes after one further shrinking,
since it is a finite module. Every resulting geometric
fiber therefore has only the identity point. The intersection
of the finitely many opens for the components proves the claim.
\end{proof}

\begin{example}[The dimension-two boundary for Picard-zero surjectivity]
\label{c6spec:plane-cubic}
Over every algebraically closed field, the third Veronese
embedding of \(X=\mathbb P^2\) has general smooth hyperplane
section a smooth plane cubic \(Y\). Then
\[
 \operatorname{Pic}^0(X)=0,
 \qquad \operatorname{Pic}^0(Y)\text{ is an elliptic curve},
\]
so restriction is not surjective on geometric points.
For smooth projective schemes with a fixed very ample
linear system, the corrected pointwise bounds are generic
injectivity in component dimensions at least two and generic
bijectivity in component dimensions at least three.
\end{example}
\begin{proof}
The smooth plane cubics form a nonempty open subset of the
nine-dimensional projective space of cubic equations in every
characteristic. Indeed, at a fixed point, vanishing of the
equation and its two first local derivatives imposes three
independent linear conditions: the local monomials \(1,x,y\)
occur in the degree-three system. The singular incidence
therefore has dimension at most \(2+6=8\), and its image is
closed by properness of the point parameter. A smooth plane
cubic is integral, since distinct plane components would
meet and produce a singularity. Adjunction gives genus one;
a rational point over the algebraically closed field identifies
its Picard variety with an elliptic curve.

On the other hand \(\operatorname{Pic}(\mathbb P^2)=
\mathbb Z[\mathcal O(1)]\), with zero algebraically trivial
subgroup. Also \(H^1(\mathbb P^2,\mathcal O)=0\), so its
Picard identity component has no infinitesimal part.
The restriction from this trivial group to the nontrivial
elliptic group cannot be surjective. Finally,
Proposition~\ref{c6spec:generic-picard-tau} supplies generic
injectivity on the identity component, and
Proposition~\ref{c6spec:picard-identity} supplies surjectivity
in dimension at least three. Their combination gives the
stated corrected bounds with all the smoothness and ampleness
hypotheses retained.
\end{proof}

\begin{example}[A dominant projective map can kill generic cohomology]
\label{c6spec:dominant-cohomology}
Over an algebraically closed field of characteristic zero, let
\(E\) be an elliptic curve, choose a finite nonconstant morphism
\(h:E\to\mathbb P^1\), and set
\[
 X=E\times\mathbb P^1,\qquad
 f=h\circ\operatorname{pr}_1:X\longrightarrow\mathbb P^1.
\]
The scheme \(X\) is smooth connected projective of dimension
two and \(f\) is dominant and projective. Nevertheless every
class of \(H^1(X,\mathcal O_X)=k\) restricts to zero on the
inverse image of the geometric generic hyperplane of
\(\mathbb P^1\). Thus the generic restriction theorem for a
projective embedding does not extend to arbitrary dominant
projective morphisms with no additional hypotheses.
\end{example}
\begin{proof}
Write \(d=\deg h\). It is at least two, because a degree-one
map between the smooth proper curves would identify their
function fields and hence the curves, contrary to their
different genera. Characteristic zero makes the extension
of function fields separable. Over the geometric generic
point of \(\mathbb P^1\), the inverse image under \(h\) is
therefore \(d\) reduced points. A hyperplane of \(\mathbb P^1\)
is a point, so its geometric generic inverse image under
\(f\) is a disjoint union of \(d\) projective lines.
It has zero \(H^1(\mathcal O)\). Projection to \(E\), or
the coherent K\"unneth formula, gives
\[
 H^1(E\times\mathbb P^1,\mathcal O)
 =H^1(E,\mathcal O_E)\otimes H^0(\mathbb P^1,\mathcal O)
 =k,
\]
because \(H^1(\mathbb P^1,\mathcal O)=0\). This proves the
claimed failure of injectivity. The morphism is projective
by its closed graph in \(X\times\mathbb P^1\).
\end{proof}

\begin{example}[Nonnegative graded finiteness loses negative vanishing]
\label{c6spec:positive-grading}
Take \(X=U=\mathbb P_k^1\), \(Z=\varnothing\),
\(F=\mathcal O_X\), and \(n=1\). Then
\[
 \bigoplus_{m\geq0}H^0(U,F(m))=k[x_0,x_1],\qquad
 \bigoplus_{m\geq0}H^1(U,F(m))=0
\]
are finitely generated over the homogeneous coordinate ring,
but \(h^1(U,F(-m))=m-1\) for every \(m\geq2\).
Consequently finite generation of the nonnegative pieces
does not imply eventual negative-twist vanishing through
degree \(n\).
\end{example}
\begin{proof}
The first equality identifies the standard homogeneous
degree-\(m\) polynomials with the global sections of
\(\mathcal O(m)\). On the two standard affine charts, the
\v{C}ech computation gives
\[
 H^1(\mathbb P^1,\mathcal O(-m))
 \simeq
 k[z,z^{-1}]/\bigl(k[z]+z^{-m}k[z^{-1}]\bigr).
\]
For \(m\geq2\) the surviving Laurent monomials have
exponents \(-1,-2,\ldots,-m+1\), giving dimension \(m-1\).
For nonnegative twists the analogous quotient is zero.
Thus all the asserted graded finiteness holds, while
negative-twist vanishing fails indefinitely.

A finitely generated \(\mathbb Z\)-graded module over a
nonnegatively graded ring is bounded below: choose homogeneous
generators and use the minimum of their finitely many degrees.
This elementary bound is lost when the negative pieces are
discarded before testing finite generation. The corrected
criterion must retain all integer twists or separately impose
the negative vanishing. The simultaneous finiteness result
in SGA~2, XII.5.2 is a distinct statement from such an
extra vanishing requirement \cite{C4SGA2Global}.
\end{proof}

\begin{example}[Conductor classes on a cuspidal line-bundle space]
\label{c6spec:cuspidal-picard}
Let \(k=\mathbb C\), let
\(X\subset\mathbb P^2_k\) be the cuspidal cubic
\(y^2z=x^3\), and let \(p:T\to X\) be the total space of
any line bundle. There are natural additive subgroups
\[
 k\subset\operatorname{Pic}(X),\qquad
 k[w]\subset\operatorname{Pic}(T),
\]
with pullback inducing the inclusion of constants. The
class represented by \(1+\epsilon w\) in the conductor
gluing ring \(k[w,\epsilon]/(\epsilon^2)\) is not in the
image of \(\operatorname{Pic}(X)\). Hence pullback to a
line-bundle total space need not be surjective for a
projective integral scheme without normality.
\end{example}
\begin{proof}
The normalization \(\nu:\mathbb P^1\to X\) is an
isomorphism away from the cusp. Near the cusp its rings
are \(k[s^2,s^3]\subset k[s]\). Their conductor is
\(s^2k[s]\), so the conductor subschemes are
\[
 D=\operatorname{Spec}k,
 \qquad \widetilde D=
 \operatorname{Spec}k[\epsilon]/(\epsilon^2).
\]
Locally this is a fiber-product square of rings with a
surjective map to the conductor quotient. Gluing trivial
invertible modules on the two sides by a unit \(c\) on
\(\widetilde D\) gives an invertible module on \(X\).
In a fiber-product ring its module consists explicitly
of pairs whose images differ by the multiplier \(c\).
Locally lifting the multiplier through the surjective
map verifies that this module is free of rank one.
A change of trivialization on either side multiplies
\(c\) by a unit from that side; these are exactly the
changes which give an isomorphic gluing. This is the
rank-one conductor-patching construction; compare
Ferrand's finite-projective equivalence
\cite[2.2(iv), pp.~559--563]{C5B33Ferrand2003}.

Consequently the quotient of units on \(\widetilde D\)
by units from \(\mathbb P^1\) and \(D\) injects into
\(\operatorname{Pic}(X)\), with image the kernel of
\(\operatorname{Pic}(X)\to\operatorname{Pic}(\mathbb P^1)\):
the other conductor side has trivial Picard group.
The quotient is
\[
 \frac{(k[\epsilon]/\epsilon^2)^*}{k^*}
 =\{1+\epsilon a:a\in k\}\simeq(k,+).
\]

The morphism \(p\) is flat. Tensoring the exact
fiber-product sequence with its local coordinate
algebras therefore preserves the conductor square.
Its normalized side \(\widetilde T\) is the corresponding
line-bundle space over \(\mathbb P^1\). A frame near
the cusp identifies the conductor sides with
\[
 D_T=\operatorname{Spec}k[w],\qquad
 \widetilde D_T=
 \operatorname{Spec}k[w,\epsilon]/(\epsilon^2).
\]
Every unit on \(\widetilde T\) comes from
\(\mathbb P^1\): on any trivializing integral affine
open, the units of \(R[w]\) are precisely \(R^*\),
and these pullbacks glue. Thus its global units are
\(k^*\). The global units on \(D_T\) are also
\(k^*\), whereas those on \(\widetilde D_T\) are
\(k^*(1+\epsilon k[w])\). The same gluing calculation
therefore injects \((k[w],+)\) into
\(\operatorname{Pic}(T)\), and naturality sends the
subgroup \(k\) on \(X\) to constant polynomials.

It remains to exclude pullback of an arbitrary class
on \(X\), not only of a class already in that subgroup.
Suppose \(p^*M\) were the gluing class represented by
\(1+\epsilon w\). Its pullback to \(\widetilde T\)
is trivial. Restricting to the zero section of
\(\widetilde T\to\mathbb P^1\) shows that
\(\nu^*M\) is trivial. Hence \(M\) belongs to the
conductor subgroup \(k\) just computed, and its
pullback corresponds to a constant polynomial.
This contradicts the injectivity of the \(k[w]\)
gluing subgroup. No computation of the whole Picard
group of \(\widetilde T\) is needed.
\end{proof}

\begin{example}[Picard classes do not control categorical faithfulness]
\label{c6spec:formal-faithfulness}
Let \(X=\mathbb A_k^1\), \(Y=\{0\}\), and
\(\widehat X=\operatorname{Spf}k[[t]]\).
All positive cohomology groups of the conormal powers
on \(Y\) vanish, but restriction of line bundles
from \(\widehat X\) to \(Y\) is not faithful even
when only isomorphisms are retained. For the category
with all module homomorphisms, the hyperplane pair
\(\mathbb P^3,\mathbb P^2\) gives a projective
example with all conormal \(H^1\) groups vanishing.
\end{example}
\begin{proof}
On the formal affine disc, \(1+t\) is a unit with
inverse \(\sum_{j\geq0}(-t)^j\). It is a nonidentity
automorphism of \(\mathcal O_{\widehat X}\), but
restricts to the identity on \(Y\). Positive cohomology
of any module on the point \(Y\) vanishes. Both Picard
class groups in this example are zero, so their
comparison is an isomorphism despite this failure
of faithfulness on automorphisms.

For the second example, write \(I=\mathcal O_{\mathbb P^3}(-1)\)
for the hyperplane ideal. Then
\(I^m/I^{m+1}=\mathcal O_{\mathbb P^2}(-m)\), and
\(H^1(\mathbb P^2,\mathcal O(-m))=0\) for every
\(m>0\). The defining linear form gives a formal
map \(\mathcal O\to\mathcal O(1)\) which reduces
to zero on \(Y\) but is nonzero modulo \(I^2\).
Thus the formal map itself is nonzero.

For completeness, Picard classes still compare
correctly in this projective example. If
\(Y_m=V(I^{m+1})\), the square-zero unit sequence
\[
 0\longrightarrow I^m/I^{m+1}
 \xrightarrow{a\mapsto1+a}\mathcal O_{Y_m}^*
 \longrightarrow\mathcal O_{Y_{m-1}}^*
 \longrightarrow1
\]
makes \(\operatorname{Pic}(Y_m)\to
\operatorname{Pic}(Y_{m-1})\) injective. Every
\(\mathcal O_{\mathbb P^2}(r)\) extends from
\(\mathbb P^3\), making these maps surjective
as well. The global units at all finite levels
are constants and their transition maps are
surjective. Compatible invertible sheaves and
compatible isomorphisms therefore identify the
formal Picard group with \(\mathbb Z\), just
as on \(Y\).

The distinction is explicit in the square-zero
Picard comparison of SGA~2, XI.1.1 and its
following paragraph \cite{C4SGA2Global}. Vanishing
of the indicated \(H^1\) groups controls the
kernel on isomorphism classes; \(H^2\) controls
existence of lifts. Faithfulness on the groupoid
also requires injectivity on global units. For
all module homomorphisms one needs the relevant
comparisons of \(H^0(M^\vee\otimes N)\) for every
pair of line bundles. Neither requirement follows
from the stated \(H^1\) and \(H^2\) vanishings.
\end{proof}

\subsection{An explicit fierce cover with a genus-two exceptional curve}

\begin{theorem}[A fierce quadratic cover above a genus-two exceptional curve]
\label{c6wild:fierce-cover}
Let \(k\) be algebraically closed of characteristic two. Put
\[
 \begin{split}
 F&=b^2+(t^5+t^2a^2)b+a^5,\qquad
 F_0=b^2+t^5b+a^5,\\
 G&=d^2+(c^4+t^3+t^4c^2)d
           +tc^5+t^2c^7+t^4c^6+t^6c^5,
 \end{split}
\]
and let \(S=V(F)\), \(S_0=V(F_0)\) and \(T=V(G)\).
Then the following assertions hold.
\begin{enumerate}
\item The polynomials \(F,F_0\) are irreducible. Both \(S\)
and \(S_0\) are normal Gorenstein surfaces with the origin as
their unique singular point. Their strict transforms under the
\((2,5,1)\)-weighted blowup resolve them and are isomorphisms
away from the origin. Each reduced exceptional divisor is a
single smooth curve \(C\), the projective model of
\(y^2+y=x^5\), with
\[
                 g(C)=2,\qquad C^2=-1.
\]
The discrepancy of this curve over \(S\) is \(-3\).
\item The assignments
\[
 \varphi:T\longrightarrow S,
 \qquad(a,b,t)=(c^2+t^2c,t^2d+c^5,t)
\]
give a finite morphism of degree two, identifying the normal
surface \(T\) with the normalization of \(S\) in the
separable quadratic field
\[
 L=k(S)(z),\qquad z^2+tz=a/t^2,
 \qquad c=tz,\quad d=(b+c^5)/t^2.
\]
Its Galois involution is
\[
 \sigma(c,d,t)=(c+t^2,d+c^4+t^6c+t^8,t),
 \qquad \sigma(z)=z+t.
\]
\item The map \(\varphi\) is étale over \(S\setminus\{0\}\).
Its fiber over the origin has one point as its support. This
point is a singular, nonrational double point of \(T\), and
\(T\) is smooth elsewhere.
\item At the generic point of \(C\), let \(O\) be the
valuation ring, with uniformizer \(t\) and residue field
\(k(C)\). Put \(x=a/t^2\). The full integral closure is
\[
 O[z],\qquad z^2+tz+x=0.
\]
It is a DVR with uniformizer \(t\), residue field
\(k(C)(\sqrt{x})\), and different ideal \((t)\).
Thus the extension of this valuation is unique, its ramification
index is one, its residue extension is purely inseparable of
degree two, and its different exponent is one. The inertia
group is the whole quadratic group.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The target hypersurfaces.}
Both equations are monic quadratics in \(b\) over \(k[a,t]\).
A nontrivial factorization would be into monic linear factors
and would specialize at \(t=0\) to a factorization of
\(b^2+a^5\). The latter is irreducible, since \(a^5\) is
not a square in \(k(a)\). Gauss's lemma also proves
irreducibility over the fraction field. The derivatives are
\[
 F_a=a^4,\quad F_b=t^5+t^2a^2,\quad F_t=t^4b;
 \qquad
 (F_0)_a=a^4,\quad(F_0)_b=t^5,\quad(F_0)_t=t^4b.
\]
Their simultaneous vanishing on either hypersurface forces
\(a=t=b=0\). That point is indeed singular, since neither
equation has a linear term. A hypersurface is Gorenstein and
Cohen--Macaulay, and the isolated singular locus has codimension
two. Serre's criterion proves normality
\cite[Tag 031S]{Stacks}.

\emph{The weighted blowup.}
For \(m\geq0\), let \(I_m\) be the ideal spanned by the
monomials of weight at least \(m\), and form
\(\operatorname{Proj}\bigoplus_{m\geq0}I_m u^m\).
The algebra is generated by
\(au,au^2,bu,\ldots,bu^5,tu\). Its Proj is projective over
\(\mathbb A^3\), and away from the origin the filtration
becomes the unit filtration, so the map is an isomorphism.
The reduced exceptional divisor has weighted coordinates
of weights \((2,5,1)\).

In the \(t\)-chart set
\[
                   a=t^2x,\qquad b=t^5y.
\]
After removal of the exceptional factor \(t^{10}\), the
equations are
\[
 y^2+y+tx^2y+x^5=0,
 \qquad y^2+y+x^5=0.
 \tag{1}\label{c6wild:t-chart}
\]
For the first, the \(x\)- and \(y\)-derivatives are
\(x^4\) and \(1+tx^2\), which never vanish together;
the second has \(y\)-derivative one. Hence both charts are
smooth, and their exceptional affine curve is
\(y^2+y=x^5\). This curve is irreducible: a rational root in
\(k(x)\) of its monic equation would lie in \(k[x]\), but
the degree of a nonconstant \(v^2+v\) is even.

Every remaining exceptional point has \(a,b\ne0\), because
the initial form at the weighted coordinate \(t=0\) is
\(b^2+a^5\). On this second chart take
\[
 r=b/a^2,\qquad v=a^5/b^2,\qquad s=ta^2/b.
\]
These are intrinsic coordinates with \(v\) invertible. The
exponent matrix has determinant \(-1\), and their weights
are \(1,0,0\), respectively. Thus the chart ring is
\(k[r,s,v,v^{-1}]\), with inverse monomials
\[
                 a=r^2v,\qquad b=r^5v^2,\qquad t=rs.
\]
The strict-transform equations, after division by
\(r^{10}v^2\), are
\[
 v^2+v^3+s^5+rs^2v^2=0,
 \qquad v^2+v^3+s^5=0.
 \tag{2}\label{c6wild:infinity-chart}
\]
Their \(v\)-derivative is the unit \(v^2\). At infinity
\(r=s=0\), they give \(v=1\), so there is exactly one
additional point. These two smooth charts cover the entire
exceptional divisor. This calculation establishes smoothness
intrinsically, without taking a quotient by a nonreduced
group scheme in characteristic two.

\emph{Genus, self-intersection and discrepancy.}
On \(C\) near its point at infinity, \(s\) is a uniformizer,
and
\[
 x=v/s^2,\quad y=v^2/s^5,\quad
 v^2+v^3+s^5=0,
 \qquad dv=s^4v^{-2}\,ds.
\]
Consequently \(dx=s^2v^{-2}\,ds\). On the affine chart
the map to the \(x\)-line is étale, so \(dx\) has no zero
or pole there. Its divisor is \(2\infty\), whence
\(2g(C)-2=2\) and \(g(C)=2\). In particular \(dx\ne0\)
in the function field, so \(x\) is not a square.

The exceptional curve has equations \(t=0\) and \(r=0\)
in the two charts, with \(t=rs\). Thus the section \(t\)
of its conormal line bundle has a single simple zero at
infinity. That line bundle has degree one, so \(C^2=-1\).
Equivalently, \(\operatorname{div}(t)=C+D\), where \(D\)
meets \(C\) transversely once; intersection with this
principal divisor gives \(C^2+1=0\). The same calculation
applies to \(S_0\). Since \(S\) is Gorenstein and the
resolution has only this exceptional component, write
\(K_{\widetilde S}=\pi^*K_S+\alpha C\). Adjunction gives
\[
 2=(K_{\widetilde S}+C)C=(\alpha+1)C^2,
 \qquad\alpha=-3.
\]

\emph{The exceptional valuation.}
At the generic point of \(C\), (1) shows that \(t\) is
a uniformizer. The reduction of \(Z^2+tZ+x\) is the
irreducible polynomial \(Z^2+\bar x\), by the preceding
nonsquare calculation. A root over \(\operatorname{Frac}O\)
would be integral over the DVR and hence belong to \(O\),
contradicting this reduction. Thus the polynomial gives a
quadratic field extension; its derivative \(t\ne0\)
makes the extension separable.

The finite free algebra \(O[z]\) has field quotient by
\(t\), so it is local with maximal ideal \((t)\).
It is a one-dimensional regular local domain and hence a
DVR. Its integral closedness identifies it with the full
normalization of \(O\) in \(L\). This proves uniqueness,
\(e=1\), and the purely inseparable residue degree two.
The monogenic different formula gives \((t)\)
\cite[Tag 0BWI]{Stacks}. It can also be checked without any
residue-separability assumption: on the basis \(1,z\), the
trace pairing is
\[
                   \begin{pmatrix}0&t\\t&t^2\end{pmatrix}.
\]
The two conditions \(\operatorname{Tr}(w)\in O\) and
\(\operatorname{Tr}(wz)\in O\) give precisely
\(w\in t^{-1}O[z]\). The complementary module is therefore
\(t^{-1}O[z]\), and the different is \(tO[z]\).
The automorphism \(z\mapsto z+t\) induces the identity on
the entire residue field \(k(C)(\sqrt x)\), so its inertia
group is all of \(\mathbb Z/2\mathbb Z\).

\emph{The finite normal model.}
Direct expansion in characteristic two gives
\[
 F(c^2+t^2c,t^2d+c^5,t)=t^4G(c,d,t).
 \tag{3}\label{c6wild:identity}
\]
The element \(c\) is integral over \(k[S]\), through
\(c^2+t^2c+a=0\), and \(d\) is integral after adjoining
\(c\), through the monic equation \(G=0\). Hence
\(\varphi\) is finite. After inverting \(t\), (3) gives
the inverse presentations
\[
 k[T][1/t]\simeq
 k[S][1/t][c]/(c^2+t^2c+a),
 \qquad d=(b+c^5)/t^2.
\]
The right side is free of rank two over \(k[S][1/t]\)
and has the already established quadratic field as its
generic fiber, under \(c=tz\); it is therefore a domain.
Since \(G\) is monic in \(d\), \(k[T]\) is free over
\(k[c,t]\), and \(t\) is a nonzerodivisor. Thus \(k[T]\)
embeds in this localization and is itself a domain, with
fraction field \(L\).

Over \(t\ne0\) the quadratic presentation is étale,
its derivative being \(t^2\), so \(T\) is smooth there.
At \(t=0\), \(G_d=c^4\); thus it is smooth wherever
\(c\ne0\). At \(c=t=0\), its equation gives \(d=0\).
All partial derivatives vanish at this point, and the
quadratic part of \(G\) is \(d^2\), so it is a singular
double point. Again the hypersurface normality criterion
shows that \(T\) is normal. Its finiteness over \(S\)
and its function field identify it with the specified
normalization.

The displayed \(\sigma\) fixes \(a,b,t\). In fact
\[
 (c+t^2)^2+t^2(c+t^2)=c^2+t^2c,
\]
and
\[
 t^2(d+c^4+t^6c+t^8)+(c+t^2)^5=t^2d+c^5.
\]
Equation (3), in the polynomial domain, then implies that
it preserves \(G\). Expanding its square gives the identity
on both \(c\) and \(d\). It is nontrivial in the function
field, and on \(z=c/t\) it acts by \(z\mapsto z+t\).
It is consequently the Galois involution.

\emph{The punctured \'etale locus.}
Setting \(a=b=t=0\) in the source gives
\[
                 \varphi^{-1}(0)=
                 \operatorname{Spec}k[c,d]/(c^2,d^2).
\]
Thus the fiber has length four and one point in its support;
it is not claimed to be reduced. Étaleness where \(t\ne0\)
was already proved. At a point with \(t=0\) away from
the origin, \(a\ne0\), and \(F_a=a^4\) is a unit.
Thus \((b,t)\) are étale local coordinates on \(S\).
At a point above it \(c^2=a\ne0\), and \(G_d=c^4\)
is a unit, so \((c,t)\) are étale local coordinates on
\(T\). Differentiating the base coordinates gives
\[
                  db\wedge dt=c^4dc\wedge dt
                  \quad\hbox{at }t=0.
\]
The Jacobian determinant is a unit. The map between the
two smooth surfaces is therefore étale there as well.

\emph{Nonrationality of the source singularity.}
Normalize \(\widetilde S\) in \(L\), obtaining \(Y\).
This is finite over \(\widetilde S\), since the schemes
are excellent, and it is a proper normal modification of
\(T\). Above \(C\) there is one prime divisor \(D\),
whose function field is \(k(C)(\sqrt{x})\). Writing
\(x=z^2\) and \(w=y+z^5\) gives
\[
                            w^2+w=z^5.
\]
Hence the normalization \(\overline D\) is again a
smooth projective genus-two curve. The finite normalization
sequence for the integral proper curve \(D\) gives a
surjection
\(H^1(D,\mathcal O_D)\twoheadrightarrow
H^1(\overline D,\mathcal O_{\overline D})\), so the
first group is nonzero.

Now localize \(T\) at its origin, and base change this
modification. If that local ring defined a rational
singularity, it would have
\(H^1(Y,\mathcal O_Y)=0\)
\cite[Tag 0B4N]{Stacks}.
All fibers of the proper surface modification have
dimension at most one. For the coherent ideal
\(\mathcal I_D\), higher direct images in degree two
therefore vanish \cite[Tag 02V7]{Stacks}, and the base
is affine. The sequence
\[
 0\longrightarrow\mathcal I_D\longrightarrow\mathcal O_Y
       \longrightarrow\mathcal O_D\longrightarrow0
\]
would then force \(H^1(D,\mathcal O_D)=0\), a
contradiction. Thus the source singularity is nonrational.
This finishes all assertions.
\end{proof}

\paragraph{Sources.}
The explicit construction is \cite[Theorem~IV.D]{c2boundarymain:targetv2}.
The foundations used above are
Serre normality, the monogenic different, and coherent
cohomological dimension. Ito--Schr\"oer's wild quotient study
starts from actions on regular local surfaces and records
the rational exceptional components in that setting
\cite[preprint \S1, pp.~4--5]{C6ItoSchroer2015}.
Carvajal-Rojas--Schwede--Tucker's prime-to-characteristic
fundamental-group conclusion assumes a normal, \(F\)-finite,
strongly \(F\)-regular strictly henselian local domain
\cite[Theorem A; Theorem 5.1]{C6CST2018}.
The present calculation specifies its own normal source and
its nonrational singularity, and computes the fierce valuation
directly. The maximal pro-two groups and the separate resolution
of \(T\) are distinct statements and are not included here.

\subsection{Integral scalar factorizations through Jacobians}

\begin{theorem}[Integral scalar factorizations through Jacobians]
\label{c6jac:scalar}
Let \(A\) be an abelian variety of dimension \(g>0\) over an
algebraically closed field. Let \(I_J(A)\subseteq\mathbb Z\) consist
of the integers \(n\) for which there are smooth projective connected
curves \(C_1,\ldots,C_r\) and homomorphisms
\[
 A\xrightarrow{u}\prod_iJ(C_i)\xrightarrow{v}A,
 \qquad vu=[n]_A.
\]
This is a nonzero ideal. Write \(s_J(A)>0\) for its positive
generator and put
\[
 \delta(A)=\gcd_{L\ {\rm ample}}\chi(A,L).
\]
In every characteristic,
\[
 s_J(A)\mid(2g-1)!;
 \qquad g\leq3\ \Longrightarrow\ s_J(A)\mid\delta(A).
\]
The sharper small-dimensional conclusions are
\[
 \dim A=2\Longrightarrow s_J(A)\mid\gcd(2,\delta(A)),
 \qquad
 \dim A=3\Longrightarrow s_J(A)\mid\gcd(6,\delta(A)).
\]
An abelian surface admitting an ample line bundle of odd Euler
characteristic is consequently a direct factor of a product of
Jacobians. The same conclusion holds for an abelian threefold
whose ample Euler characteristics have greatest common divisor
relatively prime to six. Here a direct factor means an isomorphism
of abelian varieties \(\prod_iJ(C_i)\simeq A\times A'\), without
a compatibility requirement on polarizations.
\end{theorem}

\begin{proof}
We first recall the inputs concerning polarized abelian
varieties. Mumford's polarization descent gives, for an ample
line bundle \(L\) on \(X\), an isogeny
\[
 f:X\longrightarrow B,
 \qquad L\simeq f^*M,
 \qquad \chi(B,M)=1,
 \qquad \deg f=\chi(X,L),
 \tag{\(*\)}\label{c6jac:principalization}
\]
where \(M\) is ample; finite subgroup schemes, including the
inseparable ones, are used here
\cite[\S23, Theorem 4 and Corollary 1, pp.~233--234]{C6MumfordAbelian}.
Oort--Ueno's Theorem 4 identifies every principally polarized
abelian variety of dimension at most three with the Jacobian of
a curve of compact type, hence with a product of the Jacobians
of its smooth components \cite[Theorem 4]{C6OortUeno1973}.
Over \(\mathbb C\), Beauville's generalized Prym construction
gives, for every principally polarized \((B,M)\) of dimension at
most five, a homomorphism to a product of smooth Jacobians
\[
 j:B\longrightarrow J,
 \qquad j^*\Theta_J\equiv 2M.
 \tag{\(**\)}\label{c6jac:prym}
\]
This follows from his Theorems 5.4 and 6.5(i); Proposition 2.2
identifies the theta class on the generalized Jacobian with the
pullback of the product theta class on the normalization
\cite[Proposition 2.2; Theorems 5.4, 6.5(i)]{C6BeauvillePrym1977}.
Finally, every complex principally polarized sixfold has an
effective integral curve cycle of class
\(6c_1(M)^5/5!\)
\cite[Corollary 2, p.~165]{C6ADFIO2020}.
These are classical inputs; the scalar combinations and the
passage between arbitrary polarizations and characteristics are
proved below.

The set \(I_J(A)\) is an ideal: sums use the product of the two
intermediate products of Jacobians, the diagonal input, and the
sum of the output maps; multiplying an output map handles
integer multiples and negatives. It remains to produce the
asserted integers.

\emph{The curve correspondence.}
For an abelian variety \(X\) of dimension \(d\), write an integral
one-cycle as \(z=\sum_i m_i\nu_{i*}[C_i]\), where each \(C_i\)
is the smooth normalization of an integral curve and
\(\nu_i:C_i\to X\). Choose base points and let
\(q_i:J(C_i)\to X\) be the resulting homomorphisms.
If \(\lambda_i:J(C_i)\to J(C_i)^\vee\) is the canonical
principal polarization, define
\[
 \psi_z=\sum_i m_iq_i\lambda_i^{-1}q_i^\vee:
 X^\vee\longrightarrow X.
 \tag{1}\label{c6jac:curve-map}
\]
It factors through \(\prod_iJ(C_i)\); the coefficient \(m_i\)
is placed in the output map. Translations of the \(\nu_i\)
do not change these homomorphisms. The action of \(\psi_z\)
on a prime-to-characteristic rational Tate module is determined
by the cohomology class of \(z\), through the pairing
\((\alpha,\beta)\mapsto\int_X[z]\alpha\beta\).
This is the curve-pullback and Jacobian-polarization construction
in Voisin's Proposition 2.1 and Lemma 2.7
\cite[Proposition 2.1, Lemma 2.7, Corollary 2.5]{C6VoisinCycles2024}.
The following computation makes the scalar, including its
integrality, explicit in every characteristic.

Let \(L\) be a line bundle, \(\theta=c_1(L)\), and suppose
that
\[
 [z]=\frac{n\theta^{d-1}}{(d-1)!}
 \quad\hbox{in rational \(\ell\)-adic cohomology},
 \qquad \ell\ne\operatorname{char}k.
\]
If \(L\) is nondegenerate, choose a symplectic basis over
\(\mathbb Q_\ell\) in which
\(\theta=\sum_{i=1}^d a_i x_i\wedge y_i\).
Expansion of the wedge power gives, on the \(i\)-th dual
symplectic pair, the coefficient
\(n\prod_{j\ne i}a_j\) in the pairing of the preceding
paragraph. Composing with \(\lambda_L\) contributes \(a_i\).
The common resulting coefficient is
\(n\prod_j a_j=n\chi(X,L)\), by Riemann--Roch on an abelian
variety. Consequently
\[
             \psi_z\lambda_L=[n\chi(X,L)]_X.
 \tag{2}\label{c6jac:scalar-identity}
\]
The equality of Tate-module maps implies the equality of
homomorphisms: a homomorphism of abelian varieties is determined
by its prime-to-characteristic Tate module. This argument uses
an integral cycle \(z\); rational cohomology is used only to
verify an equality of already integral homomorphisms. In
particular it introduces no denominator into \(I_J(X)\).
The same calculation for arbitrary \(L\) can also be obtained
by replacing \(L\) with \(L\otimes H^t\), for an ample \(H\),
and comparing the resulting polynomial identities for all large
integers \(t\). Only nondegenerate line bundles are needed below.

\emph{The factorial bound.}
Take \(X=A\times A^\vee\), of dimension \(2g\), and let
\(\mathcal P\) be its normalized Poincar\'e line bundle. With
\(X^\vee=A^\vee\times A\), its associated homomorphism is
\[
       \lambda_{\mathcal P}(a,\xi)=(\xi,a).
\]
It is an isomorphism, and
\(\chi(X,\mathcal P)=(-1)^g\); the latter also follows by
expanding its alternating form, or from
\(\deg\lambda_{\mathcal P}=\chi(X,\mathcal P)^2=1\) if
only its sign-free consequence is needed. The Chow class
\(c_1(\mathcal P)^{2g-1}\) is represented by an integral
one-cycle. Apply (2) with \(n=(2g-1)!\). Thus
\((2g-1)!\in I_J(X)\), with the harmless sign absorbed into
an output map. Inclusion of \(A\) into \(X\) and projection
back to \(A\) give
\((2g-1)!\in I_J(A)\). This also proves that the ideal is
nonzero.

\emph{Transfer from principal polarizations.}
Suppose an integer \(n\) belongs to \(I_J(B)\) for every
principally polarized \(B\) of a fixed dimension \(d\).
For any ample \(L\) on a \(d\)-dimensional \(X\), apply
(\ref{c6jac:principalization}) and put \(e=\chi(X,L)\).
The finite commutative group scheme \(\ker f\), of rank \(e\),
is killed by \(e\). One can see this by a composition series:
over an algebraically closed field its simple factors have prime
order and are \(\mathbb Z/\ell\mathbb Z\), \(\mu_p\), or
\(\alpha_p\); the product of their orders kills successive
extensions. Hence \([e]_X\) descends through the faithfully
flat quotient \(f\) to a homomorphism \(f':B\to X\), with
\(f'f=[e]_X\). A factorization \([n]_B=vu\) then gives
\[
                   (f'v)(uf)=[ne]_X.
\]
Taking integral linear combinations proves
\[
                         n\delta(X)\in I_J(X).
 \tag{3}\label{c6jac:transfer}
\]
By Oort--Ueno one may take \(n=1\) in dimensions at most three.
This proves \(s_J(A)\mid\delta(A)\) in those dimensions.

We also need the elementary equality
\[
 \gcd_{L\ {\rm ample}}\chi(X,L)
       =\gcd_{L\in\operatorname{Pic}(X)}\chi(X,L).
 \tag{4}\label{c6jac:ample-gcd}
\]
Fix an ample \(H\), an arbitrary \(L\), and an integer \(T\)
large enough that \(L\otimes H^{jT}\) is ample for
\(1\leq j\leq d+1\). The polynomial
\(P(t)=\chi(X,L\otimes H^{tT})\) has degree at most \(d\).
Its vanishing \((d+1)\)-st finite difference gives
\[
 \chi(X,L)=\sum_{j=1}^{d+1}(-1)^{j+1}
                  \binom{d+1}{j}\chi(X,L\otimes H^{jT}).
\]
This proves (4). In particular
\(\delta(A\times A^\vee)=1\), because \(\mathcal P\)
has Euler characteristic \(\pm1\).

\emph{The constants two and six.}
First work over \(\mathbb C\). In (\ref{c6jac:prym}) put
\[
 q=\lambda_M^{-1}j^\vee\lambda_{\Theta_J}:J\longrightarrow B.
\]
Then \(qj=[2]_B\). Equivalently, if \(z\) is the sum of
the images under \(q\) of the Abel curves in the Jacobian
factors, then
\[
 \psi_z=q\lambda_{\Theta_J}^{-1}q^\vee
       =2\lambda_M^{-1},
 \qquad [z]=\frac{2c_1(M)^{d-1}}{(d-1)!}.
\]
The last equality follows from the same pairing calculation as
(2). Thus every complex principally polarized fourfold has the
required curve cycle with coefficient two. In dimension six,
the effective cycle supplied by ADFIO has coefficient six,
so (2) gives \([6]_B\) through a product of Jacobians.

These curve-cycle statements hold over every algebraically
closed field of characteristic zero. Indeed descend \((B,M)\)
to a finitely generated field over \(\mathbb Q\), embed that
field in \(\mathbb C\), and spread the finitely many curves,
their maps, and the resulting scalar homomorphism identity
over a finitely generated algebra over that field. After
shrinking, the curves are smooth projective and the identity
still holds. A closed point has residue field finite over the
field of definition, and embeds in its algebraic closure inside
the original ground field. Specialization at that point gives
the desired integral cycle and scalar identity there. No
assumption that the original algebraically closed field embeds
in \(\mathbb C\) is used.

Now let \(k\) have characteristic \(p>0\). A principally
polarized abelian variety lifts, with its polarization, to an
abelian scheme over \(W(k)\): use the separable-polarization
direction of Oort's Theorem 2.4.1 and Corollary 2.4.2
\cite[pp.~286--287]{C6OortLift1971}. The generic fiber is
principally polarized as well, since the polarization degree
is constant. On the geometric generic fiber take the preceding
integral curve cycle, with coefficient two in dimension four
or six in dimension six. It is defined over a finite extension
of the fraction field. Over the corresponding finite extension
of complete discrete valuation rings, take its cycle closure
and specialize. This gives an integral one-cycle on the
special fiber; properness prevents the loss of a generic curve
component, and the specialization construction preserves the
cycle-class identity. More precisely, for \(\ell\ne p\), the
specialization of cycles commutes with the smooth proper
\(\ell\)-adic cohomology identification and with Chern classes
\cite[\S4.4, pp.~164--166]{C6Fulton1975}; see also
\cite[\S20.3, Example 20.3.5]{C6FultonIntersection1998}.
Normalize the special-fiber curve components and apply (1)--(2).
This proves the same scalar factorization in characteristic
\(p\), including \(p=2,3\). It does not require the generic
curves or their Jacobians themselves to have good reduction.

Consequently (3) gives \(2\delta(X)\in I_J(X)\) in dimension
four and \(6\delta(X)\in I_J(X)\) in dimension six.
Apply this to \(X=A\times A^\vee\), use (4), and restrict
and project. The resulting integers in \(I_J(A)\) are two
when \(\dim A=2\), and six when \(\dim A=3\).
Combining them with \(\delta(A)\in I_J(A)\) proves both
greatest-common-divisor bounds.

In either final situation these bounds imply \(1\in I_J(A)\).
Choose \(u:A\to J\), \(v:J\to A\) with \(vu=1_A\).
The morphisms
\[
 A\times\ker v\longrightarrow J,\quad(a,b)\longmapsto u(a)+b,
 \qquad
 J\longrightarrow A\times\ker v,\quad
 x\longmapsto\bigl(v(x),x-u(v(x))\bigr)
\]
are inverse isomorphisms of group schemes. Since \(J\) is
smooth, proper, and connected, \(\ker v\) is smooth, proper,
and connected as well; hence it is an abelian variety. This is
the asserted actual direct factorization.
\end{proof}

\paragraph{Sources.}
The methods are the curve-correspondence construction of
Voisin, Mumford's descent of polarizations, Oort--Ueno's
small-dimensional Jacobian theorem, Beauville's generalized
Prym construction, the ADFIO sixfold curve class, and polarized
lifting followed by integral-cycle specialization. Oort--Ueno
explicitly correct the converse in Oort's Theorem 2.4.1; only
its valid separable-polarization implication is used here.

\section{Thickened Picard groups and infinitesimal torsors}

\begin{correction}[{The center of the Picard thickening; cote~57, scan~97}]
\label{corr:picard-thickening-center}
\findingfield{Source and version}{Grothendieck, Montpellier cote 57. Working manuscript, undated exact leaf. Scan 97, footer 96, line 4 and restriction table.}

\findingfield{What the source states}{The infinitesimal center is named \(X\) inside \(X\), while the comparison concerns \(Y\).}

\findingfield{Kind}{Center-name mismatch in a working manuscript}

\findingfield{Evidence}{Grothendieck's cote~57, scan~97, footer~96, names \(X\) as the
center of an infinitesimal neighborhood inside \(X\), while the
restriction table concerns a smooth ample divisor \(Y\subset X\)
\cite{GrothCote57}. The literal ideal of \(X\) in itself is zero,
so that literal tower is constant. This is a mismatch of the center's
name, not a false assertion about the constant tower. With
\(Y_m=V(I_Y^{m+1})\), Proposition~\ref{c6pic:thickened} proves the
intended eventual injectivity and bijectivity, and the precise finite
\(p\)-group conclusions.}

\findingfield{Repair}{Use \(Y_m=V(I_Y^{m+1})\); the literal self-thickening tower is constant, not a false theorem. All corrected statements are proved. The historical working formulations are distinguished from the corrected results.}

\end{correction}
\sourcecredit{Grothendieck's manuscript formulation and its corrected scope, \cite[cote~57, scans~97]{GrothCote57}; the retained source discussion identifies the precise comparison and proof.}

\begin{proposition}[Picard comparison with sufficiently thick ample divisors]
\label{c6pic:thickened}
Let \(k\) be algebraically closed, \(X\) a smooth connected
projective \(k\)-scheme of dimension \(n\), and \(Y\subset X\)
a smooth effective ample divisor. Put
\(I=\mathcal O_X(-Y)\) and \(Y_m=V(I^{m+1})\).
If \(n\geq3\), then
\[
 \operatorname{Pic}(X)\xrightarrow{\sim}
 \operatorname{Pic}(\widehat X_Y),
\]
and \(\operatorname{Pic}(X)\to\operatorname{Pic}(Y_m)\) is
injective for every sufficiently large \(m\). If \(n\geq4\),
the latter map is bijective for every sufficiently large \(m\).
If \(\operatorname{char}k=p>0\), the kernel of
\(\operatorname{Pic}(X)\to\operatorname{Pic}(Y)\) is a finite
\(p\)-group for \(n\geq3\), and its cokernel is also a finite
\(p\)-group for \(n\geq4\).
\end{proposition}

The thickened comparison is the corrected reading of the table
in Grothendieck's cote~57, scan~97, footer~96
\cite{GrothCote57}. The written name of the center is \(X\);
the restriction diagram and conormal layers require \(Y\).
Thickening \(X\) in itself would instead give the constant tower.
The proof combines the effective Lefschetz theorem with the
classical unit sequences and the N\'eron--Severi finiteness theorem.

\begin{proof}
For \(n\geq3\), the effective Lefschetz theorem algebraizes a
formal line bundle on some open neighborhood \(U\supset Y\)
and gives full faithfulness there
\cite[XII, Corollary 3.4; XI, Proposition 2.1]{C4SGA2Global}.
The exact modern criterion is also
\cite[Tag 0EL7, Proposition 52.28.7]{Stacks}: for a regular
equidimensional \(X\), its required sum
\(\operatorname{depth}\mathcal O_{X,x}
 +\dim\overline{\{x\}}\) equals \(n\).
The complement \(X\setminus U\) is finite. Indeed, it is
proper and lies as a closed subscheme in the affine scheme
\(X\setminus Y\), hence is finite over \(k\).
Since \(X\) is regular, closure of Weil divisors extends line
bundles uniquely across this complement of codimension at least
two. This proves the formal comparison on \(X\).

For \(r\geq1\), the square-zero unit sequence is
\begin{equation}\label{c6pic:unit-layers}
 0\longrightarrow\mathcal O_Y(-rY)
 \xrightarrow{a\mapsto1+a}\mathcal O_{Y_r}^{\times}
 \longrightarrow\mathcal O_{Y_{r-1}}^{\times}
 \longrightarrow1.
\end{equation}
Write \(d=n-1\). Serre duality and Serre vanishing give
\[
 H^q(Y,\mathcal O_Y(-rY))^\vee
 =H^{d-q}(Y,\omega_Y(rY))=0
 \quad(r\gg0,\ q<d).
\]
Thus \(H^1\) vanishes eventually when \(n\geq3\), and
\(H^1,H^2\) both vanish eventually when \(n\geq4\).
Consequently the Picard transition maps are eventually
injective, respectively bijective.

There is no inverse-limit ambiguity in this calculation.
The negative ample layers have no global sections, so
\(H^0(Y_r,\mathcal O_{Y_r})\to H^0(Y,\mathcal O_Y)\)
is injective. Constants on the finitely many connected components
lift to each nilpotent thickening, making it bijective.
Hence the tower of global units is constant. The formal
line-bundle equivalence and its unit obstruction give
\[
 \operatorname{Pic}(\widehat X_Y)
   =\varprojlim_r\operatorname{Pic}(Y_r)
\]
\cite[XI, Proposition 1.1]{C4SGA2Global}.
This proves the assertions concerning sufficiently large \(m\).

In characteristic \(p\), choose a sufficiently large \(M\)
and \(e\) with \(p^e\geq M+1\). For \(J=I/I^{M+1}\),
the sheaf \(1+J\) is killed by \(p^e\), since
\((1+a)^{p^e}=1\). The long exact sequence of
\[
 1\longrightarrow1+J\longrightarrow\mathcal O_{Y_M}^{\times}
 \longrightarrow\mathcal O_Y^{\times}\longrightarrow1
\]
shows that the kernel and cokernel of
\(\operatorname{Pic}(Y_M)\to\operatorname{Pic}(Y)\)
are killed by \(p^e\).

When \(n\geq3\), the desired kernel therefore lies in
\(\operatorname{Pic}(X)[p^e]\), because restriction to \(Y_M\)
is injective. This torsion group is finite: the reduced identity
component of the Picard scheme is an abelian variety
\cite[Theorem 5.4 and Remarks 5.6, 5.25]{C6KleimanPicard2005}, its
\(p^e\)-torsion group scheme is finite, and
\(\operatorname{NS}(X)\) is finitely generated
\cite[XIII, Theorem 5.1]{C6SGA6Picard}. Nilpotents in the
Picard scheme add no geometric points.

When \(n\geq4\), bijectivity with \(Y_M\) makes the desired
cokernel \(C\) a group killed by \(p^e\). Multiplication by
\(p^e\) on \(\operatorname{Pic}^0(Y)_{\mathrm{red}}\)
is a surjective isogeny, so \(\operatorname{Pic}^0(Y)(k)\)
is divisible. Its image in \(C\) is zero. Thus \(C\) is
a quotient of the finitely generated group \(\operatorname{NS}(Y)\).
A finitely generated group of bounded \(p\)-power exponent is
finite. This establishes finiteness in addition to the exponent bound.
\end{proof}

\begin{correction}[{The additive infinitesimal torsor formula; cote~57, scans~99--100}]
\label{corr:additive-frobenius-torsors}
\findingfield{Source and version}{Grothendieck, Montpellier cote 57. Working manuscript, undated exact leaf. Scans 99--100, footers 98--99, especially scan 100 line 8.}

\findingfield{What the source states}{The additive infinitesimal torsor formula uses \(1-F\).}

\findingfield{Kind}{Formula slip in a working manuscript}

\findingfield{Evidence}{Cote~57, scans~99--100, footers~98--99, uses \(1-F\) in the
additive infinitesimal torsor formula, most explicitly at scan~100,
line~8 \cite{GrothCote57}. The fppf sequence
\(0\to\alpha_p\to\mathbb G_a\xrightarrow{F}\mathbb G_a\to0\)
shows that the correct kernel is \(\ker F\) when constants are
perfect. The fixed-vector kernel \(\ker(F-1)\) instead occurs in
the Artin--Schreier sequence. The smooth characteristic-two cubic
\(y^2z+yz^2=x^3\) gives a complete witness: Frobenius on its
one-dimensional \(H^1(\mathcal O)\) is zero, so these two kernels
are respectively \(k\) and zero. The explicit \v{C}ech calculation and
the semilinear fixed-vector argument are proved in
Proposition~\ref{c6pic:frobenius-torsors}. This restores the intended
separation of the two kernels without changing the manuscript's ink.}

\findingfield{Repair}{Use \(\ker F\) for \(\alpha_p\), reserving \(\ker(F-1)\) for Artin--Schreier cohomology. The supersingular cubic explicitly separates them. All corrected statements are proved. The historical working formulations are distinguished from the corrected results.}

\end{correction}
\sourcecredit{Grothendieck's manuscript formulation and its corrected scope, \cite[cote~57, scans~99--100]{GrothCote57}; the retained source discussion identifies the precise comparison and proof.}

\begin{correction}[{The multiplicative unit quotient; cote~57, scan~100}]
\label{corr:multiplicative-unit-quotient}
\findingfield{Source and version}{Grothendieck, Montpellier cote 57. Working manuscript, undated exact leaf. Scan 100, footer 99, line 9.}

\findingfield{What the source states}{The multiplicative display uses additive cohomology and \(\mathcal O/\mathcal O^\times\).}

\findingfield{Kind}{Malformed quotient and formula slips}

\findingfield{Evidence}{The next handwritten line, cote~57, scan~100, line~9, uses an
additive cohomology term and the expression
\(\mathcal O_X/\mathcal O_X^\times\) for multiplicative torsors
\cite{GrothCote57}. Units are not an additive subgroup, so that
expression does not define the asserted quotient of additive sheaves.
For a proper normal integral scheme over a perfect field, the fppf
Kummer and Zariski unit sequences give instead
\[
 H^1_{\mathrm{fppf}}(X,\mu_p)=\operatorname{Pic}(X)[p]
 =H^0_{\mathrm{Zar}}(X,\mathcal O_X^\times/
                 (\mathcal O_X^\times)^p).
\]
The proof and the normality argument making \(d\log\) injective
are in Proposition~\ref{c6pic:frobenius-torsors}. This repairs the
formula while preserving its multiplicative differential mechanism.}

\findingfield{Repair}{Use \(H^1_{\mathrm{fppf}}(X,\mu_p)=\operatorname{Pic}(X)[p]=H^0_{\mathrm{Zar}}(X,\mathcal O^\times/(\mathcal O^\times)^p)\). All corrected statements are proved. The historical working formulations are distinguished from the corrected results.}

\end{correction}
\sourcecredit{Grothendieck's manuscript formulation and its corrected scope, \cite[cote~57, scans~100]{GrothCote57}; the retained source discussion identifies the precise comparison and proof.}

\begin{proposition}[Frobenius torsors and their differential classes]
\label{c6pic:frobenius-torsors}
Let \(X\) be proper, normal and integral over a perfect field
\(k\) of characteristic \(p>0\), and put \(K=k(X)\).
There are natural identifications of additive groups
\[
 H^1_{\mathrm{fppf}}(X,\alpha_p)
 =\ker\bigl(F:H^1(X,\mathcal O_X)\to H^1(X,\mathcal O_X)\bigr)
 =H^0_{\mathrm{Zar}}(X,\mathcal O_X/\mathcal O_X^p),
\]
and of abelian groups
\[
 H^1_{\mathrm{fppf}}(X,\mu_p)
 =\operatorname{Pic}(X)[p]
 =H^0_{\mathrm{Zar}}
   (X,\mathcal O_X^\times/(\mathcal O_X^\times)^p).
\]
The maps induced respectively by \(a\mapsto da\) and
\(u\mapsto du/u\) inject these groups into
\(\Omega_{K/k}\), with image regular on the smooth locus.

If \(k\) is algebraically closed, then instead
\[
 H^1_{\text{ét}}(X,\mathbb Z/p\mathbb Z)=\ker(F-1)
 \quad\hbox{on }H^1(X,\mathcal O_X).
\]
Still assuming \(k\) algebraically closed, for a finite-dimensional
\(k\)-space \(W\) with semilinear Frobenius,
\(\ker F=\ker(F-1)=0\) implies \(W=0\).
On a supersingular elliptic curve, \(F=0\) on the
one-dimensional \(H^1(\mathcal O)\); thus its Frobenius kernel
and fixed-vector group are different.
\end{proposition}

The additive and multiplicative displays in cote~57, scan~100,
footer~99, are distinct handwritten formulas. Their corrected
versions above retain the two different sites and sheaf quotients
\cite{GrothCote57}. In particular the additive infinitesimal
formula involves \(F\), and the multiplicative formula involves
units and their \(p\)-th powers.

\begin{proof}
The field \(k_0=H^0(X,\mathcal O_X)\) is a finite extension
of \(k\), hence perfect. Frobenius is therefore surjective on
both \(k_0\) and \(k_0^\times\). Use the fppf exact sequences
\[
 0\to\alpha_p\to\mathbb G_a\xrightarrow{F}\mathbb G_a\to0,
 \qquad
 1\to\mu_p\to\mathbb G_m\xrightarrow{(\cdot)^p}\mathbb G_m\to1.
\]
The first is exact because adjoining a root of \(T^p-a\)
is finite faithfully flat. The second is fppf Kummer exactness
\cite[Tag 03PK, Lemma 59.28.3]{Stacks}.
Quasi-coherent fppf cohomology equals Zariski cohomology
\cite[Tag 03OY, Theorem 59.22.4]{Stacks}.
Their long exact sequences give the first identification in
each display, without a residual constant-field cokernel.

On the Zariski site reducedness makes the maps
\(\mathcal O_X\xrightarrow{F}\mathcal O_X\) and
\(\mathcal O_X^\times\xrightarrow{(\cdot)^p}
\mathcal O_X^\times\) injective. Their quotient sheaves,
together with the same calculation on constants, give the
remaining identifications. These are assertions on abelian
groups; the semilinear Frobenius has not been declared
\(k\)-linear.

Local representatives of an additive class differ by local
\(p\)-th powers, and representatives of a multiplicative class
have ratios that are local \(p\)-th powers. Their differentials
therefore glue in \(\Omega_{K/k}\) and are regular wherever
\(X/k\) is smooth. Since \(k\) is perfect,
\(\ker(d:K\to\Omega_{K/k})=K^p\), as the expansion in a
\(p\)-basis shows. If \(da=0\), write \(a=b^p\) in \(K\).
The root \(b\) is integral over every normal local ring where
\(a\) is regular, so belongs to that ring. If \(du/u=0\),
apply the same argument to \(u\) and \(u^{-1}\), obtaining
both \(b\) and \(b^{-1}\) in the local ring. In either case
the corresponding quotient class vanishes. This proves injectivity.

Over algebraically closed \(k\), the Artin--Schreier sequence
has endomorphism \(F-1\) and kernel \(\mathbb Z/p\mathbb Z\).
Its map on constants is surjective, proving the fixed-vector
identification \cite[Tag 0A3J]{Stacks}. If \(F\) on \(W\)
is injective, write it as \(v\mapsto A v^{[p]}\) with
\(A\) invertible. Its fixed-point algebra is
\[
 k[x_1,\ldots,x_r]\big/
 \left(x_i^p-\sum_j(A^{-1})_{ij}x_j\right)_{1\leq i\leq r}.
\]
The monomials with exponents less than \(p\) form a basis,
and the Jacobian is invertible. Thus it is finite étale of
degree \(p^r\), giving a nonzero fixed vector when \(r>0\).
This is the classical calculation in
\cite[Tag 0A3L, Lemma 59.63.2]{Stacks}.

For a supersingular elliptic curve, the dual of relative
Frobenius is Verschiebung. Its differential is the map on
\(H^1(\mathcal O)\), by the tangent-space description of the
Picard scheme. The latter tangent-space identification follows
directly from the square-zero unit sequence \(1+\epsilon\mathcal O\).
Since relative Frobenius is bijective on geometric points and
\([p]=V\circ F\), the geometric points of \(\ker V\) are
the images of \(E[p]\). In the supersingular case there is
only the identity. The degree-\(p\) isogeny \(V\) is therefore
purely inseparable, so its differential is zero. An explicit check is
available in characteristic two on
\[
 E:\quad y^2z+yz^2=x^3.
\]
This cubic is smooth, and negation on its affine chart is
\((x,y)\mapsto(x,y+1)\), so it has no nonidentity geometric
two-torsion. In the \v{C}ech description
\(H^1(E,\mathcal O_E)=H^2(\mathbb P^2,\mathcal O(-3))\),
Frobenius sends the generator to the class of
\[
 \frac{x^3+y^2z+yz^2}{x^2y^2z^2}
 =\frac{x}{y^2z^2}+\frac1{x^2z}+\frac1{x^2y}=0.
\]
Each summand is a \v{C}ech boundary, being defined on a twofold
intersection. Thus \(\ker F=k\) and \(\ker(F-1)=0\).
\end{proof}

\begin{correction}[{The negative-twist comparison hypothesis; cote~58, scan~58}]
\label{corr:negative-twist-comparison}
\findingfield{Source and version}{Grothendieck, Montpellier cote 58. Working manuscript, undated exact leaf. Scan 58, footer 57, line 23 onward.}

\findingfield{What the source states}{The formal comparison invokes the weaker near-boundary condition \((*)\).}

\findingfield{Kind}{Hypothesis-reference defect}

\findingfield{Evidence}{At cote~58, scan~58, footer~57, line~23 onward, the comparison
invokes the weaker near-boundary condition \((*)\), although the
preceding negative-twist condition \(B_n\) supplies the required
vanishing \cite{GrothCote58}. Take distinct lines
\(Y,C\subset\mathbb P^2_k\), choose \(z\) on neither, and put
\(U=\mathbb P^2\setminus\{z\}\), \(\mathcal F=\mathcal O_C\).
The sheaf vanishes near the omitted point, but completion at the
single intersection point gives the nonsurjective map
\(k=H^0(U,\mathcal F)\to H^0(\widehat U_Y,\widehat{\mathcal F})=k[[t]]\).
Thus the weaker condition does not give the degree-zero comparison.
Proposition~\ref{c6pic:negative-comparison} proves the corrected range
from \(B_n\), including its degree-\(n\) injection and the independent
inverse-limit identification in every degree.}

\findingfield{Repair}{Use the negative-twist vanishing \(B_n\). A line sheaf supported away from the boundary gives \(k\to k[[t]]\) under the weaker condition. All corrected statements are proved. The historical working formulations are distinguished from the corrected results.}

\end{correction}
\sourcecredit{Grothendieck's manuscript formulation and its corrected scope, \cite[cote~58, scans~58]{GrothCote58}; the retained source discussion identifies the precise comparison and proof.}

\begin{proposition}[The negative-twist condition for formal comparison]
\label{c6pic:negative-comparison}
Let \(X\) be projective over a field \(k\), let \(Z\subset X\)
be closed, and put \(U=X\setminus Z\). Let \(Y\subset U\)
be a proper effective Cartier divisor, with local equation
regular on a coherent sheaf \(\mathcal F\). Let \(n\geq0\).
If
\[
 H^i(U,\mathcal F(-mY))=0
 \quad(0\leq i\leq n,\ m\gg0),
\]
then
\[
 H^i(U,\mathcal F)\longrightarrow
 H^i(\widehat U_Y,\widehat{\mathcal F})
\]
is an isomorphism for \(i<n\) and injective for \(i=n\).
In every degree the formal group equals the inverse limit
of the cohomology groups of the infinitesimal neighborhoods.
A depth condition only near \(Z\) does not imply this comparison.
\end{proposition}

\begin{proof}
For \(r\geq0\), put
\(Y_r=V(I^{r+1})\) and
\(\mathcal F_r=\mathcal F/I^{r+1}\mathcal F\), where
\(I=\mathcal O_U(-Y)\). Each \(Y_r\) is proper over \(k\):
properness is unchanged by a nilpotent thickening. Thus
\(H^q(Y_r,\mathcal F_r)\) is finite-dimensional, and the
inverse systems satisfy Mittag--Leffler.
On an affine basis of \(U\), all quotient-section transitions
are surjective and positive coherent cohomology vanishes.
Consequently \(R\varprojlim\mathcal F_r=\widehat{\mathcal F}\),
and the derived-limit exact sequence gives
\[
 0\to\varprojlim{}^1 H^{q-1}(Y_r,\mathcal F_r)
 \to H^q(\widehat U_Y,\widehat{\mathcal F})
 \to\varprojlim_rH^q(Y_r,\mathcal F_r)\to0
\]
\cite[Section 20.37, Lemmas 1 and 4, Tag 0BKN]{Stacks}.
The first term vanishes by Mittag--Leffler. This proves the
inverse-limit assertion without imposing the negative vanishing.

Regularity of the equation of \(Y\) gives
\[
 0\to\mathcal F(-rY)\to\mathcal F\to\mathcal F_{r-1}\to0.
\]
The long exact sequence and the stated vanishing give the
required finite-level isomorphisms below \(n\) and injections
in degree \(n\), for every sufficiently large \(r\).
These maps are compatible in \(r\); passing to the inverse
limit proves the comparison.

For the failure of the weaker condition, take two distinct
lines \(Y,C\subset\mathbb P^2_k\), choose a point \(z\)
on neither, and set \(Z=\{z\}\), \(\mathcal F=\mathcal O_C\),
\(n=1\). The sheaf is zero on a neighborhood of \(Z\),
and the equation of \(Y\) is regular on it. But
\[
 H^0(U,\mathcal O_C)=k,
 \qquad H^0(\widehat U_Y,\widehat{\mathcal O_C})=k[[t]],
\]
because \(Y\cap C\) is one reduced point. The comparison
is the nonsurjective inclusion of constant series. The missing
vanishing is \(H^1(C,\mathcal O_C(-r))\neq0\) for \(r\geq2\).
This tests precisely the weaker condition \((*)\) named in
cote~58, scan~58, footer~57; replacing that reference by the
preceding negative-vanishing condition \(B_n\) is the correction
\cite{GrothCote58}.
\end{proof}

\begin{correction}[{The neighborhood in formal projective comparison; cote~58, scan~43}]
\label{corr:formal-projective-shrinking}
\findingfield{Source and version}{Grothendieck, Montpellier cote 58. Working manuscript, undated exact leaf. Scan 43, footer 42, lines 6--17.}

\findingfield{What the source states}{Full faithfulness on projective flat objects is asserted over each fixed entire base.}

\findingfield{Kind}{Fixed-base overstatement}

\findingfield{Evidence}{Cote~58, scan~43, footer~42, lines~6--17, asserts full faithfulness
for projective flat schemes over each fixed entire base
\cite{GrothCote58}. Projection away from a point of
\(\mathbb P^d\), with \(d=2\) or \(3\), gives a formal morphism
along a hyperplane avoiding that point. A global extension would
pull back \(\mathcal O(1)\) to \(\mathcal O(1)\), requiring \(d\)
linear forms in \(d+1\) variables with no common projective zero.
Such forms always have a common projective zero. The plane example
has \(\mathrm{Lef}\), and the threefold example has
\(\mathrm{Leff}\). Proposition~\ref{c6pic:projective-shrinking}
proves the exact replacement: the Hom set in the direct limit over
neighborhoods equals the formal Hom set, with the specified
Noetherian ample-base and effective Lefschetz hypotheses. Its graph
proof includes proper-support algebraization and every shrinking step.}

\findingfield{Repair}{Take the direct limit over neighborhoods under \(\mathrm{Leff}\) and the explicit Noetherian ample-base hypothesis. Projection from a point refutes the fixed-base claim even on \(\mathbb P^3\). All corrected statements are proved. The historical working formulations are distinguished from the corrected results.}

\end{correction}
\sourcecredit{Grothendieck's manuscript formulation and its corrected scope, \cite[cote~58, scans~43]{GrothCote58}; the retained source discussion identifies the precise comparison and proof.}

\begin{proposition}[Projective formal morphisms and shrinking the base]
\label{c6pic:projective-shrinking}
Completion need not be fully faithful on projective flat
schemes over a fixed entire base, even for an effective
Lefschetz pair. It fails for projection away from a point on
\(\mathbb P^2\), completed along a line avoiding that point,
and for the analogous projection on \(\mathbb P^3\), completed
along a hyperplane avoiding its center.

Let \(X\) be a Noetherian scheme admitting an ample invertible
sheaf, let \(Y\subset X\) be a closed subscheme, and assume
\(\mathrm{Leff}(X,Y)\). Then
\[
 \varinjlim_{U\supset Y}\operatorname{Hom}_U(P_U,Q_U)
 \xrightarrow{\sim}
 \operatorname{Hom}_{\widehat X_Y}(\widehat P,\widehat Q)
\]
for projective flat \(X\)-schemes \(P,Q\).
Thus a formal morphism algebraizes after shrinking around
\(Y\), and two algebraizations agree after further shrinking.
\end{proposition}

Here \(\mathrm{Lef}(X,Y)\) means full faithfulness for completion
of vector bundles on neighborhoods, and \(\mathrm{Leff}(X,Y)\)
also requires their effectivity on some neighborhood
\cite[X, Section 2]{C4SGA2Global}. The quasi-projective
ambient convention is used for global vector-bundle presentations
of coherent sheaves and relative projective-space embeddings;
equivalently, the argument below applies to a Noetherian base
admitting an ample invertible sheaf. It does not interpret an
unspecified relative quasi-projective morphism over a completely
arbitrary ground scheme as automatically supplying those properties.
The proof below retains the proper support of the formal graph.

\begin{proof}
For \(d=2\) or \(3\), set
\(X=\mathbb P^d_k\), \(Y=V(x_d)\), and
\(a=[0:\cdots:0:1]\). The map
\[
 [x_0:\cdots:x_d]\longmapsto[x_0:\cdots:x_{d-1}]
\]
on \(X\setminus\{a\}\) defines a formal \(X\)-morphism
from \(X\) to \(\mathbb P^{d-1}_X\). A global extension
would give \(g:\mathbb P^d\to\mathbb P^{d-1}\) restricting
to the identity on \(Y\). Since restriction sends the standard
generator of \(\operatorname{Pic}(\mathbb P^d)\) to that of
\(\operatorname{Pic}(Y)\), one would have
\(g^*\mathcal O(1)=\mathcal O(1)\). Hence \(d\) global
linear forms would generate \(\mathcal O(1)\) everywhere.
They always have a nonzero common solution in \(k^{d+1}\),
which is a contradiction. The plane pair satisfies \(\mathrm{Lef}\)
by \cite[XII, Corollary 2.4]{C4SGA2Global}; the threefold
pair satisfies \(\mathrm{Leff}\) by XII, Corollary~3.4.

We supply the proper-support construction needed for the
positive assertion. This makes its effectivity hypothesis and
its neighborhood quantifiers explicit. Let \(\mathfrak M\)
be a coherent sheaf on the completion of a relative projective
space \(\pi:\mathbb P^r_X\to X\), flat over \(\widehat X_Y\).
The projective presentation method is that of
\cite[III, 5.2.3--5.2.5]{C3EGAIIIone}.
Relative Serre generation on the closed base \(Y\), followed
by flat cohomology and base change on its successive thickenings,
gives an integer \(a\), a formal vector bundle \(\mathfrak E_0\)
on \(\widehat X_Y\), and a surjection
\[
 \widehat\pi^*\mathfrak E_0(-a)\twoheadrightarrow\mathfrak M.
\]
One common \(a\) works because \(Y\) is quasi-compact.
More explicitly, choose the twist so that every geometric
closed-base fiber is generated and has zero positive cohomology.
Flatness and cohomology and base change then make the pushforwards
on every nilpotent thickening vector bundles, compatible with
all transition maps. Fiberwise generation and Nakayama give
the displayed surjection. Its kernel is again flat over the
formal base. Applying the same argument to that kernel gives
a presentation
\[
 \widehat\pi^*\mathfrak E_1(-b)
 \longrightarrow\widehat\pi^*\mathfrak E_0(-a)
 \longrightarrow\mathfrak M\longrightarrow0,
 \qquad b\geq a.
\]
By \(\mathrm{Leff}\), both \(\mathfrak E_i\) algebraize on
a common neighborhood of \(Y\). Their presentation map is a
section of the completion of the vector bundle
\[
 E_1^\vee\otimes E_0\otimes
       \operatorname{Sym}^{b-a}(\mathcal O_X^{r+1}).
\]
By \(\mathrm{Lef}\), it algebraizes after shrinking.
The cokernel \(M\) of the algebraic map has completion
\(\mathfrak M\). Flatness holds above \(Y\) by faithful
flatness of local completion and descent of flatness.
Its nonflat locus has proper closed image on the base, disjoint
from \(Y\); removing that image makes \(M\) flat over the base.

We also need to algebraize a formal section of \(M\).
The cohomology-representing theorem supplies a coherent
\(Q\) on the base with
\[
 \pi_*(M\otimes\pi^*N)
       =\mathcal Hom_X(Q,N)
\]
functorially in quasi-coherent \(N\)
\cite[III, Theorem 7.7.6 and Corollaries 7.7.7--7.7.8]{C6EGAIIItwoPicard}.
Present \(Q\) by vector bundles \(E'_1\to E'_0\to Q\to0\).
Ordinary sections and formal sections are consequently the
kernels of the corresponding maps on sections of
\((E'_0)^\vee\to(E'_1)^\vee\). The formal identification
follows also by applying the displayed representing equality
to \(N=\mathcal O_X/I^m\) and taking the inverse limit.
Thus \(\mathrm{Lef}\) identifies these section groups in the
neighborhood category.

Now take the graph of a given formal morphism
\(\widehat P\to\widehat Q\), inside the completed projective
scheme \(W=P\times_XQ\). Embed \(W\) into a relative
projective space. Its formal graph sheaf \(\mathcal O_{\widehat\Gamma}\)
is coherent, has proper support, and is flat over \(\widehat X_Y\).
The construction above algebraizes it to \(M\), and algebraizes
its formal quotient map to an \(\mathcal O\)-linear map
\(q:\mathcal O_{\mathbb P^r_U}\to M\).
The cokernel has zero completion, hence zero stalks above
\(Y\) by Nakayama; remove its proper closed image on the base.
The kernel of the now-surjective \(q\) is an ideal sheaf,
defining \(\Gamma\subset\mathbb P^r_U\).
The image in \(M\) of the ideal of \(W\) also has zero
completion. Removing its proper closed image ensures the
scheme-theoretic containment \(\Gamma\subset W_U\).
Completion is exact on coherent modules, so the resulting
completion of \(\Gamma\) is the original formal graph.

The projection \(\rho:\Gamma\to P_U\) is proper and is
an isomorphism on the formal completion. Its fibers over
points of \(P_Y\) are zero-dimensional. The complement of
its quasi-finite locus has proper closed image on \(U\),
disjoint from \(Y\); remove this image. Then \(\rho\) is
finite. The coherent kernel and cokernel of
\[
 \mathcal O_{P_U}\longrightarrow\rho_*\mathcal O_\Gamma
\]
have zero completion. Their proper closed images on the base
can again be removed. Thus \(\rho\) becomes an isomorphism,
and the second projection gives the desired algebraic morphism.

Finally, the equalizer of two algebraizations is closed in
\(P_U\) because \(Q_U\) is separated. Its ideal has zero
completion and therefore zero stalks above \(Y\).
The proper closed image of its support can be deleted from
\(U\). The two morphisms then agree. This proves precisely
the asserted direct-limit bijection. The counterexamples show
why the same statement over each fixed entire base, as written
in cote~58, scan~43, footer~42, requires correction
\cite{GrothCote58}.
\end{proof}

\subsection{The elliptic logarithmic-order-two endpoint}
\label{c6ell:section}

The endpoint considered here imposes both restrictions on actual
two-torsion line bundles and a second fibration on a specified resolution.
The fibration assertion requires the normal bundle as a line bundle,
not only its degree.  We first record the multiplicity argument that
will be used after semiampleness has been obtained.

\begin{lemma}[Prime-to-characteristic part of a multiple fiber]
\label{c6ell:multiple-fibre}
Let \(S\) be a smooth projective integral surface over an algebraically
closed field of characteristic \(p>0\).  Let \(g:S\to H\) be a morphism
to a smooth projective integral curve with
\(g_*\mathcal O_S=\mathcal O_H\).  Suppose that, for a point \(b\in H\),
\[
g^*b=mD,
\]
where \(D\) is a smooth integral curve with
\(\mathcal O_D(D)\simeq\mathcal O_D\).  Then \(m\) is a power of \(p\).
\end{lemma}

\begin{proof}
Write \(m=p^se\), where \(p\nmid e\).  Fix a trivialization of the
conormal line bundle of \(D\), and choose local equations \(z_i\) for
\(D\) whose classes are that chosen frame.  On overlaps,
\[
z_i/z_j\equiv1\pmod{I_D}.
\]
Let \(t\) be a uniformizer at \(b\).  On the formal completion along
\(D\), write
\[
g^*t=u_i z_i^m
\]
with \(u_i\) a unit.  The restrictions \(u_i|_D\) agree, because the
transition ratios of the \(z_i\) restrict to \(1\).  They give a
constant \(c\in k^\times\), since \(D\) is proper integral.

Choose \(\alpha\in k^\times\) with \(\alpha^e=c\).  The integer \(e\)
is invertible, so successive lifting in the \(I_D\)-adic filtration
gives a unique formal unit \(v_i\) satisfying
\[
v_i^e=u_i,\qquad v_i|_D=\alpha.
\]
At each lifting step the correction is uniquely determined by the
invertible derivative \(e\alpha^{e-1}\); equivalently this is the
simple-root form of Hensel lifting.  Put \(a_i=v_i z_i^{p^s}\).
Then \(a_i^e=g^*t\).  On an overlap, \(a_i/a_j\) is an \(e\)-th root
of unity congruent to \(1\) modulo \(I_D\), hence is \(1\).
Indeed, if \(r^e=1\) and \(r\equiv1\pmod{I_D}\), the factor
\(1+r+\cdots+r^{e-1}\) is a unit, so
\((r-1)(1+r+\cdots+r^{e-1})=0\) implies \(r=1\).
Thus the \(a_i\) glue to
\[
a\in H^0(\widehat S_D,\mathcal O_{\widehat S_D}),
\qquad a^e=g^*t.
\]

Put \(A=\mathcal O_{H,b}\), and apply the theorem on formal functions
in degree zero to the proper morphism
\(S\times_H\operatorname{Spec}A\to\operatorname{Spec}A\).
The Stein equality gives \(H^0(S_A,\mathcal O_{S_A})=A\).
The subschemes cut out by \(t^n\) are the thickenings \(nmD\);
these form a cofinal family among all thickenings of \(D\).
Consequently
\[
H^0(\widehat S_D,\mathcal O_{\widehat S_D})
 \simeq\widehat A\simeq k[[t]].
\]
This is the degree-zero case of the theorem on formal functions,
The Stacks Project, Tag~\texttt{02OC}.\footnote{The Stacks Project
Authors, \emph{The theorem on formal functions}, Theorem 30.20.5,
\url{https://stacks.math.columbia.edu/tag/02OC}.}
The equation \(a^e=t\) in \(k[[t]]\) gives
\(e\,\operatorname{ord}_t(a)=1\).  Hence \(e=1\).
\end{proof}

\begin{theorem}[Necessary conditions at the elliptic endpoint]
\label{c6ell:endpoint}
Let \(X\) be a smooth integral projective surface over an algebraically
closed field \(k\) of characteristic \(2\).  Let \(C\subset X\) be a
smooth integral ample effective Cartier divisor, and put \(d=C^2>0\).
Suppose that \(f:X\to E\) is a morphism to an ordinary elliptic curve
and that \(P\in\operatorname{Pic}^0(E)\) has exact order \(2\), with
\[
M=f^*P\ne\mathcal O_X,\qquad M|_C\simeq\mathcal O_C.
\]
Let \(\omega=\omega_M\) be the canonical logarithmic differential of
\(M\).  Assume that it has exact order \(2\) along \(C\), where order
means divisibility as a regular one-form by a local equation of \(C\),
and assume
\[
2g(C)-2=3d.
\]
Set
\[
N=\mathcal O_C(C),\qquad
T=\omega_C\otimes N^{-3},\qquad
n=\deg(f|_C).
\]
Then the following assertions hold.
\begin{enumerate}
\item For every square root \(L\) of \(M\), the line bundle
  \(U=L|_C\) has exact order \(2\) and is different from \(T\).
  In particular the group of actual line bundles
  \(\operatorname{Pic}(C)[2](k)\) has
  \(\mathbf F_2\)-dimension at least \(2\).
\item The tangential restriction of the leading term
  \(\omega/t^2\) is a nonzero section
  \(\beta\in H^0(C,\omega_C\otimes N^{-2})\).
  Its zero divisor \(Z\) has degree \(d\), every multiplicity of
  \(Z\) is even, and
  \[
  \operatorname{div}(\omega_T)=3Z.
  \]
  The logarithmic form of every \(L|_C\) is nonzero at every point
  of \(\operatorname{Supp}Z\).
\item The normalized \(P\)-torsor \(r:E_1\to E\) is a smooth
  degree-\(2\) purely inseparable elliptic cover.  There is a
  factorization
  \[
  f|_C=r\circ h,\qquad h:C\longrightarrow E_1,
  \]
  where \(h\) is separable of degree \(n/2\ge2\).
  Thus the inseparable degree of \(f|_C\) is exactly \(2\), and
  \(n\ge4\).  The different divisor of \(h\) has degree \(3d\),
  with support disjoint from \(\operatorname{Supp}Z\).
\item Let \(W\) be the normalization of \(X\times_EE_1\), let
  \(\pi:W\to X\) be its finite map, and let
  \(\varphi:W\to E_1\) be the induced morphism.
  Then \(\varphi\) is smooth at every point of the inverse
  Cartier curve \(B=\pi^*C\).  Its non-smooth locus is finite,
  so its generic fiber is smooth after this single Frobenius
  base change and normalization.  If
  \(f_*\mathcal O_X=\mathcal O_E\), the generic fiber of
  \(\varphi\) is geometrically integral.
\item First take a minimal ambient resolution of \(W\), and then
  successively blow up singular points of the strict transform
  of \(B\) until that transform \(D\) is smooth.  Denote the
  resulting surface by \(S\).  There is a fibration with connected
  fibers
  \[
  g:S\longrightarrow\mathbf P^1
  \]
  and a point \(b\in\mathbf P^1\) such that
  \[
  g^*b=2^sD
  \qquad\text{for some }s\ge0.
  \]
  More explicitly, a point where \(Z\) has multiplicity \(2\ell\)
  gives a cusp \(w^2=x^{2\ell+1}\) of \(B\); exactly \(\ell\)
  point blowups are used there.  No further blowup on the smooth
  curve \(D\) is part of this conclusion.
\end{enumerate}
\end{theorem}

\begin{proof}
\par\medskip\noindent\textbf{Logarithmic forms and the tangential leading coefficient.}\quad 
If \(A^{\otimes2}\simeq\mathcal O\) on a smooth connected projective
variety over \(k\), local frames give units \(a_i\) with
\(a_i=g_{ij}^2a_j\).  The forms \(da_i/a_i\) glue.  Changing the
square trivialization multiplies all the \(a_i\) by a constant,
so the resulting form \(\omega_A\) is canonical and functorial.
It is zero precisely when \(A\) is trivial.  For if \(da_i=0\),
then \(a_i\) is a square in the function field, since \(k\) is
perfect.  Its root and inverse are integral over the local normal
ring and hence are local units.  The roots transform by \(g_{ij}\)
and trivialize \(A\).  The converse follows because a global unit
on a proper integral variety is constant.

Square roots of \(M\) exist.  Multiplication by \(2\) on
\(\operatorname{Pic}^0(E)\) is surjective on \(k\)-points, so choose
\(Q\) with \(Q^{\otimes2}\simeq P\) and take \(L_0=f^*Q\).
Here \(Q\) has exact order \(4\).  The divisibility of the group
of points of an abelian variety over an algebraically closed
field is recorded in The Stacks Project,
Tag~\texttt{03RP}, parts (3)--(4) \cite{Stacks}.

Exact order \(2\) of vanishing gives a nonzero section
\[
\xi\in H^0(C,\Omega^1_X|_C\otimes N^{-2}).
\]
Twisting the conormal sequence gives
\[
0\longrightarrow N^{-3}
\longrightarrow\Omega^1_X|_C\otimes N^{-2}
\longrightarrow\omega_C\otimes N^{-2}
\longrightarrow0.
\]
The image \(\beta\) of \(\xi\) in the last term is nonzero:
otherwise \(\xi\) would come from a section of the negative-degree
line bundle \(N^{-3}\).  Its zero divisor therefore satisfies
\begin{equation}\label{c6ell:leading}
\deg Z=(2g(C)-2)-2d=d,\qquad
\mathcal O_C(Z)\simeq\omega_C\otimes N^{-2}\simeq T\otimes N.
\end{equation}
Thus \(Z\ne0\) and \(\deg T=0\).

\par\medskip\noindent\textbf{A local model for an arbitrary square root.}\quad 
Fix any \(L\) with \(L^{\otimes2}\simeq M\), with no assumption that
it is pulled back from \(E\).  In frames with transitions \(l_{ij}\),
the fixed trivialization of \(L^{\otimes4}\) gives units \(\alpha_i\)
such that
\[
\alpha_i=l_{ij}^4\alpha_j,\qquad
\omega=d\alpha_i/\alpha_i.
\]
Trivialize \(M|_C\) compatibly with its square trivialization;
this is possible after rescaling by a constant square root.
There are local units \(\bar b_i\) on \(C\) such that
\[
\alpha_i|_C=\bar b_i^2,\qquad
\bar b_i=l_{ij}^2|_C\,\bar b_j.
\]
Lift them to units \(b_i\) near \(C\), and let \(t_i\) define \(C\).
Then
\begin{equation}\label{c6ell:model}
\alpha_i=b_i^2+t_i^2c_i,\qquad
u_i=b_i+t_iw_i,\qquad
w_i^2=c_i.
\end{equation}
Indeed, initially \(\alpha_i-b_i^2=t_ie_i\).  Differentiation
modulo \(t_i\), using \(d\alpha_i\in t_i^2\Omega^1_X\), gives
\(\bar e_i\,dt_i=0\); the conormal injection forces
\(\bar e_i=0\).

Here \(u_i^2=\alpha_i\) is the original torsor equation.  If
\(t_i=v_{ij}t_j\) and
\(e_{ij}=(b_i-l_{ij}^2b_j)/t_i\), then
\begin{equation}\label{c6ell:transition}
c_i=\frac{l_{ij}^4}{v_{ij}^2}c_j+e_{ij}^2,\qquad
w_i=\frac{l_{ij}^2}{v_{ij}}w_j+e_{ij},\qquad
u_i=l_{ij}^2u_j.
\end{equation}
Thus the equations \(w_i^2=c_i\) glue to a finite flat
degree-\(2\) model \(V\) near \(C\), finite and birational over the
original torsor.  Its regularity along the inverse curve is not
assumed at this stage.

Write \(B_0=V\times_XC\) and \(q:B_0\to C\).  Locally
\[
\beta=\frac{d\bar c_i}{\bar b_i^2}\otimes t_i^2,
\]
where \(t_i^2\) denotes the frame of \(N^{-2}\).
Since \(\beta\ne0\), \(\bar c_i\) is not a square in \(k(C)\).
It follows that \(B_0\) is integral and \(q\) is finite flat
radicial of degree \(2\).  The restriction \(U=L|_C\) has square
trivial and logarithmic form
\[
\omega_U=d\bar b_i/\bar b_i.
\]

\par\medskip\noindent\textbf{The squared wedge.}\quad 
On \(B_0\) the expressions
\[
\theta_{L,i}
 =\frac{db_i+w_i\,dt_i}{\bar b_i}\bigg|_{B_0}
\]
glue to a section of \(q^*(\Omega^1_X|_C)\).  This follows directly
from \eqref{c6ell:transition}, or by differentiating
\(u_i=l_{ij}^2u_j\) and reducing
\(du_i=db_i+w_i\,dt_i+t_i\,dw_i\) modulo \(t_i\).
The gluing is in the pulled-back ambient cotangent bundle,
before taking its quotient in \(\Omega^1_V\).

Since adjunction identifies
\[
\det(\Omega^1_X|_C)\otimes N^{-2}
\simeq\omega_C\otimes N^{-3}=T,
\]
the wedge
\[
\sigma_L=q^*\xi\wedge\theta_L
\]
is a section of \(q^*T\).  In smooth local coordinates \((x,t)\)
on \(X\), put on \(C\)
\[
a=c_x,\qquad q_0=c_t,\qquad j=b_x,\qquad v=b_t.
\]
The coefficient of this wedge in the adjunction frame is
\[
\frac{\Delta}{b^3},\qquad
\Delta=a(v+w)+q_0j.
\]
Its square lies in \(\mathcal O_C\), because \(w^2=\bar c\):
\begin{equation}\label{c6ell:squared-section}
H_L=
\frac{a^2(v^2+\bar c)+q_0^2j^2}{b^6}.
\end{equation}
These local coefficients define a global regular section of
\(T^{\otimes2}\).  In fact their pullbacks are the coefficients
of \(\sigma_L^{\otimes2}\), and their transition identities descend
through the faithfully flat map \(q\).

Characteristic \(2\) gives the identity
\begin{equation}\label{c6ell:dH}
dH_L=\frac{a^3}{b^6}\,dx.
\end{equation}
All factors in \eqref{c6ell:squared-section} except \(\bar c\)
occur as squares, and \(d\bar c=a\,dx\).
Because \(\beta\ne0\), the right hand side is not identically zero.
Therefore \(H_L\ne0\).  The degree-zero line bundle
\(T^{\otimes2}\) has a nonzero section, which must be nowhere
vanishing.  We conclude that
\[
T^{\otimes2}\simeq\mathcal O_C,\qquad H_L\text{ is a unit everywhere}.
\]
In particular \(a\) and \(q_0\) never vanish simultaneously.
At a point of \(Z\), where \(a=0\), the same formula gives
\[
q_0\ne0,\qquad j\ne0.
\]
This conclusion holds for every square root \(L\).

\par\medskip\noindent\textbf{The divisor identity and the two-torsion classes.}\quad 
Use \(H_L\) to trivialize \(T^{\otimes2}\).  The inverse of its
local coefficient is the corresponding local unit of the
trivialization; in characteristic \(2\) its logarithmic differential
is \(dH_L/H_L\).  Thus
\begin{equation}\label{c6ell:logT}
\omega_T=\frac{a^3}{b^6H_L}\,dx.
\end{equation}
The coefficient of \(\beta\) is \(a/b^2\), and all other factors
in \eqref{c6ell:logT} are units.  Consequently
\[
\operatorname{div}(\omega_T)=3Z.
\]
The form is nonzero, so \(T\) has exact order \(2\).

Every multiplicity of \(Z\) is even.  In a completed local
parameter \(x\) on \(C\), the derivative of
\(\bar c=\sum_{m\ge0}c_mx^m\) is
\[
\frac{d\bar c}{dx}=\sum_{r\ge0}c_{2r+1}x^{2r},
\]
which has even valuation.  Write
\begin{equation}\label{c6ell:even-divisor}
Z=\sum_\nu2\ell_\nu P_\nu,\qquad
\ell_\nu\ge1,\qquad \sum_\nu\ell_\nu=d/2.
\end{equation}
In particular \(d\) is even.

At every \(P_\nu\), the coefficient \(j=b_x\) is nonzero.
Therefore \(\omega_U=d\bar b/\bar b\) is nonzero there.
It follows that \(U\) has exact order \(2\).  Since \(\omega_T\)
vanishes at \(P_\nu\) while \(\omega_U\) does not, \(U\not\simeq T\).
The two distinct nonzero elements \(T,U\) generate an
\(\mathbf F_2\)-subspace of dimension \(2\) in the group of
actual line bundles \(\operatorname{Pic}(C)[2](k)\).
This proves the first two assertions.

\par\medskip\noindent\textbf{The elliptic torsor and the separable factor.}\quad 
The nonzero differential \(\omega_P\) is nowhere zero on \(E\).
Thus the local equation \(u^2=\alpha\) of its torsor has
nonzero differential \(d\alpha=\alpha\omega_P\), and the torsor
is already smooth.  It is integral, because a square root of
the defining unit in \(k(E)\) would extend to local unit roots
and trivialize \(P\).  It is consequently a smooth proper
curve \(E_1\), finite radicial of degree \(2\) over \(E\).

For a one-variable function field over the perfect field \(k\),
the square subfield has index \(2\).  Hence
\(k(E_1)^2=k(E)\), so \(r:E_1\to E\) is relative Frobenius,
followed by an isomorphism of its target.  In particular \(E_1\)
has genus \(1\), and it is ordinary because \(E\) is ordinary.
Choosing a point over the origin makes it an elliptic curve.
The relative-Frobenius description is the standard degree-\(p\)
curve statement, The Stacks Project, Tag~\texttt{0CCY} \cite{Stacks}.

The triviality of \(M|_C\), together with the existence of square
roots of constants in \(k\), gives a section of the pulled-back
torsor over \(C\).  It defines a factorization \(f|_C=r\circ h\).
The map \(f\) is nonconstant because \(M\ne\mathcal O_X\).
Also \(f|_C\) is nonconstant: otherwise a nonempty fiber over a
different point of \(E\) would be an effective Cartier divisor
disjoint from the ample curve \(C\).  Thus \(h\) is finite and
\[
n=2\deg h.
\]

Take the earlier \(Q\) with \(Q^{\otimes2}=P\).
The line bundle \(Q'=r^*Q\) has square trivial and is nontrivial.
Indeed, \(r\) is finite flat of degree \(2\), and
\[
\operatorname{Nm}_r(r^*Q)=Q^{\otimes2}=P.
\]
This norm identity follows by taking determinants of the scalar
transition functions on a rank-\(2\) locally free algebra.
Thus \(\eta_1=\omega_{Q'}\) is a nowhere-zero differential on
\(E_1\), locally equal to \(du/u\).

For \(L_0=f^*Q\) and \(U_0=L_0|_C\), functoriality gives
\[
\omega_{U_0}=h^*\eta_1.
\]
The first part of the proof shows that this form is nonzero
and is nonvanishing on \(\operatorname{Supp}Z\).
Hence \(h\) is separable.  Its different is the zero divisor
of this differential:
\begin{equation}\label{c6ell:different}
\operatorname{Diff}(h)=\operatorname{div}(h^*\eta_1),\qquad
\deg\operatorname{Diff}(h)=2g(C)-2=3d.
\end{equation}
Its support is disjoint from \(\operatorname{Supp}Z\).
Here the different, with its wild multiplicities, is the zero
divisor of the map \(h^*\omega_{E_1}\to\omega_C\);
see The Stacks Project, Tag~\texttt{0C1B} \cite{Stacks}.
Since \(g(C)>1\), a degree-\(1\) map to \(E_1\) would be an
impossible isomorphism.  Therefore \(\deg h\ge2\), \(n\ge4\),
and the inseparable degree of \(f|_C\) is exactly \(2\).

\par\medskip\noindent\textbf{Smoothness after the single normalized base change.}\quad 
The fiber product \(Y=X\times_EE_1\) is the \(M\)-torsor.
It is integral, since a rational root of its defining unit would
extend by normality and trivialize \(M\).  Its normalization
\(W\) is finite over \(X\), because schemes of finite type over
a field are excellent.

Use the local model associated to \(L_0=f^*Q\).
At every point of \(B_0\), the coefficients \(a=c_x\) and
\(q_0=c_t\) are not both zero.  Hence the hypersurface
\(w^2=c(x,t)\) is smooth there.  The finite birational model
\(V\) therefore agrees with the normalization near \(B_0\).
Thus \(B=\pi^*C=B_0\) is integral and \(W\) is smooth near it.

Along \(B\), the differential of \(\varphi\) is represented by
\[
\varphi^*\eta_1=
\frac{j\,dx+(v+w)\,dt}{b}
\]
in the cotangent space with relation
\(a\,dx+q_0\,dt=0\).
The determinant of these two rows is \(\Delta/b\), whose square
is a unit because \(\Delta^2/b^6=H_{L_0}\).
It follows that \(\varphi^*\eta_1\) is nonzero at every point
of \(B\), and the smooth-coordinate criterion proves that
\(\varphi\) is smooth there.

The non-smooth locus is closed and disjoint from the ample
Cartier divisor \(B=\pi^*C\).  A curve in the projective surface
\(W\) would have positive intersection with \(B\), so could
not be disjoint from it.  Thus the non-smooth locus is finite.
Its image in \(E_1\) is finite, and \(\varphi\) is smooth over
a nonempty open subset of \(E_1\).

Suppose now that \(f_*\mathcal O_X=\mathcal O_E\).
Stein factorization gives geometrically connected fibers of \(f\);
see The Stacks Project, Tag~\texttt{03H0} \cite{Stacks}.
The normalization map \(W\to Y\) is a universal homeomorphism.
To verify this without assuming that arbitrary normalizations
have that property, note that \(k(W)/k(X)\) is purely inseparable
of degree \(2\).  For a local integral element \(z\), its square
lies in \(k(X)\), is integral over \(\mathcal O_X\), and hence
lies in \(\mathcal O_X\), since \(X\) is normal.
The integral extension is therefore radicial.  Both \(W\to X\)
and \(W\to Y\) are finite surjective radicial morphisms.

This remains true after any base change.  The geometric fibers
of \(\varphi\) have the same underlying topological spaces as
the corresponding geometric fibers of \(Y\to E_1\), so are
connected.  The geometric generic fiber is also smooth.
A smooth connected curve over an algebraically closed field is
integral, since its irreducible components are regular and
disjoint.  This proves geometric integrality under exactly the
stated Stein hypothesis; no connectedness assertion has been
made for an arbitrary \(f\).

\par\medskip\noindent\textbf{The specified cusp resolution.}\quad 
At \(P_\nu\) the coefficient \(c_t\) is a unit, so \(x,w\) are
smooth formal coordinates on \(W\), and \(B\) has equation
\(w^2=\bar c(x)\).
Write its even and odd parts as
\[
\bar c(x)=s(x)^2+xv(x)^2.
\]
Since its derivative has order \(2\ell_\nu\), one has
\(v=x^{\ell_\nu}v_0\) with \(v_0\) a unit.
The change \(w\mapsto(w-s)/v_0\) gives
\[
w^2=x^{2\ell_\nu+1}.
\]
Outside \(Z\), \(c_x\) is a unit and \(B\) is smooth.

The minimal ambient resolution of \(W\) is an isomorphism
near \(B\), since \(W\) is already smooth there.
For a cusp with parameter \(\ell\), after \(i\) successive
singular-point blowups the strict transform is
\[
w_i^2=x^{2(\ell-i)+1},\qquad w=x^iw_i.
\]
It is singular of multiplicity \(2\) for \(i<\ell\), and is
smooth at \(i=\ell\), when its equation is \(w_\ell^2=x\).
Thus exactly \(\ell\) blowups are used.
The last exceptional curve \(F_\nu\simeq\mathbf P^1\) meets
the resulting curve \(D\) at one point \(Q_\nu\), with
\[
D\cdot F_\nu=2.
\]
It is this tangency that is retained in the prescribed resolution.
Earlier exceptional strict transforms in that chain are disjoint
from \(D\).  The total transform of each exceptional divisor
created in the chain restricts to \(2Q_\nu\) on \(D\).

Let \(\rho:D\to C\) be the induced map.  Its function field is
\(k(C)^{1/2}\), so it is finite radicial of degree \(2\).
Initially the normal line pulled to the normalization of \(B\)
is \(\rho^*N\).  Every blowup subtracts twice its exceptional
divisor from the strict transform, because the curve has
multiplicity \(2\) at its center.  Therefore
\begin{equation}\label{c6ell:normal}
\begin{aligned}
N_{D/S}
&\simeq\rho^*N\otimes
 \mathcal O_D\!\left(-4\sum_\nu\ell_\nu Q_\nu\right)\\
&\simeq\rho^*\bigl(N\otimes\mathcal O_C(-Z)\bigr)
 \simeq\rho^*T^{-1}.
\end{aligned}
\end{equation}
Here \(\rho^*P_\nu=2Q_\nu\), and
\eqref{c6ell:leading} identifies
\(N\otimes\mathcal O_C(-Z)\) with \(T^{-1}\).

Pullback by \(\rho\) kills actual two-torsion line bundles.
For example, absolute Frobenius on \(C\) factors through
\(\rho\); the remaining map is an isomorphism of schemes
induced by the inverse automorphism of the perfect ground field.
Absolute Frobenius pulls a line bundle back to its square.
Since \(T^{\otimes2}\simeq\mathcal O_C\), equation
\eqref{c6ell:normal} proves
\[
N_{D/S}\simeq\mathcal O_D.
\]
The corresponding intersection calculation is
\[
D^2=2d-4\sum_\nu\ell_\nu=0,
\]
but it is the line-bundle triviality, not this equality alone,
that is used next.

\par\medskip\noindent\textbf{Semiampleness and the rational second base.}\quad 
Totaro's moving-divisor criterion says that if \(A\) is an
effective Cartier divisor on a normal projective variety in
characteristic \(p>0\), and \(L=\mathcal O(A)\) has normal
restriction of finite order \(m\), then \(L\) is semiample
if and only if \(L^{\otimes mp^r}\) is trivial on \(mp^rA\)
for some \(r\ge0\).
For \(A=D\), the choices \(m=1\) and \(r=0\) satisfy the
criterion by the actual triviality of \(N_{D/S}\).
Thus \(\mathcal O_S(D)\) is semiample
\cite[Lemma 4.1, author manuscript pp.~7--8]{C6Totaro2009Moving}.
The criterion applies over every field of positive characteristic.
Only semiampleness is being taken from this statement;
the multiplicity will follow from
Lemma~\ref{c6ell:multiple-fibre}.

Some \(\mathcal O_S(aD)\) is globally generated.  Its associated
morphism has a curve as image: the numerical class is nonzero
because \(D\) meets an ample divisor positively, while its square
is zero.  Take its Stein factorization
\[
g:S\to H,\qquad g_*\mathcal O_S=\mathcal O_H,
\]
and write \(\mathcal O_S(aD)=g^*A_H\), with \(A_H\) ample on
the smooth projective integral curve \(H\).
The canonical section with divisor \(aD\) descends to \(A_H\)
by the Stein equality.  Its zero divisor is supported at a
single point \(b\), since its pullback is supported on the
irreducible curve \(D\).  Hence \(g^*b=mD\) for some \(m>0\).

There is a cusp because \(Z\ne0\).  Its last exceptional curve
\(F_\nu\simeq\mathbf P^1\) satisfies
\[
\deg(g|_{F_\nu})=(g^*b)\cdot F_\nu=2m>0.
\]
Thus \(F_\nu\) dominates \(H\), so \(H\simeq\mathbf P^1\).
This follows from L\"uroth's theorem, or from the separable
genus formula after removing a purely inseparable part.
The cusp exceptional curve, rather than self-intersection
alone, supplies the rationality of the base.

Finally \(N_{D/S}\simeq\mathcal O_D\), so
Lemma~\ref{c6ell:multiple-fibre} gives \(m=2^s\).
The morphism \(g\) has connected fibers by its Stein construction.
It is a second fibration because its fiber \(D\) maps
nonconstantly to \(E_1\) by \(h\circ\rho\).
This completes the proof on the specified surface \(S\).
\end{proof}

\par\medskip\noindent\textbf{Scope.}\quad 
The theorem gives necessary conditions and does not assert existence
or nonexistence of surfaces satisfying the remaining endpoint
conditions.  In particular it supplies no unsupported conclusion
about the genus of a general fiber of the second fibration or the
Kodaira dimension.  The geometric-integrality conclusion is attached
only to the stated Stein hypothesis on \(f\).

\par\medskip\noindent\textbf{Foundational source locators.}\quad 
The additional standard inputs used in the proof are The Stacks
Project Authors, \emph{Abelian varieties},
Proposition 39.9.11, Tag~\texttt{03RP},
\url{https://stacks.math.columbia.edu/tag/03RP};
\emph{Inseparable maps}, Lemma 53.13.3, Tag~\texttt{0CCY},
\url{https://stacks.math.columbia.edu/tag/0CCY};
\emph{Riemann--Hurwitz}, Section 53.12, Tag~\texttt{0C1B},
\url{https://stacks.math.columbia.edu/tag/0C1B};
and \emph{Stein factorization; Noetherian case},
Theorem 37.53.4, Tag~\texttt{03H0},
\url{https://stacks.math.columbia.edu/tag/03H0}.
The theorem on formal functions and Totaro's moving-divisor
criterion are cited at their respective uses.

\section{An explicit very ample Kodaira counterexample in characteristic two}

\begin{theorem}[A very ample surface with an infinitesimal Picard kernel]
\label{c6raynaud:explicit}
Let \(k\) be algebraically closed of characteristic two. Let \(C\) be
the smooth projective model of \(y^2+y=x^{15}\), let \(\infty\) be its
point over infinity, and put \(N=\mathcal O_C(2\infty)\). Using the
model over \(\mathbb F_2\) to identify the relative Frobenius twist,
put \(V=F_*\mathcal O_C\) and
\(P=\mathbb P_C(V)\), with \(\pi_*\mathcal O_P(1)=V\).
The unit in \(V\) cuts out a section \(D\) of \(P\). The counit
\(F^*V\to\mathcal O_C\) has as its image a smooth inseparable
multisection \(G\subset P\) of degree two, disjoint from \(D\).
For
\[
 \mathcal M=\mathcal O_P(-1)\otimes\pi^*N^2
\]
there is an equality \(\mathcal M^{-3}=\mathcal O_P(D+G)\).
Let \(\psi:S\to P\) be the cyclic triple cover defined by its branch
section, put \(f=\pi\psi\), and let \(E\) be the reduced inverse image
of \(D\), so that \(\psi^*D=3E\). Then \(S\) is a smooth integral
projective surface, and
\[
 Q=\mathcal O_S(2E)\otimes f^*N
\]
is ample and globally generated. Its exact cohomology is
\[
 h^0(S,Q)=6,\qquad h^1(S,Q^{-1})=1,\qquad
 H^1(S,Q^{-r})=0\ (r\geq2),\qquad h^1(S,\mathcal O_S)=9.
\]
Moreover, \(Q^9\) is very ample and \(h^0(S,Q^9)=556\).
For every integer \(a\), the cyclic eigensheaves are
\[
 \psi_*\mathcal O_S(aE)=\bigoplus_{j=0}^2
 \mathcal M^j\otimes\mathcal O_P\bigl(\lfloor(a+j)/3\rfloor D\bigr).
\]

Choose a general basis of \(H^0(S,Q^9)\), and adjoin a ninth root of
each basis section. The resulting map \(g:Y\to S\) is finite flat
of degree \(9^{556}\), with \(Y\) smooth and geometrically integral.
The line bundle \(L=g^*Q\) is very ample, and
\[
 h^0(Y,L)=562,\qquad h^1(Y,L^{-1})=1,\qquad
 h^1(Y,\mathcal O_Y)=565,\qquad H^1(Y,L^{-r})=0\ (r\geq2).
\]
For every smooth connected \(H\in|L|\), the kernel of
\(\operatorname{Pic}_{Y/k}\to\operatorname{Pic}_{H/k}\) has
one-dimensional tangent space at the identity. More precisely, it
contains the image of a nonzero homomorphism
\(\alpha_2\to\operatorname{Pic}_{Y/k}\). In particular the
restriction is not a closed immersion.
\end{theorem}

Raynaud's construction supplies the Frobenius bundle, ruled surface
and tame cyclic cover \cite[\S\S1--3, pp.~273--278]{C6Raynaud1978}.
The cyclic eigensheaf computation is related to Zheng's correction
of the negative direct-image formula
\cite[Proposition~3.3]{C6Zheng2015}. Adjoining roots of a basis is
Bhatt's finite-cover construction for global generation
\cite[Proposition~7.2]{C6BhattDerivedSplinters}; the specific
very-ampleness assertion and all numerical constants are proved
below. The example and its invariants are \cite[Theorem~C and \S7]{C6ArchiveVeryAmpleV5}, the eigensheaf formula is \cite[Lemma~5.2]{C6ArchiveVeryAmpleV5}, and the homomorphism from \(\alpha_2\) is the case \(p=2\) of \cite[Theorem~A]{C6ArchiveVeryAmpleV5}, whose construction for \(p=2\) is the one made explicit in \S7 there.

\begin{proof}
\par\medskip\noindent\textbf{The curve and the Frobenius quotient.}\quad
The Artin--Schreier polynomial is irreducible over \(k(x)\): a pole
of \(h^2+h\) has even order, whereas \(x^{15}\) has odd pole order
at infinity. The unique point above infinity satisfies
\[
 \operatorname{ord}_{\infty}(x)=-2,\qquad
 \operatorname{ord}_{\infty}(y)=-15.
\]
Indeed, equality of the leading pole orders forces ramification
index two and exhausts the degree of the map to \(\mathbb P^1\).
The function \(u=x^7/y\) is a uniformizer there, and differentiation
gives
\[
 dy=x^{14}dx,\qquad
 du=\left(\frac{x^6}{y}+\frac{x^{21}}{y^2}\right)dx=x^6dx.
\]
The affine curve is étale over the \(x\)-line. Consequently
\[
 \operatorname{div}(dx)=12\infty,\qquad
 g(C)=7,\qquad \omega_C=N^6.
\]
For \(0\leq b\leq7\), the functions \(1,x,\ldots,x^b\) form a
basis of \(H^0(C,N^b)\). Indeed, the affine coordinate ring is
\(k[x]\oplus k[x]y\), and the smallest pole order in its second
summand is fifteen. In particular
\[
 h^0(C,N)=2,\qquad h^0(C,N^3)=4.
\]
The pencil \(N\) is globally generated.

The quotient of the unit \(\mathcal O_C\to F_*\mathcal O_C\)
is the line of locally exact differentials. In a parameter \(z\),
its basis is \(dz\), with scalar action through Frobenius.
The order of the section \(dx\) in this line is half its ordinary
differential order. At infinity it is locally exact with a regular
primitive after subtracting the square principal part of \(x\).
Thus its divisor in this line is \(6\infty\), and
\begin{equation}\label{c6raynaud:frobenius-extension}
 0\longrightarrow\mathcal O_C\longrightarrow V
 \longrightarrow N^3\longrightarrow0,\qquad \det V=N^3.
\end{equation}
This is an identification of line bundles, not merely of their
degrees.

\par\medskip\noindent\textbf{The branch curves and the triple cover.}\quad
Write \(H_P=\mathcal O_P(1)\). The section defined by the unit has
\[
 \mathcal O_P(D)=H_P,\qquad H_P|_D=N^3,\qquad D^2=6.
\]
In a local Frobenius basis \(1,z\), the counit map has base
coordinate \(z^2\) and fiber coordinate \(z\), in the affine chart
where the unit is nonzero. It is a closed immersion onto a smooth
curve \(G\), disjoint from \(D\). The relative degree gives
\(\mathcal O_P(G)=H_P^2\otimes\pi^*A\) for a line bundle \(A\).
Restriction to \(D\) gives \(N^6\otimes A=\mathcal O_C\). Hence
\[
 \mathcal O_P(G)=H_P^2\otimes\pi^*N^{-6},\qquad
 \mathcal O_P(D+G)=H_P^3\otimes\pi^*N^{-6}=\mathcal M^{-3}.
\]
The cyclic algebra
\(\mathcal O_P\oplus\mathcal M\oplus\mathcal M^2\)
defines a smooth cover: locally on a branch component it has
equation \(w^3=t\) for a regular parameter \(t\), and away from
the two disjoint branch curves it is étale. Negative relative
degree of the two nontrivial summands gives
\(H^0(S,\mathcal O_S)=k\). Therefore the smooth projective surface
\(S\) is connected and integral.

The reduced inverse image \(E\) of \(D\) is a section of \(f\), and
\[
 \psi^*D=3E,\qquad E^2=2,\qquad E\cdot f^*N=2.
\]
The fibers of \(f\) are geometrically integral Gorenstein cuspidal
curves of arithmetic genus one. Indeed, the branch divisor on a
projective-line fiber is one reduced point and a double point;
its cubic cover has equation \(w^3=z^2\), with one smooth point
at infinity. Its normalization is \(\mathbb P^1\), and its unique
cusp has delta invariant one. The section \(E\) meets the smooth
point at infinity. Flatness follows, for example, because a map
from an integral smooth surface to a smooth curve is torsion-free
over the local discrete valuation rings of the base.

The local cyclic basis gives, for every integer \(b\),
\begin{equation}\label{c6raynaud:cyclic-floor}
 \psi_*\mathcal O_S(bE)=
 \bigoplus_{i=0}^2
 \mathcal M^i\left(\left\lfloor\frac{b+i}{3}\right\rfloor D\right).
\end{equation}
To check the exponent, near \(D\) a coefficient in the \(i\)-th
eigenspace must satisfy \(3\operatorname{ord}(a)+i\geq-b\).
The generator is therefore
\(w^it^{-\lfloor(b+i)/3\rfloor}\). There is no additional pole
allowed along \(G\), since \(0\leq i<3\).

\par\medskip\noindent\textbf{Generation, ampleness and negative cohomology.}\quad
Formula~\eqref{c6raynaud:cyclic-floor} with \(b=2\) gives
\[
 \psi_*Q=\pi^*N\oplus\pi^*N^3
 \oplus H_P^{-1}\otimes\pi^*N^5,
\]
and hence
\begin{equation}\label{c6raynaud:Q-positive}
 f_*Q=N\oplus N^3,\qquad R^1f_*Q=0,\qquad h^0(S,Q)=6.
\end{equation}
The first summand supplies a nonzero value away from \(E\),
while the second, whose local generator has pole order two,
supplies a nonzero value on \(E\). Global generation of \(N\)
and \(N^3\) therefore proves global generation of \(Q\).
Furthermore,
\[
 Q^2=16,\qquad Q\cdot E=6,\qquad Q\cdot f^{-1}(c)=2.
\]
Every other horizontal integral curve has positive intersection
with \(f^*N\) and nonnegative intersection with \(E\). The fibers
are integral, so these checks cover every curve. The Nakai criterion
proves that \(Q\) is ample.

For \(r\geq1\), put
\[
 a_{r,i}=\left\lfloor\frac{i-2r}{3}\right\rfloor-i.
\]
Then
\begin{equation}\label{c6raynaud:negative-summands}
 \psi_*Q^{-r}=\bigoplus_{i=0}^2
 H_P^{a_{r,i}}\otimes\pi^*N^{2i-r}.
\end{equation}
All three exponents are at most \(-1\), so their zeroth direct
images vanish. Relative duality on the projective-line bundle gives
\begin{equation}\label{c6raynaud:relative-duality}
 R^1\pi_*H_P^a=
 \bigl(\operatorname{Sym}^{-a-2}V\bigr)^\vee\otimes N^{-3}
 \quad(a\leq-2),
 \qquad R^1\pi_*H_P^{-1}=0.
\end{equation}
The dual of the symmetric power is given here; no characteristic-zero identification with a symmetric power of the
dual is being used. For \(r=1\), the exponents are
\((-1,-2,-2)\), so
\[
 R^1f_*Q^{-1}=N^{-2}\oplus\mathcal O_C,
 \qquad h^1(S,Q^{-1})=1.
\]
The filtration induced by~\eqref{c6raynaud:frobenius-extension}
on the symmetric power in~\eqref{c6raynaud:relative-duality}
has dual quotients \(N^{-3j}\). Thus every line-bundle quotient
of the terms of \(R^1f_*Q^{-r}\) has exponent
\[
 2i-r-3-3j\leq1-r<0\qquad(r\geq2).
\]
It has no global sections. The Leray sequence now proves
\begin{equation}\label{c6raynaud:negative-vanishing}
 H^1(S,Q^{-r})=0\quad(r\geq2).
\end{equation}
The original cyclic algebra and the same duality give
\[
 f_*\mathcal O_S=\mathcal O_C,
 \qquad R^1f_*\mathcal O_S=N,
 \qquad h^1(S,\mathcal O_S)=7+2=9.
\]

\par\medskip\noindent\textbf{The specified ninth power.}\quad
The positive eigensheaves give
\begin{align*}
 \mathcal E_9:=f_*Q^9={}&
 \operatorname{Sym}^6V\otimes N^9
 \oplus\operatorname{Sym}^5V\otimes N^{11}
 \oplus\operatorname{Sym}^4V\otimes N^{13},\qquad
 R^1f_*Q^9=0.
\end{align*}
Their filtration quotients are respectively \(N^{9+3j}\)
for \(0\leq j\leq6\), \(N^{11+3j}\) for \(0\leq j\leq5\),
and \(N^{13+3j}\) for \(0\leq j\leq4\). All have degree greater
than \(2g(C)-2=12\). Riemann--Roch on \(C\) therefore gives
\begin{align*}
 h^0(S,Q^9)
 &=\sum_{j=0}^6(12+6j)+\sum_{j=0}^5(16+6j)
   +\sum_{j=0}^4(20+6j)\\
 &=210+186+160=556.
\end{align*}

We check very ampleness of this precise power. If \(T\subset C\)
has length at most two, all filtration quotients of
\(\mathcal E_9\otimes\mathcal I_T\) still have degree at least
sixteen. Thus
\begin{equation}\label{c6raynaud:two-base-points}
 H^1(C,\mathcal E_9\otimes\mathcal I_T)=0.
\end{equation}
On every geometric fiber \(F\), the line bundle \(Q^9|_F\)
has degree eighteen. An invertible sheaf of degree at least three
on an integral Gorenstein curve of arithmetic genus one separates
every length-two subscheme: its dualizing sheaf is trivial, and
Serre duality reduces the obstruction to a nonzero map from a
rank-one torsion-free sheaf of positive degree to \(\mathcal O_F\).
Such a map would be injective with a torsion quotient of negative
length, which is impossible.

Given a length-two subscheme \(Z\subset S\), its
scheme-theoretic image \(T\subset C\) has length at most two.
Base change, fiberwise separation and Nakayama's lemma make
\(\mathcal E_9|_T\to f_*(Q^9|_Z)\) surjective.
Equation~\eqref{c6raynaud:two-base-points} lifts those sections
globally. The length-two criterion proves very ampleness
\cite[Tag~0E8T]{Stacks}.

For an additional numerical check, projective-bundle adjunction
and tame cyclic adjunction give
\[
 K_P=-2H_P+9\pi^*N,\qquad K_S=5f^*N,\qquad
 Q\cdot K_S=20,\qquad \chi(\mathcal O_S)=-2.
\]
Surface Riemann--Roch independently returns
\(\chi(Q^9)=-2+(81\cdot16-9\cdot20)/2=556\).

\par\medskip\noindent\textbf{The root cover and very ampleness on it.}\quad
Bertini applied to \(Q^9\) allows a basis
\(s_1,\ldots,s_{556}\) whose divisors are smooth, meet pairwise
transversely, and have no triple intersections
\cite[Tag~0FD6]{Stacks}. These are finitely many nonempty open
conditions on the irreducible space of bases. The root-cover
algebra is
\begin{equation}\label{c6raynaud:root-algebra}
 g_*\mathcal O_Y=
 \bigoplus_{0\leq a_1,\ldots,a_{556}\leq8}
 Q^{-(a_1+\cdots+a_{556})}.
\end{equation}
It is locally free of rank \(9^{556}\). At a branch point, at
most two branch equations occur and they are regular parameters.
Their ninth-root equations replace those parameters; all remaining
root equations are étale because their sections are units and
nine is invertible. This proves smoothness. Since \(Q\) is ample,
\eqref{c6raynaud:root-algebra} gives \(H^0(Y,\mathcal O_Y)=k\).
Thus the projective smooth surface \(Y\) is connected and integral,
and, over algebraically closed \(k\), geometrically integral.

Projection formula gives
\begin{align*}
 h^0(Y,L)&=6+556=562,\\
 h^1(Y,L^{-1})&=1,\\
 h^1(Y,\mathcal O_Y)&=9+556=565,\\
 H^1(Y,L^{-r})&=0\qquad(r\geq2).
\end{align*}
Here the exponent vectors of sum one are exactly the 556 standard
basis vectors. All larger sums contribute the vanishing groups in
\eqref{c6raynaud:negative-vanishing}; negative powers also have no
global sections.

The sections of \(L\) include six pulled-back sections of \(Q\)
and all 556 root sections. On a chart where a section \(q\) of
\(Q\) is nonzero, the functions \(s_i/q^9\) generate the affine
coordinate algebra of \(S_q\), since \(Q^9\) embeds \(S\).
The root-section ratios \(z_i\) generate the coordinate algebra
of \(Y_q\), with \(z_i^9=s_i/q^9\). Consequently the map defined
by these sections of \(L\) is a closed immersion on these charts.
They cover \(Y\), since \(Q\) is globally generated. The map is
proper, so its resulting immersion is a closed immersion. Hence
\(L\) is very ample.

\par\medskip\noindent\textbf{The Picard kernel as an actual group-scheme image.}\quad
For any smooth connected \(H\in|L|\), both spaces of global
functions are \(k\). The exact sequence
\[
 0\longrightarrow L^{-1}\longrightarrow\mathcal O_Y
 \longrightarrow\mathcal O_H\longrightarrow0
\]
identifies the kernel of
\(H^1(Y,\mathcal O_Y)\to H^1(H,\mathcal O_H)\) with
\(H^1(Y,L^{-1})\). The square-zero unit sequence identifies
this kernel with the tangent space at the identity of the Picard
restriction kernel. Its dimension is one.

Let \(v\ne0\) be a class in it. Frobenius on \(v\) factors
through
\[
 H^1(Y,L^{-1})\xrightarrow{F}H^1(Y,L^{-2})
 \longrightarrow H^1(Y,\mathcal O_Y),
\]
so \(F(v)=0\). Choose an affine cover and an additive cocycle
\(c_{ij}\) representing \(v\). The functions \(1+t c_{ij}\)
over \(k[t]/(t^2)\) define a family of line bundles and hence a
morphism \(\alpha_2\to\operatorname{Pic}_{Y/k}\). Since
\(F(v)=0\), write \(c_{ij}^2=b_j-b_i\). On
\(\alpha_2\times\alpha_2\), the discrepancy between tensoring
the two families and pulling back by addition is
\[
 1+t_1t_2c_{ij}^2,
\]
the coboundary of \(1+t_1t_2b_i\). Thus the morphism is a
homomorphism of group schemes. Its tangent map is \(v\ne0\),
so it is nonzero. Since \(c_{ij}|_H\) is an additive coboundary,
the restricted family is trivial. This proves the asserted
nonzero homomorphism killed by Picard restriction, and the
noninjective tangent map excludes a closed immersion.
\end{proof}

\begin{remark}[Two bounded corrections to the cyclic-cover source]
\label{c6raynaud:zheng-corrections}
In the arXiv v1 of \cite{C6Zheng2015}, Proposition~2.3(6)
calls \((l-1)(p-1)/2\) the geometric genus of a closed fiber.
For \((p,l)=(2,3)\), the fiber above is the rational cuspidal cubic
\(w^3=z^2\). Its normalization has genus zero, while its arithmetic
genus is one. The formula is the arithmetic genus formula.

In the same version, Lemma~3.1 displays a sum indexed by
\(0\leq i\leq k\) for \(\psi_*\mathcal O_{kE}\), when
\(1\leq k\leq l\). At \(k=1\) its left side has rank one over
the branch curve, whereas the displayed right side has rank two.
The correct upper index is \(k-1\). The proof's explicit
\(k=2\) calculation already has two summands, and the general
formula in Lemma~3.2 and Proposition~3.3 has the corrected count.
Formula~\eqref{c6raynaud:cyclic-floor} follows directly from
valuations and uses neither slip. These observations concern the preprint version; they do not assert that a different
journal version contains the same wording.
\end{remark}

\begin{remark}[The Cartier dual in the infinitesimal Picard argument]
\label{c6raynaud:cartier-dual-correction}
The proof of Theorem~7.6 in the arXiv v2 of
\cite{C6Kweon2021} identifies the cohomology restriction for
\(\alpha_{p^n}\) with Picard morphisms from \(\alpha_{p^n}\),
citing Antei. The cited proposition uses pointed torsors and the group-homomorphism identification
\[
 H^1_{\bullet}(X,G)
 \simeq\operatorname{Hom}_{S\text{-}\mathrm{gp}}
 (G^\vee,\operatorname{Pic}^{\tau}_{X/S})
\]
for finite flat commutative \(G\), under its stated hypotheses
\cite[\S3.1, Proposition~3.2, pp.~10--11]{C6Antei2010}.
Those hypotheses include Notation~2.20: the Picard subgroup schemes
exist, \(\operatorname{Pic}^0\) is a projective abelian scheme,
and \(\operatorname{Pic}^{\tau}\) is projective and flat.
Over an algebraically closed field the point on a finite torsor
above the chosen base point exists, so forgetting that pointed
condition preserves its isomorphism class. The Cartier dual
in the displayed identity remains essential.
For \(n>1\), \(\alpha_{p^n}\) is not self-dual. Already in
characteristic two, the coordinate algebra of \(\alpha_4\) is
\(k[t]/(t^4)\), whereas its dual algebra has divided-power basis
\(e_0,e_1,e_2,e_3\), with
\(e_1^2=e_2^2=0\) and \(e_1e_2=e_3\). It is
\(k[e_1,e_2]/(e_1^2,e_2^2)\); its tangent dimension is two,
compared with one for \(\alpha_4\).

There is a separate notation issue if the displayed Picard points
are read as arbitrary scheme-valued points, as in that source's
general notation: those are not group homomorphisms. For example,
for \(X=E\times\mathbb P^1\) with \(E\) an ordinary elliptic
curve in characteristic two, \(H^1(X,\alpha_2)=0\), but pointed
scheme morphisms \(\alpha_2\to\operatorname{Pic}^0_{X/k}\simeq E\)
exist with any nonzero tangent vector. A parameter in the completed
local ring of \(E\) may be sent to \(t\in k[t]/(t^2)\).

These are bounded corrections to the invoked proof step, not a
refutation of the stated Lefschetz criterion. The implication
needed here has a direct repair in general: the restriction
kernel in \(H^1(\mathcal O_X)\) is stable under Frobenius, and
Frobenius is nilpotent on it for a smooth projective variety of dimension at least two with ample \(D\), because its sufficiently high
iterate factors through \(H^1(X,\mathcal O_X(-p^nD))=0\).
A nonzero such kernel therefore contains a nonzero class killed
by Frobenius itself. One uses only \(\alpha_p\), which is
self-dual. In Theorem~\ref{c6raynaud:explicit}, the first iterate
already vanishes, and the full homomorphism was constructed
explicitly in the proof, without importing Antei's extra hypotheses.
\end{remark}

\section{Actual two-torsion at the odd half-order boundary}

\begin{theorem}[The sharp characteristic-two alternatives]
\label{c6boundary:odd}
Let \(k\) be algebraically closed of characteristic two, let \(X\)
be a normal integral projective surface, and let
\(C\subset X_{\mathrm{reg}}\) be a smooth integral Cartier divisor
with \(d=C^2>0\). Let \(M\ne\mathcal O_X\) have exact order two
and be trivial on \(C\). Fix a trivialization of \(M^2\), and let
\(\alpha\) be its logarithmic form. Suppose
\[
 \operatorname{ord}_C(\alpha)=2a>0,\qquad a\text{ odd},\qquad
 [M]\in2\operatorname{NS}(X),\qquad
 2g(C)-2=(2a+1)d.
\]
Here \(\operatorname{NS}(X)=
\operatorname{Pic}(X)/\operatorname{Pic}^0_{X/k}(k)\).
Put \(N=\mathcal O_C(C)\) and
\(T=\omega_C\otimes N^{-(2a+1)}\). Exactly one of the following
necessary cases occurs:
\[
 a=1\text{ and }T\text{ has exact order two};
 \qquad
 a\geq3\text{ and }T\simeq\mathcal O_C.
\]
In both cases \(\operatorname{Pic}(C)[2](k)\ne0\), as a group
of actual line bundles. In particular the weaker alternatives
``\(a\geq3\) and \(T\) trivial'' or
``\(T^a\) has exact order two'' are exhaustive and mutually
exclusive. They imply \(T^{2a}\simeq\mathcal O_C\), and a
nontrivial \(T\) has order \(2e\) for a positive divisor \(e\mid a\).
\end{theorem}

The fourth-root input is the classical Picard-variety divisibility
statement \cite[Theorem~6.1.2, Definition~6.1.4,
Proposition~6.2.2, Lemma~4.2.1]{C6BrionStructure2017}.

\begin{proof}
\par\smallskip\noindent\textbf{A fourth root and the leading differential.}
The reduced connected Picard scheme of normal proper \(X\) is
an abelian variety and has the same \(k\)-points as
\(\operatorname{Pic}^0_{X/k}\). Multiplication by two is an
isogeny and is surjective on these points. Thus \([M]\in2\operatorname{NS}(X)\)
gives an actual line bundle \(K\) with \(K^2=M\); it has exact
order four. Choose frames with transition functions \(g_{ij}\),
and write \(u_i\) for the value of the given trivialization of
\(K^4\). Then \(u_i=g_{ij}^4u_j\) and \(\alpha=d\log u_i\).

Work on a smooth neighborhood \(U\) of \(C\), and set
\(I=\mathcal O_U(-C)\). For local equations \(t_i\) there are
units \(h_i\) and regular functions \(b_i\) such that
\begin{equation}\label{c6boundary:approximation}
 u_i=h_i^2+t_i^{2a}b_i,\qquad
 h_i-g_{ij}^2h_j\in I^a,\qquad
 \alpha=t_i^{2a}\frac{db_i}{u_i}.
\end{equation}
To prove the first formula, note that the kernel of differentiation
on the smooth curve is the sheaf of squares. Lift a square root of
\(u_i|_C\) and subtract its square. If the remaining term is
\(tw\), reduction of \(du\) modulo \(t\) makes \(w|_C=0\).
Thus the remainder is \(t^2u_1\), with
\(du_1\in t^{2a-2}\Omega_U^1\). Repeating this \(a\) times gives
the formula. On overlaps its squared difference is divisible by
\(t^{2a}\), hence the difference by \(t^a\), proving the other
assertions. Generic divisibility along the prime Cartier divisor
extends over its neighborhood because the differential sheaf is
locally free.

Let \(\sigma\) be the leading restriction of \(\alpha\). Its
tangential image
\[
 s\in H^0(C,\omega_C\otimes N^{-2a})
\]
is nonzero: otherwise the conormal sequence would put \(\sigma\)
in \(H^0(C,N^{-(2a+1)})=0\). Write
\[
 Z=\operatorname{div}(s)=\sum_Pn_PP,\qquad \deg Z=d,
 \qquad T=N^{-1}(Z).
\]
Locally \(s\) is \(db_0/h_0^2\), with a subscript denoting
restriction to \(C\). In characteristic two a one-variable
derivative has even order, so every \(n_P\) is even.

\par\smallskip\noindent\textbf{The truncated wedge.}
Put \(\theta_i=d\log h_i\). Their differences belong to
\(I^{a-1}\Omega_U^1\). For \(a>1\), the wedges define a section
of \(I^{2a}\omega_U/I^{3a-1}\omega_U\), whose restriction is
\(\rho\in H^0(C,T)\). If \(\rho=0\), the other filtration
quotients are \(T\otimes N^{-r}\), \(1\leq r\leq a-2\), all
of negative degree. Successive restriction therefore makes the
whole section zero. Consequently, in that case, and automatically
when \(a=1\),
\begin{equation}\label{c6boundary:wedge-vanishing}
 db_i\wedge dh_i\in I^{a-1}\omega_U.
\end{equation}

\par\smallskip\noindent\textbf{An algebraic modification with its exact normal loss.}
The equations \(y_i^2=b_i\) glue by
\[
 y_i=g_{ij}^2(t_j/t_i)^a y_j+
       (g_{ij}^2h_j-h_i)/t_i^a.
\]
They define an integral finite flat cover \(Z_0\to U\), whose
inverse Cartier curve \(C'\) is integral. Indeed, \(db_0\ne0\)
generically, so both generic algebras are fields, and the finite
free algebras embed in them. The normalization of \(C'\) is
\(\widetilde C=C^{(-1)}\), with the relative Frobenius map
\(F:\widetilde C\to C\); its function field is \(k(C)^{1/2}\).
The units
\[
 w_i=h_i+t_i^ay_i,\qquad w_i^2=u_i,\qquad w_i=g_{ij}^2w_j
\]
give a global regular logarithmic form \(\beta=d\log w_i\)
on every smooth modification.

At a point with \(n_P=2r>0\), subtracting a square polynomial
from \(b_0\) gives, in local coordinates,
\[
 b=x^{2r+1}v+t b_1,\qquad v(P)\ne0.
\]
This changes \(h\) to \(h+t^aq\) and \(y\) to \(y-q\),
leaving \(w\) unchanged. Blow up the algebraic ideal
\((x^{2r},t,x^ry)\). On its chart with denominator \(x^{2r}\),
put \(\tau=t/x^{2r}\), \(z=y/x^r\). The strict equation is
\[
 z^2=xv(x,x^{2r}\tau)+\tau b_1(x,x^{2r}\tau).
\]
Its derivative in \(x\) is a unit at \(x=\tau=z=0\), so the
surface and the curve \(\tau=0\) are smooth there. The chart
contains the strict curve at its unique point: the denominator
has smallest valuation on its normalization. These ideals are
supported at the finitely many indicated points and give an
algebraic modification. The displayed completed equations verify
regularity by faithful flatness; the modification itself is not
merely formal.

Let \(S\) be its smooth neighborhood of \(\widetilde C\), and
let \(\Lambda=\mathcal O_{\widetilde C}(\widetilde C)\).
On the normalized curve \(x\) has order two, so
\(t=x^{2r}\tau\) gives conormal loss \(4r=2n_P\). Thus
\begin{equation}\label{c6boundary:normal-line}
 \Lambda=F^*(N(-Z))=F^*T^{-1},\qquad \deg\Lambda=0.
\end{equation}
This equality is compatible with rational frames: it is induced
by the conormal map \(F^*N^{-1}\to\Lambda^{-1}\).

\par\smallskip\noindent\textbf{The normal coefficient and its poles.}
Assume~\eqref{c6boundary:wedge-vanishing}. Write
\[
 db\wedge dh=J\,dx\wedge dt,\qquad
 J=b_xh_t-b_th_x=t^{a-1}j,
\]
with \(j\) regular. On the cover \(db=0\), and at the generic
point of \(C\), where \(b_x\) is a unit, one gets
\begin{equation}\label{c6boundary:root-form}
 \beta=\frac{t^{a-1}(j/b_x+y)\,dt+t^a\,dy}{h+t^ay}.
\end{equation}
For \(E_0=k(C)\), \(E_1=k(\widetilde C)=E_0^{1/2}\), set
\[
 q=(j/b_x)|_C\in E_0,\qquad
 f=(q+y_0)/h_0\in E_1\setminus E_0.
\]
Thus \(\beta\) has exact generic order \(a-1\), with nonzero
leading conormal component. Regularity on \(S\) and its conormal
sequence give
\[
 0\ne\xi\in H^0(\widetilde C,\Lambda^{-a}).
\]
It is nowhere zero because the line has degree zero.

At \(P\), the pole order of \(q\) is at most \(n_P\), since
\(j|_C\) is regular. It is at most \(2n_P\) after pullback to
\(\widetilde C\). In \(t=R\tau\), the function \(R|_{\widetilde C}\)
has order \(2n_P\). The leading normal coefficient of \(\xi\)
in the \(\tau\)-frame is \(R^af\). Hence
\begin{equation}\label{c6boundary:pole-estimate}
 \operatorname{ord}_{\widetilde P}(\xi)
 \geq 2(a-1)n_P.
\end{equation}
Changing \(b\) by a square in the preceding construction only
changes \(j|_C\) by a regular multiple of \(b_x|_C\), so the
pole estimate is unchanged.

\par\smallskip\noindent\textbf{The two sharp cases.}
If \(a\geq3\) and \(\rho=0\), the preceding argument applies.
Since \(\deg Z=d>0\), some \(n_P>0\), and
\eqref{c6boundary:pole-estimate} contradicts the nowhere-zero
property of \(\xi\). Therefore \(\rho\ne0\), and the degree-zero
line \(T\) is trivial. The restrictions of the \(\theta_i\)
glue to \(\theta_C\in H^0(C,\Omega_U^1|_C)\). If
\(K|_C\) were trivial, its logarithmic form, the tangential
projection of \(\theta_C\), would vanish. The conormal sequence
would then put \(\theta_C\) in \(H^0(C,N^{-1})=0\), contradicting
\(\rho=\sigma\wedge\theta_C\ne0\). Thus \(K|_C\) is an actual
nontrivial two-torsion line bundle.

If \(a=1\), the section \(\xi\) trivializes
\(\Lambda^{-1}=F^*T\). Put \(P=T^{(-1)}\) on
\(\widetilde C\); relative Frobenius gives \(P^2=F^*T\).
In compatible rational frames the coefficient of \(\xi\) is
\(f=(q+y_0)/h_0\), up to a nonzero factor in \(E_0\).
It is not a square in \(E_1\), since \(E_1^2=E_0\) and
\(y_0\notin E_0\). If \(P\) were trivial, writing the rational
frame as \(r\) times a global frame would make this coefficient
\(c/r^2\), where \(c\in k^\times\). That is a square because
\(k\) is algebraically closed, a contradiction. Thus \(P\),
and therefore \(T\), has exact order two.

The two cases exhaust positive odd \(a\). The weaker alternatives
follow, and if \(T^a\) has exact order two, its order divides
\(2a\) but not \(a\); since \(a\) is odd this order is
\(2e\) for a divisor \(e\mid a\). This also verifies every
clause of the earlier weaker statement.
\end{proof}

\begin{lemma}[The normalized cover at the smallest boundary]
\label{c6boundary:smallest-cover}
Under Theorem~\ref{c6boundary:odd}, suppose \(a=1\), \(X\)
smooth and \(C\) ample. Let \(\pi:V\to X\) normalize the
\(M\)-torsor. Then \(V\) is normal Gorenstein, finite flat of
degree two, and smooth near \(D=\pi^*C\). With \(\mathfrak c\)
the conductor of the original torsor in its normalization,
\[
 \mathfrak c=\mathcal O_V(-D),\qquad
 \omega_V=\pi^*(\omega_X(-C)),\qquad
 0\to\mathcal O_X\to\pi_*\mathcal O_V\to M^{-1}(C)\to0,
\]
and
\[
 \chi(\mathcal O_V)=2\chi(\mathcal O_X)-d/2.
\]
The section \(\theta=\alpha/s_C^2\) of \(\Omega_X^1(-2C)\)
is nonzero at every point of \(C\) and has no divisorial zero.
Every global one-form on \(X\) is rationally collinear with
\(\alpha\), and every smooth rational curve \(R\subset X\)
satisfies \(R^2\leq-2C\cdot R\). In particular there is no
\((-1)\)-curve.
\end{lemma}

\begin{proof}
Use the notation of the proof with \(a=1\). At a zero of
\(s\) of order \(n>0\), \(\xi\) is nowhere zero and
\(R\) has order \(2n\). Thus \(q=J/b_x\) has exact pole
order \(n\) on \(C\), and \(J|_C\) is a unit at the point.
Since \(b_x=0\) there, \(J=b_xh_t-b_th_x\) implies that
both \(b_t\) and \(h_x\) are units. Consequently the original
intermediate equation \(y^2=b(x,t)\) is smooth there. Away from
these points \(b_x\) is a unit. The intermediate cover is
therefore already normal near its whole inverse curve and equals
\(V\) there. The equation also proves that \(db/u\), and hence
\(\theta\), is a nonzero ambient covector everywhere on \(C\).

The normalization is finite because \(X\) is excellent. A normal
surface is Cohen--Macaulay, so its finite map to the regular surface
\(X\) is flat. The rank-two algebra has constants as a direct
summand locally: the unit remains nonzero in every fiber. A basis
\(1,y\) and a monic quadratic relation show that this algebra is
Gorenstein. The same applies to the original torsor. Finite
duality identifies its conductor as an invertible ideal on \(V\).
Near \(D\), the two bases are related by \(w=h+ty\), and the
conductor is exactly \(t\mathcal O_V\). Any other component of
its divisor would have image a curve disjoint from the ample
\(C\), which is impossible. Thus its divisor is exactly \(D\).
The torsor trivializes \(\pi^*M\); finite duality now gives
\(\omega_V=\pi^*(\omega_X(-C))\).

The quotient \(Q=\pi_*\mathcal O_V/\mathcal O_X\) is invertible.
The original summand \(M^{-1}\) maps into it with zero divisor
\(C\): locally \(w=h+ty\), and in a rank-two order inclusion
the coefficient of \(y\) generates the conductor on the
normalization. Hence \(Q=M^{-1}(C)\). Since \(M\) is torsion,
Riemann--Roch and adjunction \(K_X\cdot C=2d\) give the asserted
Euler characteristic.

Any divisorial zero of \(\theta\) would meet \(C\), where there
is none. If a global form \(\gamma\) were not rationally
collinear with \(\alpha\), the wedge \(\theta\wedge\gamma\)
would be a nonzero section of \(\omega_X(-2C)\). This line has
degree zero on \(C\), and its restriction is the nontrivial
two-torsion line \(T\). Its section would therefore vanish on
\(C\), while its effective divisor has intersection zero with
the ample \(C\), a contradiction. Finally the nonzero map
\(\mathcal O_R(2C)\to\Omega_X^1|_R\) cannot map nontrivially
to \(\omega_R\), which has degree \(-2\). It factors through
the conormal line \(\mathcal O_R(-R)\), giving
\(2C\cdot R\leq-R^2\).
\end{proof}

\par\medskip\noindent\textbf{Sources.}\quad
Brion's Picard and isogeny results supply the classical divisibility
input. The normalized-cover lemma is proved above at its stated smoothness
and ampleness hypotheses.

\section{The smallest boundary in Albanese degree two}

\begin{theorem}[Canonical interval and the two numerical defects]
\label{c6albanese:endpoint}
Let \(X\) be a smooth integral projective surface over an
algebraically closed field of characteristic two, and let
\(C\subset X\) be a smooth integral ample divisor. Put \(d=C^2\).
Let \(M\ne\mathcal O_X\) be algebraically trivial of exact order
two and trivial on \(C\). Suppose its logarithmic form has exact
order two along \(C\), and suppose \(2g(C)-2=3d\).
Assume \(A=\operatorname{Alb}(X)\) is a surface and the Albanese
map \(\alpha:X\to A\) has generic degree two. Then
\[
 d=4\chi(\mathcal O_X),\qquad
 2d<K_X^2<3d,\qquad
 1\leq c_2(X)=3d-K_X^2\leq d-1.
\]
In the Stein factorization
\(X\xrightarrow{r}X_0\xrightarrow{a_0}A\), the normal surface
\(X_0\) is Gorenstein and \(a_0\) is finite flat of degree two.
Set
\[
 t=\operatorname{length}(R^1r_*\mathcal O_X),\qquad
 \mathcal L=(a_{0*}\mathcal O_{X_0}/\mathcal O_A)^{-1}.
\]
The reduced integral image \(D_A=\alpha(C)\) has normalization
\(C\). Write \(M=\alpha^*P\), and let \(D'\) be the image of
the lift of \(C\) to the degree-two \(\mu_2\)-isogeny of \(A\)
defined by \(P\). If \(\epsilon=p_a(D')-g(C)\geq0\), then
\[
 D_A\equiv2\mathcal L,\qquad
 2t=d+\epsilon,\qquad
 \mathcal L^2=\frac{3d}{2}+\epsilon.
\]
In particular \(\epsilon\) is even and
\[
 t\geq\max\left\{\frac d2,
          \left\lceil\frac{d^2}{4c_2(X)}\right\rceil\right\}.
\]
If \(C\) is very ample, then \(4\mid d\), \(d\geq16\), and
\[
 6\leq h^0(X,\mathcal O_X(C))\leq d/4+2.
\]
\end{theorem}

The differential input is Igusa's injectivity theorem in
the proof of Mehta and Srinivas
\cite[Lemma~1.3, p.~195]{C6MehtaSrinivas1987}. It concerns
injectivity on global invariant forms, and does not assert full
generic differential rank. The hyperplane-position input in the
last part is Kadets's geometric transitivity theorem
\cite[Proposition~2.8]{C6Kadets2021}.

\begin{proof}
Write \(\lambda\) for the logarithmic form of \(M\),
\(N=\mathcal O_C(C)\), and \(T=\omega_C\otimes N^{-3}\).
Algebraic triviality implies \([M]=0\) in the N\'eron--Severi
group. Theorem~\ref{c6boundary:odd} therefore applies with
\(a=1\), and \(T\) has exact order two.
Use the normalization \(\pi:V\to X\), its inverse Cartier
curve \(D\), and the section \(\theta\) from
Lemma~\ref{c6boundary:smallest-cover}. In particular
\begin{equation}\label{c6albanese:cover-identities}
 \omega_V=\pi^*(\omega_X(-C)),\qquad
 \chi(\mathcal O_V)=2\chi(\mathcal O_X)-d/2.
\end{equation}
Adjunction gives \(K_X\cdot C=2d\).

\par\smallskip\noindent\textbf{The differential and the birational abelian model.}
Picard--Albanese duality gives a unique actual order-two
\(P\in\operatorname{Pic}^0(A)(k)\) with \(M=\alpha^*P\).
Every global one-form on \(X\) is rationally collinear with
\(\lambda\). Thus the generic rank of \(d\alpha\) is at most
one. It is not zero, since the nonzero \(\lambda\) is the
pullback of the logarithmic form of \(P\). The degree-two
extension \(k(X)/k(A)\) is consequently purely inseparable.

We also need separability on the curve. For an invariant form
\(\eta\) on \(A\), write
\[
 \alpha^*\eta=h_\eta\theta,
 \qquad h_\eta\in H^0(X,\mathcal O_X(2C)).
\]
The coefficient has no pole in codimension one because
\(\theta\) has no divisorial zero; normality extends it across
the remaining points. Locally \(\theta=\lambda/t^2\) is closed.
If \(h_\eta\) vanishes along \(C\) to positive order \(r\),
the equation \(d(h_\eta\theta)=0\), and the nonzero tangential
restriction of \(\theta\) at the generic point of \(C\), force
\(r\) to be even. Indeed the leading term for odd \(r\) would
be a nonzero multiple of \(t^{r-1}dt\wedge\theta\).
It follows that \(r\geq2\), and
\(h_\eta/s_C^2\in H^0(X,\mathcal O_X)=k\).
If every invariant form restricted to zero on \(C\), all their
pullbacks would therefore be constant multiples of \(\lambda\).
This contradicts Igusa's injectivity on the two-dimensional
space \(H^0(A,\Omega_A^1)\). Some pullback restricts nontrivially
to \(C\), proving that \(C\) maps separably to the normalization
of its image.

Let \(\rho:A'\to A\) be the \(\mu_2\)-isogeny attached to
\(P\). One construction dualizes the quotient of \(A^\vee\)
by the constant order-two subgroup generated by \(P\);
in particular \(A'\) is an abelian surface. Its torsor pulled
back to \(X\) is the torsor normalized by \(V\).
Set \(F=k(A)\). Both \(k(X)\) and \(k(A')\) are degree-two
subfields of \(F^{1/2}\). They are distinct: equality would
make the pulled-back torsor generically split, contradicting
\(\lambda\ne0\). Since \([F^{1/2}:F]=4\), their compositum
is \(F^{1/2}\), and hence
\[
 k(V)=F^{1/2}=k(A^{(-1)}).
\]
The rational lift of \(\alpha\pi\) through the relative
Frobenius \(F_{A^{(-1)}/k}:A^{(-1)}\to A\) extends over
normal \(V\). On an affine open of \(A\), the required square
roots are in \(k(V)\) and integral over every corresponding
normal local ring of \(V\), so are regular. They glue uniquely.
This gives a proper birational morphism
\begin{equation}\label{c6albanese:birational-model}
 \beta:V\longrightarrow A^{(-1)},\qquad
 F_{A^{(-1)}/k}\beta=\alpha\pi.
\end{equation}

\par\smallskip\noindent\textbf{Euler characteristic and the initial canonical interval.}
Resolve \(V\) by a smooth projective \(S\). The composite
\(S\to A^{(-1)}\) is a sequence of point blowups, and its
higher direct images of \(\mathcal O_S\) vanish
\cite[Tags~0C5Q and~0AGS]{Stacks}.
The low-degree Leray sequence gives \(R^1\beta_*\mathcal O_V=0\),
and normality gives \(\beta_*\mathcal O_V=\mathcal O_{A^{(-1)}}\).
Fibers have dimension at most one, so there are no higher direct
images. Thus \(\chi(\mathcal O_V)=0\). Equation
\eqref{c6albanese:cover-identities} yields
\(d=4\chi(\mathcal O_X)\).

Pull back a nowhere-zero two-form on \(A^{(-1)}\) to the
regular locus of \(V\). It extends through codimension two
because \(\omega_V\) is invertible. Its effective zero divisor
\(E_V\) has precisely the \(\beta\)-exceptional support:
outside it the map is an isomorphism, whereas at the generic
point of a contracted curve the two parameter differentials
map into a single conormal line. Moreover
\(E_V\cdot D=K_V\cdot D=2d>0\).
Its Cartier pullback to \(S\) is therefore a nonzero effective
exceptional divisor, whose square is negative. Consequently
\[
 0>K_V^2=2(K_X-C)^2=2K_X^2-6d.
\]
The finite-flat norm of this canonical section gives
\begin{equation}\label{c6albanese:norm-section}
 2K_X\sim2C+E_X,\qquad E_X\geq0.
\end{equation}
Here \(E_X\) has full \(\alpha\)-exceptional support, by
\eqref{c6albanese:birational-model} and finiteness of both
\(\pi\) and Frobenius.

The canonical divisor is big. If \(K_X\cdot R<0\) for an
integral curve, \eqref{c6albanese:norm-section} implies that
\(R\) is a component of \(E_X\) with \(R^2<0\).
Adjunction and \(p_a(R)\geq0\) then force
\(R^2=K_X\cdot R=-1\) and \(p_a(R)=0\).
This is a smooth rational \((-1)\)-curve, excluded by
Lemma~\ref{c6boundary:smallest-cover}. Thus \(K_X\) is nef,
and intersection with \eqref{c6albanese:norm-section} gives
\(K_X^2\geq2d\). Noether's formula gives
\[
 c:=c_2(X)=3d-K_X^2>0.
\]

\par\smallskip\noindent\textbf{The finite Stein cover and its exceptional lattice.}
Stein factorization makes \(X_0\) the normalization of \(A\)
in \(k(X)\). It is a normal surface, hence Cohen--Macaulay.
The finite map to the regular surface \(A\) is flat. In its
rank-two algebra \(\mathcal B=a_{0*}\mathcal O_{X_0}\), the
unit is part of a basis over each local ring: its residue in
the fiber cannot vanish. Thus
\(\mathcal B/\mathcal O_A=\mathcal L^{-1}\) is invertible.
For a basis \(1,z\) with \(z^2=az+b\), the functional taking
the coefficient of \(z\) gives the product pairing
\[
 \begin{pmatrix}0&1\\1&a\end{pmatrix},\qquad\det=-1.
\]
It is perfect. Under a basis change
\(z_i=c_{ij}z_j+b_{ij}\), the functional changes by
\(c_{ij}^{-1}\), so finite duality gives
\begin{equation}\label{c6albanese:stein-identities}
 \omega_{X_0}=a_0^*\mathcal L,\qquad
 \chi(\mathcal O_{X_0})=\mathcal L^2/2,
 \qquad K_{X_0}^2=2\mathcal L^2=4\chi(\mathcal O_{X_0}).
\end{equation}
The Euler identity is Riemann--Roch on the abelian surface
applied to the exact sequence with quotient \(\mathcal L^{-1}\).
No splitting of the double-cover algebra is assumed.

The intersection form on real exceptional divisors of \(r\)
is negative definite. To see the absence of a numerical kernel,
pull back an ample divisor from \(A\). It has positive square
and is orthogonal to the exceptional space. A nonzero effective
exceptional divisor is not numerically trivial, since it has
positive intersection with an ample divisor on \(X\); Hodge
index therefore gives it negative square. If a signed exceptional
divisor \(U_+-U_-\) with disjoint effective supports were
numerically zero, then a nonzero \(U_+\) would have
\(U_+^2=U_+\cdot U_-\geq0\), a contradiction. The case with
only a negative part is equally impossible. Hodge index now
gives negative definiteness on the whole exceptional space.

\par\smallskip\noindent\textbf{Strictness at the lower end.}
Suppose \(K_X^2=2d\). Then \(K_X\cdot E_X=0\), and nefness
with full exceptional support gives \(K_X\cdot E=0\) for every
exceptional component. Adjunction makes each a smooth rational
\((-2)\)-curve. For every effective exceptional cycle \(G\),
negative definiteness supplies a component \(E\) with
\(G\cdot E<0\). In the exact sequence
\[
 0\to\mathcal O_E(-(G-E))\to\mathcal O_G
       \to\mathcal O_{G-E}\to0,
\]
the left line has degree \(-G\cdot E-2\geq-1\).
Induction on the sum of coefficients therefore proves
\(H^1(G,\mathcal O_G)=0\).
Near each exceptional fiber, the powers of its reduced-divisor
ideal and of the extended maximal ideal are cofinal. Every
sufficiently distant transition in the formal-functions system
factors through the cohomology of such a cycle and is zero.
The theorem on formal functions gives
\(R^1r_*\mathcal O_X=0\) \cite[Tag~02OC]{Stacks}.

The discrepancy \(K_X-r^*K_{X_0}\) is exceptional and
orthogonal to every exceptional component, so is zero.
Leray and \eqref{c6albanese:stein-identities} would now give
\(K_X^2=4\chi(\mathcal O_X)=d\), contradicting \(K_X^2=2d\).
Thus \(2d<K_X^2<3d\), and the integral Chern number satisfies
\(1\leq c\leq d-1\).

For the actual discrepancy \(D_1=K_X-r^*K_{X_0}\), one has
\(D_1\cdot E=K_X\cdot E\geq0\) on every exceptional component.
If its positive part were nonzero, its intersection with
\(D_1\) would be negative by negative definiteness and
disjointness of positive and negative supports. Hence
\(D_1\leq0\). Equality would again make all exceptional
components \((-2)\)-curves and give \(K_X^2=d\).
Write \(D_1=-Z\) with \(Z>0\) exceptional. Leray yields
\begin{equation}\label{c6albanese:defect-identities}
 \mathcal L^2=d/2+2t,\qquad
 K_X^2=d+4t+Z^2.
\end{equation}

\par\smallskip\noindent\textbf{The two image curves.}
In the integral closure of a normal affine ring on \(A\),
every element has its square in that ring. Thus the finite
Stein map is radicial of height one, including on residue
fields. The restriction \(C\to D_A\) is also separable by
the differential argument above. Since \(r\) is an isomorphism
at the generic point of the noncontracted curve \(C\), its
residue extension is both separable and purely inseparable,
hence trivial. Properness proves that \(C\) normalizes \(D_A\).

The triviality of \(M|_C\) supplies a lift \(C\to A'\):
adjust the chosen square trivialization by a square root of
its constant value on the proper connected curve. The reduced
image \(D'\) is birational to \(D_A\), and \(C\) normalizes
it as well. Along \(D_A\), the finite-flat radicial map
\(\rho\) has residue degree one and ramification index two,
so \(\rho^*D_A=2D'\). Adjunction on the abelian surfaces gives
\begin{equation}\label{c6albanese:image-square}
 D_A^2=2(D')^2
      =4(g(C)-1+\epsilon)=6d+4\epsilon.
\end{equation}
The normalization defect \(\epsilon\) is nonnegative.

For every divisor \(H\) on \(A\), the discrepancy formula and
projection give \(K_X\cdot\alpha^*H=2\mathcal L\cdot H\).
Intersecting \eqref{c6albanese:norm-section} with \(\alpha^*H\)
therefore gives \(4\mathcal L\cdot H=2D_A\cdot H\).
Thus \(D_A\equiv2\mathcal L\). Combining
\eqref{c6albanese:defect-identities} and
\eqref{c6albanese:image-square} yields
\[
 6d+4\epsilon=4\mathcal L^2=2d+8t,
 \qquad 2t=d+\epsilon,
 \qquad\mathcal L^2=3d/2+\epsilon.
\]
Since \(4\mid d\), the integer \(\epsilon\) is even and
\(t\geq d/2\).

Put \(U=E_X/2\), \(W=Z+E_X/2\) in the real exceptional
space. Their numerical classes are \(K_X-C\) and
\(\alpha^*\mathcal L-C\), respectively. The identities already
proved give
\[
 U^2=-c,\qquad W^2=-4t,\qquad U\cdot W=-d.
\]
Cauchy--Schwarz for minus the intersection form gives
\(d^2\leq4ct\), proving the second bound on \(t\).

\par\smallskip\noindent\textbf{The very ample degree bound.}
Assume now \(C\) very ample. The line \(N\) is very ample,
\(\deg N=d\), and \(\omega_C=N^3\otimes T\) with nontrivial
two-torsion \(T\). Serre duality and Riemann--Roch give
\[
 h^1(C,N^3)=h^0(C,T)=0,
 \qquad h^0(C,N^3)=3d/2.
\]
Let \(n=h^0(C,N)-1\), and use the complete embedding
\(C\subset\mathbb P^n\). It is nonstrange: if every tangent
line passed through a fixed point, a vector representing that
point would give a generically nonzero section of
\(T_{\mathbb P^n}|_C(-1)\) with zero image in the normal
bundle. It would lift to \(T_C\otimes N^{-1}\), of degree
\(2-2g(C)-d<0\), which is impossible.

Kadets's Proposition~2.8 makes the sectional monodromy
\(n\)-transitive. A generic reduced hyperplane section
\(\Gamma\subset\mathbb P^{n-1}\) spans its hyperplane:
a second linear form vanishing on all its \(d\) points would
have the same divisor on \(C\), hence be a scalar multiple
of the defining form, by nondegeneracy. Therefore some \(n\)
of its points are independent; transitivity implies this for
every \(n\)-tuple. For \(j\geq1\), any selected
\(\min\{d,j(n-1)+1\}\) points impose independent conditions
on degree-\(j\) forms. To separate one point, partition the
others into \(j\) groups of at most \(n-1\), choose a
hyperplane through each group avoiding that point, and multiply
their equations. Thus
\[
 h_\Gamma(j)\geq\min\{d,j(n-1)+1\}.
\]
Multiplication by the hyperplane equation is injective in the
homogeneous coordinate ring of \(C\); its quotient surjects
onto that of \(\Gamma\). Summing the degree-zero through
degree-three differences, without assuming projective normality,
gives
\[
 \frac{3d}{2}\geq
 1+n+\min\{d,2n-1\}+\min\{d,3n-2\}.
\]
If \(d<3n-2\), the right side is strictly greater than
\(3d/2\), whether or not \(d\leq2n-1\). Hence
\(d\geq3n-2\) and \(3d/2\geq6n-2\).
Since \(d\) is even, \(d\geq4n\).

The case \(n=1\) would make \(C\) rational. If \(n=2\),
plane adjunction and \(2g(C)-2=3d\) give \(d=6\) and
\(\omega_C=N^3\), contradicting nontriviality of \(T\).
Thus \(n\geq3\), and the restriction sequence gives
\[
 h^0(X,\mathcal O_X(C))\leq1+h^0(C,N)\leq d/4+2.
\]

Finally set \(q=h^0(X,\mathcal O_X(C))-1\). The complete
system embeds \(X\) in \(\mathbb P^q\). If \(q=2\),
then \(X=\mathbb P^2\), contradicting \(K_X\cdot C=2d\).
If \(q=3\), hypersurface adjunction gives
\(K_X=(d-4)C\), whence \(d=6\), incompatible with \(4\mid d\).
For \(q=4\), the Euler and normal sequences give
\[
 \deg c_2(N_{X/\mathbb P^4})
 =10d+5K_X\cdot C+K_X^2-c_2(X)
 =17d+2K_X^2.
\]
The self-intersection formula also gives this number as \(d^2\)
\cite[Tag~0FV9 and Section~42.59]{Stacks}.
The strict canonical interval would imply \(21<d<23\), again
incompatible with \(4\mid d\). Therefore \(q\geq5\), giving
\(h^0(X,\mathcal O_X(C))\geq6\), and the upper bound then
forces \(d\geq16\).
\end{proof}

\par\medskip\noindent\textbf{Sources.}\quad
The image-curve and exceptional-intersection calculations combine
Picard--Albanese duality, Igusa's injectivity theorem as proved by
Mehta and Srinivas, finite duality, surface intersection theory and
Kadets's geometric transitivity theorem.

\section{Integral content and the universal cubic comparison}
\subsection{Integral content before specialization}
\label{c6c5:integral-content}

Fix \(d\geq2\), and let \(F_n\) be the universal degree-\(d\) form
in \(n\geq1\) variables over its integral coefficient ring.  Put
\[
 \delta_n(f)=\operatorname{Res}(\partial_1f,\ldots,\partial_nf),
 \qquad
 a_n=\frac{(d-1)^n-(-1)^n}{d},
 \qquad
 s_n=\frac{n(d-1)^{n-1}-a_n}{d}.
\]
The separately assigned initial values are
\(a_0=s_0=0\), \(a_1=1\), and \(s_1=0\).
For \(n\geq2\), elementary algebra gives
\[
\begin{split}
 a_n&=(d-2)a_{n-1}+(d-1)a_{n-2},\\
 s_n&=(d-1)^{n-2}+(d-2)s_{n-1}+(d-1)s_{n-2},\\
 a_n+a_{n-1}&=(d-1)^{n-1}.
\end{split}
\]
In particular all exponents used below are nonnegative integers.

We use the normalized resultant identities in Demazure's
Sections~4--5: multihomogeneity, multiplication of an entry,
coordinate elimination, and invariance under adding multiples of
the other entries \cite{C5B32Demazure2012}.
For \(n\geq2\), set
\[
 \Delta_n(f)=\operatorname{Res}(\partial_1f,\ldots,
                    \partial_{n-1}f,f),
 \qquad \bar f=f|_{X_n=0}.
\]
Euler's identity, followed by multiplication and elimination in the
last entry, gives an identity in the universal integral coefficient ring:
\[
 d^{(d-1)^{n-1}}\Delta_n(f)
 =\operatorname{Res}(\partial_1f,\ldots,
                    \partial_{n-1}f,X_n\partial_nf)
 =\delta_{n-1}(\bar f)\delta_n(f).
 \tag{1}
\]
The degree-\(d\) last entry has resultant degree
\((d-1)^{n-1}\); the coordinate is last in the ordered list, so
the displayed elimination introduces no permutation sign.
Equation~(1) is only used for \(n\geq2\).

The useful chain specialization is
\[
 h_n=X_1^d+X_1X_2^{d-1}+\cdots+X_{n-1}X_n^{d-1},
 \qquad r_n=\delta_n(h_n).
\]
Its first two values are
\[
 r_1=d,\qquad r_2=(1-d)^{d-1}d^{d-2}.
\]
For the second value, factor
\((d-1)X_1X_2^{d-2}\) in the second derivative entry;
the coordinate eliminations give respectively
\((-1)^{d-1}\) and \(d^{d-2}\), in addition to
the scalar factor \((d-1)^{d-1}\).
For \(n\geq3\), the same operation on
\(\partial_nh_n=(d-1)X_{n-1}X_n^{d-2}\) gives
\[
 r_n=(1-d)^{(d-1)^{n-1}}
                  r_{n-1}^{d-2}r_{n-2}^{d-1}.
 \tag{2}
\]
Here eliminating \(X_n\) gives \(r_{n-1}\), with multiplicity
\(d-2\).  Eliminating \(X_{n-1}\) and moving the coordinate
to its place contributes sign \((-1)^{d-1}\).
For \(d>2\), the remaining last polynomial is
\(X_n^{d-1}\), and the elimination gives
\(r_{n-2}^{d-1}\).  At \(d=2\) it is instead
\(X_{n-2}+X_n\).  The first \(n-2\) remaining linear forms
are independent of \(X_n\); their matrix with the last row is
\[
 \begin{pmatrix} A_{n-2}&0\\ e^{\mathsf T}&1\end{pmatrix},
\]
with determinant \(r_{n-2}\).  Thus (2) also holds at degree two.
This is the degree-two correction to the intermediate substitution in Demazure's Lemma~10.
The recurrences for \(a_n,s_n\) now prove
\[
 \delta_n(h_n)=(1-d)^{(d-1)s_n}d^{a_n}.
 \tag{3}
\]
The Fermat specialization independently gives
\[
 \delta_n(X_1^d+\cdots+X_n^d)
       =d^{n(d-1)^{n-1}}.
 \tag{4}
\]

Let \(c_n\) be the positive content of the nonzero universal
polynomial \(\delta_n(F_n)\), and let \(C_n\) be the
positive content of the mixed resultant \(\Delta_n(F_n)\).
Restriction to \(X_n=0\) leaves a universal form in
\(n-1\) variables; adjoining the other coefficient variables
does not change its content.  Gauss's lemma applied to (1) yields
\[
 c_nc_{n-1}=d^{(d-1)^{n-1}}C_n.
 \tag{5}
\]
For each prime \(p\mid d\), equation~(3) implies
\[
 v_p(c_{n-1})\leq a_{n-1}v_p(d),
\]
because \(p\nmid d-1\).  Therefore (5) implies
\[
 v_p(c_n)\geq
 \bigl((d-1)^{n-1}-a_{n-1}\bigr)v_p(d)
 =a_nv_p(d).
\]
For \(n=1\), the universal derivative resultant is \(dA\).
Consequently \(d^{a_n}\) divides every coefficient of
\(\delta_n(F_n)\).  This establishes integral divisibility
before a quotient is formed or a coefficient ring is specialized.

The two values of that integral quotient supplied by (3)--(4) are
\[
 (1-d)^{(d-1)s_n},\qquad d^{ds_n}.
\]
They are coprime integers, including when their exponents vanish.
The content of the quotient divides both, so is one.  Thus
\[
 \operatorname{cont}\bigl(\delta_n(F_n)\bigr)=d^{a_n}.
\]
The chain value need not itself be a unit; both specializations
are required in the general primitivity argument.

For completeness, covariance over singular matrices follows from
the same universal-integral viewpoint.  For an invertible universal
matrix \(g\), the chain rule gives the determinant exponents
\((d-1)^{N-1}\) for a linear combination of the derivative entries
and \((d-1)^N\) for substitution of variables.  Their sum is
\(d(d-1)^{N-1}\).  The identity in the localization at
\(\det g\) descends to the integral polynomial ring because
that localization is injective.  Cancel \(d^{a_N}\) in this
torsion-free universal ring and then specialize.  Hence the divided
identity holds for every matrix over every coefficient ring;
there is no cancellation by \(d\) in a specialized ring.
Demazure's Proposition~12 supplies the arbitrary-characteristic common-zero criterion.

\subsection{Why the two cubic discriminants differ by a sign only}
\label{c6c5:weierstrass-unit}

Let
\[
 A=\mathbb Z[a_\alpha:|\alpha|=3],\qquad
 P=\operatorname{Proj}A,\qquad
 G=\operatorname{Disc}_{3,3}(F),\qquad U=D_+(G).
\]
Every coefficient variable has degree one.  The integral
Artin--Rodriguez-Villegas--Tate model and Saito's comparison supply
two generating sections \(\Delta\) and \(G\) of
\(\mathcal O_P(12)|_U\)
\cite[formula (1.6), Theorem 1]{C6ArtinRodriguezVillegasTate2005}
\cite[Section 5.3]{C5B32Saito2012}.
Their quotient is therefore a unit in \(\Gamma(U,\mathcal O_U)\).
The following argument determines all such units without assuming
that the discriminant polynomial is squarefree.

Consider in \(\operatorname{Spec}A\times\mathbb P^2_{\mathbb Z}\)
the incidence scheme defined by the cubic and all its first
partial derivatives at the projective point.
On the chart \(X_1=1\), the cubic and its derivatives with
respect to \(X_2,X_3\) solve for the coefficients of
\(X_1^3,X_1^2X_2,X_1^2X_3\) with unit pivots.
Euler's relation makes the remaining derivative redundant:
\(\partial_1F=3F-X_2\partial_2F-X_3\partial_3F\).
No inversion of three occurs.  The other charts give the same
rank-seven kernel bundle over \(\mathbb P^2_{\mathbb Z}\).
Thus the incidence scheme is integral.  Its projection to
\(\operatorname{Spec}A\) is proper, and Demazure's
common-zero criterion identifies its image with \(V(G)\).
It follows that \(V(G)\) is irreducible.

Since \(A\) is a unique factorization domain and \(G\) is
primitive, nonzero, and of positive degree, this gives
\[
 G=\pm q^m
\]
for a primitive homogeneous irreducible polynomial \(q\) of
positive degree and an integer \(m\geq1\).  Every unit of
\(A[1/G]=A[1/q]\) is \(\pm q^r\), \(r\in\mathbb Z\).
Moreover,
\[
 \Gamma(U,\mathcal O_U)=(A[1/G])_0.
\]
A unit of this degree-zero ring and its inverse are units of
\(A[1/q]\).  Homogeneity and \(\deg q>0\) force \(r=0\).
Consequently
\[
 \Gamma(U,\mathcal O_U)^\times=\{1,-1\},\qquad
 \Delta/G\in\{1,-1\}.
\]
In particular there is no additional factor supported on an
arithmetic fiber.

At \(F=X^3+Y^3+Z^3\), the stated integral model has
\[
 (a_1,a_2,a_3,a_4,a_6)=(0,0,9,0,-27).
\]
It gives \(b_2=b_4=b_8=0\), \(b_6=-27\), and
\(\Delta=-27b_6^2=-3^9\), whereas \(G=3^9\).
Thus \(G=-\Delta\).  Injectivity of localization in the
universal integral domain extends the identity before
specialization, so it remains valid over every ring.
The Jacobian-model and Picard-scheme foundations are the cited inputs to this comparison.

\subsection{The equation map at degree zero and rank zero}
\label{c6c5:equation-boundaries}

The equation-map assertion of Lemma~\ref{c6disc:equation}
extends to every finite locally free rank \(N\geq0\) and
integer \(d\geq0\).  Indeed the tautological quotient always
gives
\[
 \pi^*M\otimes\mathcal O_{\mathbb P(E)}(-d)
       \longrightarrow\mathcal O_{\mathbb P(E)}.
\]
For positive rank and positive degree the existing proof
applies.  If \(d=0\), then
\(\operatorname{Sym}^0E=\mathcal O_S\); a locally split
inclusion of the invertible \(M\) into \(\mathcal O_S\)
is an isomorphism at every stalk.  The equation is therefore
a unit on \(\mathbb P(E)\), and its zero locus is the empty
effective Cartier divisor.  If \(N=0\), then
\(\mathbb P(E)=\varnothing\), and the equation and ideal
assertions hold on the empty scheme.  A positive-degree
subbundle into \(\operatorname{Sym}^d(0)=0\) cannot exist
over a nonempty base, which causes no extra case in the
conditional ideal assertion.  This extension concerns the
equation construction alone.  The divided discriminant
continues to have its stated domain \(N\geq1,d\geq2\).

\space
\section{Analytic spaces and modules}
\noindent\textbf{Methods.} Local holomorphic charts, induced sheaves of functions, and pullback of modules along a morphism of locally ringed spaces.

\begin{definition}[Analytic subsets with their sheaf of functions]
\label{c2agbasic04:analytic-subset}
Fix \(n\geq0\) and give \(\mathbf C^n\) its usual
topology. A subset \(U\subseteq\mathbf C^n\) is \emph{analytic
in Serre's sense} if, near each point \(x\in U\), it is the common
zero set of finitely many holomorphic functions: there are an open
neighborhood \(W\) of \(x\) and holomorphic functions
\(f_1,\ldots,f_k\) on \(W\) such that
\[
 U\cap W=\{z\in W:f_1(z)=\cdots=f_k(z)=0\}.
\]
Write \(i:U\hookrightarrow\mathbf C^n\) for the inclusion and
\(\mathcal C_U\) for the sheaf of complex-valued functions on
\(U\), or equivalently its sheaf of germs. The holomorphic
structure sheaf of \(U\) is the image sheaf
\[
 \mathcal O_U=\operatorname{Im}
 \bigl(i^{-1}\mathcal O_{\mathbf C^n}\longrightarrow\mathcal C_U\bigr).
\]
If \(\mathcal I_{U,x}\subseteq\mathcal O_{\mathbf C^n,x}\)
is the ideal of holomorphic germs that vanish on \(U\) near
\(x\), then restriction induces a canonical isomorphism
\[
 \mathcal O_{U,x}\simeq
 \mathcal O_{\mathbf C^n,x}/\mathcal I_{U,x}.
\]
\end{definition}

This is Serre, GAGA, \S1, no.~1, the first three
paragraphs on p.~3 \cite{C2AGBasic02GAGA}. The defining functions
are local near points of \(U\); global closedness in
\(\mathbf C^n\) is not part of the definition. The ideal in the
stalk formula is the ideal of all germs vanishing on the set,
not an arbitrarily chosen ideal with that zero set.

\begin{definition}[Holomorphic maps between analytic subsets]
\label{c2agbasic04:holomorphic-chart-map}
Let \(U\subseteq\mathbf C^r\) and
\(V\subseteq\mathbf C^s\) be analytic subsets with the
structures of Definition~\ref{c2agbasic04:analytic-subset}.
A map \(\varphi:U\to V\) is \emph{holomorphic} if it is
continuous and, for every \(x\in U\), composition with
\(\varphi\) sends each germ in
\(\mathcal O_{V,\varphi(x)}\) to a germ in \(\mathcal O_{U,x}\).
Equivalently, each of the \(s\) coordinate functions of
\(\varphi\) is locally a section of \(\mathcal O_U\).
A bijection \(\varphi\) is an \emph{analytic isomorphism}
when both \(\varphi\) and \(\varphi^{-1}\) are holomorphic.
\end{definition}

See Serre, GAGA, \S1, no.~1, pp.~3--4
\cite{C2AGBasic02GAGA}, including the coordinate criterion and
the definition of analytic isomorphism. The requirement on the
inverse is retained; bijectivity alone is not the definition.

\begin{proposition}[Basic properties of analytic subsets]
\label{c2agbasic04:analytic-subset-properties}
Let \(U\subseteq\mathbf C^n\) and
\(U'\subseteq\mathbf C^{n'}\) be analytic subsets in Serre's
sense.
\begin{enumerate}
\item With the induced usual topology, \(U\) is locally closed
in \(\mathbf C^n\) and is locally compact.
\item For every \(x\in U\), the stalk \(\mathcal O_{U,x}\)
is a reduced local \(\mathbf C\)-algebra. Its maximal ideal
consists of the germs vanishing at \(x\), and its residue map
\(\mathcal O_{U,x}\to\mathbf C\) is evaluation at \(x\).
\item The subset \(U\times U'\subseteq\mathbf C^{n+n'}\)
is analytic. Its induced topology is the product topology and
its holomorphic structure sheaf is the one obtained from these
product analytic charts.
\item If \(\varphi:U\to V\) and \(\varphi':U'\to V'\)
are holomorphic maps of analytic subsets, then
\(\varphi\times\varphi':U\times U'\to V\times V'\) is
holomorphic.
\end{enumerate}
\end{proposition}

The topology and product assertions are in Serre,
GAGA, \S1, no.~1, pp.~3--4; the description of the local ring,
its residue field, and reducedness is in no.~4, pp.~6--7
\cite{C2AGBasic02GAGA}. For the product-of-maps assertion,
no.~1 explicitly transports the product properties of FAC,
II, \S1, no.~33, to holomorphic maps. Only the forward
product-of-maps assertion is used here.

\begin{definition}[Serre complex analytic spaces]
\label{c2agbasic04:serre-analytic-space}
A \emph{Serre complex analytic space} is a Hausdorff
topological space \(X\) equipped with a subsheaf of
\(\mathbf C\)-algebras \(\mathcal O_X\subseteq\mathcal C_X\),
where \(\mathcal C_X\) is the sheaf of complex-valued functions,
such that \(X\) has an open cover \(\{V_i\}\) with the following
property: each ringed space
\((V_i,\mathcal O_X|_{V_i})\) is analytically isomorphic to an
analytic subset of some \(\mathbf C^{n_i}\) with the sheaf of
Definition~\ref{c2agbasic04:analytic-subset}.
A map between such spaces is \emph{holomorphic} when it is
continuous and composition carries every germ of a holomorphic
function on the target to a holomorphic germ on the source.
An isomorphism is a holomorphic map having a holomorphic inverse.
\end{definition}

These are precisely the chart axiom and separation
axiom of Serre, GAGA, \S1, no.~2, Definition~1, together with
the following definition of morphisms, pp.~4--5
\cite{C2AGBasic02GAGA}. There is no requirement of a finite
atlas, a countable atlas, a common chart dimension, or normality.

\begin{remark}[Reduced and nonreduced analytic conventions]
\label{c2agbasic04:reduced-analytic-convention}
Every stalk \(\mathcal O_{X,x}\) of a Serre
complex analytic space is reduced. In the broader category of
complex analytic locally ringed spaces, nonreduced closed
analytic subspaces are also allowed. For example, the analytic
subspace of \(\mathbf C\) defined by the coherent ideal
\((z^2)\) has one underlying point and local algebra
\(\mathbf C\{z\}/(z^2)\); it is a nonreduced thickening of the
complex point.
\end{remark}

Reducedness is explicit in Serre, GAGA, \S1, no.~4,
pp.~6--7, and is built into the functions-sheaf definition in
nos.~1--2 \cite{C2AGBasic02GAGA}. The general closed-subspace
construction using an arbitrary coherent ideal is described
in SGA~1, Expos\'e~XII, proof of 1.1(a), pp.~312--313
\cite{C2AGBasic02SGA1XII}. Applying it to \((z^2)\) gives
the displayed one-point example; the class of \(z\) is nonzero
and has square zero.

\begin{definition}[Induced analytic subspaces]
\label{c2agbasic04:analytic-subspace}
Let \(X\) be a Serre complex analytic space.
A subset \(Y\subseteq X\) is an \emph{analytic subspace}
when, for every analytic chart \(\varphi:V\to U\) of \(X\),
the subset \(\varphi(Y\cap V)\) is analytic in \(U\).
It is equipped with the analytic-space structure induced from
these charts. If \(Y\) is also closed in \(X\), it is called
a \emph{closed analytic subspace}.
\end{definition}

See Serre, GAGA, \S1, no.~2, the paragraph on analytic
subsets and their induced structures, p.~5
\cite{C2AGBasic02GAGA}. The chart condition quantifies over
every analytic chart. The induced structure here is the reduced
structure defined by holomorphic functions on the subset.

\begin{proposition}[Induced subspaces, products and composition]
\label{c2agbasic04:analytic-spaces-products}
Let \(X\) and \(X'\) be Serre complex analytic
spaces.
\begin{enumerate}
\item Every analytic subspace \(Y\subseteq X\) is locally
closed in \(X\). Its induced analytic structure does not
depend on the charts used to construct it.
\item There is exactly one Serre analytic-space structure on
\(X\times X'\) for which every product
\(\varphi\times\varphi':V\times V'\to U\times U'\) of
analytic charts is an analytic chart. Its underlying topology
is the product topology.
\item Identity maps and composites of holomorphic maps are
holomorphic. Thus Serre complex analytic spaces with these
maps form a category.
\end{enumerate}
\end{proposition}

This is the subspace, product and morphism discussion
in Serre, GAGA, \S1, no.~2, pp.~4--5
\cite{C2AGBasic02GAGA}, with the chart product facts of no.~1.
The induced structure is the sheaf of locally restricted
holomorphic functions, which explains its independence from
a chosen chart description.

\begin{definition}[The vanishing ideal of a closed analytic subspace]
\label{c2agbasic04:analytic-vanishing-ideal}
Let \(i:Y\hookrightarrow X\) be a closed
analytic subspace of a Serre complex analytic space. Its
\emph{vanishing ideal sheaf} \(\mathcal J_Y\subseteq\mathcal O_X\)
consists locally of holomorphic functions whose restriction to
\(Y\) is zero. In particular, for every \(x\in X\),
\[
 (\mathcal J_Y)_x=
 \{f\in\mathcal O_{X,x}:f|_Y=0\text{ in a neighbourhood of }x\}.
\]
Restriction of functions induces a canonical isomorphism of
sheaves of rings on \(X\),
\[
 \mathcal O_X/\mathcal J_Y\simeq i_*\mathcal O_Y.
\]
\end{definition}

See Serre, GAGA, \S1, no.~3, the paragraph preceding
Proposition~1, pp.~5--6 \cite{C2AGBasic02GAGA}. The quotient
sheaf is zero off \(Y\) and restricts to \(\mathcal O_Y\) on
\(Y\); the direct image notation specifies the ambient space
of the isomorphism.

\subsection{Analytic modules}

\begin{definition}[Analytic modules and coherence]
\label{c2agbasic02:analytic-module}
Let \(X\) be a Serre complex analytic space, with its sheaf
\(\mathcal O_X\) of analytic functions. An \emph{analytic module} on
\(X\) is a sheaf of \(\mathcal O_X\)-modules. Such a sheaf
\(\mathcal F\) is \emph{coherent} when it satisfies both of the
following conditions:
\begin{enumerate}
\item \(\mathcal F\) is locally generated by finitely many sections
as an \(\mathcal O_X\)-module.
\item For every open subset \(U\subseteq X\) and every finite
family \(s_1,\ldots,s_n\in\mathcal F(U)\), the kernel of
\[
 \mathcal O_U^{\oplus n}\longrightarrow\mathcal F|_U,
 \qquad (a_1,\ldots,a_n)\longmapsto\sum_i a_i s_i,
\]
is locally finitely generated over \(\mathcal O_U\).
\end{enumerate}
Being an analytic module by itself imposes no coherence or finite
generation condition.
\end{definition}

The analytic-module terminology is Serre's, GAGA, \S1,
no.~3, pp.~5--6 \cite{C2AGBasic02GAGA}. The displayed coherence
conditions are the complete ringed-space definition in Stacks,
Definition~17.12.1, Tag~01BV \cite{C2AGBasic02Stacks01BV}.

\subsection{Coherent modules over quotient ring sheaves}

\emph{Conventions.}
All rings have identity and all module actions are unital.
For the associative formulation, modules are left modules, ideals are
two-sided, and finite type and coherence are taken on the left.
Finite type means generation by finitely many sections on a neighborhood
of each point. A module sheaf \(\mathcal M\) is coherent if it is locally
of finite type and, for every open \(U\), every finite \(n\), and every
map \(\mathcal A_U^n\to\mathcal M_U\), its kernel is locally of finite type.
Quotients are sheaf quotients.

\begin{proposition}[Coherence across a quotient sheaf of rings]
\label{known-ag-fac-coherent-quotient}
Let \((X,\mathcal O)\) be a ringed space with \(\mathcal O\) coherent as
a sheaf of \(\mathcal O\)-modules. Let \(\mathcal I\) be a coherent ideal
sheaf and \(\mathcal B=\mathcal O/\mathcal I\). A sheaf \(\mathcal F\) of
\(\mathcal B\)-modules is coherent over \(\mathcal B\) if and only if it
is coherent over \(\mathcal O\). In particular, \(\mathcal B\) is a
coherent sheaf of rings. Equivalently, the ideal may be assumed merely
locally of finite type over the coherent ring sheaf.
\end{proposition}

\emph{Known cases and source scope.}
For a commutative ring sheaf, the equivalence and quotient-ring coherence
are \cite[Chapter I, \S2, no.~16, Theorem~3, p.~211]{C2AGBasic02FAC},
under the convention at the opening of \S2 on p.~207.
The equivalent ideal hypothesis is
\cite[Chapter I, \S2, no.~15, Proposition~8, p.~211]{C2AGBasic02FAC}
at rank one.
For one associative unital ring \(A\), a two-sided ideal \(J\) finitely
generated on the left, and a left \(A/J\)-module, the coherence
equivalence without coherent base is
\cite[Corollary~1.1, p.~124]{c2agCoherentHarris1967}.
The latter is a ring/module result.

\paragraph{Kernel method for associative sheaves.}

The relation-kernel method has a ring-theoretic precedent in
\cite[Lemma~1 and its proof, pp.~123--124]{c2agCoherentHarris1967}.
The sheaf version below makes the required local lifting of finitely
many relation sections explicit.
The following argument proves the associative sheaf formulation on an
arbitrary topological space. It also proves the stronger module
equivalence for an arbitrary original ring sheaf when the two-sided
ideal is locally of finite type on the selected side. The proof compares the two relation sheaves and lifts a finite list of
relations after shrinking to one common neighborhood.

\begin{proof}
Let \(\mathcal A\) be a sheaf of associative unital rings on \(X\),
let \(\mathcal J\) be a two-sided ideal sheaf, and put
\(\mathcal C=\mathcal A/\mathcal J\).
Let \(\mathcal M\) be a unital left \(\mathcal C\)-module sheaf.
A generating map \(\mathcal A_U^n\to\mathcal M_U\) kills
\(\mathcal J_U^n\) and factors through a generating map
\(\mathcal C_U^n\to\mathcal M_U\).
Conversely, compose a generating map over \(\mathcal C\) with
\(\mathcal A_U^n\to\mathcal C_U^n\).
Thus local finite type is equivalent over the two ring sheaves.

Fix any open \(U\), finite \(n\), and map
\(f_{\mathcal C}:\mathcal C_U^n\to\mathcal M_U\).
Compose it with the quotient map to obtain \(f_{\mathcal A}\).
For the respective kernels there is an exact sequence
\begin{equation}\label{c2coherent:relation-sequence}
0\longrightarrow\mathcal J_U^n
\longrightarrow K_{\mathcal A}
\longrightarrow K_{\mathcal C}
\longrightarrow0.
\end{equation}
For the last surjectivity, lift a stalk element of \(K_{\mathcal C}\)
to \(\mathcal A_x^n\). Its image in \(\mathcal M_x\) remains zero,
so it belongs to \(K_{\mathcal A,x}\).
Equivalently, relation sections lift after shrinking.
Every left-linear map \(\mathcal A_U^n\to\mathcal M_U\) occurs this way
because \(\mathcal J\mathcal M=0\).

If \(\mathcal M\) is coherent over \(\mathcal A\), then
\(K_{\mathcal A}\) is locally of finite type, as is its image
\(K_{\mathcal C}\). Finite type for the latter is equivalent over
\(\mathcal A\) and \(\mathcal C\).
This proves coherence over \(\mathcal C\) without finiteness of
\(\mathcal J\).

Conversely, suppose \(\mathcal J\) is locally of finite type on the
left and \(\mathcal M\) is coherent over \(\mathcal C\).
Both end terms of the exact sequence are locally of finite type over
\(\mathcal A\). Around a point, choose finite generators of them and
lift the finite list of generators on the right after shrinking to one
common neighborhood. The lifted generators and the generators of
\(\mathcal J_U^n\) generate \(K_{\mathcal A}\): subtract a combination
lifting the image on the right and express the remainder on the left.
Thus \(K_{\mathcal A}\) is locally of finite type.
The open set, rank, map, and point were arbitrary, which proves coherence
over \(\mathcal A\).

Suppose now that \(\mathcal A\) is coherent.
A locally finite type submodule \(\mathcal J\subseteq\mathcal A\)
is coherent because a finite free map into \(\mathcal J\) has the same
kernel after inclusion into \(\mathcal A\).
The converse follows from the definition.

The quotient \(\mathcal C\) is generated by its unit over \(\mathcal A\).
Given a map \(\mathcal A_U^n\to\mathcal C_U\), locally lift its values
to \(a_1,\ldots,a_n\) in \(\mathcal A\) and choose generators
\(j_1,\ldots,j_r\) of \(\mathcal J\).
On that neighborhood form
\[
g:\mathcal A^{n+r}\longrightarrow\mathcal A,\qquad
(c,d)\longmapsto
\sum_{i=1}^{n}c_i a_i-\sum_{\ell=1}^{r}d_\ell j_\ell .
\]
Coherence of \(\mathcal A\) makes \(\ker g\) locally of finite type.
Projection to the first \(n\) coordinates maps \(\ker g\) onto the
kernel of the given map to \(\mathcal C\), because an expression
vanishing modulo \(\mathcal J\) can be written using the chosen
\(j_\ell\). Hence that kernel is locally of finite type.
This proves coherence of \(\mathcal C\) over \(\mathcal A\);
the descent implication already proved makes \(\mathcal C\) coherent
over itself.
Putting \(\mathcal A=\mathcal O\), \(\mathcal J=\mathcal I\), and
\(\mathcal C=\mathcal B\) proves the proposition.
The strengthening with arbitrary \(\mathcal A\) concerns the module
equivalence; automatic quotient-ring coherence uses coherent base.

For right modules, take opposite sheaves:
\[
(\mathcal A/\mathcal J)^{\mathrm{op}}
=\mathcal A^{\mathrm{op}}/\mathcal J^{\mathrm{op}}.
\]
A right \(\mathcal A\)-module is a left
\(\mathcal A^{\mathrm{op}}\)-module via \(a^{\mathrm{op}}m=ma\).
This identification preserves finite free sheaves, maps, kernels,
and local generating families on every open set.
The proved left case therefore gives the right case with right local
finite type of \(\mathcal J\), and with right coherence of \(\mathcal A\)
when quotient-ring coherence is asserted.
When the hypotheses hold on both sides, both conclusions follow.
\end{proof}

\paragraph{Coherent-presentation method.}
There is a second proof under the coherent-base hypotheses, using a local
finite presentation over the quotient. This strategy has a commutative
sheaf precedent in the proof of
\cite[Chapter~I, \S2, no.~16, Theorem~3, p.~211]{C2AGBasic02FAC}.  We give the local closure
arguments on the selected module side, so the method applies to
associative sheaves as well.

\begin{proof}
First, a map from a locally finite type module sheaf \(\mathcal H\) to a
coherent module sheaf \(\mathcal N\) has locally finite type kernel.
Indeed, locally choose a finite free epimorphism
\(\mathcal A^q\to\mathcal H\).  The kernel of its composite with the map
to \(\mathcal N\) is locally of finite type by coherence of the target.
Its image in \(\mathcal H\) is the required kernel, hence is locally
of finite type.  This argument uses an epimorphism of sheaves, with the
usual local lifting of sections; it does not assume that every map on
sections of a prescribed open set is surjective.

Finite direct sums of coherent modules are coherent.  For two summands,
project a finite free map to the first one and call its locally finite
type kernel \(\mathcal K\).  Restrict the second component to
\(\mathcal K\) and apply the preceding observation.  Its kernel is
the kernel of the original map.  Local finite type of the direct sum is
immediate, and induction gives the assertion for any finite sum.

Next, if \(\mathcal N\) is coherent and
\(\mathcal H\subseteq\mathcal N\) is locally of finite type, then
\(\mathcal N/\mathcal H\) is coherent.  For a finite free map to this
quotient, locally lift the images of the basis vectors to
\(\mathcal N\) and adjoin a finite set of generators of \(\mathcal H\).
The resulting map from a finite free sheaf to \(\mathcal N\) has a
locally finite type relation sheaf.  Projecting those relations to the
coordinates of the lifted basis vectors surjects onto the relation
sheaf of the quotient map: subtract the image of a chosen expression
in the generators of \(\mathcal H\).  Its image is locally of finite
type.  The quotient is itself locally of finite type, so it is coherent.
In particular, the cokernel of a map between coherent modules is
coherent, since its image is locally of finite type.

Apply this quotient assertion to
\(\mathcal I\subseteq\mathcal O\).  It gives coherence of
\(\mathcal B\) over \(\mathcal O\).  The descent implication of
\eqref{c2coherent:relation-sequence} gives coherence over \(\mathcal B\)
itself.  If \(\mathcal F\) is coherent over \(\mathcal B\), choose
local generators and then finite local generators of the kernel of that
free presentation.  This produces a local exact sequence
\[
\mathcal B^q\longrightarrow\mathcal B^p
\longrightarrow\mathcal F\longrightarrow0.
\]
The two finite free terms over \(\mathcal B\) are coherent over
\(\mathcal O\), by the finite-sum result.  Their cokernel
\(\mathcal F\) is therefore coherent over \(\mathcal O\).
The reverse implication is the relation-sheaf descent already proved.
This completes the alternative proof.  Its local closure arguments also
apply over the opposite sheaf, with the selected side changed throughout.
\end{proof}
\space

\subsection{Coherent analytic sheaves and local analytic structure}

Throughout these statements, a \emph{Serre complex analytic space} has
Hausdorff underlying topology and is locally an analytic subset of a
complex affine space, with the sheaf of holomorphic functions induced
from the ambient space. In particular, its structure sheaf is reduced.
A closed analytic subspace has the induced structure in this convention.
We write $\mathcal O_X$ for Serre's sheaf of holomorphic function germs
\cite[\S1, nos.~1--2, pp.~3--5, and no.~4, p.~6]{C2AGBasic02GAGA}.

\begin{theorem}[Oka--Cartan coherence]
\label{AG:gaga-theorem-oka-cartan-coherence}
Let $X$ be a Serre complex analytic space.
\begin{enumerate}
\item The $\mathcal O_X$-module $\mathcal O_X$ is coherent.
\item If $Y\subset X$ is a closed analytic subspace, its vanishing
ideal sheaf $\mathcal J_Y$ is a coherent $\mathcal O_X$-module.
\end{enumerate}
Here $(\mathcal J_Y)_x$ consists of germs whose restrictions to $Y$
vanish near $x$. These are the two assertions of Serre's Proposition~1
\cite[\S1, no.~3, Proposition~1(a)--(b), pp.~5--6]{C2AGBasic02GAGA}.
\end{theorem}

\begin{remark}[Bundle sections and automorphic functions]
\label{AG:gaga-remark-examples-coherent-analytic-modules}
The sheaf of holomorphic sections of a finite-rank holomorphic vector
bundle is coherent \cite[\S1, no.~3, p.~6]{C2AGBasic02GAGA}.

For the automorphic example, let $X$ be a complex manifold and let $G$
act by holomorphic automorphisms, satisfying Cartan's conditions
\textup{(I)} and \textup{(II)}:
\begin{enumerate}
\item If $a,b\in X$ lie in different $G$-orbits, there are open
neighborhoods $V\ni a$ and $W\ni b$ with
$gV\cap W=\varnothing$ for every $g\in G$.
\item For each $a\in X$, the stabilizer $G_a$ is finite and there is
an open $G_a$-invariant neighborhood $V\ni a$ such that
$gV\cap V\ne\varnothing$ implies $g\in G_a$.
\end{enumerate}
These are precisely the hypotheses specified in
\cite[\S1, conditions (I),(II), p.~12-1]{CartanAnalyticQuotient1954}.
Let $\pi:X\to X/G$ be the quotient, with its analytic structure.
For a holomorphic factor of automorphy $J$, thus nowhere-vanishing
holomorphic functions $J_g$ satisfying
\[
 J_{gh}(z)=J_g(hz)J_h(z),
\]
the sheaf on $X/G$ whose sections over an open set $U$ are
\[
 \mathcal A(J)(U)=
 \{f\in\mathcal O_X(\pi^{-1}U):
       f(gz)=J_g(z)f(z)\ \text{for every }g\in G,\ z\in\pi^{-1}U\}
\]
is coherent. The factor and the functions here are scalar-valued, as
in the cited automorphic-function sheaf
\cite[no.~1, p.~1-1]{BlanchardCartanAutomorphy1954}
and \cite[\S I, nos.~1--3, especially Theorem~1, pp.~20-1--20-3]{SerreAutomorphes1954};
see also \cite[\S1, no.~3, p.~6]{C2AGBasic02GAGA}.
\end{remark}

\begin{lemma}[Local analytic algebras]
\label{AG:gaga-lemma-local-analytic-algebra}
Let $X$ be a Serre complex analytic space and $x\in X$. There are an
integer $n\geq0$ and a radical ideal
$\mathfrak a\subset\mathbf C\{z_1,\ldots,z_n\}$ such that
\[
 \mathcal O_{X,x}\cong
 \mathbf C\{z_1,\ldots,z_n\}/\mathfrak a
\]
as local $\mathbf C$-algebras. The maximal ideal consists of germs
vanishing at $x$, the residue field is $\mathbf C$, and the ring is
reduced and Noetherian
\cite[\S1, no.~4, p.~6]{C2AGBasic02GAGA};
\cite[\S4, pp.~7-10--7-12]{CartanAnalyticAlgebras1954}.
\end{lemma}

\begin{lemma}[Maps of analytic germs and local algebras]
\label{AG:gaga-lemma-analytic-germ-local-algebra}
The local analytic $\mathbf C$-algebra $\mathcal O_{X,x}$ determines
the germ of a Serre complex analytic space $X$ at $x$. More precisely,
an isomorphism of local analytic $\mathbf C$-algebras
$\mathcal O_{X,x}\cong\mathcal O_{Y,y}$ is induced contravariantly by
an isomorphism of analytic germs $(X,x)\cong(Y,y)$. More generally,
every local $\mathbf C$-algebra homomorphism
\[
 \mathcal O_{Y,y}\longrightarrow\mathcal O_{X,x}
\]
is induced by a unique holomorphic germ $(X,x)\to(Y,y)$
\cite[\S3, pp.~8-8--8-10, particularly the explicit homomorphism
statement on p.~8-9]{CartanAnalyticGerms1954};
\cite[\S1, no.~4, p.~6]{C2AGBasic02GAGA}.
The homomorphisms are ordinary unital $\mathbf C$-algebra homomorphisms
between the indicated local algebras; the relevant continuity and
compatibility with convergent substitution are automatic
\cite[\S3, Proposition~8, p.~7-10, and \S4, Proposition~9, p.~7-11]{CartanAnalyticAlgebras1954}.
\end{lemma}

\begin{lemma}[Regular local analytic rings and simple points]
\label{AG:gaga-lemma-simple-point-regular-local}
Let $X$ be a Serre complex analytic space, let $x\in X$, and let
$n\geq0$. The following conditions are equivalent:
\begin{enumerate}
\item the germ $(X,x)$ is isomorphic to $(\mathbf C^n,0)$;
\item $\mathcal O_{X,x}\cong\mathbf C\{z_1,\ldots,z_n\}$ as
local $\mathbf C$-algebras;
\item $\mathcal O_{X,x}$ is a regular local ring of dimension $n$.
\end{enumerate}
Regular local has the meaning of Algebra, Definition~00KU: a Noetherian
local ring of dimension $n$ whose maximal ideal can be generated by
$n$ elements \cite[Definition~00KU]{Stacks}.
Such an $x$ is called a \emph{simple point of dimension $n$}.
If every point of $X$ is simple, $X$ is called an \emph{analytic variety}
\cite[\S1, no.~4, p.~6]{C2AGBasic02GAGA}.
\end{lemma}

\begin{lemma}[Local analytic components and dimension]
\label{AG:gaga-lemma-components-dimension-analytic-space}
Let $X$ be a Serre complex analytic space and $x\in X$.
\begin{enumerate}
\item The irreducible components $X_i$ of the germ $(X,x)$ correspond
to the finitely many minimal primes $\mathfrak p_i$ of
$\mathcal O_{X,x}$, and
\[
 0=\bigcap_i\mathfrak p_i,
 \qquad
 \mathcal O_{X_i,x}=\mathcal O_{X,x}/\mathfrak p_i.
\]
\item The analytic dimension of $X$ at $x$, namely one half of its
local topological dimension, is the supremum of the dimensions of the
$X_i$ and equals the Krull dimension of $\mathcal O_{X,x}$:
\[
 \dim_x X=\sup_i\dim_xX_i=\dim\mathcal O_{X,x}.
\]
\end{enumerate}
All components and dimensions in this statement are local at $x$
\cite[\S1, no.~4, pp.~6--7]{C2AGBasic02GAGA};
\cite[\S1, Theorem~1 and its corollary, pp.~8-4--8-5]{CartanAnalyticGerms1954}.
\end{lemma}

\subsection{Analytification and the local comparison}
\label{c2agbasic07:section}

In this section an algebraic variety over $\mathbf C$ means a separated,
reduced scheme of finite type over $\mathbf C$.  Its analytification has
underlying set $X(\mathbf C)$ and is a reduced complex analytic space in
Serre's sense.  These conventions do not require irreducibility or
smoothness.

\paragraph{Methods and sources.}
Algebraic charts, analytic gluing and the comparison of completed local
rings give the following classical results of Serre.  The scheme-theoretic
functor and its morphism of locally ringed spaces are described in
SGA~1, Expos\'e~XII.  We use these results in their stated form.

\begin{lemma}[Algebraic charts are analytic charts]
\label{c2agbasic07:charts}
Let $U\subset\mathbf C^n$ and $U'\subset\mathbf C^{n'}$ be Zariski locally
closed reduced subsets.
\begin{enumerate}
\item The Zariski topology on $\mathbf C^n$ is coarser than its usual
topology.
\item The subset $U$, with its reduced induced structure, is a Serre
complex analytic space.
\item Every regular map $f:U\longrightarrow U'$ is holomorphic.
\item Every biregular isomorphism $U\longrightarrow U'$ is an analytic
isomorphism.
\end{enumerate}
\end{lemma}
\noindent
This is Serre, GAGA, \S2, no.~5, Lemma~1(a)--(d), pp.~7--8
\cite{C2AGBasic02GAGA}.

\begin{proposition}[Analytification by gluing algebraic charts]
\label{c2agbasic07:analytification}
Let $X$ be an algebraic variety over $\mathbf C$.  There is a unique
Serre complex analytic structure $X^{\mathrm{an}}$ on $X(\mathbf C)$
with the following property.  For every algebraic chart
\[
  \varphi:V\xrightarrow{\ \sim\ }U\subset\mathbf C^n,
\]
where $V\subset X$ is Zariski open and $U$ is Zariski locally closed and
reduced, the set $V(\mathbf C)$ is open in $X^{\mathrm{an}}$ and
$\varphi$ is an analytic isomorphism from its induced analytic structure
onto the reduced analytic structure on $U$.

The construction is functorial: every morphism $f:X\longrightarrow Y$
induces a holomorphic map
$f^{\mathrm{an}}:X^{\mathrm{an}}\longrightarrow Y^{\mathrm{an}}$.
There is a canonical morphism of locally ringed spaces
\[
 a_X:(X^{\mathrm{an}},\mathcal O_{X^{\mathrm{an}}})
       \longrightarrow (X,\mathcal O_X).
\]
It sends each classical point to the corresponding closed scheme point,
and its map on structure sheaves sends a regular function to the same
function regarded as holomorphic.
\end{proposition}
\noindent
For the analytic structure and gluing, see Serre, GAGA, \S2, no.~5,
Proposition~2 and the following discussion, pp.~8--9
\cite{C2AGBasic02GAGA}.  For the locally ringed-space formulation and
functoriality, see SGA~1, Expos\'e~XII, Th\'eor\`eme-d\'efinition~1.1
and no.~1.2, pp.~312--315 \cite{C2AGBasic02SGA1XII}.

\begin{lemma}[Topology, products and subvarieties]
\label{c2agbasic07:properties}
Let $X$ and $Y$ be algebraic varieties over $\mathbf C$.
\begin{enumerate}
\item The space $X^{\mathrm{an}}$ is locally compact, second countable
and countable at infinity.
\item There is a canonical analytic isomorphism
\[
 (X\times_{\mathbf C}Y)^{\mathrm{an}}
     \simeq X^{\mathrm{an}}\times Y^{\mathrm{an}}.
\]
\item If $Z\subset X$ is a Zariski locally closed reduced subvariety,
then $Z^{\mathrm{an}}$ is the reduced analytic subspace induced by
$X^{\mathrm{an}}$ on $Z(\mathbf C)$.
\end{enumerate}
\end{lemma}
\noindent
See the consequences of Proposition~2 in Serre, GAGA, \S2, no.~5,
p.~9 \cite{C2AGBasic02GAGA}, and the preservation of finite inverse
limits in SGA~1, Expos\'e~XII, no.~1.2, p.~315
\cite{C2AGBasic02SGA1XII}.  Second countability also follows directly
from the finite algebraic chart cover: each chart is a subspace of a
Euclidean space, and a finite union of second countable open subspaces
is second countable.

For $x\in X(\mathbf C)$ write
\[
 \theta_x:\mathcal O_{X,x}\longrightarrow
               \mathcal O_{X^{\mathrm{an}},x}
\]
for the local homomorphism induced by $a_X$.  Completions of these local
rings are always taken with respect to their maximal ideals.

\begin{proposition}[The analytic ideal of an algebraic subvariety]
\label{c2agbasic07:closed-ideal}
Let $Z\subset X$ be a Zariski locally closed reduced subvariety and let
$x\in Z(\mathbf C)$.  After replacing $X$ by a Zariski neighborhood of
$x$, regard $Z$ as closed.  Let
$\mathcal J_{Z,x}\subset\mathcal O_{X,x}$ be its algebraic ideal, and
let $\mathcal I_{Z^{\mathrm{an}},x}\subset
\mathcal O_{X^{\mathrm{an}},x}$ be the ideal of holomorphic germs
vanishing on $Z^{\mathrm{an}}$.  Then
\[
 \mathcal I_{Z^{\mathrm{an}},x}
       =\mathcal J_{Z,x}\mathcal O_{X^{\mathrm{an}},x},
 \qquad
 \mathcal O_{Z^{\mathrm{an}},x}
       \simeq\mathcal O_{X^{\mathrm{an}},x}/
                  \mathcal J_{Z,x}\mathcal O_{X^{\mathrm{an}},x}.
\]
\end{proposition}
\noindent
This is Serre, GAGA, \S2, no.~6, Proposition~4, with the joint argument
for Propositions~3 and~4, pp.~9--11 \cite{C2AGBasic02GAGA}.  In
particular, the assertion concerns the ideal of vanishing germs of the
reduced analytic subspace, as well as its quotient local ring.

\begin{theorem}[Algebraic and analytic completed local rings]
\label{c2agbasic07:completed-local}
For every algebraic variety $X$ over $\mathbf C$ and every
$x\in X(\mathbf C)$, the homomorphism $\theta_x$ induces an isomorphism
\[
 \widehat\theta_x:\widehat{\mathcal O}_{X,x}
          \xrightarrow{\ \sim\ }
          \widehat{\mathcal O}_{X^{\mathrm{an}},x}.
\]
In particular, $\theta_x$ is injective.
\end{theorem}
\noindent
See Serre, GAGA, \S2, no.~6, Proposition~3, pp.~9--10, and its
injectivity consequence on p.~11 \cite{C2AGBasic02GAGA}; see also
SGA~1, Expos\'e~XII, Th\'eor\`eme-d\'efinition~1.1, pp.~312--314
\cite{C2AGBasic02SGA1XII}.

\begin{theorem}[Faithful flatness and Serre's flat pair]
\label{c2agbasic07:local-flat}
For every algebraic variety $X$ over $\mathbf C$ and every
$x\in X(\mathbf C)$, the local homomorphism
\[
 \theta_x:\mathcal O_{X,x}\longrightarrow
                \mathcal O_{X^{\mathrm{an}},x}
\]
is faithfully flat.  Under the resulting inclusion of rings, the quotient
$\mathcal O_{X^{\mathrm{an}},x}/\mathcal O_{X,x}$ is flat as an
$\mathcal O_{X,x}$-module.  Thus these two rings form a flat pair in
Serre's terminology.  For every ideal $I\subset\mathcal O_{X,x}$,
\[
 I\mathcal O_{X^{\mathrm{an}},x}\cap\mathcal O_{X,x}=I.
\]
\end{theorem}
\noindent
The flat-pair assertion is Serre, GAGA, \S2, no.~6, Corollary~1, p.~11;
its meaning and ideal-contraction characterization are in the Appendix,
no.~22, Definition~4 and Proposition~22, p.~36, and its local-ring
criterion is Proposition~28, no.~24, p.~40
\cite{C2AGBasic02GAGA}.  For the modern formulations, see Stacks,
Tags~\href{https://stacks.math.columbia.edu/tag/0C4G}{0C4G},
\href{https://stacks.math.columbia.edu/tag/00HR}{00HR} and
\href{https://stacks.math.columbia.edu/tag/05CK}{05CK}
\cite{Stacks}.

\subsection{Dimensions, images and algebraicity}

\paragraph{Conventions.}
In the assertions about varieties, a complex variety has the classical
GAGA meaning: it is reduced, separated, and of finite type over
\(\mathbb C\), and need not be irreducible.  Its classical points are
\(X(\mathbb C)\).  The scheme assertions below have the explicitly
stated broader hypotheses.  The notation \(X^{\mathrm{an}}\) denotes
analytification, and dimensions of local rings are Krull dimensions.

\begin{lemma}[Equality of local dimensions after analytification]
\label{c2agbasic09:local-dimension}
Let \(X\) be a complex algebraic variety.  For every
\(x\in X(\mathbb C)\),
\[
 \dim\mathcal O_{X,x}
       =\dim\mathcal O_{X^{\mathrm{an}},x}.
\]
\end{lemma}
\noindent
This is Serre's Corollary~2 to Proposition~3. \cite[\S2, no.~6,
Corollary~2, p.~11]{C2AGBasic02GAGA} The completion-dimension fact used
there is also stated in the Stacks Project. \cite[Tag 07NV]{Stacks}

\begin{lemma}[Analytic dimension on each algebraic component]
\label{c2agbasic09:component-dimension}
Let \(X\) be a finite-type complex variety and let
\(x\in X(\mathbb C)\).  Then
\[
 \dim_x X^{\mathrm{an}}
   =\max\{\dim Z: Z\text{ is an irreducible component of }X, x\in Z\}.
\]
In particular, an irreducible variety of dimension \(r\) has analytic
dimension \(r\) at every classical point.
\end{lemma}
\begin{proof}[Assembly of the cited dimension statements]
GAGA identifies analytic dimension with the dimension of the analytic
local ring and then identifies that dimension with the algebraic local
dimension. \cite[\S1, no.~4, pp.~6--7; \S2, no.~6, Corollaries~2--3,
p.~11]{C2AGBasic02GAGA} Since the classical point \(x\) is closed,
the algebraic local dimension is the maximum of the dimensions of the
algebraic components through it. \cite[Lemma~33.20.3(2), (3), (5),
Tag 0A21]{Stacks} These identifications give the formula and
its irreducible special case.
\end{proof}

\begin{proposition}[Analytic density of a Zariski dense open]
\label{c2agbasic09:dense-open}
Let \(X\) be a complex algebraic variety and let \(U\subset X\) be
Zariski open and Zariski dense.  Then \(U^{\mathrm{an}}\) is dense in
\(X^{\mathrm{an}}\).
\end{proposition}
\noindent
See Serre's Proposition~5 and its remark; the scheme-theoretic
constructible-set comparison is given in SGA~1. \cite[\S2, no.~7,
Proposition~5 and remark, pp.~11--12]{C2AGBasic02GAGA} \cite[Expos\'e XII,
Proposition~2.2 and Corollary~2.3, original pp.~317--318]{C2AGBasic02SGA1XII}

\begin{proposition}[Properness and analytic compactness]
\label{c2agbasic09:properness}
A complex algebraic variety \(X\) is proper over \(\mathbb C\) if and
only if the topological space \(X^{\mathrm{an}}\) is compact.
More generally, let \(f:X\to Y\) be a finite-type morphism of schemes
locally of finite type over \(\mathbb C\).  Then \(f\) is proper if
and only if \(f^{\mathrm{an}}\) is proper in the separated analytic
sense: the underlying topological map is proper in the sense specified
in SGA~1, and the analytic morphism is separated.
\end{proposition}
\noindent
The absolute assertion is GAGA's completeness criterion; SGA~1 states
the relative assertion, including the separatedness convention in its
footnote. \cite[\S2, no.~7, Proposition~6, p.~12]{C2AGBasic02GAGA}
\cite[Expos\'e XII, Proposition~3.2(v) and footnote, original
pp.~322--323; proof, pp.~324--325]{C2AGBasic02SGA1XII}

\begin{lemma}[Dense constructible images contain a dense open]
\label{c2agbasic09:dense-image}
Let \(f:X\to Y\) be a morphism of complex algebraic varieties.  If
its classical image is Zariski dense in \(Y\), then that image contains
\(V(\mathbb C)\) for a Zariski open dense subset \(V\subset Y\).
More generally, for any quasi-compact, locally finitely presented
morphism of schemes \(f:X\to Y\), its image in the underlying
topological space of \(Y\) contains a relatively open dense subset of
its closure.
\end{lemma}
\noindent
The variety assertion is GAGA, Lemma~2. \cite[\S2, no.~7, Lemma~2,
p.~12]{C2AGBasic02GAGA}
\begin{proof}[Assembly for the general scheme assertion]
Put \(E=f(|X|)\) and \(C=\overline E\) in \(|Y|\).
Chevalley's theorem makes \(E\) locally constructible. \cite[Tag
054K]{Stacks} On an affine open cover \(Y_j\) of \(Y\),
write \(E_j=E\cap Y_j\) as a finite union of locally closed sets
\(L_{ji}\). \cite[Tag 054C]{Stacks} Then
\[
 C_j=C\cap Y_j=\overline{E_j}^{\,Y_j}
       =\bigcup_i\overline{L_{ji}}^{\,Y_j}.
\]
The set
\(B_{ji}=\overline{L_{ji}}^{\,Y_j}\setminus L_{ji}\) is closed and
nowhere dense in \(\overline{L_{ji}}^{\,Y_j}\), since \(L_{ji}\) is
open and dense in its closure.  It is therefore nowhere dense in
\(C_j\), and the finite union \(B_j=\bigcup_i B_{ji}\) is closed
and nowhere dense in \(C_j\). \cite[Tags 03HQ and 03HO]{Stacks}
Thus \(O_j=C_j\setminus B_j\) is relatively open and dense in
\(C_j\), and it lies in \(E_j\): a point of \(O_j\) belongs to one
of the closures in the displayed finite union and to none of its
boundaries.  Finally, \(O=\bigcup_j O_j\) is open in \(C\), is
contained in \(E\), and is dense in \(C\), because the sets \(C_j\)
cover \(C\) and density is local on an open cover. \cite[Tag
03HP]{Stacks}
\end{proof}

\begin{proposition}[Algebraic and analytic closures of constructible sets]
\label{c2agbasic09:image-closure}
Let \(Y\) be a scheme locally of finite type over \(\mathbb C\),
let \(a:Y^{\mathrm{an}}\to Y\) be the analytification map, and let
\(E\subset |Y|\) be any locally constructible subset.  Then
\[
 a^{-1}\bigl(\overline E^{\,\mathrm{Zar}}\bigr)
       =\overline{a^{-1}(E)}^{\,\mathrm{an}}.
\]
In particular, if \(f:X\to Y\) is a morphism of complex algebraic
varieties and \(Z\) is the Zariski closure of its classical image,
then
\[
 \overline{f^{\mathrm{an}}(X^{\mathrm{an}})}^{\,\mathrm{an}}
       =Z(\mathbb C).
\]
\end{proposition}
\noindent
The general formula is SGA~1, Proposition~2.2; its application to images
is also explicit in the proof of Proposition~3.2(iv).  GAGA states the
variety case as Proposition~7. \cite[Expos\'e XII, Proposition~2.2,
Corollary~2.3, original pp.~317--318; proof of Proposition~3.2(iv),
p.~324]{C2AGBasic02SGA1XII} \cite[\S2, no.~7, Proposition~7 and proof,
pp.~12--13]{C2AGBasic02GAGA}

\begin{proposition}[Algebraicity from the graph of a holomorphic map]
\label{c2agbasic09:graph-criterion}
Let \(X\) and \(Y\) be complex algebraic varieties and let
\(f:X^{\mathrm{an}}\to Y^{\mathrm{an}}\) be holomorphic.  Suppose
that its graph is the classical point set of a Zariski locally closed
reduced subvariety \(T\subset X\times_{\mathbb C}Y\).  Then \(f\)
is induced by an algebraic morphism \(X\to Y\).

The same criterion holds for schemes \(X\) and \(Y\) locally of
finite type over \(\mathbb C\), provided \(T\) is a locally closed
subscheme of \(X\times_{\mathbb C}Y\) with its scheme structure and
\(T^{\mathrm{an}}\) is the graph of \(f\) as an analytic subspace,
including its analytic structure.
\end{proposition}
\noindent
The reduced-variety assertion is Serre's graph criterion. \cite[\S2,
no.~8, Proposition~8, p.~13]{C2AGBasic02GAGA}
The scheme argument uses the graph-projection strategy of Serre's
proof of Proposition~8, with SGA~1 supplying product compatibility
and reflection of isomorphisms.
\cite[\S2, no.~8, Proposition~8 and proof, p.~13]{C2AGBasic02GAGA}
\begin{proof}[Assembly for the scheme assertion]
Let \(p:T\to X\) and \(q:T\to Y\) be the two projections.
Analytification preserves the product and these maps. \cite[Expos\'e
XII, no.~1.2, original pp.~314--315]{C2AGBasic02SGA1XII} The analytic
graph hypothesis makes \(p^{\mathrm{an}}\) an isomorphism.  Since
analytification reflects isomorphisms for schemes locally of finite
type over \(\mathbb C\), the morphism \(p\) is an
isomorphism. \cite[Expos\'e XII, Proposition~3.1(ix), original
pp.~320--322]{C2AGBasic02SGA1XII} Consequently \(q\circ p^{-1}:X\to Y\)
is algebraic, and its analytification is \(f\).  The hypothesis about
the analytic subspace structure is used precisely in asserting that
\(p^{\mathrm{an}}\) is an isomorphism.
\end{proof}

\begin{proposition}[Analytification reflects isomorphisms]
\label{c2agbasic09:reflect-isomorphisms}
Let \(f:X\to Y\) be a morphism of schemes locally of finite type over
\(\mathbb C\).  Then \(f\) is an isomorphism if and only if
\(f^{\mathrm{an}}:X^{\mathrm{an}}\to Y^{\mathrm{an}}\) is an
isomorphism of complex analytic spaces.
\end{proposition}
\noindent
This is SGA~1, Proposition~3.1(ix), with no finite-type hypothesis on
\(f\) beyond the stated conditions on its source and target. \cite[Expos\'e XII,
Proposition~3.1(ix), original pp.~320--322]{C2AGBasic02SGA1XII}
The variety case is Serre's Proposition~9.  In its proof, Serre
explicitly credits P.~Samuel for the local algebra argument.
\cite[\S2, no.~8, Proposition~9 and proof, pp.~13--15,
including the note on p.~13]{C2AGBasic02GAGA}

\subsection{Analytification of modules}

\begin{definition}[Analytification of an arbitrary module]
\label{c2agbasic02:analytification-module}
Let \(X\) be an algebraic variety over \(\mathbf C\),
meaning a separated reduced scheme of finite type over \(\mathbf C\),
and let \(a_X:X^{\mathrm{an}}\to X\) be the canonical morphism
of locally ringed spaces. For any sheaf \(\mathcal F\) of
\(\mathcal O_X\)-modules, define
\[
 \mathcal F^{\mathrm{an}}=a_X^*\mathcal F
 =\mathcal O_{X^{\mathrm{an}}}
  \otimes_{a_X^{-1}\mathcal O_X}a_X^{-1}\mathcal F.
\]
There is a canonical \(a_X^{-1}\mathcal O_X\)-linear map
\[
 \eta_{\mathcal F}:a_X^{-1}\mathcal F\longrightarrow
 \mathcal F^{\mathrm{an}},\qquad s\longmapsto1\otimes s.
\]
An \(\mathcal O_X\)-linear morphism \(\mathcal F\to\mathcal G\)
induces an \(\mathcal O_{X^{\mathrm{an}}}\)-linear morphism
\(\mathcal F^{\mathrm{an}}\to\mathcal G^{\mathrm{an}}\), compatibly
with identities and composition, and there is a canonical
identification \(\mathcal O_X^{\mathrm{an}}\simeq
\mathcal O_{X^{\mathrm{an}}}\). No coherence hypothesis is imposed
on \(\mathcal F\) or \(\mathcal G\).
\end{definition}

See Serre, GAGA, \S3, no.~9, Definition~2 and the formulas
surrounding it, pp.~16--17 \cite{C2AGBasic02GAGA}. In the modern
scheme formulation the analytic space and its canonical morphism are
constructed in SGA~1, Expos\'e~XII, 1.1--1.2, and the same module
pullback is defined in 1.3 \cite{C2AGBasic02SGA1XII}. The general
ringed-space construction is Stacks, Definition~6.26.1 and its
following discussion, Tag~0094 \cite{C2AGBasic02Stacks0094}.

\begin{proposition}[Stalks and the unit map for analytification]
\label{c2agbasic02:analytification-stalks}
Let \(X\), \(a_X\) and \(\mathcal F\) be as in
Definition~\ref{c2agbasic02:analytification-module}. For
\(x\in X^{\mathrm{an}}=X(\mathbf C)\), put \(y=a_X(x)\).
There are canonical identifications
\[
 (\mathcal F^{\mathrm{an}})_x
 \simeq\mathcal O_{X^{\mathrm{an}},x}
       \otimes_{\mathcal O_{X,y}}\mathcal F_y
 \simeq\mathcal F_y\otimes_{\mathcal O_{X,y}}
       \mathcal O_{X^{\mathrm{an}},x}.
\]
The second isomorphism is the symmetry of tensor products over the
commutative ring \(\mathcal O_{X,y}\). Under these respective
identifications, the stalk of \(\eta_{\mathcal F}\) is
\[
 \mathcal F_y\longrightarrow
 \mathcal O_{X^{\mathrm{an}},x}\otimes_{\mathcal O_{X,y}}\mathcal F_y,
 \quad m\longmapsto1\otimes m,
\]
or, in the reversed tensor order,
\[
 \mathcal F_y\longrightarrow
 \mathcal F_y\otimes_{\mathcal O_{X,y}}\mathcal O_{X^{\mathrm{an}},x},
 \quad m\longmapsto m\otimes1.
\]
\end{proposition}

Taking stalks in Serre, GAGA, \S3, no.~9, Definition~2
and its canonical morphism gives this identification
\cite{C2AGBasic02GAGA}; the explicit general pullback-stalk
formula is Stacks, Lemma~6.26.4, Tag~0098
\cite{C2AGBasic02Stacks0098}.
The two orders have been displayed to specify the unit map without
ambiguity.

\subsection{Exactness and projective comparison}

\paragraph{Conventions.}
An algebraic variety below is a complex algebraic variety in the
classical GAGA setting; it need not be irreducible.  Write
\(a_X:X^{\mathrm{an}}\to X\) for analytification and
\(\mathcal F^{\mathrm{an}}=a_X^*\mathcal F\).
Modules on \(X\) are sheaves of \(\mathcal O_X\)-modules in the
Zariski topology, with no coherence or quasi-coherence assumption unless
one is stated.  The notation \(H^q\) denotes derived-functor sheaf
cohomology, and \(\check H^q\) denotes \v{C}ech cohomology.

\begin{lemma}[Total fractions with finitely many minimal primes]
\label{c2agbasic10:total-fractions}
Let \(A\) be a reduced commutative ring with finitely many minimal
primes \(\mathfrak p_1,\ldots,\mathfrak p_r\).  Set
\[
 S=A\setminus\bigcup_{i=1}^r\mathfrak p_i,
 \qquad K_i=\operatorname{Frac}(A/\mathfrak p_i).
\]
Then the canonical homomorphism identifies
\[
 S^{-1}A\cong\prod_{i=1}^r K_i.
\]
\end{lemma}
\noindent
Serre states this result for a commutative ring whose zero ideal is the
intersection of finitely many distinct minimal primes, with no
Noetherian hypothesis. \cite[\S2, no.~8, Lemma~3, p.~15]{C2AGBasic02GAGA}
The same generality follows from the reduced-ring and total-fractions
statements in the Stacks Project. \cite[Tags 00EW and 02LX]{Stacks}

\begin{proposition}[Exactness, faithfulness, and coherence]
\label{c2agbasic10:exact-faithful}
Let \(X\) be an algebraic variety over \(\mathbb C\).
\begin{enumerate}
\item The functor \(\mathcal F\mapsto\mathcal F^{\mathrm{an}}\) on
all \(\mathcal O_X\)-modules is exact.
\item For every \(\mathcal F\), the canonical map
\[
 \eta_{\mathcal F}:a_X^{-1}\mathcal F\longrightarrow
 \mathcal F^{\mathrm{an}}
\]
is injective.
\item If \(\mathcal F\) is coherent, then
\(\mathcal F^{\mathrm{an}}\) is a coherent analytic module.
\end{enumerate}
On all Zariski \(\mathcal O_X\)-modules, the functor is also faithful
and reflects exactness.
\end{proposition}
\noindent
The three numbered assertions are Serre's Proposition~10.
\cite[\S3, no.~9, Proposition~10(a)--(c), p.~17]{C2AGBasic02GAGA}
The argument combines Serre's stalkwise injection with the Jacobson closed-point detection criterion. \cite[\S3, no.~9, Proposition~10(b), p.~17]{C2AGBasic02GAGA} \cite[Tag 0478]{Stacks}
\begin{proof}[Assembly for faithfulness and reflection of exactness]
Suppose \(\mathcal F^{\mathrm{an}}=0\).  Part~(2) implies
\(\mathcal F_x=0\) at every classical point \(x\).
For a section \(s\in\mathcal F(U)\), its nonzero-germ locus is
closed in \(U\).  If nonempty, this locus contains a closed complex
point, since \(U\) is a locally finite-type complex scheme and is
Jacobson. \cite[Tag 0478]{Stacks} This contradicts the
stalk vanishing, so every section is zero and \(\mathcal F=0\).
For a morphism \(u\), exactness identifies
\((\operatorname{im}u)^{\mathrm{an}}\) with
\(\operatorname{im}(u^{\mathrm{an}})\); hence
\(u^{\mathrm{an}}=0\) implies \(u=0\), proving faithfulness.
If a sequence becomes exact after analytification, faithfulness first
detects zero composites.  Exactness then identifies the analytification
of its homology sheaves with the zero homology sheaves of the analytic
sequence.  The vanishing detection just proved makes those homology
sheaves zero.  The same reasoning for kernels and cokernels treats
the endpoints.  No coherence hypothesis is used in this argument.
\end{proof}

\begin{proposition}[The ideal generated after analytification]
\label{c2agbasic10:ideal-sheaf}
If \(\mathcal J\subset\mathcal O_X\) is a quasi-coherent ideal,
exactness identifies \(\mathcal J^{\mathrm{an}}\) with the ideal of
\(\mathcal O_{X^{\mathrm{an}}}\) generated by the image of
\(a_X^{-1}\mathcal J\).  When \(\mathcal J\) is the ideal of a
reduced closed subvariety, this is also the analytification
closed-ideal Proposition~\ref{c2agbasic07:closed-ideal}.
\end{proposition}
\noindent
The generated-ideal assertion is stated immediately after
Proposition~10; the reduced closed-subvariety case is Proposition~4
of no.~6. \cite[\S3, no.~9, remark after Proposition~10, p.~17;
\S2, no.~6, Proposition~4, pp.~10--11]{C2AGBasic02GAGA}

\begin{proposition}[Pushforward along a closed immersion]
\label{c2agbasic10:closed-pushforward}
Let \(i:Z\to X\) be a closed immersion of algebraic varieties over
\(\mathbb C\), and let \(\mathcal F\) be a coherent
\(\mathcal O_Z\)-module.  There is a canonical isomorphism
\[
 (i_*\mathcal F)^{\mathrm{an}}
       \longrightarrow i^{\mathrm{an}}_*(\mathcal F^{\mathrm{an}}).
\]
\end{proposition}
\noindent
This is Serre's compatibility with extension by zero from a closed
subvariety. \cite[\S3, no.~10, Proposition~11, p.~18]{C2AGBasic02GAGA}

\begin{proposition}[The natural cohomology comparison map]
\label{c2agbasic10:cohomology-map}
Let \(\mathcal F\) be an \(\mathcal O_X\)-module.  Exactness of
\(a_X^*\) and the derived adjunction unit give
\[
 \mathcal F\longrightarrow Ra_{X,*}a_X^*\mathcal F.
\]
Using the canonical identification
\[
 R\Gamma(X,Ra_{X,*}\mathcal G)
       \cong R\Gamma(X^{\mathrm{an}},\mathcal G)
\]
for an analytic module \(\mathcal G\), with both sides viewed as
complexes of \(\mathbb C\)-vector spaces, derived global sections give
canonical maps
\[
 \epsilon^q_{\mathcal F}:H^q(X,\mathcal F)
 \longrightarrow H^q(X^{\mathrm{an}},\mathcal F^{\mathrm{an}}),
 \qquad q\geq0.
\]
For \(q=0\), the map sends \(s\) to \(1\otimes s\).
These maps agree with Serre's construction from Zariski covers and
their analytifications through the canonical \v{C}ech-to-derived
comparison maps: if \(\check\epsilon^q\) denotes his cover-induced
map, then
\[
\begin{array}{ccc}
\check H^q(X,\mathcal F)&\xrightarrow{\check\epsilon^q}&
\check H^q(X^{\mathrm{an}},\mathcal F^{\mathrm{an}})\\
\downarrow&&\downarrow\\
H^q(X,\mathcal F)&\xrightarrow{\epsilon^q_{\mathcal F}}&
H^q(X^{\mathrm{an}},\mathcal F^{\mathrm{an}})
\end{array}
\]
commutes.  Thus the maps coincide under these identifications whenever
the vertical comparison maps are isomorphisms.  No unconditional
identification of \v{C}ech and derived cohomology for arbitrary modules
is needed.
\end{proposition}
The method combines the derived-adjunction and injective-resolution constructions with Serre's covering construction and the \v{C}ech double-complex comparison. \cite[Tags 079W, 02N5, 02N6; Lemma~20.11.2 in Tag 01EO]{Stacks} \cite[\S3, no.~11, pp.~18--19]{C2AGBasic02GAGA}
\begin{proof}[Assembly and identification of the constructions]
The general derived adjunction and composition with derived global
sections give the unit and the displayed cohomology maps.
\cite[Tags 079W, 01EZ, and 01F7]{Stacks}
Serre's construction sends sections to their scalar extensions on
every intersection of a Zariski cover. \cite[\S3, no.~11,
pp.~18--19]{C2AGBasic02GAGA} SGA~1 also constructs comparison for
arbitrary modules. \cite[Expos\'e XII, no.~4.1, original
p.~326]{C2AGBasic02SGA1XII}

Choose injective resolutions
\(\mathcal F\to\mathcal I^\bullet\) and
\(\mathcal F^{\mathrm{an}}\to\mathcal J^\bullet\).
Since \(a_X\) is flat, \(a_{X,*}\mathcal J^\bullet\) consists
of injectives; the unit extends to a comparison map
\(\mathcal I^\bullet\to a_{X,*}\mathcal J^\bullet\), unique up
to homotopy. \cite[Tags 02N5 and 02N6]{Stacks}
For each Zariski cover \(\mathcal U\), this gives a morphism
from the \v{C}ech double complex of \(\mathcal I^\bullet\) on
\(\mathcal U\) to that of \(\mathcal J^\bullet\) on
\(\mathcal U^{\mathrm{an}}\).  The square on the degree-zero
sheaves is exactly Serre's section map.  The augmentation maps and
the maps to total complexes commute.  Consequently the canonical
\v{C}ech-to-derived transformations give the displayed commutative
square. \cite[Lemma~20.11.2, in Tag 01EO]{Stacks}
The construction respects refinements, so it passes to \v{C}ech
cohomology.  In degree zero it is the stated scalar-extension map.
\end{proof}

\begin{proposition}[Naturality and connecting homomorphisms]
\label{c2agbasic10:cohomology-compatibility}
The maps \(\epsilon^q_{\mathcal F}\) are natural in
\(\mathcal F\).  For every short exact sequence of
\(\mathcal O_X\)-modules, they form a morphism from the algebraic
long exact cohomology sequence to the analytic long exact cohomology
sequence.  In particular, they commute with all connecting maps.
\end{proposition}
This uses the derived-adjunction and resolution method for compatibility with connecting morphisms. \cite[Tags 079W, 01F7 and 02N6]{Stacks}
\begin{proof}[Assembly for arbitrary modules]
Analytification is exact, so a short exact sequence of modules gives
the corresponding distinguished triangles before and after
analytification.  The derived unit is natural and is compatible with
shifts and mapping cones: it is induced by the unit on complexes and
the injective comparison construction.  It therefore gives a
morphism of these triangles after applying derived global sections.
Taking cohomology yields the morphism of long exact sequences,
including the connecting arrows. \cite[Tags 079W, 01F7, and
02N6]{Stacks}
Serre's cover-based diagram states this compatibility when the
kernel is coherent; the derived argument just given retains the
original assertion for every short exact sequence of modules.
\cite[\S3, no.~11, final diagram, p.~19]{C2AGBasic02GAGA}
\end{proof}

\begin{theorem}[Projective comparison of coherent cohomology]
\label{c2agbasic10:gaga-cohomology}
Let \(X\) be a projective algebraic variety over \(\mathbb C\),
and let \(\mathcal F\) be a coherent \(\mathcal O_X\)-module.
For every \(q\geq0\), the canonical map
\[
 \epsilon^q_{\mathcal F}:H^q(X,\mathcal F)
 \longrightarrow H^q(X^{\mathrm{an}},\mathcal F^{\mathrm{an}})
\]
is an isomorphism.  In particular,
\[
 \Gamma(X,\mathcal F)\longrightarrow
 \Gamma(X^{\mathrm{an}},\mathcal F^{\mathrm{an}})
\]
is an isomorphism.
\end{theorem}
\noindent
This is GAGA, Theorem~1.  SGA~1 gives the usual sheaf-cohomology
formulation for proper complex schemes. \cite[\S3, no.~12,
Theorem~1, p.~19]{C2AGBasic02GAGA}
\cite[Expos\'e XII, Corollary~4.3, original p.~329;
preceding comparison convention, p.~326]{C2AGBasic02SGA1XII}

\begin{theorem}[Projective full faithfulness]
\label{c2agbasic10:gaga-fully-faithful}
Let \(X\) be a projective algebraic variety over \(\mathbb C\),
and let \(\mathcal F,\mathcal G\) be coherent
\(\mathcal O_X\)-modules.  Analytification induces a bijection
\[
 \operatorname{Hom}_{\mathcal O_X}(\mathcal F,\mathcal G)
 \longrightarrow
 \operatorname{Hom}_{\mathcal O_{X^{\mathrm{an}}}}
       (\mathcal F^{\mathrm{an}},\mathcal G^{\mathrm{an}}).
\]
\end{theorem}
\noindent
This is GAGA, Theorem~2, also included in the proper-scheme equivalence
of SGA~1. \cite[\S3, no.~12, Theorem~2, p.~19; no.~14,
Lemma~6 and the proof of Theorem~2, pp.~22--23]{C2AGBasic02GAGA}
\cite[Expos\'e XII, Theorem~4.4 and full-faithfulness proof,
original pp.~329--330]{C2AGBasic02SGA1XII}

\subsection{Projective comparison, its limitations, and local coherent operations}

We write \(a_X:X^{\mathrm{an}}\to X\) for analytification and
\(\mathcal F^{\mathrm{an}}=a_X^*\mathcal F\) for the analytification of an
\(\mathcal O_X\)-module. Cohomology below means derived sheaf cohomology.
The comparison map is the one constructed in
Proposition~\ref{c2agbasic10:cohomology-map}; its comparison with the \v{C}ech construction
does not assert that every \v{C}ech-to-derived comparison is an isomorphism.

\begin{theorem}[Algebraization of coherent analytic sheaves]
\label{c2agbasic11:essential-surjectivity}
Let \(X\) be a projective algebraic variety over \(\mathbf C\). Every coherent
\(\mathcal O_{X^{\mathrm{an}}}\)-module \(\mathcal M\) is isomorphic to
\(\mathcal F^{\mathrm{an}}\) for a coherent \(\mathcal O_X\)-module
\(\mathcal F\). The module \(\mathcal F\) is unique up to isomorphism. Moreover,
every analytic isomorphism between two such analytifications is induced by
a unique algebraic isomorphism.
\end{theorem}

This is Serre's third comparison theorem, with its uniqueness statement
proved using the second theorem. See \cite[\S~3, no.~12, Theorem~3,
p.~20; nos.~15--17, pp.~23--27]{C2AGBasic02GAGA}. In the proof of Lemma~8,
Serre explicitly credits Kodaira--Spencer for the dimension-stabilization
step (p.~26, footnote). The proper-scheme form is also stated in
\cite[Expos\'e~XII, Theorem~4.4, original pagination pp.~329--331]{C2AGBasic02SGA1XII}.

\begin{proposition}[The affine-line comparison cokernel]
\label{c2agbasic11:nonproper-cokernel}
For the affine line over \(\mathbf C\), the degree-zero comparison for the
structure sheaf is the inclusion
\[
  \mathbf C[z]\hookrightarrow \mathcal O(\mathbf C),
\]
where \(\mathcal O(\mathbf C)\) denotes the entire functions. Its algebraic
cokernel has complex vector-space dimension \(|\mathbf C|\). Thus the
projective comparison can fail on a nonproper variety.
\end{proposition}

We use Taylor coefficients for the upper bound and exponential cosets
for the lower bound. Differentiation first removes the polynomial;
the resulting finite system detects every possible linear relation.
The derivative-and-Vandermonde strategy has an explicit precedent
in \cite[Problem~4, p.~3]{c2basic11-kuan}, which treats real exponentials
over \(\mathbf R\). Here the same finite determinant works over \(\mathbf C\),
and differentiating away the polynomial proves independence in the
quotient itself. This source does not state the whole cokernel result.

\begin{proof}
Put \(\mathfrak c=|\mathbf C|\) and
\(V=\mathcal O(\mathbf C)/\mathbf C[z]\). An entire function is determined
by its Taylor coefficients, so
\[
 |\mathcal O(\mathbf C)|\leq |\mathbf C^{\mathbf N}|
   =(2^{\aleph_0})^{\aleph_0}=\mathfrak c,
 \qquad \dim_{\mathbf C}V\leq\mathfrak c.
\]
For the reverse inequality consider the cosets
\([e^{\lambda z}]\), with \(\lambda\in\mathbf C\setminus\{0\}\).
Suppose that distinct nonzero \(\lambda_1,\ldots,\lambda_m\) satisfy
\[
  \sum_{i=1}^m c_i e^{\lambda_i z}=P(z),\qquad P\in\mathbf C[z].
\]
Choose a positive integer \(N\) such that \(P^{(N)}=0\). After differentiating
\(N\) times, take a further \(j\) derivatives and evaluate at the origin,
for \(0\leq j<m\). This gives
\[
  \sum_{i=1}^m (c_i\lambda_i^N)\lambda_i^j=0
  \qquad (0\leq j<m).
\]
The Vandermonde determinant
\(\prod_{i<k}(\lambda_k-\lambda_i)\) is nonzero. Thus every
\(c_i\lambda_i^N\), and hence every \(c_i\), vanishes. The displayed cosets
form an independent family of cardinality \(\mathfrak c\), proving the
claimed equality.

\end{proof}

The conclusion is a failure on a nonproper example. It does not assert
that projectivity is necessary for coherent comparison: the proper form
appears in \cite[Expos\'e~XII, Theorems~4.2--4.4]{C2AGBasic02SGA1XII}.

\begin{proposition}[Factorization and the rational-function obstruction]
\label{c2agbasic11:factorization}
For a complex variety \(X\), an \(\mathcal O_X\)-module \(\mathcal F\), and
\(q\geq0\), the comparison map factors canonically as
\[
 H^q(X,\mathcal F)
 \longrightarrow H^q(X^{\mathrm{an}},a_X^{-1}\mathcal F)
 \longrightarrow H^q(X^{\mathrm{an}},\mathcal F^{\mathrm{an}}).
\]
The first arrow need not be an isomorphism. More precisely, let \(X\) be
irreducible and projective, assume \(q>0\) and \(b_q(X^{\mathrm{an}})>0\),
and put \(K=\mathbf C(X)\). The rational-function sheaf \(K\) is flasque on
the irreducible Zariski space \(X\), so \(H^q(X,K)=0\). Its inverse image
is the constant sheaf with value \(K\) on \(X^{\mathrm{an}}\), and
\[
 \dim_K H^q(X^{\mathrm{an}},a_X^{-1}K)=b_q(X^{\mathrm{an}}).
\]
\end{proposition}

\begin{proof}
The canonical homomorphism
\(a_X^{-1}\mathcal F\to a_X^*\mathcal F\) gives the second arrow.
The first comes from the inverse-image adjunction unit. At the derived
level their composite is
\[
 R\Gamma(X,\mathcal F)\longrightarrow
 R\Gamma(X^{\mathrm{an}},a_X^{-1}\mathcal F)\longrightarrow
 R\Gamma(X^{\mathrm{an}},a_X^*\mathcal F).
\]
Its adjoint is the unit used in the construction of
Proposition~\ref{c2agbasic10:cohomology-map}, by compatibility of the two
adjunctions. For the derived adjunction, see
\cite[Tag~079W, Lemma~20.28.1]{Stacks}.
This identifies the composite with the comparison map in every degree,
without a \v{C}ech-isomorphism assumption.

The rational-function example, including the Betti-number calculation,
is Serre's explicit obstruction in
\cite[\S~3, no.~12, Remark~2, p.~20]{C2AGBasic02GAGA}.
The sheaf \(K\) has value \(K\) on each nonempty Zariski open and identity
restriction maps; it is therefore flasque and is the constant Zariski
sheaf. Inverse image preserves constant sheaves. Serre's stated
calculation for the resulting constant sheaf gives the nonzero target.
No coherence of \(K\) is asserted.
\end{proof}

\begin{proposition}[Sheaf cohomological dimension of projective space]
\label{c2agbasic11:abelian-cohomological-dimension}
For every integer \(r\geq0\), the sheaf cohomological dimension of
\(\mathbf P^r(\mathbf C)\) is exactly \(2r\): for every sheaf
\(\mathcal A\) of abelian groups,
\[
 H^q(\mathbf P^r(\mathbf C),\mathcal A)=0\qquad(q>2r).
\]
For every nonzero abelian group \(A\), the constant sheaf \(\underline A\)
satisfies
\[
 H^{2r}(\mathbf P^r(\mathbf C),\underline A)\simeq A.
\]
\end{proposition}

We combine the covering-dimension argument with Serre's normalized
\v{C}ech method for the upper bound. For sharpness, Hatcher's cellular
calculation supplies a constant sheaf attaining the bound; the two
comparison theorems below connect these topological calculations with
derived sheaf cohomology.

\begin{proof}
The space is a compact Hausdorff real manifold of dimension \(2r\).
Its covering dimension is at most \(2r\) by
\cite[\S~4, Theorems~4.9 and~4.13, pp.~11--13]{c2basic11-robbin}.
Thus every open cover has a refinement whose nonempty intersections
involve at most \(2r+1\) distinct members. For such a cover the alternating
\v{C}ech complex, normalized to vanish on repeated indices, vanishes
above degree \(2r\), by the normalization and
cover-order argument of \cite[I, \S~3, no.~20, Proposition~2 and its
corollary, p.~214]{C2AGBasic02FAC}. These covers are cofinal. Taking the
direct limit and using the paracompact \v{C}ech-to-derived comparison
\cite[Theorem~1.2.21, p.~18]{c2basic11-banagl} proves the vanishing for
every abelian sheaf.

For the lower bound, comparison of constant-sheaf and singular
cohomology on manifolds is stated in
\cite[Chapter~5, \S~4.13, p.~147]{c2basic11-tennison}.
The cellular structure of \(\mathbf P^r(\mathbf C)\) has one cell in each
dimension \(0,2,\ldots,2r\)
\cite[Example~0.6, pp.~6--7]{Hatcher}.
Its cellular cochain complex with coefficients in \(A\) therefore has
\(A\) in each of those degrees, zero in odd degrees, and zero differentials.
Cellular cohomology computes singular cohomology with every abelian
coefficient group \cite[Theorem~3.5, p.~203]{Hatcher}.
The top group is consequently \(A\). For \(r=0\) the space is a point,
global sections are exact, and the same conclusion reads
\(H^0(\mathbf P^0(\mathbf C),\underline A)=A\).
\end{proof}

The normalization, comparison, and cellular methods just cited are the
inputs to this assembly. The coherent-sheaf bound used in
\cite[\S~3, no.~13, p.~21]{C2AGBasic02GAGA} alone does not supply the
assertion for every abelian sheaf.

\begin{lemma}[Comparison for the projective structure sheaf]
\label{c2agbasic11:structure-sheaf-comparison}
For every \(r\geq0\) and \(q\geq0\), the comparison map
\[
 H^q(\mathbf P^r_{\mathbf C},\mathcal O)
 \longrightarrow
 H^q(\mathbf P^r(\mathbf C),\mathcal O^{\mathrm{an}})
\]
is an isomorphism.
\end{lemma}

This is \cite[\S~3, no.~13, Lemma~4, pp.~20--21]{C2AGBasic02GAGA}.
Serre's proof invokes Dolbeault's theorem; the footnote on p.~21 reports
a different, unpublished proof by J.~Frenkel. These are attributions in
Serre's text, not claims of separate inspection of those works.

\begin{lemma}[Comparison for all projective twists]
\label{c2agbasic11:twist-comparison}
Let \(r\geq0\) and \(n\in\mathbf Z\). For every \(q\geq0\), the comparison map
\[
 H^q(\mathbf P^r_{\mathbf C},\mathcal O(n))
 \longrightarrow
 H^q(\mathbf P^r(\mathbf C),\mathcal O(n)^{\mathrm{an}})
\]
is an isomorphism.
\end{lemma}

See \cite[\S~3, no.~13, Lemma~5, p.~21]{C2AGBasic02GAGA}, where the
hyperplane exact sequence and the five lemma propagate the comparison
from the structure sheaf to every integer twist. The case \(r=0\) is
included there.

\begin{lemma}[Analytification and internal Hom]
\label{c2agbasic11:internal-hom}
Let \(X\) be a variety over \(\mathbf C\), and let \(\mathcal F,\mathcal G\)
be coherent \(\mathcal O_X\)-modules. There is a canonical isomorphism
\[
 \mathcal H\!om_{\mathcal O_X}(\mathcal F,\mathcal G)^{\mathrm{an}}
 \longrightarrow
 \mathcal H\!om_{\mathcal O_{X^{\mathrm{an}}}}
       (\mathcal F^{\mathrm{an}},\mathcal G^{\mathrm{an}}).
\]
\end{lemma}

\begin{proof}
The analytification morphism is flat by
Theorem~\ref{c2agbasic07:local-flat}, and a coherent module is locally finitely
presented. Apply the flat-pullback internal-Hom theorem
\cite[Tag~0C6I, Lemma~17.22.5]{Stacks}.
This is the local Hom/base-change method of
\cite[\S~3, no.~14, Lemma~6, p.~22; Appendix, Proposition~21,
pp.~35--36]{C2AGBasic02GAGA}. The generic ringed-space theorem makes
explicit that projectivity, present in the surrounding GAGA section,
is unnecessary for this local assertion.
\end{proof}

\begin{proposition}[Modules on a coherent closed analytic subspace]
\label{c2agbasic11:closed-analytic-modules}
Let \(i:Y\to X\) be a closed immersion of complex analytic spaces.
Assume that \(\mathcal O_X\), \(\mathcal O_Y\), and the defining ideal
\(\mathcal I=\ker(\mathcal O_X\to i_*\mathcal O_Y)\) are coherent.
Then \(i_*\) is exact and fully faithful on modules. It carries coherent
\(\mathcal O_Y\)-modules to coherent \(\mathcal O_X\)-modules, and its
essential image on coherent modules is precisely the coherent
\(\mathcal O_X\)-modules annihilated by \(\mathcal I\).
Moreover, for every \(\mathcal O_Y\)-module \(\mathcal M\) and \(q\geq0\),
\[
 H^q(Y,\mathcal M)\simeq H^q(X,i_*\mathcal M).
\]
\end{proposition}

\begin{proof}
For all modules, exactness, full faithfulness, and the description by
annihilation by \(\mathcal I\) are the closed-ringed-subspace theorem
\cite[Tag~08KS, Lemma~17.13.4]{Stacks}.
Write \(\mathcal B=i_*\mathcal O_Y=\mathcal O_X/\mathcal I\).
Extension by zero along a closed subspace preserves and reflects
coherence over the correspondingly extended sheaf of rings
\cite[I, \S~2, no.~17, Proposition~11, p.~212]{C2AGBasic02FAC}.
The quotient change-of-rings theorem identifies coherence over
\(\mathcal B\) with coherence over \(\mathcal O_X\)
\cite[I, \S~2, no.~16, Theorem~3, p.~211]{C2AGBasic02FAC}.
These two assertions give both directions of the coherent essential-image
claim. Finally, the closed-subspace cohomology theorem
\cite[Tag~02UV, Lemma~20.20.1]{Stacks} applies to the underlying
abelian sheaf of every \(\mathcal M\).
\end{proof}

The finite-type statement in Tag~01C4 is not, by itself, a coherence
theorem. The coherence argument here uses the two precise FAC results
just cited under the stated coherence assumptions.

\subsection{Twists, algebraization, and Hodge invariants}

\begin{lemma}[Reduction to projective space and uniqueness (Serre)]
\label{c3agbasic12:projective-reduction}
Let \(X\) be a projective algebraic variety over \(\mathbf C\).
For a coherent analytic module \(\mathcal M\) on \(X^{\mathrm{an}}\),
an algebraization consists of a coherent algebraic module \(\mathcal F\)
and an isomorphism \(\phi:\mathcal F^{\mathrm{an}}\xrightarrow{\sim}\mathcal M\).
Full faithfulness of analytification implies that any two such pairs
are uniquely isomorphic by an isomorphism compatible with their analytic
identifications. In particular, \(\mathcal F\) is unique up to isomorphism,
and every prescribed analytic isomorphism between two algebraizations
lifts uniquely to an algebraic isomorphism.
To prove that every coherent analytic module on every projective complex
variety admits an algebraization, it is enough to prove this existence
assertion for \(\mathbf P^r_{\mathbf C}\) for every \(r\geq0\).
\end{lemma}

\begin{proof}
This is Serre's reduction in
\cite[no.~15, pp.~23--24]{C2AGBasic02GAGA}, using his full faithfulness theorem
\cite[no.~12, Theorem~2, p.~19]{C2AGBasic02GAGA}.
We recall the step that retains the closed subspace structure.
For a closed immersion \(i:X\hookrightarrow\mathbf P^r_{\mathbf C}\)
with ideal \(\mathcal I\), we algebraize \(i^{\mathrm{an}}_*\mathcal M\)
on projective space as \(\mathcal G\).
The multiplication map \(\mathcal I\otimes\mathcal G\to\mathcal G\)
has zero analytification, so it is zero by faithfulness.
Thus \(\mathcal I\mathcal G=0\), and \(\mathcal G\) descends to a coherent
module on \(X\), as in \cite[no.~39, Proposition~3, p.~232]{C2AGBasic02FAC}.
Full faithfulness lifts the compatible analytic isomorphism between two
algebraizations and its inverse; their composites are identities by
faithfulness.
\end{proof}

\begin{definition}[Coherent analytic twists]
\label{c3agbasic12:analytic-twists}
Let \(X\) be a complex algebraic variety with a fixed invertible sheaf
\(\mathcal O_X(1)\), and put \(\mathcal O_X(n)=\mathcal O_X(1)^{\otimes n}\)
for \(n\in\mathbf Z\), using the dual for negative powers.
For a coherent analytic module \(\mathcal M\) on \(X^{\mathrm{an}}\) and
\(n\in\mathbf Z\), set
\[
\mathcal M(n)=
\mathcal M\otimes_{\mathcal O_{X^{\mathrm{an}}}}
\mathcal O_X(n)^{\mathrm{an}}.
\]
This is coherent, and the tensor compatibility of pullback gives the
canonical identity
\[
\mathcal F^{\mathrm{an}}(n)\cong\mathcal F(n)^{\mathrm{an}}
\]
for every coherent algebraic \(\mathcal F\).
\end{definition}

\begin{proof}
Serre defines the projective twists in
\cite[no.~16, p.~24]{C2AGBasic02GAGA}; the corresponding tensor identity is
\cite[no.~54, Proposition~2, p.~247]{C2AGBasic02FAC}.
For an arbitrary fixed invertible sheaf, we check coherence in local
trivializations. Writing \(\alpha:X^{\mathrm{an}}\to X\) for the morphism
of ringed spaces, associativity of tensor products identifies
\(\alpha^*\mathcal F\otimes\alpha^*\mathcal O_X(n)\) with
\(\alpha^*(\mathcal F\otimes\mathcal O_X(n))\).
No ampleness or projectivity assumption is needed for this construction.
\end{proof}

\begin{lemma}[Vanishing on the inductive hyperplane (Serre)]
\label{c3agbasic12:hyperplane-vanishing}
Let \(r\geq1\), let \(E\cong\mathbf P^{r-1}_{\mathbf C}\) be a hyperplane,
and let \(\mathcal A\) be a coherent analytic module on \(E^{\mathrm{an}}\).
Then there is an integer \(N\) such that
\[
H^q(E^{\mathrm{an}},\mathcal A(n))=0
\]
for every \(q>0\) and every \(n\geq N\).
\end{lemma}

\begin{proof}
This is \cite[no.~16, Lemma~7, p.~24]{C2AGBasic02GAGA}.
In Serre's induction, we algebraize \(\mathcal A\) in dimension \(r-1\),
apply cohomology comparison, and use algebraic Serre vanishing
\cite[no.~66, Theorem~2(b), p.~259]{C2AGBasic02FAC}.
The latter gives a single bound for all positive cohomological degrees.
When \(r=1\), the hyperplane is a point and these groups already vanish.
\end{proof}

\begin{lemma}[Global generation of analytic twists (Serre)]
\label{c3agbasic12:global-generation}
Let \(\mathcal M\) be a coherent analytic module on
\(X^{\mathrm{an}}=\mathbf P^r(\mathbf C)\). There is an integer \(n_0\) such
that \(\mathcal M(n)\) is generated by global sections for every \(n\geq n_0\).
\end{lemma}

\begin{proof}
We use Serre's hyperplane argument and compactness argument
\cite[no.~16, Lemma~8, pp.~24--27]{C2AGBasic02GAGA}.
The induction starts with projective space of dimension zero.
To see why torsion causes no difficulty, choose a hyperplane through a
given point and let \(\mathcal K\), \(\mathcal I\), and \(\mathcal Q\) be the
kernel, image, and cokernel of multiplication by its equation
\(\mathcal M(-1)\to\mathcal M\). The kernel and cokernel are coherent
modules on the hyperplane. Twisting the two resulting short exact
sequences gives, for large \(n\), surjections
\[
H^1(\mathcal M(n-1))\longrightarrow H^1(\mathcal I(n))
\longrightarrow H^1(\mathcal M(n)),
\]
using the vanishing of \(H^2(\mathcal K(n))\) and
\(H^1(\mathcal Q(n))\).
These are finite dimensional spaces. Their outer dimensions form an
eventually constant sequence, so both displayed maps are eventually
isomorphisms. The connecting homomorphism from
\(H^0(\mathcal Q(n))\) therefore vanishes. By induction, sufficiently
positive twists of \(\mathcal Q\) are generated on the hyperplane.
We lift these generators and apply Nakayama's lemma at the chosen point. The open
sets where a twist is generated increase with \(n\), since
\(\mathcal O(1)\) is globally generated. Compactness gives a uniform bound.

The finite dimensionality used here is the Cartan--Serre theorem for
arbitrary coherent analytic sheaves on a compact complex manifold
\cite[statement on p.~17-1 and proof in \S3, pp.~17-7--17-10]{Cartan17}.
It applies to the kernel and image sheaves even when they are not
locally free. Serre explicitly credits the earlier method of
Kodaira--Spencer in his note~(5), pp.~26--27, and reference~[12], p.~41
\cite{C2AGBasic02GAGA,KodairaSpencer1953}.
\end{proof}

\begin{proposition}[Hodge and Betti numbers under conjugation (Serre)]
\label{c3agbasic12:conjugate-hodge}
Let \(\sigma\) be a field automorphism of \(\mathbf C\) and let \(X\) be a
smooth projective complex variety. The conjugate \(X^\sigma\), obtained
by base change along \(\sigma\), has the same Hodge numbers \(h^{p,q}\)
and the same Betti numbers \(b_n\) as \(X\).
\end{proposition}

\begin{proof}
Serre proves the equality of the Hodge numbers term by term in the proof
of \cite[no.~18, Proposition~12, p.~28]{C2AGBasic02GAGA}; the proposition itself
states the equality of the Betti numbers.
We compare coherent cohomology of differential forms by conjugating
coefficients, and then apply the Hodge decomposition. The next statement
records the flat base change formulation over an arbitrary ground field.
\end{proof}

\begin{corollary}[Independence of the complex embedding]
\label{c3agbasic12:embedding-invariance}
Let \(V\) be a smooth projective variety over a field \(K\) admitting a
complex embedding. For every embedding \(\iota:K\hookrightarrow\mathbf C\),
put \(V_\iota=V\times_{\operatorname{Spec}K,\iota}\operatorname{Spec}\mathbf C\).
For every \(p,q\geq0\), its analytic Hodge number satisfies
\[
h^{p,q}(V_\iota^{\mathrm{an}})
=\dim_K H^q(V,\Omega^p_{V/K}).
\]
Consequently, for every \(n\geq0\), the Betti number
\(b_n(V_\iota^{\mathrm{an}})\) is independent of \(\iota\).
\end{corollary}

\begin{proof}
We combine flat base change with the analytic comparison theorems.
This gives the arbitrary field version of the number field corollary in
\cite[no.~18, p.~28]{C2AGBasic02GAGA}.
The calculation by a finite affine cover and flatness is Grothendieck's
base change argument
\cite[Proposition~1.4.15, pp.~92--94]{c2boundarymain:ega}; see also
\cite[Lemma~30.5.2, tag~02KH]{Stacks}.
Indeed, \(K\to\mathbf C\) is flat, \(V\) is quasi-compact and separated,
and \(\Omega^p_{V/K}\) is coherent and locally free. We choose a finite
affine cover of \(V\); its finite intersections are affine. The resulting
\v{C}ech complex computes coherent cohomology. Tensoring that complex
with the flat \(K\)-module \(\mathbf C\) commutes with its cohomology.
Compatibility of differentials with base change
\cite[Lemma~10.131.12, tag~00RV]{Stacks}, followed by exterior powers,
therefore gives
\[
H^q(V,\Omega^p_{V/K})\otimes_{K,\iota}\mathbf C
\simeq H^q(V_\iota,\Omega^p_{V_\iota/\mathbf C}).
\]
The space on the left before tensoring is finite dimensional over \(K\)
\cite[Lemma~30.16.1(3), tag~0B5T]{Stacks}.

The analytification \(V_\iota^{\mathrm{an}}\) is a compact complex
submanifold of projective space. Smoothness gives local holomorphic
coordinates, and compactness follows from a closed projective embedding;
see \cite[\S9.4 and Theorem~10.1.2, Corollary~10.1.3, pp.~63--69]{EHT2016}.
Restriction of the Fubini--Study form makes it K\"ahler. For example,
on an affine projective chart the local potential
\(\log(1+\sum_j|z_j|^2)\) has positive definite complex Hessian, and
the corresponding forms agree on overlaps.
In the smooth local coordinates, algebraic differential forms
analytify to the holomorphic differential forms.
Serre's cohomology comparison
\cite[no.~12, Theorem~1, pp.~19--20]{C2AGBasic02GAGA}
and the Dolbeault isomorphism
\cite[(1.3), p.~6]{Demailly2007}
identify the right hand side of the displayed base change isomorphism
with Dolbeault cohomology of bidegree \((p,q)\).
Taking dimensions proves the claimed formula for \(h^{p,q}\).

Finally, Hodge decomposition for the compact K\"ahler manifold
\(M=V_\iota^{\mathrm{an}}\)
\cite[(4.24)--(4.25), pp.~36--37]{Demailly2007} decomposes its de Rham
cohomology into Dolbeault cohomology groups. We spell out the comparison
with the topological Betti numbers. The Poincar\'e lemma gives the exact
resolution
\[
0\longrightarrow\underline{\mathbf C}
\longrightarrow\mathcal A_M^0\xrightarrow{d}\mathcal A_M^1
\xrightarrow{d}\mathcal A_M^2\longrightarrow\cdots,
\]
where \(\mathcal A_M^k\) is the sheaf of smooth complex-valued
differential forms of degree \(k\). These sheaves are fine and hence
acyclic on the paracompact Hausdorff manifold \(M\). Thus global sections
of this resolution compute both \(H^n(M,\underline{\mathbf C})\) and
\(H^n_{\mathrm{dR}}(M,\mathbf C)\). Since \(M\) is also locally
contractible, sheaf cohomology of the constant sheaf agrees with
singular cohomology; see \cite[Chapter~5, \S4.13,
pp.~146--147]{c2basic11-tennison}. Consequently,
\[
H^n_{\mathrm{dR}}(M,\mathbf C)
\simeq H^n(M,\underline{\mathbf C})
\simeq H^n_{\mathrm{sing}}(M,\mathbf C),
\]
so taking dimensions in the Hodge decomposition gives
\[
b_n(V_\iota^{\mathrm{an}})
=\sum_{p+q=n}h^{p,q}(V_\iota^{\mathrm{an}})
=\sum_{p+q=n}\dim_K H^q(V,\Omega^p_{V/K}),
\]
which is independent of \(\iota\).
\end{proof}

\begin{remark}[Conjugation and topology]
\label{c3agbasic12:conjugate-topology}
For an elliptic curve, conjugation can change its \(j\)-invariant and
analytic isomorphism class. In GAGA Serre asked whether conjugate
smooth projective varieties were always homeomorphic. His 1964
examples have nonisomorphic discrete fundamental groups and answer
the question negatively.
\end{remark}

For the first assertion, we may choose an elliptic curve with
\(j\)-invariant \(i\). Complex conjugation changes that invariant to \(-i\).
The existence of a curve with any prescribed invariant and the
classification by that invariant are recalled in
\cite[II, Theorem~2.1(c) and Remark~2.3, pp.~50--51]{MilneEC2020}.
An analytic isomorphism would give an algebraic isomorphism by GAGA
\cite[no.~19, Proposition~15, pp.~29--30]{C2AGBasic02GAGA}, and after translating
the image of the origin would give an isomorphism of elliptic curves,
contradicting their distinct invariants.
Serre's question and his genus one observation appear in
\cite[no.~18, final remark, p.~29]{C2AGBasic02GAGA}.
For the later counterexamples we cite Shimada's explicit account of
Serre's 1964 result \cite[\S2, p.~4]{ShimadaConjugate2007}, which states
the failure of isomorphism of the ordinary topological fundamental
groups. A homeomorphism would induce an isomorphism of those groups.

\begin{theorem}[Closed reduced analytic subspaces (Chow--Serre)]
\label{c3agbasic12:chow-subspaces}
Let \(X\) be a projective algebraic variety over \(\mathbf C\). Every closed reduced
analytic subspace \(Y\subset X^{\mathrm{an}}\) is the analytification of a unique
closed reduced subscheme of \(X\).
\end{theorem}

\begin{proof}
Serre states and proves the classical Chow theorem in
\cite[no.~19, Proposition~13, p.~29]{C2AGBasic02GAGA}.
For the embedded subspace formulation we use coherent ideals. This
method also occurs in Raynaud's exposition of Grothendieck's notes,
\cite[Expos\'e~XII, proof of Corollary~4.5, pp.~331--332]{C2AGBasic02SGA1XII}.
We algebraize the coherent analytic ideal \(\mathcal J\) of \(Y\) as a
coherent module \(\mathcal E\). Full faithfulness lifts
\(\mathcal J\hookrightarrow\mathcal O_{X^{\mathrm{an}}}\) to a morphism
\(\mathcal E\to\mathcal O_X\). Exactness and faithfulness of
analytification make this morphism injective
\cite[no.~9, Proposition~10, p.~17; no.~12, Theorems~2--3,
pp.~19--20]{C2AGBasic02GAGA}.
Its image \(\mathcal I\) is a coherent ideal, with
\[
\mathcal I^{\mathrm{an}}=\mathcal J,\qquad
(\mathcal O_X/\mathcal I)^{\mathrm{an}}
\simeq\mathcal O_{X^{\mathrm{an}}}/\mathcal J.
\]
The closed subscheme \(Z=V(\mathcal I)\) therefore analytifies to \(Y\)
with its embedded analytic structure.

We check reducedness using the faithfully flat maps of local rings at
complex points. They give injections
\(\mathcal O_{Z,x}\to\mathcal O_{Z^{\mathrm{an}},x}\).
Since the target is reduced, every nilpotent in the source is zero.
The nilradical of the noetherian scheme \(Z\) is coherent; if nonzero,
its support would contain a closed point. Such points have residue field
\(\mathbf C\), so the preceding local argument excludes this possibility.
This is the reducedness comparison recorded in
\cite[Expos\'e~XII, Proposition~2.1(vii), pp.~316--317]{C2AGBasic02SGA1XII}.
Finally, two coherent ideals with the same analytic ideal are identified
by full faithfulness, compatibly with their inclusions in \(\mathcal O_X\).
Their images are equal, proving uniqueness of the closed subscheme.
\end{proof}

\subsection{Compact analytic subspaces and principal bundles}

For statements about varieties, we retain Serre's convention: a complex
algebraic variety is reduced, separated and of finite type, and need not
be irreducible or nonsingular. The separatedness axiom is explicit in
\cite[no.~34]{C2AGBasic02FAC}, to which
\cite[\S2, no.~5]{C2AGBasic02GAGA} refers. The first proposition below
instead concerns schemes and retains their possibly nonreduced structures.
Principal bundles in this subsection are locally trivial for the stated
topology, and their morphisms are equivariant morphisms over the base.

\begin{proposition}[Algebraization with compact support]
\label{c3agbasic13:compact-subspace}
Let \(X\) be a separated scheme of finite type over \(\mathbf C\).
Every closed analytic subspace \(Y\subset X^{\mathrm{an}}\) with compact
underlying space is the analytification of a unique closed subscheme
\(Z\subset X\). This equality retains the entire possibly nonreduced
structure of \(Y\). For reduced analytic subsets, it recovers Serre's
compact-subset theorem.
\end{proposition}

\begin{proof}
\emph{Outline.} We compactify \(X\), extend the defining ideal by the unit
ideal away from its compact support, and apply coherent GAGA on the proper
compactification. We then exclude algebraic support on the boundary and
check uniqueness by faithful flatness at closed points. This combines
Nagata compactification with proper GAGA; the reduced precedent is
\cite[\S4, no.~19, Proposition~14]{C2AGBasic02GAGA}.

By Nagata compactification, we choose an open immersion \(X\hookrightarrow B\)
with \(B\) proper over \(\mathbf C\)
\cite[Tag~0F41]{Stacks}. Put \(C=|Y|\). Since \(B^{\mathrm{an}}\) is
Hausdorff, the compact subset \(C\) is closed in \(B^{\mathrm{an}}\).
On the open cover
\[
 B^{\mathrm{an}}=X^{\mathrm{an}}\cup(B^{\mathrm{an}}\setminus C)
\]
we glue the coherent defining ideal \(\mathcal I_Y\) to the unit ideal.
These ideals agree on \(X^{\mathrm{an}}\setminus C\), so this gives a
coherent ideal \(\mathcal J\subset\mathcal O_{B^{\mathrm{an}}}\).

Proper coherent GAGA algebraizes both \(\mathcal J\) and its inclusion
in \(\mathcal O_{B^{\mathrm{an}}}\)
\cite[Expos\'e~XII, Theorem~4.4, pp.~329--331]{C2AGBasic02SGA1XII}.
Analytification is exact and faithful on coherent modules
\cite[Expos\'e~XII, 1.3.1]{C2AGBasic02SGA1XII}; hence the algebraized map
is injective. Its image is an ideal \(\mathcal I\subset\mathcal O_B\),
and the closed subscheme \(\overline Z\) defined by \(\mathcal I\) has
analytification equal to the extension of \(Y\) just constructed.

If the support of \(\mathcal O_B/\mathcal I\) met \(B\setminus X\),
their nonempty closed intersection would contain a closed complex point.
At that point faithful flatness of the algebraic-to-analytic local-ring
map would detect a nonzero analytic quotient, contrary to its support
being \(C\subset X^{\mathrm{an}}\). Thus \(\overline Z\) lies in \(X\)
and gives the required \(Z\).

Finally, suppose that two coherent ideals \(\mathcal I_1,\mathcal I_2\)
on \(X\) have the same analytic extension. Faithful flatness at each
closed point makes both coherent quotients
\((\mathcal I_1+\mathcal I_2)/\mathcal I_i\) vanish there. A nonzero
coherent module on a finite-type complex scheme has a closed point in
its support. Both quotients therefore vanish, and the ideals coincide.
We have algebraized the ideal itself throughout, rather than only its
radical, so all nilpotents are retained.
\end{proof}

\begin{proposition}[Holomorphic maps from a proper variety]
\label{c3agbasic13:proper-maps}
Let \(X\) be a proper algebraic variety over \(\mathbf C\), and let
\(Y\) be an algebraic variety over \(\mathbf C\). Every holomorphic map
\[
 f:X^{\mathrm{an}}\longrightarrow Y^{\mathrm{an}}
\]
is the analytification of a unique morphism \(X\to Y\).
\end{proposition}

\begin{proof}
We use Serre's graph method
\cite[\S4, no.~19, Proposition~15]{C2AGBasic02GAGA}.
The graph \(\Gamma_f\) is a closed analytic subspace of
\((X\times_{\mathbf C}Y)^{\mathrm{an}}\) and has compact underlying
space. Proposition~\ref{c3agbasic13:compact-subspace} algebraizes it as
a closed subscheme \(\Gamma\subset X\times_{\mathbf C}Y\).
The first projection \(p:\Gamma\to X\) becomes an analytic isomorphism;
therefore \(p\) is an isomorphism by
\cite[Expos\'e~XII, Proposition~3.1(ix)]{C2AGBasic02SGA1XII}.
We obtain the required morphism by composing \(p^{-1}\) with the second
projection. The uniqueness of the algebraized graph gives uniqueness
of the morphism. We use properness of \(X\), with no projectivity
assumption and no properness assumption on \(Y\).
\end{proof}

\begin{corollary}[Uniqueness of a compact algebraization]
\label{c3agbasic13:unique-algebraization}
A compact reduced analytic space admits at most one algebraic-variety
structure: any analytic isomorphism between two algebraizations is the
analytification of a unique algebraic isomorphism.
\end{corollary}

\begin{proof}
We first note that both algebraizations are proper, since their
analytifications are compact
\cite[\S2, no.~7, Proposition~6]{C2AGBasic02GAGA}; equivalently we may use
\cite[Expos\'e~XII, Proposition~3.2(v)]{C2AGBasic02SGA1XII}.
We apply Proposition~\ref{c3agbasic13:proper-maps} to the analytic
isomorphism and its inverse. Uniqueness identifies both compositions
with the identity. This is Serre's corollary to Proposition~15 and
asserts uniqueness among algebraizations that exist, not their existence.
\end{proof}

\begin{definition}[Analytification of principal bundles]
\label{c3agbasic13:bundle-map}
Let \(G\) be any algebraic group over \(\mathbf C\), and let \(X\) be
an algebraic variety over \(\mathbf C\). We write
\(H^1_{\mathrm{Zar}}(X,G)\) for the pointed set of isomorphism classes
of Zariski locally trivial principal \(G\)-bundles, and
\(H^1_{\mathrm{an}}(X^{\mathrm{an}},G^{\mathrm{an}})\) for the pointed
set of isomorphism classes of holomorphically locally trivial principal
\(G^{\mathrm{an}}\)-bundles. Analytification defines a map
\[
 \varepsilon_G:H^1_{\mathrm{Zar}}(X,G)
 \longrightarrow H^1_{\mathrm{an}}(X^{\mathrm{an}},G^{\mathrm{an}}).
\]
We use the torsor interpretation of first cohomology; see
\cite[Tag~03AG, Section~21.4]{Stacks}.
\end{definition}

\begin{proof}
We analytify a Zariski trivializing cover and its transition functions.
The cocycle equations remain valid on the resulting analytic open cover.
A change of trivialization gives the corresponding analytic coboundary,
so we obtain a map on isomorphism classes which preserves the trivial
bundle. This is the comparison map of
\cite[\S4, no.~20, pp.~30--31]{C2AGBasic02GAGA}.
\end{proof}

\begin{proposition}[Faithfulness for principal bundles]
\label{c3agbasic13:bundle-injective}
If \(X\) is a proper algebraic variety over \(\mathbf C\), then
\(\varepsilon_G\) is injective for every algebraic group \(G\).
More precisely, every \(G^{\mathrm{an}}\)-equivariant analytic isomorphism
over \(X^{\mathrm{an}}\) between the analytifications of two algebraic
principal \(G\)-bundles over \(X\) is the analytification of an algebraic
\(G\)-equivariant isomorphism over \(X\).
\end{proposition}

\begin{proof}
We follow the associated-isomorphism-bundle construction in
\cite[\S4, no.~20, Proposition~16 and its proof]{C2AGBasic02GAGA}.
For bundles \(P,P'\), we form
\(I=\operatorname{Isom}_G(P,P')\). On a common Zariski trivializing
cover, \(I\) is a copy of \(G\) over each open set, and the changes of
trivialization act by left and right multiplication. We can therefore
glue these copies to a separated finite-type variety over \(X\), whose
sections are exactly the equivariant bundle isomorphisms.
This construction does not require \(G\) to be affine or connected.

The given analytic isomorphism determines a holomorphic section of
\(I^{\mathrm{an}}\to X^{\mathrm{an}}\). By
Proposition~\ref{c3agbasic13:proper-maps} we algebraize that section as
a morphism \(s:X\to I\). Its composition with \(I\to X\) has
analytification equal to the identity, so the uniqueness in the same
proposition makes it the identity algebraically. The resulting section
gives the required isomorphism of principal bundles over \(X\).
\end{proof}

\begin{proposition}[Additive bundles and coherent cohomology]
\label{c3agbasic13:additive-bundles}
If \(X\) is a projective algebraic variety over \(\mathbf C\) and
\(G=\mathbf G_a\), then \(\varepsilon_G\) is bijective.
\end{proposition}

\begin{proof}
We identify additive principal bundles with torsors for
\(\mathcal O_X\), and analytic additive bundles with torsors for
\(\mathcal O_{X^{\mathrm{an}}}\). Their isomorphism classes are
\(H^1(X,\mathcal O_X)\) and
\(H^1(X^{\mathrm{an}},\mathcal O_{X^{\mathrm{an}}})\), respectively
\cite[Tag~02FQ]{Stacks}. Under these natural identifications,
\(\varepsilon_{\mathbf G_a}\) is the coherent-cohomology comparison
isomorphism. This is Serre's Proposition~17, deduced from his Theorem~1
\cite[\S4, no.~20]{C2AGBasic02GAGA}.
The proper-scheme comparison is also stated in
\cite[Expos\'e~XII, Corollary~4.3, p.~329]{C2AGBasic02SGA1XII}.
\end{proof}

\begin{proposition}[General linear bundles]
\label{c3agbasic13:linear-bundles}
If \(X\) is a projective algebraic variety over \(\mathbf C\) and
\(G=\mathrm{GL}_n\), then \(\varepsilon_G\) is bijective.
\end{proposition}

\begin{proof}
\emph{Outline.} We algebraize the locally free analytic sheaf associated
with the bundle, descend its rank and local freeness at closed points,
and take its algebraic frame bundle. This is the proof of
\cite[\S4, no.~20, Proposition~18]{C2AGBasic02GAGA}.

Let \(\mathcal E\) be the rank-\(n\) locally free analytic sheaf of the
given bundle. Coherent GAGA gives a coherent algebraic module
\(\mathcal F\) with \(\mathcal F^{\mathrm{an}}\simeq\mathcal E\).
Fix a closed point \(x\). The local map
\[
 A=\mathcal O_{X,x}\longrightarrow
 B=\mathcal O_{X^{\mathrm{an}},x}
\]
is faithfully flat and has residue field \(\mathbf C\) on both sides,
and \(\mathcal F_x\otimes_A B\simeq B^n\).
Finite projectivity descends along this map, and a finite projective
module over a local ring is free
\cite[Tags~058S and~0593]{Stacks}. Faithful base change fixes its rank
as \(n\).

We can also see this descent directly as in
\cite[Appendix, Proposition~30, pp.~40--41]{C2AGBasic02GAGA}.
We lift a residue-field basis to \(n\) generators of \(\mathcal F_x\).
Nakayama's lemma gives a surjection \(A^n\to\mathcal F_x\).
After tensoring with \(B\), its reduction modulo the maximal ideal is
an isomorphism between two \(n\)-dimensional spaces; the resulting
endomorphism of \(B^n\) is therefore invertible. Flatness and
faithfulness then force the original kernel to be zero.

Since \(\mathcal F\) is coherent, being locally free of rank \(n\)
holds on an open neighborhood of each such \(x\). The complement of
the union of these neighborhoods is closed and has no closed complex
point, so it is empty. Thus \(\mathcal F\) is locally free of rank
\(n\) everywhere. Its frame bundle algebraizes the given analytic
principal bundle. Proposition~\ref{c3agbasic13:bundle-injective}
supplies injectivity.
\end{proof}

\begin{remark}[The Picard comparison and Serre's historical remarks]
\label{c3agbasic13:picard}
For a projective complex algebraic variety \(X\), the case \(n=1\)
of Proposition~\ref{c3agbasic13:linear-bundles} gives an isomorphism
\[
 \operatorname{Pic}(X)\xrightarrow{\sim}
 \operatorname{Pic}(X^{\mathrm{an}}).
\]
In his first remark after Proposition~18, Serre expresses this on a
normal variety in terms of classes of divisors locally linearly
equivalent to zero and attributes the earlier nonsingular case to
Kodaira--Spencer. Those historical qualifications are not additional
hypotheses on the Picard comparison here. In his second remark he states
that Proposition~18 also extends Kodaira's Theorems~7 and~8 to arbitrary
projective varieties, which may have singularities, without developing
those applications
\cite[\S4, no.~20, remarks~1--2, p.~32]{C2AGBasic02GAGA}.
\end{remark}

\begin{proof}
We identify principal \(\mathbf G_m\)-bundles with invertible sheaves
by taking frames. Analytification respects this identification and
tensor products, so the bijection is a group isomorphism. We retain
Serre's two historical remarks at exactly their stated scope; we do
not replace the divisor classes in his normal-variety formulation by
the entire Weil divisor class group.
\end{proof}

\subsection{Reduction of structure group and rational sections}

We continue with complex algebraic varieties in Serre's sense and with
principal bundles locally trivial in the stated topology. Thus
\(H^1_{\mathrm{Zar}}(X,G)\) classifies algebraic principal \(G\)-bundles,
and \(H^1_{\mathrm{an}}(X^{\mathrm{an}},G^{\mathrm{an}})\) classifies
holomorphic principal \(G^{\mathrm{an}}\)-bundles. We use Grothendieck's
reduction argument as published by Serre, followed by Serre's comparison
for groups satisfying the rational-section condition.

\begin{proposition}[Algebraization of a reduction]
\label{c3agbasic14:reduction}
Let \(H\subset G\) be algebraic groups over \(\mathbf C\). Assume that
\(G/H\) exists as an algebraic variety and that \(G\to G/H\) has a
rational section. Let \(X\) be a proper algebraic variety over
\(\mathbf C\), and let \(P\) be a holomorphic principal
\(H^{\mathrm{an}}\)-bundle on \(X^{\mathrm{an}}\). Then \(P\) is
algebraizable if and only if its extension of structure group
\[
 P\times^{H^{\mathrm{an}}}G^{\mathrm{an}}
\]
is algebraizable as a principal \(G^{\mathrm{an}}\)-bundle.
\end{proposition}

This is \cite[\S4, no.~20, Proposition~19, pp.~32--33]{C2AGBasic02GAGA}.
Serre explicitly credits both the proposition and its proof to
A.~Grothendieck.

\begin{proof}
\emph{Outline.} We express the reduction as a section of an associated
homogeneous-space bundle, algebraize that section by properness, and
pull back the principal \(H\)-bundle. This is Grothendieck's argument
in the cited proposition.

A rational section of \(G\to G/H\) is regular on a nonempty open set.
Its translates supply sections near every complex point of \(G/H\):
if \(s\) is defined on \(U\), the translated section on \(gU\) sends
\(y\) to \(g s(g^{-1}y)\). These opens cover the variety, since a
nonempty closed complement would contain a complex point. Consequently
\(G\to G/H\) is a Zariski locally trivial principal \(H\)-bundle.
Extension of structure group proves the forward implication.

For the converse, choose an algebraic principal \(G\)-bundle \(Q\)
whose analytification is the given extension. Form the algebraic bundle
\(E=Q\times^G(G/H)\). The analytic reduction determines a holomorphic
section \(s:X^{\mathrm{an}}\to E^{\mathrm{an}}\).
Proposition~\ref{c3agbasic13:proper-maps} makes \(s\) algebraic.
The bundle \(Q\to E\) is a Zariski locally trivial principal
\(H\)-bundle, as we check on a trivializing cover of \(Q\to X\).
We pull it back along the algebraic section. Its analytification is
the original reduction \(P\), which proves the converse.
\end{proof}

\begin{definition}[The rational-section condition]
\label{c3agbasic14:rational-condition}
A closed algebraic subgroup \(G\subset\mathrm{GL}_n\) over
\(\mathbf C\) satisfies \(\mathrm{(R)}\) if the quotient
\(\mathrm{GL}_n/G\) exists as an algebraic variety and the projection
\[
 \mathrm{GL}_n\longrightarrow\mathrm{GL}_n/G
\]
has a rational section.
\end{definition}

We retain Serre's condition \(\mathrm{(R)}\)
\cite[\S4, no.~20, Proposition~20, pp.~33--34]{C2AGBasic02GAGA}.
The translation argument above shows that it is equivalent to Zariski
local triviality of this projection. Conversely, a nonempty trivializing
open in the irreducible quotient contains its generic point and gives a
rational section. Serre states this equivalence again in
\cite[\S4.3, Theorem~2, p.~24]{Serre1958EspacesFibres}.

\begin{proposition}[Projective GAGA under the rational-section condition]
\label{c3agbasic14:bundle-comparison}
Let \(G\subset\mathrm{GL}_n\) satisfy \(\mathrm{(R)}\). For every
projective algebraic variety \(X\) over \(\mathbf C\), the map
\[
 \varepsilon_G:H^1_{\mathrm{Zar}}(X,G)
 \longrightarrow H^1_{\mathrm{an}}(X^{\mathrm{an}},G^{\mathrm{an}})
\]
is bijective.
\end{proposition}

This is Serre's Proposition~20
\cite[\S4, no.~20, pp.~33--34]{C2AGBasic02GAGA}.
We extend an analytic \(G\)-bundle to \(\mathrm{GL}_n\), algebraize
the resulting vector bundle by
Proposition~\ref{c3agbasic13:linear-bundles}, and apply
Proposition~\ref{c3agbasic14:reduction} to its reduction to \(G\).
This proves surjectivity. Injectivity is
Proposition~\ref{c3agbasic13:bundle-injective}.

\begin{example}[A finite solvable subgroup]
\label{c3agbasic14:finite-solvable}
For every integer \(d>1\), the group \(\mu_d\) of complex \(d\)th
roots of unity is a solvable closed subgroup of \(\mathbf G_m\), but
\(\mathbf G_m\to\mathbf G_m/\mu_d\) has no rational section.
\end{example}

This is a special case of Serre's criterion: a subgroup of a general
linear group admitting such a section must be special, hence connected
\cite[\S\S4.1--4.3, Theorems~1--2, pp.~21--25]{Serre1958EspacesFibres}.
We can also check the obstruction directly. The quotient has coordinate
\(t=z^d\), since
\(\mathbf C[z,z^{-1}]^{\mu_d}=\mathbf C[z^d,z^{-d}]\); compare
\cite[Lemma~1, p.~130]{Rosenlicht1967} for the finite-subgroup quotient.
A rational section would give \(f\in\mathbf C(t)^\times\) with
\(f^d=t\). The order at zero would then satisfy
\(d\operatorname{ord}_0(f)=1\), which is impossible.

\begin{proposition}[Three classes with rational sections]
\label{c3agbasic14:positive-examples}
Over \(\mathbf C\), the projection
\(\mathrm{GL}_n\to\mathrm{GL}_n/H\) has a rational section in each
of the following cases: \(H\) is a connected solvable closed subgroup;
\(H=\mathrm{SL}_n\); or \(n=2m\) and \(H=\mathrm{Sp}_{2m}\) in its
standard representation. A finite solvable subgroup need not have this
property, as \(\mu_d\subset\mathbf G_m\), \(d>1\), shows.

In GAGA, \S4, no.~20, Serre also recorded failure of \(\mathrm{(R)}\)
for \(\mathrm{SO}_n\), \(n\geq3\), and at that time asked about
simply connected semisimple groups and about the analytic comparison
map for \(\mathrm{SO}_n\).
\end{proposition}

\begin{proof}
We use the three examples in
\cite[\S4.4, Proposition~14 and examples (b)--(d), pp.~25--26]
{Serre1958EspacesFibres}, together with its rational-section criterion,
Theorem~2. For the connected solvable case, Serre credits Rosenlicht:
a connected solvable linear group is built by successive extensions
of \(\mathbf G_a\) and \(\mathbf G_m\), and specialness is preserved
under extensions by Lemma~6. Rosenlicht's later open account also states
the rational-cross-section theorem with the connectedness qualification
\cite[p.~129]{Rosenlicht1967}.

For \(\mathrm{SL}_n\), we identify the quotient with \(\mathbf G_m\)
by the determinant and use
\(t\mapsto\operatorname{diag}(t,1,\ldots,1)\).
For \(\mathrm{Sp}_{2m}\), the quotient parametrizes nondegenerate
alternating forms. Over its function field we choose two vectors with
nonzero pairing and rescale one so that the pairing is one. Their span
has a nondegenerate orthogonal complement. Induction gives a symplectic
basis over that field and hence a rational section. This is the
alternating-form argument in Serre's example (c), also given in
\cite[\S4, no.~20, p.~34]{C2AGBasic02GAGA}.
The finite counterexample was just checked.
\end{proof}

We preserve the final sentences of the proposition as historical
statements from \cite[\S4, no.~20, p.~34]{C2AGBasic02GAGA}.
In particular, we do not leave the simply connected conjecture undated:
Serre explicitly reports that \(\mathrm{Spin}(n)\), \(n\geq7\),
contradicts it in \cite[\S4.4(d), p.~26]{Serre1958EspacesFibres}, where
he attributes the classification of special semisimple groups to
Grothendieck. The historical question about the analytic comparison
for \(\mathrm{SO}_n\) is retained as Serre's question at the time.
\space
\setcounter{chapter}{3}
\chapter[Divisors and meromorphic functions]{Coherent modules, divisors and meromorphic functions}
\label{ch:divisors-and-meromorphic-functions}
\label{chap:meromorphic}
\noindent\textit{Methods: localization of sheaves, saturation of denominators, and affine rings with a finite-support ideal.}

\section{Prescribed meromorphic stalks}

The sheaf of meromorphic functions is obtained by inverting sections that
are nonzerodivisors at every point of their domain. Regularity of a germ
need not persist on a neighborhood. This distinction is the correction in
L\^e D\~ung Tr\'ang's letter of 11 January 1968, Montpellier cote~23,
scans~45--47, to EGA~IV, 20.1.3--4, pp.~227--228.
Kleiman's \emph{Misconceptions about \(K_X\)} (1979), pp.~203--206,
especially p.~204, gives the corresponding stalk phenomenon.
The definitions and the standard sufficient conditions are also recorded
in the Stacks Project, Tags \href{https://stacks.math.columbia.edu/tag/01WZ}{01WZ},
\href{https://stacks.math.columbia.edu/tag/01X2}{01X2},
\href{https://stacks.math.columbia.edu/tag/01X3}{01X3} and
\href{https://stacks.math.columbia.edu/tag/02OV}{02OV}.
The construction below gives every possible stalk with its prescribed
inclusion of the local ring; the subsequent criterion identifies exactly
when the full local total quotient ring occurs everywhere.

For a ring \(A\), let \(\operatorname{Reg}(A)\) be its multiplicative
set of nonzerodivisors and write \(Q(A)=\operatorname{Reg}(A)^{-1}A\).
For a point \(x\in X\), put \(A=\mathcal O_{X,x}\), and let \(T_x\)
be the germs represented by a section regular at every point of some
neighborhood of \(x\). Directly from sheaf localization,
\[
 \mathcal K_{X,x}=T_x^{-1}A\subset Q(A).
\]
The set \(T_x\) contains the units and is saturated: if a product of
two germs has a neighborhood-regular representative, shrink until its
representatives agree with that product; each factor is then regular.
Consequently
\[
 T_x=\{a\in A:a/1\in(T_x^{-1}A)^\times\}.
\]
Indeed, if \(a\) becomes a unit, write its inverse as \(b/t\).
Cancellation of a regular denominator gives \(ab=t\), and saturation
gives \(a\in T_x\).

\begin{theorem}[Realization of a meromorphic stalk]
\label{thm:meromorphic-realization}
Let \((A,\mathfrak m)\) be a nonzero local ring. The subrings of
\(Q(A)\) that occur as \(\mathcal K_{X,x}\), with
\(\mathcal O_{X,x}=A\) and the given inclusion of \(A\), are precisely
\(S^{-1}A\) for multiplicative subsets \(S\subset\operatorname{Reg}(A)\).
Every such localization is realized at a closed point of an affine
scheme containing a closed copy of \(\operatorname{Spec}A\) with all
its local rings unchanged. Every point outside that copy is open and
closed and has a field as its local ring. If \(A\) is reduced, the
realizing scheme can be chosen reduced.
\end{theorem}

\paragraph{Proof idea.}
Add infinitely many field-valued tests for each prime disjoint from
\(S\). A neighborhood of the distinguished point omits only finitely
many tests. A proposed denominator therefore survives near the point
exactly when it becomes a unit in \(S^{-1}A\).

\begin{proof}
The necessary localization form follows from the preceding formula.
For the converse, put
\[
 \Sigma=\{\mathfrak p\in\operatorname{Spec}A:
                  \mathfrak p\cap S=\varnothing\},\qquad
 I=\Sigma\times\mathbf N.
\]
For \(i=(\mathfrak p,n)\), let \(K_i=\operatorname{Frac}(A/\mathfrak p)\)
and denote the canonical map by \(\phi_i:A\to K_i\).
Inside \(A\times\prod_{i\in I}K_i\), take the subring
\[
 B=\left\{\left(a,(\phi_i(a)+u_i)_i\right):
           a\in A,\ (u_i)_i\in\bigoplus_{i\in I}K_i\right\}.
\]
The finite-support condition is preserved by multiplication.
Projection onto \(A\) is a split quotient, with kernel
\(J=\bigoplus_iK_i\). Let \(e_i\in J\) be the coordinate idempotent.
Thus \(X=\operatorname{Spec}B\) contains the closed subscheme
\(V(J)=\operatorname{Spec}A\).

If \(\mathfrak q\) is the inverse image of a prime \(\mathfrak p\subset A\),
then \(e_i\in\mathfrak q\) and \(1-e_i\notin\mathfrak q\).
Every finite-support element of \(J\) vanishes in \(B_{\mathfrak q}\),
so \(B_{\mathfrak q}=A_{\mathfrak p}\). In particular the point \(x\)
above \(\mathfrak m\) is closed and has local ring \(A\).
A prime outside \(V(J)\) omits some \(e_i\), and
\(B_{e_i}=K_i\). Hence the other points are precisely the field points
\(y_i=D(e_i)=V(1-e_i)\), each open and closed.

A basic neighborhood \(D(b)\) of \(x\) has an element
\(b=(t,(\phi_i(t)+v_i)_i)\) with \(t\notin\mathfrak m\).
The element \(t\) is a unit, and \(v\) has finite support.
Therefore this neighborhood contains all but finitely many of the
points \(y_i\).

Let \(S^{\mathrm{sat}}=\{a\in A:a/1\in(S^{-1}A)^\times\}\).
For \(a\in S^{\mathrm{sat}}\), there are \(b\in A\) and \(s\in S\)
with \(ab=s\): the localization map is injective, so the usual
localized identity may be cancelled. It follows that \(a\) is regular
in \(A\) and avoids every prime in \(\Sigma\). Its diagonal lift is
regular in \(B\), both on the closed copy and at every field point.
Thus \(S^{\mathrm{sat}}\subset T_x\).

Conversely, let \(a\in\operatorname{Reg}(A)\) be a nonunit in
\(S^{-1}A\). A maximal ideal of that localization containing \(a/1\)
contracts to a prime \(\mathfrak p\in\Sigma\) containing \(a\).
The diagonal lift of \(a\) vanishes at every \(y_{(\mathfrak p,n)}\).
Every neighborhood of \(x\) contains one of these infinitely many
points. Any representative of the germ \(a\) agrees with its
diagonal lift after shrinking, and so cannot be regular on a
neighborhood. Therefore \(T_x=S^{\mathrm{sat}}\), and
\(\mathcal K_{X,x}=S^{-1}A\) inside \(Q(A)\).
Finally, if \(A\) is reduced, the ambient product of \(A\) and fields
is reduced, and so is its subring \(B\).
\end{proof}

The infinitude of the test set cannot be suppressed. A finite total
family of added field points can be removed by one neighborhood,
leaving the full total quotient ring. For example, with
\(A=\mathbf Z_{(p)}\) and \(S=\{1\}\), infinitely many copies of its
residue-field point prevent the regular germ \(p\) from becoming a
neighborhood denominator. The stalk is \(A\), rather than
\(Q(A)=\mathbf Q\).

\begin{theorem}[The closed-support criterion]
\label{thm:meromorphic-support}
For \(X=\operatorname{Spec}R\), the equalities
\(\mathcal K_{X,x}=Q(\mathcal O_{X,x})\) at every point hold if and
only if \(\operatorname{Supp}_R(0:_Ra)\) is closed for every
\(a\in R\). In particular they hold when every principal annihilator
is finitely generated, hence when \(R\) is coherent.
\end{theorem}

\begin{proof}
Exactness of localization identifies the locus where \(a\) is regular:
\[
 U_a=\{\mathfrak p:a/1\text{ is regular in }R_{\mathfrak p}\}
     =\operatorname{Spec}R\setminus\operatorname{Supp}_R(0:_Ra).
\]
If every such support is closed, a regular germ \(a/t\) at
\(\mathfrak p\) is regular on \(U_a\cap D(t)\). Thus every regular
germ is a neighborhood denominator, which proves the stalk equality.
Conversely, if every stalk equals its total quotient ring and
\(\mathfrak p\in U_a\), then \(1/a\in\mathcal K_{X,\mathfrak p}\).
Saturation of the denominator set shows that \(a\) is regular on a
neighborhood of \(\mathfrak p\). Hence \(U_a\) is open. The support
of a finite module is the vanishing locus of its annihilator
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/00L2}{Tag 00L2}),
which gives the last assertion.
\end{proof}

\begin{corollary}[Cartier germs at a prescribed stalk]
\label{cor:meromorphic-cartier}
At a point with \(\mathcal O_{X,x}=A\) and
\(\mathcal K_{X,x}=S^{-1}A\), the group of Cartier germs and its
effective submonoid are respectively
\[
 (S^{-1}A)^\times/A^\times,
 \qquad \{a\in A:a/1\in(S^{-1}A)^\times\}/A^\times.
\]
For a nonzerodivisor \(a\in A\), the principal ideal \((a)\)
extends to an effective Cartier divisor near \(x\) exactly when
\(a/1\) is a unit of \(S^{-1}A\).
\end{corollary}

\begin{proof}
This is the germ form of the divisor definitions in EGA~IV,
21.1.1--6, pp.~255--257, with the neighborhood-denominator correction
above; see also Stacks Project, Tags
\href{https://stacks.math.columbia.edu/tag/01WR}{01WR} and
\href{https://stacks.math.columbia.edu/tag/01WS}{01WS}.
Stalks commute with the quotient of sheaves of abelian groups, and a
unit germ is represented by a unit after shrinking, by representing
its inverse. Thus the group is \(\mathcal K_{X,x}^{\times}/A^\times\).
An effective germ is represented by a neighborhood-regular equation,
so its monoid is \(T_x/A^\times\); saturation gives the displayed
formula. Two regular generators of the same ideal differ by a unit:
if \(a=bc\) and \(b=ad\), cancellation of \(a\) yields \(dc=1\).
Consequently the criterion is independent of the chosen generator.
\end{proof}

\section{Translation and maximal singular subspaces of an odd quadratic form}
\label{sec:arf-quadratic-forms}

Let \(V\) be a finite-dimensional vector space over \(\mathbb F_2\),
with a nondegenerate alternating bilinear form \(B\). A quadratic
refinement is a function \(q:V\longrightarrow\mathbb F_2\) satisfying
\[
 q(x+y)=q(x)+q(y)+B(x,y).
\]
In particular \(q(0)=0\). A subspace is called totally singular if
the restriction of \(q\) to it is zero.

Arf introduced the characteristic-two invariant
\(\sum_i a_ic_i/b_i^2\) modulo the image of \(z\mapsto z^2+z\);
his general invariance theorem is Satz~5, and the splitting of a
hyperbolic plane from a nonzero singular vector is the construction
in Satz~6 \citep[definition, p.~152; Satz~5, pp.~154--157; Satz~6, p.~157]{C6Arf1941}.
Over \(\mathbb F_2\), the invariant is the element
\(\sum_iq(e_i)q(f_i)\) for a symplectic basis.
The following arguments prove both its basis independence and the
two stated consequences directly.

The theta-characteristic interpretation is related to Farkas's
account \citep[\S1, Definitions~1.1--1.3 and the Riemann--Mumford
discussion, pp.~2--3]{C7Farkas2012} and Mumford's parity theorem
\citep[introduction, second theorem, pp.~181--182]{C7MumfordTheta1971}.
No assertion about theta characteristics is needed in the arguments below.

\begin{lemma}[Translation of the Arf invariant]
\label{lem:arf-translation}\label{c6arf:translation}
For \(u\in V\), put \(q_u(x)=q(x)+B(u,x)\). Then
\[
 \operatorname{Arf}(q_u)=\operatorname{Arf}(q)+q(u).
\]
If \(W\subseteq V\) is a linear subspace, every \(q_u\), \(u\in W\),
is odd if and only if
\[
 \operatorname{Arf}(q)=1,\qquad q|_W=0.
\]
In that event \(B|_{W\times W}=0\).
\end{lemma}

\sourcecredit{Arf's invariant and its invariance are in
\citep[definition, p.~152; Satz~5, pp.~154--157]{C6Arf1941}.
Celik gives the exact translation identity and its coordinate proof
\citep[\S2.1.1, equation~(3), p.~4]{C7Celik2019}.}

\begin{proof}
Write \(\dim V=2g\), and choose a symplectic basis
\(e_1,f_1,\ldots,e_g,f_g\). Put
\(\alpha_i=q(e_i)\), \(\beta_i=q(f_i)\). The restriction to its
\(i\)-th plane is
\[
 q(ae_i+bf_i)=a\alpha_i+b\beta_i+ab
 \qquad(a,b\in\mathbb F_2).
\]
Its four values give
\[
 \sum_{a,b\in\mathbb F_2}(-1)^{a\alpha_i+b\beta_i+ab}
      =2(-1)^{\alpha_i\beta_i}.
\]
The planes are orthogonal. Consequently
\begin{equation}
\label{eq:arf-gauss-sum}
 G(q):=\sum_{x\in V}(-1)^{q(x)}
   =2^g(-1)^{\sum_i\alpha_i\beta_i}.
\end{equation}
The sign of this nonzero integer is basis independent. Thus
\(\operatorname{Arf}(q)=\sum_i\alpha_i\beta_i\) is well-defined,
including the zero-dimensional case.

The refinement identity gives
\[
 q_u(x)=q(x+u)+q(u).
\]
Translation permutes \(V\), so
\(G(q_u)=(-1)^{q(u)}G(q)\). Comparison with \eqref{eq:arf-gauss-sum} proves the
translation formula.

Since \(0\in W\), oddness of all the \(q_u\) first implies
\(\operatorname{Arf}(q)=1\), and the formula then forces
\(q(u)=0\) for every \(u\in W\). Conversely, these two conditions
make every translated invariant equal to one. Finally, for
\(u,v\in W\), polarization gives
\[
 B(u,v)=q(u+v)+q(u)+q(v)=0.
\]
\end{proof}

\begin{lemma}[Maximal singular subspaces of an odd refinement]
\label{lem:odd-witt-index}\label{c6arf:odd-witt-index}
Suppose \(\dim V=2g\) and \(\operatorname{Arf}(q)=1\).
Every inclusion-maximal totally singular subspace has dimension
\(g-1\). Conversely, every totally singular subspace of dimension
\(g-1\) is inclusion-maximal.
\end{lemma}

\sourcecredit{The splitting along a singular vector is Arf's construction
\citep[Satz~6, p.~157]{C6Arf1941}. The characteristic-two classification is
given by Peters and Sterk
\citep[Corollary~8.2.3 and Example~8.2.4, p.~175;
Theorem~8.3.3, pp.~178--179]{C7PetersSterk2024}.}

\begin{proof}
Oddness implies \(g\geq1\). Let \(W\) be totally singular.
Polarization makes \(W\) isotropic for \(B\).
For a nonzero \(e\in W\), choose \(v\in V\) with \(B(e,v)=1\), and set
\[
 f=v+q(v)e.
\]
Then \(q(f)=0\) and \(B(e,f)=1\). Thus
\(H=\langle e,f\rangle\) is a hyperbolic plane and
\(V=H\perp H^\perp\). For \(w\in W\), the vector
\(w+B(w,f)e\) lies in \(H^\perp\) and remains singular.
Iterating this construction along a basis of \(W\), with
\(r=\dim W\), yields
\begin{equation}
\label{eq:arf-adapted-splitting}
 V=H_1\perp\cdots\perp H_r\perp U,\qquad
 W=\langle e_1,\ldots,e_r\rangle,\qquad
 \dim U=2(g-r).
\end{equation}
This is the hyperbolic splitting construction of
\cite[Satz~6, p.~157]{C6Arf1941}, here made compatible with the
given subspace.

The product formula for the Gauss sums proves that Arf invariants
add on orthogonal direct sums. Each \(H_i\) has invariant zero;
hence \(q|_U\) is odd. In particular \(U\ne0\), so \(r\leq g-1\).
Put \(h=g-r\). The number \(N_0\) of zeros of \(q|_U\), including
the origin, satisfies
\[
 2N_0-2^{2h}=-2^h,\qquad
 N_0=2^{2h-1}-2^{h-1}.
\]
For \(h\geq2\) this exceeds one. A nonzero singular vector in \(U\)
can then be adjoined to \(W\), because \(U\perp W\).
An inclusion-maximal \(W\) must therefore have \(h=1\), proving
\(r=g-1\).

Conversely, when \(r=g-1\), the plane \(U\) has only the zero
singular vector. From \eqref{eq:arf-adapted-splitting},
\(W^\perp=W\oplus U\). Any vector enlarging \(W\) to a totally
singular space must lie in \(W^\perp\); its component in \(U\)
would be a nonzero singular vector, a contradiction. When \(g=1\),
this says that the zero subspace is maximal in the odd plane.
\end{proof}
\space

\space
\setcounter{chapter}{4}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Frac}{\operatorname{Frac}}
\providecommand{\Clop}{\operatorname{Clop}}
\providecommand{\et}{\text{ét}}
\providecommand{\ZZ}{\mathbf Z}
\providecommand{\OO}{\mathcal O}

\chapter{Descent and limits}
\label{ch:descent-and-limits}
\section{Henselian closed pairs}
\label{sec:henselian-comparison}

\emph{Methods: henselization, proper compactification, local prime
avoidance, closed-cover descent, normal overrings, and finite \'etale gluing.}

Grothendieck's 1964 problem list asks when a closed immersion preserves
cohomology and whether comparison in degree zero suffices
(cote~66, scan~4, subject~21) \citep{GrothCote66}.
The question appears in Artin's Expos\'e~XII of SGA~4,
Remark~6.13, pp.~123--125 \citep{SGA4}; extension of finite
étale covers is already asked in EGA~IV$_4$, 18.5.16(i)
\citep{EGAIV}. The affine torsion theorem is due to Gabber
\citep[\S5, Corollary~1]{Gabber1994}; the proper-pair reduction
is due to Massimo Pippi \citep[Lemmas~7--8, Corollary~1]{Pippi2017}.
The sheaves-of-spaces input is the proper comparison of Peter J. Haine,
Tim Holzschuh and Sebastian Wolf, Corollaries~2.31 and~2.34,
with the torsion convention of Definition~1.9 \citep{HHW2024}.
The theorem below proves the finite-type reduction to these results.

The counterexample uses Masayoshi Nagata's normal nonvaluation domain,
with his indispensable 1955 correction. The alternate monomial-valuation
ring is proved explicitly, including its whole spectrum. 

For a closed immersion $i:Z\hookrightarrow X$, write $(H_0)$ for
\[
 \Gamma(X,\mathcal F)\longrightarrow
 \Gamma(Z,i^{-1}\mathcal F)\quad\hbox{being bijective for every
 sheaf of sets }\mathcal F\hbox{ on }X_{\et}.
 \tag{$H_0$}
\]
All sheaf inverse images in this chapter are inverse images on the
small étale sites. For an abelian sheaf they are not tensor products
with $\OO_Z$. We write $H^q(X,\mathcal F)$ for étale cohomology.
A torsion sheaf is allowed to have no single integer annihilating all
of its sections.

A ring pair $(A,I)$ is henselian if $I$ is contained in the Jacobson
radical and every coprime factorization of a monic polynomial modulo
$I$ lifts to $A$. The usual equivalent idempotent and étale-section
criteria will also be used.
A strictly local scheme is the spectrum of a henselian local ring
with separably closed residue field.

A torsion sheaf of spaces means a truncated étale sheaf which is a
filtered colimit of constructible sheaves with $\pi$-finite stalks
\citep[Definition~1.9]{HHW2024}. A $\pi$-finite space has finitely many
components and finite homotopy groups, vanishing in sufficiently high degrees.

\begin{theorem}[Comparison for finite-type schemes]
\label{theorem-noetherian-henselian-comparison}
Let $A$ be a Noetherian ring, $I$ an ideal, and $X$ a separated scheme
of finite type over $A$. Write $i:Z=X\times_A A/I\hookrightarrow X$.
Suppose $(X,Z)$ satisfies $(H_0)$. Equivalently when $(A,I)$ is
henselian, suppose that every closed point of $X$ belongs to $Z$.
For every torsion sheaf of spaces $E$ on $X$, restriction is an equivalence
\[
 \Gamma_{\et}(X,E)\simeq\Gamma_{\et}(Z,i^{-1}E).
\]
In particular the profinite étale homotopy types agree, and
$H^q(X,\mathcal F)\to H^q(Z,i^{-1}\mathcal F)$ is an isomorphism
for every torsion abelian sheaf $\mathcal F$ and every $q\ge0$.
The reduced closure of $X\setminus Z$ is proper over the henselization
of $(A,I)$ via the canonical factorization of the structure map.
\end{theorem}

\begin{corollary}[The closed-point criterion]
\label{corollary-closed-point-criterion}
Let $(A,I)$ be a Noetherian henselian pair, let $X$ be separated
and of finite type over $A$, and put $Z=X\times_A A/I$.
The following are equivalent:
$(X,Z)$ satisfies $(H_0)$; every closed point of $X$ lies in $Z$;
and restriction is an isomorphism in every degree for every torsion
abelian étale sheaf on $X$.
\end{corollary}

\begin{theorem}[Failure for general henselian scheme pairs]
\label{theorem-torsion-comparison-counterexample}
There are a normal integral quasi-compact quasi-separated scheme $X$
and a principal effective Cartier divisor $i:Z\hookrightarrow X$
satisfying $(H_0)$ such that,
for every integer $n>1$,
\[
 H^1(X,\underline{\ZZ/n\ZZ})=0,\qquad
 H^1(Z,\underline{\ZZ/n\ZZ})\ne0.
\]
In fact $\ZZ/n\ZZ$ is a direct summand of the second group.
Moreover $\pi_1^{\et}(X)=1$, and $\pi_1^{\et}(Z)$ admits a split surjection onto $\widehat{\ZZ}$. The scheme $X$ can be chosen to be the union of two strictly henselian
affine schemes along a principal affine open. It is nonseparated
and non-Noetherian.
\end{theorem}

\subsection{Known comparison inputs}
For a quasi-compact quasi-separated closed pair, the condition $(H_0)$
is equivalent to bijectivity of
$\Clop(Y)\to\Clop(Y\times_X Z)$ for every finite $Y\to X$
\citep[Proposition~5.4 and Definition~5.5]{HallRydh2023}.
For an affine pair the equivalent condition is henselianity of the
ring pair, and Gabber's theorem gives torsion-abelian comparison
\citep[Tags~09XI, 09ZH and 09ZI]{Stacks}. The clopen criterion is
used below at exactly this scope.

\begin{proposition}[Proper comparison over a henselian ring pair]
\label{proposition-proper-henselian-comparison}
Let $(A,I)$ be a henselian ring pair and let $Y$ be proper over $A$.
Put $Y_0=Y\times_A A/I$. Then $(Y,Y_0)$ satisfies $(H_0)$.
Restriction is an isomorphism on cohomology for every torsion
abelian étale sheaf and in every degree.
\end{proposition}

\begin{proof}
The assertion $(H_0)$ is precisely \citet[Tag~0A0C]{Stacks}.
The cohomological assertion is the abelian case of
\citet[Corollary~2.34]{HHW2024}, which allows any henselian
ring pair and proper scheme over it. More explicitly, apply
that theorem to the Eilenberg--MacLane sheaf $K(\mathcal F,q)$.
Every torsion abelian sheaf on a quasi-compact quasi-separated
scheme is a filtered colimit of constructible abelian sheaves
\citep[Tag~03SA]{Stacks}; their stalks are finite torsion groups.
The functor $K(-,q)$ commutes with filtered colimits: its standard
simplicial abelian group uses finite products in each simplicial degree,
and sheafification preserves colimits. Thus $K(\mathcal F,q)$ is
a torsion sheaf of spaces in the sense of their Definition~1.9.
Taking connected components of the equivalence of section
spaces gives the stated cohomology isomorphism. This includes
torsion sheaves without a uniform annihilator.
\end{proof}

\begin{proposition}[Pippi's proper-pair theorem]
\label{proposition-pippi-proper-pair}
Let $A$ be Noetherian, let $I\subset A$ be an ideal, and let
$X$ be proper over $A$. Put $Z=X\times_A A/I$.
If $(X,Z)$ satisfies $(H_0)$, then restriction is an isomorphism
on all torsion abelian étale cohomology groups. No henselian
hypothesis on the original pair $(A,I)$ is required.
\end{proposition}

\begin{proof}
By the finite-clopen criterion just cited,
$(X,Z)$ is a henselian couple in Pippi's terminology.
By \citet[Corollary~1]{Pippi2017}, the map $X\to\Spec A$
factors as a proper map to the henselization $(A^h,I^h)$ of $(A,I)$,
with $Z$ as its closed fiber. Apply the proper henselian-pair comparison
of \citet[Corollary~2.34(1), p.~24, published version]{HHW2024}
to the torsion Eilenberg--Mac Lane sheaves of the coefficient sheaf.
This gives the asserted isomorphism in every degree. The classical
input is Gabber's \S5, Corollary~1 \citep{Gabber1994}, as identified
by Pippi's Remark~3 together with his Theorem~1 and by the proof of
the cited Haine--Holzschuh--Wolf corollary.
\end{proof}
\subsection{Closed points force horizontal properness}

We prove the local curve lemma and use it to remove every boundary
point of an integral horizontal component.

\begin{lemma}[A local curve avoiding an equation]
\label{lemma-local-curve-avoidance}
Let $(B,\mathfrak m)$ be a Noetherian local domain and let
$0\ne h\in\mathfrak m$. There is a prime $\mathfrak p\subset B$
such that $h\notin\mathfrak p$,
$\dim(B/\mathfrak p)=1$, and
$\sqrt{\mathfrak p+(h)}=\mathfrak m$.
\end{lemma}

\begin{proof}
Put $d=\dim B$, which is finite for a Noetherian local ring
\citep[Tag~00KQ]{Stacks}. Since $B$ is a domain and $h\ne0$,
every chain in $B/(h)$ can be lengthened by the zero prime in
$B$. Hence $\dim B/(h)\leq d-1$. Choose at most $d-1$
elements $x_1,\ldots,x_r$ whose images form a system of
parameters of $B/(h)$. Thus
$\sqrt{(x_1,\ldots,x_r,h)}=\mathfrak m$.
Let $\mathfrak p$ be a minimal prime over $(x_1,\ldots,x_r)$.
The height theorem \citep[Tag~0BBZ]{Stacks} gives
$\operatorname{ht}\mathfrak p\leq r\leq d-1$, so
$\mathfrak p\ne\mathfrak m$. If $h$ belonged to $\mathfrak p$,
the displayed radical equality would imply
$\mathfrak p=\mathfrak m$, a contradiction. In $B/\mathfrak p$
the nonzero nonunit $\bar h$ has maximal radical. The principal
ideal theorem \citep[Tag~00KV]{Stacks} therefore makes that
local domain one-dimensional. The radical assertion follows
from the same parameter ideal.
\end{proof}

\begin{proposition}[Horizontal properness]
\label{proposition-horizontal-properness}
Let $(A,I)$ be a Noetherian henselian ring pair.
Let $Y$ be integral, separated and of finite type over $A$,
and suppose its generic point is outside $Y_I=Y\times_A A/I$.
If every closed point of $Y$ lies in $Y_I$, then $Y$ is proper
over $A$.
\end{proposition}

\begin{proof}
Nagata compactification \citep[Tag~0F41]{Stacks} embeds $Y$
as an open subscheme of a proper $A$-scheme. Replacing the
compactification by the reduced closure of $Y$, call it
$\overline Y$, makes it integral with $Y$ dense.
Suppose the boundary $D=\overline Y\setminus Y$ is nonempty.
Its proper image in $\Spec A$ is closed and nonempty, so
contains a maximal ideal $\mathfrak n$. Every maximal ideal
contains $I$. Choose a closed point $z$ of the nonempty fiber
$D_{\mathfrak n}$. It is closed in $\overline Y$ and lies in
$\overline Y_I$.

The local ring $B=\OO_{\overline Y,z}$ is a Noetherian domain.
Its boundary ideal contains a nonzero element $g$: the generic
point lies in $Y$. Some element of $I$ has nonzero image $f$
in $B$: the generic point is outside $\overline Y_I$.
Thus $h=fg$ is a nonzero element of the maximal ideal of $B$.
Apply Lemma~\ref{lemma-local-curve-avoidance}, obtaining a prime
$\mathfrak p$ avoiding $h$. Let $c$ be the corresponding point
of $\overline Y$, and let $C$ be its reduced closure.
Then $C$ is integral and proper over $A$, contains $z$, and
its generic point $c$ lies in $Y\setminus Y_I$.

The local ring of $C$ at $z$ is $B/\mathfrak p$.
Since $f\in I$ and
$\sqrt{\mathfrak p+(h)}=\mathfrak m_B$, the closed fiber
$C_I$ has dimension zero at $z$. In a Noetherian scheme a
closed point with zero-dimensional local ring is isolated:
it is a zero-dimensional irreducible component, and removing
the finitely many other components gives its open singleton.
Thus $\{z\}$ is open and closed in $C_I$.
The proper henselian connectedness theorem
\citep[Tag~0A0B]{Stacks} implies that $C_I$ is connected,
because $C$ is integral. Therefore $|C_I|=\{z\}$.

Now $C\cap Y$ is a nonempty closed subset of $Y$ and is
disjoint from $Y_I$, since $z\notin Y$.
A nonempty closed subset of a Noetherian scheme has a closed
point. Such a point is closed in $Y$ and lies outside $Y_I$,
contradicting the hypothesis. The boundary is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-noetherian-henselian-comparison}]
First allow an arbitrary Noetherian base and assume $(H_0)$.
Write $A^h$ for the henselization of $(A,I)$. We give the
factorization argument underlying Pippi's proper case
\citep[proof of Lemma~7]{Pippi2017}. An affine étale neighborhood
$V\to\Spec A$ of $\Spec(A/I)$ comes with a section there. Its pullback
to $Z$ extends uniquely to a section of $V\times_A X\to X$ by $(H_0)$
applied to the represented étale sheaf. Uniqueness makes these sections
compatible under maps of neighborhoods. Their limit gives
$X\to\Spec A^h$ by the construction of henselization
\citep[Tag~0A02]{Stacks}. The ring $A^h$ is Noetherian and
$A^h/IA^h=A/I$ \citep[Tags~0AGU, 0AGV]{Stacks}. The composite $A\to A^h\to\Gamma(X,\OO_X)$ is the original structure map, so $IA^h$ generates $I\OO_X$ and the new closed fiber is canonically $Z$. An affine open of $X$ of finite type over $A$ has the
same finite set of algebra generators over $A^h$. The relative diagonal
over $A^h$ is a base change of the one over $A$. Thus $X$ remains
separated and of finite type. Every closed point $x$ is in $Z$:
otherwise the open immersion $X\setminus\{x\}\to X$ has a section over
$Z$ and none over $X$. We may now work over a henselian pair and assume
only the closed-point condition.

Let $W\subset X$ be the reduced closure of $X\setminus Z$.
Its finitely many irreducible components are integral and horizontal,
and their closed points are closed in $X$. Each is proper over the
henselian base by Proposition~\ref{proposition-horizontal-properness}.
After any base change, the image of a closed subset of $W$ is the finite
union of its images from the proper components and is closed. Hence $W$
is proper. Set $T=W\times_X Z$. The scheme $X$ is covered by the
two closed subsets $W$ and $Z$.

For the inclusions $a:W\to X$, $i:Z\to X$, $c:T\to X$, consider
the canonical map of sheaves of spaces
\[
 E\longrightarrow
 a_*a^{-1}E\mathbin{\times^{h}_{c_*c^{-1}E}}i_*i^{-1}E .
\]
It is an equivalence. Indeed, inverse images preserve truncation, as
do direct images and finite limits. Thus it suffices to evaluate on
geometric stalks \citep[\S2.2, Corollary~2.14]{HHW2024}. For each
closed immersion displayed here the stalk of its direct image is the
stalk on the piece if the geometric point belongs to it, and the
terminal space otherwise, by nonabelian proper base change
\citep[Corollary~2.31]{HHW2024}. Its hypotheses apply since our
schemes are Noetherian, the closed immersions are proper and inverse
images of torsion sheaves are torsion. At a point of $T$ the displayed
map identifies a space with its pullback along two identities; at any
other point exactly one of the two pieces contributes its stalk.

Global sections preserve homotopy pullbacks. Proper henselian comparison
for $W$ identifies $\Gamma(W,E|_W)$ with $\Gamma(T,E|_T)$
\citep[Corollary~2.34]{HHW2024}. The projection of the pullback to
$\Gamma(Z,E|_Z)$ is consequently an equivalence. Taking $E$ constant
with any $\pi$-finite value identifies the functors represented by the
profinite shapes. Taking $E=K(\mathcal F,q)$ gives the abelian assertion,
by the filtered-colimit argument in
Proposition~\ref{proposition-proper-henselian-comparison}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corollary-closed-point-criterion}]
Condition $(H_0)$ implies the closed-point condition: if a
closed point $x$ lay outside $Z$, the open subterminal sheaf
represented by $X\setminus\{x\}$ would have a section over $Z$
and no section over $X$.
Theorem~\ref{theorem-noetherian-henselian-comparison} gives the torsion comparison from the closed-point
condition. Conversely, if $x$ is such a closed point, the
direct image of $\underline{\ZZ/2\ZZ}$ from $\Spec\kappa(x)$
has nonzero global sections on $X$ and zero restriction to $Z$,
contradicting even degree-zero torsion comparison.

It remains to deduce $(H_0)$ from the closed-point condition.
Use $W,T$ from the proof of Theorem~\ref{theorem-noetherian-henselian-comparison}. For sheaves of sets
the closed-immersion stalk formula \citep[Tag~04FX]{Stacks} identifies $\mathcal F$ with
\[
 a_*\mathcal F|_W
 \mathbin{\times}_{c_*\mathcal F|_T} i_*\mathcal F|_Z.
\]
Proper comparison of sections on $W$ and $T$ then identifies
its global sections with $\Gamma(Z,\mathcal F|_Z)$.
\end{proof}

\begin{corollary}[Flat local bases of positive dimension]
\label{corollary-flat-local-properness}
Let $(A,\mathfrak m)$ be a henselian Noetherian local ring
with $\dim A>0$. If $X$ is flat, separated and of finite type
over $A$, and every closed point of $X$ lies in $X_{\mathfrak m}$,
then $X$ is proper over $A$. In particular this holds under
$(H_0)$ for the closed fiber. Theorem~\ref{theorem-noetherian-henselian-comparison} also applies to every
separated finite-type scheme over a henselian discrete
valuation ring whose closed points lie in the closed fiber,
without a flatness hypothesis.
\end{corollary}

\begin{proof}
Every generic point of $X$ maps to a minimal prime of $A$,
by going down for a flat map. A minimal prime of a
positive-dimensional local ring is not its maximal ideal.
Thus $X\setminus X_{\mathfrak m}$ is dense. The proper
horizontal union $W$ in Theorem~\ref{theorem-noetherian-henselian-comparison} has the same underlying
space as $X$. Universal closedness of $W$ implies universal
closedness of $X$, because nilpotent thickenings have the same
underlying space after every base change. Hence $X$ is proper.
The discrete-valuation-ring assertion is a direct case of
Theorem~\ref{theorem-noetherian-henselian-comparison}.
\end{proof}
\subsection{The two-branch construction and the double}
This section constructs the input to Theorem~\ref{theorem-torsion-comparison-counterexample} and proves its
degree-zero and degree-one assertions.

A domain will be called a Goldman domain here if its fraction field
is obtained by inverting one nonzero element. For a local domain
$R$ and $0\ne d$ in its maximal ideal, the equality
$R[1/d]=\Frac(R)$ says that $D(d)$ is just the generic point.
This elementary feature is what the double construction needs.

\begin{lemma}[An input from Nagata's corrected example]
\label{lemma-nagata-fractions}
There exist a henselian normal local domain $(R,\mathfrak m)$,
a nonzero $d\in\mathfrak m$, and $a,b\in\Frac(R)$ such that
\[
 R[1/d]=\Frac(R),\qquad ab=d,\qquad
 a,a^{-1},b,b^{-1}\notin R.
\]
\end{lemma}

\begin{proof}
We specify the published ring and then check the additional fractions.
Let $K$ be an algebraic closure of $\mathbf Q(t)$ with an extension
$w$ of the $t$-adic valuation, normalized by $w(t)=1$.
Its value group is $\mathbf Q$. Indeed an algebraic equation forces
two terms of least value and hence rational value for an algebraic
element, while roots of $t$ give every rational value.
Let $x$ be transcendental over $K$ and set $\alpha=\sqrt2$.
For $\alpha\leq\lambda\leq2\alpha$ use the Gauss valuation
\[
 v_\lambda\left(\sum_j c_jx^j\right)
       =\min_j\{w(c_j)+j\lambda\},
\]
and, for every $e\in K$ with $\alpha<w(e)<2\alpha$, use
\[
 v_e\left(\sum_j c_j(x+e)^j\right)
       =\min_j\{w(c_j)+2j\alpha\}.
\]
Extend by quotients and let $N$ be the intersection of these
valuation rings in $K(x)$.
\citet[Theorem~1, pp.~29--31]{Nagata1952}, with the corrected
proof \citep[pp.~209--212]{Nagata1955}, proves that $N$ is
completely integrally closed and has exactly one nonzero prime.
This is the precise known theorem used for normality, locality
and dimension one.

Choose a fourth root $d$ of $t$ in $K$ and set
\[
 a=d^8/x=t^2/x,\qquad b=d^{-7}x.
\]
All defining valuations take the value $1/4$ on $d$, so it
is a nonzero nonunit, and $ab=d$. The endpoint values are
\[
 \begin{array}{c|cc}
       &v_\alpha&v_{2\alpha}\\ \hline
 a&2-\sqrt2>0&2-2\sqrt2<0\\
 b&\sqrt2-7/4<0&2\sqrt2-7/4>0 .
 \end{array}
\]
Each of $a,b$ has a negative value at an endpoint and lies outside $N$.
Also $x\in N$, and for every $c\in K$ some $d^qc$ belongs to
$N$. Thus $\Frac(N)=K(x)$. Since the only primes of $N$
are zero and its maximal ideal, $N[1/d]=K(x)$.

The opposite endpoint signs also exclude $a^{-1}$ and $b^{-1}$ from $N$.
Take $R=N^h$. Henselization preserves the normal-local-domain property
and is faithfully flat \citep[Tag~06DI]{Stacks}. After inverting $d$,
$R[1/d]$ is an ind-étale algebra over the field $N[1/d]$ and is a
domain. Each element comes from a finite product of finite separable
field extensions; its image lies in one field, so every nonzero element
is invertible. Therefore $R[1/d]=\Frac(R)$.
For $u=c/e\in\Frac(N)$, membership $u\in R$ would imply
$c\in eR\cap N=eN$ by faithful flatness. Hence
$R\cap\Frac(N)=N$, and all four exclusions survive.
\end{proof}

\begin{lemma}[Two branches in a normal local overring]
\label{lemma-normal-overring-two-branches}
Let $(R,\mathfrak m)$ be a normal local domain,
$0\ne d\in\mathfrak m$, and $a,b\in K=\Frac(R)$ with
$ab=d$ and $a,b\notin R$. There is a normal local domain
$(B,\mathfrak n)$ with
$R[a,b]\subseteq B\subseteq K$ and primes
$\mathfrak p,\mathfrak q\subsetneq\mathfrak n$ such that
\[
 b\in\mathfrak p,\quad a\notin\mathfrak p,\qquad
 a\in\mathfrak q,\quad b\notin\mathfrak q,\qquad
 a,b\in\mathfrak n.
\]
If $R[1/d]=K$, then $B[1/d]=K$. Henselianity of $R$ is
not required for this lemma.
\end{lemma}

\begin{proof}
Consider the projective conic
\[
 Q=\operatorname{Proj}R[A,B',C]/(AB'-dC^2).
\]
Let $Y$ be the reduced closure of the $K$-point $[a:b:1]$.
It is integral and proper over $R$, its generic fiber is
$\Spec K$, and its chart $C\ne0$ is $\Spec R[a,b]$.
The normal-base connectedness theorem
\citep[Tag~0AY8]{Stacks} gives
\[
 \Gamma(Y,\OO_Y)=R,\qquad
 Y_0=Y\times_R R/\mathfrak m\ \hbox{connected}.
\]
All its hypotheses hold: the base is normal and integral,
$Y$ is reduced, its only generic point dominates the base,
and the generic global-function ring is $K$.

Write $k=R/\mathfrak m$. The special conic $Q_0$ is the
union of the lines $A=0$ and $B'=0$, meeting at
$o=[0:0:1]$. Their infinity points are
$P_a=[1:0:0]$ and $P_b=[0:1:0]$.
If $P_a\notin Y_0$, then $Y$ avoids the section $V(B',C)$:
its intersection with this section is a closed subset of the
local spectrum $\Spec R$ missing the closed point, hence empty.
The rational function $a$ is regular on that complement,
being $A/C$ on $D_+(C)$ and $dC/B'$ on $D_+(B')$.
It would belong to $\Gamma(Y,\OO_Y)=R$, a contradiction.
Similarly $P_b\in Y_0$.

A connected closed subset of two projective lines containing
these two infinity points must contain both lines.
If its intersection with the line $B'=0$ were proper, that
intersection would be finite; removing the other line and
the other finitely many points would isolate $P_a$ as a
nonempty proper clopen subset. This contradicts connectedness.
The other line is treated in the same way. Thus $Y_0$ has
the whole support of $Q_0$.

Normalize $Y$ in $K$. The morphism
$Y^\nu\to Y$ is integral, surjective and birational
\citep[Tag~035Q]{Stacks}; it need not be finite.
By Lemma~\ref{c2knowngeom:integral-algebra-colimit}(1), its integral quasi-coherent
algebra is the directed union of finite quasi-coherent
subalgebras. Hence
\[
 Y^\nu=\varprojlim_\gamma Y_\gamma
\]
with $Y_\gamma$ integral, finite over $Y$ and birational
over $R$. Each $Y_\gamma$ is proper, and the same
normal-base connectedness theorem makes its special fiber
connected. The limit $T=(Y^\nu)_0$ is nonempty and connected.
For the latter assertion use the section-limit theorem
\citep[Tag~01Z0]{Stacks}:
$\Gamma(T,\OO_T)=\varinjlim_\gamma
\Gamma((Y_\gamma)_0,\OO)$.
An idempotent descends to a finite stage and satisfies its
equation at a later stage, where it is zero or one.
There is therefore no nontrivial clopen subset of $T$.

The morphism $T\to Q_0$ is integral and surjective.
Let $U_a$ and $U_b$ be the inverse images of
$D_+(C)\cap D_+(A)$ and $D_+(C)\cap D_+(B')$.
These are disjoint nonempty quasi-compact opens.
Their complement $F$ lies over the three points
$P_a,P_b,o$ and is a closed profinite subspace:
each of its three fibers is the spectrum of an algebra
integral over a field, hence is zero-dimensional and
profinite by \citet[Tag~04MG]{Stacks}.

We claim $T=\overline{U_a}\cup\overline{U_b}$.
Otherwise their complementary open $O$ is a nonempty subset
of $F$. Choose a nonempty clopen subset $V$ of the profinite
space $F$ contained in $O$. It is closed in $T$.
Writing $V=F\cap W$ for an open $W\subset T$ gives
$V=O\cap W$, so it is open in $T$ as well.
It is proper since $U_a$ is nonempty, contradicting connectedness.
The two closures therefore intersect, and their intersection
lies over the intersection point $o$ of the two lines.

Choose $z$ in that intersection. On the affine chart $C\ne0$,
write $T'$ for the integral closure of $R[a,b]$ in $K$ and
$\mathfrak N$ for the prime corresponding to $z$. Put
$B=T'_{\mathfrak N}$, with maximal ideal $\mathfrak n$.
It is a normal local domain, and $a,b\in\mathfrak n$.
The point $z$ lies in the closure of $D(a)$ in
$\Spec(T'/\mathfrak mT')$. Thus the image of $a$ is not
nilpotent in $B/\mathfrak mB$: otherwise an equation
$sa^r\in\mathfrak mT'$ with $s\notin\mathfrak N$ would
give an open neighborhood of $z$ missing that $D(a)$.
Choose a prime of $B/\mathfrak mB$ avoiding $a$.
Its inverse image $\mathfrak p$ contains $b$, because
$ab=d\in\mathfrak mB$, and is strictly below $\mathfrak n$.
The identical argument supplies $\mathfrak q$ avoiding $b$
and containing $a$. Finally $R\subseteq B\subseteq K$
implies $B[1/d]=K$ whenever $R[1/d]=K$.
\end{proof}

\begin{proposition}[The double of a strictly local Goldman domain]
\label{proposition-goldman-double}
Let $(A,\mathfrak m)$ be a strictly henselian local domain.
Suppose $0\ne d\in\mathfrak m$, $A[1/d]=\Frac(A)$, and
$T_0=D(h)\cap V(d)$ is nonempty and disconnected for some
$h\in A$. Glue two copies of $S=\Spec A$ by the identity on
$U=D(h)$ to form $X$, and put $Z=V_X(d)$.
Then $X$ is integral, quasi-compact and quasi-separated,
$Z$ is a principal effective Cartier divisor, and $(X,Z)$
satisfies $(H_0)$. For every abelian group $\Lambda$,
\[
 H^1(X,\underline\Lambda)=0,\qquad
 H^1(Z,\underline\Lambda)
   =\Gamma(T_0,\underline\Lambda)/\Lambda.
\]
If $A$ is normal, so is $X$. Any nontrivial clopen partition
of $T_0$ gives a direct summand $\Lambda$ in the second group.
\end{proposition}

\begin{proof}
The two affine charts meet in a nonempty affine open, so $X$
is integral and quasi-compact quasi-separated. Normality is
local. The functions $d$ agree on the overlap, and they are
nonzerodivisors on both domain charts; hence $Z$ has the
asserted Cartier property. The two closed charts
$Z_i=\Spec(A/dA)$ are strictly local.

For any sheaf of sets $\mathcal F$ on $X_{\et}$, sections on
$S_i$ and on $Z_i$ are both its stalk at the same closed
geometric point \citep[Tag~03QO]{Stacks}.
A section on $Z$ therefore lifts uniquely to sections
$s_1,s_2$ on $S_1,S_2$, which agree on $T_0$.
On $U$, the locus where their geometric germs agree is
open: an equality of germs is witnessed on an étale
neighborhood; its image is open, and equality descends
along that neighborhood's surjective étale cover of
the image. Call this open locus $E$.
It contains $T_0$. The complement of $T_0$ in $U$ is
only the generic point $\eta$, because $A[1/d]$ is a field.
Since $T_0$ is nonempty, $E$ is a nonempty open of the
integral scheme $U$ and contains $\eta$. Thus $E=U$.
The lifted sections agree and glue. Their uniqueness on
each chart proves injectivity as well, establishing $(H_0)$.

The same strict-local theorem gives zero higher cohomology
on each $S_i$ and $Z_i$ for every abelian sheaf.
The schemes $S_i$ and $U$ are connected, so their sections
of the constant sheaf $\underline\Lambda$ are $\Lambda$.
Mayer--Vietoris (Lemma~\ref{known-etale-mayer-vietoris}) consequently gives
\[
 H^1(X,\underline\Lambda)
  =\operatorname{coker}\bigl(\Lambda^2
       \xrightarrow{(r,s)\mapsto r-s}\Lambda\bigr)=0
\]
and the stated formula for $H^1(Z,\underline\Lambda)$.
If $T_0=T_1\amalg T_2$ is a partition into two nonempty
clopen subsets, sending $\lambda$ to the function
$\lambda$ on $T_1$ and $0$ on $T_2$ gives an injection
into the quotient by constants. Choose a point in each
part. Difference of the two evaluations is a retraction,
so the injection splits.
\end{proof}

\begin{proposition}[A double with a Jacobson-radical overlap]
\label{proposition-jacobson-overlap-double}
Let $(A,\mathfrak m)$ be a strictly henselian local ring,
let $I\subseteq\mathfrak m$, and let $h\in A$.
Suppose $U=\Spec A_h$ is nonempty and connected,
$IA_h\subseteq\operatorname{Jac}(A_h)$, and
$T=\Spec(A_h/IA_h)$ is disconnected.
Let $X$ be the double of $\Spec A$ along $U$, and let
$Z\subset X$ be obtained by doubling $\Spec(A/I)$ along $T$.
Then $X$ is quasi-compact quasi-separated, $(X,Z)$ satisfies
$(H_0)$, and for every abelian group $\Lambda$,
\[
 H^1(X,\underline\Lambda)=0,\qquad
 H^1(Z,\underline\Lambda)=\Gamma(T,\underline\Lambda)/\Lambda.
\]
A nontrivial clopen partition of $T$ splits off a copy of
$\Lambda$ in the second group. No domain hypothesis on $A$
is required.
\end{proposition}

\begin{proof}
Every ideal contained in the maximal ideal of a henselian
local ring is a henselian ideal \citep[Tag~0DYD]{Stacks}.
Thus the chart pairs
$(A,I)$ are henselian. For a finite map $Y\to X$, any
clopen subset of $Y\times_X Z$ extends uniquely to a
clopen subset over each of the two affine charts, by the
idempotent criterion for henselian pairs
\citep[Tag~09XI]{Stacks}.

Write $Y\times_X U=\Spec B$, with $B$ finite over $A_h$.
Every maximal ideal of $B$ contracts to a maximal ideal
of $A_h$, so $IB\subseteq\operatorname{Jac}(B)$.
The symmetric difference of the two chartwise extensions
is clopen in $\Spec B$ and misses $V(IB)$. If it were
nonempty, its affine clopen component would have a maximal
point, which is also a maximal point of $\Spec B$ and
therefore belongs to $V(IB)$. This contradiction proves
that the extensions agree. They glue uniquely to a clopen
subset of $Y$.
The finite-clopen criterion just cited
gives $(H_0)$; its quasi-compactness and quasi-separatedness
hypotheses hold because the two affine charts have the
affine intersection $U$.

Both chart rings $A$ and $A/I$ are strictly henselian
local. Their higher abelian étale cohomology vanishes,
and $U$ is connected. The two Mayer--Vietoris sequences
are therefore the same difference sequences used in
Proposition~\ref{proposition-goldman-double}, and give
the two displayed groups. The evaluation difference on
two clopen parts gives the stated splitting, as there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-torsion-comparison-counterexample}]
Take $R,d,a,b$ from Lemma~\ref{lemma-nagata-fractions}
and apply Lemma~\ref{lemma-normal-overring-two-branches}.
Put $h=a+b$ in the resulting normal local domain $B$.
Both branch primes avoid $h$, while $h$ is in the maximal
ideal. In $B_h/dB_h$, the element
\[
 e=\frac{a}{a+b}
 \quad\hbox{satisfies}\quad
 e^2-e=-\frac{ab}{(a+b)^2}=0.
\]
It has value $1$ at the prime containing $b$ and value $0$
at the prime containing $a$. Thus $D(h)\cap V(d)$ has two
nonempty clopen pieces.

Set $A=B^{\mathrm{sh}}$. It remains a normal local domain
\citep[Tag~06DI]{Stacks}. The ring $A[1/d]$ is ind-étale over the field $B[1/d]$
and is a domain. Each element comes from an étale algebra of finite
presentation over that field, hence from a product of finite separable
field extensions. Its image in a domain factors through one field.
Every nonzero element of $A[1/d]$ is thus invertible, proving
$A[1/d]=\Frac(A)$. Faithful flatness preserves nonemptiness
of each of the two clopen pieces after base change.
Proposition~\ref{proposition-goldman-double} now constructs
the normal integral scheme $X$ and its divisor $Z$, proves
$(H_0)$, and gives the asserted groups and direct summands.

For completeness, the construction is outside the
separated and Noetherian classes for explicit reasons.
The two maps $S\to X$ agree on the dense proper open
$U$, but differ at the closed point. If $X$ were separated,
their equalizer would be closed, forcing equality on all
of $S$. Hence $X$ is nonseparated.

Proposition~\ref{proposition-henselian-double-finite-covers} below
also computes $\pi_1^{\et}(X)$ and supplies the asserted split
surjection for $Z$, using the two clopen pieces just constructed.

The ring $A$ is not Noetherian. Its two lifted branch
primes give a nonzero prime strictly below its maximal
ideal. If $A$ were Noetherian, every nonzero prime would
contain $d$, and the finitely many minimal primes
$P_1,\ldots,P_r$ over $(d)$ would all have height one
by the principal ideal theorem. None would be maximal.
Prime avoidance gives an element $x$ of the maximal
ideal outside their union. A prime minimal over $(x)$
is nonzero of height one, contains $d$, and therefore
contains some $P_i$. The heights force equality,
contradicting the choice of $x$.
\end{proof}

\begin{proposition}[Finite covers of the double]
\label{proposition-henselian-double-finite-covers}
In the situation of Proposition~\ref{proposition-jacobson-overlap-double}
or Proposition~\ref{proposition-goldman-double}, choose a geometric point
of the nonempty closed overlap $T$ as base point for $X$ and $Z$.
Then $\pi_1^{\et}(X)=1$. For a finite partition $P$ of $T$ into
nonempty clopen sets, mark the unique part containing the base point.
Let $F_P$ be the free profinite group on the unmarked parts. Then
\[
 \pi_1^{\et}(Z)\simeq \varprojlim_{P} F_P .
\]
Refinement sends a generator to the generator of its containing part,
or to the identity when that part is marked. Every projection is a
split epimorphism.
\end{proposition}

\begin{proof}
Each chart of $Z$ is strictly local, so each finite étale cover on
it is a disjoint union of copies of the chart
\citep[Tags~04GK, 03QO]{Stacks}. Gluing two such covers amounts to
giving two finite sets $L_1,L_2$ and a locally constant bijection
$g:T\to\operatorname{Bij}(L_1,L_2)$: a map between trivial finite
covers over $T$ is precisely a locally constant map to the finite set
of maps between the fibers. The usual gluing of schemes on an open
cover is effective; finiteness and étaleness are local on the target.
Evaluation at the chosen point identifies $L_2$ with $L_1=:L$.
The datum becomes a locally constant function $T\to\operatorname{Sym}(L)$
whose value at the point is the identity. Morphisms are the maps of
finite sets intertwining these permutations pointwise.

Every such function factors through its finite clopen partition by
values. For a fixed partition $P$ the resulting category, with
underlying finite set as fiber functor, is the category of finite
continuous $F_P$-sets. Two actions and any comparison between them
can be evaluated at a common refinement. The transition maps
$F_Q\to F_P$ for $Q$ refining $P$ are surjective: every unmarked
part of $P$ has at least one subpart in $Q$. All projections from
the inverse limit are therefore surjective by compactness. A finite
continuous action of the limit factors through a stage, because its
open kernel contains the kernel of a projection to a common stage.
This identifies the category and fiber functor of all finite covers
with those of the displayed limit, and hence identifies the groups
\citep[Theorem~58.6.2]{Stacks}. Choosing lifts in the limit of the
finitely many generators of $F_P$ provides a continuous section by
freeness. For $X$ the same argument applies to the connected overlap
$U$: its only clopen partition has one part, giving the trivial group.
\end{proof}

For two clopen parts a cover of degree two is particularly simple:
glue two labeled sheets by the identity over one part and by the
transposition over the other. It is connected, since both labels lie
in the same orbit. The computation for $X$ shows directly why this
cover of $Z$ cannot extend. More generally a partition into two
parts gives $F_P=\widehat{\ZZ}$.

The one-element fraction-field condition is classical
\citep[Lemma~3 and Theorem~1]{Gilmer1966PseudoRadical}.
Constant-residue pullbacks occur in
\citet[Example~3.10]{Olberding2017ValuationTopology}; his
Example~4.6 gives a nonlocal two-dimensional Pr\"ufer Goldman
domain with a unique nonzero nonmaximal prime.
The correspondence between closed connected valuation sets and
normal local overrings of a two-dimensional regular local ring,
apart from the essential and divisorial valuation rings, in
\citet[Theorem~1.2]{HeinzerLoperOlberdingToeniskoetter2024}
suggested considering all positive monomial weights together.
The argument below proves locality and the complete four-point
spectrum directly.

\begin{proposition}[A normal local Goldman domain with two branches]
\label{proposition-explicit-normal-goldman-domain}
Let $k$ be any field and put $K=k(x,y)$, where $x,y$ are
algebraically independent. For relatively prime positive integers
$a,b$, let $v_{a,b}$ be the monomial valuation with
$v_{a,b}(x)=a$ and $v_{a,b}(y)=b$, and let
$\mathfrak m_{a,b}$ be the maximal ideal of its valuation ring.
Then
\[
 B=\bigcap_{\substack{a,b>0\\(a,b)=1}}
       (k+\mathfrak m_{a,b})\subset K
\]
is a normal local domain with residue field $k$ and fraction
field $K$. It satisfies $B[1/(xy)]=K$, and its entire spectrum is
\[
 \Spec B=\{(0),P_x,P_y,\mathfrak m\},\qquad
 P_x,P_y\subsetneq\mathfrak m,
\]
where $P_x,P_y$ are incomparable. In particular $\dim B=2$.
More precisely,
\begin{align*}
 P_x&=\sqrt{xB}=B\cap xk(y)[x]_{(x)},&
 B/P_x&=k[y]_{(y)},& B_{P_x}&=k(y)[x]_{(x)},\\
 P_y&=\sqrt{yB}=B\cap yk(x)[y]_{(y)},&
 B/P_y&=k[x]_{(x)},& B_{P_y}&=k(x)[y]_{(y)}.
\end{align*}
The domain is not completely integrally closed.
\end{proposition}
\begin{proof}
We first identify the valuation rings and prove normality. On
polynomials, $v_{a,b}$ is the minimum of the weights $ai+bj$ of
the nonzero monomials $x^iy^j$. Initial forms multiply without
vanishing, so this minimum is additive on products and extends
to a valuation on $K$. Choose integers $u,v$ with $au+bv=1$.
The Laurent monomials $\pi=x^uy^v$ and $t=x^by^{-a}$ have
exponent matrix of determinant $-1$, whence
$K=k(\pi,t)$. The valuation is the $\pi$-adic valuation on
$k(t)(\pi)$. Its valuation ring is therefore
$k(t)[\pi]_{(\pi)}$, with residue field $k(t)$.

The field $k$ is relatively algebraically closed in $k(t)$.
Indeed, if a nonconstant rational function $r=p(t)/q(t)$ were
algebraic over $k$, the nonzero equation
$p(T)-rq(T)=0$ would make $t$ algebraic over $k(r)$ and then
over $k$. If an element of $K$ is integral over
$k+\mathfrak m_{a,b}$, its integral equation first places it in
the valuation ring, and reduction makes its residue algebraic
over $k$. That residue is thus in $k$. Consequently each
$k+\mathfrak m_{a,b}$ is integrally closed in $K$, and so is
their intersection. Also $k[x,y]_{(x,y)}\subset B$, since every
denominator with nonzero constant term has constant nonzero
residue at all the positive weights. Thus $\Frac(B)=K$.

To prove locality, for every real $r>0$ define
\[
 \nu_r\Bigl(\sum c_{ij}x^iy^j\Bigr)
       =\min_{c_{ij}\ne0}(i+rj),
 \qquad \nu_r(F/G)=\nu_r(F)-\nu_r(G).
\]
The same initial-form argument makes this well-defined. For a
fixed nonzero rational function $f$, the function
$w_f(r)=\nu_r(f)$ is continuous and piecewise affine with
finitely many pieces and rational breakpoints. At $r=b/a$,
$v_{a,b}(f)=a\nu_r(f)$. Hence $f\in B\setminus\{0\}$ implies
$w_f(r)\ge0$ for every positive real $r$, by density of the
rational slopes.

For such $f$, its zero set is also open. Write $f=F/G$ with
nonzero polynomials. If $r_0=b/a$ is a rational zero, the
constant residue condition gives some $c\in k^\times$ with
\[
 v_{a,b}(F-cG)>v_{a,b}(G)=v_{a,b}(F).
\]
Thus the full initial polynomials of $F$ and $cG$ at this
weight agree. The finitely many terms outside their common
minimum support remain heavier on a neighborhood of $r_0$.
The minimum weights of $F$ and $G$ therefore remain equal
there. If $r_0$ is irrational, each polynomial has a unique
minimum monomial. Equality of their weights forces those
monomials to have the same exponent pair, since
$i-i'+r_0(j-j')=0$. They remain the unique minima on a
neighborhood. This proves openness in both cases. The zero
set is closed by continuity, so connectedness of $(0,\infty)$
shows that either $w_f$ vanishes everywhere or it is positive
everywhere.

In the first case $f^{-1}$ also has constant nonzero residue
at every weight, and belongs to $B$. In the second case $f$
is in every $\mathfrak m_{a,b}$ and cannot be a unit. These
second-case elements, together with zero, form an ideal by
the valuation inequalities. They are exactly the nonunits,
so this ideal is the unique maximal ideal $\mathfrak m$.
For $f\in B$, choose its constant residue $c$ at weight
$(1,1)$. Either $f=c$, or $f-c$ is positive at that weight
and hence at every weight. Thus $B/\mathfrak m=k$.

Next take $f=F/G\in K^\times$, and let $D$ be the total
degree of $G$. For all positive $a,b$,
\[
 v_{a,b}(G)\le D(a+b),\qquad v_{a,b}(F)\ge0.
\]
It follows that $(xy)^{D+1}f$ has positive value at every
weight and hence lies in $B$. This proves $B[1/(xy)]=K$.
Both $x$ and $y$ lie in $\mathfrak m$, so $xy$ is a nonzero
nonunit. Every nonzero prime of $B$ contains $xy$: otherwise
its extension would be a nonzero proper prime of this field.

Let $v_x,v_y$ be the usual coordinate valuations on $K$.
The finite minimum formulas give
\[
 \lim_{r\downarrow0}\nu_r(f)=v_x(f),\qquad
 \lim_{r\to\infty}\frac{\nu_r(f)}r=v_y(f).
\]
Consequently $B$ lies in both endpoint valuation rings
$V_x=k(y)[x]_{(x)}$ and $V_y=k(x)[y]_{(y)}$. Define
$P_x=B\cap xV_x$ and $P_y=B\cap yV_y$. These are prime,
and $x\in P_x\setminus P_y$, $y\in P_y\setminus P_x$.
They lie strictly below $\mathfrak m$.

We show $P_x=\sqrt{xB}$. Only the inclusion from left to
right needs proof. For $0\ne f\in P_x$, the function $w_f$
is positive everywhere and has positive limit $v_x(f)$ at
zero. On a sufficiently long tail it is affine with
nonnegative slope $v_y(f)$, so it has a positive lower bound
there as well. On the intervening compact interval it has a
positive minimum. Thus $\epsilon=\inf_{r>0}w_f(r)>0$.
Choose $n$ with $n\epsilon>1$. Then
$\nu_r(f^n/x)=nw_f(r)-1>0$ at every slope, so $f^n/x\in B$.
This proves the asserted radical equality, and symmetry gives
$P_y=\sqrt{yB}$. Every nonzero prime consequently contains
$P_x$ or $P_y$. A nonzero prime below $P_x$ cannot contain
$y$, so it equals $P_x$; similarly $P_y$ has height one.

The residue homomorphism $\rho_x:V_x\to k(y)$ has kernel
$P_x$ on $B$. Its image contains $k[y]_{(y)}$. For the
reverse inclusion take $f\in B\setminus P_x$. After removing
the same lowest power of $x$ from its numerator and
denominator, write
\[
 f=\frac{F_0(y)+xF_1(x,y)}{G_0(y)+xG_1(x,y)},
 \qquad F_0,G_0\ne0.
\]
For every sufficiently small positive $r$, the lowest
$x$-exponents determine the minimum weights, giving
\[
 \nu_r(f)=r\bigl(\operatorname{ord}_y F_0-
                       \operatorname{ord}_y G_0\bigr)
           =r\operatorname{ord}_y\rho_x(f)\ge0.
\]
Thus $\rho_x(f)\in k[y]_{(y)}$, proving the quotient formula.
The formula for $B/P_y$ follows by symmetry. Each quotient
has exactly two primes. Since every nonzero prime of $B$
contains $P_x$ or $P_y$, these formulas prove the complete
four-point spectrum and $\dim B=2$.

The localization calculation also gives $B[1/y]=V_x$.
Indeed, write $0\ne f\in V_x$ as $x^rP_0/Q_0$ with $r\ge0$
and $P_0,Q_0\in k[x,y]$ both indivisible by $x$.
Put $j=\operatorname{ord}_y Q_0(0,y)$. The denominator has
a monomial of weight $bj$, so
\[
 v_{a,b}(y^{j+1}f)\ge ra+b>0
\]
for every positive weight. Thus $y^{j+1}f\in B$, proving
$V_x\subseteq B[1/y]$. The reverse inclusion follows since
$B\subseteq V_x$ and $y$ is a unit there. Since $y\notin P_x$,
we obtain $V_x=B[1/y]\subseteq B_{P_x}\subseteq V_x$.
Symmetry gives $B[1/x]=B_{P_y}=V_y$.

Finally, let $h=x/(x+y)$. At weight $(1,1)$ its residue is
nonconstant, so $h\notin B$. But $\nu_r(h)=1-\min(1,r)\ge0$.
Hence $xyh^n$ has positive value at every slope for each
$n\ge0$, and lies in $B$. This is almost integrality with
one fixed nonzero multiplier, proving failure of complete
integral closedness.
\end{proof}

Both features of the intersection are necessary for this
locality argument. Omitting the constant-residue condition
admits $x/(x+y)$ and $y/(x+y)$ as nonunits whose sum is one.
Omitting even one positive rational slope also destroys locality.
If the primitive pair $(p,q)$ is omitted, take
$H=x^q/(x^q+y^p)$. At every remaining weight the two monomials
have different weights, so $H$ and $1-H$ have residues zero
or one and belong to the intersection. There are remaining weights with $aq>bp$ and with $aq<bp$,
making each a nonunit at some weight, although their sum is one. The missing slope is
precisely where $H$ has nonconstant residue. Coprimality itself
only normalizes the valuations: allowing all positive integral
pairs gives the same intersection.

\begin{corollary}[A dimension-two sufficient input]
\label{corollary-dimension-two-goldman-input}
Suppose $(B,\mathfrak m)$ is a normal local domain of dimension
two, and $0\ne d\in\mathfrak m$ satisfies
$B[1/d]=\Frac(B)$. If $B$ has two distinct height-one primes,
its strict henselization supplies the input of
Proposition~\ref{proposition-goldman-double} and hence a
counterexample as in Theorem~\ref{theorem-torsion-comparison-counterexample}.
\end{corollary}

\begin{proof}
Let $\mathfrak p$ and $\mathfrak q$ be the two primes.
Every nonzero prime of $B$ contains $d$, since $B[1/d]$ is
a field. Prime avoidance gives
$h\in\mathfrak m\setminus(\mathfrak p\cup\mathfrak q)$.
Every prime of $B_h/dB_h$ comes from a nonzero nonmaximal
prime of $B$. Such primes have height one: a chain of length
two ending at one of them could be extended by $\mathfrak m$,
contradicting $\dim B=2$. They cannot contain one another.
Thus $\Spec(B_h/dB_h)$ is zero-dimensional and has at least
the two points induced by $\mathfrak p$ and $\mathfrak q$.
A zero-dimensional affine spectrum is a profinite space
\citep[Tag~04MG]{Stacks}; distinct points can be separated
by a clopen subset. The displayed spectrum is therefore
disconnected.

Set $A=B^{\mathrm{sh}}$. Normality, the identity
$A[1/d]=\Frac(A)$, and nonemptiness of both clopen pieces
follow exactly as in the proof of Theorem~\ref{theorem-torsion-comparison-counterexample}, respectively
from normality under strict henselization, the ind-étale
field argument, and faithful flatness. Apply
Proposition~\ref{proposition-goldman-double} to $A,d,h$.
\end{proof}

\subsection{Section criteria and the first supported obstruction}

\begin{proposition}[Affine comparison and finite clopen tests]
\label{c6hens:criteria}
For an affine closed pair
\(i:\operatorname{Spec}(A/I)\hookrightarrow\operatorname{Spec}A\),
condition \((H_0)\) is equivalent to henselianity of \((A,I)\).
In this case restriction induces an isomorphism on cohomology in every
degree for every torsion abelian étale sheaf. In particular this applies
to an \(I\)-adically complete separated ring and to the henselization of
a ring pair along its ideal.

For a quasi-compact quasi-separated scheme \(X\) and a closed immersion
\(i:Z\hookrightarrow X\), the following conditions are equivalent:
\begin{enumerate}
\item the pair satisfies \((H_0)\);
\item restriction on sections is bijective for every torsion abelian
étale sheaf on \(X\);
\item the same assertion holds for every sheaf of
\(\mathbf F_2\)-vector spaces on \(X\);
\item for every finite morphism \(f:Y\to X\), inverse image induces a
bijection
\[
 \operatorname{Clop}(Y)\longrightarrow
 \operatorname{Clop}(Y\times_X Z).
\]
\end{enumerate}
Under these conditions the ring pair
\[
 \left(\Gamma(X,\mathcal O_X),
 \ker\bigl[\Gamma(X,\mathcal O_X)\to
                \Gamma(Z,\mathcal O_Z)\bigr]\right)
\]
is henselian.

\end{proposition}

\begin{proof}
For a henselian ring pair, sections comparison is
\citep[Tag~09ZH]{Stacks}, and all-degree torsion comparison is Gabber's
theorem \citep[Tag~09ZI]{Stacks}. Conversely, apply \((H_0)\) to the
sheaf represented by an étale \(A\)-scheme: every section modulo \(I\)
lifts to a section over \(A\). This is the henselian-pair criterion
\citep[Tag~09XI, condition~(2)]{Stacks}. The two stated classes of
examples follow respectively from \citep[Tag~0ALJ]{Stacks} and the
definition of henselization.

The equivalence of the first and fourth conditions is
\citep[Proposition~5.4 and Definition~5.5]{HallRydh2023}; for schemes it
is also \citep[Exposé~XII, Proposition~6.5(i)]{SGA4}. The first
condition implies the second by forgetting the group structure, and
the second implies the third. Suppose the third holds and let
\(f:Y\to X\) be finite. Finite direct image commutes with arbitrary
base change \citep[Tag~0959]{Stacks}. Therefore the restriction map
for \(f_*\underline{\mathbf F_2}\) identifies with
\[
 \Gamma(Y,\underline{\mathbf F_2})\longrightarrow
 \Gamma(Y\times_X Z,\underline{\mathbf F_2}).
\]
A section of a constant two-element sheaf specifies a clopen subset,
so this is precisely the fourth condition.

For completeness, put \(B=\Gamma(X,\mathcal O_X)\) and
\(J=\ker[B\to\Gamma(Z,\mathcal O_Z)]\).
Let \(B\to C\) be étale and let \(\sigma:C\to B/J\) be a
\(B\)-algebra homomorphism. The injection
\(B/J\hookrightarrow\Gamma(Z,\mathcal O_Z)\) makes \(\sigma\) into
a section over \(Z\) of
\[
 W=X\times_{\operatorname{Spec}B}\operatorname{Spec}C\longrightarrow X.
\]
Condition \((H_0)\) extends it to a section over \(X\).
Composing that section with \(W\to\operatorname{Spec}C\) gives a
\(B\)-algebra map \(C\to\Gamma(X,\mathcal O_X)=B\).
Its reduction modulo \(J\) is \(\sigma\), since their compositions
with the injection into \(\Gamma(Z,\mathcal O_Z)\) agree.
The same étale-section criterion proves that \((B,J)\) is henselian.
This is the argument of \citep[Lemma~8, pp.~8--10]{Pippi2017}.
\end{proof}

\begin{corollary}[Proper and affine closed fibers]
\label{c6hens:proper-affine}
Let \(i:Z\hookrightarrow X\) satisfy \((H_0)\).
\begin{enumerate}
\item Suppose \(X\) is separated and of finite type over a henselian
ring pair \((A,I)\), that \(Z=X\times_A A/I\), and that \(Z\) is proper
over \(A/I\). Then \(X\) is proper over \(A\).
\item Suppose \(X\) is quasi-separated and \(Z\) is affine. Then \(X\)
is affine.
\end{enumerate}
In either case restriction is an isomorphism in every degree for every
torsion abelian étale sheaf.

\end{corollary}

\begin{proof}
In the first case, \citep[Tag~0CT9]{Stacks}, applied to the open-and-closed
subscheme \(Z\) of the entire closed fiber \(X\times_A A/I=Z\),
gives an open-and-closed subscheme \(W\subseteq X\), proper over \(A\),
whose closed fiber is \(Z\). The open immersion \(W\hookrightarrow X\)
has a section over \(Z\). Condition \((H_0)\), applied to its represented
étale sheaf, extends this to a section over \(X\). An open immersion
with a section is an isomorphism, so \(W=X\).
Proposition~\ref{proposition-proper-henselian-comparison} gives the
cohomology assertion.

In the second case the affine étale-neighborhood theorem
\citep[Theorem~1.2]{c6hens:AHHR2024}, applied to the identity \(Z\to Z\),
gives an affine scheme \(W\) and an étale morphism \(W\to X\) whose
pullback to \(Z\) is that identity. Again \((H_0)\) supplies a section
\(s:X\to W\). The morphism \(W\to X\) is separated: its relative
diagonal is the base change to \(W\times_X W\) of the closed absolute
diagonal of the affine scheme \(W\). Hence its section \(s\) is a
closed immersion. A closed subscheme of an affine scheme is affine.
Apply Proposition~\ref{c6hens:criteria} to the resulting affine pair.
\end{proof}

\begin{proposition}[Cohomology on the open complement]
\label{c6hens:supported}
Let \(i:Z\hookrightarrow X\) satisfy \((H_0)\), and let
\(j:U=X\setminus Z\hookrightarrow X\). No quasi-compactness assumption
is imposed.
\begin{enumerate}
\item Restriction on finite étale covers is fully faithful.
For every étale sheaf of groups \(\mathcal G\) on \(X\), the map of
pointed sets
\[
 H^1(X,\mathcal G)\longrightarrow H^1(Z,i^{-1}\mathcal G)
\]
is injective.
\item For every abelian sheaf \(\mathcal G\) on \(U\),
\[
 H^0(X,j_!\mathcal G)=H^1(X,j_!\mathcal G)=0.
\]
\item Restriction is an isomorphism in every degree for every torsion
abelian sheaf on \(X\) if and only if
\[
 H^q(X,j_!\mathcal G)=0\quad(q\geq2)
\]
for every torsion abelian sheaf \(\mathcal G\) on \(U\).
In particular this comparison holds if \(X\) has torsion étale
cohomological dimension at most one.
\end{enumerate}

\end{proposition}

\begin{proof}
If \(P,Q\) are torsors under \(\mathcal G\), the sheaf
\(\operatorname{Isom}_{\mathcal G}(P,Q)\) commutes with inverse image.
Indeed, after trivializing the torsors this assertion is the
corresponding identity for a copy of \(\mathcal G\); the local
identifications glue. Thus \((H_0)\) lifts every isomorphism of their
restrictions, proving injectivity on \(H^1\). If \(V,W\) are finite
étale covers of \(X\), the sheaf of maps from \(V\) to \(W\) is
finite locally constant, and its formation likewise commutes with
inverse image. Applying \((H_0)\) proves full faithfulness.
These are precisely the conclusions of
\citep[Exposé~XII, Proposition~6.5(i) and Remark~6.7(3)]{SGA4};
the remark explicitly removes quasi-compactness and quasi-separatedness
for this implication.

Since \(i^{-1}j_!\mathcal G=0\), sections comparison and the first part
give the two asserted vanishings.
For an arbitrary abelian sheaf \(\mathcal F\) on \(X\), the stalkwise
open--closed sequence is exact:
\[
 0\longrightarrow j_!j^{-1}\mathcal F\longrightarrow\mathcal F
 \longrightarrow i_*i^{-1}\mathcal F\longrightarrow0.
\]
At a geometric point of \(U\) the first map is an isomorphism and the
last term is zero; at a geometric point of \(Z\) the last map is an
isomorphism and the first term is zero
\citep[Tag~095L]{Stacks}. Closed direct image is exact and
\(H^q(X,i_*\mathcal H)=H^q(Z,\mathcal H)\)
\citep[Tags~03QP and~04CA]{Stacks}.
The resulting long exact sequence, together with the degree-zero and
degree-one vanishings already proved, gives sufficiency in the third
part. Conversely, apply all-degree comparison to
\(\mathcal F=j_!\mathcal G\). This is a torsion sheaf whenever
\(\mathcal G\) is torsion. The final assertion follows directly from
the definition of torsion cohomological dimension.
\end{proof}

\begin{proposition}[Finite-presentation cyclic torsor test]
\label{c6hens:cyclic-torsors}
Let \(i:Z\hookrightarrow X\) satisfy \((H_0)\), with \(X\)
quasi-compact and quasi-separated, and put
\(j:U=X\setminus Z\hookrightarrow X\).
The following are equivalent:
\begin{enumerate}
\item \(H^2(X,j_!\mathcal G)=0\) for every torsion abelian
sheaf \(\mathcal G\) on \(U\);
\item restriction on \(H^1\) is surjective for every torsion abelian
étale sheaf on \(X\);
\item for every finite morphism \(f:Y\to X\), every prime \(\ell\)
and every \(\nu\geq1\), every torsor under
\(\underline{\mathbf Z/\ell^\nu\mathbf Z}\) on \(Y\times_X Z\)
extends to such a torsor on \(Y\).
\end{enumerate}
It suffices in the third condition to test finite morphisms of finite
presentation. Under these equivalent conditions, restriction on
\(H^2\) is injective for every torsion abelian sheaf on \(X\).

\end{proposition}

\begin{proof}
The open--closed sequence in Proposition~\ref{c6hens:supported}
shows that the first condition implies the second. Its same long exact
sequence shows that the first condition implies the asserted
injectivity on \(H^2\).

To prove the converse, first let \(\mathcal K\) be any torsion abelian
sheaf on \(X\), and embed it into an injective abelian sheaf
\(\mathcal I\). For every object \(V\) of the small étale site,
\(\mathcal I(V)\) is divisible: multiplication by an integer
\(m\geq1\) on the free abelian sheaf generated by \(V\) is injective,
as one checks on geometric stalks; apply injectivity of \(\mathcal I\)
to that monomorphism. Consequently
\[
 0\longrightarrow\mathcal I[m]\longrightarrow\mathcal I
 \xrightarrow{m}\mathcal I\longrightarrow0
\]
is exact and multiplication by \(m\) remains surjective on global
sections. Its long exact sequence gives
\(H^q(X,\mathcal I[m])=0\) for every \(q>0\). Since étale cohomology
on a quasi-compact quasi-separated scheme commutes with filtered
colimits \citep[Tag~03Q5]{Stacks}, the torsion sheaf
\[
 \mathcal T=\varinjlim_r\mathcal I[r!]
\]
is acyclic for global sections and contains \(\mathcal K\).

Now set \(\mathcal K=j_!\mathcal G\) and
\(\mathcal Q=\mathcal T/\mathcal K\). Both \(\mathcal T\) and
\(\mathcal Q\) are torsion, and
\(i^{-1}\mathcal T\simeq i^{-1}\mathcal Q\).
The second condition and \(H^1(X,\mathcal T)=0\) imply
\(H^1(Z,i^{-1}\mathcal T)=0\). Injectivity of comparison for
\(\mathcal Q\), from Proposition~\ref{c6hens:supported}, then implies
\(H^1(X,\mathcal Q)=0\). The cohomology sequence of
\(0\to\mathcal K\to\mathcal T\to\mathcal Q\to0\)
gives \(H^2(X,\mathcal K)=0\).

For finite \(f:Y\to X\), finite direct image is exact and commutes
with base change \citep[Tags~03QP and~0959]{Stacks}. Comparison for
\(f_*\underline{\mathbf Z/\ell^\nu\mathbf Z}\) therefore identifies
with cyclic torsor comparison on \(Y\) and \(Y\times_X Z\). This proves
that the second condition implies the third.

Conversely, assume only the stated finite-presentation cyclic test.
For a constructible abelian sheaf \(\mathcal F\) on \(X\), the finite
direct-image embedding theorem
\citep[Tag~09Z7(2)]{Stacks} gives a monomorphism
\[
 \mathcal F\lhook\joinrel\longrightarrow
 \mathcal E=\bigoplus_{a=1}^r(f_a)_*\underline{M_a},
\]
where each \(f_a:Y_a\to X\) is finite and finitely presented and each
\(M_a\) is a finite abelian group. Write each \(M_a\) as a finite
direct sum of cyclic groups of prime-power order. The cyclic
hypothesis and finite direct-image comparison imply surjectivity of
\(H^1(X,\mathcal E)\to H^1(Z,i^{-1}\mathcal E)\).

Here is the monomorphism transfer explicitly. Set
\(\mathcal Q=\mathcal E/\mathcal F\), and take
\(\alpha\in H^1(Z,i^{-1}\mathcal F)\). Its image in
\(H^1(Z,i^{-1}\mathcal E)\) lifts to
\(\beta\in H^1(X,\mathcal E)\). The image of \(\beta\) in
\(H^1(X,\mathcal Q)\) restricts to zero. By
Proposition~\ref{c6hens:supported} it is zero, so \(\beta\) lifts to
\(\alpha_0\in H^1(X,\mathcal F)\). The difference
\(\alpha-\alpha_0|_Z\) belongs to the image of the boundary from
\(\Gamma(Z,i^{-1}\mathcal Q)\). Condition \((H_0)\) lifts that
section of \(\mathcal Q\) to \(X\), and adding its boundary to
\(\alpha_0\) produces a lift of \(\alpha\).
This is the abelian specialization of
\citep[Exposé~XII, Corollary~6.6(ii)]{SGA4}.

Every torsion abelian sheaf is a filtered colimit of constructible
abelian sheaves \citep[Tag~03SA(2)]{Stacks}.
The closed subscheme \(Z\), like \(X\), is quasi-compact and
quasi-separated. Inverse image commutes with these colimits, and
cohomology on both schemes does also \citep[Tag~03Q5]{Stacks}.
Taking the colimit of the established surjections proves the second
condition for every torsion abelian sheaf. This proves at once the
full equivalence and the finite-presentation refinement. The
underlying general dévissage is
\citep[Exposé~XII, Proposition~6.5(iii), with \(n=1\) and all primes]{SGA4}.
\end{proof}

\subsection{Henselized affine covers and their intersections}

We retain the following condition on a closed immersion
\(i:Z\hookrightarrow X\):
\[
 (H_0)\qquad
 \Gamma(X,\mathcal F)\xrightarrow{\sim}
 \Gamma(Z,i^{-1}\mathcal F)
 \quad\text{for every sheaf of sets on }X_{\text{ét}}.
\]
It supplies a cover by affine henselian pairs.  Torsion cohomology
descends along this cover, although its intersections need not satisfy
the same condition.

\begin{proposition}[A cover by affine henselian pairs]
\label{c6hens:henselized-affine-cover}
Let \(X\) be quasi-compact and quasi-separated, and let
\(i:Z\hookrightarrow X\) satisfy \((H_0)\).  Choose finitely many
affine opens \(U_a=\operatorname{Spec}(A_a)\) whose union contains
\(Z\), and write
\(Z\cap U_a=\operatorname{Spec}(A_a/I_a)\).  Put
\[
 W=\coprod_a\operatorname{Spec}(A_a^h),
 \qquad A_a^h=(A_a)^h_{I_a}.
\]
Then \(W\to X\) is fpqc and is a \(v\)-cover.  Each pair
\((A_a^h,I_aA_a^h)\) is henselian.  For every torsion abelian
\'{e}tale sheaf \(\mathcal F\) on \(X\), the augmentation induces
an equivalence
\[
 R\Gamma(X,\mathcal F)
 \simeq
 \operatorname{Tot}_{[n]\in\Delta}
 R\Gamma\bigl(W^{\times_X(n+1)},
          \mathcal F|_{W^{\times_X(n+1)}}\bigr).
\]

\end{proposition}

\begin{proof}
We first show that every nonempty closed subset of \(X\) meets
\(Z\).  If a closed subset \(T\) missed \(Z\), the sheaf
represented by \(X\setminus T\) would have a section on \(Z\).
Condition \((H_0)\) would give a section on \(X\), forcing
\(T=\varnothing\).  Applying this observation to
\(\overline{\{x\}}\), we see that every \(x\in X\) specializes
to some \(z\in Z\).  In particular the opens \(U_a\) cover \(X\).

The map \(A_a\to A_a^h\) is flat and induces an isomorphism
modulo \(I_a\), by \citep[Tag~0AGU]{Stacks}.  Thus each point
of \(Z\cap U_a\) lifts to \(\operatorname{Spec}(A_a^h)\).
Given \(x\) and a specialization \(z\in Z\), choose \(U_a\)
containing \(z\); it also contains \(x\).  Flat morphisms lift
generizations \citep[Tag~03HV]{Stacks}, so the lift of \(z\)
has a generization over \(x\).  Hence \(W\to X\) is surjective
and flat.

For every affine open \(V\subset X\), the intersection
\(U_a\cap V\) is quasi-compact because \(X\) is quasi-separated.
Its inverse image under the affine morphism
\(\operatorname{Spec}(A_a^h)\to U_a\) is quasi-compact.  There
are only finitely many indices, so the inverse image of \(V\)
in \(W\) is quasi-compact.  This proves that \(W\to X\) is
fpqc.  The assertion about henselian pairs is part of the
construction of henselization.

We verify the valuative assertion directly.  Given a valuation ring
\(R\) and a map \(\operatorname{Spec}(R)\to X\), set
\(Y=W\times_X\operatorname{Spec}(R)\).  Choose a point \(y\in Y\)
above the closed point of \(\operatorname{Spec}(R)\).  Flatness
gives a prime \(\mathfrak q\) of \(\mathcal O_{Y,y}\) contracting
to zero in \(R\).  The local domain
\[
 S=\mathcal O_{Y,y}/\mathfrak q
\]
contains \(R\), with maximal ideal contracting to
\(\mathfrak m_R\).  There is a valuation ring \(R'\) of
\(\operatorname{Frac}(S)\) dominating \(S\)
\citep[Tag~00IA]{Stacks}.  Consequently \(R\hookrightarrow R'\)
is injective and local, and
\(\operatorname{Spec}(R')\to\operatorname{Spec}(S)\to Y\)
is the required lift.  This proves the \(v\)-covering property.

For the cohomological assertion we use the \(v\)-descent theorem
of Bhatt and Mathew \citep[Lemma~5.1 and Proposition~5.2]{C4B24BhattMathew};
their Theorem~5.4 gives arc-descent as well.  The theorem applies
to arbitrary torsion abelian sheaves, without bounded-exponent or
constructibility assumptions.  Its affine-base formulation applies
after every affine \'{e}tale base change \(V\to X\).  To make the
gluing explicit, write
\(p_n:W^{\times_X(n+1)}\to X\).  The augmentation of complexes
of \'{e}tale sheaves
\[
 \mathcal F\longrightarrow
 \operatorname{Tot}_{[n]\in\Delta}Rp_{n*}p_n^{-1}\mathcal F
\]
becomes an equivalence after derived evaluation on every such
\(V\), by that theorem.  These objects form a basis of the
small \'{e}tale site, so the augmentation is an equivalence.
Applying \(R\Gamma(X,-)\), which preserves limits, proves the
formula.  Its terms are derived global sections; no acyclicity
or henselianity of the intersections is asserted.
\end{proof}

The next example places the quadratic-idempotent phenomenon in
Moret-Bailly's tensor-product example
\citep[Tag~0FWU]{Stacks} inside the first intersection of this
cover.  We give an explicit idempotent, including a proof that
it does not vanish before restriction to the closed fiber.

\begin{proposition}[An intersection with a component outside the closed fiber]
\label{c6hens:cech-obstruction}
Let \(k\) be a field of characteristic zero and set
\[
 \begin{gathered}
 A=k[[x,t]],\qquad X=\operatorname{Spec}(A),\qquad Z=V(t),\\
 B=(A[1/x])^h_{(t)},\qquad C=B\otimes_A B.
 \end{gathered}
\]
The pair \((X,Z)\) satisfies \((H_0)\).  However, restriction
\[
 \Gamma\bigl(\operatorname{Spec}(C),\underline{\{0,1\}}\bigr)
 \longrightarrow
 \Gamma\bigl(\operatorname{Spec}(C/tC),\underline{\{0,1\}}\bigr)
\]
is not injective.  The scheme \(\operatorname{Spec}(C)\) is an
open and closed summand of the first \v{C}ech intersection of
the henselized cover
\[
 X\amalg\operatorname{Spec}(B)\longrightarrow X
\]
associated with the affine open cover \(\{X,D(x)\}\).
The morphism
\[
 \operatorname{Spec}(C^h_{(t)})\longrightarrow\operatorname{Spec}(C)
\]
is neither a \(v\)-cover nor an arc-cover.

\end{proposition}

\begin{proof}
We have \(A=k[[x]][[t]]\), so \(A\) is \((t)\)-adically
complete.  Hence \((A,(t))\) is henselian
\citep[Tag~0ALJ]{Stacks}.  The comparison of sections for affine
henselian pairs gives \((H_0)\) for \((X,Z)\)
\citep[Tag~09ZH]{Stacks}.

We have \(B/tB=k((x))\).  Hensel's lemma applied to
\(T^2-(x^2+t)\) and its simple residual root \(x\) gives
\[
 b\in B,\qquad b^2=x^2+t,\qquad b\equiv x\pmod {tB}.
\]
The element \(b\) is a unit, since \(tB\) is contained in the
Jacobson radical and its residue \(x\) is a unit.  Put
\[
 b_1=b\otimes1,\qquad b_2=1\otimes b,\qquad
 z=b_2b_1^{-1},\qquad e=\frac{1-z}{2}\in C.
\]
We have \(z^2=1\), and hence \(e^2=e\).  Reduction modulo
\(t\) identifies both \(b_1\) and \(b_2\) with \(x\), under
\[
 C/tC
 \simeq k((x))\otimes_{k[[x]]}k((x))
 \simeq k((x)).
\]
Thus \(e\) reduces to zero, and \(e\ne1\).

To prove \(e\ne0\), let \(K=\operatorname{Frac}(A)\).  The
element \(x^2+t\) is not a square in \(K\).  Indeed, the
formal coordinate change \(u=t+x^2\) identifies \(A\) with
\(k[[x,u]]\).  The order in \(u\) extends from this domain to
an integer-valued valuation on \(K^\times\); it takes the value
one on \(u\), whereas it is even on squares.

Since \(A\to B\) is flat and \(B/tB\ne0\), lifting the
generic point from the point over \((t)\subset A\) gives a
prime \(\mathfrak q\subset B\) with
\(\mathfrak q\cap A=(0)\).  Set
\(L=\operatorname{Frac}(B/\mathfrak q)\), and still denote the
image of \(b\) by \(b\).  Then \(K\subset L\) and
\(b\notin K\).  Choose a \(K\)-linear map
\(\lambda:L\to K\) with \(\lambda(1)=0\) and
\(\lambda(b)=1\).  It detects the tensor difference:
\[
 (\lambda\otimes\operatorname{id})
       (b\otimes1-1\otimes b)=1.
\]
Consequently \(b_1-b_2\) is nonzero in \(C\), since its image
under \(C\to L\otimes_K L\) is nonzero.  Dividing by the
unit \(2b_1\) proves \(e\ne0\).

The idempotent \(e\) defines the nonempty open and closed
subset \(D(e)\subset\operatorname{Spec}(C)\), disjoint from
\(V(t)\).  Its characteristic section of the constant
two-element sheaf and the zero section are distinct but have
equal restrictions to \(V(t)\).  This proves noninjectivity.

As \((A,(t))\) is already henselian, the cover associated with
\(\{X,D(x)\}\) is \(X\amalg\operatorname{Spec}(B)\to X\).
Writing \(W=X\amalg\operatorname{Spec}(B)\), we have
\[
 \begin{split}
 W\times_XW\simeq{}&X\amalg\operatorname{Spec}(B)\\
                   &\amalg\operatorname{Spec}(B)
                    \amalg\operatorname{Spec}(C).
 \end{split}
\]
This gives the stated open and closed summand.

Finally, the image of \(e\) in \(C^h_{(t)}\) is an idempotent
in \(tC^h_{(t)}\), hence in its Jacobson radical.  Such an
idempotent is zero, because \(1-e\) is a unit and
\(e(1-e)=0\).  The map on spectra therefore misses \(D(e)\).
Choose a point \(c\in D(e)\).  Its residue field
\(\kappa(c)\), a valuation ring of rank zero, sends \(e\) to
one.  Every extension of valuation rings preserves this value,
whereas a lift to \(\operatorname{Spec}(C^h_{(t)})\) would
send \(e\) to zero.  No such lift exists, proving failure of
both valuative covering criteria.
\end{proof}

The example shows why the cohomological totalization in
Proposition~\ref{c6hens:henselized-affine-cover} must use the
actual intersections.  Replacing an intersection by its
henselization along the closed fiber can remove a component;
the replacement is then not even a valuative cover.

\subsection{The puncture of a henselian completion}

\begin{theorem}[Fujiwara--Gabber comparison]
\label{c6compare:punctured-completion}
Let \((A,I)\) be a henselian pair with \(I\) finitely generated. Set
\[
 \widehat A=\varprojlim_n A/I^n,\qquad
 U=\operatorname{Spec}A\setminus V(I),\qquad
 \widehat U=\operatorname{Spec}\widehat A\setminus V(I\widehat A).
\]
For the natural morphism \(p:\widehat U\to U\) and every torsion
abelian sheaf \(\mathcal G\) on the small étale site of \(U\),
restriction induces
\[
 R\Gamma(U,\mathcal G)\simeq
 R\Gamma(\widehat U,p^{-1}\mathcal G).
\]
Neither Noetherianity nor a common annihilating integer for
\(\mathcal G\) is required.
\end{theorem}

This is the Fujiwara--Gabber theorem in the stated generality,
\citet[Theorem~6.11 and Remark~6.12]{C4B24BhattMathew}.
Their proof extends the coefficient sheaf by zero and combines
arc-excision, affine henselian comparison, and completion descent.
Remark~6.12 distinguishes Fujiwara's Noetherian theorem from
Gabber's generalization in ILO, Expos\'e~XX, \S4.4.

\begin{theorem}[Nonabelian henselian comparison]
\label{c6compare:nonabelian}
The following comparisons hold for torsion sheaves of spaces.
Here this means a truncated étale sheaf whose restriction to every
quasi-compact quasi-separated open is a filtered colimit of
constructible sheaves with \(\pi\)-finite stalks.
\begin{enumerate}
\item Let \((A,I)\) be a henselian pair, let \(Y\) be proper over
\(A\), and put \(i:Y_0=Y\times_A A/I\hookrightarrow Y\).
For every such sheaf \(\mathcal E\),
\[
 \Gamma_{\text{ét}}(Y,\mathcal E)
 \simeq\Gamma_{\text{ét}}(Y_0,i^{-1}\mathcal E),
 \qquad
 \widehat\Pi^{\text{ét}}_\infty(Y_0)
 \simeq\widehat\Pi^{\text{ét}}_\infty(Y).
\]
In particular this applies to \(Y=\operatorname{Spec}A\).
\item Suppose additionally that \(I\) is finitely generated.
For every open \(U\subset\operatorname{Spec}A\) containing
\(\operatorname{Spec}A\setminus V(I)\), put
\(\widehat U=U\times_A\widehat A\) and let
\(p:\widehat U\to U\) be the projection. Then
\[
 \Gamma_{\text{ét}}(U,\mathcal E)
 \simeq\Gamma_{\text{ét}}(\widehat U,p^{-1}\mathcal E),
 \qquad
 \widehat\Pi^{\text{ét}}_\infty(\widehat U)
 \simeq\widehat\Pi^{\text{ét}}_\infty(U).
\]
\end{enumerate}
The hat on \(\Pi_\infty\) denotes profinite completion of the
étale homotopy type; \(\Gamma_{\text{ét}}\) is the
space of sections.
\end{theorem}

These are \citet[Definition~1.9, Notation~2.33,
Corollaries~2.34 and~2.36]{HHW2024}. The proofs reduce the
nonabelian assertion to the comparison for sheaves of sets and
abelian torsion coefficients. For completeness, the arbitrary-open
form has no hidden quasi-compactness assumption: write
\(U_0=\operatorname{Spec}A\setminus V(I)\), and cover \(U\)
by \(W=U_0\cup V\) with \(V\) affine open in \(U\).
Every finite intersection of these opens is quasi-compact and
quasi-separated, contains \(U_0\), and therefore satisfies the
cited comparison. Étale sheaf descent gives the comparison on
\(U\). Applying it to constant \(\pi\)-finite spaces gives
the assertion about profinite homotopy types.

\subsection{Two failures with nontorsion coefficients}

The nodal example below is the construction of
K.~\v{C}esnavi\v{c}ius reported in
\citet[Example~3.1]{c6hens:AHHR2024}.
The normalization calculation specifies the whole degree-one group
and a generator.

\begin{proposition}[Constant integers on a nodal closed fiber]
\label{c6hens:nodal-integers}
Put
\[
 f=y^2-x^2(x+1),\qquad
 A=\varprojlim_{r\geq1}\mathbb C[x,y]/(f^r),\qquad
 X=\operatorname{Spec}A,\qquad Z=V(f).
\]
Then \((A,fA)\) is a Noetherian henselian pair, and \(X\) is regular
and integral. The pair \((X,Z)\) satisfies \((H_0)\), and comparison
holds in every degree for every torsion abelian étale sheaf, whereas
\[
 H^1(X,\underline{\mathbf Z})=0,\qquad
 H^1(Z,\underline{\mathbf Z})\simeq\mathbf Z.
\]
\end{proposition}

\begin{proof}
The completion is Noetherian and has
\(A/fA=\mathbb C[x,y]/(f)\). The polynomial ring is a regular
G-ring, so its completion map is regular
\citep[Tag~0AH2]{Stacks}; flat ascent of regularity
\citep[Tag~031E]{Stacks} makes \(A\) regular.
Completeness makes \((A,fA)\) henselian
\citep[Tag~0ALJ]{Stacks}. Proposition~\ref{c6hens:criteria}
therefore gives \((H_0)\) and all the torsion comparisons.

The rational function \(x^2(x+1)\) has odd valuation at \(x=-1\),
so it is not a square in \(\mathbb C(x)\). Hence \(f\) is
irreducible and \(A/fA\) is a domain. Henselian lifting of
idempotents makes \(\operatorname{Spec}A\) connected. A regular
Noetherian scheme is normal, and its finitely many irreducible
components are disjoint, since every local ring is a domain.
Those components are open and closed, so connectedness makes
\(A\) a domain.

We use the integral-constant vanishing of
\citep[Exposé~IX, Proposition~3.6(ii)]{SGA4}. Its mechanism in
the present case can be recalled directly. For a normal integral
Noetherian scheme \(T\), let
\(\eta:\operatorname{Spec}K(T)\to T\) be its generic point.
Every strict localization is irreducible; computing stalks
therefore identifies
\(\underline{\mathbf Z}_T\) with
\(\eta_*\underline{\mathbf Z}_{\operatorname{Spec}K(T)}\).
The Leray edge map injects its first cohomology into
\[
 H^1(\operatorname{Spec}K(T),\underline{\mathbf Z})=0.
\]
The last equality follows because a continuous homomorphism
from the profinite absolute Galois group to the discrete
torsion-free group \(\mathbf Z\) has finite, hence zero, image.
This proves the needed vanishing both for \(X\) and for
\(\mathbb A^1_{\mathbb C}\).

The normalization of \(Z\) is
\[
 \nu:\mathbb A^1_{\mathbb C}\longrightarrow Z,\qquad
 u\longmapsto(u^2-1,u(u^2-1)).
\]
Indeed \(u^2=x+1\) proves finiteness, and \(u=y/x\) on
\(D(x)\) proves birationality. The only singular point is
\(o=(0,0)\), with inverse images \(u=1,-1\); the map is an
isomorphism elsewhere. If \(a:\{o\}\hookrightarrow Z\),
the diagonal and the difference of the two branch values give
an exact sequence of étale abelian sheaves
\[
 0\longrightarrow\underline{\mathbf Z}_Z
 \longrightarrow\nu_*\underline{\mathbf Z}_{\mathbb A^1}
 \longrightarrow a_*\underline{\mathbf Z}_{\{o\}}
 \longrightarrow0.
\]
Away from \(o\) the first map is an isomorphism, and at its
geometric stalk the sequence is
\(0\to\mathbf Z\to\mathbf Z^2\to\mathbf Z\to0\), with
diagonal and difference maps. This verifies exactness.
Finite direct image is exact and computes cohomology on the
source \citep[Tag~03QP]{Stacks}. The global difference map
\[
 \mathbf Z=H^0(\mathbb A^1,\underline{\mathbf Z})
 \longrightarrow H^0(\{o\},\underline{\mathbf Z})=\mathbf Z
\]
is zero. Its long exact sequence, with the vanishing just
proved, yields \(H^1(Z,\underline{\mathbf Z})\simeq\mathbf Z\).
The connecting image of \(1\) is a generator. Pullback of a
constant sheaf is constant, so these are precisely the two
groups in the comparison.
\end{proof}

The next construction uses the explicit class of
\citet[Definition~1.3 and Theorem~3.2]{c6hens:GKU2026}.
That paper expressly reports substantial assistance from AI
tools and attributes the defining formula to ChatGPT~6 Astra.
We give the required nonvanishing argument, as well as its
translation to the inverse-image sheaf on the small étale site.

\begin{proposition}[The inverse image of the additive structure sheaf]
\label{c6hens:additive-inverse-image}
Let \(R\) be a henselian discrete valuation ring of
characteristic zero, with uniformizer \(t\) and residue field
\(k\). Put
\[
 B=(R[x])^h_{(t)},\qquad X=\operatorname{Spec}B,\qquad
 i:Z=\operatorname{Spec}(B/tB)\hookrightarrow X.
\]
Then \(Z\simeq\mathbb A^1_k\), the pair \((X,Z)\) satisfies
\((H_0)\), and
\[
 H^1(X,\mathcal O_X)=0,\qquad
 H^1(Z,i^{-1}\mathcal O_X)\ne0.
\]
Here inverse image is taken for abelian sheaves on the small
étale sites.
\end{proposition}

\begin{proof}
Henselization gives \(B/tB=k[x]\), and
Proposition~\ref{c6hens:criteria} gives \((H_0)\).
Quasi-coherent étale cohomology on the affine scheme \(X\)
gives \(H^1(X,\mathcal O_X)=0\)
\citep[Tag~03P2]{Stacks}.

Write \(\mathcal F=i^{-1}\mathcal O_X\). For
\(g=x,x-1,x(x-1)\), put
\[
 E_g=(R[x,1/g])^h_{(t)},\qquad U_g=D(g)\subset Z.
\]
The universal property of henselization identifies
\(E_g\) with \((B[1/g])^h_{(t)}\).
The morphism \(p_g:\operatorname{Spec}E_g\to X\) is
ind-étale \citep[Tag~0A02]{Stacks}. Its inverse image of
\(\mathcal O_X\) is \(\mathcal O_{\operatorname{Spec}E_g}\):
on geometric stalks the strict local rings at every étale
stage agree with that of the base, and finite presentation
of étale neighborhoods identifies the same strict
localization after passage to the filtered limit.
Let \(j_g:U_g\hookrightarrow\operatorname{Spec}E_g\)
be the closed fiber. Since \(p_gj_g=i|_{U_g}\),
sections comparison for the henselian pair \((E_g,tE_g)\)
gives, compatibly with restriction,
\[
 \Gamma(U_g,\mathcal F)
 =\Gamma(U_g,j_g^{-1}\mathcal O_{\operatorname{Spec}E_g})
 =E_g.
\]
The two opens \(U_x,U_{x-1}\) cover \(Z\).
Their Mayer--Vietoris sequence gives an injection
\[
 \frac{E_{x(x-1)}}{\operatorname{im}E_x+
                         \operatorname{im}E_{x-1}}
 \lhook\joinrel\longrightarrow H^1(Z,\mathcal F).
\]
In \(E_{x(x-1)}\), Hensel's lemma determines
\[
 c=1+2w,\qquad
 w^2+w=\frac{t}{x(x-1)},\qquad w\equiv0\pmod t.
\]
The derivative at the specified residual root is \(1\).
Thus this construction works also when \(k\) has
characteristic \(2\). We have
\[
 c^2=1+\frac{4t}{x(x-1)}.
\]

We show that \(c\notin\operatorname{im}E_x+
\operatorname{im}E_{x-1}\). The argument is the quadratic
obstruction of
\citet[Lemma~3.1 and proof of Theorem~3.2]{c6hens:GKU2026},
using the two simple poles to read the valuations.
First assume \(R\) complete and set \(K=\operatorname{Frac}R\),
\(F=K(x)\). The rings \(E_g\) are Noetherian, \(t\)-torsion
free, and \(t\)-adically separated
\citep[Tag~0AGV]{Stacks}, with quotient
\(E_g/tE_g=k[x,1/g]\). They are domains: the first nonzero
\(t\)-adic terms of two nonzero elements have nonzero
product in this domain. The restriction maps into
\(E_{x(x-1)}\) are injective. Indeed a kernel element is
divisible by \(t\) by injectivity modulo \(t\); torsion
freeness in the target permits repetition, and separatedness
in the source makes that element zero. All these rings
therefore sit in one field. Their elements are algebraic
over \(F\), since their étale stages have finite-dimensional
generic fibers.

Suppose \(c=u+v\), where \(u\in E_x\) and \(v\in E_{x-1}\).
The map
\[
 R[x,(x-1)^{-1}]\longrightarrow R[[x]]
\]
extends to \(E_{x-1}\), since \(R[[x]]\) is \(t\)-adically
complete. This extension is injective by the same iterative
divisibility argument, using the injection
\(k[x,(x-1)^{-1}]\hookrightarrow k[[x]]\).
Consequently \(F(v)\) embeds into \(K((x))\), compatibly
with \(F\). The rational function \(c^2\) has valuation
\(-1\) at \(x=0\), whereas a square in \(K((x))\) has even
valuation. Hence \(c\notin F(v)\). Replacing \(x\) by
\(x-1\), the map \(E_x\hookrightarrow R[[x-1]]\)
similarly shows \(c\notin F(u)\).

For completeness, these two exclusions contradict an
elementary algebraic fact. If \(c=u+v\ne0\) is algebraic
over a characteristic-zero field \(F\), with \(c^2\in F\),
and \(c\) lies in neither \(F(u)\) nor \(F(v)\), then
\[
 L=F(u,v)=F(u,c)=F(v,c)
\]
is quadratic over each of \(F(u)\) and \(F(v)\).
Let \(\sigma\) fix \(v\) and negate \(c\), and let
\(\tau\) fix \(u\) and negate \(c\).
Both are \(F\)-automorphisms of \(L\). Their composite
fixes \(c\) and sends \(u\) to \(u-2c\); its \(n\)-th
power sends \(u\) to \(u-2nc\). These values are distinct,
contradicting finiteness of \(\operatorname{Aut}_F(L)\).
This excludes the proposed decomposition.

For an arbitrary henselian \(R\), a decomposition would
map by functoriality of henselization to one over its
complete discrete valuation ring \(\widehat R\).
The distinguished \(w\) maps to the distinguished root
there by uniqueness, and \(t\) remains nonzero.
The complete case excludes that decomposition.
Thus the class of \(c\) in the displayed quotient is
nonzero, and its Mayer--Vietoris image proves
\(H^1(Z,i^{-1}\mathcal O_X)\ne0\).
\end{proof}

\space
\section{Pro-objects and sections in scheme limits}
\label{sec:known-pro-limits}
\emph{Methods: cofiltered diagrams, constant pro-objects, affine transition
maps and filtered colimits of quasi-coherent modules.}

\begin{remark}[The category of pro-objects]
\label{c2knowngeom:pro-category}
For a category \(\mathcal C\), its pro-category has cofiltered
diagrams in \(\mathcal C\) as objects, using index categories in
a fixed universe.  If \(F:I\to\mathcal C\) and
\(G:J\to\mathcal C\) are such diagrams, then
\[
 \operatorname{Hom}_{\operatorname{Pro}(\mathcal C)}(F,G)
   =\varprojlim_{j\in J}\,
      \varinjlim_{i\in I^{\mathrm{op}}}
          \operatorname{Hom}_{\mathcal C}(F_i,G_j).
\]
The functor \(c:\mathcal C\to\operatorname{Pro}(\mathcal C)\)
that assigns the constant diagram is fully faithful.

For precision, a cofiltered diagram \(F\) is essentially constant
with value \(X\) if there is a cone \(u_j:X\to F_j\), an index
\(i\), and a map \(r:F_i\to X\) such that \(ru_i=1_X\) and,
for every \(j\), there are \(a:k\to i\) and \(b:k\to j\) with
\[
 F(b)=u_j\,r\,F(a).
\]
This condition is equivalent to \(F\simeq cX\) in the pro-category.
\end{remark}

\sourcecredit{This construction and the characterization are recalled in
\citep[Remark~4.22.5, Tag~05PX; Definition~4.22.1]{Stacks}.
The colimit in the formula uses \(I^{\mathrm{op}}\) because
precomposition reverses arrows.  The cited remark states the
construction without giving a separate proof.}

\begin{lemma}[Pro-objects and covariant functors]
\label{known-pro-objects-covariant-functors}
Let $F:\mathcal I\to\mathcal C$ and $G:\mathcal J\to\mathcal C$ be
cofiltered diagrams, with the usual size conventions for pro-objects. Define
\[
 A_F(X)=\varinjlim_{i\in\mathcal I^{\mathrm{op}}}\operatorname{Hom}_{\mathcal C}(F(i),X),\qquad
 A_G(X)=\varinjlim_{j\in\mathcal J^{\mathrm{op}}}\operatorname{Hom}_{\mathcal C}(G(j),X).
\]
There are canonical identifications
\[
 \operatorname{Hom}_{\operatorname{Pro}(\mathcal C)}(F,G)
 \simeq \varprojlim_j\varinjlim_{i\in\mathcal I^{\mathrm{op}}}
             \operatorname{Hom}_{\mathcal C}(F(i),G(j))
 \simeq \operatorname{Nat}(A_G,A_F).
\]
Under the second identification, a natural transformation is evaluated on
the class of $\operatorname{id}_{G(j)}$ for each $j$. In particular the
direction of the natural transformation is from $A_G$ to $A_F$.
\end{lemma}
See \cite[Remark 4.22.7, Tag 0G2X]{Stacks}.

\begin{lemma}[Sections in an inverse limit]
\label{known-stacks-01Z0}
Let \(S=\varprojlim_{i\in I}S_i\) be the limit of a directed inverse
system of quasi-compact and quasi-separated schemes with affine transition
maps \(f_{ji}:S_j\to S_i\). Write \(f_i:S\to S_i\) for its projections,
and choose \(0\in I\). If \(\mathcal F_0\) is quasi-coherent on \(S_0\),
put \(\mathcal F_i=f_{i0}^*\mathcal F_0\) for \(i\geq0\) and
\(\mathcal F=f_0^*\mathcal F_0\).
Then the natural map is an isomorphism
\[
 \varinjlim_{i\geq0}\Gamma(S_i,\mathcal F_i)
       \xrightarrow{\ \sim\ }\Gamma(S,\mathcal F).
\]
\cite[Situation~32.4.5, Tag~086P; Lemma~32.4.7, Tag~01Z0]{Stacks}
\end{lemma}

\subsection{Approximation of integral quasi-coherent algebras}
\label{c2knowngeom:integral-approximation}

\begin{lemma}[Finite approximation of an integral algebra]
\label{c2knowngeom:integral-algebra-colimit}
Let \(X\) be a quasi-compact, quasi-separated scheme, and
let \(\mathcal A\) be a quasi-coherent
\(\mathcal O_X\)-algebra integral over \(\mathcal O_X\).
\begin{enumerate}
\item The finite quasi-coherent
\(\mathcal O_X\)-subalgebras of \(\mathcal A\), ordered
by inclusion, form a directed system with colimit
\(\mathcal A\).
\item There is a filtered system \((\mathcal A_\lambda)\)
of quasi-coherent \(\mathcal O_X\)-algebras such that each
\(\mathcal A_\lambda\) is finite as an
\(\mathcal O_X\)-module and finitely presented as an
\(\mathcal O_X\)-algebra, and
\[
\mathcal A\ \cong\ \varinjlim_\lambda\mathcal A_\lambda.
\]
\end{enumerate}
In the second assertion the algebras in the system need
not be subalgebras of \(\mathcal A\).
\end{lemma}

\sourcecredit{See \citep[Lemma~28.23.13, Tag~0817]{Stacks}.
Finite-type subalgebras of an integral algebra are finite.
For the second presentation, approximate generators and
relations by finite data; finitely many monic equations on
a finite affine cover ensure that sufficiently advanced
approximations are finite.}

\space
\section{Classical inputs for étale comparison}
\label{sec:known-etale-inputs}

\emph{Methods: geometric stalks, strict henselization and the adjunctions
for open and closed immersions.}

\subsection{Finite maps and closed immersions in the étale topology}
\label{c2knownetale:finite-closed}

The following facts are due to the Stacks Project and are stated here
with their full coefficient ranges.  All sheaves in this subsection are
on the small étale site.  A geometric point has an algebraically closed
field as its domain, as in \citep[Definition~59.29.1]{Stacks}.

\begin{proposition}[Stalks and higher direct images for a finite map]
\label{c2knownetale:finite-stalks}
Let \(f:X\to Y\) be finite.  Given
\(\bar y:\operatorname{Spec}\Omega\to Y\), let \(L_{\bar y}\) be the
finite set of maps \(\bar x:\operatorname{Spec}\Omega\to X\) satisfying
\(f\bar x=\bar y\).  For every sheaf of sets \(F\) on \(X\), restriction
induces a natural identification
\[
 (f_*F)_{\bar y}\simeq
       \prod_{\bar x\in L_{\bar y}} F_{\bar x}.
\]
For an abelian sheaf the right side can equally be written as the
finite direct sum.  Moreover
\[
 R^qf_*F=0\qquad(q>0)
\]
for every abelian sheaf \(F\).  In particular, \(f_*\) on abelian
étale sheaves is exact.
\end{proposition}

\sourcecredit{This is \citep[Proposition~59.55.2, Tag~03QP]{Stacks}.
Over a strict local base, a finite scheme decomposes into finitely many
strictly local schemes.  The source uses this decomposition to compute
the stalk and the vanishing of higher cohomology.  Neither torsion
coefficients nor a Noetherian hypothesis are required.}

\begin{proposition}[Arbitrary base change for finite direct image]
\label{c2knownetale:finite-base-change}
Let \(f:X\to Y\) be finite, let \(g:Y'\to Y\) be any morphism,
and write \(X'=X\times_Y Y'\), with projections
\(g':X'\to X\) and \(f':X'\to Y'\).  For every étale sheaf of
sets \(F\) on \(X\), the canonical map
\[
 g^{-1}f_*F\longrightarrow f'_* (g')^{-1}F
\]
is an isomorphism.
\end{proposition}

\sourcecredit{See \citep[Lemma~59.55.3, Tag~0959]{Stacks}.  At a geometric point of
\(Y'\), both sides have the product description of
Proposition~\ref{c2knownetale:finite-stalks}; the cartesian square
identifies their indexing sets.  No condition of flatness or
étaleness is imposed on \(g\).}

\begin{lemma}[Stalks along a closed immersion]
\label{c2knownetale:closed-stalks}
Let \(i:Z\hookrightarrow X\) be a closed immersion, and let \(G\)
be an étale sheaf of sets on \(Z\).  If \(\bar x\) lies outside
\(Z\), then \((i_*G)_{\bar x}\) is a singleton.  If \(\bar x\)
lies in \(Z\), it factors uniquely through a geometric point
\(\bar z\) of \(Z\), and the canonical map gives
\[
 (i_*G)_{\bar x}\simeq G_{\bar z}.
\]
\end{lemma}

\sourcecredit{This is \citep[Lemma~59.46.3, Tag~04FX]{Stacks}.
The proof uses the open complement for the first case and the
cofinality of induced étale neighborhoods for the second.}

\begin{proposition}[The essential image of closed direct image]
\label{c2knownetale:closed-essential-image}
Let \(i:Z\hookrightarrow X\) be a closed immersion and
\(j:U=X\setminus Z\hookrightarrow X\) its open complement.
The functor \(i_*\) is fully faithful on étale sheaves of sets and
on abelian étale sheaves.  Its essential image in the first category
consists of the sheaves \(F\) with \(j^{-1}F\) terminal; in the
second category it consists of those with \(j^{-1}F=0\),
equivalently those supported on \(Z\).  In both categories the
adjunction counit is an isomorphism
\[
 i^{-1}i_*G\xrightarrow{\ \sim\ }G.
\]
\end{proposition}

\sourcecredit{See \citep[Proposition~59.46.4, Tag~04CA]{Stacks}.
The adjunction maps are tested on the stalks described in
Lemma~\ref{c2knownetale:closed-stalks}.  In the category of sets,
the required sheaf on the complement is the terminal sheaf, whose
stalks are singletons.}

\begin{proposition}[The open--closed exact sequence]
\label{c2knownetale:open-closed-exact}
With \(i\) and \(j\) as above, every abelian étale sheaf \(F\)
on \(X\) has a canonical short exact sequence
\[
 0\longrightarrow j_!j^{-1}F
   \longrightarrow F
   \longrightarrow i_*i^{-1}F
   \longrightarrow 0.
\]
Here \(j_!\) denotes extension by zero, and both maps to and from
\(F\) are the adjunction maps.
\end{proposition}

\sourcecredit{This is \citep[Lemma~59.70.8, Tag~095L]{Stacks}.
At a geometric point of \(U\) the first map is the identity and
the last term vanishes; at a geometric point of \(Z\) the first
term vanishes and the second map is the identity.}

\subsection{Constructible presentations and embeddings}
\label{c2knownetale:constructible}

We use the constructibility conventions of
\citep[Definition~59.71.1, Tag~03RW]{Stacks}.  On each affine open,
a constructible sheaf admits a finite partition into constructible
locally closed subschemes on which it is locally constant.
Its fibers are finite sets for a sheaf of sets and finite abelian
groups for an abelian sheaf.  For a sheaf of modules over a
Noetherian ring \(\Lambda\), the required fibers are instead
finitely generated \(\Lambda\)-modules.

\begin{proposition}[Filtered constructible presentations]
\label{c2knownetale:constructible-colimits}
Let \(X\) be quasi-compact and quasi-separated.
\begin{enumerate}
\item Every étale sheaf of sets on \(X\) is a filtered colimit
of constructible sheaves of sets.
\item Every torsion abelian étale sheaf on \(X\) is a filtered
colimit of constructible abelian sheaves.
\item If \(\Lambda\) is Noetherian, every étale sheaf of
\(\Lambda\)-modules on \(X\) is a filtered colimit of
constructible \(\Lambda\)-module sheaves.
\end{enumerate}
\end{proposition}

\sourcecredit{These are the three assertions of
\citep[Lemma~59.73.2, Tag~03SA]{Stacks}.  The source builds finite
presentations from étale objects and their extensions by zero.
For a torsion abelian sheaf, it also uses the filtered union of the
subsheaves killed by positive integers, ordered by divisibility.
The proposition asserts a filtered colimit presentation; its
transition maps are not required to be injections.}

\begin{proposition}[Embedding into finite direct images of constants]
\label{c2knownetale:constructible-embedding}
Let \(X\) be quasi-compact and quasi-separated.
\begin{enumerate}
\item A constructible étale sheaf of sets \(F\) admits a
monomorphism
\[
 F\longrightarrow\prod_{a=1}^{r}(f_a)_*\underline{E_a},
\]
where each \(f_a:Y_a\to X\) is finite and finitely presented
and each \(E_a\) is a finite set.
\item A constructible abelian étale sheaf \(F\) admits a
monomorphism
\[
 F\longrightarrow\bigoplus_{a=1}^{r}(f_a)_*\underline{M_a},
\]
with \(f_a\) as above and each \(M_a\) a finite abelian group.
\item For a Noetherian ring \(\Lambda\), a constructible étale
\(\Lambda\)-module sheaf admits such a monomorphism with the
\(M_a\) finitely generated \(\Lambda\)-modules.
\end{enumerate}
In each case the constant sheaf is formed on \(Y_a\), and the
family of maps is finite.
\end{proposition}

\sourcecredit{See \citep[Lemma~59.74.4, Tag~09Z7]{Stacks}, which credits
SGA~4, Exposé~IX, Proposition~2.14.  The given proof descends
constructible data to a Noetherian approximation, applies the
Noetherian embedding theorem there, and uses finite-map base
change to return to \(X\).  The finite maps need not be étale.}

\subsection{Proper connectedness and topological sections}
\label{c2knownetale:proper-connected}

\begin{proposition}[Topological sections over a henselian pair]
\label{c2knownetale:proper-topological-sections}
Let \((A,I)\) be a henselian ring pair, let \(X\) be proper over
\(\operatorname{Spec}A\), and put \(Z=X\times_A A/I\).
For every sheaf of sets \(F\) on the underlying Zariski topological
space of \(X\), restriction is a bijection
\[
 \Gamma(X,F)\xrightarrow{\ \sim\ }\Gamma(Z,F|_Z).
\]
No Noetherian hypothesis on \(A\) is required.
\end{proposition}

\sourcecredit{This is \citep[Lemma~59.91.1, Tag~0A0B]{Stacks}.
The proof passes through Stein factorization, uses henselianity
for the resulting integral algebra, and applies a topological
sections criterion to the connected components.  The sheaves
in this proposition are on the Zariski space.}

\begin{proposition}[Geometric connectedness over a normal base]
\label{c2knownetale:normal-base-connectedness}
Let \(f:X\to S\) be proper, where \(S\) is normal and integral
with generic point \(\xi\).  Assume that \(X\) is reduced,
that the generic point of every irreducible component of \(X\)
maps to \(\xi\), and that the canonical homomorphism
\[
 \kappa(\xi)\longrightarrow
       H^0(X_\xi,\mathcal O_{X_\xi})
\]
is an isomorphism.  Then the canonical map
\(\mathcal O_S\to f_*\mathcal O_X\) is an isomorphism, and
every fiber of \(f\) is geometrically connected.
\end{proposition}

\sourcecredit{See \citep[Lemma~37.53.6, Tag~0AY8]{Stacks}.
In Stein factorization, reducedness and dominance of all the
components make the intermediate integral morphism birational.
Normality of \(S\) then identifies that intermediate scheme with
\(S\); the other part of the factorization has geometrically
connected fibers.}

\subsection{Canonical classes and open-cover cohomology}

\begin{lemma}[The normalized class on the multiplicative group]
\label{known-etale-gm-normalized-class}
Let $k$ be algebraically closed and let $n\ge1$ be invertible in $k$.
There is a canonical isomorphism
\[
 H^1_{\text{ét}}(\mathbf G_{m,k},\mu_n)\simeq\mathbf Z/n\mathbf Z
\]
under which the $\mu_n$-torsor $z\mapsto z^n$ represents $1$. These
generators are preserved by pullback along maps of algebraically closed
fields, including field automorphisms. Equivalently there are canonical
identifications
\[
 H^1_{\text{ét}}(\mathbf G_{m,k},\mathbf Z/n\mathbf Z)
 \simeq\operatorname{Hom}(\mu_n(k),\mathbf Z/n\mathbf Z),
\]
compatible with those field maps and automorphisms.
\end{lemma}
See \cite[Remark 59.69.5, Tag 0A44]{Stacks}.

\begin{lemma}[Étale Mayer--Vietoris]
\label{known-etale-mayer-vietoris}
Let $X=U\cup V$ be a union of two open subschemes of an arbitrary scheme,
and let $\mathcal F$ be an abelian sheaf on $X_{\text{ét}}$.
Writing $H^q(W)=H^q_{\text{ét}}(W,\mathcal F|_W)$, there is a
long exact sequence, functorial in $\mathcal F$,
\[
\begin{aligned}
0&\longrightarrow H^0(X)\longrightarrow H^0(U)\oplus H^0(V)
  \longrightarrow H^0(U\cap V)\longrightarrow H^1(X)\longrightarrow\cdots,\\
\cdots&\longrightarrow H^q(X)\longrightarrow H^q(U)\oplus H^q(V)
  \longrightarrow H^q(U\cap V)\longrightarrow H^{q+1}(X)
  \longrightarrow\cdots .
\end{aligned}
\]
The middle maps are the difference of the two restrictions. No Noetherian,
separatedness or torsion hypothesis is imposed.
\end{lemma}
See \cite[Lemma 59.50.1, Tag 0A50]{Stacks}.

\subsection{Henselian pairs}

\begin{lemma}[Characterizations of a henselian pair]
\label{known-henselian-pair-characterizations}
Let $A$ be a ring and $I\subset A$ an ideal. The following conditions are equivalent.
\begin{enumerate}
\item $(A,I)$ is henselian: $I\subset\operatorname{Jac}(A)$, and every
factorization of a monic polynomial modulo $I$ into two relatively prime monic
factors lifts to a factorization into monic polynomials over $A$.
\item Every $A$-algebra map $A'\to A/I$, for an étale $A$-algebra $A'$,
lifts to an $A$-algebra map $A'\to A$.
\item For every finite $A$-algebra $B$, the map $B\to B/IB$ induces a
bijection on idempotents.
\item The same idempotent condition holds for every integral $A$-algebra $B$.
\item $I\subset\operatorname{Jac}(A)$, and every polynomial
\[
 T^n(T-1)+a_nT^n+\cdots+a_1T+a_0,
 \qquad n\ge1,\quad a_0,\ldots,a_n\in I,
\]
has a root in $1+I$.
\end{enumerate}
The root in the last condition is unique.
\end{lemma}
See \cite[Lemma 15.11.6, Tag 09XI; Definition 15.11.1, Tag 09XE]{Stacks}.
The last criterion is attributed there to Gabber.

\subsection{Descent from one split geometric fiber}

\begin{lemma}[Finite étale descent from a split geometric fiber]
\label{known-ag-finite-etale-split-fibre}
Let $f:X\to S$ be flat, proper and of finite presentation, with
geometrically connected and reduced fibers. Connected fibers are taken
to be nonempty. Assume that $S$ is connected, and fix a geometric point
$\overline s$ of $S$. For a finite étale morphism $Y\to X$, the following
conditions are equivalent:
\begin{enumerate}
\item there is a finite étale morphism $T\to S$ and an isomorphism
  $\alpha:Y\xrightarrow{\sim}T\times_S X$ over $X$;
\item $Y\times_X X_{\overline s}\to X_{\overline s}$ is a finite
  disjoint union of copies of $X_{\overline s}$.
\end{enumerate}
When these conditions hold, the pair $(T,\alpha)$ is unique up to unique
isomorphism compatible with $\alpha$.
\end{lemma}
See \cite[Proposition 58.15.2, Tag 0C0J, proof and its split-fibre
criterion; Definition 5.7.1, Tag 004S]{Stacks}.

\begin{proposition}[Brauer residues and degree-equals-period covers for one exceptional curve]\label{c5agbasic28:581}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local
\(k\)-algebra of dimension two, with algebraically closed
coefficient and residue field \(k\) of characteristic \(p>0\).
Put \(U=\operatorname{Spec}R-\{\mathfrak m\}\).  Suppose that
there is a projective regular resolution
\(\pi:Y\to\operatorname{Spec}R\), an isomorphism over \(U\),
whose reduced exceptional fiber is one smooth connected
curve \(C\).  Write \(g=g(C)\) and \(C^2=-d<0\).
For every positive integer \(n\) prime to \(p\), residue gives
a canonical isomorphism
\[
       \operatorname{Br}'(U)[n]
          \simeq H^1(C,\mathbf Z/n\mathbf Z),
       \qquad |\operatorname{Br}'(U)[n]|=n^{2g},       \tag{1}
\]
where \(\operatorname{Br}'\) denotes cohomological torsion
Brauer classes.

If \(\alpha\) has order \(m\) prime to \(p\), there is a connected
cyclic finite étale cover \(Y'\to Y\) of degree exactly \(m\)
such that its restriction \(V\to U\) kills \(\alpha\).
The cover \(V\) is the puncture of a complete excellent normal
local ring \(R'\) finite over \(R\).  The induced resolution
\(Y'\to\operatorname{Spec}R'\) has a single smooth connected
exceptional curve \(C'\), with
\[
          g(C')-1=m(g-1),\qquad (C')^2=-md.          \tag{2}
\]
Thus the splitting cover is étale on the entire resolution,
not only on the puncture.  No assertion about a representation
count uniform in \(m\) is part of this proposition.
\end{proposition}
\begin{proof}
Write \(\Lambda=\mathbb Z/n\mathbb Z\). We first
identify the image of the Picard group in degree-two cohomology;
this keeps the Kummer contribution separate from the Brauer
residue.

Every line bundle on \(C\) lifts to its successive infinitesimal
neighborhoods in \(Y\). For a square-zero step the obstruction
belongs to the second cohomology of a coherent sheaf on the
curve, which vanishes. Iterating and choosing compatible lifts
therefore gives a formal line bundle along \(C\). The ideals
of \(C\) and of the closed fiber have cofinal systems of
powers, because they have the same radical in this Noetherian
scheme. Grothendieck existence for the projective morphism over
the complete local ring algebraizes the formal bundle
\cite[III.1, Corollary 5.1.6, Scholium 5.1.7 and the projective
proof in 5.2.5]{C3EGAIIIone}. The algebraization is locally free
near the closed fiber by faithfully flat completion and hence
everywhere: its nonfree locus is closed and proper over the
local base, so any nonempty such locus meets that fiber.
Consequently \(\operatorname{Pic}(Y)\to\operatorname{Pic}(C)\)
is surjective.

Proper base change and invariance under reduction identify
\(H^a(Y,\mu_n)\) with \(H^a(C,\mu_n)\). Here the base
is strictly henselian and \(n\) is invertible, so the closed
fiber computes the cohomology; see
\cite[Theorem 59.91.11, Tag 095T]{Stacks}. The curve calculation
\cite[Lemma 59.69.1, Tag 03RQ]{Stacks} gives
\[
 H^2(Y,\mu_n)\simeq\Lambda,
 \qquad H^3(Y,\mu_n)=0.
\]
Under the first identification the Chern class of a line bundle
is its degree on \(C\) modulo \(n\). Surjectivity of Picard
restriction and a degree-one divisor on the smooth curve imply
that the Kummer map \(\operatorname{Pic}(Y)/n\to H^2(Y,\mu_n)\)
is surjective. It is also injective by the Kummer exact sequence.
Thus \(\operatorname{Br}'(Y)[n]=0\).

Every line bundle on the regular open scheme \(U\) is given
by a Cartier divisor. The closure of that divisor in the regular
scheme \(Y\) is again Cartier. Hence
\(\operatorname{Pic}(Y)\to\operatorname{Pic}(U)\) is
surjective. Its kernel is generated by \(\mathcal O_Y(C)\):
a line bundle trivial on \(U\) has a rational trivialization
whose divisor is supported on \(C\). In particular, the image
of \(H^2(Y,\mu_n)\) in \(H^2(U,\mu_n)\) is precisely
the Kummer subgroup \(\operatorname{Pic}(U)/n\).

Absolute purity for the regular divisor \(C\) gives
\[
 H^3_C(Y,\mu_n)\simeq H^1(C,\Lambda).
\]
The Tate twist in purity cancels the twist of \(\mu_n\),
so this identification is canonical, with no choice of a
primitive root of unity. We use the absolute-purity theorem
of Gabber as presented in
\cite[Exposé XVI, Theorem 3.1.1]{C4B26Riou}. The localization
sequence and the vanishing of \(H^3(Y,\mu_n)\) give
\[
 H^2(Y,\mu_n)\longrightarrow H^2(U,\mu_n)
 \longrightarrow H^3_C(Y,\mu_n)\longrightarrow0.
\]
Taking the quotient by the Kummer subgroup proves the claimed
canonical residue isomorphism. The same curve calculation gives
\(\lvert H^1(C,\Lambda)\rvert=n^{2g}\).

Now let \(\alpha\) have exact order \(m\), and apply this
result with \(n=m\). Its residue is a continuous character
\(\chi:\pi_1(C)\to\mathbb Z/m\mathbb Z\) with image
of order \(m\), hence is surjective. The corresponding
cyclic cover \(C'\to C\) is connected and has degree
exactly \(m\). The equivalence of finite étale covers of a
proper scheme over a henselian local ring with those of its
closed fiber, together with invariance under nilpotent thickening,
lifts it to a finite étale cover \(h:Y'\to Y\)
\cite[Lemma 58.9.1, Tag 0A48]{Stacks}. Full faithfulness lifts
the group action and its torsor identities. Connectedness is
also preserved: any open-and-closed component of \(Y'\)
meets its closed fiber, and that reduced fiber is \(C'\).

The scheme \(Y'\) is regular, since it is étale over \(Y\),
and connected regular schemes have disjoint irreducible components;
thus \(Y'\) is integral. Put \(R'=\Gamma(Y',\mathcal O_{Y'})\).
Properness makes this a finite \(R\)-algebra. It is a normal
domain, as an intersection of normal local rings inside the
function field of \(Y'\). More precisely it is the integral
closure of \(R\) in that field: an element integral over
\(R\) is integral over every local ring of \(Y'\), so
normality makes it regular everywhere, and the converse follows
from finiteness. Since \(R\) is complete, a finite algebra
is a product of complete local rings; the domain condition
leaves one factor. Its residue field is the algebraically closed
field \(k\), and excellence is preserved by finite extension.

The Stein morphism \(Y'\to\operatorname{Spec}R'\) is
projective and birational. Away from the closed point it is an
isomorphism: both its restriction and the puncture of the
normalization are the same finite normal cover of \(U\).
Its reduced exceptional fiber is the single smooth connected
curve \(C'\). Thus the first part applies to this new
resolution as well. Functoriality of the residue takes the
pullback of \(\alpha\) to \(h^*\chi=0\), proving that
the punctured cover kills \(\alpha\).

Finally, the finite étale curve map has no different, so
Riemann--Hurwitz gives
\(g(C')-1=m(g(C)-1)\)
\cite[Lemma 53.12.2, Tag 0C1D]{Stacks}. Since
\(h^*C=C'\), restriction of its divisor line bundle gives
\[
 (C')^2=\deg\bigl(h|_{C'}^*\mathcal O_C(C)\bigr)
       =mC^2=-md.
\]
When \(m=1\), the construction is the identity cover and
the same formulas hold. None of these steps asserts a
representation count uniform in the period.
\end{proof}

\begin{proposition}[Coefficient gerbes on the geometric-period root]\label{c5agbasic28:582}
Let \((R,\mathfrak m,k)\), \(Y\), \(U\) and \(C\)
be as in Proposition~\ref{c5agbasic28:581}; in particular
\(C\) is the single smooth connected exceptional curve,
\(g=g(C)\), and \(C^2=-d<0\). Let \(n\) be positive
and prime to \(p\), let \(\alpha\in H^2(U,\mu_n)\),
and let \(m\) be the order of its geometric Brauer image
\(\beta\), with \(m=1\) when that image is zero.
Then \(m\mid n\), and the specified coefficient class
extends to
\[
 \overline\alpha\in H^2(\mathcal X,\mu_n),
 \qquad \mathcal X=\sqrt[m]{(Y,C)}.                    \tag{1}
\]
Here the root stack classifies roots of the line with section
defining \(C\). Let \(\mathcal G\to\mathcal X\) be
the banded \(\mu_n\)-gerbe for this extension and let
\(\mathcal D\) be the reduced root divisor, so
\(m\mathcal D=C\). Scalar weight one means that the
band \(\mu_n\) acts through its tautological character.
The finite étale torsor on \(C\) parametrizing the
scalar-weight-one characters on \(\mathcal G_{\mathcal D}\)
is the connected residue cover of degree exactly \(m\).
Every weight-one vector bundle on \(\mathcal G_U\)
has rank divisible by \(m\).

There is an algebraic weight-one vector bundle \(A\) of
rank \(m\) on \(\mathcal G\), having each of the
\(m\) root characters once at every geometric point of
\(C\). Every weight-one bundle on \(\mathcal G_U\)
has a vector-bundle lattice on \(\mathcal G\). Every
formal weight-one vector bundle along the root divisor
algebraizes, as do maps with any fixed divisor of poles.
These algebraization assertions remain valid after finite
local Artinian coefficient-base extension. The anchor gives
existence and descent; no rank-\(mr\) coordinate
presentation is asserted.

Finally,
\[
             |H^2(U,\mu_n)|=\gcd(n,d)n^{2g}.          \tag{2}
\]
Consequently, for \(q=p^f\) and \(n=q-1\), there are
at most \(dq^{2g}\) coefficient classes of projective
\(\mathbb F_q\)-representations, including their Kummer
Picard contributions.
\end{proposition}
\begin{proof}
Write \(\beta\) for the Brauer image of \(\alpha\). We use
Proposition~\ref{c5agbasic28:581}, including its complete
Picard-lifting and residue calculation. In particular,
\(\beta\) has an unramified residue character of exact
order \(m\) on \(C\), and the corresponding connected
cyclic cover \(h:Y'\to Y\) of degree \(m\) kills its
restriction to \(U'=h^{-1}U\).

There is an Azumaya representative for \(\beta\) on
\(U\); this does not require identifying every cohomological
Brauer class on an arbitrary scheme with an Azumaya class.
Indeed, on the pullback of a gerbe for \(\alpha\) to
\(U'\), the vanishing Brauer image means that the gerbe is
the gerbe of \(n\)-th roots of a line bundle. Its tautological
line has scalar weight one. Its finite étale pushforward to
the original gerbe is a weight-one vector bundle of rank
\(m\). Its endomorphism algebra descends to an Azumaya
algebra on \(U\) with Brauer class \(\beta\).

Apply the root-extension theorem
\cite[Proposition 3.2.1 and its complete proof]{C5B28Lieblich2011}
with the actual period \(m\). It gives a unique Brauer
extension \(\overline\beta\) on
\(\mathcal X=\sqrt[m]{(Y,C)}\), still of order \(m\).
The theorem permits arbitrary invertible periods. Its local
construction writes the ramified class at the divisor as a
cyclic algebra \((a,t)_m\); on the root chart
\(u^m=t\), replacing the ramified generator by its quotient
by \(u\) removes the ramification. The regular surface
extension argument in that proof fills the remaining codimension
two points. The same proof gives injectivity of the Brauer group
of this regular root stack into that of its function field.

Since \(n\overline\beta=0\), Kummer gives a class
\(\alpha_0\in H^2(\mathcal X,\mu_n)\) with this
Brauer image. The difference
\(\alpha-\alpha_0|_U\) is the Kummer class of a line
bundle on \(U\). Closing a Cartier divisor representing
that line bundle in the regular scheme \(Y\) extends it
to \(Y\). Adding its Kummer class to \(\alpha_0\)
therefore extends the specified class \(\alpha\), including
its Picard contribution.

We spell out the spectral assertion, including its relation
to the band. At a geometric point of the reduced root divisor,
the stabilizer of \(\mathcal G\) is a central extension
of \(\mu_m\) by \(\mu_n\). In the scalar-weight-one
sector its one-dimensional characters form a torsor under
\(\operatorname{Hom}(\mu_m,\mathbb G_m)\simeq
\mathbb Z/m\mathbb Z\). This remains valid when
\(m\) and \(n\) have common factors: after choosing
a lift of the cyclic root generator, its only extra relation
is that its \(m\)-th power belongs to the scalar band;
over an algebraically closed field there are exactly \(m\)
extensions of the specified scalar character. Étale locally
on \(C\) these characters give a finite étale torsor
\(S\to C\).

The monodromy of \(S\) is the Brauer edge character.
In the preceding cyclic model, the replacement of the generator
by its quotient by \(u\) identifies this character with
the Kummer torsor of \(a\). This is the residue-to-edge
identification of
\cite[Proposition 4.1.4 and its complete proof]{C5B28Lieblich2011}.
Equality at the generic point identifies the finite étale
torsors on the normal curve. A Kummer line correction changes
the chosen origins of the character torsors and does not change
their monodromy. Thus \(S\) is exactly the connected
residue cover \(C'\to C\), of degree \(m\).

Pull back \(\mathcal X\) and \(\mathcal G\) along
\(h:Y'\to Y\). The Brauer class on
\(\mathcal X'=\mathcal X\times_Y Y'\) restricts to
zero on \(U'\); injectivity into the generic Brauer group
therefore makes it zero everywhere. Hence
\(\mathcal G'=\mathcal G\times_Y Y'\) has a
scalar-weight-one invertible sheaf \(L\). Its character
along the root divisor determines a morphism
\(C'\to S\) over \(C\). Both sides are the same
connected cyclic cover of degree \(m\), so this morphism
is an isomorphism: on fundamental groups it is a translation
between the two torsors with the same surjective character.
Consequently, for the finite étale map
\(\widetilde h:\mathcal G'\to\mathcal G\),
\[
                  A=\widetilde h_*L
\]
has rank \(m\), scalar weight one, and each of the \(m\)
root characters exactly once at every geometric point of
\(C\).

Here is the extension and existence argument without an unproved result on spectral categories. Put
\(q:\mathcal G\to Y\) and
\(\mathcal E=q_*\mathcal End(A)\). Invariants under the
finite diagonalizable stabilizers are exact. On a local root chart the pulled-back gerbe is neutral.
The equivariance for descent is nevertheless grading by the
possibly nonsplit central extension \(H\) of \(\mu_m\)
by \(\mu_n\), rather than by a presumed product of the
two groups. The characters of \(H\) restricting to scalar
weight one form a torsor of \(m\) characters. The bundle
\(A\) contains all corresponding shifted free modules once. Their sum is a projective
generator: every graded generator of a module is the image
of the free module with that shift. The usual evaluation
maps therefore give mutually inverse functors
\[
 F\longmapsto q_*\mathcal Hom(A,F),\qquad
 M\longmapsto q^*M\otimes_{q^*\mathcal E}A.             \tag{3}
\]
Here the first module is a right \(\mathcal E\)-module
by precomposition and \(A\) is a left
\(q^*\mathcal E\)-module. The evaluation isomorphisms
descend because they are canonical. The algebra
\(\mathcal E\) is finite locally free over \(Y\): on
the cyclic root chart each invariant shifted summand is
generated over the coarse ring by the unique monomial of its
weight among \(1,u,\ldots,u^{m-1}\). The same observation
shows that the first functor takes vector bundles to ordinary
vector bundles on \(Y\).

Given a weight-one bundle \(F_U\), extend its corresponding
coherent module from \(U\) to a coherent sheaf on the
Noetherian scheme \(Y\). Inside its extension by zero,
take the span under the finite algebra \(\mathcal E\);
this is coherent and extends the module with its action.
The inverse functor in (3) gives a coherent sheaf on
\(\mathcal G\). Its double dual is locally free, since
the étale charts of \(\mathcal G\) are regular of
dimension two. Formation of the double dual preserves the
scalar character and preserves the original bundle on
\(U\). This proves existence of a vector-bundle lattice.
For any rank \(r\) weight-one bundle, its determinant has
scalar weight \(r\), so its existence trivializes the
\(r\)-fold Brauer class. Thus \(m\mid r\); this also
follows from the equal character multiplicities around the
connected spectral cover of the lattice.

For a formal bundle, (3) gives a formal coherent
\(\mathcal E\)-module on \(Y\). The ideals defining
the root divisor, its coarse divisor and the closed fiber
give cofinal systems of powers, so the completions agree for
this purpose. Projective Grothendieck existence algebraizes
the underlying coherent sheaf. Its full faithfulness
algebraizes the action map and its associativity and unit
identities. Applying (3) recovers a coherent sheaf on
\(\mathcal G\) with the required completion. Completion
is faithfully flat at points of the closed fiber, so this
sheaf is locally free there. Its nonfree locus is closed;
its image in the proper coarse space \(Y\) is closed and
proper over the local base. If nonempty it would meet the
closed fiber. Thus it is empty. The existence theorem and
its full-faithfulness statement are used in their corrected
French form
\cite[III.1, Corollary 5.1.6, Scholium 5.1.7 and the
complete projective proof in 5.2.5]{C3EGAIIIone}.

A map with a fixed divisor of poles is a map between coherent
sheaves after that fixed Cartier twist, so the same full
faithfulness algebraizes it. Any finite identities between
such maps can be cleared of their fixed poles and descend by
faithfulness. For a finite local Artinian \(k\)-algebra
\(T\), the ring \(R\otimes_kT\) is again complete
Noetherian local, and the base changes of \(A\) and
\(\mathcal E\) retain the local projective-generator
description. The same existence, action, map and local-freeness
arguments apply. This statement concerns algebraization of
actual formal bundles; it does not use a double-dual
local-freeness assertion on a nonregular Artinian thickening.

Finally, the proof of Proposition~\ref{c5agbasic28:581} gives
\(\operatorname{Pic}(Y)/n\simeq H^2(Y,\mu_n)
\simeq\mathbb Z/n\mathbb Z\), by degree on \(C\).
The kernel of Picard restriction to \(U\) is generated
by \(\mathcal O_Y(C)\), of degree \(-d\). Therefore
\[
 \operatorname{Pic}(U)/n\simeq
 \operatorname{coker}\bigl(-d:\mathbb Z/n\mathbb Z
                         \to\mathbb Z/n\mathbb Z\bigr),
 \qquad |\operatorname{Pic}(U)/n|=\gcd(n,d).
\]
The Kummer exact sequence and the residue calculation yield
\(\lvert H^2(U,\mu_n)\rvert=\gcd(n,d)n^{2g}\).

For completeness, constant continuous group-cohomology
classes inject into this étale cohomology group. The
Cartan--Leray spectral sequence for the system of all connected
finite étale Galois covers has low-degree edge map
\[
 H^2\bigl(\pi_1(U),\mu_n(k)\bigr)
              \longrightarrow H^2(U,\mu_n).
\]
Its possible kernel is the image of the first cohomology of
the universal pro-cover. That group is zero: every class in
first cohomology is a finite \(\mu_n\)-torsor and is
killed by a further finite étale cover; passing to a Galois
closure remains within the same directed system. Thus the
edge map is injective. This is precisely the low-degree use
of the finite-cover spectral sequence and its limit form
in \cite[Theorem 14.9 and Remark 14.10]{C4MilneLEC}.
The coefficient obstruction of a projective
\(\mathbb F_q\)-representation is a class in this
continuous group cohomology with \(n=q-1\). Hence the
number of possible coefficient classes is at most
\[
             \gcd(q-1,d)(q-1)^{2g}\le d q^{2g}.
\]
The argument counts the complete coefficient classes, not
only their Brauer images, and imposes no rank-\(mr\)
coordinate presentation through the anchor.
\end{proof}

\begin{lemma}[Tree residues and the actual coefficient gerbe]\label{c5agbasic28:583}
Let \(R\) be a complete excellent normal local surface over an
algebraically closed coefficient and residue field \(k\) of
characteristic \(p>0\). Let \(Y\to\operatorname{Spec}R\) be a
projective regular resolution, an isomorphism over the puncture
\(U\), and let \(E=\bigcup_{i=1}^v E_i\) be its reduced exceptional
divisor. Suppose \(E\) is strict normal crossings and its dual
graph is a tree. Write \(g_i=g(E_i)\) and
\(N=(-(E_i\cdot E_j))_{ij}\).

For every \(n\) prime to \(p\), residue gives an isomorphism
\[
 \operatorname{Br}'(U)[n]\simeq
       \bigoplus_i H^1(E_i,\mathbb Z/n),\qquad
 |H^2(U,\mu_n)|=|\operatorname{coker}(N\bmod n)|
                             n^{2\sum_i g_i}.           \tag{1}
\]
In particular the latter order is at most
\(|\det N|n^{2\sum_i g_i}\). All secondary residues at the
nodes vanish.

A class \(\beta\) of prime-to-\(p\) order \(m\) is killed by a
connected cyclic degree-\(m\) cover \(Y'\to Y\) which is étale
on all of \(Y\). Its restriction to \(U\) is the puncture of a
finite complete local normal extension of \(R\). The exceptional
divisor upstairs need not have a tree as its dual graph.

Let \(\alpha\in H^2(U,\mu_n)\) have Brauer image \(\beta\),
and let \(m_i\) be the order of the \(i\)th residue, with
\(m_i=1\) for zero residue. Then \(m_i\mid m\mid n\), and
the actual class \(\alpha\) extends to
\[
       \mathcal X=\sqrt[m_1]{(Y,E_1)}\times_Y\cdots
                         \times_Y\sqrt[m_v]{(Y,E_v)}.  \tag{2}
\]
At a node \(E_i\cap E_j\), the restriction of its gerbe to
\(B(\mu_{m_i}\times\mu_{m_j})\) has zero geometric Brauer
class. Its inertia is therefore a commutative diagonalizable
extension of \(\mu_{m_i}\times\mu_{m_j}\) by \(\mu_n\).
No nontrivial node commutator is discarded in this statement:
the tree hypothesis forces that commutator to vanish.
Here \(U=\operatorname{Spec}R\setminus\{\mathfrak m\}\), \(\operatorname{Br}'\) denotes the torsion subgroup of étale \(H^2(-,\mathbb G_m)\), and all displayed cohomology is étale. A root stack \(\sqrt[a]{(Y,D)}\) classifies \(a\)th roots of the line with section defining the divisor \(D\). The geometric Brauer image is the image of the specified \(\mu_n\)-coefficient class under the Kummer map to \(H^2(-,\mathbb G_m)\).
\end{lemma}
\begin{proof}
We give the cohomology calculation for a connected strict
normal crossings exceptional curve before using the tree
hypothesis. Put \(\Lambda=\mathbb Z/n\mathbb Z\),
and orient each edge of the dual graph. Normalization gives
the exact sequence of étale sheaves
\[
 0\longrightarrow\Lambda_E\longrightarrow
 \bigoplus_i\Lambda_{E_i}\longrightarrow
 \bigoplus_{x\in\operatorname{Nodes}(E)}\Lambda_x
 \longrightarrow0,                                  \tag{3}
\]
where the last map is the difference of the two branch
values. The corresponding sequence with coefficients
\(\mu_n\) gives
\(H^2(E,\mu_n)\simeq\Lambda^v\) and
\(H^3(E,\mu_n)=0\), by the smooth proper curve
calculation \cite[Tag 03RQ]{Stacks}. Proper base change
over the complete strictly henselian base, together with
invariance under reduction, gives the same assertions on
\(Y\) \cite[Tag 095T]{Stacks}.

Every line bundle on \(E\) lifts to the successive
infinitesimal neighborhoods: at a square-zero step the
obstruction lies in the second cohomology of a coherent
sheaf supported on a curve and is zero. Compatible lifts
algebraize by projective Grothendieck existence
\cite[III.1, 5.1.6--5.1.7 and the complete projective
proof in 5.2.5]{C3EGAIIIone}. The ideals of the exceptional
curve and of the closed fiber have cofinal powers. As in
Proposition~\ref{c5agbasic28:581}, completion and properness
show that the algebraization of a formal line bundle is a
line bundle everywhere. Thus
\(\operatorname{Pic}(Y)\to\operatorname{Pic}(E)\)
is surjective. A smooth point on each component, away from
all nodes, supplies a Cartier divisor of multidegree the
corresponding standard basis vector. The Chern classes of
these line bundles therefore generate \(H^2(Y,\mu_n)\).
The injectivity of the Kummer map then proves
\[
 \operatorname{Pic}(Y)/n\simeq H^2(Y,\mu_n)
       \simeq\Lambda^v,
 \quad H^3(Y,\mu_n)=0,
 \quad\operatorname{Br}'(Y)[n]=0.                    \tag{4}
\]
This argument does not require an additional assertion
about unique divisibility of a formal Picard kernel.

The supports Mayer--Vietoris triangle for the union of the
components is
\[
 \bigoplus_x R\Gamma_x(Y,\mu_n)
 \longrightarrow\bigoplus_i R\Gamma_{E_i}(Y,\mu_n)
 \longrightarrow R\Gamma_E(Y,\mu_n)\longrightarrow.
\]
The maps have the branch signs from (3); there are no
triple intersections on a regular surface with a strict
normal crossings divisor. Absolute purity identifies
component support cohomology with
\(H^{a-2}(E_i,\Lambda)\), and point support cohomology
with \(H^{a-4}(x,\Lambda(-1))\). Consequently the
degree-three sequence is
\[
 0\longrightarrow\bigoplus_iH^1(E_i,\Lambda)
 \longrightarrow H^3_E(Y,\mu_n)
 \longrightarrow\Lambda(-1)^e
 \xrightarrow{\partial}\Lambda(-1)^v.               \tag{5}
\]
The map \(\partial\) is the signed incidence matrix.
Indeed, composition of the point and divisor Gysin maps
is the point class on the component, whose degree is one.
We use Gabber absolute purity, and the compatibility of
its cycle classes, in the precise regular-immersion scope
of \cite[Exposé XVI, Theorem 3.1.1 and the divisor
calculation following it]{C4B26Riou}. The final twist in (5) is \(\Lambda(-1)\),
because point purity has codimension two; no arbitrary
identification of that twist is needed.

Every line on \(U\) extends to \(Y\) by closing a
Cartier divisor, and the kernel of Picard restriction is
generated by the divisor lines \(\mathcal O_Y(E_i)\).
Thus (4), localization and Kummer identify
\[
 \operatorname{Br}'(U)[n]\simeq H^3_E(Y,\mu_n),
 \qquad \operatorname{Pic}(U)/n
       \simeq\operatorname{coker}(N\bmod n).        \tag{6}
\]
The second assertion follows since the multidegrees of
\(\mathcal O_Y(E_i)\) are the columns of \(-N\).

We also justify the determinant bound directly. Choose
\(0\ne f\in\mathfrak m\), and write its divisor on
\(Y\) as \(H+\sum_i a_iE_i\), with \(H\) the
strict transform of its nonexceptional divisor. Every
\(a_i>0\), because the center of the divisorial
valuation is the closed point. The divisor \(H\) is
nonempty and meets the exceptional curve: each height-one
branch through the closed point has proper strict transform
whose image contains its closure. If
\(I=((E_i\cdot E_j))\) and \(a=(a_i)\), then
\[
              (Ia)_i=-H\cdot E_i\le0,
\]
with at least one strict inequality. Off-diagonal entries
of \(I\) are nonnegative, and their graph is connected.
For a real vector \(x_i=a_i y_i\), expansion gives
\[
 x^{\mathsf t}Ix
 =\sum_i a_i(Ia)_i y_i^2
  -\sum_{i<j}I_{ij}a_i a_j(y_i-y_j)^2.
\]
All terms are nonpositive. Equality forces all \(y_i\)
equal by connectedness and then zero by the strict
inequality. Hence \(I\) is negative definite and
\(\det N\ne0\). If the Smith invariants of \(N\)
are \(s_1,\ldots,s_v\), then
\[
 |\operatorname{coker}(N\bmod n)|
       =\prod_i\gcd(s_i,n)\le\prod_i s_i=|\det N|.  \tag{7}
\]
Moreover, representatives of the finite integral group
\(\operatorname{coker}N\), realized by the lifted
multidegree line bundles, give one fixed finite set of
representatives for every quotient \(\operatorname{Pic}(U)/n\).

Now use the tree hypothesis. In the incidence map of
(5), the row of a leaf has just one nonzero entry, a unit
\(1\) or \(-1\). Removing that edge and repeating
shows that \(\partial\) is injective over every
\(\Lambda\). Thus (5)--(6) identify the Brauer group
with \(\bigoplus_iH^1(E_i,\Lambda)\). The node
coordinates are exactly the secondary residues, so they
are all zero. Since
\(\lvert H^1(E_i,\Lambda)\rvert=n^{2g_i}\), the
Kummer sequence and (7) prove the stated cardinalities.

For a class of exact order \(m\), use this calculation
with \(n=m\). Sequence (3) and the absence of graph
cycles identify
\[
             H^1(E,\mathbb Z/m\mathbb Z)
                \simeq\bigoplus_iH^1(E_i,\mathbb Z/m\mathbb Z).
\]
The residue tuple is therefore a character of exact order
\(m\) on the connected curve \(E\). Its torsor is
connected cyclic of degree \(m\). The proper henselian
equivalence for finite étale covers, including morphisms
and group actions, lifts it to \(Y'\to Y\)
\cite[Lemma 58.9.1, Tag 0A48]{Stacks}. The scheme
\(Y'\) is connected by its connected closed fiber,
and regularity makes it integral. Its Stein ring is the
normalization of \(R\) in its function field; it is
finite, complete, local, excellent and normal. The full
argument for these assertions is the normalization and
Stein argument in Proposition~\ref{c5agbasic28:581}, which
uses only connectedness of the reduced closed fiber and
not its irreducibility. The puncture of that ring is
exactly the restriction of the cover to \(U\).

The pulled-back generic character on each exceptional
component is zero. The same calculation (4)--(6) applies
upstairs without a tree hypothesis. A class with zero
generic residues has zero secondary residues, and its
remaining unramified component characters are zero because
restriction from a smooth curve to its function field is
injective in first cohomology. It is therefore zero in
\(H^3_{E'}(Y',\mu_m)\), and the pulled-back Brauer
class is zero. Equivalently, purity extends it to
\(Y'\) and (4) makes that extension zero. The upstairs
dual graph was not assumed to be a tree.

This splitting also supplies an Azumaya representative for
every class being used. Take a Kummer gerbe for it, pull
it to the finite étale splitting cover, choose a weight-one
line there, and push it forward. Its endomorphism algebra
descends to the desired Azumaya algebra, exactly as in the
proof of Proposition~\ref{c5agbasic28:582}.

Let \(m_i\) be the actual residue orders. Taking the
\(m_i\)-th root of the local parameter at \(E_i\)
kills its residue. The discrete-valuation-ring construction
in \cite[Proposition 3.2.1 and its complete proof]{C5B28Lieblich2011}
is local at each component and hence permits these
componentwise orders. It extends the Azumaya class over
the complement of finitely many codimension-two points of
the mixed-root stack. On a regular surface chart the
reflexive extension of the resulting algebra is locally
free. Its multiplication and unit extend uniquely across
the omitted points by reflexivity. The Azumaya comparison
map to its endomorphism algebra is an isomorphism in
codimension one; its determinant has no codimension-one
zero, hence no zero, so it is an isomorphism everywhere.
This is the regular-surface purity step in the proof, and also gives uniqueness of the Brauer extension
from its generic restriction. Its period still divides
\(n\). Kummer lifts it to a coefficient class on
\(\mathcal X\); the difference from the given
\(\alpha\) on \(U\) is the class of a line bundle,
which extends to \(Y\). Correcting by that line makes
the extension exactly the specified coefficient class.

At a node, pass to the strictly henselian regular local
surface with the two branches as parameters. Since the
component characters are unramified at that node, they
become trivial on these strictly local branches. There is
therefore no local generic residue, and purity extends
the local Azumaya class over the strictly henselian regular
local ring. It is zero there: every Azumaya algebra over
a strictly henselian local ring splits. Generic injectivity
for the regular root stack then makes the local extended
Brauer class zero as well. On the residual gerbe
\(B(\mu_{m_i}\times\mu_{m_j})\), Kummer says that the
coefficient class is consequently the root class of a
character line \(\lambda\). Its inertia is
\[
 \{(h,z):h\in\mu_{m_i}\times\mu_{m_j},\quad
                         z^n=\lambda(h)\}.          \tag{8}
\]
This is a commutative diagonalizable group scheme. A
possibly nonzero scalar Kummer contribution is retained in
\(\lambda\); the vanishing commutator follows from the
tree residue calculation rather than from discarding that
contribution.
\end{proof}

\begin{lemma}[General SNC residues and mixed-root coefficient gerbes]\label{c5agbasic28:584}
Let \(R\) be a complete excellent normal local surface algebra
over an algebraically closed coefficient and residue field \(k\)
of characteristic \(p>0\). Let \(Y\to\operatorname{Spec}R\)
be a projective regular resolution, an isomorphism on the
puncture \(U\), whose nonempty reduced exceptional divisor
\(E=\bigcup_{i=1}^{v}E_i\) is strict normal crossings.
Its connected dual graph \(G\) may have cycles or parallel
edges. Write \(g_i=g(E_i)\), \(b_1=b_1(G)\), and
\(N=(-(E_i\cdot E_j))_{ij}\).
For every \(n\) prime to \(p\), there is an exact sequence
\[
 0\longrightarrow\bigoplus_iH^1(E_i,\mathbb Z/n)
 \longrightarrow\operatorname{Br}'(U)[n]
 \longrightarrow H_1(G,\mathbb Z/n)(-1)
 \longrightarrow0,                                    \tag{1}
\]
and
\[
 |H^2(U,\mu_n)|
 =|\operatorname{coker}(N\bmod n)|\,
       n^{\,2\sum_i g_i+b_1}
 \leq|\det N|\,n^{\,2\sum_i g_i+b_1}.                  \tag{2}
\]
The last map in (1) records the secondary residues.

Fix \(\alpha\in H^2(U,\mu_n)\) whose Brauer image
\(\beta\) is represented by an Azumaya algebra on \(U\);
in particular this holds for a projective finite local
system. Let \(m_i\) be the order of the generic residue
of \(\beta\) on \(E_i\), with \(m_i=1\) for zero residue.
Then \(M=\operatorname{lcm}_i m_i\) is the order of
\(\beta\), and the actual coefficient class \(\alpha\)
extends to the mixed-root stack
\[
 \mathcal X=\prod_Y\sqrt[m_i]{(Y,E_i)}.                \tag{3}
\]
At an edge \(x\in E_i\cap E_j\), let \(h_x\) be the
order of its secondary residue. Then
\(h_x\mid\gcd(m_i,m_j)\). The inertia of the extended
\(\mu_n\)-gerbe at \(x\) is a central extension
\[
 1\longrightarrow\mu_n\longrightarrow D_x
 \longrightarrow\mu_{m_i}\times\mu_{m_j}
 \longrightarrow1,                                   \tag{4}
\]
whose scalar-weight-one commutator has order \(h_x\).
It need not be commutative. There is an algebraic
scalar-weight-one generating bundle on the coefficient
gerbe. Its rank is not used in a coordinate bound.
Here \(U=\operatorname{Spec}R\setminus\{\mathfrak m\}\), all displayed cohomology is étale, and \(\operatorname{Br}'\) is the torsion subgroup of \(H^2(-,\mathbb G_m)\). The graph Betti number is \(b_1=\#\operatorname{Edges}(G)-v+1\); the map to \(H_1(G,\mathbb Z/n)(-1)\) records the balanced node residues and is not supplied with a splitting. A root stack classifies roots of the line with section defining its divisor. The scalar band is the central \(\mu_n\), and scalar weight one is its standard character.
\end{lemma}
\begin{proof}
The first part of the proof of
Lemma~\ref{c5agbasic28:583}, before its leaf argument,
applies to the present connected graph. It explicitly
proves, by normalization, proper base change, Picard
lifting and projective existence,
\[
 \operatorname{Pic}(Y)/n\simeq H^2(Y,\mu_n)
       \simeq\Lambda^v,
 \quad H^3(Y,\mu_n)=0,
 \quad\operatorname{Br}'(Y)[n]=0,
 \qquad \Lambda=\mathbb Z/n\mathbb Z.                \tag{5}
\]
It also proves, without a tree assumption, the support
sequence and the Kummer identification
\[
 \begin{split}
 0&\longrightarrow\bigoplus_iH^1(E_i,\Lambda)
 \longrightarrow H^3_E(Y,\mu_n)
 \longrightarrow\Lambda(-1)^e
 \xrightarrow{\partial}\Lambda(-1)^v,\\
 H^3_E(Y,\mu_n)&\simeq\operatorname{Br}'(U)[n],
 \qquad\operatorname{Pic}(U)/n
       \simeq\operatorname{coker}(N\bmod n).
 \end{split}                                        \tag{6}
\]
These are the regular-divisor and regular-point applications
of Gabber purity
\cite[Exposé XVI, Theorem 3.1.1]{C4B26Riou}; the support
triangle, signs and twists have been supplied in that proof.

Choose a spanning tree of the connected graph. Its signed
incidence columns are a basis over \(\Lambda\) for
the subgroup of vertex tuples with sum zero: eliminate
successive leaves to solve for each coefficient. Each
edge outside that tree then gives one free cycle parameter.
Consequently
\[
 \ker\partial=H_1(G,\Lambda)(-1)
              \simeq\Lambda(-1)^{e-v+1}.
\]
This includes parallel edges. Equations (5)--(6) prove the
exact sequence and the cardinality formula in the statement.
The negative-definiteness and Smith-normal-form argument
in the preceding proof also did not use the tree assumption,
so it gives the determinant bound here. No splitting of
the displayed Brauer sequence has been selected.

The image of a Brauer class in the generic character group
of a component is unramified away from the nodes. At a
node, its two further residues have opposite signs.
Their common order \(h_x\) divides both generic character
orders \(m_i,m_j\). The family of generic residues is
injective on the present Brauer group: if all generic
characters vanish, the node coordinates in (6) vanish,
and the remaining unramified characters on the components
vanish by injectivity of restriction to their function
fields. Thus a multiple of \(\beta\) is zero exactly
when it kills every generic residue. This proves
\(\operatorname{per}(\beta)=\operatorname{lcm}_i m_i=M\).

For the given Azumaya representative, the componentwise
root construction and regular-surface extension argument
in \cite[Proposition 3.2.1 and its complete proof]{C5B28Lieblich2011}
give a Brauer extension to \(\mathcal X\). To recall
the precise scope: at the generic point of \(E_i\),
the \(m_i\)-th root kills the cyclic residue, so the
discrete-valuation-ring order construction extends the
algebra there. The orders of the different roots need
not be equal. On the regular mixed-root surface the
remaining omitted set has codimension two; the reflexive
algebra extension, its extended multiplication, and the
determinant test for the Azumaya comparison map fill it.
This also gives injectivity into the generic Brauer group.
The resulting class still has period \(M\mid n\).
Kummer lifts it to a class \(\alpha_0\) with coefficients
\(\mu_n\). Since every line bundle on \(U\) extends
to \(Y\), adding the required Kummer line correction
gives an extension of the specified \(\alpha\).

We next identify the exact node invariant rather than
appealing to an equal-prime-order special case. Let
\(A\) be the strictly henselian regular local ring at
the node, with parameters \(x,y\). The same support
triangle, now with the two strictly local component
curves, gives
\[
 H^2(\operatorname{Spec}A[1/(xy)],\mu_n)
                  \simeq\Lambda(-1).               \tag{7}
\]
Indeed, positive-degree cohomology on the strictly local
surface and on its strictly local branches is zero; the
only term in degree three with support is the codimension
two point term \(\Lambda(-1)\). Also
\(\operatorname{Pic}(A[1/(xy)])=0\), since a regular
local ring is factorial and its localization is factorial.
Thus (7) is the local Brauer group killed by \(n\).
Choose a primitive \(n\)-th root of unity to identify
\(\mu_n^{\otimes2}\) with \(\mu_n\). The raw cup
product of the Kummer classes of \(x\) and \(y\)
lies in \(H^2(-,\mu_n^{\otimes2})\); under this
identification its successive divisor and point residue
is the corresponding generator of \(\Lambda(-1)\),
so it generates (7). The order of the class and the
commutator order do not depend on the chosen root. The local class of \(\beta\),
of order \(h=h_x\), can therefore be written, after
choosing a primitive \(h\)-th root of unity, as the
cyclic symbol \((x,y)_h^s\) with \(\gcd(s,h)=1\)
when \(h>1\); for \(h=1\) it is zero.

Write \(m=m_i\) and \(l=m_j\). On the root chart
\(x=u^m,y=v^l\), the \(h\)-th roots of the two
parameters are \(u^{m/h},v^{l/h}\). Primitive generators
of \(\mu_m\) and \(\mu_l\) act on these roots by
primitive \(h\)-th roots. The standard splitting of the
cyclic symbol therefore gives projective lifts \(X,Y\)
whose scalar commutator is a primitive \(h\)-th root
\(\gamma\), up to the orientation sign. Equivalently,
one can use the clock and shift matrices below on the
split symbol algebra. The scalar invariant has order
exactly \(h\), not merely a divisor of it. A Kummer
line correction multiplies the powers of the individual
lifts by scalars and does not change this commutator.

Here is the complete mixed-order representation calculation.
The scalar-weight-one algebra for the residual inertia
has generators \(X,Y\) and relations
\[
        X^m=a,\qquad Y^l=b,\qquad XY=\gamma YX,
        \qquad a,b\in k^\times.                     \tag{8}
\]
Associativity requires \(\gamma^m=\gamma^l=1\),
which holds because \(h\mid\gcd(m,l)\).
Rescaling the generators over the algebraically closed
field makes \(a=b=1\). The monomials
\(X^iY^j\), \(0\le i<m\), \(0\le j<l\),
are a basis of the twisted group algebra. A basis monomial
is central exactly when \(h\mid i\) and \(h\mid j\).
Hence its center is the étale algebra generated by
\(X^h,Y^h\), with
\[
       (X^h)^{m/h}=1,\qquad (Y^h)^{l/h}=1.
\]
It is a product of \(ml/h^2\) copies of \(k\).
Every corresponding central block has dimension \(h^2\).
In a block, rescale once more so that its two generators
have \(h\)-th powers one. On a basis \(e_t\),
\(t\in\mathbb Z/h\mathbb Z\), put
\[
             De_t=\gamma^t e_t,\qquad
             Se_t=e_{t+1}.
\]
Then \(DS=\gamma SD\) and \(D^h=S^h=1\).
The projections
\(h^{-1}\sum_{a=0}^{h-1}\gamma^{-ta}D^a\),
followed by powers of \(S\), give every matrix unit.
Thus each block is \(M_h(k)\), and every
scalar-weight-one irreducible has dimension \(h\).
For \(h=1\), the same calculation says that every
block is one dimensional.

Ordinary characters of \(\mu_m\times\mu_l\) act
transitively on these blocks: scaling \(X\) through
\(\mu_m\) scales its central eigenvalue \(X^h\)
through all of \(\mu_{m/h}\), and similarly for
\(Y\). This proves the claimed transitivity without
assuming prime or equal root orders. The equal-prime-order
invariants and examples in
\cite[Lemma 4.3.1 and Propositions 4.3.2, 4.3.7]{C5B28Lieblich2011}
provide the comparison. In an algebra realization
of (8), the operators on its underlying vector space
must be \emph{left multiplication} by \(X,Y\);
conjugation is then taken on the endomorphism algebra
of that vector space. This retains the scalar powers
and commutator. It does not conflate this construction
with the different operation of conjugating the algebra
vector space itself.

It remains to construct the algebraic generating bundle.
The extended Azumaya algebra gives a twisted vector bundle
on its associated \(\mathbb G_m\)-gerbe; pull it to
the actual coefficient gerbe to obtain a scalar-weight-one
bundle \(V\). Let \(\mathcal D_i\) be the root
divisors and put
\[
 G_0=V\otimes
       \bigoplus_{0\le a_i<m_i}
          \mathcal O_{\mathcal G}\Bigl(\sum_i a_i\mathcal D_i\Bigr).
                                                               \tag{9}
\]
At a node, the transitivity just proved shows that the
summands contain every scalar-weight-one irreducible of
the central inertia extension. At a point on only one
divisor the same assertion is the cyclic character
calculation; away from all divisors only the scalar band
remains. All stabilizer orders are invertible in \(k\),
so their representations are semisimple and invariants
are exact. On a finite root chart, this makes the
evaluation map from coarse Hom out of \(G_0\)
surjective on every geometric fiber, and hence surjective
by Nakayama for every coherent sheaf in the scalar-weight-one
sector. This is precisely the generating-bundle assertion.
Equivalently, the finite algebra of its coarse endomorphisms
and the evaluation functor give the corresponding local
projective-generator description. The actual commutator
is retained throughout (8)--(9). No rank estimate for
\(G_0\), and no étale splitting cover of the entire
resolution for the ramified component characters, is
asserted.
\end{proof}

\begin{lemma}[Fixed coefficient gerbes, finite horizontal data, and exceptional Frobenius poles]\label{c5agbasic28:585}
Let \((R,\mathfrak m,k)\) be a complete excellent normal local
\(k\)-algebra of dimension two, with \(k\) algebraically closed of
characteristic \(p>0\). Let \(D\ne0\) be a fixed reduced divisor,
\(U=\operatorname{Spec}R\setminus D\), and let \(Q(R,D)\) classify
finite étale covers of \(U\) tame at the generic points of \(D\).
Fix a projective regular log resolution with total boundary
\(E+D'\), where \(E\) is the nonempty proper SNC exceptional fiber.
Write \(D'_a\) for the horizontal strict transforms.
For \(q=p^f\), put \(n=q-1\). A rank-\(r\) projective representation
of \(Q(R,D)\) determines a class
\[
        \alpha\in H^2(Q(R,D),\mu_n(k)),
        \qquad \beta\in\operatorname{Br}'(U)[n].
 \tag{1}
\]
There are at most \(n^{c_0}\) choices for \(\alpha\), for a constant
\(c_0\) depending only on the fixed resolution. Let \(m_i\) be the
order of the residue of \(\beta\) at \(E_i\), and let \(h_a\) be its
order at \(D'_a\). Then
\[
 h_a\mid m_{i(a)},\qquad
 M:=\operatorname{lcm}_i m_i=\operatorname{per}(\beta),
                     \qquad M\mid r,\quad M\mid n.
 \tag{2}
\]
The convention is \(M=1\) for the zero Brauer class.

For each \(a\) choose a generator of prime-to-\(p\) geometric tame
inertia and write \(g_a\in\operatorname{PGL}_r(\mathbb F_q)\) for
its image. Its order \(e_a\) is prime to \(p\).
After retaining one matrix lift of each \(g_a\), there are at most
\(q^{c_1r^2}\) possible horizontal data. For each such tuple and
\(\alpha\), choose
\[
             N_a=n\operatorname{lcm}(h_a,e_a).
 \tag{3}
\]
For the mixed root stack
\[
 \mathcal X=Y[\sqrt[m_i]{E_i},\sqrt[N_a]{D'_a}]
 \tag{4}
\]
there is one fixed \(\mu_n\)-gerbe \(\mathcal G\) whose
restriction \(\mathcal G^0\) over \(Y^0=Y\setminus E\)
carries the scalar-weight-one rank-\(r\) unit bundle of
every represented object with those data, after a banded
identification over \(U\). Here a unit structure means
an isomorphism \(F^{f*}V\simeq V\), equivalently its
cyclic sequence of \(p\)-Frobenius phases.

Each underlying bundle on \(\mathcal G^0\) admits an
ordinary rank-\(r\) vector-bundle lattice on all of
\(\mathcal G\). Its Frobenius map and inverse extend
meromorphically with finite exceptional poles. Their pole
orders may depend on the object and the lattice; no uniform
pole bound is asserted. An everywhere invertible unit
extension on \(\mathcal G\) is false in general, even
for tame ramification, as shown by the explicit counterexample
in the proof. The horizontal orders \(N_a\) need not be bounded in terms of \(r\).
They will not be used as numbers of coordinates. Here \(Y\) is the regular resolution, SNC means simple normal crossings, and \(i(a)\) denotes the exceptional component meeting \(D_a^\prime\) at its unique node. The group \(\operatorname{Br}^{\prime}(U)\) is the torsion subgroup of \(H^2_{\mathrm{et}}(U,\mathbf G_m)\), and \(\operatorname{per}\) is the order of its class. The displayed mixed root stack adjoins the stated roots of the divisor line bundles and their sections. Scalar weight one means that the central \(\mu_n\) acts through its tautological character, with the cyclic Frobenius unit structure corresponding to the finite-field representation.
\end{lemma}
\begin{proof}
We prove the positive assertions first and then exhibit the
obstruction to extending the unit structure over the exceptional
divisor. All coefficient classes in this proof retain their
\(\mu_n\)-band, rather than only their Brauer images.

Let \(\Pi=\pi_1(U)\). The kernel \(P\) of
\(\Pi\to Q(R,D)\) is the closed normal subgroup generated
by the wild inertia groups at the generic points of \(D\).
Each is a pro-\(p\) group. Since \(n\) is prime to
\(p\), every continuous homomorphism from \(P\) to
\(\mu_n(k)\) is zero: it is zero on each conjugate of
every generating wild group and therefore on their closed
generated subgroup. The five-term sequence for this group
extension consequently makes inflation
\[
       H^2(Q(R,D),\mu_n(k))\longrightarrow
       H^2(\Pi,\mu_n(k))
\]
injective. The Cartan--Leray argument in
Proposition~\ref{c5agbasic28:582} injects the second group
into \(H^2(U,\mu_n)\): first cohomology on the universal
pro-cover is zero because every finite coefficient torsor
is killed at a later finite étale stage. The
spectral-sequence input is
\cite[Theorem 14.9 and Remark 14.10]{C4MilneLEC}.

Write \(v\) for the number of exceptional components,
\(b\) for the number of horizontal components, and
\(e_B\) for the number of nodes of the fixed total
boundary \(B=E+D'\). Each horizontal strict transform
is the normalization of a complete irreducible curve
through the closed point. It is finite over that curve
and is a complete discrete valuation ring with residue
field \(k\), hence is \(\operatorname{Spec}k[[t]]\).
It meets the exceptional curve once. The total strict
normal crossings hypothesis makes this a nonnode point
of one exceptional component, and makes different
horizontal transforms disjoint.

The graph-independent Picard and proper-base-change
calculation in Lemma~\ref{c5agbasic28:583} gives
\(H^2(Y,\mu_n)=\Lambda^v\),
\(H^3(Y,\mu_n)=0\), and
\(\operatorname{Br}'(Y)[n]=0\), where
\(\Lambda=\mathbb Z/n\mathbb Z\). Apply its support
triangle to \(B\). A horizontal component has zero
positive-degree cohomology with constant finite étale
coefficients, because it is strictly henselian. Thus
\(H^3_B(Y,\mu_n)\) is an extension of a subgroup of
\(\Lambda(-1)^{e_B}\) by
\(\bigoplus_iH^1(E_i,\Lambda)\). Localization gives
\[
 |H^2(U,\mu_n)|\le
        n^{\,v+2\sum_i g(E_i)+e_B}.                  \tag{5}
\]
This proves the coefficient-class bound with, for example,
\(c_0=v+2\sum_i g(E_i)+e_B\). It depends only on the
fixed resolution. When \(n=1\), all these coefficient
groups are trivial and the same assertion holds.

The class \(\beta\) has an Azumaya representative of
degree \(r\), obtained by descending the matrix algebra
under the given projective local system. Its period divides
\(r\): taking determinants of local lifts of its
projective transition matrices makes the \(r\)-th power
of their scalar cocycle a coboundary. Its period also
divides \(n\).

On a horizontal component the generic field is \(k((t))\).
Every unit of \(k[[t]]\) has an \(n\)-th root, by
the algebraic closedness of \(k\) and Hensel's lemma.
Consequently Kummer identifies the prime-to-\(p\)
character group with the valuation coordinate
\[
          k((t))^\times/k((t))^{\times n}
                 \simeq\mathbb Z/n\mathbb Z.
\]
The order of a horizontal generic character is therefore
exactly the order of its secondary residue at the unique
closed point. The opposite node residue comes from the
adjacent exceptional component, so \(h_a\mid m_{i(a)}\).
Generic residues detect the Brauer class, as follows
from the support calculation or regular-surface purity
and \(\operatorname{Br}'(Y)[n]=0\). Their least common
multiple is its period. The horizontal divisibility just
proved therefore gives
\[
       M=\operatorname{lcm}_i m_i
          =\operatorname{per}(\beta),
       \qquad M\mid r,\quad M\mid n.               \tag{6}
\]

Use the componentwise Azumaya extension of
\cite[Proposition 3.2.1 and its complete proof]{C5B28Lieblich2011}
on the root stack with orders \(m_i\) on \(E_i\)
and \(h_a\) on \(D'_a\). The regular local cyclic
construction and codimension-two extension are exactly
those printed in Lemmas~\ref{c5agbasic28:583} and
\ref{c5agbasic28:584}; they are unaffected by the
nonproper horizontal components. The same proof extends
the actual coefficient class: lift the extended Brauer
class by Kummer, and correct the difference on \(U\)
by a line bundle from \(Y\), using closure of Cartier
divisors on the regular surface. Fix a gerbe for this
coefficient extension once for the given \(\alpha\).

Now put \(Y^0=Y\setminus E\). A projective finite
torsor on \(U\) whose horizontal geometric inertia
has orders \(e_a\) extends over the root stack on
\(Y^0\) with those orders. The precise local theorem
is the Kummer tame-cover construction and purity in
\cite[Exposé XIII, 5.1--5.3, original pages 428--430]{C4SGA1IX_X_XIII}.
On a strictly local regular chart the roots kill the
specified tame inertia; the resulting finite cover is
étale in codimension one and extends étale by purity.
The constructions and morphisms descend, so they extend
the actual torsor, including its constant projective
group action. These roots have positive orders prime to
\(p\).

Take common horizontal orders
\(l_a=\operatorname{lcm}(h_a,e_a)\). Over the
root-\(l_a\) stack on \(Y^0\), the extended
\(\operatorname{PGL}_r(\mathbb F_q)\)-torsor has a
lifting gerbe for the central extension
\[
 1\longrightarrow\mathbb F_q^\times
 \longrightarrow\operatorname{GL}_r(\mathbb F_q)
 \longrightarrow\operatorname{PGL}_r(\mathbb F_q)
 \longrightarrow1.
\]
Identify \(\mathbb F_q^\times\) with \(\mu_n(k)\).
This gerbe has a scalar-weight-one rank-\(r\) bundle
with an invertible \(q\)-Frobenius structure: its
transition matrices lie in \(\operatorname{GL}_r(\mathbb F_q)\),
so taking the \(q\)-th power of coefficients fixes
them. Equivalently, finite étale torsors are invariant
under the absolute Frobenius pullback, and the standard
representation is defined over \(\mathbb F_q\).

The coefficient class of this lifting gerbe and that of
the fixed gerbe agree on \(U\). Their difference on
the root-\(l_a\) stack is supported on its disjoint
horizontal root divisors. Codimension-one purity and
localization on regular étale root charts give
\[
 H^2_{\coprod_a\mathcal D_a}(-,\mu_n)
       \simeq\bigoplus_a H^0(\mathcal D_a,\Lambda)
       \simeq\Lambda^b.
\]
The image of the basis vector for \(\mathcal D_a\)
is \(c_1(\mathcal O(\mathcal D_a))\) modulo \(n\).
These are assertions about the regular Cartier divisors
of the root stack itself; no replacement by its coarse
space is made. On increasing the order from \(l_a\)
to \(N_a=nl_a\), the old root-divisor line pulls back
to the \(n\)-th power of the new one. Its Kummer
class is therefore zero. The two coefficient gerbes
become bandedly isomorphic on the enlarged stack over
\(Y^0\).

Pull the fixed gerbe to the full stack \(\mathcal X\)
of the statement. The preceding banded isomorphism
places the unit bundle on its restriction
\(\mathcal G^0\) above \(Y^0\), for every represented
object with the retained data. Absolute Frobenius is
natural under the isomorphism, so its unit structure
transfers as well. If the structure is expressed in
\(f\) successive \(p\)-Frobenius phases, use the
successive Frobenius pullbacks of this single bundle;
their scalar weights are \(1,p,\ldots,p^{f-1}\)
modulo \(n\), and the last identification is the given
\(q\)-unit structure. No independently chosen phase
identifications are needed.

A chosen lift \(T_a\in\operatorname{GL}_r(\mathbb F_q)\)
of \(g_a\) satisfies \(T_a^{e_a}\in\mathbb F_q^\times\).
Its order therefore divides \(ne_a\), which is prime
to \(p\) and divides \(N_a\). There are fewer than
\(q^{r^2}\) choices for each lift, so the possible
tuples number at most \(q^{br^2}\). Their coefficientwise
\(p\)-th powers determine every Frobenius phase. This
proves the asserted finite horizontal-data bound with
\(c_1=b\). Incompatible tuples are discarded; the
calculation does not count unrelated characters anew
at each phase.

The underlying bundle on \(\mathcal G^0\) has an
ordinary global lattice. Indeed, the explicit mixed-order
construction in Lemma~\ref{c5agbasic28:584} is repeated with
all the present exceptional orders \(m_i\) and enlarged
horizontal orders \(N_a\). Although \(N_a\) need not
divide the scalar-band order \(n\), that construction
uses only invertibility of each root order and the local scalar commutator relation. The commutator order
divides both adjacent root orders and \(n\); the same
mixed-order block calculation and tensoring by all ordinary
root characters therefore supply every scalar-weight-one
irreducible. Thus it gives a scalar-weight-one generating
bundle on \(\mathcal G\) in the present scope.
Its finite coarse endomorphism algebra converts extension
of coherent sheaves in this sector into extension of
coherent modules on \(Y\). Extend the module from
\(Y^0\), take its span under that finite algebra, and
apply the inverse evaluation functor. The resulting
coherent sheaf extends the given rank-\(r\) bundle.
Taking its double dual on the regular two-dimensional
étale charts makes it a vector bundle of the same rank,
with scalar weight one and the same restriction to
\(\mathcal G^0\).

Let \(Z\) be an effective Cartier divisor on
\(\mathcal G\) whose support is the exceptional root
divisor. For any two vector bundles \(V,W\),
\[
 j_*\mathcal Hom(V,W)|_{\mathcal G^0}
       =\varinjlim_{t\ge0}\mathcal Hom(V,W(tZ)),
 \qquad j:\mathcal G^0\hookrightarrow\mathcal G.
\]
This is the elementary localization identity for a
Cartier divisor, checked on affine charts. Quasi-compactness
gives a finite pole order for each of the Frobenius map
and its inverse on the chosen lattice. Their compositions
are identities meromorphically because they are identities
on the dense open. The orders depend on the object and
on its lattice. This proves precisely the claimed
meromorphic extension, with no uniform pole bound.

Finally, the stronger everywhere-invertible assertion is
false. Let \(p=2\), \(q=4\), \(R=k[[x,y]]\),
\(D=V(x)\), and let \(Y\) be the blowup of its
closed point. Let \(E\) be the exceptional curve and
\(D'\) the strict transform. The tame cyclic cover
\(z^3=x\) of \(U\), followed by the projective
class of \(\operatorname{diag}(\zeta,1)\), with
\(\zeta\in\mathbb F_4^\times\) of order three,
has an actual linear lift. Hence
\(\alpha=\beta=0\), so \(m_E=h_D=1\),
\(e_D=3\), and the prescribed stack is
\(Y[\sqrt[9]{D'}]\). It has no root inertia at
the generic point of \(E\). But \(v_E(x)=1\),
so the cover and its projective image have ramification
index three there.

If any coefficient gerbe over this stack carried the
required everywhere-invertible weight-one \(4\)-unit
bundle, projectivizing would descend through its scalar
band to a \(\operatorname{PGL}_2\)-torsor with
invertible Frobenius structure. Its Frobenius-fixed frames
form a finite étale
\(\operatorname{PGL}_2(\mathbb F_4)\)-torsor.
In a local frame this is a base change of the Lang map:
it is surjective, has invertible differential, and its
fiber-product is the action of the finite constant fixed
group, so it is a finite étale torsor
\cite[Theorem 17.96 and Corollaries 17.97--17.98]{C3MilneAG2017}.
It would consequently be unramified at the strict local
discrete valuation ring of \(E\), contradicting the
ramification index three. This proves the claimed
counterexample independently of any choice of coefficient
gerbe. The full fixed gerbe and an ordinary lattice
therefore coexist with a unit structure only on the
stated open, and with meromorphic Frobenius across the
exceptional divisor.
\end{proof}

\begin{proposition}[Unbounded actual unitary Brauer periods on one fixed puncture]\label{c5agbasic28:586}
Let \(k\) be algebraically closed of characteristic \(p>0\), let \((E,O)\) be an elliptic curve over \(k\), and let \(R\) be the completion at the vertex of its affine cone under the plane embedding by \(\mathcal O_E(3O)\). Put \(U=\operatorname{Spec}R\setminus\{\mathfrak m_R\}\). For this one fixed complete normal surface, there are
continuous finite-image representations
\[
 \rho_j:\pi_1(U)\longrightarrow\operatorname{PSU}_{m_j}(q_j)
             \longrightarrow\operatorname{PGL}_{m_j}(\mathbb F_{q_j^2})
                                                               \tag{1}
\]
whose associated geometric Brauer classes on \(U\) have
exact order \(m_j\), where \(m_j\to\infty\) at fixed \(p\).
One can take, for \(j\ge1\),
\[
 q_j=p^{2^j},\qquad
 m_j=\begin{cases}q_j+1,&p=2,\\ (q_j+1)/2,&p\ne2.\end{cases}
                                                               \tag{2}
\]
Their images are the tame Heisenberg groups of order \(m_j^3\)
with presentation \(G_m=\langle x,y,z\mid x^m=y^m=z^m=1,\ z\text{ central},\ [x,y]=z^3\rangle\). In particular this is an assertion about actual
projective local systems and their geometric Brauer periods;
it is not just an assertion about an abstract scalar extension. The group \(\operatorname{PSU}_m(q)\) is the projective special unitary group of the standard nondegenerate Hermitian form over \(\mathbb F_{q^2}\), \(\pi_1\) is the étale fundamental group, and the geometric Brauer class is the class of the Azumaya algebra obtained by descent of the matrix algebra under the displayed projective representation.
\end{proposition}
\begin{proof}
We first construct the required connected cover on the fixed
surface, and then compute the period of the actual descended
Azumaya algebra.

Fix \(q,m\) from (2). The integer \(m\) is odd,
\(m\ge5\), \(\gcd(m,6p)=1\), and \(m\mid q+1\).
Indeed, if \(p=3\), then \(q+1\equiv1\pmod3\);
otherwise the even exponent gives \(q\equiv1\pmod3\).
For odd \(p\), it also gives \(q\equiv1\pmod8\),
so \((q+1)/2\) is odd. The displayed sequence of
\(m\)'s is unbounded.

\emph{The cover on the fixed elliptic cone.}
Put \(N=\mathcal O_E(-3O)\). The uncompleted affine
cone \(C\) is the hypersurface defined by the smooth
plane cubic. It is regular away from its vertex and
Cohen--Macaulay, hence normal by the codimension-one
criterion. Its blowup at the vertex is
\(Y_0=\operatorname{Tot}(N)\), with zero section
\(E\) and \(E^2=-3\): this follows directly by
restricting the tautological line in the blowup of
affine three-space to the given cubic in the exceptional
projective plane. The local ring of \(C\) at the
vertex is excellent. Its completion is the fixed normal
ring \(R\) in the statement, and
\(Y=Y_0\times_C\operatorname{Spec}R\) is its
regular resolution.

Let \(M=N^{\otimes m}=\mathcal O_E(-3mO)\).
Since \(m\) is odd and prime to the characteristic,
the divisor \([m]^*(O)\) is the sum of the \(m^2\)
distinct points of \(E[m]\), whose group sum is zero:
pair each nonzero point with its negative. The elliptic
divisor-class criterion, which identifies a degree-zero
divisor class with its group sum in \(E\), therefore
gives \([m]^*\mathcal O_E(O)\simeq
\mathcal O_E(m^2O)\). Choose an isomorphism
\[
       \psi:M^{\otimes m}\xrightarrow{\sim}[m]^*N.
                                                               \tag{3}
\]
It defines a map
\[
 \Phi:\operatorname{Tot}(M)\longrightarrow\operatorname{Tot}(N),
        \qquad (P,w)\longmapsto([m]P,\psi_P(w^{\otimes m})).
                                                               \tag{4}
\]
The power map to \(\operatorname{Tot}([m]^*N)\)
is finite free of degree \(m\) in local line coordinates.
The following projection to \(\operatorname{Tot}(N)\)
is the base change of the finite étale degree-\(m^2\)
map \([m]\) \cite[Tags 0BFG, 0BFH, and 03RP]{Stacks}.
Thus (4) is finite flat of degree
\(m^3\), and is étale off the zero section.
Its reduced inverse image of the zero section is one
copy of \(E\), mapping to the zero section by \([m]\).

For \(P\in E[m]\), translation by \(P\) preserves
the isomorphism class of \(M\): the difference class
has group sum \(-3mP=0\), up to the harmless translation
sign convention. A line isomorphism lifting this
translation has, in its compatibility with (3), a scalar
discrepancy on the proper connected curve \(E\).
Rescaling it by an \(m\)-th root of that scalar makes
it a deck transformation of (4). There are exactly
\(m\) such lifts. Consequently the deck group is a
central extension
\[
       1\longrightarrow\mu_m(k)\longrightarrow G
       \longrightarrow E[m](k)\longrightarrow1,
                   \qquad |G|=m^3,                 \tag{5}
\]
where the central subgroup scales the line fibers.

We need both the commutator and the powers of its lifts.
For the first, use \(M_0=\mathcal O_E(mO)\).
The commutator pairing of its theta group on
\(E[m]\) is perfect, by the theta-group theorem
\cite[Section 1, Theorem 1 and its complete commutator proof]{C5B28Mumford1966}.
That theorem applies to \(M_0\), whose degree \(m\)
is prime to the characteristic. Since
\(M=M_0^{\otimes(-3)}\), tensoring line isomorphisms
shows that its commutator pairing is the inverse cube
of this perfect pairing. It is still perfect because
\(\gcd(m,3)=1\). This passage does not assume that
the degree \(3m\) is prime to the characteristic,
and therefore includes \(p=3\).

For the powers, normalize the symmetric isomorphisms
for \([-1]^*N\simeq N\) and \([-1]^*M\simeq M\)
to be the identity at \(O\). Their squares are then
the identity, since a global automorphism of either
line bundle is a scalar. Normalize (3) at \(O\)
as well. Its discrepancy with these two symmetric
structures is a global scalar equal to one at \(O\),
so it is one everywhere. Inversion consequently gives
an involution of the cover (4), over inversion of
\(\operatorname{Tot}(N)\), whose conjugation action
\(\iota\) on \(G\) fixes the central \(\mu_m\)
and induces \(P\mapsto-P\) on \(E[m]\).
For any lift \(g\) of a torsion point, therefore,
\(\iota(g)=c g^{-1}\) with \(c\in\mu_m\).
As \(g^m\in\mu_m\), we obtain
\[
             g^m=\iota(g^m)=(cg^{-1})^m=g^{-m}.
\]
Its order divides the odd integer \(m\), so \(g^m=1\).
This power argument is necessary: rescaling by
\(\mu_m\) alone would not change the \(m\)-th power.

Choose a generator \(z\) of the fiber scalars and a
basis of \(E[m]\) whose lifts \(x,y\) have
\([x,y]=z^3\). Such a basis exists by perfection
of the pairing and invertibility of \(3\) modulo
\(m\). The lifts have \(m\)-th powers one by the
preceding paragraph. The displayed presentation in the
statement therefore maps onto \(G\); its relations
reduce every word to \(x^ay^bz^c\) with
\(0\le a,b,c<m\), so it has at most \(m^3\)
elements. By (5) it is exactly \(G\), and hence is
the stated group \(G_m\).

Base change (4) along \(\operatorname{Spec}R\to C\).
The resulting \(Y_m\to Y\) is finite flat of the
same degree. The completion map of the excellent local
cone is regular; regularity is preserved by finite-type
base change, and a Noetherian regular ring remains regular
under a regular ring map. These facts apply on the affine
charts of \(\operatorname{Tot}(M)\)
\cite[Tags 07GH, 07QS, 07C1, and 0H7S]{Stacks}.
Thus \(Y_m\) is regular. It is proper over
\(\operatorname{Spec}R\), and its reduced closed fiber
is the single connected elliptic curve just described.
Every nonempty component meets the closed fiber: its
proper image is a nonempty closed subset of the local
base. Components of a Noetherian regular scheme are
disjoint and open as well as closed. Connectedness of
the closed fiber therefore implies that \(Y_m\) has
one component, so it is integral. Its complement of
the zero section is consequently connected.

Off the zero section a deck element with nonzero image
in \(E[m]\) fixes no base point, and a nontrivial
fiber scalar fixes no nonzero vector. The action is
therefore free there. Since its order is the degree
of the cover, it makes
\[
                      U_m\longrightarrow U          \tag{6}
\]
a connected finite étale \(G_m\)-torsor. This gives
the required continuous quotient of the étale fundamental
group. At the exceptional valuation upstairs there is
one exceptional curve, the inertia is exactly
\(\langle z\rangle\), and the residual action is
the translation action of \(E[m]\). In conventions
for the induced field automorphisms, choose the generator
\(z\) so that its normal character is a fixed primitive
\(m\)-th root \(\zeta\); the basis for \(x,y\)
can still be chosen as above. These facts survive the
completion just performed.

\emph{The special-unitary representation.}
Take \(K_0=\mathbb F_{q^2}\subset k\), and choose
\(\zeta\in K_0\) of exact order \(m\), using
that \(m\mid q+1\). Thus \(\zeta^{q+1}=1\).
On the standard basis indexed by \(t\in\mathbb Z/m\mathbb Z\),
define
\[
 Xe_t=e_{t+1},\qquad Ze_t=\zeta^t e_t,\qquad
 Ye_t=\zeta^{-3t(t-1)/2}e_t.                          \tag{7}
\]
The exponent is well defined modulo \(m\), since
\(m\) is odd. All three matrices preserve the form
\(\sum_t u_t v_t^q\): \(X\) permutes an orthonormal
basis and each diagonal entry of \(Y,Z\) has norm
one. Their determinants are
\[
 \det X=(-1)^{m-1}=1,\qquad
 \det Z=\zeta^{m(m-1)/2}=1,\qquad
 \det Y=\zeta^{-3m(m-1)(m-2)/6}=1.                    \tag{8}
\]
For the last equality, \((m-1)(m-2)/6\) is integral
because \(\gcd(m,6)=1\). Hence all three matrices
belong to \(\operatorname{SU}_m(q)\), with the
standard form specified in the statement. This directly
verifies the convention and the needed membership; no
classification or simplicity theorem about unitary
groups is used.

Applying the matrices to each basis vector gives
\[
 \begin{gathered}
 X^m=Y^m=Z^m=I,\qquad
 [X,Y]=\zeta^{-3}Z^3,\\
 [X,Z]=\zeta^{-1}I,\qquad [Y,Z]=I.                  \tag{9}
 \end{gathered}
\]
Thus \(x\mapsto\overline X\),
\(y\mapsto\overline Y\), \(z\mapsto\overline Z\)
defines a homomorphism \(G_m\to\operatorname{PSU}_m(q)\).
The kernel of the map from the special unitary group
to the general projective linear group consists of its
scalar matrices, namely those \(\lambda I\) satisfying
\(\lambda^{q+1}=\lambda^m=1\). Therefore the stated
projective special unitary group is identified with this
projective image. If \(X^aY^bZ^c\) is scalar, the
permutation of coordinate lines first gives \(a=0\).
The second finite difference of its diagonal exponent
\(-3bt(t-1)/2+ct\) is \(-3b\) modulo \(m\).
It must vanish, hence \(b=0\); the first difference
then gives \(c=0\). The homomorphism is injective.
Composing it with (6) proves the representation and
the exact image assertion in the statement.

For the unitary conventions see
\cite[Chapter 10, pages 114--116, Lemma 10.1]{C5B28Taylor1992}.
The unitary, scalar-kernel, determinant and faithfulness
claims used here are proved directly in (7)--(9).

\emph{The exact geometric period.}
Let \(\alpha\in\operatorname{Br}(U)\) be the class
of the degree-\(m\) Azumaya algebra obtained from (6)
by descent of the matrix algebra under these projective
matrices. The section
\(x^ay^bz^c\mapsto X^aY^bZ^c\), with exponents
between zero and \(m-1\), has all its scalar
multiplication defects in \(\mu_m\), by (9).
Its geometric obstruction is therefore the image of
a class in \(H^2(U,\mu_m)\), and
\[
                              m\alpha=0.             \tag{10}
\]

For the reverse divisibility, put
\(H=\langle x,z\rangle\simeq(\mathbb Z/m\mathbb Z)^2\).
Pull the torsor and the descended algebra to the
intermediate quotient \(U_m/H\). Complete the
exceptional discrete valuation of its function field,
and extend it to the function field of \(U_m\).
Since there is only one exceptional curve upstairs,
the decomposition group is all of \(H\). The resulting
Galois extension of complete discretely valued fields
\(\mathcal L/\mathcal K\) has group \(H\),
inertia \(\langle z\rangle\), and residue extension
of degree \(m\) generated by \(x\). In particular,
\[
 \mathcal L^{\langle z\rangle}/\mathcal K
 \text{ is unramified of degree }m,
 \qquad
 \mathcal L^{\langle x\rangle}/\mathcal K
 \text{ is totally ramified of degree }m.            \tag{11}
\]
All the required roots of unity lie in \(k\subset\mathcal K\).

Choose a Kummer eigenvector \(\xi\) in the first
extension with \(x(\xi)=\zeta\xi\). It generates
that extension because its character is primitive.
Since the extension is unramified, its valuation is
an integer; multiplying by a power of a uniformizer
of \(\mathcal K\) makes it a unit. Its residue
is nonzero and still has the primitive eigencharacter.
Its orbit has \(m\) distinct elements, so it generates
the residue extension as well. Write
\(a=\xi^m\in\mathcal K^\times\), a unit.

Choose a uniformizer \(s_0\) in the second extension
in (11). The normal character of \(z\) is \(\zeta\),
so the eigenspace projection
\[
          s=\frac1m\sum_{i=0}^{m-1}\zeta^{-i}z^i(s_0)
                                                               \tag{12}
\]
has the same nonzero leading term as \(s_0\).
It is a uniformizer, satisfies \(z(s)=\zeta s\),
and is fixed by \(x\). Thus
\(b=s^m\in\mathcal K^\times\) and
\(v_{\mathcal K}(b)=1\), using the ramification
degree \(m\).

On \(\mathcal L\otimes_k\operatorname{Mat}_m(k)\)
the actual semilinear descent actions of \(x,z\)
are their field actions followed by conjugation by
\(X,Z\), respectively. The two elements
\[
                   A=\xi Z,\qquad B=s^{-1}X          \tag{13}
\]
are invariant under both actions, since
\(XZX^{-1}=\zeta^{-1}Z\) and
\(ZXZ^{-1}=\zeta X\). They satisfy
\[
              A^m=aI,\qquad B^m=b^{-1}I,
                            \qquad AB=\zeta BA.      \tag{14}
\]
The matrices \(Z^iX^j\), \(0\le i,j<m\), form
a basis of the matrix algebra over \(\mathcal L\).
The distinct shifts separate the diagonals, and on
each such diagonal the primitive-root Vandermonde
matrix separates all coefficients. Therefore the
invariant elements \(A^iB^j\) are independent over
\(\mathcal K\); descent gives dimension \(m^2\),
so they form a basis of the descended algebra. That
actual algebra is precisely the symbol algebra
\((a,b^{-1})_\zeta\).

The cyclic-algebra norm criterion, which has no
primality restriction on the degree, identifies its
class, up to reversing the cyclic generator, with
the class of \(b^{-1}\) modulo norms from
\(\mathcal K(\xi)/\mathcal K\)
\cite[Proposition 4.7.3 and Corollaries 4.7.4--4.7.5, pages 109--111]{C5B28GilleSzamuely2006}.
Consequently, if \(e\) kills this class, then
\(b^{-e}\) is a norm. In an unramified extension
of complete discrete valuation fields, all \(m\)
conjugates of an element have the same integral
valuation. Their product therefore has valuation
divisible by \(m\). Since \(v_{\mathcal K}(b)=1\),
this forces \(m\mid e\). Equation (10) proves the
opposite divisibility. The restriction of \(\alpha\)
to this actual valued-field extension has order \(m\),
and hence \(\alpha\) itself on \(U\) has exactly
that order.

Proposition~\ref{c5agbasic28:581} consequently identifies
its exceptional residue with an exact-order-\(m\)
class in \(H^1(E,\mathbb Z/m\mathbb Z)\). This is
a consequence of the geometric period calculation;
no order of an abstract scalar extension has been
substituted for the geometric Brauer order. The cone,
its completed local ring, and its exceptional elliptic
curve remained fixed throughout, which completes all
assertions.
\end{proof}
\space
\setcounter{chapter}{5}
\providecommand{\OO}{\mathcal O}
\providecommand{\Aff}{\mathbf A}
\providecommand{\PP}{\mathbf P}
\providecommand{\GL}{\operatorname{GL}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Spf}{\operatorname{Spf}}
\providecommand{\Aut}{\underline{\operatorname{Aut}}}
\providecommand{\Isom}{\underline{\operatorname{Isom}}}
\providecommand{\FF}{\mathcal F}
\providecommand{\BB}{\mathcal B}

\chapter{Representable functors and moduli}
\label{ch:representable-functors}
\section{Descent and torsor conventions}
\label{sec:known-descent-torsors}
\emph{Methods: Zariski gluing, fibrewise morphism sheaves, descent categories
and represented group actions.}

\begin{lemma}[Zariski descent for quasi-coherent modules]
\label{known-stacks-023E}
For any scheme \(S\) and any open covering
\(\mathcal U=\{U_i\to S\}\), every descent datum of quasi-coherent
modules relative to \(\mathcal U\) is effective.
The canonical functor from quasi-coherent \(\mathcal O_S\)-modules
to this category of descent data is fully faithful and hence an
equivalence.
\cite[Lemma~35.2.4, Tag~023E]{Stacks}
\end{lemma}

\begin{definition}[Stacks in categories]
\label{known-stacks-026F}
For a site \(\mathcal C\), a category \(p:\mathcal S\to\mathcal C\)
over \(\mathcal C\) is a \emph{stack} if:
\begin{enumerate}
\item \(p\) is a fibered category;
\item for every \(U\in\mathcal C\) and \(x,y\in\mathcal S_U\),
the presheaf
\[
 (f:V\to U)\longmapsto
 \operatorname{Hom}_{\mathcal S_V}(f^*x,f^*y)
\]
is a sheaf on \(\mathcal C/U\);
\item every descent datum relative to every covering in
\(\mathcal C\) is effective.
\end{enumerate}
The fibers here are categories and need not be groupoids.
\cite[Definition~8.4.1, Tag~026F]{Stacks}
\end{definition}

\begin{lemma}[The descent-category criterion for a stack]
\label{known-stacks-02ZF}
A fibered category \(\mathcal S\to\mathcal C\) over a site is a
stack if and only if, for every covering
\(\mathcal U=\{U_i\to U\}\), the functor
\[
 \mathcal S_U\longrightarrow DD(\mathcal U)
\]
to the category of descent data, sending an object to its canonical
descent datum, is an equivalence.
\cite[Lemma~8.4.2, Tag~02ZF]{Stacks}
\end{lemma}

\subsection{Full substacks and the fiber of an isomorphism}
\label{c2knowngeom:substack-scope}

A distinction concerning the base object is necessary in the full-substack
criterion of \cite[Lemma~8.4.3, Tag~04TU]{Stacks}.
An isomorphism in a total category need not be an isomorphism in a fiber.
We state the usual fiberwise criterion as known material, and then give
complete countertests and deductions for the unqualified reading.

\paragraph{Conventions.}
For a category \(p:\mathcal S\to\mathcal C\), the fiber
\(\mathcal S_U\) consists of objects with \(p(x)=U\) and arrows with
\(p(a)=\operatorname{id}_U\). Its isomorphisms are called vertical.
An arrow \(\varphi:y\to x\) over \(f:V\to U\) is strongly cartesian
when every \(a:z\to x\) over \(f\circ g\), with
\(g:p(z)\to V\), factors uniquely as \(a=\varphi b\) with
\(p(b)=g\). A fibration has such a lift of every specified \(f\)
to every specified \(x\), with source over exactly \(V\).
See \cite[Definitions~4.32.2, 4.33.1, and 4.33.5,
Tags~02XH, 02XK, and 02XM]{Stacks}.
We use stacks in categories: all morphism presheaves must be sheaves,
and object descent must be effective. Groupoid-valued stacks are a
special case \cite[Definition~8.4.1, Tag~026F]{Stacks}.
The covering-family convention for a site includes singleton
isomorphism covers and the base changes of covering arrows
\cite[Definition~7.6.2, Tag~00VH]{Stacks}.

\begin{lemma}[The known full-substack criterion, with explicit fibers]
\label{c2knowngeom:full-substack}
Let \(p:\mathcal S\to\mathcal C\) be a stack and let
\(\mathcal S'\subset\mathcal S\) be full. Suppose that:
\begin{enumerate}
\item if \(x\in\mathcal S'_U\) and \(f:V\to U\), then
\(f^*x\) is isomorphic in \(\mathcal S_V\) to some object of
\(\mathcal S'_V\);
\item if \(x\in\mathcal S_U\) and \(\{f_i:U_i\to U\}\)
is a covering such that every \(f_i^*x\) is isomorphic in
\(\mathcal S_{U_i}\) to an object of \(\mathcal S'_{U_i}\), then
\(x\) is isomorphic in \(\mathcal S_U\) to an object of
\(\mathcal S'_U\).
\end{enumerate}
Then \(p|_{\mathcal S'}\) is a stack, and its cartesian arrows are
exactly its arrows that are cartesian in \(\mathcal S\).
\end{lemma}
This is the fiberwise reading of \cite[Lemma~8.4.3, Tag~04TU]{Stacks},
with the meanings of lifts and fibers made explicit. Fullness supplies
morphism descent, not just isomorphism descent. The formulations are
independent of a choice of pullbacks,
since cartesian lifts of a fixed arrow and target are vertically
isomorphic. No requirement that the subcategory contain every
isomorphic object is imposed.

\paragraph{Unqualified isomorphisms.}
In the unqualified formulation, condition~(1) says that the source of a
strongly cartesian arrow whose target belongs to \(\mathcal S'\)
is isomorphic to an object of \(\mathcal S'\); condition~(2) is
fullness; condition~(3) says that local isomorphism to objects of
\(\mathcal S'\) implies global isomorphism to an object of
\(\mathcal S'\). If all these unqualified isomorphisms are allowed
in the total category \(\mathcal S\), the conclusion that the
restricted functor is a stack is false.

\begin{example}[A missing base object]
\label{example-substack-total-two-bases}
Let \(\mathcal C\) have two distinct objects \(A,B\) and exactly
one arrow between every ordered pair. Give it the topology generated
by singleton isomorphism coverings. Put \(\mathcal S=\mathcal C\)
and \(p=\operatorname{id}_{\mathcal C}\), and let
\(\mathcal S'\) be the full subcategory on \(A\).
Then all three literal hypotheses hold, but \(p|_{\mathcal S'}\)
is not fibered.
\end{example}
\begin{proof}
Every fiber of the identity functor is terminal, as is every descent
category, and every base arrow itself is its required cartesian lift.
Thus \(p\) is a stack. Every object of \(\mathcal S\) is totally
isomorphic to \(A\). Consequently the conclusions of literal
conditions~(1) and~(3) always hold; fullness is built into the example.
The base arrow \(B\to A\) has no lift in \(\mathcal S'\) with
target \(A\), since no object of \(\mathcal S'\) lies over \(B\).
This violates the fibration axiom, before descent is considered.
\end{proof}

\begin{example}[A skeletal base and a nonvertical isomorphism]
\label{example-substack-total-automorphism}
The literal assertion can fail even when the base has one object and
\(\mathcal S'\) has an object over every base object.
Let \(\mathcal C=B(\mathbf Z/2)\), with unique object \(*\) and
arrows \(1,\sigma\), where \(\sigma^2=1\), and again take
singleton isomorphisms as covering families.
Let \(F:\mathcal C^{\mathrm{op}}\to\mathbf{Set}\) have value
\(\{a,b\}\), with \(F(\sigma)\) exchanging the elements.
Its category of elements \(\mathcal S\) has an arrow \(y\to x\)
over \(g\) exactly when \(y=F(g)(x)\), and that arrow is unique.
Take \(\mathcal S'\) to be the full subcategory on \(a\).
\end{example}
\begin{proof}
The source of the unique lift of \(g\) to \(x\) is \(F(g)(x)\),
so \(\mathcal S\) is fibered in sets. The presheaf \(F\) is a
sheaf for this topology: restriction along an isomorphism is a
bijection. Equivalently, a matching family on a maximal sieve is
uniquely determined by its value at the identity. Descent for the
discrete fibration is exactly this matching-family condition, with
unique morphisms when they exist; hence \(\mathcal S\) is a stack.
The total category has an isomorphism between \(a\) and \(b\),
over \(\sigma\). Both literal object conditions therefore hold
for every object. But the sole arrow of \(\mathcal S'\) is
\(\operatorname{id}_a\), over \(1\), so there is no lift of
\(\sigma\) to \(a\). In particular, \(\sigma^*a=b\) has no
vertical representative in \(\mathcal S'\), since the fiber is
discrete. Equality of the base objects does not correct the statement;
the isomorphism must be vertical.
\end{proof}

If the base has no nonidentity isomorphisms, every total isomorphism
is vertical and this ambiguity disappears. Skeletality alone does
not suffice, as the preceding example shows.

\begin{proposition}[What the literal hypotheses do imply]
\label{proposition-substack-total-repletion}
Assume these three hypotheses with total-category
isomorphisms. Let \(\mathcal R\subset\mathcal S\) be the full
subcategory on objects totally isomorphic to some object of
\(\mathcal S'\). Then \(\mathcal R\to\mathcal C\) is a stack.
The full inclusion \(\mathcal S'\to\mathcal R\) is an equivalence
of total categories, but this does not force
\(\mathcal S'\to\mathcal C\) to be a stack.
\end{proposition}
\begin{proof}
If \(y\to x\) is ambient cartesian and \(x\in\mathcal R\),
choose a total isomorphism \(x\to x'\) with \(x'\in\mathcal S'\).
The composite \(y\to x'\) is cartesian, since cartesian arrows
are closed under composition and total isomorphisms are cartesian
\cite[Lemma~4.33.2, Tag~02XL]{Stacks}. Literal condition~(1) gives
\(y\in\mathcal R\). Thus the ambient cartesian lifts restrict
to \(\mathcal R\).

If the pullbacks of \(x\) along a covering lie in \(\mathcal R\),
they are totally isomorphic to objects of \(\mathcal S'\).
Literal condition~(3) gives \(x\in\mathcal R\).
The full replete category \(\mathcal R\) therefore satisfies the
fiberwise criterion above, and is a stack.
Fullness of \(\mathcal S'\) makes its inclusion fully faithful;
the definition of \(\mathcal R\) makes it essentially surjective
as a functor of total categories.

An equivalence over \(\mathcal C\) in the fibered sense requires a
quasi-inverse over \(\mathcal C\) and vertical unit and counit.
The ordinary equivalence just obtained supplies neither. Both preceding
examples have \(\mathcal R=\mathcal S\), while their restricted
functors are not fibrations. There is thus no conflict with invariance
of fibrations under equivalences over the base
\cite[Lemma~4.33.8, Tag~042G]{Stacks}.
\end{proof}

In particular, adding repleteness under total isomorphisms would
make the literal conclusion valid, since then
\(\mathcal R=\mathcal S'\). It is a stronger correction than the
fiberwise formulation needs.

\begin{proposition}[Either of two fiberwise controls suffices]
\label{proposition-substack-mixed-readings}
With fullness, the conclusion still holds in either mixed formulation:
\begin{enumerate}
\item the pullback condition is fiberwise, while the local-to-global
condition uses total isomorphisms throughout;
\item the pullback condition uses total isomorphisms, while the
local-to-global condition has the fiberwise meaning in the lemma.
\end{enumerate}
\end{proposition}
\begin{proof}
In the first case the fiberwise pullback condition constructs a fibered
subcategory with ambient cartesian lifts. Suppose \(x\to x'\) is
a total isomorphism with \(x'\in\mathcal S'\), over a base
isomorphism \(h:p(x)\to p(x')\). Lift \(h\) to \(x'\) inside
\(\mathcal S'\). Both this lift and \(x\to x'\) are ambient
cartesian over \(h\), so their sources are vertically isomorphic.
Thus every total essential member has a vertical
\(\mathcal S'\)-representative. Apply the literal local condition
to local vertical representatives, then use this observation to turn
its conclusion into the required vertical conclusion.

In the second case, take any total isomorphism \(x'\to x\) with
\(x'\in\mathcal S'\), over \(h:p(x')\to p(x)\).
The singleton \(\{h\}\) is a covering. Its pullback \(h^*x\)
is vertically isomorphic to \(x'\), because both arrows to \(x\)
are cartesian over \(h\). The fiberwise local condition supplies
a vertical \(\mathcal S'\)-representative of \(x\).
Apply this to the sources supplied by the literal pullback condition.
The result is exactly the fiberwise pullback condition, so the known
criterion applies.
\end{proof}

The second argument uses isomorphism covers. An unsaturated collection
of test families that omits them must not be substituted for
the coverings of the site.

\paragraph{Vertical essential image.}
For comparison, let \(\mathcal T_U\) consist of objects vertically
isomorphic to objects of \(\mathcal S'_U\). Under the fiberwise
hypotheses this predicate is invariant under vertical isomorphisms,
stable under pullback, and local. For pullback stability, pull back a
vertical isomorphism to an actual \(\mathcal S'\)-object and use
the first condition. Locality is the second condition. The full
subcategory \(\mathcal T\) is a stack by the known criterion,
and \(\mathcal S'\to\mathcal T\) is a fiberwise equivalence.
This gives the repletion viewpoint on the fiberwise criterion. The total repletion
\(\mathcal R\) and this vertical repletion need not agree under
the literal hypotheses.

\begin{proposition}[The converse for groupoid-valued stacks]
\label{proposition-substack-groupoid-converse}
If \(\mathcal S\) is a stack in groupoids and \(\mathcal S'\)
is full, the fiberwise pullback and local conditions are necessary as
well as sufficient for \(p|_{\mathcal S'}\) to be a stack.
For category-valued stacks, the same necessity holds if the inclusion
also preserves cartesian arrows.
\end{proposition}
\begin{proof}
Suppose the restricted functor is a stack, with cartesian inclusion.
For an ambient cartesian \(y\to x\) with \(x\in\mathcal S'\),
lift the same base arrow to \(x\) in \(\mathcal S'\).
Both lifts are ambient cartesian, so uniqueness of cartesian lifts
identifies their sources vertically. This proves the pullback condition.

Now suppose the pullbacks of \(x\in\mathcal S_U\) have local
vertical representatives \(x_i\in\mathcal S'_{U_i}\).
Transport the canonical descent datum of \(x\) to these representatives.
Fullness puts all its transition arrows in \(\mathcal S'\).
Effectiveness there supplies \(x'\in\mathcal S'_U\).
Full faithfulness of ambient descent identifies \(x'\) vertically
with \(x\), proving locality. In a category fibered in groupoids
every arrow is ambient cartesian: factor it through a cartesian lift
and use that the remaining vertical arrow is invertible. Thus the
inclusion-preservation hypothesis is automatic in the groupoid case.
\end{proof}

\begin{example}[Why the category-valued converse needs a cartesian inclusion]
\label{example-substack-category-valued-converse}
Let \(\mathcal C\) have objects \(V,U\), identities, and just
one further arrow \(f:V\to U\); cover only by singleton identities.
Take a fibration with fiber \(\{x\}\) over \(U\), fiber the
poset \(0<1\) over \(V\), and pullback \(f^*x=1\).
In its category of elements \(\mathcal S\), let
\(\mathcal S'\) be full on \(x,0\).
Both restrictions are stacks in categories, but the fiberwise
pullback condition fails for \(\mathcal S'\subset\mathcal S\).
\end{example}
\begin{proof}
In \(\mathcal S\), the nonidentity arrows are
\(0\to1\) above \(\operatorname{id}_V\) and
\(0\to x,1\to x\) above \(f\), with the forced composition.
The arrow \(1\to x\) is cartesian: each arrow over \(f\)
factors uniquely through it. The full subcategory \(\mathcal S'\)
has terminal fibers and its arrow \(0\to x\) is internally
cartesian, so it too is fibered. Descent for singleton identity covers
is effective, and morphism descent is immediate, so both are stacks.
But \(1\) is not isomorphic to \(0\) in the fiber. The ambient
cartesian lift \(1\to x\) therefore violates the fiberwise condition.
Equivalently, \(0\to x\) is not ambient cartesian: \(1\to x\)
would require an impossible factor \(1\to0\).
\end{proof}

\paragraph{The separate roles of the hypotheses.}
The following three failures use the fiberwise meanings, so they are
independent of the ambiguity about total isomorphisms.
\begin{enumerate}
\item \emph{Pullback closure.}
On the preceding arrow category with identity covers, let
\(\mathcal S=\mathcal C\) with identity projection and let
\(\mathcal S'\) be full on \(U\). The local condition holds,
since its only tests are identity restrictions. Fullness holds, but
\(f:V\to U\) has no lift with source in \(\mathcal S'\).
Thus the pullback condition cannot simply be omitted.
\item \emph{Fullness.}
On the same site take \(\mathcal S=\mathcal C\), but let
\(\mathcal S'\) have both objects and only identity arrows.
All object-membership conditions hold, even literally, since every
object is present. Nevertheless there is no arrow lifting \(f\).
The missing morphism shows why object conditions alone do not construct
an adequate subcategory.
\item \emph{Locality.}
Let \(\mathcal C\) be the open subsets of the discrete space
\(\{a,b\}\), with the usual open covers, and again use the
identity stack. The full subcategory of proper opens, including
\(\varnothing\), is closed under every pullback into one of its
objects: a subset of a proper open is proper. It is therefore fibered.
The objects on \(\{a\}\) and \(\{b\}\), with their unique
compatible datum on the empty intersection, form a descent datum for
their cover of \(\{a,b\}\). No object of the subcategory lies
over \(\{a,b\}\), so this datum is not effective there.
\end{enumerate}

\paragraph{Repleteness and empty coverings.}
Nonrepleteness alone is harmless. Over the terminal base with identity
covers, a groupoid with two vertically isomorphic objects is a stack;
its full subcategory on either object is also a stack, although it is
not replete. Both claims follow because a fibration over a point has
no nonidentity base lifts to supply and identity-cover descent is
immediate.

No nonempty-cover hypothesis is needed in the fiberwise criterion.
For an empty covering of \(U\), the ambient stack supplies an object
realizing the empty datum, and the local condition, with vacuous
antecedent, supplies a vertical representative in \(\mathcal S'_U\).
Thus the empty subcategory cannot satisfy that condition when an empty
cover exists. If there are no empty covers, the everywhere-empty fibered
category does satisfy stack descent: a nonempty covering has no local
datum in it, and both the fiber and descent category are empty.

The hypotheses with total isomorphisms ensure that the total repletion
is a stack. Either fiberwise control ensures that the selected full
subcategory itself is a stack.

\subsection{Actions and torsor conventions}

\begin{definition}[Group actions and equivariant morphisms]
\label{known-stacks-022Z}
Let \(G\) be a group scheme over a scheme \(S\).
An action of \(G\) on an \(S\)-scheme \(X\) is an \(S\)-morphism
\(a:G\times_S X\to X\) inducing a group action of \(G(T)\) on
\(X(T)\) for every \(S\)-scheme \(T\).
For two such schemes \(X,Y\), an \(S\)-morphism \(\psi:X\to Y\)
is \(G\)-equivariant when \(\psi(T):X(T)\to Y(T)\) is equivariant
for every \(T/S\).
\cite[Definition~39.10.1, Tag~022Z]{Stacks}
\end{definition}

\begin{definition}[Pseudo torsors and triviality]
\label{known-stacks-0498}
For an action \(a:G\times_S X\to X\), the scheme \(X\) is a
\emph{pseudo \(G\)-torsor}, also called formally principally homogeneous
under \(G\), if
\[
 G\times_S X\longrightarrow X\times_S X,\qquad
 (g,x)\longmapsto(a(g,x),x)
\]
is an isomorphism. It is \emph{trivial} if there is a \(G\)-equivariant
\(S\)-isomorphism \(G\to X\), with \(G\) acting on itself by left
multiplication.
\cite[Definition~39.11.1, Tag~0498]{Stacks}
\end{definition}

\begin{definition}[Torsors in a specified topology]
\label{known-stacks-049A}
Let \(G/S\) be a group scheme and \(X/S\) a pseudo \(G\)-torsor.
A \emph{\(G\)-torsor}, or principal homogeneous space, means that
some fpqc covering \(\{S_i\to S\}\) makes every
\(X_{S_i}\to S_i\) admit a section, equivalently makes each pulled-back
pseudo torsor trivial.
For
\[
 \tau\in\{\text{Zariski},\text{\'etale},\text{smooth},
                 \text{syntomic},\text{fppf}\},
\]
it is a \emph{\(\tau\) \(G\)-torsor} if such sections exist on a
\(\tau\)-covering. A \(G\)-torsor is \emph{quasi-isotrivial} when
it is an étale torsor and \emph{locally trivial} when it is a
Zariski torsor.
\cite[Definition~39.11.3, Tag~049A]{Stacks}
\end{definition}

\begin{lemma}[The represented-sheaf interpretation]
\label{known-stacks-049B}
Let \(G/S\) be a group scheme acting on an \(S\)-scheme \(X\), and let
\(\tau\) be one of the five topologies listed in
Definition~\ref{known-stacks-049A}.
Write \(\underline X(T)=\operatorname{Hom}_S(T,X)\) and likewise
for \(\underline G\), considered as sheaves on the big site
\((\operatorname{Sch}/S)_\tau\).
Then \(X\) is a \(\tau\) \(G\)-torsor if and only if
\(\underline X\) is a \(\underline G\)-torsor on this site.
\cite[Lemma~39.11.4, Tag~049B]{Stacks}
\end{lemma}

For a right action, the corresponding left action is $g*x=x\cdot g^{-1}$.
The coordinate frames below retain their right action by composition.

\subsection{Cartesian groupoids and descent data}

\begin{lemma}[Cartesian groupoid schemes]
\label{known-cartesian-groupoid-pairs}
Let $(U,R,s,t,c)$ be a groupoid scheme over a scheme $S$, with identity
$e:U\to R$. A morphism $(U',R',s',t',c')\to(U,R,s,t,c)$ is called
cartesian if its square for the source maps is a fiber square, or equivalently
if the induced map $R'\to R\times_{s,U}U'$ is an isomorphism.
The category of such groupoid schemes over $(U,R,s,t,c)$ is equivalent to
the category of pairs consisting of a $U$-scheme $V$ and an isomorphism
over $R$
\[
 \varphi:V\times_{U,t}R\xrightarrow{\ \sim\ }R\times_{s,U}V
\]
satisfying
\[
 e^*\varphi=\operatorname{id}_V,\qquad
 c^*\varphi=\operatorname{pr}_1^*\varphi\circ
                    \operatorname{pr}_0^*\varphi
\]
over $R\times_{s,U,t}R$. Morphisms on the right are morphisms of
$U$-schemes commuting with these isomorphisms. For a cartesian groupoid
the pair is given by $V=U'$ and
\[
 \varphi=(f,s')\circ(t',f)^{-1},
\]
using the two canonical identifications with $R'$.
\end{lemma}
See \cite[Lemma 39.21.2, Tag 0APE; Definition 39.21.1, Tag 0APD]{Stacks}.

\begin{lemma}[The \v{C}ech groupoid and descent data]
\label{known-cech-groupoid-descent-data}
For any morphism $X\to Y$ of schemes over $S$, the preceding construction
gives an equivalence between groupoid schemes cartesian over the \v{C}ech
groupoid $(X,X\times_YX,\ldots)$ and descent data relative to $X/Y$.
Such a datum is an $X$-scheme $V$ with an isomorphism
\[
 \varphi:V\times_YX\xrightarrow{\ \sim\ }X\times_YV
\]
over $X\times_YX$ satisfying
$\varphi_{02}=\varphi_{12}\circ\varphi_{01}$ on the triple product.
Its morphisms are maps of $X$-schemes commuting with $\varphi$.
This statement concerns the category of descent data for an arbitrary
$X\to Y$; it makes no assertion that every datum is effective.
\end{lemma}
See \cite[Lemma 39.21.3, Tag 0APF; Definition 35.34.1, Tag 023V]{Stacks}.

\subsection{Pure descent of flat modules}

\begin{lemma}[Flat modules descend along pure ring maps]
\label{known-ag-pure-flat-descent}
Let $f:R\to S$ be a homomorphism of commutative rings which is universally
injective as a map of $R$-modules: for every $R$-module $M$, the map
$M\to S\otimes_R M$ is injective. Base extension is an equivalence from
the category of flat $R$-modules to the category of descent data for $S/R$
whose underlying $S$-module is flat.

A descent datum on an $S$-module $N$ is an isomorphism
$\varphi:p_1^*N\xrightarrow{\sim}p_2^*N$ over $S\otimes_R S$, where
$p_1(s)=s\otimes1$ and $p_2(s)=1\otimes s$, satisfying
$p_{23}^*\varphi\circ p_{12}^*\varphi=p_{13}^*\varphi$ over
$S\otimes_R S\otimes_R S$. Its morphisms are module maps compatible
with these isomorphisms.
\end{lemma}
See \cite[Theorem 35.4.22, Tag 08XA; Theorem 35.4.25(c), Tag 08XD;
Section 35.4, Tag 08WE]{Stacks}.

\section{Principal parts and differential operators}
\label{sec:known-principal-parts}

\emph{Methods: universal differential operators, diagonal ideals, base change
and unique lifting through nilpotent thickenings.}

For $R\to S$ and $S$-modules $M,N$, let
$\operatorname{Diff}^{n}_{S/R}(M,N)$ denote the $R$-linear
differential operators of order at most $n$.
Order zero means $S$-linearity; inductively, every commutator
$m\mapsto D(sm)-sD(m)$ must have order at most $n-1$.
See \cite[Definition 10.133.1]{Stacks}.

\begin{lemma}[Representability by principal parts]
\label{known-principal-parts-representability}
For any ring map $R\to S$, every integer $n\ge0$, and every
$S$-module $M$, there is
an $S$-module $P^n_{S/R}(M)$ and a natural identification
\[
 \operatorname{Diff}^{n}_{S/R}(M,N)
 \simeq \operatorname{Hom}_S(P^n_{S/R}(M),N)
\]
for all $S$-modules $N$. Thus there is a universal operator
$d^n_M:M\to P^n_{S/R}(M)$, and each operator $D$ factors
uniquely as $D=\alpha\circ d^n_M$ with $\alpha$ $S$-linear.
\end{lemma}
This is \cite[Lemma 10.133.3 and Definition 10.133.4,
Tags 09CK and 09CL]{Stacks}.

\begin{lemma}[The first principal-parts sequence]
\label{known-principal-parts-first-order}
For any ring map $R\to S$ and any $S$-module $M$, there is
a canonical exact sequence of $S$-modules
\[
 0\longrightarrow\Omega_{S/R}\otimes_S M
 \longrightarrow P^1_{S/R}(M)
 \longrightarrow M\longrightarrow0,
\]
functorial in $M$.
\end{lemma}
See \cite[Lemma 10.133.6, Tag 09CN]{Stacks}.
No flatness assumption on $M$ is needed.

\begin{lemma}[Arbitrary base change for principal parts]
\label{known-principal-parts-base-change}
Given maps $A\to A'$ and $A\to B$ and a $B$-module $M$, put
$B'=B\otimes_A A'$ and $M'=M\otimes_A A'$.
For every $n\ge0$ the natural comparison is an isomorphism
\[
 P^n_{B/A}(M)\otimes_A A'
 \simeq P^n_{B'/A'}(M').
\]
\end{lemma}
This is \cite[Lemma 10.133.8, Tag 0H8Z]{Stacks}.
The scalar extension need not be flat.

\begin{lemma}[Formally étale change of infinitesimal diagonal]
\label{known-formally-etale-principal-neighbourhoods}
Let $R\to S\to S'$ be ring maps and assume that $S\to S'$
is formally étale. Define
\[
 J=\ker(S\otimes_R S\longrightarrow S),\qquad
 J'=\ker(S'\otimes_R S'\longrightarrow S')
\]
using multiplication. With $S$ acting through the first
tensor factor, the natural map is an isomorphism
\[
 S'\otimes_S\bigl((S\otimes_R S)/J^{n+1}\bigr)
 \xrightarrow{\ \sim\ }
 (S'\otimes_R S')/(J')^{n+1}
 \qquad(n\ge0).
\]
In particular,
$S'\otimes_S\Omega_{S/R}\longrightarrow\Omega_{S'/R}$
is an isomorphism.
\end{lemma}
See \cite[Lemma 10.150.7, Tag 0H93]{Stacks}.
Here the base in both diagonal tensor products is $R$:
this is the base in the cited displayed formula and its proof.

\subsection{The tensor base in formally étale extension}
\label{sec:principal-parts-tensor-base}

For a ring map $R\to S$, write
\[
 A^n_{S/R}=(S\otimes_R S)/J^{n+1},\qquad
 J=\ker(S\otimes_R S\longrightarrow S).
\]
The first tensor factor gives the left $S$-action and the second
gives the right $S$-action. The principal-parts description is
\[
 P^n_{S/R}(M)
 =A^n_{S/R}\otimes_{S,\mathrm{right}}M
 =(S\otimes_R M)/J^{n+1}(S\otimes_R M)
\]
\cite[Lemma 10.133.9, Tag 0H90]{Stacks}. In particular,
$P^0_{S/R}(M)=M$: multiplication sends $[s\otimes m]$ to $sm$,
with inverse $m\mapsto[1\otimes m]$, since
$[1\otimes sm]=[s\otimes m]$.

For $R\to S\to S'$ there are two different induced modules,
\[
 M_R'=S'\otimes_R M,\qquad M_S'=S'\otimes_S M.
\]
The text of \cite[Lemma 10.150.8, Tag 0H94]{Stacks} uses $M_R'$
in its assertion of principal-parts base change and unique extension.
That literal tensor base makes both universal assertions false.
The natural map $q:M_R'\twoheadrightarrow M_S'$ imposes the additional
relations
\[
 b f(s)\otimes_Rm=b\otimes_Rsm\qquad(s\in S),
\]
where $f:S\to S'$. These relations need not hold in $M_R'$.

\begin{example}[Failure of the literal principal-parts formula]
\label{example-principal-parts-literal-base}
Let $R=\mathbf Q$, let $S=S'=\mathbf Q[t]$ with $S\to S'$ the
identity, and let $M=S$. For every $n\ge0$, the two $S'$-modules
\[
 S'\otimes_S P^n_{S/R}(M)
 \quad\text{and}\quad
 P^n_{S'/R}(S'\otimes_R M)
\]
are not isomorphic.
\end{example}
\begin{proof}
The identity map is formally étale: in every infinitesimal lifting
problem its lift is forced to be the given structure map. At $n=0$
the two modules above are $S$ and
\[
 S\otimes_{\mathbf Q}S=\mathbf Q[t,u],
\]
respectively. With $K=\mathbf Q(t)$, localization over the left copy
of $S$ gives the $K$-vector spaces $K$ and $K[u]$. Their dimensions
are $1$ and countably infinite, so an $S$-module isomorphism is
impossible.

For every finite $n$, the full calculation gives
\[
 P^n_{S/\mathbf Q}(S)
 =\mathbf Q[t,u]/(u-t)^{n+1}
 =\mathbf Q[t,h]/(h^{n+1}),\qquad h=u-t.
\]
For the literal induced module, balancing the right $S$-action
of principal parts against the first factor of $S\otimes_{\mathbf Q}S$
instead gives
\[
 P^n_{S/\mathbf Q}(S\otimes_{\mathbf Q}S)
 =\mathbf Q[t,u,v]/(u-t)^{n+1}
 =\mathbf Q[t,h,v]/(h^{n+1}).
\]
The respective left $S$-bases are $1,h,\ldots,h^n$ and
$\{h^iv^j:0\le i\le n,\ j\ge0\}$. Localization therefore gives
dimensions $n+1$ and countably infinite. This proves the claim at
every finite order. Already the missing balancing relation for
$s=t$ and $b=m=1$ would identify the distinct polynomial variables
$t$ and $u$.
\end{proof}

\begin{proposition}[Existence for the literal induced module]
\label{proposition-principal-parts-literal-existence}
For arbitrary ring maps $R\to S\to S'$, $S$-modules $M,N$, and
an $R$-linear map $D:M\to N$, there is a unique $S'$-linear map
\[
 E_0:S'\otimes_R M\longrightarrow S'\otimes_S N,
 \qquad b\otimes_Rm\longmapsto b\otimes_SD(m).
\]
It extends $D$ along the natural maps and has differential order
at most zero. Thus the existence portion of the literal extension
assertion holds, even without formal étaleness or a finite-order
hypothesis on $D$.
\end{proposition}
\begin{proof}
For $r\in R$, $R$-linearity gives
\[
 br\otimes_SD(m)=b\otimes_SrD(m)
 =b\otimes_SD(rm).
\]
The formula is therefore $R$-balanced and defines the stated map.
It is $S'$-linear, hence of order at most zero, and sends
$1\otimes_Rm$ to $1\otimes_SD(m)$. These tensors generate the
domain as an $S'$-module, proving uniqueness among $S'$-linear maps.
This last qualification is essential for a positive permitted order.
\end{proof}

\begin{example}[Failure of unique finite-order extension]
\label{example-principal-parts-literal-nonuniqueness}
For $R=\mathbf Q$, $S=S'=\mathbf Q[t]$, $M=N=S$, and
$D=d/dt$, the literal domain $S'\otimes_R M$ admits distinct
extensions of $D$ of order at most one.
\end{example}
\begin{proof}
The original operator has order exactly one: for $a\in S$ its
commutator with multiplication by $a$ is multiplication by $a'$,
whereas $D(1)=0$ and $D(t)=1$ rule out $S$-linearity.
Identify the domain with $\mathbf Q[x,y]$, with $S'$ acting through
$x$ and the natural map $M\to S'\otimes_R M$ sending $g(t)$ to
$g(y)$. Identify the target $S'\otimes_S N$ with $\mathbf Q[x]$,
and write $\mu(H)=H(x,x)$.

For every $\lambda\in\mathbf Q[x]$, define
\[
 E_\lambda(H)
 =\left(\frac{\partial H}{\partial y}\right)(x,x)
  +\lambda(x)\left(\frac{\partial H}{\partial x}\right)(x,x).
\]
These maps are $\mathbf Q$-linear and satisfy
$E_\lambda(g(y))=g'(x)$, so all extend $D$. For $a\in\mathbf Q[x]$,
\[
 E_\lambda(aH)-aE_\lambda(H)=\lambda a'\mu(H).
\]
The right side is $S'$-linear in $H$, since $\mu$ is $S'$-linear.
Every $E_\lambda$ consequently has order at most one. For
$\lambda=0$ the commutators vanish, so $E_0$ has order at most zero;
for $\lambda=1$ the chain rule gives
\[
 E_1(H)=\frac{d}{dx}H(x,x).
\]
Moreover $E_\lambda(x)=\lambda$, which distinguishes every member
of the family. In particular $E_0(x)=0$ and $E_1(x)=1$ give two
different extensions, each of the same or smaller order than $D$.

Here $q=\mu$ is the natural quotient from the $R$-tensor domain
to the $S$-tensor domain. Thus $E_1=D\circ q$, while $E_0$ is the
linear extension in Proposition~\ref{proposition-principal-parts-literal-existence}.
The inclusion $g(t)\mapsto g(y)$ is not $S$-linear for the left
$x$-action, so an $S'$-linear extension of the non-$S$-linear map
$D$ presents no contradiction.
\end{proof}

\begin{lemma}[Formally étale extension with the correct tensor base]
\label{known-formally-etale-module-principal-parts}
Let $R\to S\to S'$ be ring maps with $S\to S'$ formally étale.
For an arbitrary $S$-module $M$, put $M_S'=S'\otimes_S M$.
For every $n\ge0$ the canonical map is an isomorphism
\[
 S'\otimes_S P^n_{S/R}(M)
 \xrightarrow{\ \sim\ }P^n_{S'/R}(M_S').
\]
For every $S$-module $N$ and every $R$-linear differential operator
$D:M\to N$ of order at most $n$, there is a unique finite-order
extension
\[
 D_S':M_S'\longrightarrow S'\otimes_S N,
 \qquad D_S'(1\otimes_Sm)=1\otimes_SD(m).
\]
This extension has order at most $n$. Neither flatness nor finite
presentation of $S'$ over $S$ is required.
\end{lemma}
This is the $S$-tensor formulation of
\cite[Lemma 10.150.8, Tag 0H94]{Stacks}, obtained from the diagonal
isomorphism in \cite[Lemma 10.150.7, Tag 0H93]{Stacks} and the
principal-parts description in \cite[Lemma 10.133.9, Tag 0H90]{Stacks}.
The immediately following \cite[Remark 10.150.9, Tag 0H95]{Stacks}
also explicitly uses $S'\otimes_S M$.
In the displayed proof of Tag 0H94, the step from
$A^n_{S'/R}\otimes_S M$ to $A^n_{S'/R}\otimes_{S'}M'$ requires
this $S$-tensor definition; for the literal definition it instead
produces $A^n_{S'/R}\otimes_R M$. All principal parts here remain
relative to $R$.

\begin{corollary}[A formula retaining the literal domain]
\label{corollary-principal-parts-literal-domain}
Under the formally étale hypotheses, for every $n\ge0$ there is a
canonical isomorphism
\[
 P^n_{S'/R}(S'\otimes_R M)
 \simeq S'\otimes_S P^n_{S/R}(S\otimes_R M).
\]
Equivalently, its left side is $A^n_{S'/R}\otimes_R M$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{known-formally-etale-module-principal-parts} to
the $S$-module $L=S\otimes_R M$, with $S$ acting on its first
factor. Associativity gives
$S'\otimes_S L\simeq S'\otimes_R M$, proving the displayed
formula. The final description follows directly from
\[
 A^n_{S'/R}\otimes_{S',\mathrm{right}}(S'\otimes_R M)
 \simeq A^n_{S'/R}\otimes_R M.
\]
\end{proof}

\section{Coordinate frames and natural bundles}
\label{sec:natural-bundles}

\emph{Methods: augmented principal parts, universal coordinate changes,
Zariski descent, coefficient rings, and contraction of charts.}

The fixed-order question comes from unsigned notes in the Montpellier
Grothendieck archive, cote~23, scans~40--41 (manuscript footer pages
39--40). The working hand is unconfirmed. The notes construct bundles
from coordinate frames and ask for their image; they do not assert
that every natural construction has finite order
\citep{GrothCote23}. We use all smooth schemes of the fixed
relative dimension, all relative étale maps, and every base change.
This scope includes the universal parameter schemes needed by the proof.

Emily Cliff's Theorem~5.2.1, Step~1, in arXiv:1410.8457v3,
pp.~32--34, supplies the weight-spread-plus-one bound over an
algebraically closed field of characteristic zero \citep{Cliff2017}.
The numerical bound is hers. The proof here contracts actual charts
over any base ring and tests equality after nonreduced base changes;
its extension to arbitrary bases does not require division by factorials.
The finite-type formal-locality argument below uses injectivity of
polynomial coefficient-ring inclusions, and does not assume finite
presentation of the fiber. Principal parts and their étale invariance
are used in the scope of EGA~IV$_4$, 16.3.1--16.3.2 and 16.3.7
\citep{EGAIVfour}.

\subsection{Conventions and locality}

Fix a scheme $S$ and an integer $d\geq0$. All schemes and morphisms
below are over $S$ when appropriate. For $n\geq0$, set
\[
 R_{d,n}=\OO_S[t_1,\ldots,t_d]/(t_1,\ldots,t_d)^{n+1},
 \qquad G_n=\Aut_{\mathrm{aug},\OO_S}(R_{d,n}).
\]
The augmentation sends every $t_i$ to zero; multiplication in $G_n$ is
composition of algebra automorphisms. Thus $G_n$ is trivial if $d=0$
or $n=0$. For a smooth morphism $X\to T$ of pure relative dimension $d$,
write $P^n_{X/T}$ for the augmented algebra of the $n$th infinitesimal
neighborhood of the diagonal, over $X$ by the first projection. It is
defined on affine charts by the diagonal ideal and glued under open
restriction. This definition applies to nonseparated $X/T$, as in
EGA IV, 16.3.1--16.3.2 and 16.3.7 \citep{EGAIVfour}.
The coordinate-frame bundle is
\begin{equation}\label{eq-frame-bundle}
 \FF_n(X/T)=\Isom_{\mathrm{aug},\OO_X}
       (R_{d,n}\otimes_{\OO_S}\OO_X,P^n_{X/T}).
\end{equation}
It has the right action $p\cdot g=p\circ g$.

A \emph{natural bundle} $\BB$ assigns an $X$-scheme $\BB_{X/T}$ to
every such $X/T$, with cartesian comparison isomorphisms for all
\'{e}tale $T$-maps in $X$ and all changes of base $T'\to T$.
They satisfy the identity, composition and interchange laws. A morphism
of natural bundles is a family of $X$-morphisms compatible with these
comparisons. Affineness and finiteness conditions will be stated
explicitly. For an \'{e}tale map $f:X\to Y$, our comparison direction is
\[
 c_f:f^*\BB_{Y/T}\xrightarrow{\ \sim\ }\BB_{X/T}.
\]

Call $\BB$ \emph{$n$-local at pointed germs} if the following holds
over every $T/S$. Let $x:T\to X$ and $y:T\to Y$ be sections. For two
\'{e}tale maps $f,g$ from a common open neighborhood of $x$ to $Y$,
with $fx=gx=y$, equality on the $n$th infinitesimal neighborhoods of
the sections implies equality
\[
 x^*c_f=x^*c_g:y^*\BB_{Y/T}\longrightarrow x^*\BB_{X/T}.
\]
This is equality of $T$-morphisms. The requirement includes every base
change, and restriction to a smaller common neighborhood is allowed.

\begin{theorem}[Classification at a fixed order]
\label{theorem-fixed-order-natural-bundles}
For every scheme $S$ and $d,n\geq0$, the assignment
\[
 (\xi,\rho:G_n\times_S\xi\to\xi)
 \longmapsto
 \bigl\{\FF_n(X/T)\times^{G_n}\xi_T\bigr\}_{X/T}
\]
is an equivalence between affine finitely presented $S$-schemes with
algebraic left $G_n$-action and $n$-local natural bundles with affine
finitely presented values. Equivariant maps correspond to natural
transformations. The associated bundle uses
$(pg,v)\sim(p,gv)$, and the inverse recovers
$\xi=0^*\BB_{\Aff^d_S/S}$.
For $n=0$ these bundles are precisely pullbacks of $S$-schemes.
For $d=0$ every natural bundle has order zero.
\end{theorem}

The categorical version identifies the exact descent requirement in
the archive's more general target. A category fibered in categories
$\Phi\to\mathrm{Sch}/S$ has \emph{effective Zariski descent} if objects
with isomorphism-valued descent data glue, and morphisms between them
glue uniquely. Coherent identifications of iterated pullbacks are
understood.

\begin{theorem}[The fibered-category formulation]
\label{theorem-categorical-natural-bundles}
Let $\Phi$ have effective Zariski descent for objects and morphisms.
Replace scheme values by cartesian assignments
$\BB_{X/T}\in\Phi(X)$ and interpret pointed $n$-locality as equality
of comparison morphisms in $\Phi(T)$. Then the same construction is
an equivalence between $G_n$-equivariant objects of $\Phi(S)$ and
$n$-local assignments. An action is an automorphism of the pullback
of an object over $G_n$, satisfying the identity and multiplication
laws. No finiteness or affineness assumption on these objects is needed.
\end{theorem}

For the finite-order question, put $G_\infty=\varprojlim_nG_n$.
A natural bundle is \emph{formally local} if it extends, compatibly
with base change, to the groupoids of pointed formal $d$-disks over
every $T/S$, with all continuous augmented isomorphisms. These disks
are Zariski locally isomorphic to
$\Spf\OO_T[[t_1,\ldots,t_d]]$. Its value on the formal completion of
$X\times_T X$ along the diagonal, considered over $X$, must be
$\BB_{X/T}$, with the specified naturality comparisons. This completion
is encoded by the inverse system of augmented principal-parts algebras. This is
additional data and a hypothesis, not a consequence of the definition
of a natural bundle.

\begin{theorem}[Finite order from algebraic formal locality]
\label{theorem-formal-locality-finite-order}
Let $\BB$ be formally local, with affine values of finite type over
their parameter bases. There is an open cover of $S$ on each member
of which $\BB$ is associated to a finite coordinate-frame bundle.
If $S$ is quasi-compact, one integer $n$ works over all of $S$ and
after every base change. The assertion also holds for finite locally
free module values with linear actions.
\end{theorem}

Finite presentation is therefore more than is needed for Theorem~\ref{theorem-formal-locality-finite-order}.
The examples below show that arbitrary affine values may have
infinite order, and that even finitely presented values on a
non-quasi-compact base need not have a common order.

A natural quasi-coherent module assigns to each $X/T$ a quasi-coherent $\OO_X$-module, with linear comparison isomorphisms in the same directions and with the same compatibilities as above. Write $E=0^*\BB_{\Aff^d_S/S}$. Applying the comparison to the universal dilation $z\mapsto uz$ over $\mathbb G_{m,S}$ gives an algebraic action on $E$. Over each affine of $S$ its Laurent coaction is a grading $E=\bigoplus_i E_i$. Indeed the Laurent coefficient maps are mutually orthogonal projections by coassociativity, and the counit recovers each section as the finite sum of its components.

\begin{theorem}[Cliff's weight bound over a scheme]\label{theorem-natural-module-weight}
Let $S$ be any scheme and $d\ge1$. Suppose a natural quasi-coherent module has $E_i=0$ for $i\notin[a,b]$. Its order on pointed germs is at most $b-a+1$. It is the module associated to a representation of $G_{b-a+1}$ on $E$. Both assertions hold after arbitrary change of base. If $E$ is of finite type, such a bound exists locally on $S$, and one order works globally if $S$ is quasi-compact. If $E$ is finite locally free, one global order also exists whenever $S$ has finitely many connected components, with no quasi-compactness assumption. For each $m\ge1$ there is a natural vector bundle on relative curves of exact order $m$ with weights $1,\ldots,m$.
\end{theorem}

The vanishing assumption concerns the graded module on the base scheme, including its nilpotents. It requires neither flatness nor finite generation. For example one can take arbitrary direct sums of finite-order representations whose dilation weights stay in a common finite interval. The order concerns scheme-valued families of germs and thus also controls their infinitesimal variation.

\subsection{Proof overview}

The central difficulty in recovering the group action is to obtain an
algebraic morphism, with its laws over every base, from a rule on smooth
schemes. Translation by the universal point trivializes the value on
affine space as a whole scheme. A universal truncated coordinate
change is a polynomial map that is \'{e}tale near the zero section.
Applying the natural bundle there gives the action. Pointed locality
identifies different representatives and proves the group law over
$G_n\times_SG_n$.

An \'{e}tale chart need not have an inverse on a Zariski neighborhood.
On overlaps we instead center both coordinate systems at their universal
point and compare two maps on the same pointed neighborhood. Their jets
agree, so locality gives the required equality. Effective descent then
glues the fiber models. The same steps use only pullbacks and descent,
which explains Theorem~\ref{theorem-categorical-natural-bundles} and the necessity of its target hypothesis.

Formal locality supplies an action of $G_\infty$. For an affine fiber
of finite type, the images of finitely many algebra generators involve
only finitely many coordinate coefficients. The coefficient-ring
inclusions are faithfully flat, so every relation and every action
identity already holds at that finite stage. Quasi-compactness is used
only to choose one bound from a finite cover of the base.

For a natural module, shrinking the two charts toward the origin produces a family over the affine line. Equality of their $n$-jets makes their difference divisible by $t^n$ after contraction, where $t$ is the parameter. On the punctured line the difference of their actions has Laurent exponents at most the weight spread. Taking $n$ larger than that spread forces the two actions to agree. This calculation tests nilpotent parameters directly.

\subsection{Coordinate groups and principal parts}

We first identify the group and its torsor, keeping the low-order cases
separate from the invertible-linear-term construction.

\begin{lemma}[The truncated coordinate group and its frames]
\label{lemma-truncated-coordinate-frames}
If $d,n\geq1$, the group scheme $G_n$ is affine and finitely presented;
its underlying scheme is
\[
 \GL_{d,S}\times_S\Aff_S^{q_{d,n}},\qquad
 q_{d,n}=d\left(\binom{d+n}{n}-1-d\right).
\]
For $m\geq n\geq1$, truncation $G_m\to G_n$ is faithfully flat,
and as a morphism of schemes it is a projection with affine-space
factor. The map $G_m\to G_0$ is faithfully flat too; when $d,m>0$
its fiber is $\GL_d$ times an affine space.
For smooth $X/T$ of pure relative dimension $d$, \eqref{eq-frame-bundle}
is a Zariski locally trivial right $G_n$-torsor. It commutes with
arbitrary base change in $T$ and with \'{e}tale maps in $X$.
\end{lemma}

\begin{proof}
An augmented endomorphism of $R_{d,n}$ is specified by $d$ polynomials
of degree at most $n$ with zero constant terms. It is invertible exactly
when its linear coefficient matrix is invertible. Necessity follows
on the augmentation ideal modulo its square. For sufficiency, invert
the linear matrix and then solve successively for the homogeneous
terms of the inverse in degrees $2,\ldots,n$; at each step the already
known lower terms leave a linear equation with that invertible matrix.
No integer is divided out. Substitution and truncation give the group
law, and this recursion gives its inverse morphism. Counting monomials
gives $q_{d,n}$.

Truncation above level one forgets only higher coefficient variables.
Its coordinate-ring map is a polynomial extension, hence faithfully
flat. At level zero the target is $S$ and the source is the displayed
product with $\GL_d$; it is flat and has the identity section, hence
is faithfully flat. If $d=0$ or $n=0$, both the algebra and group have
the stated trivial form.

Smooth morphisms admit Zariski open charts with an \'{e}tale map
$u:U\to\Aff^d_V$, where $V$ is open in $T$
\citep[Tag 054L]{Stacks}. The principal-parts diagonal description,
arbitrary base-change formula and formally \'{e}tale invariance
\citep[Tags 0H90, 0H8Z and 0H93]{Stacks} identify $P^n_{U/V}$ with
the truncated polynomial algebra on the differences
$u_i(\text{second point})-u_i(\text{first point})$.
Here the common coefficient ring in Tag 0H93 is $R$ throughout.
These are augmented isomorphisms, hence local sections of the frame
torsor. Two such frames differ uniquely by source composition with
$G_n$, which proves the torsor assertion.

The cited maps are functorial, so their base-change and \'{e}tale
identifications respect overlaps. In particular, the same argument
glues the affine-chart definitions of $P^n$ under open restriction.
It does not require the diagonal to be closed in all of $X\times_T X$,
nor $X/T$ to be separated. The universal isomorphism sheaf is
represented by the locally trivial affine torsor obtained from these
transition maps. This proves all the claimed compatibilities.
\end{proof}

\begin{lemma}[The normal-neighborhood transition]
\label{lemma-normal-neighborhood-transition}
For a sheaf of rings $C$ with ideal $I$ and $0\leq n\leq m$, the
kernel of $C/I^{m+1}\to C/I^{n+1}$ is
\[
 I^{n+1}/I^{m+1}=\bigl(I/I^{m+1}\bigr)^{n+1}
 \quad\hbox{in }C/I^{m+1}.
\]
This corrects the transition paragraph following EGA IV, 16.1.2,
printed p.~6 \citep{EGAIVfour}.
\end{lemma}

\begin{proof}
The inverse image of zero is $I^{n+1}$, modulo the source's quotient
ideal $I^{m+1}$. Multiplication in the quotient identifies this ideal
with the displayed power of the source augmentation ideal. The printed
expression instead takes the $m$th power of $I/I^{n+1}$ and refers
to the target ring. For $C=k[t]$, $I=(t)$ and $n=m=1$, the transition
is the identity of $k[t]/(t^2)$, so its kernel is zero; the printed
first power is nonzero. The corrected square is zero, as required.
\end{proof}

\subsection{Recovering the action and the bundle}

We now prove the fixed-order equivalence, including its action
convention and its statement about morphisms.

\begin{proof}[Proof of Theorem~\ref{theorem-fixed-order-natural-bundles}]
Given a left $G_n$-scheme $\xi$, trivialize the right torsor $\FF_n$
on coordinate charts. Its transition maps act on $\xi$, and the
torsor cocycle gives descent data on the schemes $U\times_S\xi$.
Affine descent is effective \citep[Tag 0245]{Stacks}; affineness and
finite presentation are local on the target for these Zariski charts.
The gluing produces the associated bundle. The compatibilities in
Lemma~\ref{lemma-truncated-coordinate-frames} make it natural.
On a fiber at a section its comparison depends only on the induced
map on the truncated algebra, so it is $n$-local.

Conversely, let $\BB$ be $n$-local and put
$\xi=0^*\BB_{\Aff^d_S/S}$. Translation gives a canonical isomorphism
\begin{equation}\label{eq-translation-trivialization}
 \BB_{\Aff^d_S/S}\simeq\Aff^d_S\times_S\xi.
\end{equation}
To see that this is an isomorphism over the whole affine space, use
the parameter scheme $T=\Aff^d_S$, with universal point $a$, and the
automorphism $z\mapsto z+a$ of $\Aff^d_T$. Pulling its cartesian
comparison back to the zero section identifies the fiber at $a$
with the fiber at zero. Base-change compatibility identifies these
with the two sides of \eqref{eq-translation-trivialization}; translation
by $-a$ supplies the inverse. The construction is compatible with
all further base changes.

Assume first $d,n\geq1$. Over $G_n$, represent its universal element
$g$ by polynomials $P_g$ of degrees at most $n$, with zero constant
terms. The map $P_g:\Aff^d_{G_n}\to\Aff^d_{G_n}$ is \'{e}tale on
the open set where its Jacobian determinant is invertible; that set
contains the zero section. The restricted comparison $c_{P_g}$ at
zero, and \eqref{eq-translation-trivialization}, give a morphism
\[
 \rho:G_n\times_S\xi\longrightarrow\xi.
\]
If another polynomial or \'{e}tale representative has the same
$n$-jet, $n$-locality makes the two maps equal. This equality holds
over the parameter scheme, not just at its geometric points.

For clarity about multiplication, write $gh=g\circ h$ as algebra
automorphisms. On geometric maps, $P_{gh}$ has the same $n$-jet as
$P_h\circ P_g$. The cartesian composition law reads
$c_{P_h\circ P_g}=c_{P_g}\circ P_g^*c_{P_h}$. Apply $n$-locality
over $G_n\times_SG_n$ on the common open neighborhood of zero
where the compositions are \'{e}tale. Pullback to zero gives
\[
 \rho(gh,-)=\rho(g,-)\circ\rho(h,-).
\]
The identity representative gives the identity map. Thus $\rho$ is
an algebraic left action with precisely the convention in the theorem.

For a relative coordinate chart $u:U\to\Aff^d_T$, the comparison
$c_u$ and \eqref{eq-translation-trivialization} give
\[
 \theta_u:U\times_S\xi\xrightarrow{\ \sim\ }\BB_{U/T}.
\]
We check its transition as a morphism over an overlap $W$ of two
charts $u,v$. Make $W$ the parameter base and center both coordinate
maps at its universal point. They give frames $p_u,p_v$ of
$P^n$ over $W$. Write $p_v=p_u g$ for their unique transition
$g:W\to G_n$. The maps $v$ and $P_g\circ u$, after centering,
have the same $n$-jet at the diagonal section. Both are \'{e}tale
on a common open neighborhood of that section. Locality therefore
gives the transition below. The comparison for each centered chart,
pulled back to the diagonal section, is exactly $\theta_u$ or
$\theta_v$: centering composes the chart with translation by the
negative universal point, and the translation trivialization was
defined by that same comparison. Thus
\begin{equation}\label{eq-overlap-transition}
 \theta_v=\theta_u\circ\rho(g,-)
 \quad\hbox{over }W.
\end{equation}
There is no use of a Zariski inverse to an \'{e}tale chart.
Equation~\eqref{eq-overlap-transition} is exactly the relation
$(p_u g,v_0)\sim(p_u,g v_0)$ for the associated bundle. The local
isomorphisms glue and respect all naturality comparisons, because
the same argument applies after every base change and \'{e}tale map.

For $n=0$, the translation trivialization still exists. Every pair
of centered pointed maps has the same zeroth neighborhood, namely
the parameter scheme itself. Zero-locality makes every centered
overlap transition the identity. Hence the local pullbacks of
$\xi$ glue to $X\times_S\xi$. No polynomial representative of
a zero-jet is needed. For $d=0$, the smooth structure map $X\to T$
is \'{e}tale. Naturality gives
$\BB_{X/T}\simeq X\times_T\BB_{T/T}$, and base change from
$S/S$ identifies the latter with $X\times_S\BB_{S/S}$.

Finally, a natural transformation restricts at zero to a map between
the fibers $\xi$. Naturality for the universal polynomial coordinate
change makes it equivariant. Conversely, an equivariant map gives
compatible maps on all associated bundles. Translations determine
the transformation on affine space from its zero fiber, and coordinate
charts then determine it everywhere. These operations are mutually
inverse on morphisms. They also identify the recovered action of an
associated bundle with its original action, proving the equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-categorical-natural-bundles}]
Choose coordinate charts and use the action on $\xi\in\Phi(S)$
to turn the frame transitions into isomorphisms of its pullbacks.
Their cocycle law is the action law. Effective descent gives an
object of $\Phi(X)$, and descent for morphisms makes the construction
independent, up to a unique compatible isomorphism, of the chart
cover. It is compatible with the required pullbacks.

Conversely, the translation comparison, universal polynomial
representative and centered-overlap comparison in the preceding
proof use only pullbacks, cartesian isomorphisms and equalities of
morphisms. They therefore give a universal automorphism over $G_n$
with its action laws in $\Phi$. Pointed locality gives the same
overlap equality \eqref{eq-overlap-transition}. Effective descent
identifies the given object with the associated object. Restriction
at zero and equivariant gluing are inverse on morphisms by the same
translation and chart comparisons. The zero cases use only these
comparisons as well. No finiteness property of $\xi$ enters the argument.
\end{proof}

\subsection{Why formal locality can force finite order}

The remaining assertion is a coefficient calculation for a particular
inverse system of affine groups.

\begin{lemma}[Finite coefficient stage]
\label{lemma-finite-coordinate-action-stage}
Let $S$ be any scheme, and let $\xi$ be an affine $S$-scheme of finite
type with an algebraic $G_\infty$-action. Zariski locally on $S$ the
action factors through some $G_n$. If $S$ is quasi-compact, one $n$
works globally. The same holds for linear actions on finite locally
free modules.
\end{lemma}

\begin{proof}
The case $d=0$ is immediate. Suppose $d>0$ and work over
$V=\Spec A\subset S$, with $\xi_V=\Spec B$ and
$G_{n,V}=\Spec H_n$. For $n\geq1$, Lemma~\ref{lemma-truncated-coordinate-frames}
identifies the transitions with polynomial extensions in the higher
coefficients. In particular,
\[
 H_\infty=\varinjlim_nH_n,
 \qquad H_n\longrightarrow H_\infty
\]
is faithfully flat, as is the corresponding inclusion with two
copies of the coefficient rings. The left action is a left coaction
\[
 \delta:B\longrightarrow H_\infty\otimes_AB.
\]
Choose finitely many $A$-algebra generators of $B$. Their images lie
in $H_n\otimes_AB$ for some $n\geq1$. Because
$H_n\otimes_AB\to H_\infty\otimes_AB$ is injective, every
relation between those generators already vanishes at level $n$.
Thus the chosen images define an $A$-algebra map
$\delta_n:B\to H_n\otimes_AB$. This argument applies to all
relations individually; finite presentation of $B$ is unnecessary.

The counit identity follows by applying the counit at the finite
stage. The two sides of coassociativity become equal in
$H_\infty\otimes_AH_\infty\otimes_AB$; injectivity of
\[
 H_n\otimes_AH_n\otimes_AB
 \longrightarrow H_\infty\otimes_AH_\infty\otimes_AB
\]
makes them equal already at level $n$. Since each $H_n$ is a Hopf
subalgebra of $H_\infty$, these are exactly the action identities
for $G_n$.

For quasi-compact $S$, choose finitely many affine opens and take
the maximum of their bounds. On any intersection the resulting
$G_n$-actions become the given action after pullback along the
faithfully flat affine morphism $G_\infty\to G_n$. Equality of
morphisms is detected by this cover, so the local actions agree
and glue. This argument does not require the intersections to be
quasi-compact. For a finite locally free module, trivialize it on
the affine cover and apply the same argument to the finitely many
entries of its coaction matrix; the linear action identities descend
by the same injections.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-formal-locality-finite-order}]
Let $\xi$ be the value of the formal-disk functor on the standard
disk over $S$. Base-change compatibility identifies its value on
the standard disk over $T$ with $\xi_T$. Apply the functor to the
universal formal coordinate change over $G_\infty$. It gives an
algebraic action on $\xi$; compatibility with composition gives
the action laws over $G_\infty\times_SG_\infty$.

Trivialize any formal disk on a Zariski cover of its parameter base.
On overlaps its coordinate changes are elements of $G_\infty$,
so functoriality identifies its value with the object obtained by
twisting $\xi$ with the formal-coordinate torsor. Affine descent
is effective. In particular this applies to the completed diagonal
disk of $X/T$, whose value is $\BB_{X/T}$ by formal locality.

Lemma~\ref{lemma-finite-coordinate-action-stage} factors the action
through $G_n$ locally on $S$, or globally for quasi-compact $S$.
Transition functions for the formal-coordinate torsor then act
only through their truncations. The same descent data therefore
give $\FF_n(X/T)\times^{G_n}\xi_T$. This proves the assertion,
including compatibility with every later base change. The module
case uses the last clause of the lemma and descent for modules
\citep[Tag 023E]{Stacks}.
\end{proof}

\subsection{Contracting two charts}

We prove Theorem~\ref{theorem-natural-module-weight} by retaining the parameter of the contraction even over its infinitesimal thickenings. The proof is Zariski local on a parameter scheme $T$; take it affine. Let two étale maps from a neighborhood of a section $x:T\to U$ to a smooth $Y/T$ have the same $n$-jet and common value $y$. Composing them with one étale chart of $Y/T$ centered at $y$ reduces equality of the comparisons to the case $Y=\Aff^d_T$ and $y=0$, by invertibility and composition of comparisons. Write the resulting two charts as $f,g$.

Choose a further centered étale chart $p:U\to\Aff^d_T$ near $x$; one may use $f$. After shrinking around the section, its ideal $I$ is generated by the coordinates of $p$. Indeed $p^{-1}(0)\to T$ is étale and its section is open; on affine neighborhoods the section is closed, so the other part of this fiber can be removed. Everything in the argument can be done locally on $T$. Denote by $D$ the pullback of this chart by
\[
   \Aff^d_{T[t]}\longrightarrow\Aff^d_T,\qquad (t,z)\longmapsto tz ,
\]
where $T[t]=T\times\Aff^1$. Write $p':D\to\Aff^d_{T[t]}$ for its étale projection and $h:D\to U$ for the other map. There is a section $x'$ over $T[t]$ given by $x$ and $z=0$. In these coordinates $h^*I\subseteq(t)$ and multiplication by $t$ is injective on $\OO_D$ by flatness over the polynomial chart. Consequently the coordinate functions $f\circ h$ and $g\circ h$ are divisible by $t$, defining two maps
\[
    f'=(f\circ h)/t,\qquad g'=(g\circ h)/t
         :D\longrightarrow\Aff^d_{T[t]} .
\]
They are étale near $x'$: away from $t=0$ they are the original charts in scaled coordinates, and at $t=0$ their relative linear parts are $df\,(dp)^{-1}$ and $dg\,(dp)^{-1}$. For the latter assertion, write the coordinates of $f$ and $g$ as linear combinations of the coordinates of $p$ and restrict the coefficients to $x$. The Jacobian criterion for a map between smooth schemes of equal relative dimension applies at each point of the section. Restrict to the common étale locus. Equality of $n$-jets means $f-g\in I^{n+1}$ coordinate by coordinate on a neighborhood of $x$; hence $f'-g'\in(t^n)$ there.

For any of these charts let $C_f$ be the origin-fiber map of $c_f$, from $E_T$ to $x^*\BB_{U/T}$. Put $A_f=C_p^{-1}C_f$, an endomorphism of $E_T$. Use $p',f',g'$ in the same definition to obtain $A_{f'}(t),A_{g'}(t)$ over $T[t]$. Modulo $t^n$ the two maps of schemes $f',g'$ coincide. Compatibility of comparisons with base change implies that the two endomorphisms agree over $T[t]/(t^n)$. On inverting $t$, $p'=\delta_{1/t}\circ p\circ h$ and $f'=\delta_{1/t}\circ f\circ h$, where $h$ identifies the generic family with the pullback of $U$. The composition law gives
\[
   A_{f'}(t)=C_{\delta_{1/t}}^{-1} A_f C_{\delta_{1/t}} ,
\]
and the identical formula for $g$. Thus the component of their difference from weight $i$ to weight $j$, applied to any section $v\in E_i(T)$, is $t^{j-i}$ times the corresponding component of $(A_f-A_g)v$. On the other hand it belongs to $t^n E_j(T)[t]$. In the Laurent polynomial module each coefficient is unique even if $E_j(T)$ has torsion or infinite rank. Since $j-i\le b-a<n$ for $n=b-a+1$, the component vanishes. All weight components vanish, hence $C_f=C_g$. This proves pointed locality. Apply Theorem~\ref{theorem-categorical-natural-bundles} to the category of quasi-coherent modules, using Zariski descent, to obtain the representation assertion. A finite generating set on an affine open has only finitely many homogeneous components, which also generate. The weights are thus bounded on each such open and on any finite union of them.

For the additional global assertion, each $E_i$ is a direct summand of the finite locally free module $E$, hence finite locally free, and its rank is locally constant. On a connected component its nonzero rank is detected at any one point. Only finitely many weights occur at that point, so exactly those weights occur on the entire component. Finitely many connected components therefore give a finite global set of weights. Its minimum and maximum yield the required order; the zero module has order zero.

For sharpness on relative curves take the augmentation ideal of the algebra of principal parts of order $m$. In a coordinate its basis is $z,\ldots,z^m$ and dilation acts on $z^i$ with weight $i$. For $m\ge2$ the pointed map $z\mapsto z+z^m$ is étale at zero and has the same $(m-1)$-jet as the identity, but takes $z$ to $z+z^m$ on this module. For $m=1$ the universal dilation already distinguishes two identical zero-jets. The construction works over any nonempty base. This finishes the proof.
 
\begin{corollary}[Affine values with an upper weight bound]\label{corollary-natural-affine-weights}
Let $\BB$ have affine values and give its quasi-coherent coordinate algebras the linear comparison obtained by taking the inverse of the comorphism of each cartesian isomorphism. Suppose that over the base, the origin coordinate algebra has no dilation weights above $b$, where $a\le b$, and is generated as an algebra by homogeneous sections of weights at least $a$, locally on $S$. Then the scheme-valued assignment has order at most $b-a+1$ (for a zero algebra take order zero).
\end{corollary}

\begin{proof}
Apply the scaled-chart comparison in the proof of Theorem~\ref{theorem-natural-module-weight} to one homogeneous algebra generator of weight $i\ge a$. Every component of the image has weight $j\le b$, hence $j-i\le b-a$. Its difference is also divisible by $t^{b-a+1}$, so it vanishes. The comparison maps are algebra maps and agree on a generating family; hence they agree on the whole algebra. Taking relative spectra gives the assertion. Lower weights of arbitrary products need not have any uniform bound.
\end{proof}

\subsection{The hypotheses in small examples}

Four examples distinguish the marked point, descent, finite type and
the existence of a single bound on the base.

\begin{example}[Unaugmented dual-number automorphisms]
\label{example-unaugmented-jet-actions}
Over $k=\mathbf F_2$, let $H$ be the unaugmented automorphism group
of $k[t]/(t^2)$. In geometric composition notation,
\[
 H(A)=\{v\mapsto av+b:a\in A^\times,\ b^2=0\}
\]
for every $k$-algebra $A$. Its marked-point subgroup is
$G=\mathbf G_m$. The two $H$-actions on $\Aff^1_k$ given by
$v\mapsto av+b$ and $v\mapsto av$ have equal restrictions to
$G$, but are not equivariantly isomorphic. Thus replacing augmented
frames and actions by unaugmented ones does not give the equivalence
of Theorem~\ref{theorem-fixed-order-natural-bundles}.
\end{example}

\begin{proof}
An $A$-algebra endomorphism sends $t$ to $b+at$. The image $b+at$
has square zero exactly when $b^2=0$, and the endomorphism is invertible
exactly when $a$ is a unit.
Both displayed actions satisfy the affine-group composition law.
The subgroup $a=1$ is $\alpha_2$, the kernel of Frobenius on the
additive group. It acts trivially in the second action and
nontrivially in the first. For example, over
$A=k[\epsilon]/(\epsilon^2)$, translation by $\epsilon$ takes zero
to $\epsilon$. An equivariant isomorphism would conjugate a
nontrivial action into a trivial one, which is impossible.

To compare with algebra frames, give $H$ the algebra-composition
law and use the left actions
\[
 v\longmapsto a^{-1}(v-b),\qquad v\longmapsto a^{-1}v.
\]
Their restrictions to the augmented algebra group are again equal,
and their $\alpha_2$ actions still differ. In these conventions the
unaugmented frame torsor is obtained from the augmented one by
extension of structure group $G\to H$. Locally both are the
corresponding groups, so the associated object for an $H$-action
is the associated object for its restricted $G$-action. The two
nonisomorphic actions therefore give isomorphic natural bundles.
This detects nilpotent translations that geometric points alone
would miss.
\end{proof}

\begin{example}[A fibered target without effective descent]
\label{example-ineffective-natural-bundle-descent}
Over $S=\Spec\mathbf Q$, let $\Phi(T)$ be the full category of
$T$-schemes isomorphic to $\Aff^1_T$, with the usual pullbacks.
This is a fibered category, but the coordinate-frame construction
need not take values in it.
\end{example}

\begin{proof}
Take $d=n=1$. A frame sends $t$ to a basis of the cotangent line;
the left weight-one action of $G_1=\mathbf G_m$ therefore associates
to it the total space of $\Omega^1_{X/S}$. On $X=\PP^1_{\mathbf Q}$
this line is $\OO_X(-2)$, by the Euler sequence
\citep[Tag 0FMH]{Stacks}. Its total space is not $X$-isomorphic
to $\Aff^1_X$. Indeed, an isomorphism would send its zero section
to a section of the trivial affine line. Every such section has
trivial normal bundle, by translating it to zero. The normal bundle
of the zero section of the total space of a line bundle is that
line bundle, whereas $\OO_X(-2)$ is not trivial. The latter also
follows from $H^0(X,\OO_X(-2))=0$ and
$H^0(X,\OO_X)=\mathbf Q$ \citep[Tag 01XT]{Stacks}.
Thus the local objects glue as schemes but leave the chosen target.
\end{proof}

\begin{example}[An affine natural bundle of infinite order]
\label{example-infinite-formal-frame-bundle}
For relative dimension one over $\mathbf Q$, the full formal-frame
bundle $\FF_\infty(X/T)=\varprojlim_n\FF_n(X/T)$ is affine and
formally local, but has no finite order. Its fiber is not of finite type.
\end{example}

\begin{proof}
On an \'{e}tale coordinate chart, compatible frames at all orders
are represented by
\[
 \Spec\OO_U[a_1,a_1^{-1},a_2,a_3,\ldots].
\]
The coordinate changes glue these affine schemes, and the finite
principal-parts compatibilities give arbitrary base change and
\'{e}tale naturality. A pointed formal disk has the same frame
construction, so it defines the required formal extension. The
polynomial algebra with all these independent coefficients is not
finitely generated over the ground field.

For each $n\geq1$, the map $t\mapsto t+t^{n+1}$ is \'{e}tale
on an open neighborhood of zero and has the identity $n$-jet.
It changes the $(n+1)$st coefficient of the standard formal frame,
so it acts nontrivially on the fiber of $\FF_\infty$. Consequently
the natural bundle is not $n$-local. For $n=0$, the map $t\mapsto2t$
already changes the first coefficient while fixing the zeroth jet.
This proves failure at every finite order without a rational-point
enumeration or a claim about arbitrary unmarked formal automorphisms.
\end{proof}

\begin{example}[No common order on a non-quasi-compact base]
\label{example-unbounded-jet-orders}
Fix relative dimension one and let $S=\coprod_{m\geq1}\Spec\mathbf Q$. On component $m$, assign
the order-$m$ frame bundle. These assignments form a formally local
natural bundle with affine finitely presented values, but no single
order works on all of $S$.
\end{example}

\begin{proof}
Every $T/S$ and every $X/T$ split into their open-and-closed component
pieces. Assign $\FF_m$ on the piece above component $m$ and take
their disjoint union. This is an affine morphism locally of finite
presentation, since both properties hold on the open cover by those
pieces. An affine morphism is quasi-compact and quasi-separated,
so it is finitely presented. Truncating the formal-coordinate
torsor to order $m$ gives the compatible formal-disk extension.

Given $n\geq1$, choose a component $m>n$. The same map
$t\mapsto t+t^{n+1}$ has identity $n$-jet but acts nontrivially
on its order-$m$ frames. For $n=0$, use $t\mapsto2t$ on any
component. Thus no common bound exists, despite finite presentation
of every assigned morphism.
\end{proof}

\begin{theorem}[Formal and ordinary additive actions on tensor modules]\label{c5agbasic29:608}
Let \(K\) be a commutative \(\mathbb Q\)-algebra. An operator \(u\) on a \(K\)-module is locally nilpotent if every vector is killed by some power of \(u\). Its exponential is \(\exp(u)m=\sum_{j\ge0}u^j(m)/j!\), a finite sum for each \(m\). For a commutative \(K\)-algebra \(R\), put \(M_R=M\otimes_KR\) and \(u_R=u\otimes1\). The ordinary additive group has \(\mathbb G_a(R)=(R,+)\), and the formal additive group has \(\widehat{\mathbb G}_a(R)=(\operatorname{Nil}(R),+)\), the nilpotent elements with addition. Here \(\operatorname{Aut}(\mathcal M)(R)=\operatorname{Aut}_R(M_R)\), and the displayed homomorphisms are natural families of group actions by \(R\)-linear automorphisms. A globally nilpotent endomorphism has one power zero on the whole module.

For any \(K\)-module \(M\), let \(\mathcal M(R)=M\otimes_K R\) and
\(\widehat{\mathbb G}_a(R)=\operatorname{Nil}(R)\). Natural \(R\)-linear additive-group actions on \(\mathcal M\) satisfy
\begin{align*}
\operatorname{End}_K(M)&\simeq
\operatorname{Hom}_{\mathrm{grp}}(\widehat{\mathbb G}_a,\operatorname{Aut}(\mathcal M)),\\
\operatorname{LNil}(\operatorname{End}_K(M))&\simeq
\operatorname{Hom}_{\mathrm{grp}}(\mathbb G_a,\operatorname{Aut}(\mathcal M)),
\end{align*}
by \(u\mapsto[\lambda\mapsto\exp(\lambda u_R)]\).
Here \(\operatorname{LNil}\) means locally nilpotent endomorphisms. Restricting the second map to globally nilpotent endomorphisms is bijective exactly when every locally nilpotent endomorphism of \(M\) is globally nilpotent. Finite generation of \(M\) is sufficient, but is not necessary. For \(d\ge1\), actions of the product of \(d\) formal additive groups correspond to \(d\) commuting endomorphisms of \(M\). Actions of \(\mathbb G_a^d\) correspond to \(d\) commuting locally nilpotent endomorphisms.

Over an arbitrary commutative base ring \(K\), replace the rational exponential description by divided-power operators \(D_j\in\operatorname{End}_K(M)\) with \(D_0=1\) and \(D_iD_j=\binom{i+j}{i}D_{i+j}\). These classify formal additive actions on the tensor functor by \(\rho_R(\lambda)=\sum_{j\ge0}\lambda^j(D_j)_R\) for nilpotent \(\lambda\). They classify ordinary additive actions when, for each \(m\in M\), \(D_jm=0\) for all sufficiently large \(j\). For finite products the families attached to different coordinates commute term by term.
\end{theorem}
\begin{proof}
We first work over an arbitrary commutative
ring \(K\), so that the divided-power conclusion will be proved
at the same time. For a formal action evaluate at the universal
nilpotent \(t\) in \(K[t]/(t^{r+1})\). This ring is free over
\(K\), with basis \(1,t,\ldots,t^r\), and therefore there are
unique \(K\)-linear maps \(D_j:M\to M\), for \(0\leq j\leq r\),
such that
\[
 \rho(t)(m\otimes1)=\sum_{j=0}^r D_j(m)\otimes t^j.
\]
The quotient maps between truncated polynomial rings show that
the coefficients do not depend on \(r\). The identity element
of the action gives \(D_0=1\). Evaluate the group law
\(\rho(s+t)=\rho(s)\rho(t)\) in
\(K[s,t]/(s,t)^{r+1}\). Comparing the coefficient of
\(s^it^j\), for \(i+j\leq r\), gives
\[
                  D_iD_j=\binom{i+j}{i}D_{i+j}.             \tag{1}
\]
Every nilpotent \(\lambda\in R\) is the image of \(t\) under
a map from a suitable truncated polynomial ring to \(R\).
Naturality and \(R\)-linearity therefore recover the whole
action from the \(D_j\), by the stated formula.

Conversely, operators satisfying (1) define that formula. For
nilpotent scalars \(\lambda,\mu\), their generated ideal is
nilpotent: if \(\lambda^a=0\) and \(\mu^b=0\), every product
of \(a+b-1\) generators vanishes. Hence all coefficient
computations in the group law are finite; the binomial theorem
and (1) prove the group law, and the value at \(-\lambda\)
is the inverse. This also proves naturality after scalar extension.

For an ordinary action, use the universal scalar \(t\in K[t]\).
The equality \(M\otimes_K K[t]=\bigoplus_{j\geq0}Mt^j\)
gives the same coefficients, with the additional condition that
\(D_j(m)=0\) for all sufficiently large \(j\), separately for
each \(m\). Comparing in \(K[s,t]\) proves (1). Conversely,
this vectorwise finiteness makes the formula well-defined after
any scalar extension: each tensor is a finite sum of pure
tensors. The group-law calculation is finite on each vector,
since the right side of (1) vanishes there when \(i+j\) is
sufficiently large. Thus the divided-power classifications hold.

When \(K\) is a \(\mathbb Q\)-algebra, (1) with \(i=1\)
gives inductively \(D_j=u^j/j!\), where \(u=D_1\). For the
formal action there is no condition on \(u\); for the ordinary
action vectorwise finiteness is exactly local nilpotence.
Uniqueness is already given by the coefficient of \(t\).
The finite-dimensional field version, and its finite
exponential/logarithm formulas, are compared with
\cite[Remark 4.1 and Sections 14.28--14.29]{C5B29MilneAG2022};
the proof just given establishes the full module and base-ring
scope instead of inferring it from the finite-dimensional case.

Restricting the ordinary classification to globally nilpotent
operators is surjective precisely when every locally nilpotent
operator is globally nilpotent, and remains injective. If
\(M\) is generated by \(m_1,\ldots,m_r\), choose a power
killing each generator and take the maximum; it kills \(M\).
Finite generation is not necessary. For example, take
\[
 K=\mathbb Q[x],\qquad
 M=\bigoplus_{n\geq0}K/(x-n).
\]
An endomorphism preserves each summand: a vector annihilated
by \(x-n\) has zero component in every summand indexed by
\(j\ne n\), since \(j-n\) is invertible there. Endomorphisms
are consequently diagonal scalars, and a locally nilpotent one
has every scalar zero. Yet \(M\) is not finitely generated.
In contrast, on \(M=\mathbb Q[x]\) over \(K=\mathbb Q\),
\(u=d/dx\) is locally nilpotent but has no power zero on all
polynomials, and its action is translation \(f(x)\mapsto
f(x+\lambda)\).

For a finite product of groups, restrict an action to each
coordinate. The coordinate actions commute. Comparing the
two universal parameters shows that all their divided-power
operators commute term by term; in characteristic zero this
is equivalent to commutation of their \(D_1\). Conversely,
multiply commuting coordinate actions. In the ordinary case,
if \(u_i^{N_i}m=0\) for each \(i\), commutation makes every
multi-index term with some exponent at least \(N_i\) vanish
on \(m\). Thus the finite product is well-defined even when
the individual bounds depend on \(m\).

Compare cote~68, images~39--40, footer pages~38--39
\cite{GrothCote68}, whose formal coefficient argument and
intertwining calculation are used here.
For arbitrary modules the ordinary polynomial coefficients
are finite on each vector; a common finite list of nonzero
endomorphism coefficients requires an additional bound.
The translation example gives an explicit distinction. The
question about arbitrary module functors on scan 44, footer
43, is a separate question, not an assertion of bijectivity.
Finally, in characteristic \(p\) a first derivative alone
cannot replace divided powers: on \(\mathbb F_p^2\), choose
\(N\ne0\) with \(N^2=0\). Then
\(\rho(t)=1+t^pN\) is an ordinary additive action with
\(D_1=0\) but \(D_p=N\); its formal restriction is also
nontrivial on a sufficiently long truncated polynomial ring.
\end{proof}

\begin{correction}[{Vectorwise finiteness of the ordinary additive action; cote~68, scan~39}]
\label{corr:ordinary-additive-action-vectorwise}
\findingfield{Source and version}{Alexander Grothendieck, Montpellier archive, cote 68, PDF images 39, 40 and 44: image 39, footer 38; compare image 40, footer 39, and image 44, footer 43.}

\findingfield{What the source states}{The ordinary coefficient calculation treats the endomorphism coefficients of an arbitrary module as a globally finite polynomial family.}

\findingfield{Kind}{uniform coefficient step too strong for arbitrary modules}

\findingfield{Evidence}{For \(M=\mathbb Q[x]\), translation has \(D_j=(1/j!)\,d^j/dx^j\), with \(D_j(x^j)=1\) for every \(j\). The coefficients are finite on each vector but have no uniform finite bound.

On cote 68, scan 39, footer page 38,
\cite{GrothCote68} considers an arbitrary \(K\)-module \(M\).
The ordinary coefficient argument requires the endomorphism
coefficients of the universal action to be zero except for
a single finite list of indices. For an arbitrary module,
this is too strong. The actual universal value lies in
\[
\operatorname{Hom}_K(M,M\otimes_K K[t])
 =\operatorname{Hom}_K\!\left(M,\bigoplus_{j\geq0}Mt^j\right).
\]
Its coefficients are therefore finite on each vector,
with a bound which can depend on that vector. One cannot
replace this group by
\(\bigoplus_{j\geq0}\operatorname{End}_K(M)t^j\)
without an additional hypothesis.

For a concrete verification take \(K=\mathbb Q\),
\(M=\mathbb Q[x]\), and, for every commutative
\(\mathbb Q\)-algebra \(R\), define
\[
 \rho_R(a)f(x)=f(x+a),\qquad a\in R,\quad f(x)\in R[x].
\]
This is natural in \(R\), is \(R\)-linear, satisfies
\(\rho_R(a+b)=\rho_R(a)\rho_R(b)\), and has inverse
\(\rho_R(-a)\). Its universal coefficients are
\[
 D_j=\frac{1}{j!}\left(\frac{d}{dx}\right)^j.
\]
Every polynomial is killed by all sufficiently large
\(D_j\), but \(D_j(x^j)=1\) for every \(j\). There is no
uniform finite list of nonzero coefficient operators.
The derivative \(d/dx\) is locally nilpotent and is
not globally nilpotent. Thus, if the nilpotent-operator
domain in the ordinary exponential assertion is read in
the usual global sense, it does not exhaust the actions
on arbitrary tensor modules.

The exact repair is vectorwise finiteness, equivalently
local nilpotence over a \(\mathbb Q\)-algebra.
For completeness, write an ordinary action as
\(\rho(t)m=\sum_jD_j(m)t^j\). Comparing the coefficient of
\(s^it^j\) in \(\rho(s+t)=\rho(s)\rho(t)\) gives
\[
 D_iD_j=\binom{i+j}{i}D_{i+j},\qquad D_0=1.
\]
With \(u=D_1\), induction yields \(D_j=u^j/j!\).
Vectorwise finiteness is exactly the assertion that
each vector is killed by a power of \(u\). Conversely,
this condition makes
\(\exp(a u_R)\) finite on each vector after every
scalar extension, and the same coefficient identity
proves the group law. If \(M\) is finitely generated,
a maximum of the bounds on finitely many generators
gives a uniform bound, so the global nilpotence
formulation is valid in that case.

The formal additive classification is unaffected:
a nilpotent scalar truncates the exponential for an
arbitrary endomorphism. The intertwining calculation
on image 40, footer page 39, is likewise retained.
The general module-functor paragraph on image 44,
footer page 43, is a question, not a source theorem
asserting unrestricted bijectivity. The present finding
is confined to the uniform coefficient assertion and
the associated ordinary-action scope.}

\findingfield{Repair}{Use vectorwise finiteness, equivalently local nilpotence of the infinitesimal operator. A uniform bound follows for a finitely generated module. The full formal-series and intertwining arguments are given in the proof of Theorem~\ref{c5agbasic29:608}. The corrected arbitrary-module ordinary/formal criteria and the finite-generation specialization remain valid. The later handwritten question is retained as a question, not classified as a false theorem.}

\end{correction}
\sourcecredit{Grothendieck's manuscript formulation and its corrected scope, \cite[cote~68, scans~39--40]{GrothCote68}; the retained source discussion identifies the precise comparison and proof.}

\begin{theorem}[Exact exponential images and fibers for module functors]\label{c5agbasic29:609}
Work over a commutative \(\mathbb Q\)-algebra \(K\). An \(\mathcal O\)-module functor \(\mathcal M\) assigns an \(R\)-module \(\mathcal M(R)\) to each commutative \(K\)-algebra \(R\), with functorial semilinear transition maps; \(\mathcal O(R)=R\). Let \(E\) be the ring of natural endomorphisms \(u=(u_R)\) with every \(u_R\) \(R\)-linear. Let \(H\) be the additive group of natural families of \(R\)-bilinear maps \(\operatorname{Nil}(R)\times\mathcal M(R)\to\mathcal M(R)\), and define
\[
\delta:E\to H,\qquad\delta(u)_R(\lambda,m)=\lambda u_R(m).
\]
The cokernel is \(H/\delta(E)\). Formal actions are natural homomorphisms from \((\operatorname{Nil}(R),+)\) to the \(R\)-linear automorphisms of \(\mathcal M(R)\); ordinary actions use every \(\lambda\in R\). For \(u\in E\), the formal exponential is \(\bar e_{u,R}(\lambda)=\sum_{j\ge0}\lambda^ju_R^j/j!\), finite because \(\lambda\) is nilpotent. The ordinary exponential \(e_u\) uses the same formula for all scalars when one power \(u^r\) is zero in \(E\). A unipotent operator has nilpotent difference from the identity, and its finite logarithm is \(\sum_{j\ge1}(-1)^{j+1}(U-1)^j/j\).

For an arbitrary \(\mathcal O\)-module functor:
\begin{enumerate}
\item The map \(u\mapsto\bar e_u\) from \(E\) to formal additive-group actions has fibers exactly the additive cosets of \(\ker\delta\). A formal action \(\rho\) belongs to its image if and only if all three following tests hold: each \(\rho_R(\lambda)\) is unipotent for nilpotent \(\lambda\); its finite logarithm is \(R\)-linear in the parameter \(\lambda\in\operatorname{Nil}(R)\); and the resulting morphism \(\ell_\rho\in H\) has zero class in \(\operatorname{coker}\delta\). In particular the formal exponential map is bijective if and only if \(\ker\delta=0\) and these three tests hold for every formal action.
\item The map from globally nilpotent elements of \(E\) to ordinary additive-group actions is always injective. Its image consists exactly of those actions for which there is one integer \(r\) with \((\rho_R(\lambda)-1)^r=0\) for all \(R,\lambda\), and whose logarithms satisfy
\[
\log\rho_R(a\lambda)=a\log\rho_R(\lambda)
\quad(a,\lambda\in R).
\]
It is bijective exactly when every ordinary action passes these two tests.
\end{enumerate}
These criteria distinguish failure of uniqueness, failure of unipotence, failure of scalar linearity, and failure to divide the formal parameter. They apply without representability, exactness, or finiteness assumptions on \(\mathcal M\).
\end{theorem}
\begin{proof}
The finite polynomial identities for
exponential and logarithm will be used in their exact scope.
In \(\mathbb Q[T]/(T^r)\), the identities
\(\log(\exp T)=T\) and \(\exp(\log(1+T))=1+T\) follow
by formal differentiation and comparison of constant terms.
Evaluation at a nilpotent endomorphism gives the same identities
in any endomorphism ring, since its singly generated subalgebra
is commutative. If \(A\) and \(B\) commute and satisfy
\(A^a=B^b=0\), the ideal \((A,B)\) in their commutative
generated algebra has power \(a+b-1\) zero. The same finite
identities in two variables therefore give
\[
 \exp(A+B)=\exp(A)\exp(B),\qquad
 \log((1+A)(1+B))=\log(1+A)+\log(1+B).                 \tag{1}
\]
This elementary argument supplies the arbitrary-module scope
of the finite formulas compared in
\cite[Section 14.28]{C5B29MilneAG2022}.

For a formal exponential the logarithm is
\(\lambda u_R\), which proves all three necessary tests.
Conversely, suppose the first two tests hold. Values of an
additive-group action commute, so (1) proves that their finite
logarithms are additive in the parameter. These logarithms
are natural: a semilinear transition intertwines the action
operators and hence their powers; one may choose a truncation
exponent at least as large as the nilpotence exponents at both
ends. Together with the assumed scalar linearity, this gives
the specified element \(\ell_\rho\in H\). Its zero class
in \(H/\delta(E)\) means that there is \(u\in E\) such
that \(\log\rho_R(\lambda)=\lambda u_R\) for every
\(R\) and nilpotent \(\lambda\). Applying the finite
exponential yields \(\rho=\bar e_u\).

For \(u,v\in E\), equality of their formal exponentials is
equivalent, after applying the individual finite logarithms,
to \(\lambda(u_R-v_R)=0\) for every \(R,\lambda\).
This is exactly \(u-v\in\ker\delta\). No commutation of
\(u\) and \(v\) is needed. It proves the asserted fibers
and the precise bijectivity criterion.

If \(u^r=0\) in \(E\), then
\(\exp(\lambda u_R)-1\) is a multiple of \(u_R\), so
its \(r\)-th power vanishes uniformly. Its logarithm is
\(\lambda u_R\), giving the two necessary ordinary tests.
Conversely, suppose an ordinary action satisfies them. Put
\[
                       u_R=\log\rho_R(1).
\]
The uniform exponent makes this a fixed finite polynomial in
the natural operators \(\rho_R(1)-1\); hence \(u\) is
natural and \(R\)-linear. Each \(u_R\) is a multiple of
\(\rho_R(1)-1\), so \(u^r=0\) in \(E\).
Scalar linearity, applied to the parameter \(1\), gives
\(\log\rho_R(\lambda)=\lambda u_R\), and exponentiation
recovers the action. Its value at \(1\), followed by logarithm,
recovers \(u\) uniquely, proving injectivity and the stated
image and bijectivity assertions.

The manuscript source, cote 68, scan 44, footer 43, asks
when the two exponential maps for module functors are bijective
\cite{GrothCote68}. The preceding proof answers that question
by exact image and fiber criteria; it assumes no base-change
isomorphism for \(\mathcal M\) and no finite-generation
condition.
\end{proof}

\begin{proposition}[Two failures of unrestricted functorial exponential bijectivity]\label{c5agbasic29:610}
Work over a commutative \(\mathbb Q\)-algebra \(K\). An \(\mathcal O\)-module functor \(\mathcal M\) assigns an \(R\)-module \(\mathcal M(R)\) to each commutative \(K\)-algebra \(R\), with functorial semilinear transition maps; \(\mathcal O(R)=R\). Let \(E\) be the ring of natural endomorphisms \(u=(u_R)\) with every \(u_R\) \(R\)-linear. Let \(H\) be the additive group of natural families of \(R\)-bilinear maps \(\operatorname{Nil}(R)\times\mathcal M(R)\to\mathcal M(R)\), and define
\[
\delta:E\to H,\qquad\delta(u)_R(\lambda,m)=\lambda u_R(m).
\]
The cokernel is \(H/\delta(E)\). Formal actions are natural homomorphisms from \((\operatorname{Nil}(R),+)\) to the \(R\)-linear automorphisms of \(\mathcal M(R)\); ordinary actions use every \(\lambda\in R\). For \(u\in E\), the formal exponential is \(\bar e_{u,R}(\lambda)=\sum_{j\ge0}\lambda^ju_R^j/j!\), finite because \(\lambda\) is nilpotent. The ordinary exponential \(e_u\) uses the same formula for all scalars when one power \(u^r\) is zero in \(E\). A unipotent operator has nilpotent difference from the identity, and its finite logarithm is \(\sum_{j\ge1}(-1)^{j+1}(U-1)^j/j\). Here \(R_{\mathrm{red}}=R/\operatorname{Nil}(R)\) and \(\Omega_{R/\mathbb Q}\) is the module of Kähler differentials, with universal derivation \(d:R\to\Omega_{R/\mathbb Q}\).

Both maps asked about on cote~68, scan~44, fail to be bijective for general module functors. The manuscript poses a question here, not an assertion of bijectivity.
\begin{enumerate}
\item For \(K=\mathbb Q\) and \(\mathcal M(R)=R_{\mathrm{red}}\), the distinct endomorphisms \(0,1\in E\) have the same formal exponential.
\item For \(K=\mathbb Q\) and \(\mathcal M(R)=R\oplus\Omega_{R/\mathbb Q}\), the formula
\[
\rho_R(\lambda)(a,\omega)=(a,\omega+a\,d\lambda)
\]
defines an ordinary additive-group action, with \((\rho_R(\lambda)-1)^2=0\) for every \(R,\lambda\). Neither it nor its restriction to the formal additive group is an exponential of the required form.
\end{enumerate}
\end{proposition}
\begin{proof}
The functor \(R\mapsto R_{\mathrm{red}}\)
has the evident semilinear transition maps, because ring
homomorphisms send nilpotents to nilpotents. Every nilpotent
scalar acts as zero on its value. Thus both formal exponentials
of \(0\) and \(1\) are the identity action. The endomorphisms
are distinct, as their values on \(\mathcal M(\mathbb Q)=
\mathbb Q\) are distinct.

For the second example, functoriality of the universal
derivation gives natural semilinear maps on
\(R\oplus\Omega_{R/\mathbb Q}\). For a fixed scalar
\(\lambda\), the proposed action is \(R\)-linear in
\((a,\omega)\). Writing \(N_\lambda=\rho_R(\lambda)-1\),
we have
\[
 N_\lambda(a,\omega)=(0,a\,d\lambda),\qquad
 N_\lambda N_\mu=0.
\]
Additivity of \(d\) now proves
\(\rho_R(\lambda+\mu)=\rho_R(\lambda)\rho_R(\mu)\);
the inverse is the value at \(-\lambda\). This proves all
action and uniform-unipotence assertions.

If it were an ordinary exponential of a globally nilpotent
\(u\), then \(d1=0\) would give \(\exp(u_R)=1\).
Finite logarithm would force \(u_R=0\) for every \(R\).
But for \(R=\mathbb Q[t]\), its value at \(\lambda=t\)
sends \((1,0)\) to \((1,dt)\ne(1,0)\), a contradiction.

For the formal restriction set
\(R=\mathbb Q[\epsilon]/(\epsilon^2)\). The presentation
of differentials gives
\[
 \Omega_{R/\mathbb Q}
   =R\,d\epsilon/(2\epsilon\,d\epsilon)
   =\mathbb Q\,d\epsilon,
 \qquad \epsilon\Omega_{R/\mathbb Q}=0,
 \qquad d\epsilon\ne0.
\]
For any \(R\)-linear endomorphism \(u_R\), the second
component of \(\epsilon u_R(1,0)\) is zero. On the other
hand, because \(\epsilon^2=0\), an exponential at
\(\epsilon\) would equal \(1+\epsilon u_R\), whereas
the displayed action has difference \((0,d\epsilon)\)
on \((1,0)\). This contradiction excludes every formal
exponential, without assuming that \(u\) is nilpotent.

The source is explicitly a question on cote 68, scan 44,
footer 43 \cite{GrothCote68}; these examples refute unrestricted
bijectivity, not a theorem asserted on that leaf. They also
locate a scalar-linearity obstruction directly. Over
\(R=\mathbb Q[t,\epsilon]/(\epsilon^2)\), the presentation
\(\Omega_{R/\mathbb Q}=R\,dt\oplus(R/(\epsilon))d\epsilon\)
shows
\[
 d(t\epsilon)-t\,d\epsilon=\epsilon\,dt\ne0.
\]
Thus additivity and naturality of the logarithm do not imply
linearity in its nilpotent parameter.
\end{proof}

\begin{theorem}[Base change sufficient for exponential classification]\label{c5agbasic29:611}
Work over a commutative \(\mathbb Q\)-algebra \(K\). An \(\mathcal O\)-module functor \(\mathcal M\) assigns an \(R\)-module \(\mathcal M(R)\) to each commutative \(K\)-algebra \(R\), with functorial semilinear transition maps; \(\mathcal O(R)=R\). Let \(E\) be the ring of natural endomorphisms \(u=(u_R)\) with every \(u_R\) \(R\)-linear. Let \(H\) be the additive group of natural families of \(R\)-bilinear maps \(\operatorname{Nil}(R)\times\mathcal M(R)\to\mathcal M(R)\), and define
\[
\delta:E\to H,\qquad\delta(u)_R(\lambda,m)=\lambda u_R(m).
\]
The cokernel is \(H/\delta(E)\). Formal actions are natural homomorphisms from \((\operatorname{Nil}(R),+)\) to the \(R\)-linear automorphisms of \(\mathcal M(R)\); ordinary actions use every \(\lambda\in R\). For \(u\in E\), the formal exponential is \(\bar e_{u,R}(\lambda)=\sum_{j\ge0}\lambda^ju_R^j/j!\), finite because \(\lambda\) is nilpotent. The ordinary exponential \(e_u\) uses the same formula for all scalars when one power \(u^r\) is zero in \(E\). A unipotent operator has nilpotent difference from the identity, and its finite logarithm is \(\sum_{j\ge1}(-1)^{j+1}(U-1)^j/j\). The canonical scalar-extension map for an \(R\)-algebra \(S\) sends \(m\otimes s\) to \(s\) times the transition image of \(m\). For \(P_R=P\otimes_KR\) and \(Q_R=Q\otimes_KR\), the internal-Hom functor uses the natural extension of each \(R\)-linear map \(P_R\to Q_R\) to \(S\).

Let \(\mathcal M\) be an arbitrary \(\mathcal O\)-module functor over the commutative \(\mathbb Q\)-algebra \(K\).
\begin{enumerate}
\item Suppose that for every \(K\)-algebra \(R\) and every \(n\geq1\), the canonical map
\[
 \mathcal M(R)\otimes_R R[t]/(t^{n+1})
       \longrightarrow\mathcal M(R[t]/(t^{n+1}))
\]
is an isomorphism. Then \(u\mapsto\bar e_u\) is bijective.
\item Suppose instead that for every \(R\), the canonical map
\[
 \mathcal M(R)\otimes_R R[t]\longrightarrow\mathcal M(R[t])
\]
is an isomorphism. Then ordinary additive-group actions correspond exactly to natural endomorphisms \(u\) for which each \(u_R\) is elementwise locally nilpotent. The map from the globally nilpotent elements of \(E\) is therefore bijective exactly when all these natural locally nilpotent endomorphisms are globally nilpotent in \(E\).
\end{enumerate}
The first hypothesis holds for
\[
 \mathcal M(R)=\operatorname{Hom}_R(P\otimes_KR,Q\otimes_KR)
\]
with arbitrary \(K\)-modules \(P,Q\), without finite generation or projectivity, and for arbitrary product functors \(\mathcal M(R)=\prod_{j\in J}R\). Both hypotheses hold for every tensor-product functor \(M\otimes_KR\). For the internal Hom functor the second hypothesis also holds when \(P\) is finitely generated. Over any commutative base the same truncated or polynomial base-change hypotheses classify actions by natural divided-power operators with the coefficient identities of the tensor-module theorem; for polynomial actions they have finite support on each vector.
\end{theorem}
\begin{proof}
Assume first the truncated base-change
hypothesis. For each \(R\), evaluate a formal action on the
universal \(t\in S_r=R[t]/(t^{r+1})\). The canonical
isomorphism identifies \(\mathcal M(S_r)\) with
\(\bigoplus_{j=0}^r\mathcal M(R)t^j\). Consequently there
are unique \(R\)-linear coefficients \(D_{j,R}\) in
\[
 \rho_{S_r}(t)(m\otimes1)
       =\sum_{j=0}^rD_{j,R}(m)t^j.
\]
Quotient maps between the \(S_r\) make them compatible
in \(r\). A homomorphism \(R\to R'\), together with the
canonical base-change maps, shows that the coefficients form
natural endomorphisms \(D_j\) of \(\mathcal M\).

Apply the hypothesis twice, first over \(R\) and then over
\(R[s]/(s^{r+1})\). It identifies the value on
\[
                     R[s,t]/(s^{r+1},t^{r+1})
\]
with the finite direct sum having basis \(s^it^j\).
The scalar \(s+t\) has power \(2r+1\) zero, so its action
is obtained by naturality from the truncation with degree
\(2r\). Comparing coefficients in the group law gives
\[
                 D_iD_j=\binom{i+j}{i}D_{i+j}
                 \qquad (i,j\leq r).
\]
As \(r\) is arbitrary this holds for every pair.
Thus \(D_j=u^j/j!\) over a \(\mathbb Q\)-algebra,
where \(u=D_1\). For any nilpotent \(\lambda\in R\),
the evaluation map \(R[t]/(t^{r+1})\to R\), with
\(t\mapsto\lambda\), recovers the action on every
\(m\in\mathcal M(R)\). This proves existence and
uniqueness of its exponential parameter.

Under polynomial base change, perform the same construction
over \(R[t]\), and use it twice over \(R[s,t]\).
Each image of a vector is an actual polynomial and has only
finitely many coefficients. Therefore the natural operator
\(u=D_1\) is locally nilpotent on every \(\mathcal M(R)\).
Conversely, if a natural \(u\) has that property, the
exponential at every scalar is finite on every vector,
commutes with transitions, and is \(R\)-linear. The binomial
identity proves its group law and the parameter \(-\lambda\)
gives its inverse. Uniqueness follows from the coefficient of
\(t\), proving the full ordinary classification and its
restriction to globally nilpotent natural operators.

We verify all the asserted examples of base change. Let
\(P_R=P\otimes_KR\), \(Q_R=Q\otimes_KR\), and let \(S\)
be a finite free \(R\)-algebra. Adjunction identifies
\[
 \operatorname{Hom}_S(P_R\otimes_RS,Q_R\otimes_RS)
       =\operatorname{Hom}_R(P_R,Q_R\otimes_RS).
\]
A finite \(R\)-basis of \(S\) identifies the right side
with the corresponding finite direct sum of
\(\operatorname{Hom}_R(P_R,Q_R)\). Under this identification
the canonical map from
\(\operatorname{Hom}_R(P_R,Q_R)\otimes_RS\) is the same
isomorphism, and is \(S\)-linear. This requires no finiteness
or projectivity of \(P\) or \(Q\), and applies to every
truncated polynomial algebra.

If \(P\) is finitely generated, then \(P_R\) is finitely
generated for every \(R\). A map from \(P_R\) to
\(\bigoplus_{j\geq0}Q_Rt^j\) has uniformly finite support
on a finite generating set and hence on all of \(P_R\).
It therefore belongs to
\(\bigoplus_{j\geq0}\operatorname{Hom}_R(P_R,Q_R)t^j\).
This proves polynomial base change for the internal Hom
without any finite-presentation assumption on \(P\).

For a product functor, tensoring with a finite free algebra
is a finite direct sum, and finite direct sums commute with
the arbitrary product. Explicitly,
\[
 (\prod_{j\in J}R)\otimes_R S
       \simeq\prod_{j\in J}S.
\]
For a tensor functor, both claimed base-change maps are
the associativity isomorphisms for tensor products.

Finally, none of the coefficient comparisons used division.
Over an arbitrary commutative base they give exactly the
natural divided-power identities, and polynomial coefficients
are vectorwise finite. Conversely those identities give
actions by the finite binomial calculation on nilpotent
parameters, or on each vector in the polynomial case.
Thus the arbitrary-base assertion also follows. These
are sufficient base-change hypotheses answering the question
for general module functors on cote~68, scan~44, footer~43
\cite{GrothCote68}.
\end{proof}

\begin{proposition}[Separate unipotence and parameter-division obstructions]\label{c5agbasic29:612}
Work over a commutative \(\mathbb Q\)-algebra \(K\). An \(\mathcal O\)-module functor \(\mathcal M\) assigns an \(R\)-module \(\mathcal M(R)\) to each commutative \(K\)-algebra \(R\), with functorial semilinear transition maps; \(\mathcal O(R)=R\). Let \(E\) be the ring of natural endomorphisms \(u=(u_R)\) with every \(u_R\) \(R\)-linear. Let \(H\) be the additive group of natural families of \(R\)-bilinear maps \(\operatorname{Nil}(R)\times\mathcal M(R)\to\mathcal M(R)\), and define
\[
\delta:E\to H,\qquad\delta(u)_R(\lambda,m)=\lambda u_R(m).
\]
The cokernel is \(H/\delta(E)\). Formal actions are natural homomorphisms from \((\operatorname{Nil}(R),+)\) to the \(R\)-linear automorphisms of \(\mathcal M(R)\); ordinary actions use every \(\lambda\in R\). For \(u\in E\), the formal exponential is \(\bar e_{u,R}(\lambda)=\sum_{j\ge0}\lambda^ju_R^j/j!\), finite because \(\lambda\) is nilpotent. The ordinary exponential \(e_u\) uses the same formula for all scalars when one power \(u^r\) is zero in \(E\). A unipotent operator has nilpotent difference from the identity, and its finite logarithm is \(\sum_{j\ge1}(-1)^{j+1}(U-1)^j/j\).

Assume in addition that \(K\ne0\). For every such base, the unipotence and parameter-division tests for a logarithm to come from a natural endomorphism are independent.
\begin{enumerate}
\item There is a natural formal additive-group action whose value at a square-zero scalar is not even locally unipotent.
\item There is a natural formal action which is uniformly unipotent of exponent two and whose logarithm is \(R\)-linear in its nilpotent scalar parameter, but which is not a formal exponential because its logarithm has nonzero class in \(\operatorname{coker}\delta\).
\end{enumerate}
For the zero base ring \(K=0\), neither existential assertion holds: its category of unital algebras and modules is trivial. Thus the literal version without the nonzero-base condition is false at that boundary.
\end{proposition}
\begin{proof}
For the first example take any nonzero \(\mathbb Q\)-algebra \(K\)
and define the free \(R\)-module
\[
             \mathcal M(R)=\bigoplus_{\mu\in\operatorname{Nil}(R)}
                                  R[\mu].
\]
For a ring map \(\alpha:R\to R'\), send
\(a[\mu]\) to \(\alpha(a)[\alpha(\mu)]\) and extend
additively. Several basis vectors may have the same image;
this causes no difficulty because each input has finite
support. These maps are semilinear and compose as required.
For a nilpotent \(\lambda\), put
\(\rho_R(\lambda)[\mu]=[\mu+\lambda]\).
The sum of two nilpotents in a commutative ring is nilpotent,
so this is a well-defined basis permutation, natural in
\(R\). The group law and inverse are given by addition
and subtraction of the index.

Set \(R=K[\epsilon]/(\epsilon^2)\). Since every nonzero rational integer is a unit in the nonzero ring \(K\), the elements
\(j\epsilon\), for nonnegative integers \(j\), are all
distinct. Therefore, for every \(m\geq1\),
\[
 (\rho_R(\epsilon)-1)^m[0]
    =\sum_{j=0}^m(-1)^{m-j}\binom mj[j\epsilon]\ne0,
\]
because it is a linear combination of distinct basis vectors
with a nonzero endpoint coefficient. The operator is not
even locally unipotent. In particular it cannot be an
exponential at \(\epsilon\), whose difference from the
identity would be \(\epsilon u_R\) and would have square
zero.

For the second example over the same base \(K\), take
\(\mathcal M(R)=R\oplus\operatorname{Nil}(R)\), with
its natural semilinear transitions, and define
\[
             \rho_R(\lambda)(a,n)=(a,n+a\lambda)
             \quad(\lambda\in\operatorname{Nil}(R)).
\]
The nilpotents form an ideal in a commutative ring, so the
formula is defined and \(R\)-linear. Its difference
\(N_\lambda\) from the identity sends \((a,n)\) to
\((0,a\lambda)\), whence \(N_\lambda N_\mu=0\).
This proves the group law, naturality, and the common
unipotence exponent two. Its logarithm is exactly
\(N_\lambda\), which is \(R\)-bilinear in
\((\lambda,(a,n))\).

Choose a maximal ideal of the nonzero ring \(K\) and let \(k\) be its residue field. It is a field of characteristic zero. In the \(K\)-algebra \(R=k[\epsilon]/(\epsilon^2)\),
\(\operatorname{Nil}(R)=k\epsilon\) and
\(\epsilon\operatorname{Nil}(R)=0\). For every
\(R\)-linear \(u_R\), the second component of
\(\epsilon u_R(1,0)\) is therefore zero, whereas
\(N_\epsilon(1,0)=(0,\epsilon)\ne0\).
The logarithm cannot equal \(\delta(u)\) for any natural
endomorphism \(u\), proving that its class in
\(H/\delta(E)\) is nonzero and the action is not a
formal exponential. Thus the second example passes the
first two formal tests while failing parameter division;
the first fails unipotence already at a square-zero scalar.
Both examples address the module-functor question on
cote 68, scan 44, footer 43 \cite{GrothCote68}, without
turning that question into a claimed source theorem.

If \(K=0\), the only unital \(K\)-algebra is the zero ring, and its only unital module is zero. Every module functor, action, and natural endomorphism is consequently unique and trivial. No failure of unipotence or parameter division is then possible. This proves the stated boundary exception.
\end{proof}

\begin{proposition}[Finite Greenberg realization and finite piecewise partitions]\label{c5agbasic30:613}
Let \(k\) be an algebraically closed field. The category \(\mathcal P_k\) has separated reduced finite-type \(k\)-schemes as objects. A morphism \(X\to Y\) is a map \(X(k)\to Y(k)\) which is induced by a \(k\)-scheme morphism on each member of some finite partition of \(X\) into locally closed reduced subschemes; partitions may be refined into affine strata. Two descriptions are identified when they give the same map of \(k\)-points, equivalently after a common refinement.

Let \(\operatorname{Abs}_k\) be the full category of absolutely flat \(k\)-schemes: on each affine open the coordinate ring is absolutely flat, meaning that every module over it is flat. Write \(T(S)\to S\) for the universal morphism from an absolutely flat \(k\)-scheme, characterized by
\[
\operatorname{Hom}_{\operatorname{Abs}_k}(Z,T(S))
\cong\operatorname{Hom}_{\operatorname{Sch}_k}(Z,S)
\quad(Z\in\operatorname{Abs}_k).
\]
For a separated reduced finite-type scheme \(S\), let \(P\) run through finite affine locally closed reduced partitions, ordered by refinement, and put \(S_P=\coprod_{V\in P}V\). Then the construction used here is \(T(S)=\varprojlim_P S_P\). Fix an integer \(m\geq1\) and put \(R_m=k[t]/(t^m)\). In the finite-partition formula, \(Y\) is a separated reduced finite-type \(k\)-scheme and \(P\) runs through its finite affine locally closed reduced partitions. For an \(R_m\)-algebra \(C\), the notation \(X(C)\) means \(\operatorname{Hom}_{R_m}(\operatorname{Spec}C,X)\).

Let \(X\) be a separated finite-type \(R_m\)-scheme, not necessarily reduced.
Its finite Greenberg realization \(\operatorname{Gr}_m(X)\) is a separated
finite-type \(k\)-scheme characterized by
\[
 \operatorname{Gr}_m(X)(A)=X(R_m\otimes_k A)
\]
for every \(k\)-algebra \(A\).  Define the finite-partition presheaf by
\[
 N_m(X)(Y)=\varinjlim_P\prod_{S\in P}
 X\bigl(R_m\otimes_k\Gamma(S,\mathcal O_S)\bigr).
\]
There are natural bijections
\[
\begin{aligned}
 N_m(X)(Y)
 &\simeq\operatorname{Hom}_k\bigl(T(Y),\operatorname{Gr}_m(X)\bigr)\\
 &\simeq\operatorname{Hom}_{\operatorname{Abs}_k}
       \bigl(T(Y),T(\operatorname{Gr}_m(X))\bigr).
\end{aligned}
\]
In particular this is a realization of the finite-partition construction
in the absolutely flat category, using its internal products.
The Greenberg functor preserves products and group objects.
\end{proposition}
\begin{proof}
For an affine \(R_m\)-scheme of finite type, choose a finite
presentation
\[
 X=\operatorname{Spec}
 R_m[z_1,\ldots,z_d]/(f_1,\ldots,f_r).
\]
Replace \(z_i\) by \(\sum_{j=0}^{m-1}z_{ij}t^j\) in each
\(f_\ell\), and equate to zero its \(m\) coefficients modulo
\(t^m\). The resulting finite set of polynomial equations over
\(k\) represents \(A\mapsto X(A[t]/(t^m))\). The functorial
characterization makes the result independent of the presentation.

This affine construction glues. If \(U\subset X\) is open,
a map \(\operatorname{Spec}(A[t]/(t^m))\to X\) factors through
\(U\) exactly when its reduction does, since the nilpotent
closed immersion from \(\operatorname{Spec}A\) is a homeomorphism
on underlying spaces. Thus \(\operatorname{Gr}_m(U)\) is the
inverse image of \(U_k\) under the reduction map to \(X_k\).
Take a finite affine cover of \(X\); its pairwise intersections
are affine because \(X\) is separated. These open descriptions
identify the corresponding affine realizations on intersections,
and the cocycle identity follows from the represented functor.
They therefore glue to a finite-type \(k\)-scheme with the
asserted functor on all algebras. The same coefficient equations
show preservation of closed immersions. Products are preserved
by the represented functor, so the closed diagonal of \(X\)
gives a closed diagonal of \(\operatorname{Gr}_m(X)\).

This proves directly the equal-characteristic instance of the
finite Greenberg construction, with arbitrary nonreduced \(X\).
The general construction and its equal-characteristic Weil
restriction interpretation are credited to
Bertapelle--Gonzalez-Aviles, Proposition--Definition~7.10,
Remarks~7.17 and formula~(7.19)
\cite{C5B30BertapelleGreenberg2022}. On arbitrary schemes the
affine functorial identifications glue to the adjunction
\[
 \operatorname{Hom}_k(Z,\operatorname{Gr}_m(X))
 \simeq\operatorname{Hom}_{R_m}
       (Z\times_k\operatorname{Spec}R_m,X).
\]
In particular products are preserved, and all group operations
and identities are transported.

We spell out the finite-partition input. Every \(Y_P\) is a
finite disjoint union of affine reduced schemes, hence affine,
and every refinement map is affine. The coordinate ring of
\(\varprojlim_PY_P\) is absolutely flat: given an element
represented by \(b\) at one stage, refine each stratum by
\(D(b)\) and \(V(b)_{\mathrm{red}}\), and define its pointwise
inverse to be \(b^{-1}\) on the first piece and zero on the
second. This gives \(b^2b^{[-1]}=b\), the pointwise-inverse
criterion of Olivier \cite{C5B30Olivier1968}. A map from an absolutely
flat scheme into \(Y\) factors uniquely through each partition:
inverse images of constructible strata are clopen, and a map
from a reduced scheme into a reduced locally closed support
factors through its reduced structure. These compatible
factorizations identify the inverse limit with \(T(Y)\).

The target \(\operatorname{Gr}_m(X)\) is of finite presentation
over \(k\). The finite-presentation limit theorem therefore
gives
\[
 \operatorname{Hom}_k(T(Y),\operatorname{Gr}_m(X))
 =\varinjlim_P\operatorname{Hom}_k(Y_P,\operatorname{Gr}_m(X)).
\]
Specifically apply Stacks~01ZM(2)--(3) to sections of the
base-changed target over the affine inverse system; the identity
source and target are both of finite presentation over each
stage \cite{Stacks}. The Greenberg adjunction identifies the
right side with the defining finite product and colimit in
\(N_m(X)(Y)\). The second claimed bijection is the universal
property of \(T\). All maps from the reduced schemes \(Y_P\)
or \(T(Y)\) into \(\operatorname{Gr}_m(X)\) factor through its
reduction. Thus the notation \(T(\operatorname{Gr}_m(X))\)
does not assume that the Greenberg realization is reduced.
The products in the absolutely flat category are its internal
ones, as computed by the same universal property.
\end{proof}

\begin{theorem}[Absolutely flat realization of finite piecewise morphisms]\label{c5agbasic30:614}
Let \(k\) be an algebraically closed field. The category \(\mathcal P_k\) has separated reduced finite-type \(k\)-schemes as objects. A morphism \(X\to Y\) is a map \(X(k)\to Y(k)\) which is induced by a \(k\)-scheme morphism on each member of some finite partition of \(X\) into locally closed reduced subschemes; partitions may be refined into affine strata. Two descriptions are identified when they give the same map of \(k\)-points, equivalently after a common refinement.

Let \(\operatorname{Abs}_k\) be the full category of absolutely flat \(k\)-schemes: on each affine open the coordinate ring is absolutely flat, meaning that every module over it is flat. Write \(T(S)\to S\) for the universal morphism from an absolutely flat \(k\)-scheme, characterized by
\[
\operatorname{Hom}_{\operatorname{Abs}_k}(Z,T(S))
\cong\operatorname{Hom}_{\operatorname{Sch}_k}(Z,S)
\quad(Z\in\operatorname{Abs}_k).
\]
For a separated reduced finite-type scheme \(S\), let \(P\) run through finite affine locally closed reduced partitions, ordered by refinement, and put \(S_P=\coprod_{V\in P}V\). Then the construction used here is \(T(S)=\varprojlim_P S_P\).

For objects \(X,Y\) of \(\mathcal P_k\), there are natural bijections
\[
 \operatorname{Hom}_{\mathcal P_k}(X,Y)
 \simeq \operatorname{Hom}_{\operatorname{Sch}_k}(T(X),Y)
 \simeq \operatorname{Hom}_{\operatorname{Abs}_k}(T(X),T(Y)).
\]
Consequently \(T\) gives a fully faithful realization of \(\mathcal P_k\)
as the full subcategory of \(\operatorname{Abs}_k\) with objects \(T(X)\)
arising from separated finite-type reduced schemes (and their finite stratifications).
Its categorical product is
\[
 T(X)\mathbin{\times_{\operatorname{Abs}_k}}T(Y)
   \simeq T(X\times_kY)
   \simeq T\bigl(T(X)\times_kT(Y)\bigr).
\]
The product occurring inside the last \(T\) is the ordinary scheme product.
It need not itself be absolutely flat. Already for \(X=Y=\mathbb A^1_k\) the ordinary scheme product \(T(X)\times_kT(Y)\) fails to be absolutely flat.
\end{theorem}
\begin{proof}
Finite affine locally closed reduced partitions exist by
Noetherian induction. Intersections followed by finite affine
subdivision give common refinements. Every \(X_P\) is affine,
and a refinement map is affine. Hence their limit
\(L=\varprojlim_PX_P\) is affine, with coordinate ring the
filtered colimit of the coordinate rings of the stages.

If \(b\) is represented at one stage, refine each of its
strata by \(D(b)\) and \(V(b)_{\mathrm{red}}\). The function
equal to \(b^{-1}\) on the first piece and zero on the second
satisfies
\[
 b^2b^{[-1]}=b,\qquad b(b^{[-1]})^2=b^{[-1]}.
\]
A commutative ring in which every element has such a pointwise
inverse is absolutely flat: every finitely generated ideal is
generated by an idempotent, so every finitely presented module
is projective and every module, being a filtered colimit of
finitely presented modules, is flat. This is the pointwise-inverse
criterion and universal construction of Olivier
\cite[SectionI, Propositions~3--5 and Lemma~3]{C5B30Olivier1968}.
The reduction in \(V(b)_{\mathrm{red}}\) is essential.

For completeness the universal absolutely flat ring of an
arbitrary ring \(A\) is obtained by adjoining, for each
\(a\in A\), an element \(x_a\) with
\(a^2x_a=a\) and \(ax_a^2=x_a\). Pointwise inverses in an
absolutely flat ring are unique, giving the universal property;
this construction is compatible with restriction to principal
opens and therefore glues for schemes. In the present
Noetherian finite-type case the limit \(L\) has that same
universal property directly. For a morphism \(f:Z\to X\) with
\(Z\) absolutely flat, the inverse image of a constructible
subset of \(X\) is clopen in \(Z\). Locally this follows because
principal opens in an absolutely flat affine are clopen and
the required constructible subsets are finite Boolean
combinations of such opens. On each resulting clopen piece,
\(f\) factors through the corresponding reduced locally
closed stratum: the defining ideal vanishes in every residue
field, hence vanishes in the reduced source. Consequently
\(f\) factors uniquely and compatibly through every \(X_P\),
then through \(L\). Thus \(L=T(X)\).

Since \(Y\) is finitely presented over \(k\), Stacks~01ZM(2)--(3)
gives existence and equality of morphisms at a finite stage:
\[
 \operatorname{Hom}_k(T(X),Y)
  =\varinjlim_P\operatorname{Hom}_k(X_P,Y).
\]
The stages are quasi-compact and quasi-separated and the
transition maps affine, exactly as required \cite{Stacks}.
A stage morphism is precisely a regular map on each piece.
Two stage morphisms giving the same map on \(k\)-points agree
after a common refinement: the reduced finite-type pieces are
Jacobson, and the closed equalizer of two maps to the separated
scheme \(Y\) contains all closed points, so its defining ideal
is zero. This proves the first bijection. The adjunction for
\(T(Y)\) proves the second, and hence full faithfulness.

For any absolutely flat \(Z\), the universal property gives
\[
 \operatorname{Hom}(Z,T(X\times_kY))
 \simeq\operatorname{Hom}(Z,T(X))\times
        \operatorname{Hom}(Z,T(Y)).
\]
This proves the internal product formula. Applying the same
property to the ordinary scheme product of \(T(X)\) and
\(T(Y)\) gives the final displayed formula in the statement.

To see why that ordinary product can fail, write
\(T(\mathbb A^1_k)=\operatorname{Spec}A\). Evaluation on the
unique generic stratum at each stage gives a surjection
\(A\to k(t)\): a rational function is regular on a principal
open and can be extended by zero on the complementary reduced
stratum. Thus \(A\otimes_kA\) surjects onto
\(k(s)\otimes_k k(t)\). The latter is the localization of
\(k[s,t]\) by nonzero polynomials in the two individual
variables. It is a domain, and \(s-t\) is a nonzero nonunit:
the diagonal homomorphism to \(k(u)\), sending both variables
to \(u\), is defined on all those denominators and kills
\(s-t\). An absolutely flat domain is a field, while every
quotient of an absolutely flat ring is absolutely flat.
Therefore \(A\otimes_kA\) cannot be absolutely flat.
\end{proof}

\begin{proposition}[Perfection obstructs an ordinary rational-point comparison]\label{c5agbasic30:615}
Let \(k\) be an algebraically closed field of characteristic \(p>0\) and \(S=(\operatorname{Perf}/k)_{\mathrm{et}}\) the perfect étale site. There is no source object \(P\) giving isomorphisms \(\operatorname{Hom}(P,G^{\mathrm{perf}})\simeq H^0(k(t),G)=G(k(t))\) natural in all commutative algebraic \(k\)-groups \(G\), where \(G^{\mathrm{perf}}\) is the perfected group and the right side is its ordinary, unperfected rational-point functor. In particular adjoining an augmentation to a proposed Jacobian source alone cannot give this comparison. More generally, for an extension field \(L/k\), the ordinary degree-zero point functor \(G\mapsto G(L)\) admits such a source in abelian sheaves on the big perfect étale site if and only if \(L\) is perfect.
\end{proposition}
\begin{proof}
Consider the additive group \(\mathbb G_a\) and its
\(k\)-group endomorphism \(F(x)=x^p\). After perfection this
endomorphism is an isomorphism: on its perfect coordinate
ring the inverse shifts each compatible \(p\)-power root
one step. Hence it induces a bijection on
\(\operatorname{Hom}(P,\mathbb G_a^{\mathrm{perf}})\) for
every proposed source \(P\). But on ordinary points over
\(k(t)\), it is the nonsurjective map \(h\mapsto h^p\).
Indeed \(h^p=t\) would imply
\(p\operatorname{val}_{t=0}(h)=1\), an impossibility.
Naturality would identify a bijection with this nonbijection.
The contradiction is independent of every other feature of
the source, including the addition of an augmentation.

For any imperfect extension field \(L/k\), the same argument
uses the nonsurjectivity of \(F:L\to L\), which is precisely
the obstruction to perfectness. Conversely suppose \(L\)
is perfect. The scheme \(\operatorname{Spec}L\) is an object
of the big perfect étale site. Let \(h_L\) be its represented
sheaf of sets, and let \(\mathbb Z[h_L]\) be the free abelian
sheaf on it. The free-abelian adjunction, sheaf Yoneda, and
the universal property of perfection give, naturally in every
commutative algebraic group \(G\),
\[
 \operatorname{Hom}_{\mathrm{Ab}(S)}
   (\mathbb Z[h_L],G^{\mathrm{perf}})
 \simeq G^{\mathrm{perf}}(L)
 \simeq G(L).
\]
This proves both directions, including the asserted source
category and the ordinary, unperfected meaning of the right side.

The boxed comparison on the archival Jacobian leaf serves
only as a historical comparison. It does not state all the
hypotheses or the perfected-versus-ordinary formulation used
here, so the present obstruction is not reported as refuting
a theorem of that leaf
\cite[physical image~080, handwritten footer 79]{GrothCote43}.
\end{proof}

\begin{theorem}[A uniform finite jet order on a quasi-compact base]\label{c5agbasic30:616}
For smooth \(d\)-dimensional \(X/T\), let \(\mathcal F_n(X/T)\) be the torsor of augmented coordinate isomorphisms from \(\mathcal O[t_1,\ldots,t_d]/(t_1,\ldots,t_d)^{n+1}\) to the order-\(n\) infinitesimal neighborhood along the diagonal, and let \(G_n\) be the group scheme of automorphisms of that truncated disk. Put \(G_\infty=\varprojlim_nG_n\) and \(\mathcal F_\infty=\varprojlim_n\mathcal F_n\). Formal locality in the source refers to dependence on the completed formal neighborhood at a section, functorially in arbitrary test-base change and its formal coordinate changes; the value \(\xi\) on the standard formal disk is an affine finitely presented \(S\)-scheme.

If \(S\) is quasi-compact and a natural bundle is formally local in the
preceding sense, it has finite order: there is one integer \(n\) for which it is the associated bundle \(\mathcal F_n(X/T)\times^{G_n}\xi\) for an algebraic \(G_n\)-action on \(\xi\), where the contracted product is formed by identifying the frame action with the action on \(\xi\). The same conclusion holds for
finite locally free module values and linear actions.
\end{theorem}
\noindent This is a case of Theorem~\ref{theorem-formal-locality-finite-order}; we give a direct argument.
\begin{proof}
Formal locality and functoriality under arbitrary test-base
change give a natural action of formal coordinate changes on
the value \(\xi\) of the standard formal disk. The functor of
augmented formal changes is represented by \(G_\infty\), so
Yoneda makes this an algebraic action
\(G_\infty\times_S\xi\to\xi\). Formal coordinates on a
smooth relative scheme exist locally, and their changes are
exactly this group. Effective descent for affine schemes
therefore identifies the given value with the bundle
associated to \(\mathcal F_\infty\) and this action.

We prove that the action factors through one finite level.
Over \(V=\operatorname{Spec}A\subset S\), write
\(\xi_V=\operatorname{Spec}B\). For \(n\ge1\), the coordinate
ring of the augmented jet group is
\[
 H_n=A[a_{i,\alpha}:1\le i\le d,
                 \ 1\le|\alpha|\le n]
       [\det(a_{i,e_j})^{-1}].
\]
Its Hopf structure is truncated substitution. The maps
\(H_n\to H_{n+1}\) adjoin the higher coefficient variables,
and \(H_\infty=\varinjlim_nH_n\). Thus \(H_\infty\) is a
faithfully flat polynomial extension of \(H_n\). Setting
the extra variables to zero is a ring retraction; no group
homomorphism section is asserted.

The action is a coaction \(\rho:B\to B\otimes_AH_\infty\).
Choose finitely many algebra generators of \(B\). Their images
lie in \(B\otimes_AH_n\) for some \(n\). Because the inclusion
\(B\otimes_AH_n\hookrightarrow B\otimes_AH_\infty\) is
injective, all relations among these images already hold at
that level. They define an algebra map \(\rho_n\). The identity
and coassociativity equations also hold there: their images
hold at the infinite level, and the maps into the tensor
products of \(H_\infty\) are injective. The Hopf inclusion
\(H_n\subset H_\infty\) is compatible with these equations,
since truncation of formal substitutions is a group map.
Thus \(\rho_n\) defines an action of \(G_n\) on \(\xi_V\).

Choose a finite affine cover of the quasi-compact scheme
\(S\), and replace the finitely many resulting integers by
their maximum. On any overlap the two finite-level actions
agree after the faithfully flat affine morphism
\(G_\infty\to G_n\); hence they agree before that pullback.
They glue, without a quasi-separatedness assumption on \(S\).

Every truncated augmented coordinate change extends to a
formal coordinate change: keep its finitely many coefficients
and set the remaining ones to zero; its invertible linear
term gives a formal compositional inverse. Consequently the
truncation of formal frame torsors has the expected local
quotient \(\mathcal F_n\). An associated bundle for an action
factoring through \(G_n\) is therefore
\(\mathcal F_n\times^{G_n}\xi\). The same fixed \(n\) works
after every base change. For finite locally free module values,
choose local finite generating matrices for the coaction; their
finitely many entries factor through one \(H_n\), and the same
faithful-flatness and finite-cover argument proves the linear
version.

Cliff's Theorem~5.2.1 and Proposition~7.2.5 give the closely
related ind-finite representation statements over a
characteristic-zero field \cite{Cliff2017}; the argument above
works over an arbitrary quasi-compact base.
\end{proof}

\subsection{Local universal models and two representability obstructions}

Let \(F\) be a contravariant set-valued functor on all schemes
over a locally Noetherian scheme \(S\). A pair
\((T,\eta\in F(T))\) is \emph{locally universal at \(z\)} if,
for every local \(S\)-scheme \((T',z')\), every embedding
\(\kappa(z)\hookrightarrow\kappa(z')\) over the residue field
of their common base point, and every \(\xi\in F(T')\)
whose residue is the specified image of \(\eta(z)\), there is
a unique local morphism
\(T'\to\operatorname{Spec}\mathcal O_{T,z}\) realizing
that embedding and pulling \(\eta\) back to \(\xi\).
The field \(\kappa(z)\) must also be a minimal field of
definition of \(\eta(z)\): if the same object is defined over
another field in a common overfield, that field contains the
specified image of \(\kappa(z)\).
Requiring the universal property only for local Artinian tests
is a different condition.

For a finite local algebra \(B\) over a complete Noetherian
local \(S\)-algebra \(A\), \emph{ordinary propagation}
means that local universality at the closed point implies local
universality at all points, with all tests taken over \(S\).
\emph{Relative propagation} uses tests over \(A\) both in the
premise and conclusion. \emph{Generic propagation} means that
over an irreducible Noetherian \(S\)-scheme \(S'\), local
universality at a point above the generic point persists on a
nonempty open of the corresponding component of any locally
finite-type test over \(S'\).

These distinctions concern the proposed locally quasi-finite
extension of the representability criterion. Murre's published
Theorem~1 assumes unramifiedness; the locally quasi-finite
analogue is announced after Corollary~2 without a list of its
modified hypotheses \citep[pp.~246--247]{C5B30Murre1966}.
The two examples below do not contradict that unramified theorem.

\begin{lemma}[Integral scalar descent]
\label{c6functor:integral-descent}
Let \(A\) be strictly henselian local and let \(A\to B\)
be flat and local. Suppose that \(b\in B\) is integral
over \(A\) and that some \(e\in B\otimes_A B\) satisfies
\[
 (b\otimes1-1\otimes b)e=0,\qquad \mu(e)=1,
\]
where \(\mu\) is multiplication. Then \(b\) is the
image of a unique element of \(A\).
\end{lemma}
\begin{proof}
First construct a finite presentation carrying the tensor
splitting. Choose a monic polynomial \(f\) with \(f(b)=0\),
write \(C=A[T]/(f)\), and write
\(e=\sum_{i=1}^r u_i\otimes v_i\).
Map \(C^r\to B\), with \(T\) acting as \(b\), by
the elements \(u_i\), and let \(K\) be its kernel.
The vector \(e_0=\sum_i e_i\otimes v_i\) maps to
\(e\) after tensoring over \(A\) with \(B\).
Flatness puts \((T-b)e_0\) in \(K\otimes_A B\).
Take finitely many elements \(k_j\in K\) expressing this
error and let \(K_0\) be their \(C\)-span. Then
\(M=C^r/K_0\) is finitely presented over \(A\), because
\(C\) is finite free over \(A\). The image of \(e_0\)
in \(M_B\) is killed by \(T-b\) and maps to \(1\)
under the induced \(T\)-equivariant map \(M_B\to B\).
Thus the rank-one module \(B\) with scalar operator \(b\)
is a direct summand of \(M_B\).

We need a decomposition of \(M\) that survives this local
base change. For a finite \(A\)-module \(N\) with an
operator \(T\), let \(E=\operatorname{End}_{A[T]}(N)\),
and let \(J\) be the kernel of its action on
\(N/\mathfrak m_A N\). Then \(E/J\) is a finite-dimensional
algebra over \(k=A/\mathfrak m_A\), and
\(J\subset\operatorname{Jac}(E)\). Indeed, for
\(h\in J\) and \(g\in E\), Nakayama's lemma makes
\(1-gh\) surjective on \(N\). A surjective endomorphism
of a finite module over a commutative ring is invertible:
writing generators as linear combinations of their images and
using the adjugate matrix produces an equation
\(1+u q(u)=0\) for that endomorphism \(u\).

Idempotents of \(E/J\) lift to \(E\). To see this, lift
an endomorphism \(h\) whose reduction is idempotent to a
matrix \(H\) on a minimal finite free presentation onto
\(N\). Its characteristic polynomial reduces to
\(X^a(X-1)^b\). Henselian factorization and the Chinese
remainder theorem produce a polynomial \(q\) such that
\(q(H)\) is idempotent and reduces to the required projector.
It preserves the presentation kernel and induces \(q(h)\),
which still commutes with \(T\).
Lifting a primitive-idempotent decomposition of \(E/J\)
successively therefore decomposes \(M=\bigoplus_iM_i\)
with each \(\operatorname{End}_{A[T]}(M_i)\) local.

These endomorphism rings remain local after a flat local map
\(A\to(B,\mathfrak n,K)\). Finite presentation and flatness
give
\[
 \operatorname{End}_{A[T]}(M_i)\otimes_A B
 \simeq\operatorname{End}_{B[T]}((M_i)_B).
\]
One first applies the finite-presentation Hom base-change
formula, then takes the kernel of the commutator with \(T\).
The image \(E_i\) on the original residue module is a
finite-dimensional local \(k\)-algebra. Its residue division
algebra is a finite purely inseparable field extension of
\(k\): its center is such an extension, and a finite central
division algebra over a separably closed field is the field
itself. Consequently \(E_i\otimes_k K\) is local; its
quotient by the nilpotent radical is a purely inseparable
field extension tensored with a field, hence local Artinian.
The kernel of the action on the new residue module lies in
the Jacobson radical by the preceding finite-module argument.
This proves the assertion after base change.

Decompose the inclusion and retraction of \(B_b\) in
\(M_B=\bigoplus_i(M_i)_B\) into maps \(s_i,r_i\).
The equality \(\sum_i r_is_i=1\) in the local ring
\(B\) makes one summand a unit. Rescaling gives
\(B_b\) as a nonzero direct summand of \((M_i)_B\).
Its local endomorphism ring permits no nontrivial idempotent,
so \((M_i)_B=B_b\). The faithfully flat local map
\(A\to B\) then shows that \(M_i\) is free of rank one:
its residue has dimension one, Nakayama gives a surjection
\(A\to M_i\), and its kernel vanishes after tensoring
with \(B\). The operator on \(M_i\) is multiplication
by an element of \(A\), whose image is \(b\).
Faithful flatness also gives uniqueness.
\end{proof}

\begin{lemma}[Henselian nilpotents form an fpqc sheaf]
\label{c6functor:henselian-fpqc}
Fix a prime \(p\). For an \(\mathbb F_p[t]\)-algebra
\(R\), let \(R^h\) be the henselization of the pair
\((R,tR)\), and put
\[
 P(R)=\{x\in R^h:x^p=0\}.
\]
Take \(R^h=0\) if \(t\) is invertible. This functor
commutes with filtered colimits and is an fpqc sheaf.
\end{lemma}
\begin{proof}
We use three basic properties of henselization. An element
\(z\in R\) vanishes in \(R^h\) exactly when
\((1+tc)z=0\) for some \(c\in R\). Indeed, localize
at \(1+tR\); there \(t\) is in the Jacobson radical,
and the flat henselization map, an isomorphism modulo \(t\),
is faithfully flat. More generally, a flat map \(R\to D\)
with \(t\in\operatorname{Jac}(R)\) that is faithfully
flat modulo \(t\) is faithfully flat: its image contains
every maximal ideal and, by flatness, every generization.
Finally, a henselian local ring is henselian along every
ideal in its maximal ideal, by the idempotent criterion for
finite algebras \citep[Tags~0AGU, 00HS, 04GG, 09XI]{Stacks}.

Henselization of pairs commutes with filtered colimits:
the monic factorization problems, coprimality witnesses, and
inverses of elements of \(1+tR\) all involve finite data.
The equation \(x^p=0\) does too. The functor is an
étale sheaf by de Jong--Olander's henselian descent theorem
\citep[Theorem~2, p.~2; proof in \S3]{C6DeJongOlander2024},
applied after henselizing the base to the scheme \(\alpha_p\)
and an étale faithfully flat cover. This also supplies
Zariski gluing.

For a faithfully flat map \(R\to S\), the induced map
\(R^h\to S^h\) is flat and faithfully flat modulo \(t\),
hence faithfully flat. Thus \(P(R)\to P(S)\) is injective.
We prove the equalizer assertion first over strictly henselian
local \(A\). The unit case is empty of content. Otherwise
\((A,tA)\) is henselian. For a faithfully flat \(A\to R\)
and a compatible \(b\in P(R)\), put \(B=R^h\).
The overlap equality holds in \((B\otimes_A B)^h\),
so the kernel criterion gives
\[
 (1+tc)(b\otimes1-1\otimes b)=0
 \quad\text{for some }c\in B\otimes_A B.
\]
The element \(u=1+t\mu(c)\) is a unit of \(B\), and
\(e=(u^{-1}\otimes1)(1+tc)\) has multiplication image
one. Choose a prime \(\mathfrak q\) of \(B\) over
the maximal ideal of \(A\). Lemma~\ref{c6functor:integral-descent}
applied to the flat local map \(A\to B_{\mathfrak q}\)
and this tensor gives \(a\in A\) equal to \(b\) in
\(B_{\mathfrak q}\).

Set \(D=(B\otimes_A B_{\mathfrak q})^h\). The map
\(B\to D\) is flat, and modulo \(t\) is the base
change of the faithfully flat map
\(A/tA\to B_{\mathfrak q}/tB_{\mathfrak q}\).
It is therefore faithfully flat. Compatibility equates the
images of \(b\) and \(a\) in \(D\), so they were
equal in \(B\). Faithfulness of \(A\to B\) gives
\(a^p=0\).

For general \(R\to S\), base change at every geometric
point to the strict henselization of the local ring of \(R\).
The preceding result produces the descended section there.
Finitarity spreads it to a pointed finitely presented étale
neighborhood, and spreads its equality with the section over
\(S\) after increasing the stage. These neighborhoods cover
\(\operatorname{Spec}R\); their sections agree on overlaps
by the injectivity already proved. The étale sheaf property
glues them. This proves the affine equalizer. Refining a
quasi-compact faithfully flat cover of an affine scheme by
finitely many affine source opens and using Zariski gluing
proves fpqc descent on schemes.
\end{proof}

\begin{theorem}[A henselian representability obstruction]
\label{c6functor:henselian-counterexample}
For \(S=\operatorname{Spec}\mathbb F_p[t]\), the functor
\(P\) of Lemma~\ref{c6functor:henselian-fpqc} has all of
the following properties: Zariski and fpqc descent;
commutation with filtered ring colimits; effectivity on every
complete Noetherian local ring; universal finite local models
on local Artinian tests, including residue-field extensions;
valuative uniqueness; ordinary propagation; relative
propagation; and generic propagation.
Nevertheless no separated \(S\)-scheme represents \(P\).
Its fiber over \(t=0\) is \(\alpha_p\).
\end{theorem}
\begin{proof}
Descent and finitarity were proved in the lemma. If \(A\)
is complete Noetherian local, either \(t\) is a unit,
when \(P(A)\) is a singleton, or \(t\) is in its
maximal ideal, when \((A,tA)\) is henselian and
\(P(A)=\alpha_p(A)\). The same alternatives hold on
all Artinian quotients, proving effectivity. Over a local
Artinian base \(C\), \(t\) is either invertible or
nilpotent; on all \(C\)-algebras the restricted functor
is respectively the point or \(\alpha_{p,C}\).
These are finite local representations, compatible with
residue-field extensions and minimal fields of definition.
Henselization of a reduced ring is reduced, being a filtered
colimit of étale algebras. Hence \(P\) has only zero
on valuation rings and fields, giving valuative uniqueness.

Suppose a finite local \(B\) over complete Noetherian local
\(A\) has an element locally universal over \(S\) at
its closed point, whose image in \(S\) is \(s\).
There is a single field-valued object, so minimality forces
\(\kappa(B)=\kappa(s)\). The zero object over
\(R=\mathcal O_{S,s}\) gives a local retraction
\(B\to R\) of the structural map \(R\to B\).
The ring \(B\) is complete, since it is finite local over
\(A\); hence its quotient \(R\) is complete. If
\(s\) is closed, \(\mathbb F_p[t]_{(g)}\) is countable
and its adic completion is uncountable, a contradiction.
Thus \(s\) is generic. All eligible local tests then
factor through \(\mathbb F_p(t)\), where \(P\) is
terminal. Uniqueness identifies \(B=\mathbb F_p(t)\).
It has one point, proving ordinary propagation.

For relative propagation, the unit and nilpotent cases are
represented over \(A\) by a finite local scheme, the point
or \(\alpha_{p,A}\). Local universality at its closed
point identifies a proposed finite local model with that
scheme; it is universal at every point. It remains to show
that the premise is impossible when \(t\in\mathfrak m_A\)
is not nilpotent. In that case minimality again identifies
the residue field with that of \(A\), and comparison on
all local Artinian quotients forces any finite complete
local model to be
\[
 (B,\xi)\simeq(A[z]/(z^p),z).
\]
Explicitly the two Artinian universal properties give inverse
compatible maps on the quotients, and completeness gives the
marked isomorphism.

Take \(R_0=A[w]_{(\mathfrak m_A,w)}\) and
\(R=R_0[\epsilon]/(\epsilon^2)\). The henselization
\(R_0^h\) contains the root
\[
 f^p-f=tw,\qquad f\equiv0\pmod t.
\]
It is not in \(R_0\). Reducing a hypothetical root
modulo a minimal prime of \(A\) avoiding \(t\)
would give a solution in
\(\operatorname{Frac}(A/\mathfrak q)(w)\).
The function \(tw\) has a pole of order one at infinity;
every pole of \(g^p-g\) has order divisible by \(p\).
This is impossible. Henselization commutes with this finite
nilpotent thickening, so
\(R^h=R_0^h[\epsilon]/(\epsilon^2)\).
The element \(\epsilon f\in P(R)\) is not in
\(\alpha_p(R)\), since equality would place its
\(\epsilon\)-coefficient in \(R_0\). The coefficient
comparison is valid because \(R_0\to R_0^h\) is
faithfully flat. This contradicts the asserted local
universality of \(A[z]/(z^p)\) on the local test \(R\).
Relative propagation follows.

For generic propagation, the generic local ring of an
irreducible Noetherian base is Artinian local, so \(t\)
is either invertible or nilpotent there. Clearing the
denominators in an inverse or a nilpotence equation gives
the same alternative on a dense open. Thus \(P\) is represented
there by the point or \(\alpha_p\). For a represented
functor, the stated universal property says precisely that
the induced local-ring map is an isomorphism. Such an
isomorphism for a locally finite-type morphism over a
Noetherian base spreads to an isomorphism on neighborhoods:
choose affine presentations, express their finitely many
generators in the inverse localized map, clear the finitely
many denominators and defining relations, and then clear
the finitely many identities for the two composites.
This proves the required propagation.

Finally put \(R=\mathbb F_p[t,\epsilon]/(\epsilon^p)\).
The sections \(0\) and \(\epsilon\) of \(P(R)\)
are distinct modulo \(t\), but agree on \(D(t)\).
That open is schematically dense, since multiplication by
\(t\) is injective in \(R\). If a separated scheme
represented \(P\), the closed equalizer of the two
corresponding maps would contain this schematically dense
open and would therefore be the whole scheme, a
contradiction. The restriction to \(t=0\) is visibly
\(\alpha_p\).
\end{proof}

\begin{theorem}[Adic effectivity without open local universality]
\label{c6functor:adic-counterexample}
For an \(\mathbb F_p[t]\)-algebra \(R\), set
\[
 H(R)=\{x\in R:x^p=0,\ x=tax\text{ for some }a\in R\}.
\]
This is an fpqc sheaf commuting with filtered colimits and
effective for every Noetherian complete separated pair
\((R,I)\). It has universal finite local Artinian models,
valuative uniqueness, and generic propagation. Over
\(\operatorname{Spec}\mathbb F_p[t]\) it has ordinary
propagation, but the local-universal locus of the zero
section is exactly \(\{(t)\}\). Over
\(A=\mathbb F_p[[t]]\), the zero section on
\(\operatorname{Spec}A\) is locally universal at the
closed point and fails to be so at the generic point.
Thus relative propagation fails.
\end{theorem}
\begin{proof}
The witness condition is \(x\in tRx\). A compatible
section after faithfully flat base change first descends
as an element \(x\in\alpha_p(R)\); faithful flatness
then detects the vanishing of its class in \(Rx/tRx\).
This proves descent of the witness condition and fpqc
descent. Its finite equations prove commutation with
filtered colimits. For completeness, it is a subgroup:
if \((1-ta)x=(1-tb)y=0\), the product
\((1-ta)(1-tb)=1-t(a+b-tab)\) kills \(x+y\).

Suppose \(R\) is Noetherian and complete and separated
for \(I\). Compatible \(x_n\in H(R/I^n)\) give
\(x\in R\) with \(x^p=0\) and
\(x\in(tx)+I^n\) for every \(n\).
Completeness puts \(I\) in the Jacobson radical, and
Krull intersection on \(R/(tx)\) gives
\(\bigcap_n((tx)+I^n)=(tx)\)
\citep[Tag~00IP]{Stacks}. Thus \(x\in tRx\).
No compatible choices of witnesses are needed.

On a local ring in which \(t\) is nonunit,
\(1-ta\) is a unit, so \(H\) has only zero.
Over a local Artinian base its whole restricted functor
is therefore the point if \(t\) is nilpotent, and
\(\alpha_p\) if \(t\) is invertible. This proves
the Artinian assertions. Valuative uniqueness follows
from reducedness, and the same dense-open alternative
and finite-presentation argument used above proves
generic propagation.

For ordinary propagation, a proposed finite complete
local model over the polynomial base again retracts
onto the local ring of its image by the zero test and
minimality of the residue field. The completeness and
countability argument excludes a closed image. At the
generic point \(K=\mathbb F_p(t)\), the functor is
\(\alpha_{p,K}\); local universality identifies the
model with \(K[z]/(z^p)\). It has one point, so
ordinary propagation holds.

At \((t)\), every eligible local test has only its
zero object, and the structural map to the local base
is unique. The residue field \(\mathbb F_p\) is minimal.
At any point \(s\in D(t)\), the eligible local test
\(\kappa(s)[\epsilon]/(\epsilon^p)\) instead has the
nonzero object \(\epsilon\), which cannot be the
pullback of zero. This proves the singleton assertion.
Exactly these tests at the closed and generic points
of \(\mathbb F_p[[t]]\) prove the last assertion.
\end{proof}

\subsection{Finite algebra descent in every rank}

For a ring map \(A\to S\), write
\(C^q=S^{\otimes_A(q+1)}\). Additive Amitsur
cohomology is the cohomology of this cosimplicial ring
with the alternating face differential. Its
\(\operatorname{GL}_r\) version is the pointed set of
invertible matrix descent cocycles modulo changes of
basis. The equalizer \(H^0(S/A)\) is a subring of \(S\).

\begin{theorem}[Finite algebra descent]
\label{c6descent:finite-amitsur}
Let \(A\) be Noetherian semilocal, let
\(\mathfrak m=\operatorname{Jac}(A)\), and let \(S\)
be a finite \(A\)-algebra. Put
\[
 A_n=A/\mathfrak m^{n+1},\quad
 S_n=S\otimes_A A_n,\quad
 B=H^0(S/A),\quad B^{(n)}=H^0(S_n/A_n).
\]
For any one fixed integer \(r\geq1\), the following
conditions are equivalent:
\begin{enumerate}
\item \(H^1(S_n/A_n,\mathbf G_a)=0\) for every \(n\);
\item \(H^1(S_n/A_n,\operatorname{GL}_r)=\{1\}\)
for every \(n\);
\item \(\operatorname{Spec}S_n\to\operatorname{Spec}B^{(n)}\)
is effective descent for all flat quasi-coherent modules
for every \(n\).
\end{enumerate}
If they hold, the matrix vanishing holds in every finite
rank, and
\[
 H^1(S/A,\mathbf G_a)=0,\qquad
 H^1(S/A,\operatorname{GL}_d)=\{1\}\quad(d\geq1).
\]
Moreover \(\operatorname{Spec}S\to\operatorname{Spec}B\)
is effective descent for finite flat modules. If \(A\)
is Artinian, it is effective descent for all flat
quasi-coherent modules, of arbitrary rank, and the same
is true after every flat \(B\)-scheme base change.
\end{theorem}

The Artinian additive--multiplicative equivalence and
arbitrary free-rank descent are already stated by
Grothendieck in FGA, Expos\'e~190, \S A.4(e), p.~314
\citep{C4FGA190}. The proof below also gives the fixed-rank
form, the uncompleted semilocal argument, and flat base change.

\begin{proof}
Replacing \(A\) by \(B\) does not change any tensor
power of \(S\): the additional balancing relations
\(b\otimes1=1\otimes b\) already hold in adjacent
factors. The inclusion \(B\subset S\) is finite and
integral, since \(B\) is a finite \(A\)-submodule of
\(S\), and hence is surjective on spectra.

We first work over an Artinian local \((A,\mathfrak m,k)\),
discarding the vacuous case \(S=0\). Write
\(C_n^q=C^q/\mathfrak m^{n+1}C^q\).
At level zero the nonzero \(k\)-algebra \(S_0\)
is faithfully flat. Its additive and multiplicative
Amitsur cohomology in degree one vanishes, and descent
data on free modules, of any rank, are trivialized by
vector-space descent.

Here is an explicit induction comparing the additive and
multiplicative assertions. For \(n\geq1\), the kernel
\(J_n^\bullet\) of \(C_n^\bullet\to C_{n-1}^\bullet\)
is square-zero and is killed by \(\mathfrak m\).
The sequence of units is surjective in every degree,
and \(1+J_n^\bullet\) is its additive complex.
If degree-one cohomology vanishes at level \(n-1\),
the two degree-one groups at level \(n\) are the
cokernels of the respective connecting maps into
\(H^1(J_n^\bullet)\).
Their images agree. In fact every invariant element
\(b\in H^0(C_{n-1}^\bullet)\) has scalar residue
\(\bar b\in k\). Subtract a lift \(c\in A\) of
that residue and replace it by the invariant unit
\(u=1+b-c\). For a lift of \(u\), its multiplicative
boundary is its additive boundary divided by an element
congruent to one modulo \(\mathfrak m\); it therefore
equals the additive boundary of \(b\) in
\(J_n^\bullet\). Conversely, normalize an invariant
unit by a scalar lift of its nonzero residue to get a
unit congruent to one; the same calculation expresses
its boundary as an additive boundary. Thus additive
and multiplicative vanishing on all levels are equivalent.

Vanishing for any fixed positive matrix size implies
multiplicative vanishing on each level. Given a scalar
cocycle, first trivialize its residue over \(k\), so
it is congruent to one modulo \(\mathfrak m\).
Apply the matrix hypothesis to its scalar matrix of
size \(r\). The trivializing matrix reduces to an
invariant matrix over \(k\); normalize by a lift of
that matrix so that it reduces to the identity.
Its first diagonal entry is a unit and is itself a
scalar trivialization. This proves the implication
from condition~(2) to condition~(1).

Conversely suppose additive vanishing holds on every
level. Let \(g\) be a descent cocycle on a free
\(S\)-module with an arbitrary basis set. Matrices and
their inverses are column-finite. Lift a trivialization
of its residue and its inverse entry by entry. Their
products are the identity modulo a nilpotent ideal;
finite geometric sums correct them to an invertible
matrix, even for an infinite basis set. Normalize so
\(g=1+X\), with \(X\in\mathfrak m C^1\).
If \(X\in\mathfrak m^q C^1\), its image modulo
\(\mathfrak m^{q+1}\) is an additive cocycle in
each entry. Additive vanishing supplies primitives
\(Y\), chosen zero whenever the entry is zero, so
they form a column-finite matrix. Their residues are
invariant over \(k\); subtracting scalar lifts makes
\(Y\in\mathfrak m S\). Choose the sign so that
\(X+Y_1-Y_2=0\) modulo \(\mathfrak m^{q+1}\).
Then \(h=1+Y\) is invertible and
\[
 h_1g-h_2=X+Y_1-Y_2+Y_1X
 \equiv0\pmod{\mathfrak m^{q+1}}.
\]
The last product vanishes to that order since
\(Y\in\mathfrak m\). Iterating terminates by
nilpotence and trivializes \(g\). Applying the argument
at each quotient proves matrix vanishing in all ranks.

We pass from free modules to arbitrary flat modules.
A flat module over an Artinian local ring is free in
arbitrary rank: lift a residue-field basis to a free
module mapping onto it, use nilpotent Nakayama for
surjectivity, and use flatness and nilpotent Nakayama
again on the kernel. A finite Artinian algebra is a
finite product of local rings. A descent datum forces
the free ranks on all factors over one equalizer
component to agree: tensor their residue fields over
the residue field downstairs, then pass to a field
quotient. The two vector-space dimensions agree there.
For the present local base the equalizer is local with
residue field \(k\): an invariant element has scalar
residue in \(S_0\); zero residue makes it nilpotent,
and nonzero residue makes it a unit with invariant
inverse. Thus the descended module is free over this
equalizer. Compatible maps are column-finite matrices
whose entries belong to the equalizer. We have proved
full faithfulness and effectiveness for arbitrary flat
modules. Conversely effectiveness trivializes any
finite-rank datum, since the descended flat module is
free over each local Artinian equalizer component.
Decomposing an Artinian base into its local factors
proves all three equivalences in the theorem.

Return to Noetherian semilocal \(A\). For an additive
cocycle \(x\in C^1\), the quotient hypotheses put
its class in \(C^1/dC^0\) in every power of
\(\mathfrak m\). This is a finite \(A\)-module,
so Krull intersection makes the class zero.
For a matrix cocycle \(g\in\operatorname{GL}_d(C^1)\),
consider the \(A\)-linear map between finite modules
\[
 T:M_d(S)\longrightarrow M_d(C^1),\qquad
 T(h)=h_2-h_1g.
\]
Artin--Rees supplies \(c\) such that
\[
 \operatorname{im}(T)\cap
 \mathfrak m^{c+1}M_d(C^1)
 \subset\mathfrak m\operatorname{im}(T).
\]
A quotient trivialization to sufficiently high order
lifts to \(h\) with \(T(h)\) in this intersection.
Write \(T(h)=T(w)\), with
\(w\in\mathfrak m M_d(S)\). Then \(h-w\) is
an exact trivialization and is invertible: its residue
is invertible and \(\mathfrak m S\subset
\operatorname{Jac}(S)\). This proves the two global
cohomology assertions without completing \(A\).

A finite flat \(S\)-module is finite projective, and
its finitely many rank strata are clopen. A descent
datum makes each stratum saturated over
\(\operatorname{Spec}B\). The finite surjection on
spectra is closed, so its saturated clopen subsets
descend to clopen subsets downstairs. On each such
stratum the finite projective module is free of
constant rank over the semilocal ring \(S\).
The matrix vanishing just proved trivializes the datum;
compatible morphisms again have entries in \(B\).
This proves finite-flat effectiveness over \(B\).

Finally let \(A\) be Artinian and let \(B\to R\)
be flat. A flat \(S\otimes_B R\)-module \(M\)
with descent datum is flat over \(S\), and descends
to a flat \(B\)-module \(N\). Full faithfulness
descends the \(R\)-action and all its identities,
so \(N\) becomes an \(R\)-module. On a local
factor of \(B\), let \(\mathfrak n\) be its
maximal ideal, \(k=B/\mathfrak n\), and
\(R_0=R/\mathfrak nR\). The map
\(R_0\to(S/\mathfrak nS)\otimes_kR_0\) is
faithfully flat. The reduction of \(M\) is flat
over its target, so \(N/\mathfrak nN\) is flat
over \(R_0\). Moreover a free \(B\)-resolution
of \(k\) stays a resolution after tensoring with
the flat \(B\)-algebra \(R\), giving
\[
 \operatorname{Tor}_i^R(R_0,N)
 =\operatorname{Tor}_i^B(k,N)=0\qquad(i>0).
\]
The nilpotent flatness criterion
\citep[Tag~051C]{Stacks} for the ideal
\(\mathfrak nR\) now proves \(R\)-flatness.
There is no rank or finite-generation restriction.
Full faithfulness and Zariski gluing give the same
conclusion for every flat \(B\)-scheme base change.
\end{proof}

\space
\setcounter{chapter}{6}
\providecommand{\Tor}{\operatorname{Tor}}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Exal}{\operatorname{Exal}}
\providecommand{\Der}{\operatorname{Der}}
\providecommand{\m}{\mathfrak m}
\providecommand{\n}{\mathfrak n}
\providecommand{\aI}{\mathfrak a}

\chapter{Infinitesimal lifting and divided powers}
\label{ch:infinitesimal-lifting}
\section{Continuous algebra lifts}
\emph{Methods: linear compactness, closed powers, continuous Ext,
Artin--Rees flags and square-zero obstruction matrices.}

All topological rings here have linear topologies with open ideals as a
basis. Formal smoothness means continuous lifting to discrete test
algebras across square-zero ideals, equivalently across nilpotent ideals
\citep[$0_{\mathrm{IV}}$, 19.3.1 and 19.4.3]{ega}.
The theorem restores the conclusion at the exact pro-Artinian scope of
the withdrawn EGA assertion. It neither supplies a countable open-ideal
basis nor assumes finite residue fields. The original source is Deligne's
letter of 17 October 1966, cote~23, scans~60--65 \citep{letter}.

\begin{theorem}[The withdrawn EGA lifting theorem]\label{theorem-deligne-artinian}
Let $B$ be a formally smooth topological $A$-algebra in which the square of each open ideal is open. Let $C$ be a topological $A$-algebra with a directed basis of open ideals $U$ for which $C/U$ is Artinian and $C\cong\varprojlim_U C/U$ as topological rings. Suppose $J$ is a closed ideal of $C$ whose image in each $C/U$ is nilpotent. Every continuous $A$-algebra map $B\to C/J$ lifts to a continuous $A$-algebra map $B\to C$.
\end{theorem}

\begin{remark}[The withdrawn argument]\label{rem:ega-withdrawal}
The nonlinear compactness argument in EGA $0_{\mathrm{IV}}$, 19.3.12,
pp.~85--86, does not justify the lifting assertion. Deligne identified
the defect on scan~60 of his letter, and Erratum~8 in EGA~IV$_4$,
p.~347, withdraws that proposition. The continuous lifting assertion
with the pro-Artinian hypotheses in Theorem~\ref{theorem-deligne-artinian}
is nevertheless true.
\end{remark}
The original statement, the invalid argument and its published withdrawal
are separate historical facts \citep{ega,errata,letter}. The following
example exhibits the failed nonlinear inference; the subsequent proof
uses affine equations only at square-zero stages.
\begin{example}\label{example-deligne-nonlinear}
Over a field of characteristic different from two, evaluate $k[x]$ at $0$ and at $t$ in $k[t]/(t^3)$. Both maps lift evaluation at zero modulo $(t)$. Their pointwise midpoint has values $t/2$ and $t^2/2$ on $x$ and $x^2$, so fails multiplicativity. Deligne's stronger obstruction on scan 60 is valid over any infinite field $k$: impose $(x-a)y_a=1$ for every $a\in k$. Any finite set of these equations is solved by avoiding finitely many values of $x$. A simultaneous solution contradicts the equation at $a=x$. This is the step that prevents direct use of linear compactness at a general nilpotent level.
\end{example}

\begin{proposition}[Artinian-module affine compactness]\label{prop:artinian-affine-compactness}
Let $R$ be a ring and let $M_i$ be Artinian $R$-modules, each discrete.
In $\prod_i M_i$, every family of closed cosets of submodules with the
finite-intersection property has nonempty intersection. Consequently,
a family of affine linear equations in finitely many coordinates at a
time has a simultaneous solution whenever every finite subfamily does.
\end{proposition}

\begin{proof}
This is the linear compactness of Artinian modules and their products
\citep[Definition~1 and Lemma~3(i),(iv)]{bergman}. Here is the full product
argument. Extend partial coordinate assignments by inclusion, retaining
the condition that each finite set of assigned values is simultaneously
compatible with each finite family of the prescribed cosets. Unions of
chains retain this property, so choose a maximal assignment by Zorn's lemma.
If coordinate $j$ is missing, project the solution sets for all finite
requirements to $M_j$. They are nonempty cosets with the finite-intersection
property. The descending chain condition gives a minimal underlying
submodule among their finite intersections. The corresponding coset is
unchanged when intersected with any further member, and any one of its
points therefore extends the partial assignment. This contradicts
maximality. Every coordinate is assigned. Each finite coordinate projection
of the tuple is realized in each original coset; closedness puts the tuple
in that coset itself. Finally, an affine equation involving finitely many
discrete coordinates defines a closed coset when soluble, proving the
stated consequence.
\end{proof}
\begin{lemma}\label{lemma-deligne-closed}
For $C$ as in Theorem~\ref{theorem-deligne-artinian} and $D$ a closed ideal, the canonical map $C/D\to\varprojlim_U C/(D+U)$ is a topological isomorphism.

\end{lemma}

\begin{proof}
Given compatible elements in the right hand side, choose variables $c_U\in C/U$. Prescribing their reductions and requiring compatibility are affine $C$-linear equations. At finitely many indices choose a common refinement $V$, lift the prescribed value at $V$ to $C$, and reduce it at the indices in question. The preceding compactness result gives compatible $c_U$, hence an element of $C$. Injectivity is $D=\bigcap_U(D+U)$, and the coordinate kernels are the images of the $U$ in $C/D$, a neighborhood basis.
\end{proof}
\begin{proposition}[The square-zero lifting step]\label{prop:square-zero-proartinian}
Under the topological hypotheses of Theorem~\ref{theorem-deligne-artinian},
assume $J^2=0$. Every continuous $A$-algebra map $B\to C/J$ has a
continuous $A$-algebra lift to $C$.
\end{proposition}

\begin{proof}

Suppose first $J^2=0$. Put $C_U=C/U$, $J_U=(J+U)/U$, and write $u_U:B\to C_U/J_U$ for the given map at $U$. Formal smoothness gives a continuous $A$-algebra lift $w_U^0:B\to C_U$ for each $U$. Write a candidate lift as $w_U^0+d_U$, where each value $d_U(b)$ belongs to $J_U$. Additivity, the vanishing of $d_U$ on scalars, and
\[
 d_U(bb')=w_U^0(b)d_U(b')+w_U^0(b')d_U(b)
\]
are exactly the conditions that the candidate be an $A$-algebra map. For $V\subset U$, require its value at $V$ to project to its value at $U$. These are affine $C$-linear equations in variables indexed by pairs $(U,b)$. The $C$-modules $J_U$ are Artinian, and multiplication by any fixed element of $C_U$ is $C$-linear. For finitely many equations, project a single lift at a common refinement to all indices that occur. Thus compactness provides compatible lifts $w_U$. The ideal $\ker u_U$ is open and its square is killed by $w_U$. Consequently $w_U$ is continuous and the $w_U$ determine a continuous map into $C$. Its reduction equals $u$ by Lemma~\ref{lemma-deligne-closed}.

\end{proof}
\begin{lemma}[The tower of closed powers]\label{lem:closed-power-tower}
Let $C$ be complete with its directed system of discrete Artinian
open-ideal quotients, and let $J$ be closed with nilpotent image in each
quotient. Put $D_n=\overline{J^n}$. Then $D_1=J$, the $D_n$ tend to zero,
$D_n^2\subseteq D_{n+1}$, every $C/D_n$ is complete in its quotient
topology, and $C\simeq\varprojlim_n C/D_n$ topologically. The ideals
$D_n$ are not required to be open.
\end{lemma}

\begin{proof}
Put $D_n=\overline{J^n}$.
 Reduction modulo an open $U$ identifies the images of $D_n$ and $J^n$. It follows upon intersection over $U$ that $D_n^2\subset\overline{J^{2n}}\subset D_{n+1}$. Given $U$, some $D_n$ lies inside $U$. We claim $C\simeq\varprojlim_n C/D_n$, with quotient topologies. The intersection of the $D_n$ is zero. For a compatible sequence choose representatives $c_n\in C$. Their values are eventually constant in every $C/U$, so they converge to $c\in C$. For each fixed $n$ the tail lies in the closed coset $c_n+D_n$, hence so does $c$. The topology agrees since for $D_n\subset U$ the inverse image of $U/D_n$ is $U$.

Completeness of each quotient follows from Lemma~\ref{lemma-deligne-closed}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-deligne-artinian}]
By Lemma~\ref{lem:closed-power-tower}, $D_1=J$ and every $C/D_n$ satisfies the completeness hypothesis by Lemma~\ref{lemma-deligne-closed}. The kernel of $C/D_{n+1}\to C/D_n$ is closed and square-zero. Starting with $u$, the first part constructs a compatible sequence of continuous lifts. The isomorphism just proved gives the desired $B\to C$.

\end{proof}
\section{Formal projectivity and descent}
The last page of Deligne's letter tests the same lifting principle first on modules and then on square-zero extensions of algebras. For a linearly topologized $A$-module $M$, formal projectivity means that continuous linear maps to a quotient of a discrete module lift along surjections in the category tested in EGA $0_{\rm IV}$, 19.2.1: the discrete modules are annihilated by an open ideal of $A$.

\paragraph{The continuous Ext criterion.}
Over a discrete ring $R$, let $(V_i)$ be a decreasing directed basis of open submodules of $M$. Then $M$ is formally projective precisely when $\varinjlim_i\Ext_R^1(M/V_i,L)=0$ for every $R$-module $L$.

\begin{proof}
The degree-zero functor of this system is continuous $\Hom_R(M,-)$ with discrete target. Filtered colimits preserve exactness of the long exact Ext sequences. Vanishing in degree one implies the lifting condition. Conversely embed $L$ into an injective module $P$ and apply the long exact sequence to $L\to P\to P/L$. Continuous maps to $P/L$ lift by hypothesis, and the degree-one group for $P$ is zero. Hence it is zero for $L$.
\end{proof}

\begin{proposition}\label{proposition-deligne-strict}
Let $(A,\m,k)\to(B,\n)$ be a local homomorphism of Noetherian local rings, and $M$ a finite $B$-module with its $\n$-adic topology. Give $A$ the $\m$-adic topology. Then $M$ is formally projective over $A$ precisely when it is $A$-flat. In this case, for each $q\ge r\ge1$ there is an open $A$-submodule $W$ with $\m^qM\subset W\subset\n^rM$ and $M/W$ free over $A/\m^q$. In particular it is strictly formally projective in the sense of EGA $0_{\rm IV}$, 19.2.3.
\end{proposition}

\begin{proof}
For each $s$, let $A_s=A/\m^s$, $B_s=B/\m^sB$, $M_s=M/\m^sM$. Maps to $A_s$-modules factor continuously through $M_s$ exactly when the originals are continuous. Thus formal projectivity is equivalent to that of all $M_s$ over $A_s$. Flatness likewise can be tested on these modules by the local criterion, \cite[Tag 0523]{Stacks}; the maximal ideal of $B$ contains $\m B$. Reduce to $A$ Artinian. Write $X_j=M/\n^jM$.

This is the extension criterion of EGA $0_{\rm IV}$, 19.2.2, written using Yoneda $\operatorname{Ext}$: an extension class vanishes after a later open quotient exactly when that quotient lifts through its middle term \cite[19.2.2]{EGAIVone}.
By the continuous Ext criterion above, formal projectivity is the vanishing of the colimits of $\Ext^1_A(X_j,L)$. As $\m$ is nilpotent, the finite filtration of $L$ by powers of $\m$ shows that one need test only vector spaces $L$ over $k$. For these, apply exact $\Hom_k(-,L)$ to a free resolution tensored with $k$ to obtain
\[
 \Ext^1_A(X_j,L)=\Hom_k(\Tor^A_1(X_j,k),L).
\]
The colimits vanish for all $L$ precisely when the system of the Tor groups is pro-zero: take $L$ equal to the group at a fixed stage and use its identity map. A finite-in-each-degree free resolution of $k$, tensored with $M$, is a complex of finite $B$-modules. The Artin--Rees homology comparison over $B$ \cite[Tag 0EGU]{Stacks} identifies the pro-system in question with $\{H/\n^jH\}_j$, for $H=\Tor^A_1(M,k)$. The latter is pro-zero precisely when $H=0$, by surjectivity of transitions and Nakayama. The local flatness criterion \cite[Tag 00MK]{Stacks} gives the equivalence.

For the strict form fix $q\ge r$ and work with $R=A_q$, $N=M_q$ and the ideal $\mathfrak t=\n B_q$. Denote the maximal ideal of $R$ by $\mathfrak b$. Choose $h$ with $\mathfrak b^h=0$. Artin--Rees for the submodule $\mathfrak bN$ of the finite $B_q$-module $N$ gives $c\ge1$ such that
\[
 \mathfrak t^jN\cap\mathfrak bN\subset\mathfrak b\mathfrak t^{j-c}N
 \qquad(j\ge c).
\]
For $0\le i\le h$ put $j_i=r+(h-i)c$ and let $V_i$ be the image of $\mathfrak t^{j_i}N$ in $N/\mathfrak bN$. These spaces form an increasing flag. Choose an adapted basis of $N/\mathfrak bN$. Lift a basis element in $V_h$ into $\mathfrak t^{j_i}N$ at the first index $i$ where it occurs, and lift the rest arbitrarily. By flatness and nilpotence these elements form an $R$-basis of $N$ \cite[Tag 051F]{Stacks}. Let $G$ be the span of lifts belonging to $V_h$, and $\pi:N\to N/G$. For $i<h$, subtract from $z\in\mathfrak t^{j_i}N$ a combination of the adapted lifts in $\mathfrak t^{j_i}N$ having the same residue. The difference belongs to $\mathfrak b\mathfrak t^{j_{i+1}}N$ by Artin--Rees. Thus $\pi(\mathfrak t^{j_i}N)\subset\mathfrak b\pi(\mathfrak t^{j_{i+1}}N)$. Iteration gives $\mathfrak t^{j_0}N\subset G$. Since $G\subset\mathfrak t^rN$ and $N/G$ is free, its inverse image $W$ in $M$ has the desired properties; here $\m^qM\subset\n^rM$ by locality.
\end{proof}

\subsection{A direct proof by prescribed quotients and ideal tensors}
\label{sec:c2-direct-formal-projectivity}
The equivalence in Proposition~\ref{proposition-deligne-strict} also
admits the following direct proof. It uses an arbitrary residue basis
and the ideal criterion for flatness, and retains the prescribed
exponents in the quotient construction.

Keep the hypotheses and the two topologies of that proposition.
Write \(\mathrm{(FP)}\) for formal projectivity and \(\mathrm{(F)}\)
for \(A\)-flatness. Write \(\mathrm{(S)}\) for the requirement that,
for every \(q\ge r\ge1\), an open \(A\)-submodule \(W\) satisfy
\[
 \mathfrak m^qM\subseteq W\subseteq\mathfrak n^rM,\qquad
 M/W\ \text{free over }A/\mathfrak m^q.
\]
No finiteness of the free rank is imposed. The submodule \(W\)
need not be stable under \(B\). Formal projectivity has exactly
the common-open-ideal discrete-target meaning given before
Proposition~\ref{proposition-deligne-strict}.

\subsection{From formal projectivity to a quotient at the prescribed level}
\begin{proof}[Proof of \(\mathrm{(FP)}\Rightarrow\mathrm{(S)}\)]
We assume \(\mathrm{(FP)}\) and fix the given integers \(q\ge r\ge1\). We put
\[
R=A/\mathfrak m^q,\qquad
\mathfrak a=\mathfrak m/\mathfrak m^q,\qquad
Q=M/\mathfrak n^rM.
\]
Locality gives \(\mathfrak m^qM\subseteq\mathfrak n^qM\subseteq\mathfrak n^rM\), so \(Q\) is an \(R\)-module.

We choose a basis \(E\) of \(Q/\mathfrak aQ\) over \(A/\mathfrak m\), lift its members to \(Q\), and form
\[
\pi:P=R^{(E)}\longrightarrow Q.
\]
The reduction of \(\pi\) modulo \(\mathfrak a\) is an isomorphism. Its cokernel \(D\) satisfies \(D=\mathfrak aD\), and \(\mathfrak a^q=0\), so \(D=\mathfrak a^qD=0\). Thus \(\pi\) is surjective even when \(E\) is infinite.

We apply formal projectivity to the continuous quotient map \(f:M\to Q\). We obtain a continuous lift \(g:M\to P\) with \(\pi g=f\). Since \(P/\mathfrak aP\to Q/\mathfrak aQ\) is an isomorphism, the map \(M\to P/\mathfrak aP\) is onto. Therefore
\[
P=g(M)+\mathfrak aP.
\]
Nilpotence applied to \(P/g(M)\) shows that \(g\) is onto. We set \(W=\ker g\). Continuity makes \(W\) open; the target \(P\) is annihilated by \(\mathfrak m^q\); and \(\pi g=f\) gives \(W\subseteq\mathfrak n^rM\). Hence
\[
\mathfrak m^qM\subseteq W\subseteq\mathfrak n^rM,\qquad
M/W\cong R^{(E)}.
\]
We have proved \(\mathrm{(S)}\) without altering the specified pair.
\end{proof}

\subsection{From the precise quotients to flatness}
\begin{proof}[Proof of \(\mathrm{(S)}\Rightarrow\mathrm{(F)}\)]
We assume \(\mathrm{(S)}\). By the ideal criterion for flatness \cite[Tag 00HD]{Stacks}, it suffices to prove that \(I\otimes_A M\to M\) is injective for every ideal \(I\subseteq A\); here every ideal is finitely generated because \(A\) is Noetherian. We use the precise form in Stacks, Lemma 10.39.5, Tag 00HD. \footnote{The Stacks Project Authors, \emph{The Stacks Project}, Lemma 10.39.5, Tag 00HD, the criterion for flatness by ideal tensors. \url{https://stacks.math.columbia.edu/tag/00HD}.}

We put \(T=I\otimes_A M\), with its \(B\)-action on the second factor, and fix \(z\in\ker(T\to M)\). The module \(T\) is finite over \(B\): tensors of finite generating families of \(I\) over \(A\) and of \(M\) over \(B\) generate it over \(B\).

Artin--Rees for \(I\subseteq A\), with the ideal \(\mathfrak m\), gives \(c\ge0\) such that
\[
I\cap\mathfrak m^j\subseteq\mathfrak m^{j-c}I
\qquad(j\ge c).
\]
We use Artin--Rees, Stacks, Lemma 10.51.2, Tag 00IN, in this application and in the construction below. \footnote{The Stacks Project Authors, \emph{The Stacks Project}, Lemma 10.51.2, Tag 00IN, Artin--Rees. \url{https://stacks.math.columbia.edu/tag/00IN}.}

For any \(r\ge1\), we choose \(q=r+c\). We apply \(\mathrm{(S)}\) to obtain \(F=M/W\), free over \(R=A/\mathfrak m^q\), with \(W\subseteq\mathfrak n^rM\). Freeness gives
\[
\ker(I\otimes_A F\longrightarrow F)
=
\operatorname{im}\bigl((I\cap\mathfrak m^q)\otimes_A F
\longrightarrow I\otimes_A F\bigr).
\]
Indeed, on one free summand we have the map
\[
I/\mathfrak m^qI\longrightarrow A/\mathfrak m^q
\]
with kernel \((I\cap\mathfrak m^q)/\mathfrak m^qI\), and tensor products commute with direct sums.

The image of \(z\) in \(I\otimes_A F\) belongs to that kernel. We lift a tensor preimage from \(F\) to \(M\), which is possible by right exactness. The remaining difference comes from \(I\otimes_A W\). Consequently
\[
z\in
\operatorname{im}\bigl((I\cap\mathfrak m^q)\otimes_A M\bigr)
+
\operatorname{im}(I\otimes_A W)
\subseteq\mathfrak n^rT.
\]
For the first inclusion into \(\mathfrak n^rT\), we use
\[
I\cap\mathfrak m^q\subseteq\mathfrak m^{q-c}I=\mathfrak m^rI.
\]
For the second, we write each \(w\in W\subseteq\mathfrak n^rM\) as a finite sum \(\sum b_jx_j\), with \(b_j\in\mathfrak n^r\), and use
\[
i\otimes w=\sum b_j(i\otimes x_j).
\]
We do not equip \(W\) or \(F\) with a \(B\)-module structure.

Since \(r\) was arbitrary, \(z\in\bigcap_{r\ge1}\mathfrak n^rT=0\). We use the local finite-module separation theorem, Stacks, Lemma 10.51.5, Tag 00IQ, for this intersection. \footnote{The Stacks Project Authors, \emph{The Stacks Project}, Lemma 10.51.5, Tag 00IQ, intersection of ideal powers in finite modules and its local consequence. \url{https://stacks.math.columbia.edu/tag/00IQ}.} The ideal criterion now proves \(\mathrm{(F)}\).
\end{proof}

\subsection{From flatness to the precise open free quotients}
\begin{lemma}[Prescribed open free quotients]
\label{construction:prescribed-free-quotients}
Under the hypotheses of Proposition~\ref{proposition-deligne-strict}, if \(M\) is flat over \(A\), then for every prescribed pair \(q\ge r\ge1\) there is an open \(A\)-submodule \(W\) such that
\[
\mathfrak m^qM\subseteq W\subseteq\mathfrak n^rM
\quad\text{and}\quad
M/W\text{ is free over }A/\mathfrak m^q.
\]
No finiteness of the free rank is required.
\end{lemma}
\begin{proof}
We assume \(\mathrm{(F)}\) and fix the prescribed \(q\ge r\ge1\). We set
\[
R=A/\mathfrak m^q,\quad
C=B/\mathfrak m^qB,\quad
N=M/\mathfrak m^qM,
\]
and write
\[
\mathfrak a=\mathfrak m/\mathfrak m^q,\qquad
\mathfrak p=\mathfrak n/\mathfrak m^qB.
\]
The module \(N\) is finite over the Noetherian local ring \(C\). It is flat over \(R\): for an \(R\)-module \(X\), we have \(X\otimes_RN\cong X\otimes_AM\), so tensoring with \(N\) preserves injections of \(R\)-modules. We also have \(\mathfrak a^q=0\).

We use the arbitrary-rank basis lemma, Lemma~\ref{known-nilpotent-basis-lifting}, with its arbitrary indexing set.

We apply Artin--Rees to the finite \(C\)-module \(N\) and its \(C\)-submodule \(\mathfrak aN\). We choose \(c\ge1\) with
\[
\mathfrak p^jN\cap\mathfrak aN
\subseteq\mathfrak a\mathfrak p^{j-c}N
\qquad(j\ge c).
\]
For \(0\le i\le q\), we put \(r_i=r+ic\) and
\[
V=N/\mathfrak aN,\qquad
U_i=(\mathfrak p^{r_i}N+\mathfrak aN)/\mathfrak aN.
\]
We obtain a finite descending flag
\[
U_q\subseteq U_{q-1}\subseteq\cdots\subseteq U_0\subseteq V.
\]
Starting with a basis of \(U_q\), we extend successively to bases of \(U_{q-1},\ldots,U_0,V\). We denote the resulting nested basis sets by
\[
E_q\subseteq E_{q-1}\subseteq\cdots\subseteq E_0\subseteq E.
\]
For \(e\in E_0\), let \(d(e)\) be the largest index with \(e\in E_{d(e)}\). We lift \(e\) to \(x_e\in\mathfrak p^{r_{d(e)}}N\). We lift the basis vectors outside \(E_0\) arbitrarily. Then, whenever \(e\in E_i\), we have \(x_e\in\mathfrak p^{r_i}N\).

By Lemma~\ref{known-nilpotent-basis-lifting}, the family \((x_e)_{e\in E}\) is an \(R\)-basis of \(N\). We define
\[
K=\bigoplus_{e\in E_0}Rx_e.
\]
Thus \(K\) is a direct summand of \(N\), \(N/K\) is free over \(R\), and \(K\subseteq\mathfrak p^rN\).

We must prove openness. For \(1\le i\le q\) and \(x\in\mathfrak p^{r_i}N\), we express its residue in the basis \(E_i\). We lift the finitely many coefficients to \(R\), obtaining \(y\in K\cap\mathfrak p^{r_i}N\) with the same residue. Therefore
\[
x-y\in\mathfrak p^{r_i}N\cap\mathfrak aN
\subseteq\mathfrak a\mathfrak p^{r_{i-1}}N,
\]
and hence
\[
\mathfrak p^{r_i}N\subseteq K+\mathfrak a\mathfrak p^{r_{i-1}}N.
\]
Iterating exactly \(q\) times and using \(\mathfrak aK\subseteq K\), we obtain
\[
\mathfrak p^{r_q}N\subseteq K+\mathfrak a^q\mathfrak p^rN=K.
\]

We take \(W\) to be the inverse image of \(K\) in \(M\). Then \(\mathfrak m^qM\subseteq W\) and \(\mathfrak n^{r_q}M\subseteq W\), so \(W\) is open. Moreover,
\[
W\subseteq\mathfrak n^rM+\mathfrak m^qM=\mathfrak n^rM,
\]
because \(\mathfrak m^qM\subseteq\mathfrak n^qM\subseteq\mathfrak n^rM\). Finally,
\[
M/W\cong N/K
\]
is free over the original \(A/\mathfrak m^q\). We have enlarged only the exponent witnessing openness, not the prescribed base exponent \(q\).

We may reverse the finite flag and use exponents \(j_i=r+(h-i)c\), where \(\mathfrak a^h=0\). The quotient map then satisfies
\[
\pi(\mathfrak p^{j_i}N)\subseteq\mathfrak a\,\pi(\mathfrak p^{j_{i+1}}N).
\]
This is the same construction with the indices reversed, rather than an additional method.
\end{proof}

\subsection{From free quotients to continuous lifts and strictness}
\begin{proof}[Proof of \(\mathrm{(S)}\Rightarrow\mathrm{(FP)}\) and of strictness]
We assume \(\mathrm{(S)}\). Given an open ideal \(J\), a surjection \(P\to Q\) of discrete \(A/J\)-modules and a continuous map \(f:M\to Q\), we choose \(r\ge1\) such that \(\mathfrak n^rM\subseteq\ker f\). We then choose \(q\ge r\) with \(\mathfrak m^q\subseteq J\). The quotient in \(\mathrm{(S)}\) has kernel
\[
W\subseteq\mathfrak n^rM\subseteq\ker f.
\]
Thus \(f\) factors through a free \(A/\mathfrak m^q\)-module \(M/W\). We lift the images of its basis elements along \(P\to Q\) and extend linearly. The resulting lift from \(M\) is continuous because its kernel contains the open submodule \(W\).

For strictness, we choose one quotient for each diagonal pair \(q=r\). Given an open ideal \(J\) and an open submodule \(U\), we can choose \(r\) large enough that \(\mathfrak m^r\subseteq J\) and \(\mathfrak n^rM\subseteq U\); then \(W_r\subseteq U\). The two families are therefore simultaneously cofinal, exactly as required in EGA 19.2.3.

We have completed the direct proof of Proposition~\ref{proposition-deligne-strict}.
\end{proof}

For the descent question let $A\to B$ be a continuous map of linearly topologized rings. Give $A'$ the topology defined by $JA'$ for open ideals $J$ of $A$, and give $B'=B\otimes_A A'$ its tensor product topology. Its open ideals $KB'$ for open ideals $K$ of $B$ form a basis: for each $K$ continuity supplies an open $J$ with $JB\subset K$.

\begin{proposition}[Descent of formal smoothness]\label{proposition-deligne-descent}
Assume that $B'$ is formally smooth over $A'$ and that either of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The unit $A\to A'$ admits an $A$-linear retraction.
\item The map $A\to A'$ is faithfully flat. Among the pairs $(J,K)$ of open ideals with $JB\subset K$ there is a cofinal system for which $B/K$ is a finitely presented $A/J$-algebra.
\end{enumerate}
Then $B$ is formally smooth over $A$. Cases \textup{(i)} and \textup{(ii)} include, respectively, a finite projective faithfully flat base change, and finite-type quotients over Noetherian quotient bases.
\end{proposition}
\begin{proof}
In (i) choose a module decomposition $A'=A\oplus H$ with first summand given by the unit. Consider a discrete square-zero test $E\to E/L$ for $B/A$. After tensoring with $A'$ the kernel of the induced surjection is $L'=\operatorname{im}(L\otimes_A A'\to E\otimes_A A')$, still square-zero. The base change of the prescribed map is continuous since it kills $KB'$ whenever the original kills $K$; the coefficient map is continuous for the same reason. Choose a lift from $B'$ and restrict to $B$. Its image lies in $E+L'=E\oplus H_L$, with $H_L=\operatorname{im}(L\otimes_A H\to E\otimes_A H)$. The $E$-submodule $H_L$ is an ideal of this subring since $(L')^2=0$. Quotienting by it gives the desired continuous lift into $E$. This is the argument of \cite[Tag 07EH]{Stacks}, with open ideals replacing powers of an ideal. If $A'$ is finite projective faithfully flat, the evaluations $\phi(1)$ for $\phi\in\Hom_A(A',A)$ generate $A$. Indeed locally a finite free basis computes these evaluations as the coordinates of $1$, which cannot all vanish at a residue field since every fiber is a nonzero unital algebra. A finite linear combination therefore gives a retraction.

In (ii) take the same test with map $u:B\to E/L$. Flatness identifies the kernel after base change with $L'=L\otimes_A A'$. A continuous lifted map from $B'$ kills $K'B'$ for some open ideal $K'$ of $B$. Choose a pair $(J,K)$ as in (ii), small enough that $K\subset K'\cap\ker u$ and that $J$ annihilates $E$ via its structure map; the latter kernel is open because $E$ is discrete. Set $R=A/J$, $S=B/K$, $R'=A'/JA'$. The resulting problem is a lift of $S\to E/L$ over $R$, with a solution after tensoring with the faithfully flat $R'$.

Write $S=R[Z_1,\ldots,Z_d]/(F_1,\ldots,F_b)$ and choose any lifts $z_i\in E$ of the images of $Z_i$. Their discrepancies $w_j=F_j(z)$ lie in $L$. Changing $z_i$ by $v_i\in L$ changes the vector $w$ by the Jacobian matrix of the $F_j$ evaluated at $u(Z_i)$ applied to $(v_i)$, since $L^2=0$. Existence of a lift is therefore the vanishing of the class of $w$ in the cokernel of $L^d\to L^b$. The same finite matrix computes the cokernel after tensoring with $R'$. The class vanishes there by the given solution, and faithful flatness reflects its vanishing. This produces a map out of the discrete $S$, hence a continuous lift from $B$. Finite type over a Noetherian ring implies finite presentation.
\end{proof}

Deligne suggested dropping module projectivity from case $2^\circ$ of EGA $0_{\rm IV}$, 19.4.6 and replacing it by a finiteness hypothesis in case $1^\circ$ \cite[scan 65]{letter}. Proposition~\ref{proposition-deligne-descent} supplies both. Brezuleanu's Proposition~3.2(2)~\cite{brez} already gives faithfully flat descent when $B$ is Noetherian and the topologies are adic. For discrete rings \cite[Remark~3.3(i)]{brez} and \cite[Tag 06CM]{Stacks} give arbitrary faithfully flat descent. The finite presentation assumption in (ii) concerns the discrete levels of an arbitrary linear topology.

\begin{proposition}[Artinian rigidity and finite-jet framing of full bundles]\label{c5agbasic28:588}
Let \(Y\) be the fixed minimal resolution of an algebraic henselian
or complete rational double point over an algebraically closed field
\(k\).  Let \(\mathcal F,\mathcal G\) be full bundles of reflexive modules,
of ranks \(r,s\).  Let \(\Lambda\) be a local Artinian \(k\)-algebra with
residue field \(k\), and write \(Y_\Lambda=Y\times_k\operatorname{Spec}\Lambda\).

Every vector bundle \(\mathcal F_\Lambda\) on \(Y_\Lambda\) with
identified closed fiber \(\mathcal F\) is isomorphic to
\(\mathcal F\otimes_k\Lambda\), through an isomorphism inducing that
identification.  More generally, over a small extension
\(\Lambda'\twoheadrightarrow\Lambda\) with kernel \(J\) annihilated
by the maximal ideal, a specified isomorphism between two such
bundles over \(\Lambda\) lifts to an isomorphism over \(\Lambda'\).

 On an \(A_{N-1}\) block, use its minimal resolution of \(k[[u,v,w]]/(uv-w^N)\), with exceptional components numbered by \(v_{E_j}(u)=j\), \(v_{E_j}(v)=N-j\), \(v_{E_j}(w)=1\). For the fixed transverse branches \(B_i\) at distinct smooth nonnode points, let \(j_i\) be the component met, \(d_i=\min(j_i,N-j_i)\), and \(\ell_i=\sum_h\min(d_i,d_h)\). Put \(B=\coprod_iB_i\) and define \(T\subset B\) by the ideal \(\mathfrak m_{B_i}^{\ell_i}\) on each smooth formal branch. 
For any vector-bundle families \(\mathcal F_\Lambda,\mathcal G_\Lambda\)
with the specified full closed fibers, the image
\[
 H^0(Y_\Lambda,\mathcal Hom(\mathcal F_\Lambda,\mathcal G_\Lambda))
 \longrightarrow
 H^0(B_\Lambda,\mathcal Hom(\mathcal F_\Lambda,\mathcal G_\Lambda)|_{B_\Lambda})
                                                        \tag{1}
\]
contains all sections vanishing on \(T_\Lambda\).
Its cokernel is a finite free \(\Lambda\)-module of rank at most
\(rs\operatorname{length}_k(T)\); its identification with the
scalar extension of the closed-fiber cokernel may depend on
the chosen trivializations of the two families.

For a small extension as above, a specified global map over
\(\Lambda\) and a compatible boundary map over \(\Lambda'\)
have a simultaneous global lift if and only if their difference
class vanishes in
\[
 \operatorname{coker}\!\left[
 H^0(Y,\mathcal Hom(\mathcal F,\mathcal G))
 \to H^0(B,\mathcal Hom(\mathcal F,\mathcal G)|_B)
 \right]\otimes_k J.                                   \tag{2}
\]
This class is determined by the fixed finite jets on \(T\).
If the specified map over \(\Lambda\) is an isomorphism, any
simultaneous lift is an isomorphism.

These statements require actual vector bundles on the fixed
\(Y_\Lambda\).  They do not assert that a relative maximal
Cohen--Macaulay module has a flat, locally free full pullback,
and they do not allow the singularity or its resolution to vary. The full sheaf of a reflexive module \(M\) means \(\pi^*M\) modulo its torsion subsheaf.
\end{proposition}
\begin{proof}
We first supply the full-bundle vanishing and the finite-jet calculation.

Let \(\pi:Y\to\operatorname{Spec}R\) be the fixed
minimal resolution, and let \(M\) be reflexive. Put
\(F=\pi^*M/\text{torsion}\). It is globally generated.
Moreover, \(\pi_*F=M\): both sheaves embed into their
common restriction on the puncture, and reflexivity identifies
the sections of \(M\) on that puncture with \(M\)
itself. The natural map from \(M\) to \(\pi_*F\)
gives the reverse inclusion. From a presentation
\(0\to K\to\mathcal O_Y^a\to F\to0\), rationality
and the fact that the fibers of \(\pi\) have dimension
at most one give
\[
       H^1(Y,F)=0,\qquad R\pi_*F=M[0].              \tag{3}
\]
Here \(H^1(Y,\mathcal O_Y)=0\), and the second
cohomology of every coherent sheaf is zero: the base is
affine and the proper morphism has coherent cohomological
dimension at most one.

We include the duality step, which also proves that the
full sheaf is a bundle. Rational double points are
Gorenstein, so \(\omega_R\simeq R\). Their minimal
resolution is crepant. Indeed, the discrepancy divisor is
supported on the exceptional curves; adjunction on every
exceptional \((-2)\)-curve gives zero intersection with
the canonical divisor, and the negative definite exceptional
intersection matrix forces all discrepancy coefficients to
vanish. Thus \(\omega_Y\simeq\mathcal O_Y\).
Proper Grothendieck duality, with both dualizing complexes
normalized by the same shift of two, gives
\[
 R\pi_*R\mathcal Hom_Y(F,\omega_Y)
       \simeq R\operatorname{Hom}_R(M,\omega_R).     \tag{4}
\]
The module \(M\) is maximal Cohen--Macaulay, since it is
reflexive on a normal surface. Duality for such modules makes
the right side concentrated in degree zero. On the regular
surface \(Y\), the torsion-free sheaf \(F\) has local
projective dimension at most one, and
\(\mathcal Ext^1_Y(F,\omega_Y)\) is supported at finitely
many points. The local-to-global spectral sequence, using
\(H^2(Y,\mathcal Hom(F,\omega_Y))=0\), consequently
gives an exact sequence
\[
 0\longrightarrow H^1(Y,\mathcal Hom(F,\omega_Y))
 \longrightarrow \operatorname{Ext}^1_Y(F,\omega_Y)
 \longrightarrow H^0(Y,\mathcal Ext^1_Y(F,\omega_Y))
 \longrightarrow0.
\]
The middle term vanishes by (4), so both outside terms
vanish. A finite-support coherent sheaf with zero sections
is zero. A length-one free resolution over a regular local
ring shows that a torsion-free module with zero first Ext
against that ring is free: dualize a minimal free resolution
and reduce its last differential modulo the maximal ideal.
Thus \(F\) is locally free and
\[
                        H^1(Y,F^\vee)=0.            \tag{5}
\]
This is the argument of
\cite[Proposition 2.7 and its complete proof]{C5B28GustavsenIle}.
That paper uses algebraic henselian singularities. The argument
just given applies to the complete case as well: complete
Noetherian hypersurface rings have the required dualizing
complex, and proper duality is valid for proper Noetherian
morphisms, with no finite-type hypothesis over \(k\).
For the precise proper-duality form see
\cite[Lemma 48.3.6, Tag 0A9Q, and Example 48.3.9,
Tag 0GEW]{Stacks}.

If \(G\) is another full bundle, tensor a globally
generated presentation of \(G\) by \(F^\vee\).
Equation (5) and the same second-cohomology vanishing give
\[
                 H^1(Y,\mathcal Hom(F,G))=0.         \tag{6}
\]
In particular this holds for \(G=F\). Also
\(H^0(Y,\mathcal Hom(F,G))=\operatorname{Hom}_R(M,N)\):
a module homomorphism pulls back and passes to the torsion-free
quotients, whereas a bundle homomorphism pushes forward;
the two constructions agree on the puncture and hence agree
everywhere.

We now prove rigidity over Artinian bases. Choose a finite
affine cover of the separated scheme \(Y\) on which the
closed-fiber bundles are free. All finite intersections are
affine. A basis of a vector bundle modulo a nilpotent ideal
lifts locally to a basis: lifted vectors generate by
Nakayama, and an equal-rank matrix invertible modulo a
nilpotent ideal is invertible. Over a small extension with
kernel \(J\), local lifts of a prescribed isomorphism
therefore exist. Their differences form an additive \v{C}ech
one-cocycle in \(\mathcal End(F)\otimes_kJ\), after
using the fixed closed-fiber identification. Equation (6)
makes it a coboundary. Correcting by a zero-cochain glues
the lifts, and they remain invertible. Iterating through a
composition series of the Artinian base proves constancy
with the prescribed identification. The same calculation
with \(\mathcal Hom(F,G)\otimes_kJ\), without requiring
invertibility, lifts arbitrary global maps. It does not
require that the vector space of global sections be finite
dimensional.

For the finite-jet assertion we work on
\[
             R=k[[u,v,w]]/(uv-w^N),\qquad N\ge2.
\]
We first justify the rank-one decomposition in every
characteristic. Let \(S=k[[x,y]]\) with the action of
the diagonalizable group scheme \(\mu_N\) of weights
\(1,-1\). Its invariant ring is \(R\), with
\(u=x^N,v=y^N,w=xy\). On the punctures the finite map
is a faithfully flat \(\mu_N\)-torsor: on \(D(u)\)
one adjoins the invertible root \(x\), and on \(D(v)\)
the invertible root \(y\). These two opens cover the
puncture. This assertion includes the case \(p\mid N\).

Pull a reflexive \(R\)-module to that torsor and extend
it reflexively over \(\operatorname{Spec}S\). Since
\(S\) is regular of dimension two, the extension is free.
The equivariance extends too. Its matrices and their inverse
extend across the origin by the equality of sections on the
puncture with sections of a free module; this equality
also holds after tensoring with \(k[\mu_N]\), because
\(x,y\) remain a regular sequence. Thus the group-action
and cocycle identities extend. A representation of a
diagonalizable group scheme is a direct sum of its weight
modules, even when the group scheme is nonreduced
\cite[Theorem 12.12 and Remark 12.13]{C3MilneAG2017}.
Choose a homogeneous basis modulo \((x,y)\), lift it
homogeneously using the weight projections, and apply
Nakayama. This gives a homogeneous free \(S\)-basis.

Taking invariants now decomposes the original module into
rank-one reflexive modules. To verify that taking invariants
recovers the reflexive extension, note that \(S\) is
maximal Cohen--Macaulay as an \(R\)-module: \(u,v\)
is an \(S\)-regular sequence. Every weight summand is
a direct summand, hence also maximal Cohen--Macaulay and
reflexive, and it has the required punctured restriction.
The weight \(N-a\) summand is generated by
\(x^{N-a},y^a\); multiplication by \(x^a\) identifies
it with
\[
                   I_a=(u,w^a),\quad 1\le a<N,
                   \qquad I_0=R.                   \tag{7}
\]
Thus all the full bundles under consideration are direct
sums of the full transforms of the \(I_a\).

We may choose coordinates adapted simultaneously to the
finitely many fixed branches. For \(N>2\), the equivariant
formal coordinate changes
\[
 x'=x+c y^{N-1},\qquad y'=y+e x^{N-1}
\]
are automorphisms, and
\(w'=x'y'=w+c v+e u+ce w^{N-1}\).
On an interior component the extra terms have higher
exceptional order than \(w\). On an end component the
coefficient of its order-one leading term is a nonconstant
linear expression in \(c\) or \(e\). Avoiding finitely
many values therefore makes \(w'\) a uniformizer on
every chosen branch. For \(N=2\), arbitrary invertible
linear changes of \(x,y\) are equivariant, since the
two weights agree modulo two; choose their two linear forms
nonzero in each of the finitely many specified directions.
This gives the same conclusion. The induced changes on the
minimal resolution retain the component numbering. Replacing
the coordinates by the adapted ones, every branch has the
form
\[
 u|_{B_i}=\varepsilon_i(w)w^{j_i},\qquad
 v|_{B_i}=\varepsilon_i(w)^{-1}w^{N-j_i},
 \qquad \varepsilon_i(w)\in k[[w]]^\times.           \tag{8}
\]
Branches meeting the same component at distinct nonnode points
have distinct \(\varepsilon_i(0)\). The coordinate
changes do not change the intrinsic ideal of jets
\(\mathfrak m_{B_i}^{\ell_i}\).

We calculate each matrix entry of a global Hom. The fractional
ideals of homomorphisms between (7) are
\[
 \operatorname{Hom}_R(I_a,I_b)=
 \begin{cases}
 R,&a=b,\\
 (u,w^{b-a}),&b>a,\\
 (1,v/w^{a-b}),&b<a.
 \end{cases}                                        \tag{9}
\]
For example these formulas follow by imposing both conditions
\(fu\in I_b\) and \(fw^a\in I_b\); equivalently,
in the invariant monomial presentation one compares the two
exponents of \(x\) and \(y\). The formulas include
\(a=0\) or \(b=0\) with \(I_0=R\).
At a nonnode point of \(E_j\), the full transform of
\(I_a\) has a generator of order \(\min(j,a)\)
along a transverse branch: use \(u\) when \(j\le a\)
and \(w^a\) when \(j\ge a\). Dividing a fractional
homomorphism by the target generator and multiplying by
the source generator shows that the least order supplied
by (9) is
\[
 e_{ab}(j)=
 \begin{cases}
 0,&a=b,\\
 \min(j,b-a)+\min(j,a)-\min(j,b),&b>a,\\
 \min(0,N-j-a+b)+\min(j,a)-\min(j,b),&b<a.
 \end{cases}                                        \tag{10}
\]
In every case
\(0\le e_{ab}(j)\le\min(j,N-j)\).
For \(b>a\), set \(c=b-a\): the expression is
\(\min(j,c)+\min(j,a)-\min(j,a+c)\). It is
nonnegative, at most \(j\), and at most \(N-j\):
when \(j\ge b\) it is zero, and otherwise its largest
possible value is \(b-j\le N-j\).
For \(b<a\), put \(c=a-b\). The difference
\(\min(j,a)-\min(j,b)\) is between zero and
\(\min(j,c)\); when \(j+c\le N\), this proves
the required bound, since either \(j\le N-j\) or
\(c\le N-j\). When \(j+c>N\), subtracting
\(j+c-N\) leaves a nonnegative quantity at most
\(N-j\); checking the intervals \(j\le b\),
\(b<j<a\), and \(j\ge a\) gives respectively
the same bounds. Thus a generator in (9) has restriction
order at most \(d_i=\min(j_i,N-j_i)\) on \(B_i\).

For distinct branches \(B_i,B_h\), consider the two
global formal functions
\[
 u-\varepsilon_h(w)w^{j_h},\qquad
 v-\varepsilon_h(w)^{-1}w^{N-j_h}.                   \tag{11}
\]
Both vanish on \(B_h\). If \(j_i\ne j_h\), their
orders on \(B_i\) are respectively
\(\min(j_i,j_h)\) and
\(\min(N-j_i,N-j_h)\). If the two component indices
agree, distinct leading coefficients give the orders
\(j_i\) and \(N-j_i\). Therefore one of (11),
denoted \(f_{ih}\), has order
\(\min(d_i,d_h)\) on \(B_i\). The product
\(f_i=\prod_{h\ne i}f_{ih}\) vanishes on all
other branches and has order
\(c_i=\sum_{h\ne i}\min(d_i,d_h)\) on \(B_i\).

For a fixed Hom summand, choose a generator in (9) whose
restriction has order \(e_{ab}(j_i)\). Multiplication by
\(f_i\) yields a global homomorphism supported, after
restriction, only on the \(i\)-th branch, of order
\[
       c_i+e_{ab}(j_i)\le c_i+d_i=\ell_i.
\]
Its leading unit is invertible in \(k[[w]]\), and every
series in \(k[[w]]\) is a global function obtained from
the complete local base. Multiplying by the appropriate
series therefore gives every section on \(B_i\) that
vanishes to order \(\ell_i\). Summing over the branches
and the rank-one summands proves that the restriction image
contains the kernel of restriction to \(T\). Its
cokernel \(C\) is consequently a quotient of the finite
vector space of Hom sections on \(T\), and
\[
                  \dim_k C\le rs\operatorname{length}_kT.
                                                               \tag{12}
\]

Finally, trivialize the two actual vector-bundle families
using the rigidity already proved, with their closed-fiber
identifications retained. Sections of their Hom bundles on
\(Y_\Lambda\) are the closed-fiber sections tensored
with \(\Lambda\): use the finite affine \v{C}ech complex
and the flatness of \(\Lambda\) over \(k\). The same
is true on the branches, where
\(k[[w]]\otimes_k\Lambda=\Lambda[[w]]\) since
\(\Lambda\) is finite dimensional over \(k\).
Thus the relative restriction cokernel is
\(C\otimes_k\Lambda\), a finite free module of the
rank in (12), and the jet-kernel inclusion also base changes.
The identification depends on the chosen trivializations;
the assertion that the cokernel is finite free does not.

Over a small extension, first lift the given global map
without the boundary condition, using (6). The difference
between its boundary value and the prescribed boundary
lift is a section of
\(\mathcal Hom(F,G)|_B\otimes_kJ\). Changing the global
lift changes that section by a global Hom section tensored
with \(J\). Its class in \(C\otimes_kJ\) is
therefore independent of the preliminary lift, and it
vanishes exactly when a correction gives a simultaneous
lift. The jet-kernel inclusion shows that this class depends
only on the specified finite jets on \(T\). A lift of an
isomorphism is invertible on every affine chart, since its
reduction modulo the nilpotent ideal is invertible. All steps
concern actual vector bundles on the fixed resolution and
make no assertion about flat full pullbacks of varying
relative maximal Cohen--Macaulay modules.
\end{proof}

\subsection{Adic Cohen lifting without a finite-type assumption}

A topological algebra over a discrete ring is formally smooth
if every continuous map to a discrete algebra modulo a square-zero
ideal lifts continuously to that algebra. For a linearly
topologized module, formal projectivity means that continuous
linear maps to discrete modules lift through arbitrary surjections
of discrete modules. Strict formal projectivity means that open
submodules with projective discrete quotients form a neighborhood
basis. Projective modules in these definitions may have arbitrary
rank.

The complete-local lifting theorem of EGA
\(0_{\mathrm{IV}}\), (19.7.2) \citep{EGAIVone}, and the affine formal-scheme
lifting theorem of P\'erez Rodr\'iguez
\citep[Corollary~4.3]{C6Perez2008} are antecedents.
The latter uses the pseudo finite-type definition of smoothness
in its \S1.3. We prove the following combined assertions without
a finite-type condition on the coefficient algebra. The essential
known inputs are Andr\'e's cotangent criterion for regular maps,
Neeman's detection by residue fields, and the cotangent obstruction
theorem; their exact uses are identified below.

\begin{lemma}[Flatness and cotangent complexes on adic quotients]
\label{c6cohen:adic-cotangent}
Let \(R\to S\) be a map of Noetherian rings, give \(R\)
the discrete topology, and suppose \(S\), with its \(J\)-adic
topology, is formally smooth. Put
\(S_n=S/J^n\) and \(P_n=\Omega_{S/R}\otimes_S S_n\).
Then
\[
 L_{S/R}\otimes_S^{\mathbf L}S_n\simeq P_n[0],
 \qquad P_n\text{ is projective over }S_n.
\]
No finite generation of \(P_n\) is asserted. If \(S\) is
also complete and separated, it is flat over \(R\), and
for every finite \(S\)-module \(M\),
\[
 \operatorname{Ext}_S^i(L_{S/R},M)=0\qquad(i>0).
\]
The same vanishing holds, without completeness of \(S\),
for every module annihilated by one power of \(J\).
\end{lemma}
\begin{proof}
An \(R\)-derivation \(d:S\to N\) into an \(S_n\)-module
annihilates \(J^{n+1}\), by the Leibniz rule. Given a
surjection \(N'\to N\) of \(S_n\)-modules, apply formal
smoothness to the map
\[
 S\longrightarrow S_n\ltimes N,
 \qquad s\longmapsto(\bar s,d(s)),
\]
and the square-zero surjection \(S_n\ltimes N'\to S_n\ltimes N\).
The first coordinate of its lift is fixed, so the second is a
derivation lifting \(d\). The representing property of
\(P_n\) proves its projectivity.

For every prime \(\mathfrak q\supseteq J\), set
\(\mathfrak p=\mathfrak q\cap R\) and
\(\ell=\kappa(\mathfrak q)\). The local map
\(R_{\mathfrak p}\to S_{\mathfrak q}\) is formally
smooth for the maximal-ideal topology on its target. A
continuous square-zero test restricts to a \(J\)-continuous
test on \(S\). A lift sends elements outside \(\mathfrak q\)
to units, since their images are units modulo a nilpotent ideal,
and hence extends to \(S_{\mathfrak q}\). If the original
map kills a power of its maximal ideal, the lift kills the
square of that power, proving continuity.

Pass to maximal-adic completions. Formal smoothness passes to
these completions, and the resulting map of complete Noetherian
local rings is regular
\citep[Tags~07ED, 07PM]{Stacks}. For any Noetherian local
\((T,\mathfrak n)\), flatness of completion and cotangent
base change give
\[
 L_{\widehat T/T}\otimes_{\widehat T}^{\mathbf L}
       T/\mathfrak n=0.
\]
Indeed \(\widehat T\otimes_T^{\mathbf L}T/\mathfrak n
=T/\mathfrak n\), so this is the cotangent complex of the
identity of the residue field. Transitivity and localization
therefore identify
\[
 L_{S/R}\otimes_S^{\mathbf L}\ell
 \simeq
 L_{\widehat S_{\mathfrak q}/\widehat R_{\mathfrak p}}
       \otimes_{\widehat S_{\mathfrak q}}^{\mathbf L}\ell
 \quad\text{\citep[Tags~00MB, 08QQ, 08QX, 08SF]{Stacks}}.
\]
Andr\'e's theorem says that the cotangent complex of a regular
map of Noetherian rings is its flat module of differentials in
degree zero. We use its exact formulation in
\citet[Theorem~2.10, p.~5]{C6BlickleFink2025}; that theorem
has no \(F\)-finiteness hypothesis. Thus the displayed
derived residue fiber is concentrated in degree zero.

Write \(E_n=L_{S/R}\otimes_S^{\mathbf L}S_n\), so
\(H^0(E_n)=P_n\). A nonpositive complex representing
\(E_n\) admits a map \(P_n[0]\to E_n\) inducing the
identity on \(H^0\): lift through its degree-zero cycles
using projectivity. Its cone has zero derived fiber at
every prime of \(S_n\). Neeman's Lemma~2.12
\citep[p.~527]{C6Neeman1992}, for arbitrary complexes over
a Noetherian ring, makes that cone zero. This proves the
quotient assertion without a finiteness assumption on the
cotangent homology. Derived adjunction then proves the stated
Ext vanishing for every \(J\)-power-annihilated module.

If \(S\) is complete, the geometric series for \(1-js\)
shows \(J\subseteq\operatorname{Jac}(S)\). Every maximal
ideal contains \(J\), and the local formal smoothness just
proved implies flatness of the corresponding local map
\citep[Tag~07NP]{Stacks}. Hence \(S\) is \(R\)-flat.
A finite \(S\)-module \(M\) is complete and
\(M\simeq R\varprojlim_n M/J^nM\), since its transitions
are surjective. Derived Hom preserves this limit and gives
\[
 \begin{split}
 R\operatorname{Hom}_S(L_{S/R},M)
 &\simeq R\varprojlim_n
      R\operatorname{Hom}_S(L_{S/R},M/J^nM)\\
 &\simeq R\varprojlim_n
      \operatorname{Hom}_{S_n}(P_n,M/J^nM)[0].
 \end{split}
\]
The last transitions are surjective: reinterpret a map at
level \(n\) as a map from \(P_{n+1}\), then lift it
through \(M/J^{n+1}M\to M/J^nM\) by projectivity.
The Mittag--Leffler vanishing for a countable inverse system
\citep[Tag~091D]{Stacks} proves the assertion.
\end{proof}

\begin{theorem}[Preservation of topological projectivity]
\label{c6cohen:topological-projectivity}
Let \(A\) be Noetherian, let \(I^2=0\), and put
\(A_0=A/I\). Let \(B\) be a Noetherian flat \(A\)-algebra
with the \(Q\)-adic topology, and give \(B_0=B/IB\)
the quotient topology. If \(B_0\) is formally projective
over \(A_0\), then \(B\) is formally projective over
\(A\). If \(B_0\) is strictly formally projective,
then so is \(B\). Completeness and separatedness of
\(B\) are not assumed.
\end{theorem}
\begin{proof}
For a discrete \(A\)-module \(N\), define
\[
 T_A^i(B,N)=\varinjlim_n
       \operatorname{Ext}_A^i(B/Q^n,N).
\]
These are the derived functors of continuous Hom: degree
zero is continuous Hom, filtered colimits are exact, and
an injective target kills all higher groups. Consequently
formal projectivity is equivalent to
\(T_A^1(B,N)=0\) for every discrete \(N\).

First suppose \(IN=0\). The low-degree change-of-rings
sequence is
\[
 \begin{split}
 0\longrightarrow
 \operatorname{Ext}_{A_0}^1(B/(IB+Q^n),N)
 \longrightarrow\operatorname{Ext}_A^1(B/Q^n,N)\\
 \longrightarrow
 \operatorname{Hom}_{A_0}
    (\operatorname{Tor}_1^A(B/Q^n,A_0),N).
 \end{split}
\]
One obtains it by tensoring an \(A\)-projective resolution
with \(A_0\) and taking the first hyper-Ext edge sequence;
no finite generation over \(A\) is required. Flatness of
\(B\) identifies its Tor term as
\[
 \operatorname{Tor}_1^A(B/Q^n,A_0)
       =\frac{IB\cap Q^n}{IQ^n}.
\]
Artin--Rees for the finite \(B\)-submodule \(IB\subseteq B\)
provides a constant \(c\) such that
\(IB\cap Q^{n+c}\subseteq IQ^n\).
The Tor system is therefore pro-zero. On taking colimits,
formal projectivity of \(B_0\) gives \(T_A^1(B,N)=0\).
For arbitrary \(N\), both \(IN\) and \(N/IN\)
are annihilated by \(I\); their short exact sequence
and the long exact sequence of \(T_A^i\) prove the
same vanishing. This proves formal projectivity.

Suppose now that \(B_0\) is strictly formally projective;
it is in particular formally projective. Put
\(J=(Q+IB)/IB\), and fix \(r\geq1\). Choose an
open \(A_0\)-submodule \(V_1\subseteq J^r\) such
that \(P_1^0=B_0/V_1\) is projective. Lift \(P_1^0\),
of arbitrary rank, to a projective \(A\)-module \(P_1\)
\citep[Tag~07LV]{Stacks}. Formal projectivity of \(B\)
lifts the continuous map \(B\to P_1^0\) to a
continuous \(\lambda_1:B\to P_1\). Choose \(s\geq r\)
with \(Q^s\subseteq\ker\lambda_1\).

Choose a second open submodule
\(V_2\subseteq V_1\cap J^s\) with projective quotient
\(P_2^0=B_0/V_2\). The surjection
\(P_2^0\to P_1^0\) splits. Write
\(P_2^0=P_1^0\oplus P'^0\), lift the projective
complement to \(P'\) over \(A\), and lift the
second component of the quotient map by formal projectivity.
Together with \(\lambda_1\) this gives a continuous map
\[
 \lambda_2:B\longrightarrow P_1\oplus P'
\]
whose reduction is the quotient onto \(P_2^0\).
It is surjective: its cokernel \(D\) satisfies
\(D=ID\), hence \(D=I^2D=0\), without a finite-rank
assumption.

If \(x\in\ker\lambda_2\), choose \(y\in Q^s\)
with the same reduction, possible because
\(\bar x\in V_2\subseteq J^s\), and put
\(z=x-y\in IB\). Then \(\lambda_1(z)=0\).
The flatness identifications
\[
 IB=I\otimes_{A_0}B_0,
 \qquad IP_1=I\otimes_{A_0}P_1^0
\]
identify this kernel with the image of
\(I\otimes_{A_0}V_1\); here the quotient onto
\(P_1^0\) splits. Since \(V_1\subseteq J^r\),
that image lies in \(IQ^r\). Thus \(z\in Q^r\)
and \(x=y+z\in Q^r\). We have constructed an open
kernel inside every \(Q^r\) with projective quotient
\(P_1\oplus P'\). This proves strict formal
projectivity directly on the possibly incomplete algebra.
\end{proof}

\begin{theorem}[Square-zero Noetherian adic Cohen lifting]
\label{c6cohen:square-zero}
Let \(A\twoheadrightarrow A_0=A/I\) be a surjection
of Noetherian rings with \(I^2=0\). Let \(B_0\) be
a Noetherian \(A_0\)-algebra, complete and separated
for an ideal \(J\), and formally smooth over discrete
\(A_0\). There is a Noetherian flat \(A\)-algebra
\(B\), with a specified isomorphism \(B/IB\simeq B_0\),
which is complete, separated and formally smooth for the
inverse image \(Q\) of \(J\).

Any two such lifts are isomorphic over \(A\) by an
isomorphism inducing the identity on the marked reduction.
For a fixed lift the group of these automorphisms is
\[
 \operatorname{Der}_{A_0}
       (B_0,I\otimes_{A_0}B_0)
\]
with its additive group law. Formal projectivity and strict
formal projectivity of the underlying topological module
are preserved from \(B_0\) to \(B\).
\end{theorem}
\begin{proof}
Set \(M=I\otimes_{A_0}B_0\), a finite \(B_0\)-module.
Lemma~\ref{c6cohen:adic-cotangent} gives \(A_0\)-flatness
of \(B_0\) and vanishing of
\(\operatorname{Ext}_{B_0}^i(L_{B_0/A_0},M)\) for
all \(i>0\). The cotangent obstruction theorem
\citep[Tag~08SP]{Stacks}, with the prescribed map
\(I\to M\), gives a square-zero \(A\)-algebra extension
\[
 0\longrightarrow M\longrightarrow B\longrightarrow B_0
     \longrightarrow0.
\]
The obstruction is in degree two, its marked isomorphism
classes form a torsor under degree one, and its marked
automorphisms are degree zero. Multiplication identifies
\(IB\) with \(M=I\otimes_{A_0}B_0\), so
\(\operatorname{Tor}_1^A(A_0,B)=0\).
The nilpotent flatness criterion
\citep[Tag~051C]{Stacks} makes \(B\) flat over \(A\).

Since the square-zero kernel is finite over the Noetherian
quotient, \(B\) is Noetherian. Complete the displayed
extension at \(Q\). Exactness of completion on finite
modules over a Noetherian ring preserves the short exact
sequence. Its end terms remain \(M\) and \(B_0\),
which are complete for their \(J\)-adic topologies.
The middle map \(B\to\widehat B_Q\) is consequently
an isomorphism. This proves completeness and separatedness.

We prove formal smoothness for every such flat lift.
Cotangent base change identifies
\[
 L_{B/A}\otimes_B^{\mathbf L}B_0=L_{B_0/A_0}.
\]
If a \(B\)-module \(N\) is killed by \(I\) and
by a power of \(Q\), derived adjunction and
Lemma~\ref{c6cohen:adic-cotangent} give
\(\operatorname{Ext}_B^1(L_{B/A},N)=0\).
For an arbitrary module killed by a power of \(Q\),
apply the long exact Ext sequence to
\(0\to IN\to N\to N/IN\to0\). Both end terms
are killed by \(I\), so the same vanishing holds.
A continuous map \(B\to D/N\), with \(D\) a
discrete \(A\)-algebra and \(N^2=0\), makes \(N\)
a module killed by a power of \(Q\). The vanishing
removes the square-zero lifting obstruction. If the
original map kills \(Q^r\), its lift kills \(Q^{2r}\),
so the lift is continuous.

The degree-one vanishing already proves marked uniqueness.
For clarity, the degree-zero description is ordinary
algebraic derivation: subtract the identity from a marked
automorphism to obtain a derivation into \(IB\).
It kills \(IB\), since it fixes \(A\) and \(I^2=0\),
and hence factors through \(B_0\). Conversely adding
such a derivation to the identity gives an automorphism
whose inverse subtracts it. Composition is addition.
These derivations are continuous because
\(d(J^{r+1})\subseteq J^rM\). All marked isomorphisms
preserve the inverse image of \(J\). Finally apply
Theorem~\ref{c6cohen:topological-projectivity} to obtain
the two module enhancements.
\end{proof}

\begin{theorem}[Complete Cohen lifting along an arbitrary ideal]
\label{c6cohen:arbitrary-ideal}
Let \(A\) be Noetherian, let \(I\subseteq A\) be any
ideal, and put \(R=A/I\). Let \(B_1\) be a
Noetherian \(R\)-algebra, complete and separated for
the \(J\)-adic topology and formally smooth over
discrete \(R\). There exists a Noetherian flat
\(A\)-algebra \(B\), with a specified isomorphism
\(B/IB\simeq B_1\), which is complete, separated and
formally smooth for the inverse image \(Q\) of \(J\).
It is also \(IB\)-adically complete.

Every flat \(A\)-algebra with this marked reduction
which is complete and separated at \(Q\) automatically
has all the preceding properties. Any two such lifts are
continuously isomorphic over \(A\), preserving the
marking. Every marked isomorphism of their reductions
modulo \(I^n\) extends modulo \(I^{n+1}\), and the
kernel on marked automorphisms from level \(n+1\) to
level \(n\) is
\[
 \operatorname{Der}_R
 \bigl(B_1,(I^n/I^{n+1})\otimes_R B_1\bigr),
 \qquad n\geq1.
\]
\end{theorem}
\begin{proof}
Apply Theorem~\ref{c6cohen:square-zero} successively to
\(A/I^{n+1}\to A/I^n\). Its kernel
\(I^n/I^{n+1}\) is square-zero for every \(n\geq1\).
This gives a compatible tower of Noetherian flat
\(A/I^n\)-algebras \(B_n\), each complete and formally
smooth at the inverse image of \(J\), with
\(B_{n+1}/I^nB_{n+1}=B_n\). Put
\(B=\varprojlim_n B_n\). Since \(I\) is finitely
generated, quotient reconstruction for this surjective
system gives
\[
 B/I^nB=B_n
 \quad\text{and}\quad B=\varprojlim_n B/I^nB
 \quad\text{\citep[Tag~09B8]{Stacks}}.
\]
The inverse limit of this surjective system of flat
\(A/I^n\)-modules is flat over the Noetherian ring
\(A\) \citep[Tag~0912]{Stacks}. Adic completeness,
finite generation of \(IB\), and Noetherianity of
\(B/IB=B_1\) imply that \(B\) is Noetherian
\citep[Tag~05GH]{Stacks}.

Let \(Q\) be the inverse image of \(J\). Completeness
of all finite levels and commutation of inverse limits give
\[
 B\simeq\varprojlim_n\varprojlim_m
          B/(I^nB+Q^m)
   \simeq\varprojlim_r B/Q^r.
\]
For the second isomorphism use the cofinal diagonal and
\(I^rB\subseteq Q^r\). Thus \(B\) is also complete
and separated for \(Q\).

Given a continuous square-zero test \(B\to D/N\),
choose \(r\) such that \(Q^r\) maps to zero. The
image of \(I^r\) in \(D\) then lies in \(N\), so
\(I^{2r}D=0\). The lifting problem descends to
\(B_{2r}\) over \(A/I^{2r}\), where formal smoothness
provides a continuous lift. This proves formal smoothness
of \(B\).

Now take any flat lift \(C\), complete and separated
at the inverse image \(Q_C\) of \(J\), without
initially assuming it Noetherian. Lift finitely many
generators of \(J\) and add the images of finitely
many generators of \(I\). They generate \(Q_C\),
and \(C/Q_C=B_1/J\) is Noetherian. The same complete
ring criterion, Tag~05GH, proves that \(C\) is Noetherian.
Each ideal \(I^nC\) is closed in its \(Q_C\)-adic
topology, by exactness of finite-module completion.
An \(IC\)-adic Cauchy sequence is \(Q_C\)-adic
Cauchy; its limit lies in every required congruence
class modulo \(I^nC\) by this closedness. It follows
that \(C\) is \(IC\)-adically complete, and it is
separated since \(I^nC\subseteq Q_C^n\).

Its reductions modulo \(I^n\) are Noetherian, flat
over \(A/I^n\), and complete at the image of \(Q_C\).
Starting at \(B_1\), the formal-smoothness argument
in Theorem~\ref{c6cohen:square-zero} proves by induction
that every reduction is formally smooth. The discrete
test argument above proves formal smoothness of \(C\).
This establishes every automatic property claimed.

For two lifts, fix a marked isomorphism at level \(n\).
Regard their next reductions as square-zero extensions
of this identified algebra. The degree-one vanishing in
Theorem~\ref{c6cohen:square-zero} supplies an isomorphism
extending the given one. Recursively extending the first
marking and taking limits gives an \(A\)-isomorphism
of the complete lifts. It and its inverse preserve the
inverse image of \(J\), hence are continuous.

Finally flatness identifies the square-zero kernel at
the next level with
\[
 N_n=I^nB/I^{n+1}B
      =(I^n/I^{n+1})\otimes_R B_1.
\]
The automorphisms trivial at level \(n\) are
\(A/I^n\)-derivations from \(B/I^nB\) into \(N_n\).
They kill the image of \(I\), because they kill scalar
elements and \(IN_n=0\). Thus they factor uniquely
through \(B_1\) and are exactly the displayed
\(R\)-derivations. Their group law is addition, as
for every square-zero correction.
\end{proof}

\subsection{Adic comparison and projective quotients}

Grothendieck's cote~22, scan~11, gives the finite-presentation
tensor-product argument and the countable splitting argument;
scan~10 formulates the adic comparison with its quotient-topology
conditions \citep{GrothCote22}. The coherent-ring scope below
uses the classical product criterion. The subsequent statements
retain the topologies and flat-target direction explicitly.

\begin{corollary}[Countable projective towers]
\label{c6adic:projective-tower}
Let \(R\) be coherent and let \((P_n)_{n\geq0}\) be
an inverse system of projective \(R\)-modules with
surjective transitions. Its inverse limit is flat, and
choices of splittings give a topological isomorphism
\[
 \varprojlim_nP_n\simeq P_0\times
      \prod_{n\geq0}\ker(P_{n+1}\to P_n).
\]
All quotient modules and product factors are discrete.
The conclusion also holds for a directed system with a
countable cofinal subsystem and surjective transitions.
\end{corollary}
\begin{proof}
Every transition splits because its target is projective;
its kernel is a projective direct summand. Successive
choices identify each finite initial tower with the
corresponding finite product, compatibly with the
projections. Taking the inverse limit gives the displayed
product and exactly its product topology. Chase's product
criterion \citep[Tag~05CZ, attributed to Chase's
Theorem~2.1]{Stacks} makes this product flat over a
coherent ring. A countable cofinal subset in a directed
set has a countable cofinal increasing chain, obtained
by successively dominating its enumerated elements.
Restriction to that chain proves the final assertion.
\end{proof}

\begin{corollary}[The discrete-base projectivity boundary]
\label{c6adic:nilpotence-boundary}
In Theorem~\ref{c6cohen:arbitrary-ideal}, formal
projectivity and strict formal projectivity of \(B_1\)
over discrete \(A/I\) ascend to \(B\) over discrete
\(A\) whenever \(I\) is nilpotent. For an arbitrary
ideal, even formal projectivity can fail: the data
\[
 A=\mathbb Z_{(p)},\quad I=(p),\quad
 B_1=\mathbb F_p,\quad B=\mathbb Z_p
\]
with the \(p\)-adic topology on \(B\) give such a failure.
\end{corollary}
\begin{proof}
For a nilpotent ideal, iterate
Theorem~\ref{c6cohen:topological-projectivity} along
\(A/I^{n+1}\to A/I^n\); the tower terminates at
\(A\). Each reduction of the flat lift is flat over
its base and has the required quotient topology.
In the example, \(B\) is Noetherian, complete and
flat. It is also adically formally smooth: a continuous
test kills a power of \(p\), and its square-zero lift
is the unique extension of the structure map through
a sufficiently large quotient of \(\mathbb Z_p\).
The reduction \(B_1\) is free over \(\mathbb F_p\).
Its residue map \(B\to\mathbb F_p\) has no continuous
\(A\)-linear lift through the discrete surjection
\(A\to\mathbb F_p\). Such a lift would kill
\(p^nB\) for some \(n\); \(p\)-torsion-freeness
of \(A\) then forces it to vanish identically.
\end{proof}

\begin{lemma}[Nilpotent flat-target comparison]
\label{c6adic:nilpotent-comparison}
Let \(I\) be a nilpotent ideal of a ring \(R\), and
let \(u:M\to N\) be a map of \(R\)-modules.
If \(N\) is flat and \(M/IM\to N/IN\) is an
isomorphism, then \(u\) is an isomorphism. The modules
need not be finitely generated.
\end{lemma}
\begin{proof}
The cokernel \(D\) satisfies \(D=ID\), and is
therefore zero by nilpotence. If \(K=\ker u\),
flatness of \(N\) gives an injection
\(K/IK\to M/IM\) whose image is the kernel of
the reduction isomorphism. Thus \(K=IK\), and
nilpotence again makes it zero.
\end{proof}

\begin{proposition}[Complete adic comparison]
\label{c6adic:comparison}
Let \(R\) have a linear topology with a basis of open
ideals \((I_\lambda)\) contained in an open ideal
\(I\). Suppose \(I\) is topologically nilpotent:
every open ideal contains a power of \(I\).
Let \(B,C\) be complete separated adic \(R\)-algebras
with continuous structure maps, and suppose every
\(I_\lambda B\) and \(I_\lambda C\) is closed.
Let \(u:B\to C\) be a continuous \(R\)-algebra map,
and write \(u_\lambda:B/I_\lambda B\to C/I_\lambda C\)
and \(u_0:B/IB\to C/IC\). The following are equivalent:
\begin{enumerate}
\item \(u\) is a topological isomorphism;
\item every \(u_\lambda\) is bijective and \(u_0\)
is a homeomorphism for the quotient topologies;
\item every \(\operatorname{gr}_{I/I_\lambda}(u_\lambda)\)
is bijective and \(u_0\) is a homeomorphism;
\item \(u\) is bijective and \(u_0\) is a homeomorphism.
\end{enumerate}
If every \(C/I_\lambda C\) is flat over
\(R/I_\lambda\), these conditions are equivalent
simply to \(u_0\) being a homeomorphism.
\end{proposition}
\begin{proof}
Choose ideals of definition \(J_B,J_C\). Continuity
and topological nilpotence imply that for every \(a\)
some power \(I^qB\) lies in \(J_B^a\), and similarly
for \(C\). Also choose a decreasing sequence of basis
ideals \(L_n\) such that
\[
 L_nB\subseteq J_B^n,\qquad L_nC\subseteq J_C^n.
\]
Finite simultaneous refinements of a basis of open ideals
make this possible. Suppose all quotient maps are bijective.
If \(u(b)=0\), their injectivity puts \(b\) in every
\(L_nB\), hence in every \(J_B^n\); separatedness
gives \(b=0\). For \(c\in C\), choose \(b_n\in B\)
such that \(u(b_n)-c\in L_nC\). Quotient injectivity
gives \(b_{n+1}-b_n\in L_nB\), so \((b_n)\) is
Cauchy and converges to \(b\in B\). Continuity and
separatedness of \(C\) show \(u(b)=c\).
Thus \(u\) is algebraically bijective.

Identify the two rings by this bijection, retaining their
two adic topologies. For any \(a\), the inverse
homeomorphism modulo \(IB\) gives \(b\) with
\(J_C^b\subseteq J_B^a+IB\). Choose \(q\) with
\(I^qB\subseteq J_B^a\). Then
\[
 J_C^{bq}\subseteq(J_B^a+IB)^q
       \subseteq J_B^a+I^qB=J_B^a.
\]
This is continuity of the inverse. The argument proves
both the second and fourth conditions sufficient; their
necessity follows by taking quotient topologies and noting
that an \(R\)-algebra isomorphism carries each extended
scalar ideal onto its counterpart. The Cauchy argument
retains the stated closedness hypotheses, although it
does not require a separate inference about the limit's
class modulo a nonclosed ideal.

For every \(\lambda\), openness of \(I_\lambda\)
makes \(I/I_\lambda\) nilpotent. Its filtrations on
both scalar quotients are finite. A bijection on their
associated graded modules gives a bijection on the
filtered modules, by induction through the short exact
sequences of consecutive steps. The converse follows
because a scalar-algebra isomorphism preserves all
powers of the scalar ideal. This proves the third
equivalence.

Finally, under the flat-target hypothesis, apply
Lemma~\ref{c6adic:nilpotent-comparison} over
\(R/I_\lambda\), with nilpotent ideal
\(I/I_\lambda\), to each \(u_\lambda\).
Its reduction is the isomorphism \(u_0\), so every
\(u_\lambda\) is bijective. The preceding argument
then applies.
\end{proof}

\begin{corollary}[The exact Noetherian condition in completed base change]
\label{c6adic:completed-base-change}
Let \(A\to A'\) be a map of Noetherian rings with
discrete topologies. Let \(B\) be a Noetherian
\(A\)-algebra, complete and separated at \(J\), and
formally smooth over \(A\). Then
\[
 B'=\varprojlim_n((B/J^n)\otimes_AA')
\]
is Noetherian if and only if
\((B/J)\otimes_AA'\) is Noetherian. When this
condition holds, \(B'\) is a complete separated adic
algebra, flat and formally smooth over \(A'\).
Formal projectivity and strict formal projectivity of
\(B\) over \(A\) pass to \(B'\) over \(A'\).
The Noetherian condition holds in particular when
\(A'\) is of finite type over \(A\).
\end{corollary}
\begin{proof}
Put \(T=B\otimes_AA'\) and \(K=JT\). Since
\(J\) is finitely generated, so is \(K\), and
the displayed limit is the \(K\)-adic completion of
\(T\). Its finite-power quotients are the original
ones \citep[Tag~05GG]{Stacks}. In particular
\(B'/KB'=T/K=(B/J)\otimes_AA'\), proving necessity.
The converse is the complete-ring criterion for a
finitely generated ideal and Noetherian quotient
\citep[Tag~05GH]{Stacks}.

A continuous square-zero lifting problem on \(B'\)
restricts to one on \(B\). Lift it over \(A\),
extend \(A'\)-linearly to \(T\), and then extend
to the completion. The last extension exists because
the discrete-target map kills a power of \(K\).
This proves formal smoothness, equivalently the base-change
and completion statements of Tags~07EG and~07ED.
Lemma~\ref{c6cohen:adic-cotangent} gives \(A'\)-flatness.

The analogous restriction and linear-extension argument
for discrete module targets proves preservation of
formal projectivity. For strict projectivity, fix \(r\)
and choose an open \(A\)-submodule \(V\subseteq J^rB\)
with projective quotient \(P=B/V\). Tensoring its
sequence is exact because \(P\) is flat. It gives
a projective \(A'\)-quotient \(P\otimes_AA'\) of
\(T\), with kernel containing some \(K^s\) and
contained in \(K^r\). This extends to the same
discrete quotient of \(B'\); its open kernel lies in
\(K^rB'\), which is closed. The kernels are cofinal,
as required. These are the discrete-base instances
of EGA \(0_{\mathrm{IV}}\), (19.2.5)(i)--(ii)
\citep{EGAIVone}. Finally the finite-type condition
on \(A'\) makes the closed-fiber tensor finite type
over the Noetherian ring \(B/J\).
\end{proof}

\begin{corollary}[Projective quotients over an Artinian local base]
\label{c6adic:regular-sequence-quotients}
Let \((A,\mathfrak m)\to(B,\mathfrak n)\) be a
flat local map of Noetherian local rings, with \(A\)
Artinian. Suppose \(x_1,\ldots,x_r\) reduce to a
regular sequence generating a primary ideal for the
maximal ideal of \(B/\mathfrak mB\). For every
\(s\geq1\), the module
\[
 B/(x_1^s,\ldots,x_r^s)
\]
is free over \(A\), possibly of infinite rank.
These ideals are a basis of open submodules for the
maximal-adic topology. Consequently \(B\) is strictly
formally projective over discrete \(A\), without a
completeness assumption on \(B\).
\end{corollary}
\begin{proof}
Positive powers preserve a regular sequence
\citep[Tag~07DV]{Stacks}. The fiber regular-sequence
flatness criterion \citep[Tag~00MG]{Stacks} therefore
makes every displayed quotient \(A\)-flat. In this
Artinian situation one can see the criterion directly:
the graded pieces of the finite \(\mathfrak m\)-adic
filtration of a flat module are
\((\mathfrak m^i/\mathfrak m^{i+1})\otimes_{A/\mathfrak m}
(B/\mathfrak mB)\). A fiber nonzerodivisor acts
injectively on each piece, hence on \(B\). The
multiplication exact sequence gives zero first Tor
against the residue field for its quotient; the
nilpotent flatness criterion proves that quotient
flat. Iterating proves the assertion for the sequence.

A flat module over an Artinian local ring is free in
arbitrary rank \citep[Tag~051G]{Stacks}: lift a
residue-field basis to a free module, use nilpotent
Nakayama for surjectivity, and use flatness and
nilpotent Nakayama on the kernel. Put
\(H=(x_1,\ldots,x_r)\). Since \(\mathfrak mB\)
is nilpotent, the primary hypothesis gives
\(\sqrt H=\mathfrak n\). Thus the \(H\)-adic and
maximal-adic topologies agree, and for \(r>0\),
\[
 H^{r(s-1)+1}\subseteq(x_1^s,\ldots,x_r^s)
                    \subseteq H^s.
\]
The first inclusion follows by counting the exponents
of a monomial. These ideals therefore form the required
basis. If \(r=0\), the primary hypothesis makes
\(\mathfrak n\) nilpotent and the topology is discrete;
the single open submodule zero has the already proved
free quotient \(B\).
\end{proof}

\space
\section{Projectivity and source locality of formal smoothness}
\label{sec:c2-d11-projectivity-source-locality}
\emph{Methods: faithfully flat descent of projectivity, projective differentials and the torsor of infinitesimal lifts.}

Here formal smoothness has the ordinary scheme-theoretic meaning of
EGA~IV, 17.1.1: for every affine test scheme $T$, every nilpotent closed
subscheme $T_0\hookrightarrow T$, and every compatible diagram over the
base, a single lift $T\to X$ is required on all of $T$. Neither the source
nor the target of the morphism under examination is required to be affine,
and no finite-type hypothesis is part of this definition
\citep[17.1.1--17.1.2, pp.~56--57]{c2d11:EGAIVfour}.

\begin{proposition}[Projectivity on a principal open cover]\label{c2d11:principal-projectivity}
Let $A$ be a commutative ring, let $M$ be an arbitrary $A$-module, and let
$f_1,\ldots,f_m$ generate the unit ideal. If every $M_{f_i}$ is projective
over $A_{f_i}$, then $M$ is projective over $A$. No finite-generation or finite-presentation assumption on $M$ is required.
\end{proposition}
This is the known
faithfully flat descent theorem for projectivity, applied to
$A\to\prod_i A_{f_i}$; equivalently, it is the affine case of locality of
locally projective quasi-coherent modules
\citep[Theorem~10.95.6, Tag~05A9; Lemma~28.22.2, Tag~05JQ]
{c2d11:StacksProjectivity}. The modules may have arbitrary rank; there is
no finite-generation or finite-presentation assumption.

\begin{proposition}[Source locality]\label{c2d11:source-locality}
For any morphism $f:X\to Y$ and any open cover $X=\bigcup_\lambda U_\lambda$,
the morphism $f$ is formally smooth in the preceding affine-test sense
if and only if every $U_\lambda\to Y$ is formally smooth. The source cover
need not be finite, principal, or affine. Together with Proposition~\ref{c2d11:principal-projectivity}, this gives affirmative answers to both the module and the scheme-theoretic locality questions.
\end{proposition}
This is the known locality
theorem \citep[Lemma~37.11.10, with Lemmas~37.11.8--37.11.9]
{c2d11:StacksFormalSmooth}. In its proof, projective differentials and the
vanishing of degree-one cohomology of the corresponding Hom sheaf on an
affine test supply the gluing step even in arbitrary rank.

\paragraph{The historical question.}
The letter to Dieudonn\'e, dated uncertainly 27 or 22 August 1967,
points out the gap in the formally smooth part of EGA~IV, 17.1.6(i), and
records the equivalent module question
\citep[cote~37, scan~94, paragraph~3; date on scan~93]{GrothCote37}.
Proposition~16.5.17 constructs a pseudo-torsor of lifts; the adjacent
globalization criterion~16.5.18 assumes finite presentation of the
differential sheaf, an assumption absent from~17.1.6(i)
\citep[pp.~34 and 58--59]{c2d11:EGAIVfour}.
The two questions are therefore settled affirmatively by the results cited above. The definition is the one named in the letter;
``global'' does not enlarge its tests to all nonaffine schemes.

\begin{lemma}[Projectivity after a finite normal base cover]\label{c5agbasic30:628}
An abelian scheme here means a smooth proper group scheme of finite presentation with geometrically connected fibers; projectivity over the base is not included in this convention. Let \(S\) be noetherian local, let \(W\to S\) be finite and surjective
with \(W\) normal, and let \(B\) be an abelian \(S\)-scheme. Then
\(B_W\) is projective over \(W\). Here surjectivity of \(W\to S\) is unnecessary; a finite normal base change, including a nondominant one, suffices.
\end{lemma}
\begin{proof}
We use the following exact parts of Bosch--Lutkebohmert--Raynaud,
Section~6.6, Theorem~2 \cite{C5B30BLR1990}. Let a smooth group
with connected fibers over a locally Noetherian base act on a
smooth space, and let the translates of an open subspace cover
the whole space. If the base is affine and the open is
quasi-affine, part~(c) gives a common affine open neighborhood
of every finite set of points. If the base is normal and the
open is affine over the base, part~(d) gives a relatively ample
invertible sheaf. These are the only representability and
ampleness inputs in the following reduction.

Choose an affine open \(V\subset B\) meeting the closed fiber
over the local scheme \(S\). The morphism \(V\to S\) is smooth
and hence open. Its image contains the closed point of \(S\),
so its image is all of \(S\). On each geometric fiber,
translations of the nonempty open \(V\) cover that fiber:
given a geometric point of the fiber, translate any geometric
point of \(V\) to it. Hence \(BV=B\). Applying part~(c), with
the translation action of \(B\) on itself, shows that any
finite set of points of \(B\) has a common affine open
neighborhood. All the hypotheses hold because an abelian
scheme in the stated convention is smooth, proper and of
finite presentation, with geometrically connected fibers.

For an arbitrary finite \(W\to S\), the map \(B_W\to B\)
is finite. The same finite-set affine-neighborhood property
therefore holds on \(B_W\): put the finitely many image points
in one affine open of \(B\), and take its affine inverse image.
The scheme \(W\) is affine and Noetherian, and has only finitely
many closed points because it is finite over a local scheme.
If it is empty there is nothing to prove. Otherwise choose a
point of \(B_W\) above each of those closed points, and put
this finite set in a single affine open \(V_W\subset B_W\).
Smooth openness shows that the image of \(V_W\to W\) is an
open containing all closed points of \(W\). Its complement
must be empty, since a nonempty closed subset of an affine
scheme contains a closed point. Thus every fiber is met, and
translations again saturate \(V_W\) to \(B_W\).

Since \(W\) and \(V_W\) are affine, \(V_W\to W\) is affine.
Normality of \(W\) now permits part~(d) of the cited theorem.
It supplies a \(W\)-ample invertible sheaf on \(B_W\).
Together with properness, this makes \(B_W\to W\) projective.
No step used surjectivity or dominance of \(W\to S\).

The historical sources have narrower
contexts: Murre's application proves projectivity over a
normal variety by extending the generic N\'eron--Severi class,
and SGA~7, IX, 7.1.5 concerns normal-base formal algebraization
in its stated semiabelian setup, citing Raynaud~XI, 1.13
\cite[printed 258]{C5B30Murre1966}\cite[IX, 7.1.5]{C5B30SGA7IX1972}.
They are not substituted for the semilocal argument above.
\end{proof}
\space
\section{Flatness, finite presentation and completion}
\label{sec:known-local-algebra}

\emph{Methods: exactness of tensor functors, the local ideal criterion,
Artin--Rees and dimension of local fibres.}

For a module, flatness means that tensoring with it preserves exact
sequences. Faithful flatness also detects exactness. The distinction
between these properties and projectivity matters for modules of
unrestricted rank.

\begin{lemma}[Composition of flat maps]
\label{known-flat-composition}
Suppose that $R\to B$ is flat and that $N$ is flat as a $B$-module.
Then $N$, with its restricted scalar action, is flat over $R$.
If both hypotheses are faithfully flat, the conclusion is faithfully
flat as well. In particular, these assertions apply to a composite of
two ring homomorphisms.
\end{lemma}
This is \cite[Lemma 10.39.4, Tag 00HC]{Stacks}; the relevant tensor
functor is the composite of the two tensor functors.

\begin{lemma}[Changing the base ring]
\label{known-flat-base-change}
Let $R\to B$ be any homomorphism and let $M$ be an $R$-module.
If $M$ is flat, respectively faithfully flat, over $R$, then
$B\otimes_R M$ has the corresponding property over $B$.
\end{lemma}
See \cite[Lemma 10.39.7, Tag 00HI]{Stacks}. On $B$-modules, the
resulting tensor functor is naturally the original tensor functor
over $R$.

\begin{lemma}[Detecting zero homomorphisms]
\label{known-faithful-flat-detection}
An $R$-module $M$ is faithfully flat if and only if it is flat and
every homomorphism $u:N\to N'$ of $R$-modules satisfies
\[
 u=0\quad\Longleftrightarrow\quad u\otimes_R M=0.
\]
\end{lemma}
The criterion is \cite[Lemma 10.39.14, Tag 00HO]{Stacks}.

\begin{lemma}[Local tests for flatness]
\label{known-flat-local-tests}
Let $R$ be a ring and let $\Sigma\subset R$ be a multiplicative set.
The ring $\Sigma^{-1}R$ is flat over $R$. A module over
$\Sigma^{-1}R$ is flat over this ring exactly when its restricted
$R$-module is flat.

For an $R$-module $M$, flatness is equivalent to flatness of
$M_{\mathfrak p}$ over $R_{\mathfrak p}$ for every prime
$\mathfrak p$; testing only maximal ideals also suffices.
More generally, given $R\to B$ and a $B$-module $N$, each of the
following tests is equivalent to flatness of $N$ over $R$:
\begin{enumerate}
\item for every prime $\mathfrak q$ of $B$, the module
      $N_{\mathfrak q}$ is flat over $R_{\mathfrak q\cap R}$;
\item the same test holds for every maximal ideal of $B$;
\item for a fixed finite family $g_1,\ldots,g_m$ generating $B$
      as an ideal, each $N_{g_i}$ is flat over $R$.
\end{enumerate}
\end{lemma}
These are the seven clauses of
\cite[Lemma 10.39.18, Tag 00HT]{Stacks}. Localization detects the
kernel of the ideal-tensor map used to test flatness.

\begin{lemma}[The first Tor group of a quotient]
\label{known-tor-quotient-kernel}
For an ideal $I\subset R$ and an $R$-module $M$, the exact sequence
$0\to I\to R\to R/I\to0$ gives a natural identification
\[
 \operatorname{Tor}_1^R(M,R/I)
   \simeq\ker\bigl(I\otimes_R M\longrightarrow M\bigr).
\]
\end{lemma}
See \cite[Remark 10.75.9, Tag 00M6]{Stacks}.

\begin{lemma}[The local flatness criterion]
\label{known-local-flatness-criterion}
Let $(R,\mathfrak m)\to(S,\mathfrak n)$ be a local homomorphism
of Noetherian local rings, and let $M$ be a finite $S$-module.
Then
\[
 \operatorname{Tor}_1^R(R/\mathfrak m,M)=0
 \quad\Longrightarrow\quad M\text{ is flat over }R.
\]
\end{lemma}
This is \cite[Lemma 10.99.7, Tag 00MK]{Stacks}. The proof reduces
the kernels of ideal-tensor maps to ideals of finite colength and
then uses Artin--Rees and separation for finite modules.

\begin{lemma}[Flatness through nilpotent quotients]
\label{known-flatness-nilpotent-quotients}
Let $I\subset R$ be an ideal and let $M$ be an $R$-module.
Assume that $M/IM$ is flat over $R/I$ and that
$\operatorname{Tor}_1^R(R/I,M)=0$. Then $M/I^nM$ is flat over
$R/I^n$ for every $n\ge1$. Moreover,
$\operatorname{Tor}_1^R(N,M)=0$ whenever $I^aN=0$ for some
$a\ge0$. Consequently $M$ itself is flat if $I$ is nilpotent.
\end{lemma}
See \cite[Lemma 10.99.8, Tag 051C]{Stacks}. The Tor assertion
passes through the finite filtration by powers of $I$.

\begin{lemma}[Lifting a basis across a nilpotent maximal ideal]
\label{known-nilpotent-basis-lifting}
Let $(R,\mathfrak m)$ be local, with $\mathfrak m$ nilpotent,
and let $M$ be flat over $R$. For any set $J$ and elements
$x_j\in M$, the family $(x_j)_{j\in J}$ is an $R$-basis of $M$
if and only if its images form an $R/\mathfrak m$-basis of
$M/\mathfrak mM$. The set $J$ need not be finite.
\end{lemma}
This is \cite[Lemma 10.101.1, Tag 051F]{Stacks}. Nilpotence
applies to the cokernel and to the kernel of the map from the
free module on the chosen lifts.

\begin{lemma}[Flat modules over a local ring with nilpotent maximal ideal]
\label{known-nilpotent-flat-free}
If the maximal ideal of a local ring $R$ is nilpotent, then an
arbitrary $R$-module is flat if and only if it is free, and if and
only if it is projective.
\end{lemma}
See \cite[Lemma 10.101.2, Tag 051G]{Stacks}; the assertion for
flat modules follows by lifting a basis of their residue space.

\begin{lemma}[Flatness detected by all infinitesimal orders]
\label{known-flatness-all-orders}
Let $R\to S$ be a map of Noetherian rings, let $I\subset R$
be an ideal, and let $M$ be a finite $S$-module. Suppose that
$M/I^nM$ is flat over $R/I^n$ for every $n\ge1$.
For every prime $\mathfrak q\supset IS$, the localization
$M_{\mathfrak q}$ is flat over $R$.
In particular, $M$ is flat over $R$ when $S$ is local and
$IS$ lies in its maximal ideal.
\end{lemma}
This is \cite[Lemma 10.99.11, Tag 0523]{Stacks}. Its proof
combines the local flatness criterion with the vanishing, on
the specified localizations, of the intersection controlled
by Artin--Rees.

\begin{proposition}[Tensor products and finite presentation]
\label{known-products-finite-presentation}
For an $R$-module $M$, the following conditions are equivalent:
\begin{enumerate}
\item $M$ is finitely presented;
\item for every family $(Q_j)_{j\in J}$, the natural map
      $M\otimes_R\prod_jQ_j\to\prod_j(M\otimes_RQ_j)$ is an
      isomorphism;
\item the same assertion holds for every constant family
      $Q_j=Q$, with $Q$ and $J$ arbitrary;
\item for every set $J$, the map $M\otimes_RR^J\to M^J$ is
      an isomorphism.
\end{enumerate}
\end{proposition}
See \cite[Proposition 10.89.3, Tag 059K]{Stacks}. The converse
detects finite generation first for $M$ and then for the kernel
of a finite free surjection onto $M$.

\begin{proposition}[Coherence and products of flat modules]
\label{known-coherence-products}
For a commutative ring $R$, the following three conditions are
equivalent: $R$ is coherent; every product of flat $R$-modules
is flat; and $R^J$ is flat for every set $J$.
Here coherence means that every finitely generated ideal is
finitely presented.
\end{proposition}
The result is given in
\cite[Proposition 10.90.6, Tag 05CZ]{Stacks}, which identifies
it with Chase's Theorem 2.1. The tensor-product criterion for
finite presentation applies to the finitely generated ideals.

\begin{lemma}[Noetherianity of a completion]
\label{known-noetherian-completion}
Suppose that $I$ is a finitely generated ideal of $R$ and
that $R/I$ is Noetherian. Then
$\widehat R=\varprojlim_{n\ge1}R/I^n$ is Noetherian and is
complete for the $I\widehat R$-adic topology. No Noetherian
hypothesis on $R$ is required.
\end{lemma}
See \cite[Lemma 10.97.5, Tag 05GH]{Stacks}. Finitely many
generators in the associated graded ring can be lifted;
completeness sums the successive corrections.

\section{Dimension and Noetherian descent}
\label{sec:known-dimension-descent}

\begin{lemma}[Dimension under going down]
\label{known-going-down-dimension}
Let $R\to S$ be a homomorphism of Noetherian rings satisfying
going down. For $\mathfrak q\in\operatorname{Spec}S$ and
$\mathfrak p=\mathfrak q\cap R$, one has
\[
 \dim S_{\mathfrak q}
   =\dim R_{\mathfrak p}
      +\dim\bigl(S_{\mathfrak q}/\mathfrak pS_{\mathfrak q}\bigr).
\]
In particular this applies when $R\to S$ is flat.
\end{lemma}
This is \cite[Lemma 10.112.7, Tag 00ON]{Stacks}. Going down
joins a chain in the base to a chain in the fiber.

\begin{lemma}[Regularity of a flat local algebra]
\label{known-flat-regular-fibre}
Let $(R,\mathfrak m)\to(S,\mathfrak n)$ be a flat local
homomorphism of Noetherian local rings. If $R$ and
$S/\mathfrak mS$ are regular local rings, then $S$ is regular.
\end{lemma}
See \cite[Lemma 10.112.8, Tag 031E]{Stacks}. The dimension
formula compares the number of generators lifted from the
base and the closed fiber with $\dim S$.

\begin{lemma}[Descent of Noetherianity]
\label{known-noetherian-faithful-descent}
If $R\to S$ is faithfully flat and $S$ is Noetherian, then
$R$ is Noetherian.
\end{lemma}
This is \cite[Lemma 10.164.1, Tag 033E]{Stacks}. An ascending
chain of ideals stabilizes after extension to $S$, and faithful
flatness recovers each original ideal by contraction.

\subsection{Injective torsion modules}

\begin{proposition}[Injectivity of torsion modules]
\label{known-sga2-torsion-injectivity}
Let $A$ be a commutative noetherian ring, let $I\subseteq A$ be an
ideal, and let $\mathcal C_I$ be the full category of finitely generated
$A$-modules annihilated by some power of $I$.
Let $H$ be an $I$-torsion $A$-module, meaning that every element of $H$
is annihilated by some power of $I$.
Then $H$ is injective as an $A$-module if and only if
\[
 \operatorname{Hom}_A(-,H)\big|_{\mathcal C_I^{\mathrm{op}}}:
 \mathcal C_I^{\mathrm{op}}\longrightarrow\mathsf{Ab}
\]
is exact.
Consequently, for every injective $A$-module $K$, the submodule
\[
 \Gamma_I(K)=\{x\in K\mid I^n x=0\text{ for some }n\geq1\}
\]
is injective.
\end{proposition}
These are Grothendieck's torsion-injectivity criterion and its corollary
in SGA~2, Expos\'e~IV, Proposition~2.1 and Corollary~2.2
\cite[pp.~36--37 of the 2005 reedition; original pp.~47--48]{c2sga2:SGA2}.

\subsection{Graded modules and homogeneous maps}

\begin{proposition}[Graded conventions and the finite-source Hom comparison]
\label{known-ag-ega-graded-conventions}
Let $S$ be a nonnegatively graded commutative ring, and let $M,N$ be
$\mathbb Z$-graded $S$-modules.  Put $M(a)_n=M_{n+a}$.  An $S$-linear
map of degree $s$ is an element of
\[
 \operatorname{GrHom}_s(M,N)
   =\operatorname{Hom}_{\mathrm{gr}}(M,N(s)).
\]
A homogeneous free basis element of degree $d$ contributes a summand
$S(-d)$.  The internal graded Hom is
\[
 \underline{\operatorname{Hom}}_S(M,N)
   =\bigoplus_{s\in\mathbb Z}\operatorname{GrHom}_s(M,N).
\]
If $M$ is finitely generated, the canonical map from the underlying
ungraded module of $\underline{\operatorname{Hom}}_S(M,N)$ to the
module of all $S$-linear maps from $M$ to $N$ is an isomorphism; explicitly,
\[
 \left(\underline{\operatorname{Hom}}_S(M,N)\right)_{\mathrm{ungraded}}
     \cong\operatorname{Hom}_S(M_{\mathrm{ungraded}},N_{\mathrm{ungraded}}).
\]
These conventions and the comparison are given in
\cite[2.1.1--2.1.2, pp.~19--20]{c2ag05EGAII}.
\end{proposition}

\subsection{Graded duality and the augmented localization complex}

We use the internal graded Hom and Ext. Thus a homogeneous map of degree
\(j\) takes \(M_a\) to \(N_{a+j}\), the shift convention is
\(M(b)_a=M_{a+b}\), and
\((M^\vee)_j=\operatorname{Hom}_K(M_{-j},K)\). This is the graded
\(K\)-linear dual, with \((s\lambda)(m)=\lambda(sm)\).
We first construct the residue pairing on free modules of arbitrary rank,
then pass to presentations. We obtain the remaining degrees from the
augmented complex and effaceable delta functors. These are Serre's
methods in FAC, III, nos.~70--72 \cite{C2AGBasic02FAC}; the simplex
contraction and the delta-functor argument are also recorded in
\cite[Tags 01XT, 010T, 010U]{Stacks}.

\begin{proposition}[The top graded residue pairing]\label{c3agbasic15:top-duality}
Let \(K\) be a field, let \(r\geq1\), and put
\(S=K[t_0,\ldots,t_r]\), with its standard grading. For every graded
\(S\)-module \(M\), without a finiteness assumption, set
\[
 C_+^q(M)=\bigoplus_{0\leq i_0<\cdots<i_q\leq r}
 M_{t_{i_0}\cdots t_{i_q}}\quad(0\leq q\leq r),
 \qquad B^q(M)=H^q(C_+^\bullet(M)),
\]
using the alternating localization differential. There is a functorial
isomorphism of graded \(S\)-modules
\[
 \nu_M:\operatorname{GrHom}_S(M,S(-r-1))
 \xrightarrow{\ \sim\ }B^r(M)^\vee.
\]
\end{proposition}

\begin{proof}
Put \(\Omega=S(-r-1)\). The top localization quotient has the inverse
monomial basis
\[
 B^r(S)=\bigoplus_{\beta_0,\ldots,\beta_r\geq1}
 Kt_0^{-\beta_0}\cdots t_r^{-\beta_r}.
\]
Indeed a Laurent monomial dies in this quotient precisely when at least
one exponent is nonnegative. In particular \(B^r(\Omega)_0\) has the
basis \(\xi=[(t_0\cdots t_r)^{-1}]\). If \(\phi:M\to\Omega\) has
degree \(n\) and \(h\in B^r(M)_{-n}\), we define
\[
 B^r(\phi)(h)=\langle h,\phi\rangle\xi.
\]
Functoriality and the identity
\(\langle sh,\phi\rangle=\langle h,s\phi\rangle\) give a graded
\(S\)-linear natural map \(\nu_M\).

For \(M=S(m)\), the degree \(n\) part of the Hom module has the
monomial basis \(t^\gamma\), where every \(\gamma_i\geq0\) and
\(\sum_i\gamma_i=n-m-r-1\). The degree \(-n\) part of \(B^r(S(m))\)
has the basis \(t^{-\beta}\), with every \(\beta_i\geq1\) and
\(\sum_i\beta_i=n-m\). The pairing of these bases is
\(\delta_{\beta,\gamma+(1,\ldots,1)}\). For all other pairs of these
total degrees, a nonnegative exponent makes the product vanish in the
top quotient. Thus \(\nu_{S(m)}\) is an isomorphism in every degree.

Localization cohomology commutes with arbitrary direct sums. Taking its
degreewise vector-space dual converts direct sums to products; internal
Hom from an arbitrary direct sum does the same in each degree. The
isomorphism therefore holds for every graded free module, including
infinite direct sums of shifts.

Choose a graded free presentation \(L_1\to L_0\to M\to0\). The functor
\(B^r\) is right exact: the complex has no term beyond degree \(r\),
so its long exact sequence gives surjectivity at the top; applying this
also to the image of \(L_1\to L_0\) gives exactness at \(B^r(L_0)\).
Consequently \(B^r(M)^\vee\) is the kernel of
\(B^r(L_0)^\vee\to B^r(L_1)^\vee\), because duality over a field is
exact. The corresponding kernel for internal Hom is
\(\operatorname{GrHom}_S(M,\Omega)\). Naturality identifies these
kernels and proves the assertion for every \(M\).
\end{proof}

\begin{theorem}[Serre's graded local duality]\label{c3agbasic15:local-duality}
Keep the preceding notation, put \(\Omega=S(-r-1)\) and
\(T^q(M)=B^q(M)^\vee\), and let
\(\alpha_M:M\to B^0(M)\) be induced by localization. Place \(M\) in
degree \(-1\) in
\[
 A^\bullet(M)=\bigl(M\longrightarrow C_+^0(M)
       \longrightarrow\cdots\longrightarrow C_+^r(M)\bigr).
\]
Define \(D^q(M)=A^{r-q}(M)^\vee\) for \(0\leq q\leq r+1\), with the
dual reversed differential, and set it equal to zero in all other
degrees. For every graded \(M\), the following hold.
\begin{enumerate}
\item A short exact sequence \(0\to M\to N\to P\to0\) induces a short
exact sequence \(0\to D^\bullet(P)\to D^\bullet(N)\to D^\bullet(M)\to0\)
and its functorial long exact cohomology sequence.
\item There are functorial graded isomorphisms
\[
 H^q(D^\bullet(M))\simeq\operatorname{GrExt}^q_S(M,\Omega)
 \quad(q\geq0),
\]
compatible with those long exact sequences and the internal grading.
\item For \(0\leq q<r\), these give
\(\operatorname{GrExt}^q_S(M,\Omega)\simeq T^{r-q}(M)\). In the two
remaining degrees there is a functorial exact sequence
\[
\begin{split}
0\longrightarrow\operatorname{GrExt}^r_S(M,\Omega)
&\longrightarrow T^0(M)\xrightarrow{\alpha_M^\vee}M^\vee\\
&\longrightarrow\operatorname{GrExt}^{r+1}_S(M,\Omega)
\longrightarrow0.
\end{split}
\]
Moreover \(\operatorname{GrExt}^q_S(M,\Omega)=0\) for \(q>r+1\).
\item If \(M\) is finite, then for \(1\leq p\leq r\) there are
functorial perfect pairings of finite-dimensional vector spaces
\[
 B^p(M)_0\times\operatorname{GrExt}^{r-p}_S(M,\Omega)_0\longrightarrow K.
\]
For every \(p\geq1\), \(T^p(M)\) is a finite graded \(S\)-module; and
\(T^0(M)_{\geq n}\) is a finite graded \(S\)-module for every sufficiently
large \(n\).
\end{enumerate}
\end{theorem}

\begin{proof}
Localization is exact, and so is the degreewise \(K\)-dual. This proves
the short exact sequence of complexes. It also identifies
\(H^q(D(M))\) with \(H^{r-q}(A(M))^\vee\), compatibly with connecting
homomorphisms.

We first check that \(H^q(D(L))=0\) for \(q>0\) when \(L\) is graded
free. For \(S\), split the augmented localization complex into its
Laurent monomial weights. When all exponents are negative, only its
top term remains. At every other weight choose an index with
nonnegative exponent. Inserting or deleting that index with its
alternating sign contracts the complex; when all exponents are
nonnegative we include the augmented term in this contraction. Thus
\(A(S)\) has cohomology only in degree \(r\). The argument respects
shifts and arbitrary direct sums. Exact duality proves the required
vanishing for every free \(L\).

Now regard the graded module category contravariantly. Every module is
a quotient of a graded free module, so the positive-degree functors
\(H^q(D(-))\) are effaceable in the opposite category. The usual
internal Ext functors have the same property, computed from graded
free resolutions; no finite rank of those resolutions is assumed for
an arbitrary module. Both are universal cohomological delta functors.
Their degree-zero identification is
\[
 H^0(D(M))=B^r(M)^\vee
 \simeq\operatorname{GrHom}_S(M,\Omega)
\]
from Proposition~\ref{c3agbasic15:top-duality}. Universality extends
this identification uniquely to all degrees, with the asserted
compatibilities.

For \(r-q\geq1\), augmentation does not change the relevant
cohomology. In degrees \(0\) and \(-1\), its cohomology is respectively
\(\operatorname{coker}(\alpha_M)\) and
\(\ker(\alpha_M)\). Dualizing the exact sequence for \(\alpha_M\)
gives exactly the displayed five-term sequence. The complex \(D\)
vanishes above \(r+1\), which proves the Ext vanishing.

Finally suppose that \(M\) is finite. Since \(S\) is Noetherian,
successive graded syzygies are finite, so a graded free resolution may
be chosen with finite rank in every degree. Hence each
\(\operatorname{GrExt}^q_S(M,\Omega)\) is finite. Each of its homogeneous
pieces is finite-dimensional. The isomorphism
\(B^p(M)^\vee\simeq\operatorname{GrExt}^{r-p}_S(M,\Omega)\), for
\(1\leq p\leq r\), then implies that the corresponding pieces of
\(B^p(M)\) are finite-dimensional too, and that the evaluation pairing
is perfect. This proves the stated pairing and finite generation of
\(T^p\); for \(p>r\) the latter module is zero. Since a finite graded
module is bounded below, \((M^\vee)_j=0\) for all sufficiently large
\(j\). The five-term sequence identifies the corresponding tail of
\(T^0\) with a graded tail of \(\operatorname{GrExt}^r_S(M,\Omega)\).
This tail is a submodule of a finite module over the Noetherian ring
\(S\), and is therefore finite.
\end{proof}
\space
\section{Regular sequences and their Koszul variants}
\label{sec:known-regular-sequences}

\emph{Methods: Koszul homotopies, local finite-module criteria, faithfully
flat descent and induction on graded degree.}

Let $R$ be a commutative ring, $M$ an $R$-module and
$f=(f_1,\ldots,f_r)$. Write $J=(f_1,\ldots,f_r)$ and
$K(f;M)=K(f;R)\otimes_R M$, with homological indexing.
The sequence is $M$-regular when multiplication by each $f_i$ is
injective on $M/(f_1,\ldots,f_{i-1})M$ and $M/JM\ne0$.
It is $M$-Koszul-regular when $H_i(K(f;M))=0$ for all $i>0$,
and $M$-$H_1$-regular when $H_1(K(f;M))=0$.
It is $M$-quasi-regular when the natural graded map
\[
 (M/JM)\otimes_{R/J}(R/J)[T_1,\ldots,T_r]
 \longrightarrow \bigoplus_{n\ge0}J^nM/J^{n+1}M
\]
is an isomorphism; $\overline m\otimes T^\alpha$ maps to the
class of $f^\alpha m$. These conventions are those of
\cite[Definitions 10.68.1, 10.69.1 and 15.31.1]{Stacks}.
Quasi-regularity for a module does not require $M/JM$ to be free.

\begin{example}[Order matters over a polynomial ring]
\label{known-regular-order-global}
For any field $k$, the sequence
$(x,y(1-x),z(1-x))$ is regular in $k[x,y,z]$.
The permutation $(y(1-x),z(1-x),x)$ is not regular.
\end{example}
This is \cite[Example 10.68.2, Tag 00LG]{Stacks}.

\begin{example}[Order can matter over a non-Noetherian local ring]
\label{known-regular-order-local}
For a field $k$, put
\[
 R=k[x,y,w_0,w_1,\ldots]/
       (yw_i,\ w_i-xw_{i+1}\mid i\ge0).
\]
Then $(x,y)$ is regular, while $y$ is a zero divisor.
Both assertions remain true after localizing at the maximal ideal
$(x,y,w_0,w_1,\ldots)$.
\end{example}
See \cite[Example 10.68.3, Tag 00LH]{Stacks}.

\begin{lemma}[Permutation under local finiteness hypotheses]
\label{known-regular-permutation}
If $R$ is Noetherian and local and $M$ is a finite $R$-module,
every permutation of an $M$-regular sequence is $M$-regular.
\end{lemma}
This is \cite[Lemma 10.68.4, Tag 00LJ]{Stacks}.
The local and finite hypotheses distinguish it from the preceding examples.

\begin{lemma}[Four equivalent regularity conditions]
\label{known-regular-four-equivalences}
Let $(R,\mathfrak m)$ be Noetherian and local, let $M\ne0$ be a
finite $R$-module, and take $f_1,\ldots,f_r\in\mathfrak m$.
Then $M$-regularity, $M$-Koszul-regularity, $M$-$H_1$-regularity
and $M$-quasi-regularity of this sequence are equivalent.
In particular the four conditions agree for sequences in
$\mathfrak m$ when $M=R$.
\end{lemma}
See \cite[Lemma 15.31.7, Tag 09CC]{Stacks}.

\begin{lemma}[Positive powers preserve regularity]
\label{known-regular-positive-powers}
For any $R$-module $M$ and any positive integers $e_1,\ldots,e_r$,
the sequence $(f_1,\ldots,f_r)$ is $M$-regular if and only if
$(f_1^{e_1},\ldots,f_r^{e_r})$ is $M$-regular.
The order is the same on both sides.
\end{lemma}
This is \cite[Lemma 10.68.9, Tag 07DV]{Stacks}; neither
Noetherianity nor finite generation of $M$ is assumed.

\begin{lemma}[Flat change of scalars]
\label{known-koszul-flat-change}
Let $\varphi:R\to S$ be flat, and set $N=M\otimes_R S$.
An $M$-$H_1$-regular sequence $(f_i)$ maps to an
$N$-$H_1$-regular sequence $(\varphi(f_i))$.
Likewise an $M$-Koszul-regular sequence maps to an
$N$-Koszul-regular sequence.
\end{lemma}
See \cite[Lemma 15.31.5, Tag 062H]{Stacks}.
The Koszul complex commutes with scalar extension.

\begin{lemma}[Annihilation of Koszul homology]
\label{known-koszul-null-homotopy}
Multiplication by each $f_i$ on $K(f;R)$ is chain homotopic
to zero. Consequently every homology module of $K(f;R)$
is annihilated by $J$.
\end{lemma}
This is \cite[Lemma 15.29.6, Tag 0663]{Stacks}, using the
exterior-multiplication homotopy of Lemma 15.29.5.

\begin{lemma}[Changing a generating sequence of fixed length]
\label{known-koszul-generators}
Suppose that $I=(f_1,\ldots,f_r)$. If $I$ also has a
quasi-regular generating sequence of length $r$, then
$(f_1,\ldots,f_r)$ is quasi-regular.
The same assertion holds with $H_1$-regularity, and also
with Koszul-regularity, in place of quasi-regularity.
\end{lemma}
See \cite[Lemma 15.31.15, Tag 066A]{Stacks}.
The equality of the two lengths is part of each assertion.

For the next statement, an ideal is Koszul-regular,
$H_1$-regular or quasi-regular if every prime containing
it has a principal open neighborhood on which the ideal
has a finite generating sequence with the indicated property.
This is the local convention of
\cite[Definition 15.33.1]{Stacks}; it does not assert the
existence of one such generating sequence over the whole ring.

\begin{lemma}[Faithfully flat descent for regular ideals]
\label{known-koszul-ideal-descent}
Let $A\to B$ be faithfully flat, and let $I\subset A$ be an ideal.
If $IB$ is a Koszul-regular ideal, then $I$ is Koszul-regular.
The same descent assertion holds for $H_1$-regular ideals
and for quasi-regular ideals.
\end{lemma}
This is \cite[Lemma 15.33.4, Tag 068N]{Stacks}.
The local generating convention is essential to its scope.

\section{Height bounds and graded generation}
\label{sec:known-height-graded}

\begin{lemma}[Height bounds for finitely many equations]
\label{known-height-equations}
Let $R$ be Noetherian and let $f_1,\ldots,f_r\in R$.
A prime minimal over $(f_1,\ldots,f_r)$ has height at most $r$.
More generally, if $\mathfrak p,\mathfrak q$ are prime and
$\mathfrak q$ is minimal over $(\mathfrak p,f_1,\ldots,f_r)$,
then every chain of primes from $\mathfrak p$ to $\mathfrak q$
has length at most $r$.
\end{lemma}
See \cite[Lemma 10.60.12, Tag 0BBZ]{Stacks}.

In the following statements $S=\bigoplus_{d\ge0}S_d$ is
nonnegatively graded and $S_+=\bigoplus_{d>0}S_d$.
Modules may be graded by all integers.

\begin{lemma}[Graded Nakayama statements]
\label{known-graded-nakayama}
Let $M$ be a graded $S$-module.
\begin{enumerate}
\item If $M$ is finite and $S_+M=M$, then $M=0$.
\item If $N,N'\subset M$ are graded submodules, $N'$ is finite,
      and $M=N+S_+N'$, then $M=N$.
\item A graded map $N\to M$ is surjective whenever $M$ is finite
      and its induced map $N/S_+N\to M/S_+M$ is surjective.
\item If $M$ is finite, homogeneous elements $x_1,\ldots,x_n$
      whose images generate $M/S_+M$ generate $M$ itself.
\end{enumerate}
\end{lemma}
These are the four clauses of
\cite[Lemma 10.56.1, Tag 0EKB]{Stacks}.
The second clause requires finiteness of $N'$.

\begin{lemma}[Positive-degree algebra generators]
\label{known-graded-algebra-generators}
A family of homogeneous elements of $S_+$ generates $S$
as an $S_0$-algebra exactly when it generates $S_+$ as an
ideal of $S$. The family need not be finite, and $S$ need
not be Noetherian.
\end{lemma}
See \cite[Lemma 10.58.1, Tag 07Z4]{Stacks}.

\subsection{Graded Koszul resolutions and their duals}

We now allow \(S\) to be a commutative \(\mathbf Z\)-graded ring;
the nonnegative grading used in the preceding subsection is a special
case. We use the ordinary commutative multiplication on \(S\), and the
shift convention \(M(a)_r=M_{a+r}\). We write
\[
 \begin{aligned}
 \operatorname{GrHom}_S(M,N)_a
 &=\{\text{homogeneous \(S\)-linear maps of degree \(a\)}\},\\
 \operatorname{GrHom}_S(M,N)
 &=\bigoplus_{a\in\mathbf Z}\operatorname{GrHom}_S(M,N)_a.
 \end{aligned}
\]
Internal graded Ext is computed by applying this Hom to a graded free
resolution with degree-zero differentials. These are Serre's internal
Hom and Ext conventions in
\cite[III, \S4, no.~68, pp.~261--262]{C2AGBasic02FAC}; the same
degreewise construction works for a \(\mathbf Z\)-graded ring.
We call a finite sequence Koszul-regular when its Koszul complex has
zero homology in every positive degree
\cite[Definition~15.31.1, Tag~062E]{Stacks}. This condition does not
require its quotient ring to be nonzero.

\emph{Methods: Serre's graded Koszul truncation and exterior-product
duality, with the Koszul differential and regularity criterion of
\cite[Tags~0621 and 062F]{Stacks}.}

\begin{lemma}[The ideal resolved by a graded Koszul complex]
\label{c3agbasic14:koszul-ideal}
Let \(S\) be a commutative graded ring, and let
\(f_1,\ldots,f_s\in S\), \(s\geq1\), be a homogeneous Koszul-regular
sequence of common degree \(d\). Put \(J=(f_1,\ldots,f_s)\) and, for
\(0\leq q\leq s-1\), put
\[
 L^q=\bigoplus_{1\leq i_0<\cdots<i_q\leq s}S(-d(q+1)),
\]
with basis \(e_{i_0\cdots i_q}\). Define
\[
 d(e_{i_0\cdots i_{q+1}})
 =\sum_{j=0}^{q+1}(-1)^j f_{i_j}
 e_{i_0\cdots\widehat{i_j}\cdots i_{q+1}},
 \qquad \epsilon(e_i)=f_i.
\]
Then the sequence
\[
 0\longrightarrow L^{s-1}\longrightarrow\cdots\longrightarrow
 L^0\xrightarrow{\epsilon}J\longrightarrow0
\]
is a graded free resolution with degree-zero differentials. For every
graded \(S\)-module \(M\) and every \(q\geq0\),
\(\operatorname{GrExt}^q_S(J,M)\) is the degree-\(q\) cohomology of
\[
 \operatorname{GrHom}_S(L^0,M)\longrightarrow\cdots\longrightarrow
 \operatorname{GrHom}_S(L^{s-1},M).
\]
More generally, the same assertions hold for arbitrary integer degrees
\(d_i=\deg f_i\), after replacing the shift \(-d(q+1)\) in each
summand by \(-\sum_{j=0}^q d_{i_j}\).
\end{lemma}

\begin{proof}
We use the truncated Koszul resolution underlying
\cite[III, \S4, no.~69, Proposition~1 and Lemma~1, pp.~262--263]
{C2AGBasic02FAC}. Serre treats powers of the polynomial variables;
here we retain only the positive Koszul acyclicity required by the
argument.

Set
\[
 K_r=\bigwedge^r(\bigoplus_i S(-d_i)e_i),
\]
with differential determined by \(d(e_i)=f_i\)
\cite[Definitions~15.29.1--2, Tag~0621]{Stacks}.
Each term \(f_{i_j}e_{I\setminus\{i_j\}}\) has the same internal
degree \(\sum_{i\in I}d_i\) as \(e_I\), so the differential has
degree zero. Its image in \(K_0=S\) is \(J\), and
\(H_0(K)=S/J\). Koszul regularity makes \(K\) exact in positive
degrees. Removing \(S\to S/J\) therefore leaves the asserted free
resolution of \(J\), with \(L^q=K_{q+1}\). Applying internal graded
Hom gives the stated Ext computation by definition. This also covers
\(s=1\), when the resolution consists of its single free module.
\end{proof}

\begin{lemma}[The graded dual of a complete-intersection resolution]
\label{c3agbasic14:koszul-dual}
Let \(S\) be a commutative graded ring and let
\(f_1,\ldots,f_c\) be a homogeneous regular sequence of positive
degrees \(m_1,\ldots,m_c\). Put
\[
 A=S/(f_1,\ldots,f_c),\qquad m=\sum_{i=1}^c m_i.
\]
For \(0\leq q\leq c\), put
\[
 K_q=\bigoplus_{1\leq i_1<\cdots<i_q\leq c}
 S(-m_{i_1}-\cdots-m_{i_q}),
\]
where \(K_0=S\). With differential
\[
 d(e_{i_1\cdots i_q})
 =\sum_{j=1}^q(-1)^{j+1}f_{i_j}
 e_{i_1\cdots\widehat{i_j}\cdots i_q},
\]
the augmented sequence
\[
 0\longrightarrow K_c\longrightarrow\cdots\longrightarrow
 K_1\longrightarrow K_0\longrightarrow A\longrightarrow0
\]
is a graded free resolution with degree-zero differentials. For every
\(b\in\mathbf Z\) and \(q\geq0\),
\[
 \operatorname{GrExt}^q_S(A,S(b))\cong
 \begin{cases}
  A(m+b),&q=c,\\
  0,&q\ne c.
 \end{cases}
\]
If \(A\ne0\), its projective dimension over \(S\) is \(c\).
The free resolution and Ext formula hold more generally for any finite
homogeneous Koszul-regular sequence of arbitrary integer degrees;
the projective-dimension conclusion still requires \(A\ne0\).
The empty sequence is included, with \(c=0\), \(m=0\), and \(A=S\).
\end{lemma}

\begin{proof}
\emph{Outline.} We apply the regular-to-Koszul-regular criterion, pair
complementary exterior powers to identify the dual complex, and use its
top Ext group to obtain the projective-dimension lower bound. The
graded complete-intersection calculation is Serre's in
\cite[III, \S5, no.~78, pp.~273--274]{C2AGBasic02FAC}. We give the
argument with the stated arbitrary degrees and Koszul regularity.

Regular sequences are Koszul-regular by
\cite[Lemma~15.31.2, Tag~062F]{Stacks}. Positive Koszul acyclicity
therefore proves exactness of the augmentation, and the degree
calculation in the preceding lemma makes all differentials homogeneous
of degree zero.

Let \(E=\bigoplus_i S(-m_i)e_i\), and use the ordered top wedge
\(e_1\wedge\cdots\wedge e_c\) to identify
\(\bigwedge^cE=S(-m)\). Exterior multiplication gives perfect pairings
\[
 K_q\otimes_S K_{c-q}\longrightarrow S(-m),
 \qquad
 \operatorname{GrHom}_S(K_q,S(b))\cong K_{c-q}(m+b).
\]
For the signs, let \(P_q(u)\) send \(w\in K_q\) to the coefficient
of \(w\wedge u\) in the ordered top wedge. If \(w\in K_{q+1}\)
and \(u\in K_{c-q}\), the Leibniz rule applied to the zero wedge
\(w\wedge u\in\bigwedge^{c+1}E\) gives
\[
 d(w)\wedge u=(-1)^q w\wedge d(u).
\]
Thus for the Hom differential \(\delta(\varphi)=\varphi\circ d\)
we have \(\delta P_q=(-1)^qP_{q+1}d\).
Multiplying \(P_q\) by \((-1)^{q(q-1)/2}\) makes these identifications
an isomorphism of cochain complexes from the reversed Koszul complex,
with its internal shift \(m+b\), to the Hom complex. Koszul regularity
leaves only \(H_0(K)=A\); this proves the full Ext formula, including
\(q>c\).

The free resolution gives \(\operatorname{pd}_S A\leq c\).
If \(A\ne0\), we have a nonzero top Ext group. This also gives the
ungraded lower bound: all terms of \(K\) are finite free, and the same
dual calculation after forgetting internal degrees yields
\(\operatorname{Ext}^c_S(A,S)\cong A\ne0\).
Hence \(\operatorname{pd}_S A=c\). Every step used only positive
Koszul acyclicity, so it proves the more general assertion as well.
For \(c=0\), we simply have \(K_0=A=S\), with the displayed Hom
and projective-dimension formulas.
\end{proof}
\space
\section{Formal smoothness and geometric regularity}
\label{sec:known-formal-geometry}
\emph{Methods: square-zero lifting, split differential sequences, field
extensions, continuous lifts and adic completion.}

\begin{definition}[Ordinary formal smoothness]\label{known-stacks-00TI}
A ring map $R\to S$ is formally smooth if, for every $R$-algebra $D$,
every ideal $J\subset D$ with $J^2=0$, and every $R$-algebra map
$S\to D/J$, there exists an $R$-algebra map $S\to D$ lifting it.
\end{definition}
This is \citet[Definition~10.138.1, Tag~00TI]{Stacks}; no finiteness
condition is included.

\begin{lemma}[Composition]\label{known-stacks-031H}
If $A\to B$ and $B\to C$ are formally smooth ring maps, then
$A\to C$ is formally smooth.
\end{lemma}
See \citet[Lemma~10.138.3, Tag~031H]{Stacks}.

\begin{lemma}[The split differential sequence]\label{known-stacks-031K}
For ring maps $A\to B\to C$ with $B\to C$ formally smooth, the sequence
\[
0\longrightarrow\Omega_{B/A}\otimes_B C
\longrightarrow\Omega_{C/A}\longrightarrow\Omega_{C/B}
\longrightarrow0
\]
is short exact and splits as a sequence of $C$-modules.
\end{lemma}
See \citet[Lemma~10.138.9, Tag~031K]{Stacks}.

\begin{lemma}[Localization]\label{known-stacks-04EG}
For any ring $R$ and multiplicative subset $S\subset R$, the map
$R\to S^{-1}R$ is formally étale: every compatible lifting problem
across a square-zero ideal has a unique solution.
\end{lemma}
See \citet[Lemma~10.150.5, Tag~04EG]{Stacks}.

\begin{proposition}[Field-extension criteria]
\label{known-stacks-0321}
Let $K/k$ be an arbitrary field extension. In characteristic zero,
$K/k$ is separable, $K$ is geometrically reduced and formally smooth
over $k$, $H_1(L_{K/k})=0$, and the natural map
$K\otimes_k\Omega_{k/\mathbf Z}\to\Omega_{K/\mathbf Z}$ is injective.
In characteristic $p>0$, the following six conditions are equivalent:
\begin{enumerate}
\item $K/k$ is separable;
\item $K\otimes_k k^{1/p}$ is reduced;
\item $K$ is geometrically reduced over $k$;
\item $K\otimes_k\Omega_{k/\mathbf F_p}\to\Omega_{K/\mathbf F_p}$ is injective;
\item $H_1(L_{K/k})=0$;
\item $K$ is formally smooth over $k$.
\end{enumerate}
In particular, formal smoothness of an extension field is equivalent
to separability, and every characteristic-zero extension is formally smooth.
\end{proposition}
These are Lemma~10.158.8 and Proposition~10.158.9 of the Stacks Project
\citep[Tags~0321 and~0322]{Stacks}.
No finite-generation or algebraicity hypothesis is assumed.

\subsection{Smoothness and geometric regularity}

\begin{lemma}[Smoothness from flatness and a smooth fiber]
\label{known-stacks-00TF}
Let \(R\to S\) be a ring map and let \(\mathfrak q\in\operatorname{Spec}(S)\)
lie over \(\mathfrak p\in\operatorname{Spec}(R)\). Suppose that
\(R\to S_g\) is finitely presented for some \(g\notin\mathfrak q\),
that \(R_{\mathfrak p}\to S_{\mathfrak q}\) is flat, and that
\(S\otimes_R\kappa(\mathfrak p)\) is smooth over \(\kappa(\mathfrak p)\)
at the prime induced by \(\mathfrak q\). Then \(R\to S\) is smooth
at \(\mathfrak q\).
\cite[Lemma~10.137.16, Tag~00TF]{Stacks}
\end{lemma}

\begin{lemma}[Testing geometric regularity]
\label{known-stacks-0381}
For a field \(k\) and a Noetherian \(k\)-algebra \(A\), the following
conditions are equivalent:
\begin{enumerate}
\item \(k'\otimes_k A\) is regular for every finitely generated
field extension \(k'/k\);
\item \(k'\otimes_k A\) is regular for every finite purely inseparable
field extension \(k'/k\).
\end{enumerate}
Here a regular ring is a Noetherian ring whose local rings at all
prime ideals are regular local rings.
\cite[Lemma~10.166.1, Tag~0381]{Stacks}
\end{lemma}

\begin{definition}[Geometrically regular algebras]
\label{known-stacks-0382}
A Noetherian algebra \(A\) over a field \(k\) is \emph{geometrically
regular over \(k\)} when it satisfies the equivalent conditions
of Lemma~\ref{known-stacks-0381}.
\cite[Definition~10.166.2, Tag~0382]{Stacks}
\end{definition}

\begin{definition}[Geometric regularity at a point]
\label{known-stacks-038T}
Let \(X\) be a locally Noetherian scheme over a field \(k\).
It is \emph{geometrically regular at \(x\in X\) over \(k\)} if,
for every finitely generated field extension \(k'/k\) and every
point \(x'\in X_{k'}\) above \(x\), the local ring
\(\mathcal O_{X_{k'},x'}\) is regular.
It is \emph{geometrically regular over \(k\)} if this holds at every
point of \(X\).
\cite[Definition~33.12.1, Tag~038T]{Stacks}
\end{definition}

\subsection{Adic formal smoothness}
\label{c2knowngeom:adic-smoothness}

We use continuous lifting to discrete square-zero test rings.
For a ring map \(R\to S\) and an ideal \(\mathfrak n\subset S\),
formal smoothness for the \(\mathfrak n\)-adic topology means:
every commutative diagram \(R\to B\), \(S\to B/J\), with
\(B\) discrete, \(J^2=0\), and \(S\to B/J\) continuous,
has a continuous compatible lift \(S\to B\).
This is \citep[Definitions~15.38.1 and 15.38.3,
Lemma~15.38.2]{Stacks}.  One may give \(R\) the discrete
topology, or any adic topology for which \(R\to S\) is continuous.

\begin{lemma}[Completion preserves the adic lifting condition]
\label{c2knowngeom:formal-smooth-completion}
Let \(\mathfrak m\subset R\) and \(\mathfrak n\subset S\)
be finitely generated ideals, and let \(R\to S\) be continuous
for their adic topologies.  Write
\[
 \widehat R=\varprojlim_a R/\mathfrak m^a,\qquad
 \widehat S=\varprojlim_b S/\mathfrak n^b,\qquad
 \widehat{\mathfrak n}=\mathfrak n\widehat S.
\]
The following are equivalent:
\begin{enumerate}
\item \(R\to S\) is formally smooth for the
\(\mathfrak n\)-adic topology;
\item \(R\to\widehat S\) is formally smooth for the
\(\widehat{\mathfrak n}\)-adic topology;
\item \(\widehat R\to\widehat S\) is formally smooth for the
\(\widehat{\mathfrak n}\)-adic topology.
\end{enumerate}
The rings need not be local or Noetherian.
\end{lemma}

\sourcecredit{See \citep[Lemma~15.38.4, Tag~07ED]{Stacks}.
For finitely generated ideals, completion has the expected
adic quotients.  Consequently the discrete square-zero test
diagrams are identified before and after completion.}

\begin{lemma}[Arbitrary scalar extension for adic formal smoothness]
\label{c2knowngeom:formal-smooth-base-change}
Let \(R\to S\) be formally smooth for the
\(\mathfrak n\)-adic topology, where \(\mathfrak n\) is any
ideal of \(S\).  For any ring map \(R\to R'\), set
\[
 S'=S\otimes_R R',\qquad \mathfrak n'=\mathfrak nS'.
\]
Then \(R'\to S'\) is formally smooth for the
\(\mathfrak n'\)-adic topology.
\end{lemma}

\sourcecredit{This is \citep[Lemma~15.38.8, Tag~07EG]{Stacks}.
Restrict a square-zero lifting problem to \(S\), lift there,
and use the tensor-product universal property.  The tensor
product in the statement is the ordinary tensor product;
neither flatness of \(R'\) nor finite generation of
\(\mathfrak n\) is assumed.}

\begin{theorem}[Regularity over a field and adic formal smoothness]
\label{c2knowngeom:regular-formally-smooth}
Let \(k\) be a field and \((A,\mathfrak m,K)\) a Noetherian
local \(k\)-algebra, with residue field \(K\).
If \(\operatorname{char}k=0\), then
\[
 A\text{ is regular}
 \quad\Longleftrightarrow\quad
 k\to A\text{ is formally smooth for the }\mathfrak m
 \text{-adic topology}.
\]
If \(\operatorname{char}k=p>0\), the following five conditions
are equivalent:
\begin{enumerate}
\item \(A\) is geometrically regular over \(k\);
\item \(k\to A\) is formally smooth for the
\(\mathfrak m\)-adic topology;
\item \(A\otimes_k k'\) is regular for every finite extension
\(k\subset k'\subset k^{1/p}\);
\item \(A\) is regular and the canonical map
\[
 H_1(L_{K/k})\longrightarrow\mathfrak m/\mathfrak m^2
\]
is injective;
\item \(A\) is regular and the canonical map
\[
 \Omega_{k/\mathbf F_p}\otimes_k K
 \longrightarrow
 \Omega_{A/\mathbf F_p}\otimes_A K
\]
is injective.
\end{enumerate}
Here \(H_1\) denotes cotangent homology in degree \(1\);
the map in the fourth condition belongs to the
Jacobi--Zariski sequence for \(k\to A\to K\).
\end{theorem}

\sourcecredit{See \citep[Theorem~15.41.1, Tag~07EL]{Stacks}.
The positive-characteristic proof uses purely inseparable
scalar extensions and adjusts a preliminary lift by a
derivation, using the displayed differential injection.
No finite-type hypothesis on the \(k\)-algebra \(A\) is imposed.}

\subsection{Complete local presentations and formal smoothness}
\label{c2knowngeom:complete-local-presentations}

Formal smoothness for an adic topology is understood through
continuous lifting to discrete square-zero test rings, as in
\citep[Definitions~15.38.1 and 15.38.3]{Stacks}.
A Cohen ring is a complete discrete valuation ring whose
uniformizer is a prime integer; see
\citep[Definition~10.160.5]{Stacks}.

\begin{lemma}[Compatible regular presentations]
\label{c2knowngeom:compatible-regular-presentations}
Given a local homomorphism \(A\to B\) between Noetherian
complete local rings, one can find a commutative square
\[
\begin{array}{ccc}
R&\longrightarrow&A\\
\downarrow&&\downarrow\\
S&\longrightarrow&B
\end{array}
\]
whose horizontal maps are surjective and whose left map
carries a regular system of parameters of \(R\) into a
regular system of parameters of \(S\).
Both \(R\) and \(S\) are power series rings in finitely many
variables.  Their coefficient rings can be chosen to be
fields when the residue field of \(A\) has characteristic
zero, and Cohen rings when it has characteristic \(p>0\).
In particular, \(R\to S\) is flat and
\(S/\mathfrak m_R S\) is regular.
\end{lemma}

\sourcecredit{See \citep[Lemma~15.40.3, Tag~07NN]{Stacks}.
Starting with Cohen presentations, lift the map between
the quotients.  Additional formal variables then make the
images of the chosen parameters independent.  The conclusion
about the closed fiber is regularity, without an assertion
of geometric regularity.}

\begin{lemma}[Adic formal smoothness implies flatness]
\label{c2knowngeom:adic-smooth-implies-flat}
Let \(A\to B\) be a local homomorphism of Noetherian local
rings.  If it is formally smooth for the
\(\mathfrak m_B\)-adic topology, then \(B\) is flat over \(A\).
The rings are not required to be complete.
\end{lemma}

\sourcecredit{This is \citep[Lemma~15.41.3, Tag~07NP]{Stacks}.
After completion, a compatible regular presentation gives
a flat algebra surjecting onto \(B\).  Formal smoothness
provides a section, so \(B\) is a direct summand of a flat
module; flatness then descends from the completions.}

\begin{proposition}[The closed-fiber criterion]
\label{c2knowngeom:closed-fibre-smoothness}
Let \(A\to B\) be a local homomorphism of Noetherian local
rings.  Put
\[
k=A/\mathfrak m_A,\qquad
\overline B=B\otimes_A k=B/\mathfrak m_A B.
\]
The following conditions are equivalent:
\begin{enumerate}
\item \(B\) is flat over \(A\), and \(\overline B\) is
geometrically regular over \(k\);
\item \(B\) is flat over \(A\), and \(k\to\overline B\)
is formally smooth for the
\(\mathfrak m_{\overline B}\)-adic topology;
\item \(A\to B\) is formally smooth for the
\(\mathfrak m_B\)-adic topology.
\end{enumerate}
No completeness hypothesis is imposed here.
\end{proposition}

\sourcecredit{See \citep[Proposition~15.41.5, Tag~07NQ]{Stacks}.
Completion and compatible power series presentations reduce
the converse implication to correcting a preliminary lift
by a derivation.  Geometric regularity of the closed fiber
supplies the necessary injection of differential modules.}

\begin{lemma}[Lifting a formally smooth closed fiber]
\label{c2knowngeom:lift-complete-closed-fibre}
Let \(A\) be a Noetherian complete local ring with residue
field \(k\).  Suppose \(B\) is a Noetherian complete local
\(k\)-algebra and \(k\to B\) is formally smooth for the
\(\mathfrak m_B\)-adic topology.  There exist a Noetherian
complete local ring \(C\), a local homomorphism \(A\to C\)
formally smooth for the \(\mathfrak m_C\)-adic topology,
and an isomorphism of \(k\)-algebras
\[
C\otimes_A k\ \cong\ B.
\]
\end{lemma}

\sourcecredit{This existence statement is
\citep[Lemma~15.41.6, Tag~07NR]{Stacks}.
In compatible regular presentations, remove the parameter
equations cutting out the prescribed special fiber.
The remaining presentation has the required fiber and
descends by scalar extension to \(A\).}

\begin{proposition}[Regularity of a map of complete local rings]
\label{c2knowngeom:complete-local-regularity}
Let \(A\to B\) be a local homomorphism of Noetherian
complete local rings, and set
\[
k=A/\mathfrak m_A,\qquad \overline B=B\otimes_A k.
\]
The following four conditions are equivalent:
\begin{enumerate}
\item \(A\to B\) is a regular homomorphism;
\item \(B\) is flat over \(A\), and \(\overline B\) is
geometrically regular over \(k\);
\item \(B\) is flat over \(A\), and \(k\to\overline B\)
is formally smooth for the
\(\mathfrak m_{\overline B}\)-adic topology;
\item \(A\to B\) is formally smooth for the
\(\mathfrak m_B\)-adic topology.
\end{enumerate}
Here regularity of the homomorphism means flatness together
with geometric regularity of
\(B\otimes_A\kappa(\mathfrak p)\) over
\(\kappa(\mathfrak p)\) for every
\(\mathfrak p\in\operatorname{Spec}A\).
\end{proposition}

\sourcecredit{See \citep[Proposition~15.50.2, Tag~07PM;
Definition~15.42.1]{Stacks}.
The additional all-fibers assertion is proved by reducing
to power series coefficient rings and using extended
derivations to handle purely inseparable field extensions.
Both completeness hypotheses belong to this formulation.}

\subsection{Regular rings and their completions}

\begin{lemma}[Regular local rings and global dimension]
\label{known-regular-local-global-dimension}
A Noetherian local ring $R$ is regular if and only if its global dimension
is finite. In this case $R_{\mathfrak p}$ is a regular local ring for every
prime ideal $\mathfrak p\subset R$.
\end{lemma}
See \cite[Lemma 10.110.6, Tag 0AFS]{Stacks}.

\begin{lemma}[Completion of a G-ring]
\label{known-g-ring-adic-completion}
Let $A$ be a G-ring, let $I\subset A$ be any ideal, and set
$\widehat A=\varprojlim_n A/I^n$. Then $A\to\widehat A$ is regular:
it is flat and all its fiber rings are Noetherian and geometrically regular
over their residue fields. Here being a G-ring means that $A$ is Noetherian
and each map $A_{\mathfrak p}\to\widehat{A_{\mathfrak p}}$ to the completion
at the maximal ideal of $A_{\mathfrak p}$ is regular.
\end{lemma}
See \cite[Lemma 15.51.14, Tag 0AH2; Definitions 15.51.1 and 15.42.1,
Tags 07GH and 07BZ]{Stacks}.

\begin{lemma}[Kunz's criterion]
\label{known-kunz-frobenius-flatness}
Let $p$ be prime and let $A$ be a Noetherian ring in which $p=0$.
Then $A$ is regular if and only if its Frobenius homomorphism
\[
 F:A\longrightarrow A,\qquad a\longmapsto a^p,
\]
is flat. No finiteness assumption on $F$ is required.
\end{lemma}
See \cite[Lemma 51.17.6, Tag 0EC0]{Stacks}, credited there to Kunz.

\begin{lemma}[A flat formal-category conormal gives the symmetric associated graded]\label{c5agbasic30:617}
Let \(A\) be a commutative \(\mathbb Q\)-algebra. An adic formal category here has object scheme \(\operatorname{Spec}A\) and arrow formal scheme \(\operatorname{Spf}B\), source and target maps \(s,t:A\to B\), identity augmentation \(\epsilon:B\to A\), and associative unital composition given by \(\Delta:B\to B\widehat\otimes_{A,t,s}B\). Put \(I=\ker\epsilon\) and \(P=I/I^2\), and require \(B\simeq\varprojlim B/I^{n+1}\), with this separated complete topology. The two induced \(A\)-module structures on \(P\) coincide.

If the conormal module \(P\) is flat over \(A\),
the canonical surjection
\[
 \operatorname{Sym}_A^nP\longrightarrow I^n/I^{n+1}
\]
is an isomorphism for every \(n\geq0\).  Each \(B/I^{n+1}\) is flat over
\(A\) for both \(s\) and \(t\).
\end{lemma}
\begin{proof}
Put \(C_r=B/I^r\). The canonical graded map is surjective
because \(I^n\) is generated by products of \(n\) elements of
\(I\). Degrees zero and one are immediate. Suppose injectivity
has been proved in every positive degree less than \(n\),
where \(n\ge2\), and reduce composition to
\[
 R=C_2\otimes_{A,t,s}C_n.
\]
Let \(I_1,I_2\) be the ideals generated by the augmentation
ideals in the first and second factors, and set \(J=I_1+I_2\).
Then \(I_1^2=0\), \(I_2^n=0\), so
\(J^{n+1}=0\) and \(J^n=I_1I_2^{n-1}\).

As a right \(A\)-module via \(t\), the first factor splits
as \(C_2=A\oplus P\), by its augmentation and unit. Thus
\(I_1=P\otimes_AC_n\). Flatness of \(P\) gives the exact
inclusions into this tensor product and identifies
\[
 J^n=P\otimes_A(I^{n-1}/I^n)
     \simeq P\otimes_A\operatorname{Sym}^{n-1}_AP.
\]
The same splitting and flatness give
\(I_1\cap I_2=I_1I_2\). The two unit identities for composition
therefore show, for \(x\in I\), that
\[
 \Delta(x)=x\otimes1+1\otimes x\pmod {J^2}.
\]
Indeed the difference vanishes under both projections obtained
by applying the augmentation to one factor. The continuous
composition map can be evaluated in \(R\), whose total
augmentation ideal is nilpotent.

On a product of \(n\) classes of \(P\), this map has its
degree-\(n\) component equal to
\[
 \partial_n:\operatorname{Sym}^n_AP\longrightarrow
 P\otimes_A\operatorname{Sym}^{n-1}_AP,
 \qquad \prod_{i=1}^nw_i\longmapsto
 \sum_{i=1}^n w_i\otimes\prod_{j\ne i}w_j.
\]
Terms with two first-factor augmentation terms vanish, as do
terms with \(n\) second-factor terms. Any quadratic correction
has total degree at least \(n+1\) and also vanishes. An element
in the kernel of \(\operatorname{Sym}^nP\to I^n/I^{n+1}\)
therefore belongs to \(\ker\partial_n\). Multiplication after
\(\partial_n\) is \(n\) times the identity. Since \(A\) is a
\(\mathbb Q\)-algebra, this kernel is zero. Induction proves
the graded isomorphism in every degree.

Each \(\operatorname{Sym}^n_AP\) is flat. Indeed the tensor
power of a flat module is flat, and the averaging idempotent
\(\frac1{n!}\sum_{\sigma\in\mathfrak S_n}\sigma\) makes its
symmetric power a direct summand. The successive exact
sequences with these flat quotients show that every \(C_r\)
is flat. On the associated graded the source and target
actions agree, because \(t(a)-s(a)\in I\). The same extension
argument therefore proves flatness for both \(s\) and \(t\).

Gabriel's formal-group discussion provides related
single-object and filtered-tensor constructions, with
pseudocompact hypotheses \cite[Expos\'e~VII\,B, 2.7 and 5.1.2;
13 October 2024 edition]{C5B30GabrielVIIB2024}. The proof above
is direct for the stated arbitrary \(\mathbb Q\)-algebra and
flat, possibly infinitely generated conormal module; no
pseudocompact or finite-rank hypothesis is used.
\end{proof}

\begin{lemma}[Unique inversion for a flat-conormal formal category]\label{c5agbasic30:619}
Let \(A\) be a commutative \(\mathbb Q\)-algebra. An adic formal category here has object scheme \(\operatorname{Spec}A\) and arrow formal scheme \(\operatorname{Spf}B\), source and target maps \(s,t:A\to B\), identity augmentation \(\epsilon:B\to A\), and associative unital composition given by \(\Delta:B\to B\widehat\otimes_{A,t,s}B\). Put \(I=\ker\epsilon\) and \(P=I/I^2\), and require \(B\simeq\varprojlim B/I^{n+1}\), with this separated complete topology. The two induced \(A\)-module structures on \(P\) coincide. Assume \(P\) is flat over \(A\). Then the formal category is a formal groupoid: every arrow has a two-sided inverse, and inversion is a morphism of formal schemes uniquely determined by composition and identity.
\end{lemma}
\begin{proof}
We first make the tensor-filtration step explicit. The
symmetric-conormal result proved in
Lemma~\ref{c5agbasic30:617} gives
\(\operatorname{gr}_IB=\operatorname{Sym}_AP\) and flatness
of every \(B/I^r\) over \(A\), for both structure maps.
Only these finite quotients are used; flatness of their
inverse limit is not assumed.

For two finite filtrations whose graded pieces are flat,
tensoring the successive short exact sequences remains exact.
In particular, if \(M'\subset M\) and \(N'\subset N\)
are filtration terms with flat successive quotients, the
intersection in \(M\otimes_AN\) is
\[
 (M'\otimes_AN)\cap(M\otimes_AN')=M'\otimes_AN'.
\]
To verify this, tensor \(0\to N'\to N\to N/N'\to0\)
first with \(M'\) and then with \(M\); injectivity into
the second row follows by tensoring \(0\to M'\to M\)
with the flat modules \(N'\) and \(N/N'\).
Applying this identity successively to the finite filtration
terms identifies each associated graded piece of the total
tensor filtration with the direct sum of the tensor products
of the two corresponding graded pieces. Extensions of flat
modules are flat, so all exactness hypotheses used in this
finite induction follow from flatness of the graded pieces.

Apply the calculation to the finite quotients of the two
completed tensor products parametrizing, respectively,
composable arrow pairs and pairs with common source. For
any fixed total degree, taking the individual quotient
orders larger than that degree does not alter the calculation.
The individual-adic and total-ideal topologies are cofinal.
Thus both complete filtered algebras have associated graded
\[
 \operatorname{Sym}_AP\otimes_A\operatorname{Sym}_AP
   =\operatorname{Sym}_A(P\oplus P).
\]
The use of source or target in the tensor product makes no
difference on that associated graded, since the two induced
actions agree there. Gabriel's filtered-tensor lemma is a
related pseudocompact version; the finite calculation above
supplies the exact scope needed here
\cite[5.1.2, 13 October 2024 edition]{C5B30GabrielVIIB2024}.

Consider the shear map
\[
 (g,h)\longmapsto(g,hg)
\]
from composable pairs to pairs with common source. It is a
morphism of formal schemes by composition and the category
identities. Its degree-zero map is the identity. On degree
one the unit identities give the invertible matrix
\(\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\),
up to ordering of the two summands. Since the graded algebras
are symmetric, its whole associated graded map is an
isomorphism. Induction in the short exact sequences for
successive filtration quotients proves that every finite
quotient map is an isomorphism. Taking inverse limits gives
an isomorphism of complete separated filtered algebras and
therefore an inverse shear morphism.

Apply the inverse shear to the pair \((g,1_{s(g)})\). It gives
functorially an arrow \(h\) with \(hg=1_{s(g)}\). Apply the
same construction to \(h\), obtaining \(k\) with
\(kh=1_{s(h)}\). The compositions are well typed, and
associativity gives
\[
 k=k(hg)=(kh)g=g.
\]
Hence also \(gh=1_{s(h)}\). Two two-sided inverses coincide
by the same associative identity. The construction is a
composite of formal morphisms, so inversion is itself a
morphism and is uniquely determined.

Gabriel's Proposition~2.7 proves the related infinitesimal
formal-monoid assertion under its own hypotheses. Its
one-sided inverse recursion does justify a two-sided inverse;
the 2024 edition's repeated formula and variable labels are
notation issues, not a failure of that implication. The
argument here proves the stated formal-category assertion
without replacing it by a single-object or pseudocompact case.
\end{proof}

\subsection{Torsors and boundaries of formal algebraization}

\begin{proposition}[The local unit localization sequence]
\label{c6formal:unit-localization}
Let \(X=\operatorname{Spec}A\) for a Noetherian local ring
with closed point \(a\), and put \(U=X\setminus\{a\}\).
For the abelian sheaf of units on the Zariski site one has
the exact sequence
\[
\begin{aligned}
 H_a^0(X,\mathcal O_X^\times)&\longrightarrow
 \Gamma(X,\mathcal O_X^\times)\longrightarrow
 \Gamma(U,\mathcal O_U^\times)\longrightarrow
 H_a^1(X,\mathcal O_X^\times)\\
 &\longrightarrow\operatorname{Pic}(X)
 \longrightarrow\operatorname{Pic}(U)
 \longrightarrow H_a^2(X,\mathcal O_X^\times)
 \longrightarrow H^2(X,\mathcal O_X^\times).
\end{aligned}
\]
Here \(\operatorname{Pic}(X)=0\). The degree-one global
cohomology in this sequence is
\(H^1(X,\mathcal O_X^\times)\), not
\(H^1(X,\mathcal O_X)\).
\end{proposition}
\begin{proof}
Apply the localization sequence for an abelian sheaf to
\(\mathcal O_X^\times\); this is SGA~2, I.2.9, obtained
from an injective resolution and the exact sequence of
sections with support, as proved in I.2.8
\cite{C4SGA2Global}. The transition-function description
of line bundles identifies \(H^1(V,\mathcal O_V^\times)\)
with \(\operatorname{Pic}(V)\), for \(V=X,U\).
An invertible module over a local ring is free, so
\(\operatorname{Pic}(X)=0\).

In this precise Zariski setting, every open neighborhood
of the closed point is all of \(X\). Global sections
of any abelian sheaf on \(X\) are therefore its stalk
at that point, an exact functor. In particular the
terminal \(H^2(X,\mathcal O_X^\times)\) also vanishes,
and the sequence identifies
\(\operatorname{Pic}(U)\) with
\(H_a^2(X,\mathcal O_X^\times)\).
The separate vanishing of additive global cohomology
does not change the coefficient sheaf in the sequence.
\end{proof}

\begin{proposition}[A generic line and an oriented rank-two bundle]
\label{c6formal:sl2-hyperplane}
Let \(k\) be algebraically closed, let \(X=\mathbb P_k^2\),
and let \(z\in X\) be a closed point. Every nonzero extension
\[
 0\longrightarrow\mathcal O_X\longrightarrow E
 \longrightarrow I_z\longrightarrow0
\]
is locally free of rank two, has trivial determinant, and is
nontrivial. Its restriction to every line avoiding \(z\), including
the geometric generic line, is trivial. After choosing a determinant
trivialization, its frame torsor gives a nonneutral class of
\(H^1(X,\mathrm{SL}_2)\) killed by generic-hyperplane restriction.
The group \(\mathrm{SL}_2\) has no nontrivial character to
\(\mathbb G_m\). Consequently absence of multiplicative quotients
alone does not ensure this injectivity for noncommutative groups.
\end{proposition}
\begin{proof}
The projective-cohomology inputs are EGA~III.1, 2.1.12--2.1.15
\cite{C3EGAIIIone} and Stacks, Lemma~30.8.1, Tag~01XS
\cite{Stacks}. The sequence defining \(I_z\), the vanishings
\(H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0\), and the
Koszul resolution at the regular point give
\[
 \operatorname{Ext}^1_X(I_z,\mathcal O_X)
 \simeq\operatorname{Ext}^2_X(k(z),\mathcal O_X)\simeq k.
\]
To check the middle sheaf, choose regular parameters \(a,b\)
in \(R=\mathcal O_{X,z}\). The resolution
\[
 0\longrightarrow R\xrightarrow{(-b,a)}R^2
 \xrightarrow{(a,b)}(a,b)\longrightarrow0
\]
represents a generator of
\(\operatorname{Ext}^1_R((a,b),R)=R/(a,b)\).
A nonzero extension class is represented by a unit multiple
of this generator, so its middle module is free. Away from \(z\)
the quotient is already locally free and the extension locally
splits. Thus \(E\) is a vector bundle.

Its determinant is trivial on \(X\setminus\{z\}\), and hence on
\(X\): on the regular surface a Cartier divisor supported in this
codimension-two complement is zero. Since
\(H^0(X,I_z)=0\), the extension gives \(h^0(X,E)=1\), whereas
\(h^0(X,\mathcal O_X^2)=2\). Therefore \(E\) is nontrivial.
For a line \(L\) avoiding \(z\), restriction is an extension of
\(\mathcal O_L\) by itself, and splits because
\(H^1(L,\mathcal O_L)=0\). A frame on \(L\) can be adjusted
by multiplying one basis vector by a unit to preserve the chosen
determinant. The oriented frame torsor is consequently trivial on
\(L\), but not on \(X\). The same calculation holds after field
extension, and the geometric generic line avoids \(z\).

A character of \(\mathrm{SL}_2\) restricts trivially to either
root subgroup \(\mathbb G_a\), since the units in \(k[T]\)
are constants and a group homomorphism sends the identity to one.
The upper and lower elementary unipotent matrices generate
\(\mathrm{SL}_2(k)\). As \(\mathrm{SL}_2\) is reduced and
its \(k\)-points are dense, the character is identically one.
This establishes the asserted noncommutative limitation.
\end{proof}

\begin{proposition}[A flat formal graph without coherent algebraization]
\label{c6formal:nonproper-graph}
Let \(k\) have characteristic zero, put
\[
 A=k[[t]],\qquad X=\operatorname{Spec}A,\qquad Y=V(t),
 \qquad X'=\mathbb A_A^2,
\]
and write \(A\langle z,w\rangle\) for the \(t\)-adic completion
of \(A[z,w]\). For
\[
 f(z)=\sum_{n\geq1}t^nz^{n!},
\]
the coherent formal module
\[
 A\langle z,w\rangle/(w-f(z))\simeq A\langle z\rangle
\]
is flat over \(A\), has nonproper support, and has no coherent
algebraization on \(X'\). The complete local base pair \((X,Y)\)
satisfies \(\mathrm{Leff}\), and \(X\) is its only open
neighborhood of \(Y\). Proper formal support is therefore an
essential hypothesis in the relative effectivity assertion at issue.
\end{proposition}
\begin{proof}
The coefficients of \(f\) tend to zero \(t\)-adically, so it
belongs to \(A\langle z\rangle\). Translation of \(w\) by
\(f(z)\) is a continuous automorphism of
\(R=A\langle z,w\rangle\), with inverse translation by
\(-f(z)\). It identifies the displayed quotient with
\(A\langle z\rangle\). This ring embeds into \(A[[z]]\),
so it is torsion-free, hence flat, over the DVR \(A\).
Its special-fiber support is \(\mathbb A_k^1\), which is not proper.

We prove that \(f\) is transcendental over \(K(z)\), where
\(K=k((t))\). If it were algebraic, characteristic zero would
imply that the derivation \(\partial_z\) extends to the finite
field extension \(K(z,f)\). All derivatives of \(f\) would then
belong to one finite-dimensional \(K(z)\)-vector space.
After clearing denominators of a linear dependence, a nonzero
operator
\[
 D=\sum_{j=0}^r p_j(z)\partial_z^j,
 \qquad p_j(z)=\sum_m c_{jm}z^m\in K[z],
\]
would annihilate \(f\). For a nonnegative integer \(N\), write
\[
 D(z^N)=\sum_s P_s(N)z^{N+s},\qquad
 P_s(N)=\sum_{m-j=s}c_{jm}(N)_j,
\]
where \((N)_j=N(N-1)\cdots(N-j+1)\). There are finitely
many shifts \(s\). For all sufficiently large \(n\), the
cluster \(\{n!+s\}_s\) is disjoint from all other factorial
clusters. The coefficient of \(z^{n!+s}\) in \(Df\) is
therefore \(t^nP_s(n!)\). It is zero, so \(P_s\) has
infinitely many distinct roots and is the zero polynomial.
For fixed \(s\), the falling factorials occurring have distinct
degrees; they are linearly independent. Thus every \(c_{jm}\)
is zero, a contradiction.

Suppose a finite \(S=A[z,w]\)-module \(M\) completed to the
formal module in the statement. The map \(S\to R\) is flat
by Noetherian completion (Stacks, Tag~00MB, \cite{Stacks}).
Choose generators \(m_1,\ldots,m_q\) of \(M\).
The annihilator \(I=\operatorname{Ann}_S(M)\) is the kernel
of \(S\to M^q\), \(a\mapsto(am_i)_i\).
Flat base change preserves this kernel and the generating family,
so
\[
 IR=\operatorname{Ann}_R(M\otimes_SR)=(w-f(z)).
\]
The right side is nonzero, hence \(I\) contains a nonzero
polynomial \(P(z,w)\in A[z,w]\). Substitution into the quotient
gives \(P(z,f(z))=0\), contradicting transcendence. This excludes
arbitrary coherent modules, without an assumption that an
algebraization is itself a graph.

Every open neighborhood of the closed point of \(\operatorname{Spec}A\)
is the whole scheme. Finite projective modules on the complete
local formal base are free, and their homomorphisms are matrices
with entries in \(A\). They algebraize with their homomorphisms.
Thus this base pair has \(\mathrm{Leff}\), as asserted.
The example concerns removal of the proper-support condition;
it does not contradict the proper-support theorem.
\end{proof}

\begin{proposition}[Ambient depth does not imply formal eventual generation]
\label{c6formal:formal-generation-boundary}
Let \(X=\mathbb P_k^2\) and let \(Y\) be a line.
Although \(X\) has depth two at every closed point, not every
formal vector bundle on \(\widehat X_Y\) becomes generated by
global sections after a sufficiently positive twist.
More precisely, the overlap unit \(1+t^2/s\) on the usual charts,
where \(s=y/x\) and \(t=z/x\) and \(Y=V(z)\), defines
a formal line bundle \(M\) with \(M|_Y\simeq\mathcal O_Y\)
which has no algebraization on any neighborhood of \(Y\).
Universal eventual generation would algebraize this bundle by
a presentation with two finite free terms, a contradiction.
This conclusion does not identify which initial twist of \(M\)
or of a presentation kernel fails to be generated.
\end{proposition}
\begin{proof}
The two formal charts have rings
\[
 k[s][[t]],\qquad k[s^{-1}][[u]],\qquad u=t/s,
\]
with overlap \(k[s,s^{-1}][[t]]\). The unit \(g=1+t^2/s\)
defines \(M\), which is trivial modulo \(t^2\).
It is nontrivial modulo \(t^3\). Indeed, if \(g\) were a
coboundary, the constant terms of the two frame changes could be
normalized to one. The degree-one equality would read
\[
 a_1(s)=s^{-1}b_1(s^{-1}),
\]
which forces both sides to vanish, by their disjoint Laurent
exponents. At degree two the coboundary equality would require
\[
 s^{-1}\in k[s]+s^{-2}k[s^{-1}],
\]
which is impossible. This is the nonzero class of
\(H^1(\mathbb P_k^1,\mathcal O(-2))\).

Every open \(U\subseteq X\) containing \(Y\) has finite
complement: every projective curve in the projective plane meets
the ample line. A line bundle on \(U\) extends to \(X\), by
closing a Cartier divisor and using regularity of \(X\).
It is consequently \(\mathcal O_X(d)|_U\) for some integer
\(d\). If it algebraized \(M\), restriction to \(Y\)
would give \(d=0\), contradicting nontriviality of \(M\).
A coherent algebraization would also yield a line bundle after
shrinking around \(Y\): faithful flatness of local completion
and descent of finite locally free modules show that it has
rank one on an open neighborhood of \(Y\).

Assume now universal eventual generation for formal vector bundles.
Apply it to \(M\), and choose finitely many generating sections
after a twist. Finiteness follows from quasi-compactness of \(Y\)
and the formal Nakayama lemma. We obtain
\[
 \widehat{\mathcal O}_X(-n)^r\twoheadrightarrow M.
\]
Its kernel \(K\) is locally free, since this surjection locally
splits. Apply the same asserted property to \(K\). The result
is a finite presentation
\[
 \widehat{\mathcal O}_X(-m)^q\longrightarrow
 \widehat{\mathcal O}_X(-n)^r\longrightarrow M\longrightarrow0.
\]
For every integer \(d\), the natural map
\[
 H^0(X,\mathcal O_X(d))\longrightarrow
 H^0(\widehat X_Y,\widehat{\mathcal O}_X(d))
\]
is an isomorphism. Indeed the exact sequence
\[
 0\longrightarrow\mathcal O_X(d-j)\longrightarrow
 \mathcal O_X(d)\longrightarrow
 \mathcal O_{Y_{j-1}}(d)\longrightarrow0
\]
and \(H^1(\mathbb P_k^2,\mathcal O(a))=0\) for every
integer \(a\) identify the sections on \(Y_{j-1}\) with
\(H^0(X,\mathcal O_X(d))\) once \(j>d\).
Every entry of the presentation matrix therefore algebraizes.
The coherent cokernel of that algebraic matrix completes to
\(M\), because completion is exact on finite modules. This
contradicts the preceding paragraph.

The positive formal-generation criterion in SGA~2, XII.3.1--3.2,
requires its stated depth hypothesis on the reduction of the
coherent sheaf, not merely depth two of the ambient surface
\cite{C4SGA2Global}. The present reduction is a line bundle
on the one-dimensional \(Y\), and does not satisfy that
stronger hypothesis at its closed points.
\end{proof}
\space
\section{Discrete formal smoothness of power-series algebras}
\label{sec:power-series-smoothness}
\emph{Methods: ordinary differentials, finite-support derivations,
transcendence, coefficient-field adjustment and finite $p$-bases.}

Here formal smoothness always uses the discrete topology and arbitrary
square-zero test ideals. The differential module is the ordinary universal
module, without separated completion. Grothendieck's Montpellier
cote~22, scans~22--25, distinguishes the two characteristics and the
coefficient-map obstruction \citep{GrothCote22}. Hiroshi Tanimoto's
Theorem~3.2, pp.~170--171, classifies the same-coefficient-ring case
\citep{Tanimoto1984}. The relative theorem below is a deduction from that
theorem and Cohen's field criterion; its differential basis is
computed explicitly. The characteristic-zero proof detects a nonzero
ordinary differential divisible by every power of a parameter.

For a field of characteristic $p$, an absolute $p$-basis is a family
whose finite-support monomials with exponents less than $p$ form a
basis over the subfield of $p$th powers. A relative $p$-basis uses
$kK^p$ as its coefficient field. All variables below form a finite,
nonempty family.

\begin{theorem}[The characteristic-zero obstruction]
\label{theorem-characteristic-zero-power-series-obstruction}
Let $k\subset K$ be fields of characteristic zero, let $n\geq1$,
and put $A=K[[t_1,\ldots,t_n]]$. Then the ordinary $A$-module
$\Omega_{A/k}$ is not projective, and in particular is not free.
Consequently $A$ is not formally smooth over $k$ for the discrete
topology. No finiteness assumption on $\Omega_{K/k}$ is required.
\end{theorem}

\begin{theorem}[The relative form of Tanimoto's criterion]
\label{theorem-positive-characteristic-power-series-criterion}
Let $k\subset K$ be fields of characteristic $p>0$, let $n\geq1$,
and put $A=K[[t_1,\ldots,t_n]]$. Then
\[
 A\text{ is formally smooth over }k
 \quad\Longleftrightarrow\quad
 K/k\text{ is separable and }[K:K^p]<\infty.
\]
If these conditions hold, an absolute $p$-basis
$c_1,\ldots,c_r$ of $k$ extends to an absolute $p$-basis
$c_1,\ldots,c_r,b_1,\ldots,b_s$ of $K$, and
\[
 \Omega_{A/k}
   =\bigoplus_{j=1}^s A\,db_j\ \oplus\
       \bigoplus_{i=1}^n A\,dt_i.
\]
\end{theorem}

\subsection{Lifting and separated modules}

This section fixes the elementary consequences of formal smoothness
used in the obstructions. Formal smoothness implies projectivity of
$\Omega_{S/R}$ by the split-conormal criterion
\citep[Tag~031J]{Stacks}. The field-extension criterion in
Proposition~\ref{known-stacks-0321} is Cohen's theorem
\citep[$0_{\mathrm{IV}}$, 19.6.1, p.~100; necessity in 19.6.5.1, p.~103]{EGAIVone}; see also
\citet[Tags~0321--0322]{Stacks}. These are known results, used in
these exact forms.

\paragraph{Algebra retracts.}
If $T\xrightarrow{i}S\xrightarrow{r}T$ are $R$-algebra maps
with $ri=1_T$ and $S$ is formally smooth over $R$, then $T$ is
formally smooth over $R$.

\begin{proof}
Given a test map $h:T\to C/J$, compose it with $r$ and lift the
resulting map on $S$. Composing that lift with $i$ gives a lift of
$h$, because $ri=1_T$.
\end{proof}

\begin{lemma}[{Separation of projective modules}]
\label{c6ps:projective-separation}
Let $R$ be a ring and $t\in R$. If $\bigcap_{N\geq0}t^N R=0$,
then every projective $R$-module $P$ satisfies
$\bigcap_{N\geq0}t^N P=0$.

\end{lemma}

\begin{proof}
Choose a split injection $j:P\to R^{(J)}$ into a free module. If
$x\in t^N P$ for every $N$, each coordinate of $j(x)$ belongs to
$t^N R$ for every $N$, hence is zero. Thus $j(x)=0$, and injectivity
gives $x=0$. No finite-generation condition on $P$ is used.
\end{proof}
\subsection{Infinitely many coefficient differentials}

This section proves the archive's nonsplitting assertion and then the
stronger obstruction to projectivity, without treating one as a
formal consequence of the other.

\input{his/A22_DIFFERENTIAL_COORDINATES.tex}

\begin{proposition}[{Grothendieck's coefficient-map obstruction}]
\label{c6ps:coefficient-map}
Let $k\subset K$ be fields of any characteristic, let $n\geq1$,
and let $A=K[[t_1,\ldots,t_n]]$. The natural $A$-linear map
\[
 \phi:A\otimes_K\Omega_{K/k}\longrightarrow\Omega_{A/k}
\]
is injective. It has an $A$-linear left inverse if and only if
$\dim_K\Omega_{K/k}$ is finite.

\end{proposition}

\begin{proof}
Choose a $K$-basis $(\omega_j)_{j\in J}$ of $\Omega_{K/k}$, and
write $\delta_j:K\to K$ for the coordinate derivations. Each
$\delta_j$ extends coefficient by coefficient to a $k$-derivation
$\overline\delta_j:A\to A$ which kills all the variables. The
Leibniz rule holds because the coefficient of each monomial in a
product of power series is a finite sum. Applying these derivations
to $\phi$ gives the coordinate inclusion
$A^{(J)}\hookrightarrow A^J$. This proves injectivity. If the basis is finite, its coordinate
derivations assemble into an $A$-linear map
$\Omega_{A/k}\to A^{(J)}=A\otimes_K\Omega_{K/k}$ whose composite
with $\phi$ is the identity. This proves the finite-dimensional
positive assertion.

Now suppose the basis is infinite and a left inverse $\rho$ exists and set
$D=\rho\circ d:A\to A^{(J)}$. Its restriction to $K$ is the
universal coefficient derivation. Put $t=t_1$. The element $D(t)$
has finite support. Recursively choose $a_i\in K$ and distinct
$q_i\in J$ for $i\geq1$ such that $q_i$ is outside the supports
of $D(t),D(a_1),\ldots,D(a_{i-1})$ and
$\delta_{q_i}(a_i)\ne0$. Such choices are possible because the
vectors $da$, $a\in K$, span the infinite-dimensional space
$\Omega_{K/k}$.

Let $D_q$ be the $q$th coordinate of $D$ and put
$f=\sum_{i\geq1}a_it^i$. For a chosen $q_i$, one has
$D_{q_i}(t)=0$ and $D_{q_i}(a_l)=0$ for $l<i$.
Applying the finite product rule to
$f=\sum_{l<N}a_lt^l+t^Ng_N$ gives
\[
 D_{q_i}(f)\equiv\sum_{l=i}^{N-1}\delta_{q_i}(a_l)t^l
                      \pmod{t^N A}\qquad(N>i).
\]
Its coefficient at order $i$ is nonzero. Thus $D(f)$ has a nonzero
coordinate at every $q_i$, contradicting $D(f)\in A^{(J)}$.
This completes the finite-support argument sketched in
Grothendieck's scans~24--25.
\end{proof}

\begin{corollary}[An explicit relative lifting obstruction]
\label{c6ps:relative-lifting-obstruction}
Let \(k\subset K\) be fields with
\(\dim_K\Omega_{K/k}=\infty\), and let
\(A=K[[t_1,\ldots,t_n]]\), where \(n\geq1\).
There exists a square-zero extension of \(K\)-algebras
\(C\twoheadrightarrow A\) for which the identity of
\(A\) has a \(k\)-algebra lift but no \(K\)-algebra
lift. Thus formal smoothness over \(K\) relative to
\(k\), in this lifting sense, fails.
\end{corollary}
\begin{proof}
Use the already proved coefficient-map obstruction,
and put \(M=A\otimes_K\Omega_{K/k}\).
On the split square-zero ring \(C=A\ltimes M\),
whose multiplication is
\((a,m)(b,n)=(ab,an+bm)\), define the coefficient map
\[
 K\longrightarrow C,\qquad
 c\longmapsto(c,1\otimes dc).
\]
The Leibniz rule proves that this is a ring map, and
it restricts to the usual map on \(k\). Projection
\(C\to A\) is therefore a square-zero extension
of \(K\)-algebras. The map \(a\mapsto(a,0)\)
is a \(k\)-algebra lift of the identity.
Any \(K\)-algebra lift would be
\(a\mapsto(a,D(a))\), where \(D:A\to M\) is
a \(k\)-derivation restricting to
\(c\mapsto1\otimes dc\). Its universal
\(A\)-linear map \(\Omega_{A/k}\to M\) would
be a left inverse of
\(A\otimes_K\Omega_{K/k}\to\Omega_{A/k}\).
The coefficient-map obstruction excludes that left
inverse under the infinite-dimensional hypothesis.
\end{proof}

In the proof of Proposition~\ref{c6ps:coefficient-map}, the images under $D$
of the finite partial sums of $f$ are $t$-adically Cauchy, whereas each element
of the direct sum has finite support. Their limit
therefore lies in the completion and not in the original module.
This is the power-series instance of the noncompleteness mechanism
in \citet[Lemma~3.31]{DattaOlander2025}; it also explains the
direct-sum obstruction in Grothendieck's scan~25.

\begin{proposition}[{Nonprojectivity from coefficient differentials}]
\label{c6ps:infinite-coefficients}
Under the same hypotheses, if $\dim_K\Omega_{K/k}$ is infinite,
then $\Omega_{A/k}$ is not projective.

\end{proposition}

\begin{proof}
Suppose it is projective, and choose a split injection
$j:\Omega_{A/k}\to M=A^{(J)}$. Set
$\mathfrak m=(t_1,\ldots,t_n)$ and $t=t_1$.
The coefficient inclusion $K\to A$ and augmentation $A\to K$
show that
\[
 \Omega_{K/k}\longrightarrow\Omega_{A/k}\otimes_A K
\]
is split injective: the map back induced by augmentation sends
each $da$ to itself. The split injection $j$ stays injective after
tensoring with $K$. Consequently the images of $j(da)$ modulo
$\mathfrak mM$, for $a\in K$, span an infinite-dimensional
subspace of $M/\mathfrak mM$.

For $q\in J$, let $D_q:A\to A$ be the $q$th coordinate of
$j\circ d$. Recursively choose $a_i\in K$ and distinct $q_i\in J$
outside the supports of $j(dt),j(da_1),\ldots,j(da_{i-1})$, with
$D_{q_i}(a_i)\notin\mathfrak m$. The infinite-dimensional subspace
just identified cannot be contained in any finite set of
coordinates, so each step is possible.

Each $D_{q_i}$ kills $t$. For $f=\sum_{i\geq1}a_it^i$, the finite
product rule applied to its truncation through order $i$ gives
\[
 D_{q_i}(f)\equiv t^iD_{q_i}(a_i)\pmod{t^{i+1}A}.
\]
The factor $D_{q_i}(a_i)$ is a unit in $A$, so this coordinate is
nonzero. There are infinitely many such coordinates, contradicting
$j(df)\in A^{(J)}$.
Only derivations with target $A$ were used in the truncation argument;
no continuity of derivations into arbitrary modules was assumed.
\end{proof}

\subsection{Characteristic zero}

This section constructs the nonzero infinitely divisible differential
which proves Theorem~\ref{theorem-characteristic-zero-power-series-obstruction}, even when the coefficient differential space
is finite-dimensional.

\begin{lemma}[{The formal exponential}]
\label{c6ps:formal-exponential}
For a characteristic-zero field $K$, the series
$f=\sum_{m\geq0}t^m/m!$ is transcendental over $K(t)$.

\end{lemma}

\begin{proof}
Suppose $f$ is algebraic, and let
\[
 P(Y)=Y^d+\sum_{j=0}^{d-1}a_j(t)Y^j\in K(t)[Y]
\]
be its monic minimal polynomial. Then $d>0$ and $a_0\ne0$.
The coefficientwise derivation on $K((t))$ gives $f'=f$.
Differentiating $P(f)=0$ gives $Q(f)=0$, where
\[
 Q(Y)=dY^d+\sum_{j=0}^{d-1}\bigl(a'_j+j a_j\bigr)Y^j.
\]
The polynomial $Q-dP$ has degree less than $d$ and vanishes at $f$,
so it is zero. Its constant coefficient says $a_0'=d a_0$.
Writing $a_0=u/v$ with nonzero $u,v\in K[t]$ gives
$u'v-uv'=d uv$. The left side has degree at most
$\deg u+\deg v-1$, while the right side has degree
$\deg u+\deg v$, since $d\ne0$ in $K$. This is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-characteristic-zero-power-series-obstruction}]
\label{theorem-characteristic-zero-power-series-obstruction:proof}
Put $t=t_1$, $f=\exp(t)$, and
$\eta=df-f\,dt\in\Omega_{A/k}$. For $N\geq1$, write
\[
 f=P_N+t^N g_N,\qquad
 P_N=\sum_{m=0}^{N-1}\frac{t^m}{m!},\qquad g_N\in K[[t]].
\]
The coefficients of $P_N$ belong to $\mathbf{Q}\subset k$.
Coefficientwise differentiation, which is a specific derivation of
power series, gives
$f=P_N'+Nt^{N-1}g_N+t^N g_N'$.
The finite product rule for the universal derivation therefore gives
\[
 \eta=t^N\bigl(dg_N-g_N'\,dt\bigr).
\]
Thus $\eta\in\bigcap_N t^N\Omega_{A/k}$.

It remains to show that $\eta\ne0$. The variables $t_2,\ldots,t_n$
are algebraically independent over $K((t_1))$: expand a polynomial
relation as a series in those variables and compare coefficients.
Together with Lemma~\ref{c6ps:formal-exponential},
this shows that $t_1,\ldots,t_n,f$ are algebraically independent
over $K$ in $F=\Frac(A)$. Extend this family to a transcendence
basis $\mathcal T$ of $F/K$. There is a $K$-derivation on
$K(\mathcal T)$ taking $f$ to $1$ and every other basis element
to $0$. It extends to $F$, since $F/K(\mathcal T)$ is separable
algebraic; this is the usual extension of derivations supplied by
the split differential sequence and formal smoothness of separable
fields \citep[Tags~031K, 0321]{Stacks}.

Restrict this derivation to $A$. The induced $A$-linear map
$\Omega_{A/k}\to F$ sends $\eta$ to $1$, proving nonvanishing.
The ring $A$ is $t_1$-adically separated, so
Lemma~\ref{c6ps:projective-separation}
rules out projectivity. The known projectivity consequence of
formal smoothness then rules out discrete formal smoothness.
\end{proof}
\subsection{The exact positive-characteristic criterion}

This section deduces the relative classification from Tanimoto's
published theorem and computes its differential basis using EGA's
established $p$-basis criterion.
For a reduced $k$-algebra $B$ of characteristic $p$, that theorem
says: if the multiplication map
\[
 k\otimes_{k^p}B^p\longrightarrow B
\]
is injective and $B$ has a $p$-basis relative to $k$, then $B/k$ is
formally smooth \citep[$0_{\mathrm{IV}}$, 21.2.7, pp.~159--160]{EGAIVone}.
Here a relative $p$-basis means that its monomials form a basis over
$kB^p$. The displayed map is the relative Frobenius map after the
Frobenius identification of the reduced algebra with its image.
Its differential consequence is EGA 21.2.5: the differentials of
that $p$-basis freely generate $\Omega_{B/k}$.

\begin{lemma}[{Adjusting the coefficient field of a lift}]
\label{c6ps:coefficient-adjustment}
Let $k\subset K$ be fields and $A$ a $K$-algebra. Suppose that
$A/k$ is formally smooth and that
$A\otimes_K\Omega_{K/k}\to\Omega_{A/k}$ has an $A$-linear left
inverse. Then $A/K$ is formally smooth.

\end{lemma}

\begin{proof}
Let $C$ be a $K$-algebra, $J^2=0$, and $h:A\to C/J$ a
$K$-algebra map. A $k$-algebra lift $\widetilde h:A\to C$ exists.
Write $\sigma:K\to C$ for the given coefficient map.
The difference $\delta=\sigma-\widetilde h|_K:K\to J$ is a
$k$-derivation: the product of any two differences belongs to
$J^2=0$. Here $J$ has its $A$-module structure through $h$.
The left inverse extends the corresponding map
$A\otimes_K\Omega_{K/k}\to J$ to an $A$-linear map
$\Omega_{A/k}\to J$, hence extends $\delta$ to a derivation
$D:A\to J$. The map $\widetilde h+D$ is a ring homomorphism,
because $J^2=0$, agrees with $\sigma$ on $K$, and reduces to $h$.
It is the required $K$-algebra lift.
\end{proof}

This is the coefficient-field form of the standard derivation
adjustment in the relative lifting criterion. It permits an explicit
comparison with the published same-ring theorem.

\begin{proof}[Proof of Theorem~\ref{theorem-positive-characteristic-power-series-criterion}]
\label{theorem-positive-characteristic-power-series-criterion:proof}
Suppose first that $A/k$ is formally smooth. Its coefficient field
$K$ is a $k$-algebra retract, so
the retract observation at the start of this section and Cohen's field theorem
imply that $K/k$ is separable.
Projectivity of $\Omega_{A/k}$ and
Proposition~\ref{c6ps:infinite-coefficients}
force $\dim_K\Omega_{K/k}<\infty$.
Proposition~\ref{c6ps:coefficient-map} supplies
a left inverse for the coefficient map. By
Lemma~\ref{c6ps:coefficient-adjustment}, $A/K$ is
formally smooth. Tanimoto's Theorem~3.2, applied to the coefficient
field $K$, therefore gives $[K:K^p]<\infty$.

Conversely, if $K/k$ is separable and $[K:K^p]<\infty$, Cohen's
theorem makes $K/k$ formally smooth and Tanimoto's Theorem~3.2
makes $A/K$ formally smooth. Their composition is formally smooth
by EGA 19.3.5(ii). This proves the relative classification as a
deduction from the published same-ring theorem.

For the asserted basis, we check explicitly the coefficient assembly
which also verifies the hypotheses of EGA's $p$-basis criterion.
Separability gives an injection
\[
 K\otimes_k\Omega_{k/\mathbf{F}_p}\longrightarrow\Omega_{K/\mathbf{F}_p}
 \quad\text{\citep[Tag~0322]{Stacks}}.
\]
By Tag~07P2, a $p$-basis of $k$ remains $p$-independent in $K$.
It is finite, since $K$ has finite absolute $p$-degree, and extends
to a finite absolute $p$-basis
$c_1,\ldots,c_r,b_1,\ldots,b_s$ of $K$.

Every $f\in A$ has a unique expression
\begin{equation}
\label{equation-finite-frobenius-expansion}
 f=\sum_{\substack{0\leq\alpha_j,\beta_l,\gamma_i<p}}
        c^\alpha b^\beta t^\gamma
        g_{\alpha\beta\gamma}(t)^p,
 \qquad g_{\alpha\beta\gamma}\in A.
\end{equation}
To construct it, write the coefficient of each monomial of $f$ in
the $K^p$-basis $c^\alpha b^\beta$ and separate the variable
exponents modulo $p$. The remaining coefficient has a unique
$p$th root in $K$. Assemble those roots into
$g_{\alpha\beta\gamma}$. There are only finitely many triples
$(\alpha,\beta,\gamma)$, which is why the assembly gives a finite
sum of power series. Independence follows by reversing the
coefficient comparison. Thus $c,b,t$ is an absolute $p$-basis of $A$.

The $c$-monomials form a $k^p$-basis of $k$ and are independent over
$A^p$ by this same expansion. Therefore
$k\otimes_{k^p}A^p\to A$ is injective. Its image is $R=kA^p$,
and the $b,t$-monomials form an $R$-basis of $A$.
EGA 21.2.7 now gives formal smoothness of $A/k$.
EGA 21.2.5 gives the asserted free basis of $\Omega_{A/k}$.
This applies the known lifting theorem; no additional hypothesis
on the test algebra or its square-zero ideal has been introduced.
\end{proof}

\begin{lemma}[The coefficient-compositum differential]
\label{c6ps:coefficient-compositum}
Let \(k\subset K\) be fields of characteristic \(p>0\).
If \([kK^p:K^p]\) is infinite, then
\(\Omega_{K[[t]]/k}\) has a nonzero element in
\(\bigcap_{N\geq0}t^N\Omega_{K[[t]]/k}\).
\end{lemma}
\begin{proof}
Choose a countable family \(a_i\in k\) that is
\(p\)-independent over \(K^p\), and put
\[
 f=\sum_{i\geq1}a_i t^{pi},\qquad \eta=df.
\]
Every finite initial sum has zero differential over
\(k\). Its tail is \(t^{pN}\) times a power series,
so the Leibniz rule gives
\(\eta\in t^{pN}\Omega_{K[[t]]/k}\) for every \(N\).

Let \(F=K((t))\). Then \(F^p=K^p((t^p))\), and
\[
 kF^p=\bigcup_{S\subset k\text{ finite}}K^p(S)((t^p)).
\]
Indeed \(K^p(S)/K^p\) is finite, since every generator
has its \(p\)-th power in \(K^p\). Expanding the
coefficients of a Laurent series in a finite basis
proves that the compositum with \(F^p\) is exactly
the corresponding series field. Each element of
\(kF^p\) uses only finitely many constants, proving
the union assertion. No finite-dimensional extension
\(K^p(S)\) contains all the \(a_i\), so \(f\notin kF^p\).
Extend \(f\) to a \(p\)-basis of \(F/kF^p\).
The derivation taking \(f\) to one and the other
basis elements to zero exists by the \(p\)-basis
derivation criterion, EGA \(0_{\mathrm{IV}}\),
(21.4.2) and (21.2.3) \citep{EGAIVone}.
Thus \(df\ne0\) in \(\Omega_{F/k}\), and it was
already nonzero in \(\Omega_{K[[t]]/k}\).
\end{proof}

The underlying finite-coefficient obstruction also occurs
in EGA \(0_{\mathrm{IV}}\), Remark (21.9.7), through
the series with infinitely many independent coefficient
variables \citep{EGAIVone}.

\begin{corollary}[The finite-relative-basis boundary]
\label{c6ps:relative-basis-boundary}
For \(k=K=\mathbb F_p(s_1,s_2,\ldots)\), with the
\(s_i\) algebraically independent, the relative
\(p\)-basis of \(K/k\) is empty. Nevertheless
\(K[[t_1,\ldots,t_n]]\) is not formally smooth
over \(k\) for any \(n\geq1\), and the variables
do not form a relative \(p\)-basis of that algebra.
If \(k\) is perfect, the same power-series algebra
is formally smooth over \(k\) exactly when \(K/k\)
has a finite relative \(p\)-basis.
\end{corollary}
\begin{proof}
In the displayed rational function field the finite
\(p\)-monomials in the \(s_i\) are independent
over \(K^p\). Thus \([K:K^p]\) is infinite, and
Theorem~\ref{theorem-positive-characteristic-power-series-criterion}
rules out formal smoothness.
To check the basis assertion directly, put
\(A=K[[t_1,\ldots,t_n]]\) and
\(f=\sum_{i\geq1}s_i t_1^{pi}\).
Every element of \(KA^p\) is a finite sum of
constants times \(p\)-th powers, so all of its
coefficients lie in the \(K^p\)-span of finitely
many constants. The coefficients \(s_i\) do not,
and therefore \(f\notin KA^p\). If the variables
formed a relative \(p\)-basis, their monomial
expansion over \(KA^p\), separated by exponent
residues modulo \(p\), would force this series
into its zero-residue summand \(KA^p\). This is
the required contradiction.

If \(k\) is perfect, every extension \(K/k\)
is separable and \(k\subseteq K^p\). Hence
finite relative \(p\)-basis is equivalent to
finite \([K:K^p]\). Apply the same theorem.
\end{proof}

\begin{proposition}[{The zero-variable boundary}]
\label{c6ps:zero-variable}
With no variables the algebra is the field \(K\).
Proposition~\ref{known-stacks-0321} says that it is
formally smooth over \(k\) exactly when \(K/k\)
is separable; in particular this always holds in
characteristic zero. Its differential module is a
\(K\)-vector space and is therefore free. The
positive-dimensional hypotheses in the power-series
obstructions are thus essential.
\end{proposition}

\space
\setcounter{chapter}{7}
\chapter{Derived and divided-power constructions}\label{ch:derived-divided-powers}
\section{Derived inverse limits and scalar adjunction}
\label{sec:known-derived-limits}
\emph{Methods: the two-term product complex, acyclic resolutions and
derived extension--restriction adjunction.}

The product-complex and acyclic-resolution constructions are those of
the Stacks Project, Lemmas~15.89.1 and~15.88.1.
\cite[Tags 091D and 07KW, including their proofs]{Stacks}
The extension--restriction argument is the proof of Lemma~15.61.3,
which invokes the derived-adjunction construction of Lemma~13.30.1.
\cite[Tags 0GMT and 0FND]{Stacks}

\begin{lemma}[Derived limits of modules over a tower of rings]
\label{known-derived-limit-module-tower}
Let $(A_n)_{n\ge1}$ be an inverse system of rings and put $A=\varprojlim_n A_n$.
Write $\mathcal M=\operatorname{Mod}(\mathbf N,(A_n))$ for the abelian category
of systems $(M_n,u_{n+1})$, where $M_n$ is an $A_n$-module and
$u_{n+1}:M_{n+1}\to M_n$ is linear with respect to $A_{n+1}\to A_n$.
The functor $\varprojlim:\mathcal M\to\operatorname{Mod}_A$ has an unbounded
right derived functor
\[
 R\varprojlim:D(\mathcal M)\longrightarrow D(A).
\]
For a system placed in degree zero, $R^p\varprojlim M_n=0$ for $p>1$, and
$R\varprojlim M_n$ is represented in degrees zero and one by
\[
 \prod_{n\ge1} M_n\xrightarrow{\delta}\prod_{n\ge1}M_n,
 \qquad \delta((x_n))=(x_n-u_{n+1}(x_{n+1}))_n.
\]
If the system is Mittag--Leffler, meaning that for every fixed $n$ the images
of $M_m\to M_n$ stabilize for sufficiently large $m$, then
$R^1\varprojlim M_n=0$. Every object of $D(\mathcal M)$ is quasi-isomorphic
to a complex with terms acyclic for $\varprojlim$. If each system
$K^p=(K_n^p)$ in a complex is acyclic for $\varprojlim$, equivalently
$R^1\varprojlim_n K_n^p=0$, then $R\varprojlim K$ is represented by the
complex with degree-$p$ term $\varprojlim_n K_n^p$ and its induced differential.
\end{lemma}
See \cite[Lemma 15.89.1, Tag 091D]{Stacks}, with the category and ring
conventions of \cite[Section 15.89, Tag 0CQC]{Stacks}.

\begin{lemma}[Derived extension and restriction of scalars]
\label{known-derived-extension-restriction-adjunction}
For an arbitrary ring map $R\to A$, derived extension of scalars
$E\mapsto E\otimes_R^{\mathbf L}A$ from $D(R)$ to $D(A)$ is left adjoint
to restriction of scalars. Thus for $E\in D(R)$ and $F\in D(A)$,
\[
 \operatorname{Hom}_{D(A)}(E\otimes_R^{\mathbf L}A,F)
 \simeq \operatorname{Hom}_{D(R)}(E,\operatorname{Res}_{A/R}F)
\]
functorially. The derived categories here are unbounded; no flatness or
finiteness assumption on the ring map is needed.
\end{lemma}
See \cite[Lemma 15.61.3, Tag 0GMT]{Stacks}.

\space
\section{Cotangent complexes and Quillen homology}
\label{sec:known-cotangent-complexes}
\emph{Methods: polynomial resolutions, derived base change, transitivity,
localization, the augmentation-ideal filtration, Deligne's local filtering
and sheafification, and Illusie's finite-limit and countable-colimit
construction of homotopy sheaves.}

\subsection{Functorial operations on the cotangent complex}
\label{c2knowngeom:cotangent-operations}

We use cohomological grading for \(L_{B/A}\) and write
\(D(B)\) for the derived category of \(B\)-modules.
All rings in the following statements are arbitrary
commutative rings.

\begin{lemma}[Derived base change]
\label{c2knowngeom:cotangent-base-change}
Consider a commutative square of ring maps
\[
\begin{array}{ccc}
A&\longrightarrow&B\\
\downarrow&&\downarrow\\
A'&\longrightarrow&B'.
\end{array}
\]
Suppose that its canonical map
\[
B\otimes_A^{\mathbf L}A'\longrightarrow B'
\]
is a quasi-isomorphism, where \(B'\) is placed in degree
zero.  Then functoriality induces an isomorphism
\[
L_{B/A}\otimes_B^{\mathbf L}B'
\ \xrightarrow{\ \sim\ }\ L_{B'/A'}
\qquad\text{in }D(B').
\]
\end{lemma}

\sourcecredit{This is \citep[Lemma~92.6.2, Tag~08QQ]{Stacks}.
Under the stated derived hypothesis, scalar extension of
a polynomial resolution remains a resolution, and the
differential modules base change accordingly.
Equivalently, the hypothesis says that
\(B\otimes_A A'\to B'\) is an isomorphism and
\(\operatorname{Tor}_i^A(B,A')=0\) for every \(i>0\).}

\begin{proposition}[The transitivity triangle]
\label{c2knowngeom:cotangent-transitivity}
For any composable ring maps \(A\to B\to C\), there is a
canonical distinguished triangle in \(D(C)\):
\[
L_{B/A}\otimes_B^{\mathbf L}C
\longrightarrow L_{C/A}
\longrightarrow L_{C/B}
\longrightarrow
\bigl(L_{B/A}\otimes_B^{\mathbf L}C\bigr)[1].
\]
\end{proposition}

\sourcecredit{See \citep[Proposition~92.7.4, Tag~08QX]{Stacks}.
The short exact differential sequence on compatible
polynomial presentations gives this triangle after
applying the derived colimit construction.}

\begin{lemma}[Localization in source and target]
\label{c2knowngeom:cotangent-localization}
Let \(A\to B\) be a ring map.  Let \(S\subset A\) and
\(T\subset B\) be multiplicative subsets, with the image
of \(S\) contained in \(T\).  Then the natural identification
in \(D(T^{-1}B)\) is
\[
L_{T^{-1}B/S^{-1}A}
\ \cong\ L_{B/A}\otimes_B T^{-1}B.
\]
\end{lemma}

\sourcecredit{This is \citep[Lemma~92.8.6, Tag~08SF]{Stacks}.
One first localizes the target, then the source.
The displayed tensor product is ordinary because
\(B\to T^{-1}B\) is flat.}

\subsection{Low-degree terms of Quillen's spectral sequence}
\label{c2knowngeom:quillen-low-degree}

For the following statement, take the standard simplicial
polynomial \(A\)-algebra resolution \(P_\bullet\to B\), and set
\[
M_\bullet=\Omega_{P_\bullet/A}\otimes_{P_\bullet}B,\qquad
D_i^{(p)}=H_i\bigl(\operatorname{Sym}_B^p(M_\bullet)\bigr)
\quad(p\geq0).
\]
Symmetric powers here are taken degree by degree on the
simplicial module, and \(H_i\) is the homology of its
normalized complex.  These groups are also the groups
\(H_i(\mathcal C_{B/A},\operatorname{Sym}^p(\Omega))\)
of the polynomial-presentation site:
\citep[Section~92.4, especially Lemma~92.4.2]{Stacks}.

\begin{proposition}[Exterior powers, cotangent homology, and Tor]
\label{c2knowngeom:quillen-edge-computation}
Let \(A\to B=A/I\) be a surjective ring map.
Quillen's spectral sequence has the form
\[
E_1^{p,q}=D_{-p-q}^{(p)}
\ \Longrightarrow\ \operatorname{Tor}_{-p-q}^A(B,B),
\qquad
d_r:E_r^{p,q}\longrightarrow E_r^{p+r,q-r+1}.
\]
Its relevant entries are determined by
\[
\begin{aligned}
D_0^{(0)}&=B,&D_i^{(0)}&=0\quad(i>0),\\
D_i^{(1)}&=H^{-i}(L_{B/A}),&
H^{-1}(L_{B/A})&=I/I^2,\\
D_i^{(p)}&=0\quad(i<p),&
D_p^{(p)}&=\bigwedge_B^p(I/I^2).
\end{aligned}
\]
In particular, for every \(i>0\) it supplies edge maps
\[
\operatorname{Tor}_i^A(B,B)\longrightarrow H^{-i}(L_{B/A}),
\qquad
\bigwedge_B^i(I/I^2)\longrightarrow
\operatorname{Tor}_i^A(B,B).
\]
One has \(\operatorname{Tor}_1^A(B,B)\cong I/I^2\),
and the low-degree terms give an exact sequence
\[
\begin{aligned}
\operatorname{Tor}_3^A(B,B)&\longrightarrow H^{-3}(L_{B/A})
\longrightarrow\bigwedge_B^2(I/I^2)\\
&\longrightarrow\operatorname{Tor}_2^A(B,B)
\longrightarrow H^{-2}(L_{B/A})\longrightarrow0.
\end{aligned}
\]
\end{proposition}

\sourcecredit{See \citep[Remark~92.12.5, Tag~08RG;
Theorem~92.12.4]{Stacks}.
The augmentation-ideal filtration of a polynomial resolution
gives the spectral sequence.  The vanishing region and the
lowest symmetric-power homology identify its edge maps and
the displayed exact sequence.  No regularity or finite
generation hypothesis is imposed on \(I\).}

\subsection{Square-zero extension problems}

\begin{lemma}[Obstruction to lifting a square-zero extension]
\label{known-cotangent-square-zero-obstruction}
Let $A'\twoheadrightarrow A$ have square-zero kernel $I$, let $A\to B$ be
a ring map, let $N$ be a $B$-module, and fix an $A$-linear map $c:I\to N$.
A solution consists of an $A'$-algebra $B'$ and an exact sequence
\[
 0\longrightarrow N\longrightarrow B'\longrightarrow B\longrightarrow0
\]
whose kernel is a square-zero ideal with the given $B$-module structure,
such that $A'\to B'\to B$ is the given composite through $A$ and the
induced map $I\to N$ is $c$. Isomorphisms of solutions are $A'$-algebra
isomorphisms inducing the identity on $N$ and $B$.
There is a canonical obstruction
\[
 \xi\in\operatorname{Ext}^2_B(L_{B/A},N)
\]
whose vanishing is necessary and sufficient for a solution to exist. If
solutions exist, their isomorphism classes form a principal homogeneous
space under $\operatorname{Ext}^1_B(L_{B/A},N)$. The automorphism group of
each solution is canonically $\operatorname{Ext}^0_B(L_{B/A},N)$.
\end{lemma}
See \cite[Lemma 92.16.1, Tag 08SP; Section 92.16, Tag 08SM]{Stacks}.

\subsection{Local filtered colimits and homotopy sheaves}

The method is Deligne's local filtering and sheafification, together with
Illusie's finite-limit and countable-colimit construction of homotopy
sheaves.

Fix a Grothendieck universe \(\mathbb U\) containing \(\mathbf N\).
Sets and small colimits are relative to \(\mathbb U\), and topoi are
Grothendieck topoi of \(\mathbb U\)-sets. We use local indexing categories
with a small presentation: on a \(\mathbb U\)-small site of definition
\(\mathcal C\), the total indexing category is \(\mathbb U\)-small, or admits
a locally cofinal full cofibered subcategory with this property.
An index written over the whole topos is understood through such a
presentation. This makes explicit the convention on index sets in
\cite[Expos\'e~I, \S\S~1.0, 1.3.3 and the opening of \S~2]{c2finite:SGA4}
and the fixed-universe convention in \cite[p.~XV]{c3as001j-illusie1}.
Enlarging the universe of an index also requires checking the universe
of its values and of the target topos.

\begin{proposition}[Deligne's local filtered colimit]
\label{c3as001j:local-filtered-colimit}
Let \(\mathcal T\) be a topos and let
\(L\to\mathcal T^{\mathrm{op}}\) be a cofibered local index with a small
presentation as above. Assume that locally there is an object of \(L\),
that any two objects over the same base have a common successor after
a covering, and that any two parallel arrows become equal after a
covering and a further successor.

Let \(\operatorname{LSys}(L)\) be the category of all functors
\(L\to\operatorname{Sets}_{\mathbb U}\), with their transition maps along
arrows and base restriction. The trivial-system functor
\[
 \Delta_L:\mathcal T\longrightarrow\operatorname{LSys}(L),
 \qquad
 (\Delta_L E)_i=E(U)\quad\text{for }i\in L(U),
\]
has a left adjoint
\[
 c_L:\operatorname{LSys}(L)\longrightarrow\mathcal T.
\]
The functor \(c_L\) preserves all \(\mathbb U\)-small colimits and finite
limits. If \(L'\subset L\) is a full cofibered subcategory which is locally
cofinal, then
\[
 c_{L'}(F|_{L'})\xrightarrow{\ \sim\ }c_L(F).
\]
Here local cofinality means that each \(i\in L(U)\) admits, after a covering
\(U_\alpha\to U\), a map \(i|_{U_\alpha}\to j_\alpha\) with
\(j_\alpha\in L'(U_\alpha)\).

The induced functor on abelian group objects satisfies
\[
 c_L\bigl(\mathbf Z[F]\bigr)\xrightarrow{\ \sim\ }
       \mathbf Z[c_L(F)].
\]
For a pointed simplicial system \((K,k)\) and every \(n\geq0\), there is also
a canonical isomorphism
\[
 c_L\bigl(i\longmapsto\pi_n(K_i,k_i)\bigr)
       \xrightarrow{\ \sim\ }
 \pi_n\bigl(c_L(K),c_L(k)\bigr),
\]
where \(c_L(K)\) is formed degree by degree and the right side is a
homotopy sheaf. For \(n\geq1\) this respects group structures, and for
\(n\geq2\) abelian group structures.
\end{proposition}

\paragraph{Proof outline.}
We construct the left adjoint by sheafifying fiberwise colimits.
Local filtering moves finite representatives and equality witnesses to
one local index. The free abelian and homotopy comparisons then follow
from the finite limits and small colimits used in their constructions.

\begin{proof}
The local-colimit theorem and its cofinality statement are Deligne's:
\cite[Expos\'e~V, \S~8.1.4, Proposition~8.1.5,
Theorem~8.2.2 and Lemma~8.2.3]{c3as001j-deligne}.
Illusie states the set-valued-system formulation used here in
\cite[I, \S~2.2.5, pp.~26--28]{c3as001j-illusie1}.
We give the construction and the deductions needed for the combined
statement.

On a small site \(\mathcal C\) and a small cofibered presentation of the
index, put
\[
 QF(U)=\mathop{\operatorname{colim}}_{i\in L(U)}F_i,
 \qquad c_L(F)=a_{\mathcal C}QF,
\]
where \(a_{\mathcal C}\) is associated sheaf. The restriction maps of the
system induce those of \(QF\); a choice of cofibered lifts gives the same
maps on colimits independently of its coherent isomorphisms.
The universal properties of the fiberwise colimit and associated
sheaf give
\[
 \operatorname{Hom}_{\mathcal T}(c_L(F),E)
   =\operatorname{Hom}_{\operatorname{LSys}(L)}(F,\Delta_L E).
\]
For an index over the whole topos, restriction to a site of definition
has the same adjunction: a transformation to \(\Delta_L E\) extends
uniquely from a covering by site objects, since \(E\) is a sheaf.
Passing to a locally cofinal small presentation has the same effect
by the local cofinality argument below.
In particular, no sheaf or cartesian condition is imposed on the input
functor \(F\).

Deligne's finite-representative argument proves left exactness.
After a covering, finitely many representatives can be moved to one
index; a finite list of equalities is then witnessed at a further
common successor after another covering. This proves both
surjectivity and injectivity of the finite-product and equalizer
comparison maps after sheafification. Local nonemptiness deals with
the terminal object. The adjunction supplies preservation of all
small colimits.

For local cofinality, move a representative, or the common successor
witnessing equality of two representatives, locally to \(L'\).
Fullness makes the resulting arrows arrows of \(L'\). Thus the
comparison is locally surjective and locally injective, hence an
isomorphism of sheaves. This also explains why the assertion is local
and does not require the fibers of \(L'\) to be filtered before a
covering.

For a small presentation, the source category is the presheaf topos
\(\operatorname{Fun}(L,\operatorname{Sets}_{\mathbb U})\).
Thus \(c_L\), being a left exact left adjoint, is an inverse-image
functor. The free-module compatibility is
\cite[I, Lemma~2.2.10, pp.~37--38]{c3as001j-illusie1}, applied to the
constant ring \(\mathbf Z\); it also follows by presenting a free abelian
group by finite words and their relations. Finite words use finite
products, and their presentation uses small colimits.

Finally apply Illusie's inverse-image compatibility for homotopy
sheaves, \cite[I, Proposition~2.1.2.1(ii), pp.~23--24]{c3as001j-illusie1}.
Concretely, his construction first forms \(\operatorname{Ex}^r\) using
finite limits in each degree, then
\(\operatorname{Ex}^{\infty}=\operatorname{colim}_{r\geq0}
\operatorname{Ex}^r\), and finally forms the finite-limit and quotient
description of homotopy; see \cite[I, \S~2.1.1,
especially (2.1.1.4)--(2.1.1.5), pp.~20--22]{c3as001j-illusie1}.
The countable colimit is part of the argument. All these operations
commute with \(c_L\), and the pointed structure is preserved because
\(c_L\) preserves the terminal object. Restriction to a small
presentation commutes with the same objectwise constructions, so the
comparison holds for the stated local indices as well.
\end{proof}

The index category need not be a stack, and a local system here is an
arbitrary functor to sets. Sheafification belongs to the construction
of its value in \(\mathcal T\). In Deligne's slice-sheaf formulation,
the stack in \cite[Expos\'e~V, \S\S~8.1.2 and~8.2.0]{c3as001j-deligne}
is the target category of sheaves.
\space
\section{Derived lower shriek on second total categories}
\label{sec:c2q27}
This section proves the full derived-adjoint theorem for the second total
module convention. Rings may be noncommutative. The computing class is
adapted by expanding all transition composites before using flat exactness.
The primary homological inputs are the individual Stacks Project results
cited below; see also \citep[Tags~05T7, 06XN, 070I, 070J, 08N8]{Stacks}.

\subsection{Conventions and the complete assertion}\label{subsec:c2q27:1}

All index categories are small in a fixed universe, and all topoi are
Grothendieck topoi. Rings are unital and may be noncommutative. Modules
are left modules, and flatness is tested against right modules.
A punctual topos is a topos equivalent to $\mathbf{Set}$.
For a ring $A$ in a topos and an object $S$ of that topos, $A[S]$
denotes the free sheaf of modules on $S$.

A fibered topos $X$ over $I$ has a geometric transition
$g:X_i\to X_{i'}$ for each $g:i\to i'$. It is \emph{good} when
every set inverse image $g^{-1}$ has a left adjoint; a geometric
morphism with this property is called \emph{essential}. For the
\emph{second total category}, the rings have maps
$A_i\to g^{-1}A_{i'}$. Write $g^*$ for inverse image followed by
restriction of scalars. This functor is exact. A second-total module
has maps $E_i\to g^*E_{i'}$, or their adjoints
$g_!E_i\to E_{i'}$. Exactness is tested at every level.

Let $X/I$ and $Y/J$ be good fibered topoi. A morphism
$u=(u,v)$ consists of $v:I\to J$, coherent geometric morphisms
$u_i:X_i\to Y_{v(i)}$, and compatible ring maps
$A_i\to u_i^{-1}B_{v(i)}$. Thus $u^*$ is exact scalar-restriction
inverse image on the total module categories, denoted $\mathcal{A}$ and $\mathcal{B}$.
We use the following two hypotheses:
\begin{enumerate}
\item[(L)] Each set inverse image $u_i^{-1}$ has a left adjoint.
\item[(H)] For every $f:v(i)\to j$, including identities, the module functor $f_!u_{i!}$
preserves every short exact sequence whose three terms are flat.
\end{enumerate}
The existence of the module left adjoints is proved below.
The total module categories are assumed to be module categories of the
second total Grothendieck topoi; in particular they are Grothendieck
abelian categories and their coproducts are levelwise.
The often useful transition hypothesis
\[
 g_!\text{ preserves flat objects and short exact sequences of flat objects}
 \qquad\text{(F)}
\]
is not part of these assumptions.

Complexes are cohomological. A module $V[r]$ is in degree $-r$,
and $d_{K[r]}=(-1)^r d_K$. For $f:P\to Q$ we use
\begin{equation}\label{c2q27full:eq-cone}
 \operatorname{Cone}(f)^m=Q^m\oplus P^{m+1},\qquad
 d(y,x)=(d_Qy+f x,-d_Px).
\end{equation}
The Hom differential is
$d(h)=d_{\rm target}h-(-1)^{\deg h}h d_{\rm source}$.
A bar chain degree $r$ and internal cochain degree $m$ have total
degree $m-r$, with differential $\partial+(-1)^r d_{\rm internal}$.

Let $R:\mathcal{A}\to\prod_i\operatorname{Mod}(A_i)$ be evaluation and let $F$ be its
left adjoint. Thus
\begin{equation}\label{c2q27full:eq-second-induction}
 (FP)_j=\bigoplus_{g:i\to j}g_!P_i.
\end{equation}
Put $T=FR$, with counit $\epsilon:T\to\operatorname{id}$.
The standard bar has term $T^{r+1}E$ in degree $r$ and faces
$d_a=T^a\epsilon T^{r-a}$, $0\leq a\leq r$.
The comma category $I/j$ has objects $(i,f:v(i)\to j)$ and arrows
$g:(i,f)\to(i',f')$ satisfying $f'v(g)=f$.

\begin{theorem}[Derived adjoints on the second total topos]
\label{thm:c2q27:derived-lower-shriek}
Under \textup{(L)} and \textup{(H)}, the exact functor $u^*$ has
a left adjoint $u_!$, and there is an everywhere-defined functor
\[
 Lu_!:D^-(\mathcal{A})\longrightarrow D^-(\mathcal{B}).
\]
It is computed by every bounded-above complex whose terms have the
form $F(P)$ with each $P_i$ a sum of modules $A_i[S]$; its
differentials may be arbitrary. Every bounded-above complex admits
a quasi-isomorphism from such a complex.

For $E\in D^-(\mathcal{A})$ and $K\in D^+(\mathcal{B})$ there is a natural
isomorphism in $D(\mathbf{Ab})$
\begin{equation}\label{c2q27full:eq-derived-Hom}
 R\operatorname{Hom}_{\mathcal{B}}(Lu_!E,K)\simeq R\operatorname{Hom}_{\mathcal{A}}(E,u^*K).
\end{equation}
For a bounded-above complex $M$ with levelwise-flat terms,
\begin{equation}\label{c2q27full:eq-second-bar}
 Lu_!M\simeq\operatorname{Tot}\bigl(u_!T^{\bullet+1}M\bigr).
\end{equation}
If \textup{(H)} holds on all short exact sequences, this formula
holds for every bounded-above $M$. If $v=\operatorname{id}_I$, then
\begin{equation}\label{c2q27full:eq-level-derived}
 (Lu_!E)_i\simeq Lu_{i!}(E_i)
 \qquad(E\in D^-(\mathcal{A})).
\end{equation}
Finally, for levelwise-flat bounded-above $M$,
\begin{equation}\label{c2q27full:eq-comma-derived}
 (Lu_!M)_j\simeq L\operatorname*{colim}_{(i,f)\in I/j} f_!u_{i!}M_i,
\end{equation}
where each coefficient transport is the coherent mate followed by
the structure map of $M$. No assertion in this theorem requires
\textup{(F)}.
\end{theorem}

The general existence criterion and resolution construction are
Stacks Project Tags~06XN and~05T7. What must be proved here is
adaptedness of this particular class with arbitrary differentials.
The computation composes all transition left adjoints before using
\textup{(H)}. It never assumes flatness of an intermediate bar term.
The derived-Hom assertion is a complex-valued refinement of the
adjunction on Hom groups in Tags~0FND and~0DVC.

\subsection{Free objects and the collapsed bar}\label{subsec:c2q27:2}

This section proves the computing-class assertion in Theorem~\ref{thm:c2q27:derived-lower-shriek}
while keeping the two uses of exactness separate.

\begin{lemma}[Module adjoints and free objects]
\label{c2q27full:lemma-derived-free}
Let $a:Z\to W$ be an essential geometric morphism and
$A\to a^{-1}B$ a ring map. The scalar-restriction inverse image
$a^*:\operatorname{Mod}(B)\to\operatorname{Mod}(A)$ has a left adjoint, and
\begin{equation}\label{c2q27full:eq-free-adjoint}
 a_!(A[S])\simeq B[a_!^{\rm set}S].
\end{equation}
The module $A[S]$ is flat. Consequently the terms $F(P)$ in
Theorem~\ref{thm:c2q27:derived-lower-shriek} are levelwise flat and form a class which surjects
onto every object of $\mathcal{A}$.
\end{lemma}

\begin{proof}
For any $B$-module $N$, the free-object and set adjunctions give
\begin{align*}
 \operatorname{Hom}_A(A[S],a^*N)
 &\simeq\operatorname{Hom}_Z(S,a^{-1}\operatorname{Forget}N)\\
 &\simeq\operatorname{Hom}_W(a_!^{\rm set}S,\operatorname{Forget}N)\\
 &\simeq\operatorname{Hom}_B(B[a_!^{\rm set}S],N).
\end{align*}
Every $A$-module has a presentation by two free modules on topos
objects: first use the free module on its underlying object,
then the free module on the kernel. Applying the displayed
representing objects to the presentation and taking a cokernel
represents $\operatorname{Hom}_A(M,a^*(-))$. Yoneda gives functoriality,
independence of presentation, the adjunction, and
\eqref{c2q27full:eq-free-adjoint}.

On a site, $A[S]$ is the sheafification of
$U\mapsto A(U)[S(U)]$. For a right module $N$,
$N\otimes_A A[S]$ is the sheafification of
$U\mapsto N(U)^{(S(U))}$. A monomorphism of right modules is
sectionwise injective, direct sums preserve that injection, and
sheafification is exact. Tensoring is already right exact,
which proves flatness. The same argument proves flatness of
arbitrary sums of these free modules.

Apply \eqref{c2q27full:eq-free-adjoint} to every transition $g$ in
\eqref{c2q27full:eq-second-induction}. Each level of $F(P)$ is a sum of
free modules on objects of that level topos. For $E\in\mathcal{A}$,
choose a levelwise epimorphism $P\to RE$ of this free form.
The map $FP\to FRE\to E$ is epic: $F$ is right exact and
the counit has an identity-arrow summand at each level.
The class contains zero and is closed under direct sums.
Stacks Tag~05T7 therefore gives bounded-above resolutions
by this class, with the same upper bound.
\end{proof}

\paragraph{Two explicit resolution constructions.}
Write $\mathcal{P}$ for the class of induced free objects just proved to
surject onto every total module. Here is a direct construction of the
bounded-above resolution, without projective lifting. Suppose $E^m=0$
for $m>N$ and choose its resolution $P\to E$ downwards. Once the terms
above $n$ have been chosen, form the object
\[
 Q^n=\left\{(e,p)\in E^n\oplus P^{n+1}:
 d_Ee+f^{n+1}p=0,\quad d_P^{n+1}p=0\right\}.
\]
Choose an epimorphism $P^n\twoheadrightarrow Q^n$ with
$P^n\in\mathcal{P}$. Its two components define $f^n$ and $-d_P^n$.
The defining equations give $d_P^2=0$ and $d_Ef=fd_P$. In the completed
cone, the chosen map is
$P^n\twoheadrightarrow Z^n\operatorname{Cone}(P\to E)$, and is the
boundary of the second summand of the cone in degree $n-1$.
Thus every cone cycle is a boundary and $P\to E$ is a
quasi-isomorphism. Good truncation first handles a complex whose
cohomology, rather than its terms, is bounded above.

There is also a disk construction. For every $n<N$, choose a free
induced epimorphism $V_n\twoheadrightarrow E^n$ and map the disk
$(V_n\xrightarrow{1}V_n)$ in degrees $n,n+1$ to $E$, using this
epimorphism and its composite with $d_E$. Add the top stalk
$V_N\twoheadrightarrow E^N$. Their sum is a termwise epimorphism of
complexes $D_0\to E$ with terms in $\mathcal{P}$. Repeat on its kernel
to get a termwise exact augmented resolution
$\cdots\to D_1\to D_0\to E$. If the resolution degree is $s\geq0$,
the total degree $m-s$ has finitely many summands because $m\leq N$.
The total, with differential $\partial+(-1)^s d$, has terms in
$\mathcal{P}$ and is quasi-isomorphic to $E$ by the exact-row
filtration.

\begin{lemma}[Ordinary adjoints and coherent composites]
\label{c2q27full:lemma-derived-composites}
The morphism $u$ in Theorem~\ref{thm:c2q27:derived-lower-shriek} has coherent mate isomorphisms
\begin{equation}\label{c2q27full:eq-second-mates}
 u_{i'!}g_!\simeq v(g)_!u_{i!}
\end{equation}
and a total left adjoint given by
\begin{equation}\label{c2q27full:eq-second-colimit}
 (u_!E)_j=\operatorname*{colim}_{(i,f)\in I/j}f_!u_{i!}E_i.
\end{equation}
For every $r\geq0$ there is a natural isomorphism
\begin{equation}\label{c2q27full:eq-collapsed-bar}
 (u_!T^{r+1}E)_j\simeq
 \bigoplus_{\substack{i_0\xrightarrow{g_1}\cdots\xrightarrow{g_r}i_r\\
                         f:v(i_r)\to j}}
 (f v(g_r)\cdots v(g_1))_!u_{i_0!}E_{i_0}.
\end{equation}
\end{lemma}

\begin{proof}
Both sides of \eqref{c2q27full:eq-second-mates} are left adjoint to the
same coherent composite inverse image
$g^*u_{i'}^*\simeq u_i^*v(g)^*$. The adjunction bijections
give the isomorphism. They also show that the isomorphisms
for a composite of several arrows agree, proving coherence.

For an arrow $g:(i,f)\to(i',f')$ in $I/j$, the map in
\eqref{c2q27full:eq-second-colimit} is
\[
 f_!u_{i!}E_i\simeq f'_!u_{i'!}g_!E_i
 \longrightarrow f'_!u_{i'!}E_{i'}.
\]
Composition in $J$ gives target transition maps. Maps from this
system to $N\in\mathcal{B}$ are, by colimit and level adjunctions,
exactly the compatible maps $E_i\to u_i^*N_{v(i)}$.
This proves the total adjunction, including its transports.

Induction from levels gives
\[
 (u_!FP)_j=\bigoplus_{i,\,f:v(i)\to j} f_!u_{i!}P_i.
\]
Insert $P=RT^rE$, expand \eqref{c2q27full:eq-second-induction} repeatedly,
and move every transition left adjoint through the corresponding
$u_{i!}$ using \eqref{c2q27full:eq-second-mates}. Left adjoints preserve
all sums. This yields \eqref{c2q27full:eq-collapsed-bar}. Each operation
is natural in every map $E\to E'$, so the formula commutes
with arbitrary complex differentials.
\end{proof}

\begin{lemma}[Flat kernels with noncommutative coefficients]
\label{lem:c2q27full:flat-kernels}
In a Grothendieck topos, the kernel of an epimorphism between flat
left modules over a possibly noncommutative ring is flat.
\end{lemma}
\begin{proof}
Let $0\to K\to F\to G\to0$ be exact with $F,G$ flat, and let $N$
be a right module. Right free modules on topos objects are flat by
the same sheafification argument as for left free modules. Choose
a resolution $Q_\bullet\to N$ by right free modules. Tensoring
the displayed sequence gives a short exact sequence of complexes
\[
0\to Q_\bullet\otimes_A K\to Q_\bullet\otimes_A F
  \to Q_\bullet\otimes_A G\to0.
\]
Flatness of $G$ gives $H_1(Q_\bullet\otimes_A G)=0$. Right
exactness of tensor product identifies $H_0$ with
$N\otimes_A(-)$, so $N\otimes_A K\to N\otimes_A F$ is injective
for every right module $N$. For an injection $N'\to N$, the square
formed from these injections and the flatness of $F$ shows that
$N'\otimes_A K\to N\otimes_A K$ is injective. Thus $K$ is flat.

The sheaf tensor product used here is the sheafification of the
presheaf tensor product, by its balanced biadditive universal
property. This argument uses right modules against left modules,
and does not replace them by two left modules. It supplies the
noncommutative version of the flat-kernel result whose commutative
form is Stacks Tag~03EY.
\end{proof}

\begin{lemma}[Acyclicity after composition]
\label{c2q27full:lemma-derived-acyclic-bars}
Under \textup{(H)}, if $K$ is bounded above, acyclic, and
levelwise flat in each degree, then $u_!T^{r+1}K$ is acyclic
for every $r\geq0$.
\end{lemma}

\begin{proof}
The cycles of a bounded-above acyclic complex of flat modules
are flat. Descend from its highest nonzero degree and use
$0\to Z^mK\to K^m\to Z^{m+1}K\to0$ and
Lemma~\ref{lem:c2q27full:flat-kernels}.

Each summand of \eqref{c2q27full:eq-collapsed-bar} is now the image of
$K_{i_0}$ under one of the functors required in \textup{(H)},
with arrow $f v(g_r)\cdots v(g_1)$. Splitting $K_{i_0}$ into
its flat-cycle short exact sequences proves acyclicity of that
image. Sums of exact sequences of module sheaves are exact,
and evaluation is conservative. This proves the assertion.
No exactness or flatness of $T^rK$ has been asserted.
\end{proof}

\begin{lemma}[Split bars on induced terms]
\label{c2q27full:lemma-derived-split}
The augmented standard bar $T^{\bullet+1}FW\to FW$ is
contractible. If $K$ is a bounded-above complex with induced
terms $K^m=FW^m$, the augmentation
\begin{equation}\label{c2q27full:eq-double-augmentation}
 \operatorname{Tot}\bigl(u_!T^{\bullet+1}K\bigr)\longrightarrow u_!K
\end{equation}
is a quasi-isomorphism, even for arbitrary differentials of $K$.
\end{lemma}

\begin{proof}
Let $\eta:\operatorname{id}\to RF$ be the unit. In augmented chain degree
$r\geq-1$ set
\[
 h_r=T^{r+1}F\eta_W:T^{r+1}FW\longrightarrow T^{r+2}FW,
 \qquad k_r=(-1)^{r+1}h_r.
\]
At $r=-1$ this means $h_{-1}=F\eta_W$. The triangle
identities give $d_{r+1}h_r=1$ and
$d_a h_r=h_{r-1}d_a$ for $0\leq a\leq r$.
The alternating sum therefore gives
$\partial k+k\partial=1$, including the augmentation degree.
This is the chain form of the split standard-resolution
assertion in Stacks Tag~08ND. Additive functors preserve it.

Apply the contraction separately to each term $K^m$ after
$u_!$. If $K^m=0$ for $m>N$, total degree $n=m-r$ has
$0\leq r\leq N-n$. The double complex is a first-quadrant
one after replacing $m$ by $N-m$; its diagonal sums are finite.
The filtration computing horizontal homology proves
\eqref{c2q27full:eq-double-augmentation}. No assertion that the chosen
contractions commute with the vertical differentials is needed.
\end{proof}

\paragraph{The totalization and cone signs.}
Write $\mathsf B_u(M)=\operatorname{Tot}(u_!T^{\bullet+1}M)$.
For a map $a:M\to N$, its cone is taken with the convention
of \eqref{c2q27full:eq-cone}. The canonical chain isomorphism is
\begin{equation}\label{eq:c2q27full:cone-sign}
 \mathsf B_u(\operatorname{Cone}(a))
 \xrightarrow{\ \sim\ }\operatorname{Cone}(\mathsf B_u(a)),
 \qquad (y_r,x_r)\longmapsto(y_r,(-1)^r x_r).
\end{equation}
The internal cone differential contributes
$((-1)^r d_Ny+(-1)^r ax,(-1)^{r+1}d_Mx)$; the bar differential
changes $r$ to $r-1$. These two observations verify the displayed
map against the differential $(dy+ax,-dx)$ on the right.
A chain homotopy $h$ is sent to the total homotopy with component
$(-1)^r u_!T^{r+1}h$ in bar degree $r$. Thus cones, homotopies,
and the localized comparison have the required cochain signs.

\begin{proof}[Proof of the existence and bar assertions in Theorem~\ref{thm:c2q27:derived-lower-shriek}]
Let $K$ be an acyclic bounded-above complex with terms in the
class of Theorem~\ref{thm:c2q27:derived-lower-shriek}. Its terms are levelwise flat by
Lemma~\ref{c2q27full:lemma-derived-free}. Lemma~\ref{c2q27full:lemma-derived-acyclic-bars}
makes every vertical complex of the double bar acyclic.
The finite-diagonal filtration therefore makes its total
acyclic. Lemma~\ref{c2q27full:lemma-derived-split} identifies that total
with $u_!K$, so $u_!K$ is acyclic.

The class of these complexes is closed under cones and shifts.
In particular, the cone of a quasi-isomorphism between two of
them is another acyclic complex of the class. Additivity
identifies its image with the cone of the image map, with
the signs of \eqref{c2q27full:eq-cone}. Hence $u_!$ preserves these
quasi-isomorphisms. Together with the resolutions already
constructed, these are precisely the hypotheses of Stacks
Tag~06XN. It gives $Lu_!$ and the asserted computing class.

If $M$ is termwise levelwise flat, choose $P\to M$ from
that class. Its cone is bounded above, acyclic, and levelwise
flat. Lemma~\ref{c2q27full:lemma-derived-acyclic-bars} and finite
diagonals give a quasi-isomorphism of transformed bars.
The roof
\[
 u_!P\ \longleftarrow\ \operatorname{Tot}(u_!T^{\bullet+1}P)
 \ \longrightarrow\ \operatorname{Tot}(u_!T^{\bullet+1}M)
\]
proves \eqref{c2q27full:eq-second-bar}. Both maps are natural before
localization, so common resolutions give naturality and
independence of the choice. If \textup{(H)} holds for all short
exact sequences, Lemma~\ref{c2q27full:lemma-derived-acyclic-bars} holds
for every acyclic bounded-above complex, without a flat-cycle
assumption, and the same roof proves the stronger assertion.

When $v=\operatorname{id}_I$, $I/i$ has terminal object $(i,\operatorname{id})$, so
$(u_!P)_i=u_{i!}P_i$. Hypothesis \textup{(H)} with $f=\operatorname{id}$
makes bounded-above flat complexes compute $Lu_{i!}$ by the
flat-cycle argument and Tag~06XN. Each $P_i$ is such a
resolution of $E_i$. This proves \eqref{c2q27full:eq-level-derived}.
\end{proof}

\begin{proposition}[The enriched derived adjunction]
\label{c2q27full:proposition-derived-enriched}
The natural comparison \eqref{c2q27full:eq-derived-Hom} is an isomorphism
for $E\in D^-(\mathcal{A})$ and $K\in D^+(\mathcal{B})$.
\end{proposition}

\begin{proof}[Proof by relative homotopy localization]
Choose a computing resolution $P\to E$ and a bounded-below
injective resolution $K\to I$ in $\mathcal B$. Such resolutions
exist because the module categories are Grothendieck abelian;
Stacks Tags~079H and~05T6 apply. Degreewise additive adjunction gives
an actual isomorphism of Hom complexes
\begin{equation}\label{eq:c2q27full:roof-hom}
 \operatorname{Hom}_{\mathcal B}^{\bullet}(u_!P,I)
 \cong\operatorname{Hom}_{\mathcal A}^{\bullet}(P,u^*I).
\end{equation}
It commutes with
$d(\phi)=d_I\phi-(-1)^{\deg\phi}\phi d_P$ by naturality of the
ordinary adjunction.

If $Z$ is an acyclic bounded-above complex of induced free terms,
the preceding proof makes $u_!Z$ acyclic. Since $I$ is
K-injective (Stacks Tag~070J), \eqref{eq:c2q27full:roof-hom}
with $Z$ in place of $P$ shows that
$\operatorname{Hom}_{\mathcal A}^{\bullet}(Z,u^*I)$ is acyclic.
Consequently, for every induced free computing complex $P$,
\begin{equation}\label{eq:c2q27full:relative-roof}
 \operatorname{Hom}_{K(\mathcal A)}(P,u^*I[n])
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{D(\mathcal A)}(P,u^*I[n])
 \qquad(n\in\mathbf Z).
\end{equation}
To see this directly, represent a derived map by a roof
$P\leftarrow W\to u^*I[n]$. Its middle term has bounded-above
cohomology, so good truncation followed by an induced free resolution
refines the roof to one with a bounded-above induced free middle
term $W'$. The cone of its quasi-isomorphism $W'\to P$ is another
acyclic complex of that class. Its vanishing Hom complex into
$u^*I$ makes precomposition
$\operatorname{Hom}_{K(\mathcal A)}(P,u^*I[n])\to
\operatorname{Hom}_{K(\mathcal A)}(W',u^*I[n])$
bijective, proving surjectivity. If a map becomes zero after
localization, refine the quasi-isomorphism that kills it in the
same way; the same bijection proves injectivity. This is a relative
version of the roof argument in Stacks Tag~070I.

Take a bounded-below injective replacement $u^*I\to J$ in
$\mathcal A$. The map
\[
 \operatorname{Hom}_{\mathcal A}^{\bullet}(P,u^*I)
 \longrightarrow\operatorname{Hom}_{\mathcal A}^{\bullet}(P,J)
\]
is a quasi-isomorphism: in every cohomological degree both sides
compute the corresponding group of derived maps by
\eqref{eq:c2q27full:relative-roof} and K-injectivity of $J$.
The left side of \eqref{eq:c2q27full:roof-hom} represents
$R\operatorname{Hom}_{\mathcal B}(Lu_!E,K)$, and this last Hom
complex represents $R\operatorname{Hom}_{\mathcal A}(E,u^*K)$.
This proves the isomorphism in $D(\mathbf{Ab})$ by actual chain maps.

The middle Hom complex is natural on the chosen $P,I$.
Quasi-isomorphisms between computing resolutions remain
quasi-isomorphisms after $u_!$, and Hom into $I$ inverts them.
Maps and homotopies of injective representatives supply the target
derived morphisms. Refining roofs thus proves bifunctoriality and
independence of all choices. This argument never assumes that
$u^*$ preserves injectives.
\end{proof}

\begin{proof}[Alternative proof by Ext-acyclicity and dimension shifting]
Choose a computing resolution $P\to E$, a bounded-below
injective resolution $K\to I$ in $\mathcal{B}$, and a bounded-below
injective replacement $u^*I\to J$ in $\mathcal{A}$.
The injective complexes are K-injective by Stacks Tag~070J.
The comparison is represented by
\begin{equation}\label{c2q27full:eq-enriched-chain-map}
 \operatorname{Hom}^\bullet_{\mathcal{B}}(u_!P,I)
 \xrightarrow\sim\operatorname{Hom}^\bullet_{\mathcal{A}}(P,u^*I)
 \longrightarrow\operatorname{Hom}^\bullet_{\mathcal{A}}(P,J).
\end{equation}
Naturality of the ordinary adjunction makes the first arrow
respect the Hom differential fixed above.

Let $C$ be an induced free object of the computing class and
$V$ injective in $\mathcal{B}$. We have $Lu_!C=u_!C$ in degree zero.
Apply the derived adjunction of Stacks Tags~0FND and~0DVC
on the bounded-above homotopy categories, where both functors
have already been derived and $u^*$ is exact. For $k>0$ it gives
\begin{equation}\label{c2q27full:eq-enriched-Ext-vanishing}
 \operatorname{Ext}^k_{\mathcal{A}}(C,u^*V)
 \simeq\operatorname{Hom}_{D(\mathcal{B})}(u_!C,V[k])=0.
\end{equation}
The inclusions of bounded-above derived categories into the
full derived categories are fully faithful, so these are the
usual Ext groups.

The cone $Z=\operatorname{Cone}(u^*I\to J)$ is bounded below and acyclic.
Every term $Z^q=J^q\oplus u^*I^{q+1}$ has vanishing higher
Ext from $C$, by \eqref{c2q27full:eq-enriched-Ext-vanishing}.
Starting below its lower bound, the sequences
\[
 0\longrightarrow Z^q_{\rm cyc}\longrightarrow Z^q
 \longrightarrow Z^{q+1}_{\rm cyc}\longrightarrow0
\]
give the same vanishing for all cycles by dimension shifting.
They therefore remain exact after $\operatorname{Hom}_{\mathcal{A}}(C,-)$.
Taking $C=P^p$ shows that each complex
$\operatorname{Hom}_{\mathcal{A}}(P^p,Z)$ is acyclic. Since $P$ is bounded above
and $Z$ bounded below, its Hom total has finite diagonals.
It is acyclic, and is the cone of the second arrow in
\eqref{c2q27full:eq-enriched-chain-map}. This proves the proposition.
Common replacements and the natural ordinary adjunction
identify the maps for different choices. In particular no
K-injectivity of $u^*I$ has been assumed.
\end{proof}

\paragraph{The category-bar convention.}
For a covariant diagram $D$ on a small category $C$, set
\begin{equation}\label{c2q27full:eq-category-bar}
 S_r(C,D)=\bigoplus_{c_0\to\cdots\to c_r}D(c_0).
\end{equation}
Its zeroth face applies $D(c_0)\to D(c_1)$ and drops $c_0$.
An interior face composes the adjacent arrows, and the last face
drops $c_r$. Write $\partial^{\mathrm{cat}}$ for their alternating
sum. For a bounded-above complex of diagrams the internal differential
is multiplied by $(-1)^r$ and total degree is $m-r$.

\begin{proposition}[Comma-derived colimits and the face-order sign]
\label{c2q27full:proposition-derived-comma}
Formula~\eqref{c2q27full:eq-comma-derived} holds with the stated coefficient
transports. The isomorphism from the comonad bar to the
source-indexed category bar multiplies chain degree $r$ by
$(-1)^{r(r+1)/2}$.
\end{proposition}

\begin{proof}
A chain in $I/j$ is determined by
$i_0\to\cdots\to i_r$ and $f:v(i_r)\to j$.
Its coefficient at the first object is the summand in
\eqref{c2q27full:eq-collapsed-bar}. In the comonad face order, the outer
counit removes $i_r$ and composes $f$ with $v(g_r)$; the
innermost counit removes $i_0$ by its coefficient structure
map. Intermediate counits compose adjacent arrows. Thus
$d_a^{\rm com}=d_{r-a}^{\rm cat}$, and
$\partial_r^{\rm com}=(-1)^r\partial_r^{\rm cat}$.
Writing $\varepsilon_r=(-1)^{r(r+1)/2}$ gives
$\varepsilon_{r-1}(-1)^r=\varepsilon_r$. The scalar does
not affect the internal differential. This proves the stated
isomorphism of total complexes.

The category-homology construction of Stacks Tag~08PG applies
also to diagrams in the present module category. To verify
that specialization, let $\mathcal V$ be a module category.
Evaluation on objects of a small category $J$ has exact induction
\[
 (e_JW)(j)=\bigoplus_{i\to j}W_i,
 \qquad \operatorname*{colim}_J e_JW=\bigoplus_iW_i.
\]
Both induction and this last composite are exact, because coproducts
in $\mathcal V$ are exact. The identity-arrow summands make induced
objects surject onto every diagram, so they supply bounded-above
resolutions by Stacks Tag~05T7.

For an induced diagram, the summands of its category bar are
\[
 S_r(J,e_JW)=\bigoplus_{a\to j_0\to\cdots\to j_r}W_a.
\]
The augmented complex towards $\bigoplus_aW_a$ contracts by
prepending the generating object $a$ and taking its identity arrow
for the coefficient summand. The zeroth face returns the original
summand, and the later faces give the alternating cancellation.
For an acyclic bounded-above complex of induced diagrams, every
fixed bar degree is acyclic, since it is a sum of evaluations.
Finite diagonals make its bar total acyclic. The contracted
augmented rows identify this total with its termwise colimit.
Thus colimit preserves acyclic complexes of induced terms, and
Stacks Tag~06XN gives the corresponding derived functor.

Finally, resolve an arbitrary bounded-above diagram complex $D$ by
such an induced complex $P$. Each functor $S_r(J,-)$ is exact, so
$\operatorname{Tot}S_\bullet(J,P)\to
\operatorname{Tot}S_\bullet(J,D)$ is a quasi-isomorphism, again by
finite diagonals. Its source is quasi-isomorphic to
$\operatorname{colim}_J P$. Hence
\[
 L\operatorname{colim}_J D
 \simeq\operatorname{Tot}S_\bullet(J,D).
\]
This verifies the small-category, module-valued extension of
Stacks Tag~08PG, whose displayed example is for abelian presheaves.
Apply it to $J=I/j$ and $D_j(M):(i,f)\mapsto f_!u_{i!}M_i$,
then use \eqref{c2q27full:eq-second-bar} and the sign already
calculated. In particular no projectivity of individual
coefficients and no sequential-telescope replacement are assumed.
\end{proof}

\begin{corollary}[Punctual second-total diagrams]
\label{c2q27full:corollary-derived-punctual}
Let $A_i$ be a covariant ring diagram and let $A_i\to B$
be a compatible cocone. For its second-total module category,
the left adjoint to the constant scalar-restriction functor
has a bounded-above derived functor. On levelwise-flat
complexes it is computed by the bar whose degree $r$ term is
\[
 \bigoplus_{i_0\to\cdots\to i_r}B\otimes_{A_{i_0}}M_{i_0}.
\]
If $B$ is flat as a right $A_i$-module for every $i$, the
formula holds for every bounded-above complex.
\end{corollary}

\begin{proof}
The relevant level left adjoint is $B\otimes_{A_i}-$.
Tensoring preserves a short exact sequence with flat quotient,
so \textup{(H)} holds on flat short exact sequences. Right
flatness of $B$ gives exactness on all modules. Apply
Theorem~\ref{thm:c2q27:derived-lower-shriek} and Proposition~\ref{c2q27full:proposition-derived-comma}.
\end{proof}

\subsection{Examples separating the exactness conditions}\label{subsec:c2q27full:examples}

The following examples separate the generating free objects
used in Theorem~\ref{thm:c2q27:derived-lower-shriek} from arbitrary flat modules.

\begin{example}[Finite-group coinvariants]
\label{c2q27full:example-derived-C2}
Let $G=C_2=\{1,s\}$. The essential structure morphism
$BG\to\mathbf{Set}$, where $BG$ is the topos of $G$-sets,
has module left adjoint $V\mapsto V_G$ over
the constant ring $\mathbf{Z}$. The sign module is flat, but its
coinvariants are $\mathbf{Z}/2$. The exact sequence
\begin{equation}\label{c2q27full:eq-C2-sequence}
 0\longrightarrow\mathbf{Z}_{\rm sign}
 \xrightarrow{\,1\mapsto1-s\,}\mathbf{Z}[G]
 \xrightarrow{\rm aug}\mathbf{Z}_{\rm triv}\longrightarrow0
\end{equation}
has flat terms. Its coinvariants give
\[
 0\longrightarrow\mathbf{Z}/2\xrightarrow{0}\mathbf{Z}
 \xrightarrow{1}\mathbf{Z}\longrightarrow0.
\]
Thus both clauses of \textup{(F)} fail.

Put this transition over $I=[a\to b]$. One may take the
target to have the same topoi $BG,\mathbf{Set}$ and ring $\mathbf{Q}$,
with level maps rationalization. The functors in \textup{(H)}
are rationalization and rational coinvariants. The latter are
exact: averaging $(1+s)/2$ identifies coinvariants with
invariants, and averages a lift of an invariant vector through
any surjection. Hence \textup{(H)} holds on all exact sequences.
Since the index map is the identity, the total adjoint is
levelwise rationalization and is exact and nonzero.

Alternatively take the target to be the punctual topos with
ring $\mathbf{Q}$. Its level adjoints are rational coinvariants at
$a$ and rationalization at $b$, again exact. The colimit over
$a\to b$ is its terminal value, so the total adjoint of a
second-total module $E$ is $\mathbf{Q}\otimes E_b$, also exact and
nonzero. These are two different target diagrams satisfying
Theorem~\ref{thm:c2q27:derived-lower-shriek}, with the same failure of the source condition.
\end{example}

\begin{example}[An integral exact total adjoint]
\label{c2q27full:example-derived-integral}
Let $C_0$ have objects $a,t$, with
$\operatorname{End}(a)=\langle z\rangle\simeq\mathbf{Z}$, a unique
$h:a\to t$, $hz^n=h$, and terminal object $t$.
Let $C_1=[0\to1]$, and let $q:C_0\to C_1$ send
$a$ to $0$, $t$ to $1$, every $z^n$ to $\operatorname{id}_0$, and
$h$ to the nonidentity arrow. Take $X_i=\mathbf{Set}^{C_i}$
with constant ring $\mathbf{Z}$ and transition inverse image
precomposition by $q$. Both Kan adjoints exist, so the
transition is essential.

For $V\in\mathbf{Ab}^{C_0}$, its left Kan extension satisfies
\begin{equation}\label{c2q27full:eq-integral-Kan}
 (q_!V)(0)=(V(a))_{\mathbf{Z}},\qquad (q_!V)(1)=V(t).
\end{equation}
Indeed, $q/0$ is the one-object group category $\mathbf{Z}$, whereas
$q/1$ has terminal object $(t,\operatorname{id}_1)$. The transition between
these values is induced by the invariant map $V(h)$.

Consider the short exact sequence supported at $a$ with values
\[
 0\longrightarrow\mathbf{Z} e_1\longrightarrow
 \mathbf{Z} e_1\oplus\mathbf{Z} e_2\longrightarrow\mathbf{Z} e_2\longrightarrow0,
 \qquad z(e_1)=e_1,\quad z(e_2)=e_1+e_2.
\]
The end terms have trivial action and all values at $t$ are
zero. These are flat diagrams, since tensor products are
objectwise. At $0$, their image under \eqref{c2q27full:eq-integral-Kan}
is $0\to\mathbf{Z}\xrightarrow0\mathbf{Z}\xrightarrow1\mathbf{Z}\to0$.
Placed in degrees $-2,-1,0$, that image has $H^{-2}=\mathbf{Z}$
and no other cohomology.

The structure maps $X_i\to\mathbf{Set}$ have left adjoints
$u_{0!}=\operatorname{ev}_t$ and $u_{1!}=\operatorname{ev}_1$,
both exact. Thus \textup{(L)} and \textup{(H)} hold over the
constant nonzero ring $\mathbf{Z}$. On a second-total module the
total adjoint is $(E_1)(1)$, by the terminal object in the
index arrow. It is exact and nonzero although its source
transition fails \textup{(F)}.
\end{example}

\begin{example}[Flat local systems on the circle]
\label{c2q27full:example-derived-circle}
The structure morphism $p:\operatorname{Sh}(S^1)\to\mathbf{Set}$
is essential: the connected components of an étale space
give its set left adjoint, since the circle is locally connected.
For a local system with monodromy $T$, maps to a constant
module $N$ are exactly maps from the coinvariants to $N$.
Thus $p_!$ on local systems is the coinvariant functor.

The unipotent matrix $T(e_1)=e_1$, $T(e_2)=e_1+e_2$
gives a short exact sequence of locally free $\mathbf{Z}$-module
sheaves with end terms $\underline{\mathbf{Z}}$.
Its image under $p_!$ is again
$0\to\mathbf{Z}\xrightarrow0\mathbf{Z}\xrightarrow1\mathbf{Z}\to0$.
Flatness therefore does not make this left adjoint exact.
The same construction over any field $k$ also shows that
$\underline k$ is not injective: a retraction of the inclusion
of $k e_1$ would give $\rho T=\rho$ and $\rho(e_1)=1$,
whereas $\rho(Te_2)-\rho(e_2)=1$. Thus this circle inverse
image does not preserve injectives.
\end{example}

\begin{example}[The total adjoint need not be exact on levelwise flats]
\label{ex:c2q27full:total-flat-control}
Let the index category be the one-object group category
$C_2=\{1,\sigma\}$, take its level topos to be
$\mathbf{Set}$ with the constant ring $k=\mathbf F_2$, and take
the target index category to be a point with the same ring and
topos. All transition and level inverse images are identities.
The only composite in \textup{(H)} is the identity on $k$-modules,
so \textup{(H)} holds on all exact sequences. The total source
category is the category of $k[C_2]$-modules and $u_!$ is
coinvariants. The exact sequence
\[
 0\longrightarrow k
 \xrightarrow{\,1\mapsto1+\sigma\,}k[C_2]
 \xrightarrow{\mathrm{aug}}k\longrightarrow0
\]
has levelwise-flat terms. Coinvariants send its first map to zero
and its last map to the identity. Thus $u_!$ is not exact on all
levelwise-flat total modules. This explains why the theorem retains
the bar direction even when the coefficient functors in
\textup{(H)} are exact. It is distinct from a failure of transition
flatness preservation.
\end{example}

\subsection{Scope and boundedness}
\label{subsec:c2q27full:scope}
The statement uses arbitrary sheaf objects as generators, exact
coproducts, and the specified essential inverse images. No points,
Noetherian condition, or finite index category are required.
Empty index categories, zero rings, and zero complexes are
included by the same constructions. When both indexing categories
have one object and only its identity and the morphism is the
identity, the augmented bar contracts and recovers the original
complex.

The upper cochain bound is used for flat-cycle induction and for
finite diagonals in the resolution and bar arguments. The lower
bound on the second argument of derived Hom allows bounded-below
injective representatives. No unbounded derived-functor formula
or unbounded product-totalization claim is implicit.

The two Hom-complex proofs above are independent: the
relative-roof proof derives its comparison directly from the
adapted class, whereas the Ext proof first uses the ordinary
derived adjunction and then dimension shifts. Both prove the
same natural isomorphism in $D(\mathbf{Ab})$, and neither calls
$u^*$ injective-preserving.
\space
\section{Absolute divided powers in an arbitrary Grothendieck topos}
\label{sec:c2pd:absolute-topos}

\paragraph{Methods.}
We use the classical Quillen--Mao comparison, Barr's Boolean cover,
the equivalence with Boolean-valued sets, and a lifted adjunction on
ring--ideal pairs and divided-power pairs.

\paragraph{Mechanism.}
Every construction and its canonical map is transported through a geometric
inverse image. On a Boolean cover the ordinary theorem applies with exactly
the sheaf-theoretic hypotheses, and conservativity returns the result to
the original topos.

\paragraph{Plan.}
We fix the degree-one convention, prove preservation of the algebraic
constructions and of multiplicative Tor, identify the filtration map,
and carry out Boolean transfer. We then prove the flatness of each degree
and check a principal example and a necessary-hypothesis counterexample.

\subsection{Statement and conventions}
Let \(\mathcal E\) be an arbitrary Grothendieck topos, let \(A\) be a commutative
ring object, and let \(I\subseteq A\) be an ideal. Put
\[
 B=A/I,\qquad M=I/I^2.
\]
Assume that \(M\) is flat over \(B\), and that the canonical map
\[
 \theta:\bigwedge\nolimits_B^\bullet M
       \longrightarrow \operatorname{Tor}^A_\bullet(B,B)
\]
is an isomorphism of graded algebras. In degree one, \(\theta\) is the inverse
of the connecting identification
\[
 \operatorname{Tor}^A_1(B,B)\simeq I/I^2.
\]
For a Koszul generator \(e\) with \(d(e)=f\), this identification sends
\([e]\) to \(\bar f\). This fixes the sign.

Let \((D,J,\gamma)\) be the classical absolute PD envelope of \((A,I)\).
Here absolute means that the initial ring \(A\) has no preassigned nonzero PD
ideal. The map \(u:A\to D\) sends \(I\) into \(J\). Define
\[
 F^0D=D,\qquad F^nD=J^{[n]}\quad(n\geq1),
\]
where \(J^{[n]}\) is the ideal locally generated by finite products
\[
 \gamma_{r_1}(x_1)\cdots\gamma_{r_s}(x_s),
 \qquad x_i\in J,\quad \sum_i r_i\geq n.
\]
The word locally refers to the topology of the topos; no point or stalk is
assumed to exist.

\begin{theorem}\label{c2pd:absolute-topos}
Let \(\mathcal E\) be an arbitrary Grothendieck topos, \(A\) a commutative ring object and \(I\subseteq A\) an ideal. Put \(B=A/I\) and \(M=I/I^2\). Assume that \(M\) is \(B\)-flat and that the canonical exterior-to-Tor map \(\theta\) specified above is an isomorphism. Let \((D,J,\gamma)\) be the absolute classical PD envelope, with its divided-power filtration \(F\).
The canonical comparison
\[
 c:\Gamma_B^\bullet(M)\longrightarrow \gr_F^\bullet D,\qquad
 \gamma_n(\bar x)\longmapsto
 \gamma_n(u(x))\pmod{F^{n+1}D},
\]
is an isomorphism of graded PD algebras. Each
\(\Gamma_B^n(M)\) and each \(F^nD/F^{n+1}D\) is flat over \(B\).
Moreover, for every geometric morphism \(g:\mathcal F\to\mathcal E\),
inverse image preserves the hypotheses, the classical absolute PD envelope,
the divided-power algebra and filtration, the canonical Tor map with its
degree-one sign, and the comparison \(c\).
\end{theorem}

There are no finiteness, noetherianity, enough-points, characteristic, or
flatness-over-\(\mathbb Z\) hypotheses.

\subsection{Geometric inverse image and the algebraic constructions}

\begin{lemma}\label{c2pd:algebra}
For a geometric morphism \(g\), inverse image preserves tensor products of
modules, finite exterior powers, ordinary ideal powers, and divided-power
algebras. It preserves the classical absolute PD envelope as a PD pair.
\end{lemma}

\begin{proof}
The functor \(g^*\) preserves finite limits and all small colimits. It therefore
preserves ring and module objects, finite products of their underlying objects,
images, and quotient objects. The usual finite-term presentation of a balanced
tensor product gives
\[
 g^*(P\otimes_A Q)\simeq
 g^*P\otimes_{g^*A}g^*Q.
\]
Quotienting tensor powers by the alternating relations gives the exterior-power
comparison, including the square-zero relation on a repeated generator in
characteristic two. The image of \(I^{\otimes n}\to A\) gives the assertion for
ordinary ideal powers.

For the PD assertion we use adjunction; no colimit preservation by the
forgetful functor on PD pairs is needed.
A PD pair is a ring, an included ideal, and its divided-power operations,
satisfying the usual finite identities. The direct image \(g_*\) preserves
finite limits and products. Thus it carries any PD pair on \(\mathcal F\) to
a PD pair on \(\mathcal E\): the ideal inclusion remains a monomorphism and
the ring operations, ideal action and divided-power identities remain valid.
The unit and counit of \(g^*\dashv g_*\) respect these operations.
Consequently the adjunction lifts to PD pairs and also to ordinary ring-ideal
pairs. If \((E,K,\delta)\) is a PD pair on \(\mathcal F\), then
\[
\begin{aligned}
 \operatorname{Hom}_{\rm PD}(g^*(D,J,\gamma),(E,K,\delta))
 &\simeq
 \operatorname{Hom}_{\rm PD}((D,J,\gamma),g_*(E,K,\delta))\\
 &\simeq
 \operatorname{Hom}_{\rm Pair}((A,I),g_*(E,K))\\
 &\simeq
 \operatorname{Hom}_{\rm Pair}((g^*A,g^*I),(E,K)).
\end{aligned}
\]
The middle bijection is the defining property of the absolute envelope.
The chain proves that \(g^*(D,J,\gamma)\) is the envelope of
\((g^*A,g^*I)\), with the original structure map transported by \(g^*\).
This also proves canonicity, not merely existence of some isomorphic envelope.

The same adjunction argument for the free graded divided-power algebra on a
module, or its finite-term generators and relations, gives
\[
 g^*\Gamma_B^\bullet(M)\simeq
 \Gamma_{g^*B}^\bullet(g^*M).
\]
The grading can be treated as an externally indexed family; each operation
uses only finitely many homogeneous inputs.
\end{proof}

\begin{lemma}\label{c2pd:flat}
Inverse image preserves flat modules. A conservative inverse-image functor
reflects flatness.
\end{lemma}

\begin{proof}
Use the finite-relations criterion internally. For any finite family
\(a_1,\ldots,a_r\) in a ring \(R\) and \(m_1,\ldots,m_r\) in an \(R\)-module \(N\),
a relation
\[
 \sum_{i=1}^r a_i m_i=0
\]
must locally factor through a finite free relation: locally there are an
integer \(s\geq0\), elements \(y_1,\ldots,y_s\) of \(N\), and \(b_{ij}\) in \(R\)
such that
\[
 m_i=\sum_{j=1}^s b_{ij}y_j,\qquad
 \sum_{i=1}^r a_i b_{ij}=0\quad(1\leq j\leq s).
\]
This criterion is valid for sheaf modules without points. Indeed a tensor
element is locally a finite sum of simple tensors, and equality of such sums
is locally witnessed by finitely many bilinearity relations. Applied to the
kernel of a finite row matrix, the criterion states exactly that tensoring
preserves its kernel. Finite systems are obtained by iteration. Presenting an
arbitrary module by free modules and using these local finite witnesses gives
preservation of every monomorphism. Conversely, if tensoring preserves
monomorphisms, apply it to the kernel inclusion of the row map \(R^r\to R\);
a local tensor representative of the resulting kernel element supplies the
displayed factorization. This proves the equivalence with flatness.

The displayed condition is a geometric sequent: a finite conjunction of
equations implies the union, over all finite \(s\), of images defined by
finitely many existential variables and equations. Inverse image preserves
finite limits, these images, and their unions. It therefore preserves the
criterion and flatness.

For reflection suppose \(g^*\) is conservative and \(g^*N\) is flat. Given
a monomorphism \(P\to Q\), tensor it with \(N\). After applying \(g^*\) the
result is a monomorphism, by Lemma~\ref{c2pd:algebra} and flatness of \(g^*N\).
An exact conservative inverse-image functor reflects monomorphisms: apply it
to the kernel, or to the diagonal into the kernel pair. Hence
\(P\otimes_R N\to Q\otimes_R N\) was already a monomorphism.
\end{proof}

\begin{lemma}\label{c2pd:tor}
For any geometric morphism \(g:\mathcal F\to\mathcal E\), inverse image with its coefficient ring \(g^*A\) preserves flat modules. For the commutative ring object \(A\) and quotient \(B=A/I\), there is a canonical multiplicative identification
\[
 g^*\operatorname{Tor}^A_\bullet(B,B)\simeq
 \operatorname{Tor}^{g^*A}_\bullet(g^*B,g^*B).
\]
It transports the stated canonical map \(\theta\) to the canonical map for
\((g^*A,g^*I)\).
\end{lemma}

\begin{proof}
The flatness assertion is Lemma~\ref{c2pd:flat}, whose proof applies to arbitrary sheaf modules.
Choose the functorial simplicial free commutative \(A\)-algebra resolution
\(P_\bullet\to B\). It is obtained from the free-algebra/underlying-object
adjunction; its augmentation has the usual extra degeneracy after forgetting
algebra structure. Its terms are polynomial algebras on sheaf objects.
The extra degeneracy is a map of underlying objects; it need not be additive.
On every object of a site it contracts the augmented simplicial set. Hence
the simplicial abelian group of sections has zero higher homotopy groups and
degree-zero homotopy \(B\). The homotopy--normalization correspondence for
simplicial abelian groups proves exactness of the normalized augmentation.
This argument does not assert an additive contraction.
Such a polynomial algebra is flat as an \(A\)-module: in any site presentation
it is the sheafification of the presheaf of free modules on monomials, and
tensoring this presheaf with a monomorphism is objectwise injective.
Sheafification is exact. The same argument applies to a free module on an
arbitrary sheaf object; no decidability of equality of its elements is needed.

The normalized complex of \(P_\bullet\) is thus a flat resolution of \(B\).
Its normalized terms are direct summands of the simplicial terms; the
Dold--Kan splitting in each degree is a finite direct-sum construction.
The resolution computes Tor after tensoring with \(B\). The simplicial
multiplication followed by the shuffle map gives the canonical product.

Inverse image commutes with the free-algebra construction, the augmentation
and its simplicial operators. It is exact on abelian group objects, so it
commutes with normalization and homology. Lemma~\ref{c2pd:algebra} supplies
the tensor comparison. The shuffle formula is a finite signed sum in each
degree, hence is preserved. These observations prove the multiplicative
identification.

Finally apply \(g^*\) to the connecting morphism of
\(0\to I\to A\to B\to0\). Exactness and the tensor comparison preserve its
connecting identification with \(I/I^2\). Multiplication and exterior powers
are also preserved, so the entire canonical \(\theta\), including the
specified degree-one sign, is transported.
\end{proof}

\begin{lemma}\label{c2pd:filtration}
Under the canonical PD-envelope comparison,
\[
 g^*(F^nD)=F^n(g^*D)
\]
as subobjects, and inverse image transports \(c\) to its stated comparison.
\end{lemma}

\begin{proof}
For each finite tuple of positive integers \((r_1,\ldots,r_s)\) with total
at least \(n\), form the map whose value is
\[
 (d,x_1,\ldots,x_s)\longmapsto
 d\,\gamma_{r_1}(x_1)\cdots\gamma_{r_s}(x_s).
\]
Take the sum of its images over all such tuples, including finite sums of
generators. This is precisely \(F^nD\). It is constructed from finite
products, images and coproducts, so \(g^*\) carries it to the same construction
for \(g^*D\). Exactness then gives the comparison of successive quotients.

For completeness the canonical map \(c\) is well defined before any
isomorphism is proved. The envelope's quotient by its PD ideal is \(B\), by
the universal property with target PD ideal zero. Its quotient by \(F^2\)
is \(A/I^2\): in this quotient the ideal is square zero and all higher
divided powers vanish, and \(A/I^2\) with precisely those operations has
the same universal property. Thus degree one is canonically \(M\).
The PD identities give
\(F^rF^s\subseteq F^{r+s}\) and
\(\gamma_j(F^r)\subseteq F^{rj}\), so the associated graded is a graded
PD algebra. For example, for \(a,b\in J\),
\(\gamma_j(ab)=a^j\gamma_j(b)\in F^{2j}\); addition and finite sums give
the corresponding assertion for \(J^2\). If a lift \(x\) changes by an
element of \(I^2\), the addition formula therefore changes
\(\gamma_n(u(x))\) by an element of \(F^{n+1}\).
The free graded-PD property of \(\Gamma_B(M)\) gives \(c\) and the displayed
formula. All these formulas are preserved by inverse image, proving the
last assertion.
\end{proof}

\subsection{The classical theorem and the Boolean-valued bridge}
We use the following ordinary-ring facts, at the exact scopes indicated.

First, the Tor exterior-algebra criterion together with flatness of \(I/I^2\)
is Quillen's quasiregularity criterion. It is equivalent to the shifted
cotangent complex being a flat module. Quillen's 1968 notes give the
definition in Definition~8.4 and the equivalence in Theorem~10.3
\cite{c2pd:Quillen1968}. The published-version locator is also recorded
by Bhatt--Morrow--Scholze, Remark~4.11, p.~224, citing Quillen's
Theorem~6.13 \cite{c2pd:BMS}. No noetherian hypothesis is attached to
this equivalence.

Second, Mao, Proposition 3.98, p.~718 \cite{c2pd:Mao}, proves for every quasiregular ordinary
ring-ideal pair that its classical PD envelope satisfies the canonical
graded-ring isomorphism in the theorem. The map is induced by the
divided-power operations, hence it is the map \(c\) defined above.
Its compatibility with divided powers follows from that formula; a
bijective PD-compatible map has a PD-compatible inverse.
These facts apply in arbitrary characteristic and do not assume that
\(A\) is flat over the integers.

We must justify using this ordinary-ring statement in an arbitrary topos.
It would be invalid simply to assert that a Boolean topos has enough points,
or to use arbitrary section rings in place of stalks.

Barr's Theorem 4.1, p.~275 \cite{c2pd:Barr}, supplies a complete Boolean algebra \(\mathbb B\)
and a surjective geometric morphism
\[
 p:\operatorname{Sh}(\mathbb B)\longrightarrow\mathcal E.
\]
Thus \(p^*\) is exact and conservative. The topology on \(\mathbb B\) is the
supremum topology; it is not the coherent topology of a Boolean algebra.
An atomless \(\mathbb B\) can give a topos with no ordinary points.

Fourman, \emph{Sheaf models for set theory}, Section~4, pp.~98--99
\cite{c2pd:Fourman}, describes the equivalence of
\(\operatorname{Sh}(\mathbb B)\) with the category of sets and functions
of the Boolean-valued universe, with their truth-value-one
identifications. He attributes the equivalence, in greater generality,
to unpublished work of Higgs. His Theorem~4.1 identifies the
Boolean-valued interpretation with the sheaf interpretation.
The standard transfer theorem states that each theorem of ZFC has Boolean
truth value one in that universe. An explicit modern locator is
Kusraev--Kutateladze, Section 1.1.3, p.~3; their Sections 1.1.6--1.1.7
also state mixing and the maximum principle \cite{c2pd:KK}. We use this theorem for
ordinary set-based algebra. We do not infer it from Boolean logic alone.

Here is why its algebraic interpretation is exactly the one needed.
A ring object with an included ideal and their operations corresponds,
under the equivalence, to a Boolean-valued ring with an ideal. Tensor
products, free algebras, quotients, finite complexes and homology are
specified by their algebraic universal properties and kernels/cokernels.
They therefore agree with the corresponding internal constructions.
The free simplicial resolution used in Lemma~\ref{c2pd:tor} computes the
internal Tor algebra as well as the sheaf Tor algebra. Flatness agrees
because its finite-relations criterion is the same formula in both
interpretations. The envelope's universal PD-pair property is the same
property after the equivalence, and its filtration is the explicitly
given sum of images of finite products. Hence the internal ordinary-ring
comparison is precisely the sheaf comparison, not another map defined
using an external section ring.

The internal natural-number object is the sheaf of locally varying finite
natural numbers. Each local value is a standard finite integer; the
constructions indexed by \(n\) above assemble to this object. Thus the
assertion for every degree in the ordinary theorem gives all the sheaf
degrees, with no hidden bound or nonstandard-degree assumption.
The set-theoretic use of the classical theorem concerns ordinary rings,
modules and their finite-degree constructions. Its formulation does not
require interpreting the category of all external objects as an internal
set.

\subsection{Proof of the theorem}
\begin{proof}[Proof of Theorem~\ref{c2pd:absolute-topos}]
Apply Lemmas~\ref{c2pd:algebra}--\ref{c2pd:tor} to the Boolean localization \(p\).
The pair \((p^*A,p^*I)\) has flat conormal module \(p^*M\), and its canonical
Tor map is an isomorphism. By the Boolean-valued interpretation just
established, it is internally a quasiregular ordinary ring-ideal pair.
Apply Quillen's criterion and Mao's theorem inside the Boolean-valued
universe. It follows that
\[
 \Gamma_{p^*B}^\bullet(p^*M)
 \longrightarrow \gr_F^\bullet(p^*D)
\]
is an isomorphism. By Lemma~\ref{c2pd:filtration}, this is \(p^*c\).
Conservativity of \(p^*\) proves that \(c\) is an isomorphism in \(\mathcal E\).
The compatibility with graded divided powers was established before using
conservativity, so this is an isomorphism of graded PD algebras.

We include the flatness step explicitly, using Lazard's theorem and the
finite-relation factorization method
\cite[Lemma~10.81.2, Tag~058E; Theorem~10.81.4, Tag~058G]{Stacks}.
For an ordinary ring \(R\), a flat module \(N\) is a filtered colimit
of finite free modules. The finite-relations
proof is enough here: consider the category of maps \(R^r\to N\).
Finite families have a common successor by direct sum. Two parallel maps
over \(N\) become equal after another finite free factorization, by applying
the finite-relations criterion to their finitely many differences. The
resulting category is filtered, and its colimit is \(N\); surjectivity follows
from one-element families and injectivity from the same finite-relation
factorization.
For a fixed \(n\), \(\Gamma_R^n\) commutes with filtered colimits: its
generators, relations and each equality use only finitely many elements.
Moreover \(\Gamma_R^n(R^r)\) is finite free, with the divided-power monomial
basis indexed by \(r\)-tuples of nonnegative integers of sum \(n\).
Filtered colimits of flat modules are flat, since filtered colimits are
exact and tensor products commute with them. Thus \(\Gamma_R^n(N)\) is flat.

This ordinary argument transfers in \(\operatorname{Sh}(\mathbb B)\). Consequently
\(p^*\Gamma_B^n(M)\simeq\Gamma_{p^*B}^n(p^*M)\) is flat.
Lemma~\ref{c2pd:flat} reflects flatness through the conservative \(p^*\), so
\(\Gamma_B^n(M)\) is flat. The isomorphism \(c_n\) proves flatness of
\(F^nD/F^{n+1}D\).

For a general geometric morphism \(g\), all the compatibility assertions
are already proved by the four lemmas. In particular its pulled-back pair
satisfies the same hypotheses, and the transported comparison is the
canonical comparison there. This finishes the proof.
\end{proof}

\subsection{Examples}
The following examples check the degree and filtration conventions and the role of the Tor hypothesis.

For \(A=k[x]\), \(I=(x)\), the absolute envelope is the free PD polynomial
algebra \(k\langle x\rangle\); its weight filtration has associated graded
\(\Gamma_k(k\bar x)\). The comparison sends each divided-power generator
to the generator of the same weight. This checks degree and filtration
conventions in a regular principal case over any field.

The same holds over \(R=\mathbb Z/4\mathbb Z\):
put \(A=R[x]\) and \(I=(x)\). Multiplication by \(x\) is injective, so
\(0\to A\xrightarrow{x}A\to R\to0\) is a free resolution. The canonical
Tor algebra is exterior on one generator, and the envelope is
\(R\langle x\rangle\), whose degree-\(n\) piece is free of rank one over
\(R\). This exhibits the absence of a flatness-over-\(\mathbb Z\) hypothesis.

The Tor hypothesis cannot be discarded. Take
\(A=\mathbb Q[\epsilon]/(\epsilon^2)\), \(I=(\epsilon)\), \(B=\mathbb Q\).
Then \(M\simeq\mathbb Q\) is flat. The resolution
\[
 \cdots\xrightarrow{\epsilon} A\xrightarrow{\epsilon}A
 \xrightarrow{\epsilon}A\longrightarrow B
\]
is exact, because the kernel and image of multiplication by \(\epsilon\)
are both \((\epsilon)\). After tensoring with \(B\), all differentials are
zero. Thus \(\Tor_n^A(B,B)\simeq B\) for every \(n\), whereas
\(\bigwedge_B^2M=0\). In characteristic zero the PD envelope is \(A\)
with \(\gamma_n(x)=x^n/n!\). Its second graded piece is zero, while
\(\Gamma_B^2(M)\simeq B\). The proposed comparison fails exactly where
the missing Tor hypothesis predicts.

Neither example establishes flatness of \(D\) over \(A\); that stronger
claim is not part of this theorem. No rational embedding of an arbitrary
absolute PD envelope is used. No replacement of \(\mathcal E\) by its
ordinary points, no arbitrary-section-ring computation of Tor, and no
unqualified choice principle in every Boolean topos is used.
\space
\section{Foundations, Boolean names and finite compatibility}
\label{sec:c2pdaux}
\emph{Methods: finite PD monomials, square-zero quotients, explicit Boolean names,
finite ordinary filtrations and Koszul syzygies.}

We now make the auxiliary constructions used in the absolute theorem explicit.
The ordinary comparison is the known theorem of Mao and Quillen. The Boolean
argument below also gives a direct construction of the correspondence whose
categorical form was used above; both presentations concern the same map.
Let $A$ be a commutative ring object in a Grothendieck topos and $I\subset A$
an arbitrary ideal. Put $B=A/I$ and $M=I/I^2$, and write $(D,J,\gamma)$ for
its absolute classical PD envelope. No regularity is assumed in the first
subsection. Let $F^nD=J^{[n]}$ as in the preceding section, and write
\begin{equation}\label{c2pdaux:comparison}
 c_{A,I}:\Gamma_B(M)\longrightarrow\gr_FD,
 \qquad\gamma_n(\bar x)\longmapsto\gamma_n(u(x))\bmod F^{n+1}D.
\end{equation}
The conormal identification constructing this map is proved below.
An ideal is called Quillen-quasiregular, or weakly regular in the source, when
$M$ is flat and the canonical graded-algebra map
\begin{equation}\label{c2pdaux:exterior-tor}
 \theta:\bigwedge_B^\bullet M\longrightarrow\operatorname{Tor}^A_\bullet(B,B)
\end{equation}
is an isomorphism with the degree-one sign fixed in the preceding section.

\subsection{Foundations without regularity}
We first construct the map without any regularity hypothesis.
For a PD pair $(C,J,\gamma)$ the defining identities, for
$x,y\in J$ and $a\in C$, are
\begin{align*}
 &\gamma_0(x)=1,\qquad \gamma_1(x)=x,\qquad
       \gamma_n(x)\in J\quad(n>0),\\
 &\gamma_n(x+y)=\sum_{i+j=n}\gamma_i(x)\gamma_j(y),\qquad
       \gamma_n(ax)=a^n\gamma_n(x),\\
 &\gamma_m(x)\gamma_n(x)=\binom{m+n}{m}\gamma_{m+n}(x),\\
 &\gamma_m(\gamma_n(x))
       =\frac{(mn)!}{m!(n!)^m}\gamma_{mn}(x)
       \qquad(m,n>0).
\end{align*}
The coefficient in the last line is an integer.
These are the standard integral identities
\citep[Tag~07GL]{Stacks}. In particular,
$n!\gamma_n(x)=x^n$ \citep[Tag~07GM]{Stacks}.
An ideal $K\subset J$ is \emph{PD-stable} if
$\gamma_n(K)\subset K$ for every $n>0$.

The filtration satisfies $F^rD\,F^sD\subset F^{r+s}D$ and
$\gamma_m(F^rD)\subset F^{mr}D$ for $m,r>0$. These assertions
follow by expanding sums of defining PD monomials with the
addition, scalar and iteration identities. If $z\in F^{r+1}D$
and $y\in F^rD$, then every term of
$\gamma_m(y+z)-\gamma_m(y)$ has weight at least $mr+1$.
Consequently divided powers descend to the positive ideal of
$\gr_FD$, with $\gamma_m$ multiplying weight by $m$.

\begin{proposition}[Generators, conormal identification, and surjectivity]
\label{c2pdaux:foundations}
For an arbitrary ideal $I$ of a ring object $A$, its absolute
envelope has the following properties.
\begin{enumerate}[label=(\roman*)]
\item $D$ is generated as an $A$-algebra by
$\gamma_n(u(x))$, $x\in I$, $n>0$. These elements generate its
specified ideal $J$, and $D/J=B$ canonically.
\item The structural map induces isomorphisms
\[
 A/I^2\xrightarrow{\sim}D/F^2D,
 \qquad
 M\xrightarrow{\sim}J/F^2D,
 \quad \bar x\longmapsto u(x)\bmod F^2D.
\]
\item The map $c_{A,I}$ in \eqref{c2pdaux:comparison} is a
surjective homomorphism of graded $B$-algebras.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (i) is the usual envelope construction and its universal
consequences, Stacks, Tags~07H8--07H9
\citep{Stacks}. For a ring object, construct the
presheaf of ordinary envelopes on a site and sheafify it,
together with its ideal and operations. The identities have
finitely many inputs, so sheafification preserves them and the
universal property. The ordinary generation and quotient
statements therefore give their stated local, sheaf forms.

For (ii), the ideal $I/I^2$ of $A/I^2$ has the PD structure
with $\gamma_n=0$ for $n\geq2$. The square-zero condition
verifies the identities. The envelope property supplies a PD
map $D\to A/I^2$, which kills $F^2D$. Conversely
$u(I^2)\subset J^2\subset F^2D$, so $u$ induces the displayed
map $A/I^2\to D/F^2D$. Their composite on $A/I^2$ is the
identity. On $D/F^2D$ all generators $\gamma_n(u(x))$ with
$n\geq2$ vanish, and the remaining generators are in the
image of $A$. The other composite is therefore also the
identity. Taking the ideals which are the kernels of the maps
to $B$ gives the conormal identification.

This identification and the graded PD structure construct
$c_{A,I}$ by the free divided-power algebra's universal
property. To prove (iii), expand a defining element of $F^nD$
using (i). The addition, scalar, product and iteration
identities rewrite it locally as a finite $A$-linear
combination of monomials
\[
 \prod_j\gamma_{a_j}(u(x_j)),\qquad
 a_j>0,\qquad \sum_j a_j\geq n.
\]
Indeed each argument in $J$ is a sum of multiples of the
generators in (i); expanding an operation on such a sum and
then its coefficients gives precisely these expressions.
Modulo $F^{n+1}D$, terms of weight greater than $n$ vanish.
For the terms of weight $n$, changing a coefficient by an
element of $I$ changes the expression by an element of
$F^{n+1}D$. The remaining coefficients are thus in $B$, and
each remaining monomial is the image of the corresponding
product in $\Gamma_B(M)$. This proves surjectivity in every
weight, including weight zero by (i).
\end{proof}

\begin{theorem}[The ordinary-ring input of Mao and Quillen]
\label{c2pdaux:ordinary}
Let $A\to B=A/I$ be a surjection of ordinary rings. If
$L_{B/A}[-1]$ is a flat $B$-module in degree zero, then
$c_{A,I}$ is an isomorphism. This hypothesis is equivalent
to weak regularity of $I$ in the sense of
\eqref{c2pdaux:exterior-tor}.
\end{theorem}

The first assertion is exactly Mao's Proposition~3.98, with
Definition~3.53 \citep{c2pd:Mao}. For the formulation in the
second sentence, Quillen's Theorem~10.3 identifies weak
regularity with the flatness of $I/I^2$ and the canonical
equivalence $L_{B/A}\simeq (I/I^2)[1]$
\citep{c2pd:Quillen1968}. In our cohomological convention this
complex has its module in degree $-1$. The displayed
comparison is Mao's canonical map induced by the divided
powers; it is not an unspecified isomorphism of graded
modules. These two known results supply the whole
ordinary-ring input to the argument below.

\subsection{The full inverse-image comparison}
\begin{lemma}\label{c2pdaux:inverse-envelope}
For a geometric morphism $g:\mathcal F\to\mathcal E$ and an ideal $I$ in a
commutative ring object $A$ of $\mathcal E$, geometric inverse image,
with coefficient ring $g^*A$, preserves the absolute PD pair $(D,J,\gamma)$,
the free graded algebra $\Gamma_{A/I}(I/I^2)$, every divided-power filtration
level, the graded quotients and the canonical comparison $c_{A,I}$.
\end{lemma}
\begin{proof}
Lemma~\ref{c2pd:algebra} gives the canonical envelope and free-algebra
identifications by the lifted adjunction on PD pairs. It preserves the
structural map $A\to D$, the included ideal, and every divided-power
operation. Each filtration level is the sum of the images of the maps
$(d,x_1,\ldots,x_s)\mapsto d\prod_j\gamma_{r_j}(x_j)$ with
$\sum_jr_j\geq n$. Finite products, coproducts and images commute with $g^*$;
therefore the filtration subobjects agree. Exactness gives their successive
quotients, as proved in Lemma~\ref{c2pd:filtration}. On a divided-power generator
both resulting graded maps send $\gamma_n(\bar x)$ to
$\gamma_n(u(x))\bmod F^{n+1}$. Thus the transported map is exactly the canonical
comparison. This proves all the assertions, including the identity of maps.
\end{proof}

\subsection{A direct Boolean-name construction}
\providecommand{\CtwoTruth}[1]{\left\|#1\right\|}
Barr's theorem supplies a conservative geometric inverse image from a Boolean
cover \citep[Theorem~4.1, p.~275]{c2pd:Barr}:
\begin{equation}\label{c2pdaux:boolean-localization}
 b:\operatorname{Sh}(\mathbb B)\longrightarrow\mathcal E.
\end{equation}
It preserves finite limits and all colimits. The Boolean site need not have
points. The following explicit argument retains the set-sized construction
and the flatness quantifier on every Boolean part.
For clarity, the site $\mathbb B$ has an arrow $v\to w$ when
$v\leq w$, and a family covers $w$ when its join is $w$.
Write $V^{\mathbb B}$ for the Boolean-valued universe and
$\CtwoTruth{\varphi}\in\mathbb B$ for the truth value of a formula.
We use the known transfer, maximum, mixing, and
extensional-function principles in
Avil\'es and Zapata~\citep[Theorems~1.1--1.4, Section~1]{c2pdaux:AvilesZapata}.
Transfer assigns truth value one to a theorem of ZFC.
Maximum provides a witness attaining an existential truth
value. Mixing constructs a name with prescribed values on
a Boolean partition. These principles are inputs; the
identification with the sheaf constructions needed here is
proved next.

\begin{lemma}[Explicit interpretation of the algebraic constructions]
\label{c2pdaux:boolean}
Rings, modules, ideals, and their morphisms on $\operatorname{Sh}(\mathbb B)$
correspond to their Boolean-valued counterparts. Under this
correspondence, tensor products, exactness, flatness, the Tor
algebra and its connecting map, exterior powers, free graded
divided-power algebras, absolute PD envelopes, and their PD
filtrations agree. In particular the canonical comparison
\eqref{c2pdaux:comparison} is identified with the interpretation
of the ordinary-ring comparison.
\end{lemma}

\begin{proof}
We give the correspondence, including the quantifiers
needed for flatness. All sets underlying the rings and
modules have a distinguished zero. More generally, let $X$
be a sheaf with a chosen global point $0$. Any $x\in X(v)$
extends to a global section by gluing $x$ on $v$ with $0$
on its complement $\neg v$. Put $S=X(1)$ and define
\begin{equation}\label{c2pdaux:boolean-equality}
 e_X(s,t)=\bigvee\{v\in\mathbb B:s|_v=t|_v\},
 \qquad s,t\in S.
\end{equation}
The restrictions agree on this entire join, by the sheaf
axiom. Hence $e_X(s,s)=1$, $e_X$ is symmetric, and
$e_X(s,t)\wedge e_X(t,w)\leq e_X(s,w)$.

\emph{From a sheaf to a name.}
Let $\check S$ be the canonical name of the set $S$.
Assign the truth value $e_X(s,t)$ to the relation between
$\check s$ and $\check t$. This specifies an internal
equivalence relation on $\check S$: the preceding three
identities verify its axioms, also on mixed elements by
restriction to Boolean parts. Take its named quotient
$X^\sharp$, with quotient map $q_X:\check S\to X^\sharp$.
Transfer provides this quotient. Its equality relation is
\begin{equation}\label{c2pdaux:quotient-equality}
 \CtwoTruth{q_X(\check s)=q_X(\check t)}=e_X(s,t).
\end{equation}

\emph{From a name to a sheaf.}
Let $U$ be a name with a chosen member of truth value one.
We first select a set of representatives, avoiding a
proper class of names. Regard $U$ as a Boolean-valued
function on its set of names $\operatorname{dom}(U)$.
For every function $a:\operatorname{dom}(U)\to\mathbb B$ with
pairwise disjoint values, join one, and $a(t)\leq U(t)$,
choose the canonical mixture $m_a$ of the names $t$ on
the parts $a(t)$. The mixtures have a common rank bound
depending on $U$; their collection $R_U$ is a set indexed
by a subset of $\mathbb B^{\operatorname{dom}(U)}$.
Each satisfies $\CtwoTruth{m_a\in U}=1$.

Every name $w$ with $\CtwoTruth{w\in U}=1$ is equal with
truth value one to a member of $R_U$. Indeed, the elements
$U(t)\wedge\CtwoTruth{w=t}$ cover $1$. Well-order this
set-indexed cover and replace its $i$th member $v_i$ by
\[
 v_i\wedge\neg\bigvee_{j<i}v_j.
\]
The resulting disjoint refinement still has join one.
Mixing the corresponding $t$ gives the required member.
If $\CtwoTruth{w\in U}\geq v$ only, first mix $w$ with the
chosen point on $\neg v$ to obtain a truth-one member.

Define
\[
 \mathcal D(U)(v)=R_U/\!\sim_v,
 \qquad
 w\sim_v z\quad\Longleftrightarrow\quad
 v\leq\CtwoTruth{w=z}.
\]
Restrictions reduce $v$. To glue compatible sections
on a cover of $v$, refine it to a disjoint partition,
mix their representatives on those parts and the chosen
point on $\neg v$, and replace the result by its equal
representative in $R_U$. Compatibility gives the required
restrictions. If two gluings have the same restrictions,
their equality truth value contains every member of the
cover and therefore contains $v$. This proves the sheaf
axiom. A class can consequently be denoted using any
truth-one member, with its representative in $R_U$
understood.

\emph{The constructions are inverse, including maps.}
Define
\[
 \Phi_{X,v}:X(v)\longrightarrow\mathcal D(X^\sharp)(v),
 \qquad
 x\longmapsto[q_X(\check{\widetilde x})]_v,
\]
where $\widetilde x$ is any extension to $1$.
Equation~\eqref{c2pdaux:quotient-equality} makes this
independent of the extension and injective. For
surjectivity, an element of $X^\sharp$ is internally in
the image of $q_X$. Its preimage in $\check S$ is locally
an element $\check s$, $s\in S$. Refining the resulting
Boolean cover to a partition and gluing the sections $s$
produces an $x\in X(v)$ with the prescribed image.
Thus each $\Phi_{X,v}$ is bijective, compatibly with
restriction.

A sheaf map $h:X\to Y$ satisfies
$e_X(s,t)\leq e_Y(hs,ht)$. Its map on global sections
therefore induces a named function
$h^\sharp:X^\sharp\to Y^\sharp$. Conversely, a named
function respects equality on every Boolean part and
so induces a map of descended sheaves. These operations
are inverse under $\Phi$; the chosen points were used
only for extensions, not to restrict the allowable
functions.

For the other composite, choose a representative in
$R_U$ for every element of $\mathcal D(U)(1)$.
They specify a named, internally surjective function
$\check{\mathcal D(U)(1)}\to U$. Its kernel relation
is exactly \eqref{c2pdaux:boolean-equality} for
$\mathcal D(U)$, because restrictions of two classes
agree precisely where their representatives are equal.
Taking the named quotient gives
$(\mathcal D(U))^\sharp\simeq U$. The same construction
on each Boolean part identifies all the morphisms there.

\emph{Algebra, exactness, and flatness.}
Ring and module structures, ideals, and their morphisms
are functions subject to finite equations. The preceding
correspondence therefore carries these structures in
both directions. Tensor products and sums are identified
by their universal properties against all module maps;
kernels and cokernels are identified in the same way.
This is a correspondence of sheaf modules, not a
replacement by modules over a ring of global sections.
In particular exactness corresponds.

Internal flatness implies sheaf flatness by applying
the named tensor functor to the named monomorphism
corresponding to each sheaf-module monomorphism.
Conversely, suppose a sheaf module $N$ is flat and
named data assert a module monomorphism only with
truth value $v$. Mix the two modules with the zero
module and their map with $0\to0$ on $\neg v$.
This gives a monomorphism with truth value one,
agreeing with the original data on $v$. Its descended
sheaf map stays injective after tensoring with $N$.
The original tensor map is therefore injective with
truth value at least $v$. This proves the internally
quantified flatness assertion, even when its premises
hold only on a Boolean part.

\emph{Homological and PD constructions.}
Every internal natural number is locally an ordinary
natural number, since its equalities to the names
$\check n$, $n\in\mathbf N$, have join one. Thus
natural-number-indexed operations and complexes are
identified degree by degree; locally finite operations
need not have a uniform finite bound on $1$.
An internal free resolution exists by ZFC. Its descent
is an exact flat sheaf resolution by what was just
proved. Tensor complexes and homology then identify
internal Tor with sheaf Tor. A functorial simplicial
polynomial resolution identifies the products as well:
the multiplications and finite shuffle sums are the
same after descent. The connecting map is the same
lifted-cycle construction, and exterior powers agree
through their tensor-and-relations presentation.
Hence the complete map $\theta$, with its specified
sign, is identified.

Finally, free graded PD algebras and absolute envelopes
are identified by their universal properties. All
objects and all maps quantified in those properties
correspond, including those on a Boolean part. The
PD filtration is identified because its ideals are
generated by locally finite PD monomials. Evaluating
on $\gamma_n(\bar x)$ now identifies the comparison
with exactly \eqref{c2pdaux:comparison}.
\end{proof}

\begin{proposition}[Divided powers of a flat module]
\label{c2pdaux:flat}
If $N$ is a flat module over a ring object $B$ in a
Grothendieck topos, then $\Gamma_B^n(N)$ is $B$-flat
for every $n\geq0$.
\end{proposition}

\begin{proof}
For an ordinary ring, Lazard's theorem expresses $N$
as a filtered colimit of finite free modules
\citep[Tag~058G]{Stacks}. The divided-power
algebra is defined by finitary operations and relations,
so its weight-$n$ part commutes with filtered colimits.
For a finite free module with basis $e_1,\ldots,e_r$,
the monomials
\[
 \gamma_{a_1}(e_1)\cdots\gamma_{a_r}(e_r),
 \qquad a_i\geq0,\quad \sum_i a_i=n,
\]
are its free weight-$n$ basis
\citep[Tags~07H5--07H6]{Stacks}.
The filtered colimit of these free modules is flat.

On $\operatorname{Sh}(\mathbb B)$ the same assertion follows by transfer
and Lemma~\ref{c2pdaux:boolean}.
For a general topos use \eqref{c2pdaux:boolean-localization}.
The pulled-back module is flat by
Lemma~\ref{c2pd:tor}, and divided powers
commute with inverse image by
Lemma~\ref{c2pdaux:inverse-envelope}. Flatness descends
along this conservative exact tensor functor: for any
monomorphism $P\to Q$, the kernel of
$P\otimes_B\Gamma_B^n(N)\to Q\otimes_B\Gamma_B^n(N)$
pulls back to zero. Conservativity forces the kernel
itself to be zero. Tensor is right exact, so this is
the required flatness.
\end{proof}
\space
\section{Finite detection of prescribed base powers}
\label{sec:c2pdaux:finite}
\emph{Methods: truncated monomial spanning, finite filtration induction,
Koszul boundaries and a Frobenius-semilinear square-zero model.}

A sequence $x_1,\ldots,x_r$ is Koszul-regular if its Koszul complex has zero
positive homology. Fix a PD pair $(\Lambda,H,\delta)$ and a ring map
$\lambda:\Lambda\to A$ with $\lambda(H)\subset I$. The relative classical
envelope has the extra requirement that the composite from the base preserve
all prescribed operations. Let $q:D\to D_{\rm rel}$ be the canonical map.
The coefficient ring $\Lambda$ need not have characteristic $p$.
\begin{theorem}[Finite detection of base compatibility]\label{c2pdaux:finite}
Let $A$ be an $\mathbf F_p$-algebra and $I=(x_1,\ldots,x_r)$ for a Koszul-regular sequence of length $r\ge1$. Put $N=r(p-1)$. For every PD base as above, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\gr^n(q)$ is injective for each $1\le n\le N$;
\item all positive prescribed operations agree in the absolute envelope on every local element of the base PD ideal;
\item $q$ is an isomorphism of PD pairs.
\end{enumerate}
The same holds in a Grothendieck topos if the ideal locally has such a generating sequence of length at most $r$. There is no finiteness assumption on the rings, the base ideal, or the PD envelopes.
\end{theorem}

\begin{theorem}[Sharpness in every positive characteristic]\label{c2pdaux:sharp}
Fix a prime $p$, a length $r\ge1$, and integers $1\le d_i<p$. Put $T=\mathbf F_p[e,z]/(e,z)^2$, $A=\Lambda=T[x_1,\ldots,x_r]$, $I=(x_1,\ldots,x_r)$ and $w=\prod_i x_i^{d_i}$. There is a PD structure on the ideal $H=w(e,z)$ with $H^{[p+1]}=0$ such that the relative graded algebra is the quotient of the free divided-power $T$-algebra on $x_1,\dots,x_r$ by the homogeneous ideal $(zw)$. In multidegree $\alpha\in\mathbb N^r$, the coefficient of the divided monomial in this quotient is
\[
 \begin{cases}
   T/(z),&\alpha_i\bmod p\ \ge d_i\text{ for every }i,\\
   T,&\text{otherwise},
 \end{cases}
\]
where residues lie in $\{0,\ldots,p-1\}$. The first failure has total weight $\sum_i d_i$. In particular $r(p-1)$ is the smallest bound in Theorem~\ref{c2pdaux:finite}, even under the additional hypotheses that the base map is flat, the base PD filtration is nilpotent, $A$ is Noetherian and the chosen sequence is ordinary regular.
\end{theorem}

\begin{lemma}[The relative quotient]\label{c2pdaux:relative-quotient}
The relative envelope is the quotient of the absolute envelope by the
smallest PD-stable ideal $K\subset J$ containing all discrepancies
$\gamma_n(u(\lambda(h)))-u(\lambda(\delta_n(h)))$, for local $h\in H$ and $n>0$.
Its filtration is $(F^nD+K)/K$.
\end{lemma}
\begin{proof}
A morphism from the absolute envelope to any target PD pair under $(A,I)$
preserves the base powers exactly when it kills all the displayed differences.
Its kernel intersected with $J$ is PD-stable, so this is equivalent to killing
$K$. The quotient PD structure therefore has exactly the relative universal
property. Every section of its PD ideal locally lifts to $J$, and each finite
PD monomial lifts with it. The divided-power filtration is consequently the
quotient filtration. This proves the assertions for rings and for sheaves.
\end{proof}
The ordinary nilpotent quotient used in this proof contains every possible discrepancy of base powers, even when the entire PD filtration fails to be separated.

\begin{proof}[Proof of Theorem~\ref{c2pdaux:finite}]
We give the argument for rings. Its final paragraph treats sheaves. Write $C=A/(x_1^p,\dots,x_r^p)$ and $I_C=IC$. The map $A\to D$ factors through $C$ since $x_i^p=p!\gamma_p(u(x_i))=0$ in $D$. The Koszul resolution identifies $I/I^2$ with $B^r$ via the displayed generators: its degree-one syzygies are the Koszul relations, and reduction modulo $I$ kills their coefficients. Tensoring that resolution with $B$ also identifies the exterior map with the isomorphism from the exterior algebra on these basis vectors. Thus Theorem~\ref{c2pd:absolute-topos} applies, including when a regular sequence is given in the stronger successive-injectivity sense.

The map $C\to D$ carries $I_C^n$ into $F^nD$. In $I_C^n/I_C^{n+1}$ the monomials of total degree $n$ having each exponent $\alpha_i<p$ span over $B$. Their images in $F^nD/F^{n+1}D$ are
\[
     \left(\prod_i \alpha_i!\right)\prod_i\gamma_{\alpha_i}(\bar x_i).
\]
They are unit multiples of distinct basis monomials in the free divided-power algebra. Let $V_n$ be the free $B$-module on these truncated monomials. The spanning map $V_n\twoheadrightarrow I_C^n/I_C^{n+1}$ is surjective, and its composite into $F^nD/F^{n+1}D$ is injective by the displayed basis. Hence the spanning map is also injective, and the second map is injective as well: lift any element of its kernel to $V_n$ and use injectivity of the composite. The map on each graded component of $C$ is therefore injective. Also $I_C^{N+1}=0$ since every monomial of that degree contains an $x_i^p$. Thus $C\to D$ is injective. More precisely, every nonzero $c\in I_C$ has some $1\le m\le N$ with $c\in I_C^m\setminus I_C^{m+1}$ and then has nonzero initial class in $F^mD/F^{m+1}D$.

We prove that every base compatibility relation belongs to $I_C$ inside $D$. Fix $h\in H$, and write $\lambda(h)=\sum_i a_i x_i$. Since $h^p=p!\delta_p(h)$ in $\Lambda$, its image has $p$th power zero in $A$, even if $\Lambda$ is not itself of characteristic $p$. Thus $\sum_i a_i^p x_i^p=0$. The powered sequence $(x_i^p)$ remains Koszul-regular. Indeed, omit one factor from the Koszul complex and call the remaining complex $L$. Vanishing of positive homology of the cone of $x_i:L\to L$ says that $x_i$ acts bijectively on $H_j(L)$ for $j>0$ and injectively on $H_0(L)$. The same holds for $x_i^p$. Replacing the factors one at a time proves the assertion. Every relation among the $x_i^p$ is consequently a sum of degree-one Koszul boundaries. Its coefficients lie in $(x_1^p,\ldots,x_r^p)$, so each $a_i^p$ maps to zero in $C$ and in $D$.

Expand $\gamma_n(u(\lambda(h)))$ by the addition and scalar rules. A term indexed by $\alpha$ with $\sum_i\alpha_i=n$ has coefficient $\prod_i a_i^{\alpha_i}$. If some $\alpha_i\ge p$, the term vanishes. In every surviving positive-degree term, all the divided powers are $x_i^{\alpha_i}/\alpha_i!$ and their product belongs to $I_C$. For $n>N$ no term survives. On the other hand $u(\lambda(\delta_n(h)))\in I_C$ for every $n>0$, since $\delta_n(h)\in H$. This proves the claimed containment of all differences.

If such a difference were nonzero, its initial class in some weight $1\le m\le N$ would be nonzero in $\gr^mD$ and would vanish in $\gr^mD_{\rm rel}$. Condition (i) rules this out, proving (ii). In case (ii) the absolute pair already satisfies the prescribed compatibility, so its universal property supplies an inverse to $q$. Condition (iii) implies (i) by functoriality.

For sheaves, restrict first to a chart admitting the indicated Koszul-regular generators. All statements about generating sections, spanning the graded pieces and expressing a relation by Koszul boundaries are local. Injectivity can be tested without any test by nonzero germs: descending from $I_C^{N+1}=0$, injectivity on associated graded successively gives $I_C^j\cap\ker q=0$ for all $j\ge1$, using the embeddings into the corresponding absolute graded pieces. Thus every local discrepancy vanishes. Isomorphisms of sheaves are local, which proves the stated bounded-length result.
\end{proof}

\subsection{An alternative filtered calculation}
A second argument identifies the truncated graded ring directly. Koszul regularity
gives $\gr_I A=B[X_1,\ldots,X_r]$ on the conormal basis
\citep[Tag~062I]{Stacks}. If a filtered ring $R$ has $x\in G^dR$ with
non-zero-divisor initial form, then for every $n\ge d$,
\[
 (x)\cap G^nR=xG^{n-d}R.
\]
Indeed, if $xa\in G^nR$ but $a\notin G^{n-d}R$, there is a largest
$j<n-d$ with $a\in G^jR$. Its nonzero initial class remains nonzero after
multiplication by the initial form of $x$. This places a nonzero initial class
of $xa$ in degree $j+d<n$, a contradiction. Elements lying in every filtration
level already belong to $G^{n-d}R$, so separatedness is not needed.
It follows that the associated graded of $R/(x)$ is the quotient of the
associated graded by the initial form. Applying this successively to the
regular initial forms $X_1^p,\ldots,X_r^p$ gives
\[
 \gr_{I_C}C=B[X_1,\ldots,X_r]/(X_1^p,\ldots,X_r^p).
\]
The factorial basis comparison then proves the same finite embedding into
$D$. The direct spanning proof above avoids this extra filtered-ring input;
both arguments use a finite filtration on $C$, not separation of the full
PD envelope.

\subsection{Every part of the sharp example}
\begin{proof}[Proof of Theorem~\ref{c2pdaux:sharp}]
Set $P=\mathbf F_p[x_1,\dots,x_r]$. Every member of $H$ has a unique expression $w(ef+zg)$ with $f,g\in P$, since $A=P\oplus eP\oplus zP$ as a $P$-module. Define
\[
 \delta_1(y)=y,\quad \delta_0(y)=1,\quad
 \delta_p(w(ef+zg))=wz f^p,\qquad \delta_n(y)=0\quad(n>1,\ n\ne p).
\]
The ideal $H$ has square zero, so the addition rules for positive indices reduce to additivity, which holds for $\delta_p$ by Frobenius. Scalars act on $H$ through $P$ and $\delta_p$ is Frobenius-semilinear, giving the scalar rule. In products of two positive powers the left side is zero. The only possibly nonzero right side with both indices positive has sum $p$, whose internal binomial coefficients vanish in characteristic $p$. When both indices exceed one, their product cannot be $p$; the iteration rule then reduces to the vanishing of $\delta_p\delta_p$, true because the image has no $e$-coefficient. These are all PD identities. The only nonzero operations of positive weight greater than one have weight $p$, and products of two positive powers vanish, so $H^{[p+1]}=0$.

The variables form a regular sequence over $T$ by successively taking polynomial quotients. Their absolute envelope is the free PD polynomial algebra $T\langle x_1,\ldots,x_r\rangle$ by its universal property \citep[Tag 07H5]{Stacks}. We use the same letters for the degree-one generators in the envelope. Its graded basis consists of $x^{[\alpha]}=\prod_i\gamma_{\alpha_i}(x_i)$. For $y=w(ef+zg)$, the scalar $ef+zg$ has square zero and $w$ lies in the PD ideal. Hence $\gamma_n(y)=(ef+zg)^n\gamma_n(w)=0$ for $n\ge2$. The prescribed value at $we$ in degree $p$ has image $wz$; the prescribed values on all of $H$ are multiples of it. The ordinary ideal $(zw)$ is PD-stable, since $\gamma_n(czw)=(cz)^n\gamma_n(w)=0$ for $n\ge2$. The relative quotient is exactly the quotient by this one homogeneous ideal. Each $F^n$ in the free PD algebra consists of the sum of the components of total weight at least $n$, by the PD identities and the displayed basis. The relative associated graded therefore has the same homogeneous quotient presentation.

In a multidegree $\alpha$ with $\alpha_i\ge d_i$ for all $i$, its kernel coefficient is generated by
\[
 z\prod_i \alpha_i(\alpha_i-1)\cdots(\alpha_i-d_i+1),
\]
by multiplying $zw$ by $x^{[\alpha-d]}$. If any $\alpha_i<d_i$ there is no term in that multidegree. Since $1\le d_i<p$, the product is nonzero in $\mathbf F_p$ exactly when all residues $\alpha_i\bmod p$ are at least $d_i$. The kernel is then $(z)$, otherwise zero. The earliest such multidegree is $(d_i)$, and $(z)\ne0$ in $T$. This gives all the asserted sharpness and flatness statements.
\end{proof}

\begin{theorem}[The complete relative compatibility ideal]\label{c5agbasic32:653}
Let \(I\subset A\) be an arbitrary ideal of a commutative ring object in a Grothendieck topos, put \(B=A/I\), \(M=I/I^2\), and let \(u:(A,I)\to(D,J,\gamma)\) be its absolute divided-power envelope with the filtration of Proposition~\ref{c2pdaux:foundations}. Let \((\Lambda,H,\delta)\) be a divided-power base, and let \(\lambda:\Lambda\to A\) satisfy \(\lambda(H)\subset I\). Let \(K\subset J\) be the smallest ideal stable under all positive divided powers containing every local section
\[
 r_{h,n}=\gamma_n(u(\lambda(h)))-u(\lambda(\delta_n(h))),
 \qquad h\in H,\quad n>0.
\]
Then the relative envelope is \((D/K,J/K)\), its filtration is
\(F^nD_{\mathrm{rel}}=(F^nD+K)/K\), and its canonical graded comparison \(c_{\mathrm{rel}}\) is surjective. If \(I\) is weakly regular, then under the absolute comparison isomorphism its kernel is the complete filtered initial ideal
\[
 \operatorname{in}_F(K)=\bigoplus_{n\ge0}
 \frac{(K\cap F^nD)+F^{n+1}D}{F^{n+1}D}.
\]
Consequently \(c_{\mathrm{rel}}\) is an isomorphism precisely when
\(K\subset\bigcap_{n\ge1}F^nD\); separatedness is not assumed. For every \(I\), both envelopes after tensoring over \(\mathbb Z\) with \(\mathbb Q\) identify with \(A_{\mathbb Q}\), with ideal \(I_{\mathbb Q}\) and divided powers \(y^n/n!\). Under weak regularity, \(c_{\mathrm{rel}}\otimes\mathbb Q\) is an isomorphism.
\end{theorem}
\begin{proof}
The divided-power-stable ideal generated by the displayed sections exists as the intersection of all such ideals in \(J\), or by successive closure under addition, multiplication by \(D\), and positive divided powers. An ideal \(K\subset J\) permits the operations to descend to \(J/K\) exactly when it is stable under those operations: expansion of \(\gamma_n(x+k)\) shows independence of the representative. These are the quotient and closure criteria of Tags 07H2--07H3 \cite{Stacks}.

A map from the absolute envelope to a divided-power pair over the prescribed base is compatible with that base exactly when it kills all \(r_{h,n}\). Its kernel on \(J\) is divided-power-stable, so this is equivalent to killing \(K\). The quotient therefore has the relative universal property. Its divided-power monomials are exactly the images of the absolute monomials. This gives the asserted filtration formula as equality of subobjects. Proposition~\ref{c2pdaux:foundations} and the surjectivity of each filtered quotient give surjectivity of \(c_{\mathrm{rel}}\).

For clarity, the degree-\(n\) kernel of
\(F^nD/F^{n+1}D\to (F^nD+K)/(F^{n+1}D+K)\) is
\[
 \frac{F^nD\cap(F^{n+1}D+K)}{F^{n+1}D}
 =\frac{F^{n+1}D+(F^nD\cap K)}{F^{n+1}D}.
\]
This is the modular identity for submodules, valid for sheaves as well. Under weak regularity, the absolute-topos comparison of Section~\ref{sec:c2pd:absolute-topos} identifies the source with \(\Gamma_B(M)\), proving the full kernel formula. That existing theorem is used with its exact arbitrary-topos hypotheses, not replaced by a claim about associated graded generators alone.

Since \(K\subset J=F^1D\), vanishing of every displayed kernel implies inductively
\(K\subset F^nD\) for every \(n\ge1\): if \(K\subset F^nD\), zero degree-\(n\) kernel forces \(K\subset F^{n+1}D\). Conversely, containment in all filtration terms makes every such kernel zero. This proves the equivalence without discarding a possibly nonzero intersection.

Finally localization at the nonzero integers commutes with the universal construction. Explicitly, maps from \(D\otimes\mathbb Q\) into a rational divided-power pair correspond to maps from \((A,I)\) into that pair, equivalently from \((A_{\mathbb Q},I_{\mathbb Q})\); the same argument applies with base compatibility. In a rational algebra the identity \(n!\gamma_n(y)=y^n\) forces the unique operations \(y^n/n!\) on every ideal. They already exist on \(I_{\mathbb Q}\), and every map of rational ring--ideal pairs preserves them. All prescribed base operations become these same operations, since their factorial identities remain true after mapping into a rational ring. Thus both rational envelopes are \(A_{\mathbb Q}\), and the rational image of \(K\) is zero.

Localization is exact and preserves the images and finite products defining each filtration term, hence the associated graded and the free graded divided-power construction. Under weak regularity, tensor the absolute comparison isomorphism with \(\mathbb Q\). The quotient map has now become the identity, so its relative comparison is an isomorphism as claimed.
\end{proof}
\paragraph{Sources.}
The quotient and closure arguments are those of Tags 07H2--07H3, and the base-change argument that of Tag 07HD \cite{Stacks}; the localization argument above uses only universal properties. The absolute-topos comparison of Section~\ref{sec:c2pd:absolute-topos} is used as proved there; the relative ideal, its whole filtered initial ideal and the nonseparatedness qualification are supplied here.

\begin{proposition}[Absolute envelopes need not be flat over the ambient ring]\label{c5agbasic32:661}
Let \(p\) be a prime. For \(A=\mathbb F_p[x]\), \(I=(x)\), the absolute envelope is \(\mathbb F_p\langle t\rangle\), with \(x\mapsto t^{[1]}\). Its nonzero element \(t^{[p-1]}\) is killed by \(x\), so it is not flat over \(A\).

For \(A=\mathbb Z_{(p)}\), \(I=(p)\), let \(u:(A,I)\to(D,J,\gamma)\) be the absolute envelope. Then
\[
 z=p^{p-1}-(p-1)!\gamma_p(u(p))\ne0,
 \qquad pz=0.
\]
Thus characteristic zero and torsion-freeness of \(A\) do not imply ambient flatness of its absolute divided-power envelope. Both ideals in these examples are principal regular ideals with free conormal module.
\end{proposition}
\begin{proof}
The free divided-power polynomial algebra has underlying module
\[
 \mathbb F_p\langle t\rangle=\bigoplus_{n\ge0}\mathbb F_p t^{[n]},
 \qquad
 t^{[a]}t^{[b]}=\binom{a+b}{a}t^{[a+b]}.
\]
Its universal property identifies it with the absolute envelope of \((\mathbb F_p[x],(x))\): a map from that pair amounts to choosing the image of \(x\) in the target divided-power ideal \cite[Tag 07H5]{Stacks}. The basis element \(t^{[p-1]}\) is nonzero, while
\(x t^{[p-1]}=p t^{[p]}=0\). Multiplication by \(x\) is injective on \(A\); tensoring that injection with its envelope is not injective. The envelope is therefore not \(A\)-flat.

For the second example we give an elementary nonzero detector. Put
\[
 R=\mathbb Z/p^p\mathbb Z,\qquad L=pR,
 \qquad \epsilon_n(y)=
 \begin{cases}y^n/n!&1\le n<p,\\0&n\ge p.\end{cases}
\]
Together with \(\epsilon_0=1\), these are divided powers on \(L\). Here \(n!\) is a unit for \(n<p\), and \(L^p=0\). For addition, if \(n<p\), the binomial identity proves the axiom; if \(n\ge p\), every nonzero candidate term has total \(L\)-degree \(n\) and is zero. Homogeneity is immediate. The multiplication identity is the usual factorial identity when the total index is less than \(p\); at greater total index both sides vanish, either by a zero prescribed operation or by \(L^p=0\). For composition, if either index is at least \(p\), the two sides vanish. If both indices are less than \(p\), all their factorial denominators are units: the factorial identity applies when their product is less than \(p\), and otherwise the iterated operation has \(L\)-degree at least \(p\), so both sides are zero. Finally \(\epsilon_1\) is the identity. This verifies every divided-power axiom.

The structural map \(\mathbb Z_{(p)}\to R\) carries \((p)\) into \(L\), so universality gives a divided-power map \(D\to R\). It sends
\[
 z=p^{p-1}-(p-1)!\gamma_p(u(p))
 \quad\hbox{to}\quad p^{p-1}\ne0\text{ in }R.
\]
Thus \(z\ne0\) directly, including for \(p=2\). In \(D\), the identity \((u(p))^p=p!\gamma_p(u(p))\) gives \(pz=0\). Multiplication by \(p\) is injective on the original ring \(\mathbb Z_{(p)}\); after tensoring with \(D\), it kills the nonzero \(z\). Hence \(D\) is not flat. Finally, the generators \(x\) and \(p\) are non-zero-divisors in their respective rings, and their conormal modules have rank one over the quotients.
\end{proof}
\paragraph{Sources.}
The free divided-power multiplication and factorial identities are in Tags 07H5 and 07GM \cite{Stacks}; the Quillen--Mao comparison gives another, associated-graded proof of nonzero detection: the weight-\(p-1\) initial class of \(z\) is \((p-1)!\gamma_{p-1}(\bar p)\ne0\). Lau's Proposition A.1 \cite[Appendix, Proposition A.1]{C5B32Lau2014} concerns a regular immersion between two schemes both flat over a third base. Taking that third base to be the ambient scheme would require flatness of the closed subscheme over it, which fails in these examples. Accordingly there is no contradiction with Lau's theorem and no claim that its ambient-flatness conclusion holds without its two flatness assumptions.

\begin{proposition}[Finite quotients and coherent derived completion]\label{c5agbasic32:662}
Let \((C,F)\to(E,G)\) be a morphism of nonnegatively indexed decreasing filtered complexes of modules over one fixed sheaf of rings in one Grothendieck topos. Work in the usual stable enhancement of the derived category, and assume \(F^0C=C\), \(G^0E=E\). Write
\[
 Q_n=C/F^n:=\operatorname{cofib}(F^nC\to C),
 \quad R_n=E/G^n:=\operatorname{cofib}(G^nE\to E),
\]
\[
 \operatorname{gr}_F^nC=\operatorname{cofib}(F^{n+1}C\to F^nC),
 \quad\operatorname{gr}_G^nE=\operatorname{cofib}(G^{n+1}E\to G^nE).
\]
If every induced map \(\operatorname{gr}_F^nC\to\operatorname{gr}_G^nE\) is an equivalence for \(n\ge0\), then
\[
 Q_n\xrightarrow{\sim}R_n\quad(n\ge1),
 \qquad
 \mathbf R\!\varprojlim_nQ_n\xrightarrow{\sim}
 \mathbf R\!\varprojlim_nR_n.
\]
The limits are taken on the coherent quotient towers.
\end{proposition}
\begin{proof}
The normalization in degree zero gives \(Q_0=R_0=0\). For each \(n\ge0\), the composable maps \(F^{n+1}C\to F^nC\to C\) give the cofiber sequence
\[
 \operatorname{gr}_F^nC\longrightarrow Q_{n+1}\longrightarrow Q_n.
\]
It is functorial in the original filtered complex; in particular the given map to \((E,G)\) yields a morphism to the analogous cofiber sequence for \(E\). If \(Q_n\to R_n\) is an equivalence, then the hypothesis on the first term and the two-out-of-three property for a morphism of cofiber sequences imply that \(Q_{n+1}\to R_{n+1}\) is an equivalence. Induction proves every finite-stage assertion.

The quotient construction is performed in the stable enhancement. Its transition maps and their coherences come from the original filtration, and the maps \(Q_n\to R_n\) form one natural transformation of inverse diagrams. Equivalences in the functor category are tested objectwise, so this natural transformation is an equivalence of towers. The derived-limit functor sends an equivalence of diagrams to an equivalence of their limits, proving the last assertion.

No separatedness or completeness assertion about \(C\) or \(E\) is used. In particular, the statement does not infer that the original uncompleted objects are equivalent.
\end{proof}
\paragraph{Sources.}
The stable filtered-object formalism is that of Gwilliam and Pavlov, especially Lemma 2.9, Proposition 2.14 and Lemma 2.15 \cite{C5B32GwilliamPavlov2018}. The finite cofiber induction and the coherent-diagram argument are given here in full; the existence of the usual stable derived enhancement and of its inverse limits is assumed.
\space

\section{Two point-free proofs of finite detection}
\label{sec:c2pdpf:finite}

All rings in this section are commutative with identity, and all topoi
are Grothendieck topoi.  Divided powers are classical integral divided
powers.  The prescribed base ring need not have characteristic~$p$.

\paragraph{Dependency scope.}
We use the absolute point-free comparison for a
Quillen-quasiregular ideal: if $B=A/I$, the conormal $I/I^2$ is
$B$-flat, and the canonical map
\[
 \bigwedge_B^\bullet(I/I^2)\longrightarrow
               \operatorname{Tor}^A_\bullet(B,B)
\]
is an isomorphism, then the canonical map
\[
 \Gamma_B(I/I^2)\longrightarrow
             \operatorname{gr}_F D_A(I)
\]
is an isomorphism.  This is Theorem~\ref{c2pd:absolute-topos}, with its full arbitrary-topos scope.  The second,
independent proof below also uses the finite-detection theorem for
ordinary rings with exactly the hypotheses of
Theorem~\ref{c2pdaux:finite}.  The first proof supplies the finite
detection argument directly and therefore needs only the absolute
comparison.  Both inputs have the hypotheses just stated.

The following two arguments prove Theorem~\ref{c2pdaux:finite} on an arbitrary Grothendieck topos.

\subsection{Geometric compatibility and the Koszul input}

\begin{lemma}[Inverse image and the PD constructions]
\label{lem:c2pdpf:inverse}
If $f:\mathcal F\to\mathcal E$ is a geometric morphism, inverse image
commutes canonically with absolute and prescribed-base PD envelopes,
their PD filtrations, and their associated graded maps.  It also
preserves finite Koszul complexes and their exactness.
\end{lemma}

\begin{proof}
Let $\operatorname{Pair}(\mathcal E)$ be the category of ring objects
with an ideal subobject, and let $\operatorname{PD}(\mathcal E)$ be
the category of PD pairs.  Both $f^*$ and $f_*$ preserve finite
products and monomorphisms.  Rings, ideal sorts with their additive
structure and scalar action, and their divided powers are specified
by operations on finite products, equations, and the monomorphism
of the ideal sort into the ring sort.  Thus both functors carry these
structures to the corresponding structures in the other topos.

The underlying adjunction restricts to maps of pairs and maps of PD
pairs.  Indeed a morphism is a map on each sort commuting with every
operation, the ideal inclusion, and every divided power.  Transposing
each component transposes exactly these commutative diagrams, by
naturality of the adjunction and its compatibility with finite
products.  Consequently, for a PD pair $Y$ in $\mathcal F$,
\begin{align*}
 \operatorname{Hom}_{\operatorname{PD}(\mathcal F)}(f^*D_A(I),Y)
 &\cong\operatorname{Hom}_{\operatorname{PD}(\mathcal E)}
                 (D_A(I),f_*Y)\\
 &\cong\operatorname{Hom}_{\operatorname{Pair}(\mathcal E)}
                 ((A,I),f_*U Y)\\
 &\cong\operatorname{Hom}_{\operatorname{Pair}(\mathcal F)}
                 ((f^*A,f^*I),U Y).
\end{align*}
Here $U$ forgets the divided powers.  Yoneda identifies $f^*D_A(I)$
with $D_{f^*A}(f^*I)$, including its universal map and PD ideal.
Requiring all maps to lie over the prescribed base gives the same
argument for the relative envelope: the map from $f^*(\Lambda,H,\delta)$
transposes to a map from $(\Lambda,H,\delta)$ to $f_*Y$.

For a PD ideal $K$ in $R$, its level $K^{[n]}$ is the image in $R$ of
the coproduct of the finite-expression maps
\[
 (c_\ell,z_{\ell,j})\longmapsto
       \sum_\ell c_\ell\prod_j\eta_{k_{\ell,j}}(z_{\ell,j}),
 \qquad z_{\ell,j}\in K,
 \qquad\sum_j k_{\ell,j}\geq n.
\]
The coproduct ranges over all finite arrays of positive integers
$k_{\ell,j}$; empty sums include zero.  This image is precisely the
generated ideal.  Inverse image preserves the coproducts, finite
products, images and quotient module objects in this description.
It therefore preserves the filtration and associated graded.
Koszul complexes use finite algebraic operations; exactness uses
kernels and images.  These are preserved as well.

This is geometric inverse image to the pulled-back coefficient ring.
It makes no assertion about an arbitrary nonflat scalar extension.
\end{proof}

\begin{lemma}[The exact Quillen hypothesis from Koszul regularity]
\label{lem:c2pdpf:koszul}
Suppose locally $I=(x_1,\ldots,x_s)$ is Koszul regular, and set
$B=A/I$.  Then $I/I^2\cong B^s$ on the indicated basis and the
canonical exterior-to-Tor map is an isomorphism.  In particular
\[
 \operatorname{gr}_F D_A(I)\cong\Gamma_B(B^s)
\]
canonically by the absolute comparison.  In weight~$n$ the
basis consists of the divided monomials indexed by
$\alpha\in\mathbf N^s$, $|\alpha|=n$.
\end{lemma}

\begin{proof}
The augmented Koszul complex is a flat resolution of $B$, since its
terms are finite free, its positive homology is zero, and its
zeroth homology is $B$.  The map $B^s\to I/I^2$ given by the
$x_i$ is surjective.  If locally $\sum_i a_i x_i\in I^2$, a local
finite expression for this element of $I^2$ writes it as
$\sum_i b_i x_i$ with $b_i\in I$.  The vector $(a_i-b_i)$ is a
degree-one Koszul cycle.  Locally it is a boundary.  Every coordinate
of such a boundary belongs to $I$, so every $a_i$ belongs to $I$.
This proves injectivity.

Tensoring the Koszul resolution with $B$ kills its differential and
gives $\bigwedge_B(B^s)$.  Its differential graded multiplication
identifies the product on Tor, and its degree-one generators identify
the canonical conormal-to-Tor map.  Thus the identification is the
canonical exterior-to-Tor isomorphism.  The conormal is free, hence
flat.  The point-free comparison now applies and has the
displayed basis.  Every lifting assertion here is local; exactness
of arbitrary section complexes was not used.
\end{proof}

\subsection{Direct local proof by a finite filtration}
\label{subsec:c2pdpf:direct}

We first use a finite filtration on a truncated ordinary ring.

\begin{proof}[Direct proof of Theorem~\ref{c2pdaux:finite}]
By Lemma~\ref{lem:c2pdpf:inverse}, restrict to a covering slice on
which $I=(x_1,\ldots,x_s)$ with $s\leq r$.  If $s=0$, the absolute
envelope is $(A,0)$ and every image of an element of $H$, including
each $\delta_m(h)$, is zero; all the conclusions follow.  Hence
assume $s\geq1$.  Put
\[
 C=A/(x_1^p,\ldots,x_s^p),\qquad I_C=IC,\qquad N_s=s(p-1)\leq N.
\]
The structural map $A\to D$ factors through $C$, since
$u(x_i)^p=p!\gamma_p(u(x_i))=0$.  Moreover
$I_C^{N_s+1}=0$: each ordinary monomial of that degree has some
exponent at least $p$.

For each $n$, the monomials $x^\alpha$ with $|\alpha|=n$ and
$0\leq\alpha_i<p$ span $I_C^n/I_C^{n+1}$ over $B=A/I$.
Their images in $F^nD/F^{n+1}D$ are
\[
    \left(\prod_i\alpha_i!\right)
           \prod_i\gamma_{\alpha_i}(\bar x_i).
\]
By Lemma~\ref{lem:c2pdpf:koszul} these are unit multiples of
distinct basis elements of the free divided-power algebra.  More
formally, the finite free $B$-module on these monomials surjects onto
$I_C^n/I_C^{n+1}$, and its composite to $\operatorname{gr}_F^nD$
is a monomorphism.  The surjection is therefore an isomorphism,
and the induced map
\[
 I_C^n/I_C^{n+1}\longrightarrow F^nD/F^{n+1}D
 \tag{*}
\]
is a monomorphism.  This proves the sheaf statement directly,
without testing nonzero elements at germs.  In degree zero the map
is the identity of $B$.  The finite filtration then also shows
$C\to D$ is a monomorphism.

We next show that every discrepancy lies in the image of $I_C$.
Fix locally $h\in H$ and write $\lambda(h)=\sum_i a_ix_i$.
The identity $h^p=p!\delta_p(h)$ in $\Lambda$ implies
\[
             \sum_i a_i^p x_i^p=\lambda(h)^p=0
             \quad\text{in }A,
\]
because $A$ has characteristic~$p$.  This uses no characteristic
assumption on $\Lambda$.

The powered sequence $(x_1^p,\ldots,x_s^p)$ is still Koszul
regular, including in the sheaf sense.  To prove this, omit one
Koszul factor and call the remaining complex $L$.  The full complex
is the cone of multiplication by $x_i$ on $L$, with the usual
homological indexing.  Its vanishing positive homology says that
$x_i$ acts bijectively on $H_j(L)$ for $j>0$ and injectively on
$H_0(L)$.  The same is true of $x_i^p$.  The cone of multiplication
by $x_i^p$ therefore again has zero positive homology.  Replace the
factors one at a time to obtain the assertion.

It follows that $(a_i^p)$ is locally a degree-one Koszul boundary
for the powered sequence.  Every coordinate of such a boundary
lies in $(x_1^p,\ldots,x_s^p)$, so $a_i^p=0$ in $C$, and hence
in $D$.  Expand by the addition and scalar identities:
\[
 \gamma_m\!\left(u\!\left(\sum_i a_ix_i\right)\right)
   =\sum_{|\alpha|=m}\prod_i u(a_i)^{\alpha_i}
                                     \gamma_{\alpha_i}(u x_i).
\]
If some $\alpha_i\geq p$ its coefficient is zero.  Otherwise all
$\alpha_i!$ are units and the term is the image of
$\prod_i(a_ix_i)^{\alpha_i}/\alpha_i!$ in $C$.  For $m>0$ it
belongs to $I_C$; for $m>N_s$ no term survives.  The other part
$u\lambda(\delta_m(h))$ also comes from $I_C$, since
$\delta_m(h)\in H$.  Thus every discrepancy is the image of a
local section of $I_C$.

Assume (i).  Composing (*) with $\operatorname{gr}_F^n(q)$ gives a
monomorphism into $\operatorname{gr}_F^nD_{\mathrm{rel}}$ for
$1\leq n\leq N_s$.  Define subobjects
\[
 Z_j=I_C^j\cap\ker(C\longrightarrow D_{\mathrm{rel}}).
\]
The monomorphism in degree~$j$ implies $Z_j\subset I_C^{j+1}$,
so $Z_j=Z_{j+1}$.  Since $I_C^{N_s+1}=0$, descending induction
gives $Z_1=0$.  A lifted discrepancy belongs to $Z_1$, because
its image is zero in the relative envelope.  It therefore vanishes,
proving (ii) locally and then globally on the covering.

If (ii) holds, the absolute envelope already satisfies the relative
base compatibility.  Relative initiality gives $a:D_{\mathrm{rel}}
\to D$.  Absolute initiality makes $aq=1$, and relative initiality
makes $qa=1$.  Thus (iii) holds.  An isomorphism of PD pairs
preserves the filtration and gives (i).  This finishes the proof.
\end{proof}

\subsection{Independent proof by a coherent classifying topos}
\label{subsec:c2pdpf:transfer}

This second proof uses ordinary-ring finite detection and the absolute point-free comparison.  Its additional general input is the coherent
classifying-topos theorem and Deligne's enough-points theorem for
that auxiliary coherent topos.

\paragraph{The coherent theory.}
Fix $p,r,s$ with $1\leq s\leq r$ and $N=r(p-1)$.
Consider the many-sorted theory $T_s$ with the following data:
\begin{itemize}
\item a commutative $\mathbf F_p$-ring $A$ and constants
      $x_1,\ldots,x_s$;
\item a PD pair $(\Lambda,H,\delta)$ and a ring map
      $\lambda:\Lambda\to A$;
\item a PD pair $(R,K,\eta)$, a ring map $v:A\to R$, constants
      $t_i\in K$ with image $v(x_i)$, and a PD-pair map
      $(\Lambda,H,\delta)\to(R,K,\eta)$ over $v\lambda$.
\end{itemize}
The ideal sorts are additive groups with scalar actions and monic
maps into the ring sorts.  Monicity is the sequent that equality of
images implies equality of elements.  Ring, ideal and PD identities
are finite equations.  There is one divided-power operation symbol
for each positive integer, so the signature is a set; it need not
be finite.

Impose Koszul exactness on the marked sequence.  For each
$1\leq k\leq s$, this is the sequent saying that a finite vector
$z$ satisfying $d_kz=0$ locally has a finite vector preimage under
$d_{k+1}$; in top degree the conclusion is $z=0$.  Each coordinate
formula is finite.  Also impose
\[
 \forall h\in H\quad\exists b_1,\ldots,b_s\in A\quad
           \lambda(h)=\sum_i b_i x_i.
 \tag{**}
\]
This notation denotes the coherent sequent with $h$ as a free
variable and an existential conclusion.  It says exactly
$\lambda(H)\subset (x_1,\ldots,x_s)$ internally.

For each $1\leq n\leq N$ add the following axiom scheme.
For every fixed finite array of positive integers $k_{\ell,j}$
with $\sum_jk_{\ell,j}\geq n+1$ in every row, impose
\begin{align*}
 &\sum_{|\alpha|=n}v(a_\alpha)
                 \prod_i\eta_{\alpha_i}(t_i)
       =\sum_{\ell=1}^{m}c_\ell
                 \prod_j\eta_{k_{\ell,j}}(z_{\ell,j})\\
 &\hspace{15mm}\Longrightarrow\quad
   \exists(b_{\alpha,i})\quad
   \bigwedge_{|\alpha|=n}
       \left(a_\alpha=\sum_i b_{\alpha,i}x_i\right).
 \tag{***}
\end{align*}
Here $a_\alpha,b_{\alpha,i}\in A$, $c_\ell\in R$,
$z_{\ell,j}\in K$, and every equality on the first line is in
$R$.  We interpret $\eta_0(t_i)$ as $1$ and allow the empty
right-hand sum.  For fixed $n$ the set $\{|\alpha|=n\}$ is
finite.  Each fixed array supplies a finite context and finite
existential conclusion.  There are only a set of such arrays.
Thus $T_s$ is a coherent theory: it has a set of finitary axioms,
not an infinite disjunction within an axiom.

\paragraph{What the scheme says in a topos model.}
Put $B=A/(x_1,\ldots,x_s)$.  The source of the canonical map
\[
 \Gamma_B^n(B^s)\longrightarrow K^{[n]}/K^{[n+1]}
 \tag{\ensuremath{\dagger}}
\]
has the finite basis indexed by $|\alpha|=n$.  The map is well
defined because a coefficient in $(x)$ times a weight-$n$
monomial has weight at least $n+1$.  If a local source element
maps to zero, lift its finitely many coefficients locally to $A$.
Its image lies in $K^{[n+1]}$ and therefore locally has one of
the finite expressions on the right of (***), by the image
description in Lemma~\ref{lem:c2pdpf:inverse}.  That instance of
(***) makes every coefficient belong to $(x)$, proving the source
element zero.  Conversely, monicity of (\ensuremath{\dagger}) makes every
coefficient in an instance of (***) zero modulo $(x)$.  Local
ideal-membership lifts, after a finite refinement, provide all
the finitely many $b_{\alpha,i}$.  Thus (***) is exactly monicity
of (\ensuremath{\dagger}) in the specified degrees.

\paragraph{Every Set model.}
Let the data form a $T_s$-model in Sets and put $I=(x)$.
The structural axioms make $I$ Koszul regular and
$\lambda(H)\subset I$.  The absolute envelope $D_A(I)$ maps to
$R$, and the given PD base map makes this factor through
$D_{A,\delta}(I)$.  Lemma~\ref{lem:c2pdpf:koszul} and (***) show
that the composite map on associated graded is injective for
$1\leq n\leq N$.  The first factor
\[
 \operatorname{gr}^nD_A(I)\longrightarrow
                     \operatorname{gr}^nD_{A,\delta}(I)
\]
is therefore injective.  The ordinary-ring finite-detection
theorem gives
\[
        \gamma_m(u\lambda(h))=u\lambda(\delta_m(h))
        \quad(m>0, h\in H)
 \tag{\ensuremath{\ddagger}}
\]
in the ordinary absolute envelope.  The length bound is $s\leq r$,
and the prescribed base is arbitrary, exactly as required.

\paragraph{The universal coherent topos.}
Let $\mathcal C_s$ be the coherent syntactic category of $T_s$,
with its coherent topology $J_s$.  It is a small category with
finite limits.  Its covering sieves contain finite covering
families.  The classifying topos
\[
                 \mathcal E_s=\operatorname{Sh}(\mathcal C_s,J_s)
\]
has a universal model $U_s$, and every $T_s$-model $M$ in a
Grothendieck topos $\mathcal F$ is, up to its natural isomorphism,
$f_M^*U_s$ for a geometric morphism $f_M:\mathcal F\to\mathcal E_s$.
These are the coherent syntactic-site and classifying-model
statements in Caramello's \emph{Lectures 21 and 22: Classifying
toposes}, printed slides 9--14.

The site has finite limits and every covering refines to a finite
covering.  Stacks Proposition 7.39.3, tag~00YQ (Deligne's theorem),
therefore shows that $\mathcal E_s$ has enough points.  This is
the only topos to which enough points is applied.

Construct the absolute envelope $D_s$ of the universal pair.
For every $m>0$ it has two arrows
\[
  a_m,b_m:H_s\rightrightarrows D_s,
  \quad a_m(h)=\gamma_m(u\lambda h),
  \quad b_m(h)=u\lambda(\delta_m h).
\]
Every point $t:\operatorname{Sets}\to\mathcal E_s$ pulls the
universal model back to a Set model.  By
Lemma~\ref{lem:c2pdpf:inverse}, $t^*D_s$ is its ordinary absolute
envelope, so (\ensuremath{\ddagger}) gives $t^*a_m=t^*b_m$.
Apply the conservative point family to the equalizer of $a_m,b_m$.
Its inverse image at every point is the whole $t^*H_s$, hence the
equalizer is $H_s$ and $a_m=b_m$.

\paragraph{Pulling back the conclusion.}
Return to the original topos under condition (i) of
Theorem~\ref{c2pdaux:finite}.  On a covering slice with marked
Koszul generators, take
\[
       R=D_{\mathrm{rel}},\qquad K=J_{\mathrm{rel}},
       \qquad v:A\longrightarrow D_{\mathrm{rel}}.
\]
Its base PD map and the images of $x_i$ supply the remaining
structure.  Lemma~\ref{lem:c2pdpf:koszul} identifies the source
of (\ensuremath{\dagger}) with $\operatorname{gr}^nD$.  Condition (i) therefore
verifies exactly (***), so these data form a $T_s$-model in the
slice.  Pull $a_m=b_m$ back along its classifying geometric
morphism.  Lemma~\ref{lem:c2pdpf:inverse} identifies the pulled-back
envelope with the original local absolute envelope.  The resulting
equality is (ii).  It descends from the covering to $\mathcal E$.
The implications (ii)$\Rightarrow$(iii)$\Rightarrow$(i) follow
from the universal-property argument already given in the direct
proof.  This finishes the independent transfer proof.

The argument did not apply the ordinary theorem to section rings
of a sheaf-exact Koszul complex.  It did not assert that an arbitrary
topos has a conservative cover with enough points.  The Set models
occur only as points of the auxiliary coherent classifying topos;
the resulting equality is then pulled back to the given model.

\subsection{The discrepancy test in the truncated ring}
\label{subsec:c2pdpf:discrepancy}

The direct method also gives the following stronger formulation.

\begin{corollary}[A test in the truncated ordinary ring]
\label{cor:c2pdpf:delta}
On a chart with the generators above, put
$C=A/(x_1^p,\ldots,x_s^p)$.  There is a well-defined additive map
$\Delta:H\to I_C$ satisfying
$\Delta(bh)=\lambda(b)^p\Delta(h)$ for $b\in\Lambda$ and given,
for any local expression $\lambda(h)=\sum_i a_ix_i$, by
\[
 \Delta(h)=
   \sum_{\substack{|\alpha|=p\\0\leq\alpha_i<p}}
        \prod_i\frac{(a_ix_i)^{\alpha_i}}{\alpha_i!}
       -\lambda(\delta_p(h))
       \quad\text{in }C.
\]
The absolute and relative envelopes coincide if and only if
$\Delta$ vanishes on an ordinary local ideal-generating family for
$H$.  In particular they coincide if
$(A/I)\otimes_\Lambda H=0$, which holds when $A/I$ is
$\Lambda$-flat.
\end{corollary}

\begin{proof}
The direct proof showed that $C\to D$ is monic and that the sum
computes $\gamma_p(u\lambda(h))$ inside $D$.  Thus the formula is
independent of the expression for $\lambda(h)$.  For $1\leq j<p$
both systems have the operation $y^j/j!$ in the characteristic-$p$
target.  The mixed terms in their $p$th addition identities cancel.
The scalar rule then gives additivity and the asserted
Frobenius semilinearity.  Vanishing on generators therefore gives
agreement of the $p$th operation on every local element of $H$.

For completeness, this agreement preserves every positive operation.
The iteration coefficient
\[
      \frac{(p^j)!}{p!((p^{j-1})!)^p}
\]
is prime to $p$ for $j\geq1$, because
$v_p((p^j)!)=(p^j-1)/(p-1)$.  Apply the iteration identity in the
base and target and cancel this coefficient in the target.
Induction gives agreement at every $p^j$.  If
$n=\sum_j n_jp^j$ is the base-$p$ expansion, then
\[
 \prod_j\gamma_{p^j}(y)^{n_j}
       =\frac{n!}{\prod_j((p^j)!)^{n_j}}\gamma_n(y).
\]
The displayed integer coefficient is again prime to $p$ by the
same valuation formula.  Cancelling it in the target proves
agreement at $n$.  No cancellation in $\Lambda$ is required.
Theorem~\ref{c2pdaux:finite} now gives coincidence of the
envelopes; the converse is immediate.

Finally $C$ has a finite filtration with free $B=A/I$-module
successive quotients, by the monomial argument in the direct proof.
If $B\otimes_\Lambda H=0$, right exactness of tensor product and
induction on this finite filtration give $C\otimes_\Lambda H=0$.
The multiplication map $C\otimes_\Lambda H\to C$ shows that
$\lambda(H)$ maps to zero in $C$; the same holds for every
$\lambda(\delta_m(H))$.  Hence all discrepancies vanish.
If $B$ is $\Lambda$-flat, tensoring $H\hookrightarrow\Lambda$
with $B$ gives an injection $B\otimes_\Lambda H\hookrightarrow B$.
This map is zero since $\lambda(H)\subset I$, so its source is zero.
All these statements and arguments are sheaf statements on the
chosen chart and descend on the covering.
\end{proof}

\subsection{Primary sources}

The transfer proof uses the following primary references:
\begin{itemize}
\item The Stacks Project, \href{https://stacks.math.columbia.edu/tag/00YQ}{tag 00YQ},
      Proposition 7.39.3, for enough points under the finite-covering
      criterion; the page attributes it to SGA~4, Expos\'e~VI,
      Deligne's appendix, Proposition~9.0.
\item Olivia Caramello,
      \href{https://www.oliviacaramello.com/Teaching/CambridgeToposTheoryCourseLectures21and22.pdf}{\emph{Lectures 21 and 22: Classifying toposes}},
      printed slides 2--5 and 9--14, for coherent syntactic sites,
      universal models and their geometric pullbacks.
\item The Stacks Project,
      \href{https://stacks.math.columbia.edu/tag/07H4}{tag 07H4},
      for free divided-power polynomial algebras;
      \href{https://stacks.math.columbia.edu/tag/07H7}{tag 07H7},
      for the relative-envelope universal property; and
      \href{https://stacks.math.columbia.edu/tag/07I1}{tag 07I1},
      for PD ideals of ring sheaves and their morphisms.
\end{itemize}

\space
\begingroup
\def\A{\mathcal A}\def\B{\mathcal B}\def\C{\mathcal C}\def\T{\mathcal T}
\def\Z{\mathbf Z}\def\Ab{\mathrm{Ab}}\def\Mod{\operatorname{Mod}}
\def\Hom{\operatorname{Hom}}\def\Ext{\operatorname{Ext}}\def\RHom{\operatorname{RHom}}
\def\Rlim{\operatorname{Rlim}}\def\Cone{\operatorname{Cone}}\def\Tot{\operatorname{Tot}}\def\id{\mathrm{id}}

\section{Equivariant modules and the two ordinary diagram comparisons}
\emph{Methods: canonical adjunction mates, simplicial resolutions, split towers of product totals, relative injective cogeneration and presentable derived categories.}

We prove coinduction, both ordinary derived Hom comparisons, and both
cohomological essential-image criteria for arbitrary unbounded complexes.
The actions need not be invertible. The only pseudo-category axiom used
is the specified one-sided base-change isomorphism.
The mixed comparison used below is stated in
Section~\ref{fresh-abd-sec-mixed-dependency} and proved in
Section~\ref{fresh-abd-sec-unbounded-both}.
All topoi are Grothendieck topoi in a fixed universe. Rings are unital
and may be noncommutative; modules are left modules. Let $\Delta$ have
objects $[n]=\{0,\ldots,n\}$, $n\geq0$, and weakly increasing maps.
A simplicial topos $X$ has geometric morphisms
$X(\alpha):X_n\to X_m$ for $\alpha:[m]\to[n]$.
Write $v_i:[0]\to[n]$ for vertex $i$, $e_{ij}:[1]\to[n]$ for the
edge $(i,j)$, and $d_i=X(\delta^i):X_n\to X_{n-1}$ for omission of
vertex $i$. Edges with $i=j$ are allowed. Put
$s=X(v_0):X_1\to X_0$ and $t=X(v_1):X_1\to X_0$; the identity
degeneracy is $\sigma:X_0\to X_1$.

Fix a ring $\mathcal O_0$ on $X_0$ with an invertible equivariant ring
structure $s^*\mathcal O_0\simeq t^*\mathcal O_0$. Its unit and cocycle
identities identify the vertex pullbacks on $X_n$ with a cartesian
ring $\mathcal O_n$. Set $\A_n=\Mod(\mathcal O_n)$. Thus every
$X(\alpha)^*:\A_m\to\A_n$ is exact inverse image with these ring
identifications. There is no separate, potentially nonflat change of
scalars in this notation. Coherent inverse-image isomorphisms are understood.

The \emph{one-sided pseudo-category axiom} is that, for $n\geq1$, the
canonical base-change transformation
\begin{equation}\label{fresh-abd-eq-one-sided}
 v_n^*s_*\longrightarrow d_{n+1*}e_{n,n+1}^*
 \qquad(\A_1\longrightarrow\A_n)
\end{equation}
is invertible, as is its counterpart on sheaves of sets. Here and below
$v_i^*$ abbreviates $X(v_i)^*$. The adjoint of this transformation is
the pulled-back counit of $s^*\dashv s_*$. Specifying the canonical
transformation is essential: an unrelated isomorphism of functors is
not this axiom. The additional, \emph{two-sided} axiom would require
\begin{equation}\label{fresh-abd-eq-two-sided}
 t^*v_{0*}\longrightarrow e_{01*}d_0^*
 \qquad(\A_n\longrightarrow\A_1)
\end{equation}
to be invertible for all $n\geq1$, and likewise on sets; the maps on
the right come from $X_{n+1}$. It is not a hypothesis of Theorems~A--D.

An equivariant module $M$ is a module $UM\in\A_0$ with an action
$a^M:s^*UM\to t^*UM$ satisfying the unit and cocycle identities.
The action need not be invertible. Denote its category by $\A$.
For $0\leq i\leq j\leq n$ put
\[
 M_i^{(n)}=v_i^*UM,\qquad a^M_{ij}=e_{ij}^*a^M.
\]
Repeated vertices are included in the identities
\begin{equation}\label{fresh-abd-eq-equivariant-action}
 a^M_{ii}=1,\qquad a^M_{jk}a^M_{ij}=a^M_{ik},\qquad
 X(\alpha)^*a^M_{ij}=a^M_{\alpha(i),\alpha(j)}.
\end{equation}

The topos $X$ is \emph{good} if every transition inverse image on sets
has a left adjoint. The corresponding module inverse images then have
left adjoints as well. For good $X$, let $\B$ and $\B^{\mathrm o}$ be
the module categories of the first and second total topoi. An object
of $\B$ has levels $B_n\in\A_n$ and maps
$X(\alpha)^*B_m\to B_n$; an object of $\B^{\mathrm o}$ has maps
$B_n\to X(\alpha)^*B_m$. In both cases the composition identities
are imposed, exactness is levelwise, and there are enough injectives.
The two nerve functors are
\begin{align}
 (NM)_n&=M_n^{(n)}, & (NM)_\alpha&=a^M_{\alpha(m),n},\label{fresh-abd-eq-nerves}\\
 (N^{\mathrm o}M)_n&=M_0^{(n)}, &
 (N^{\mathrm o}M)_\alpha&=a^M_{0,\alpha(0)}.\notag
\end{align}
The maps have the required directions after the cartesian ring
identifications. Our additional hypothesis is
\[
 v_n^*:\A_0\longrightarrow\A_n\text{ preserves injectives for }n\geq1.
 \qquad\textnormal{(I)}
\]

\subsection{The three assertions}

For $M,F\in\A$, define a cosimplicial abelian group by
\begin{align}
 C^n(M,F)&=\Hom_{\A_n}(M_0^{(n)},F_n^{(n)}),\label{fresh-abd-eq-C}\\
 C(\alpha)(\varphi)&=
 a^F_{\alpha(m),n}X(\alpha)^*\varphi\,a^M_{0,\alpha(0)}.
 \label{fresh-abd-eq-C-action}
\end{align}
Its differential is the alternating sum of cofaces. The augmentation
from $\Hom_{\A}(M,F)$ forgets the action.
Complexes are cohomological. We write
\begin{align}
 \Hom^r(E,F)&=\prod_p\Hom(E^p,F^{p+r}),&
 (d\varphi)^p&=d_F\varphi^p-(-1)^r\varphi^{p+1}d_E,\label{fresh-abd-eq-Hom-sign}\\
 E[1]^r&=E^{r+1},&d_{E[1]}&=-d_E.\notag
\end{align}
For $f:E\to F$ our cone is
\begin{equation}\label{fresh-abd-eq-equivariant-cone}
 \Cone(f)^r=F^r\oplus E^{r+1},\qquad
 d(y,x)=(d_Fy+f x,-d_Ex).
\end{equation}
The symbols $D$, $D^+$, $D^-$ and $D^b$ denote the derived category
and its subcategories with, respectively, bounded-below, bounded-above
and bounded cohomology. Derived Hom is an object of $D(\Ab)$.

\begin{theorem}[Coinduction and equivariant acyclicity]
\label{fresh-abd-theorem-coinduction}
Let $X$ be a one-sided pseudo-category with the cartesian ring just
specified. Goodness and \textup{(I)} are not required for the assertions
before the paragraph beginning ``Under \textup{(I)}.''
The forgetful functor $U:\A\to\A_0$ has
a right adjoint $Q$ with $UQJ=s_*t^*J$. If
$\epsilon:s^*UQJ\to t^*J$ is the counit and $c$ is the action on
$QJ$, then its pullbacks satisfy
\begin{equation}\label{fresh-abd-eq-epsilon-action}
 \epsilon_{jk}c_{ij}=\epsilon_{ik}\qquad(0\leq i\leq j\leq k).
\end{equation}
The adjunction sends $u:UM\to J$ to the map whose $s$-adjoint is
$t^*u\,a^M$. Its inverse composes with
$\rho=\sigma^*\epsilon:UQJ\to J$.

For every $M$ and $J$, the augmented complex
\[
 \Hom_{\A}(M,QJ)\longrightarrow C^0(M,QJ)
 \longrightarrow C^1(M,QJ)\longrightarrow\cdots
\]
is contractible, with the augmentation term in degree $-1$.
The category $\A$ has enough injectives; every injective $I$ is a
summand of $QJ$ for an injective $J\in\A_0$. Consequently
$\Hom_{\A}(M,I)[0]\to C^\bullet(M,I)$ is a quasi-isomorphism.

Under \textup{(I)}, $UI$ and every $v_n^*UI$, including $n=0$,
are injective. If $X$ is good, \textup{(I)} is equivalent to
exactness of all module left adjoints $v_{n!}$, $n\geq1$.
\end{theorem}

\begin{theorem}[Both ordinary derived Hom comparisons]
\label{fresh-abd-theorem-ordinary}
Assume $X$ is a good one-sided pseudo-category and satisfies
\textup{(I)}. For $E,F\in D(\A)$ the canonical
maps induced by the exact nerves are isomorphisms:
\begin{align}
 \RHom_{\A}(E,F)&\xrightarrow{\sim}\RHom_{\B}(NE,NF),\label{fresh-abd-eq-chi-first}\\
 \RHom_{\A}(E,F)&\xrightarrow{\sim}
 \RHom_{\B^{\mathrm o}}(N^{\mathrm o}E,N^{\mathrm o}F).
 \label{fresh-abd-eq-chi-second}
\end{align}
For every module $M$, injective $I\in\A$ and $k>0$, in particular,
\[
 \Ext^k_{\B}(NM,NI)=0,\qquad
 \Ext^k_{\B^{\mathrm o}}(N^{\mathrm o}M,N^{\mathrm o}I)=0;
\]
the degree-zero groups are $\Hom_{\A}(M,I)$. Both nerves induce
fully faithful functors on $D(\A)$, and hence on its boundedness subcategories.
\end{theorem}

\begin{theorem}[Cohomological descriptions of the essential images]
\label{fresh-abd-theorem-images}
Under the hypotheses of Theorem~\ref{fresh-abd-theorem-ordinary}, an object $K\in D(\B)$ belongs to the essential image of $N:D(\A)\to D(\B)$ if and only if every $H^r(K)$ is isomorphic to $NM_r$ for an equivariant module $M_r$. Equivalently, the last-vertex maps $v_n^*K_0\to K_n$ must be quasi-isomorphisms. For $N^{\mathrm o}$ the analogous assertions hold in $D(\B^{\mathrm o})$, using the first-vertex maps $K_n\to v_0^*K_0$. Both descriptions restrict to $D^+$ and $D^b$.
\end{theorem}

\subsection{The mixed comparison}
\label{fresh-abd-sec-mixed-dependency}
The following theorem supplies the mixed comparison used in the unbounded
ordinary comparisons.
For a complex $A'$ in $\B^{\mathrm o}$ and a complex $B'$ in $\B$,
mixed Hom has level $\Hom^\bullet_{\A_n}(A'_n,B'_n)$ and transition
\[
 \varphi\longmapsto B'_\alpha X(\alpha)^*\varphi A'_\alpha.
\]
A K-injective representative in the second slot defines the mixed derived Hom in $D(\operatorname{Fun}(\Delta,\Ab))$.
\begin{theorem}[Mixed derived Hom]
\label{fresh-abd-theorem-mixed}
Under the hypotheses of Theorem~\ref{fresh-abd-theorem-ordinary}, the canonical
augmentation is an isomorphism for $E,F\in D(\A)$:
\begin{equation}\label{fresh-abd-eq-kappa}
 \kappa:\RHom_{\A}(E,F)\xrightarrow{\sim}
 \Rlim_{\Delta}\RHom^!(N^{\mathrm o}E,NF).
\end{equation}
Here $\Rlim$ is the unbounded derived limit of cosimplicial abelian
groups. For a representative $E$ and a K-injective
representative $I$ of $F$, put
\begin{equation}\label{fresh-abd-eq-G}
 G^{a,n}=\prod_p\Hom_{\A_n}
       (v_0^*UE^p,v_n^*UI^{p+a}).
\end{equation}
The right side of \eqref{fresh-abd-eq-kappa} is computed by
\begin{equation}\label{fresh-abd-eq-product-total}
 (\Tot_{\Pi}G)^r=\prod_{n\geq0}G^{r-n,n},\qquad
 d_{\Tot}=d_{\rm int}+(-1)^a\delta\quad\text{on }G^{a,n}.
\end{equation}
The map $\kappa$ places an equivariant Hom family in degree $n=0$
and has zero higher cosimplicial components.

For modules $M,F\in\A$ there is a natural convergent first-quadrant
spectral sequence
\begin{equation}\label{fresh-abd-eq-spectral}
 E_1^{n,q}=\Ext^q_{\A_n}(v_0^*UM,v_n^*UF)
 \quad\Longrightarrow\quad\Ext^{n+q}_{\A}(M,F).
\end{equation}
Its first differential is
$(-1)^q\sum_{i=0}^{n+1}(-1)^i(d^i)_*$, with cofaces induced by
\eqref{fresh-abd-eq-C-action} and the stated endpoint actions.
\end{theorem}

\section{Coinduction and equivariant acyclicity}
\begin{lemma}[Exactness and the abelian nerves]\label{fresh-abd-lemma-exact-nerves}
The category $\A$ is abelian, and $U$ is exact and conservative.
It creates coproducts and filtered colimits, which are exact.
When the total categories are defined as above, $N$ and $N^{\mathrm o}$
are exact, fully faithful and preserve coproducts.
\end{lemma}
\begin{proof}
An equivariant morphism is a map $f:UM\to UF$ commuting with the
actions. Exactness of $s^*$ and $t^*$ gives induced actions on
$\ker f$ and $\operatorname{coker} f$. Their unit and cocycle
identities follow from those on $M$ and $F$, by the kernel and
cokernel universal properties. Images and coimages therefore agree
as in $\A_0$, proving that $\A$ is abelian and $U$ is exact.
If an underlying morphism is an isomorphism, its inverse commutes
with the actions, so $U$ is conservative. Inverse images commute
with coproducts and filtered colimits. Forming these colimits in
$\A_0$ therefore gives their equivariant actions and their
universal properties in $\A$. Exactness follows from exactness of
coproducts and filtered colimits in the Grothendieck category $\A_0$.

The nerve levels are exact pullbacks, so the nerves are exact.
Compatibility of a morphism $NM\to NF$ with the last-vertex map
$[0]\to[n]$ forces its $n$th component to equal $v_n^*f_0$:
the nerve transition for that vertex is the identity. Its
compatibility with the other vertex of $[1]$ is exactly
$t^*f_0\,a^M=a^F s^*f_0$. Conversely this equation and
\eqref{fresh-abd-eq-equivariant-action} give every required compatibility. For
$N^{\mathrm o}$, use the first vertex to force the components
to equal $v_0^*f_0$ and then the last vertex of $[1]$ to recover
the same equivariance equation. This proves both full-faithfulness
assertions. Coproducts are levelwise in the two total categories:
inverse images commute with them and the transition maps have
the prescribed universal property. Formula~\eqref{fresh-abd-eq-nerves}
now proves that both nerves preserve coproducts.
\end{proof}

\begin{lemma}[The last-edge evaluation bijection]\label{fresh-abd-lemma-coinduction}
For $J\in\A_0$, the module $V=s_*t^*J$ has a unique action
specified by \eqref{fresh-abd-eq-epsilon-action}. It defines $QJ\in\A$,
functorially in $J$, and $Q$ is right adjoint to $U$. For
$P\in\A_n$ there is a natural bijection
\begin{equation}\label{fresh-abd-eq-evaluation}
 \Hom_{\A_n}(P,v_n^*V)
 \xrightarrow{\sim}
 \Hom_{\A_{n+1}}(d_{n+1}^*P,v_{n+1}^*J),\qquad
 \varphi\longmapsto\epsilon_{n,n+1}d_{n+1}^*\varphi.
\end{equation}
For $n=0$ the same formula means $s^*\dashv s_*$.
\end{lemma}
\begin{proof}
For $n\geq1$, apply \eqref{fresh-abd-eq-one-sided} to $t^*J$ and use
$d_{n+1}^*\dashv d_{n+1*}$. The last-edge identity
$e_{n,n+1}^*t^*J=v_{n+1}^*J$ gives the bijection.
Its formula is exactly the defining counit mate, which proves
\eqref{fresh-abd-eq-evaluation} with its specified map.

Take $n=1$ and $P=s^*V$. The bijection uniquely defines
$c:s^*V\to t^*V$ by
\[
 \epsilon_{12}e_{01}^*c=\epsilon_{02}\quad\text{on }X_2.
\]
Pulling this identity along every weakly increasing
$[2]\to[r]$ gives \eqref{fresh-abd-eq-epsilon-action}, including repeated
indices. Pullback along the map with values $(0,0,1)$ gives
$\epsilon\,s^*(\sigma^*c)=\epsilon$. Injectivity of the
$n=0$ adjunction bijection says $\sigma^*c=\id_V$.
On $X_3$, evaluation gives
\[
 \epsilon_{23}c_{12}c_{01}
 =\epsilon_{13}c_{01}=\epsilon_{03}
 =\epsilon_{23}c_{02}.
\]
The two maps being evaluated are pullbacks from $X_2$; injectivity
of \eqref{fresh-abd-eq-evaluation} for $n=2$ gives
$c_{12}c_{01}=c_{02}$ on $X_2$. Thus $c$ is an equivariant action.
The same uniqueness shows functoriality in $J$.

For $u:UM\to J$, define $g:UM\to V$ by the $s$-adjoint
$t^*u\,a^M$. The two candidates
$c\,s^*g$ and $t^*g\,a^M$ become, under
\eqref{fresh-abd-eq-evaluation} for $n=1$,
\[
 v_2^*u\,a^M_{02}\quad\text{and}\quad
 v_2^*u\,a^M_{12}a^M_{01}.
\]
They agree, so $g$ is equivariant. Conversely let $g$ be
equivariant and put $u=\rho g$, where $\rho=\sigma^*\epsilon$.
The repeated-endpoint instance $(0,1,1)$ of
\eqref{fresh-abd-eq-epsilon-action} says
$t^*\rho\,c=\epsilon$. Therefore
\[
 t^*u\,a^M=t^*\rho\,t^*g\,a^M
 =t^*\rho\,c\,s^*g=\epsilon s^*g,
\]
which is the $s$-adjoint of $g$. Pulling the adjoint formula for
a given $u$ along $\sigma$ returns $u$, by the unit identity
for $M$. The constructions are inverse and natural, giving
\begin{equation}\label{fresh-abd-eq-coind-adjunction}
 \Hom_{\A}(M,QJ)=\Hom_{\A_0}(UM,J).
\end{equation}
\end{proof}

\begin{lemma}[Enough injectives and their underlying modules]
\label{fresh-abd-lemma-injectives}
Every $M\in\A$ embeds in $QJ$ for an injective $J\in\A_0$;
$QJ$ is injective. Every injective $I\in\A$ is a summand of
such a $QJ$. Under \textup{(I)}, $UI$ and all $v_n^*UI$ are
injective. For good $X$, \textup{(I)} is equivalent to exactness
of $v_{n!}$ for each $n\geq1$.
\end{lemma}
\begin{proof}
Choose a monomorphism $j:UM\hookrightarrow J$ with $J$
injective; the module category $\A_0$ has enough injectives.
Let $\widetilde j:M\to QJ$ correspond to $j$ under
\eqref{fresh-abd-eq-coind-adjunction}. Its underlying composite with
$\rho$ is $j$, so it is monic. Since $U$ is exact, its right
adjoint $Q$ preserves injectives: extend a map into $QJ$
across a monomorphism by adjunction and the injectivity of $J$.
This proves enough injectives in $\A$. If $M=I$ is injective,
the monomorphism splits, proving the summand assertion.

Now assume \textup{(I)}. It makes $t^*J$ injective, and $s_*t^*J$
is injective since $s^*$ is exact. Thus the summand $UI$ is
injective. Apply \textup{(I)} again for the other last vertices.

For good $X$, the module adjunction $v_{n!}\dashv v_n^*$ exists.
The adjunction gives a direct injective test.
More explicitly, if $v_n^*$ preserves injectives, every
monomorphism $L\hookrightarrow P$ in $\A_n$ induces a
surjection
\[
 \Hom_{\A_0}(v_{n!}P,J)\longrightarrow
 \Hom_{\A_0}(v_{n!}L,J)
\]
for each injective $J$. Embed $v_{n!}L$ in such a $J$;
the extension forces $v_{n!}L\to v_{n!}P$ to be monic.
The left adjoint is already right exact, hence exact.
Conversely, exactness of $v_{n!}$ gives the injective
extension property for $v_n^*J$ by adjunction. This is the
claimed equivalence, with enough injectives used in the
target category of $v_{n!}$.
\end{proof}

\begin{lemma}[The signed augmented contraction]\label{fresh-abd-lemma-contraction}
The formulas \eqref{fresh-abd-eq-C}--\eqref{fresh-abd-eq-C-action} define a
cosimplicial abelian group. Its augmented complex with second
argument $QJ$ is contractible. For injective $I\in\A$,
the augmentation $\Hom_{\A}(M,I)[0]\to C^\bullet(M,I)$ is
a quasi-isomorphism. These statements require no goodness
or injective-preservation hypothesis.
\end{lemma}

\begin{proof}
For composable order maps $\alpha,\beta$, the first and last
actions in $C(\beta)C(\alpha)$ combine by
\eqref{fresh-abd-eq-equivariant-action} into those of $C(\beta\alpha)$; the
middle pullbacks compose coherently. This proves the
cosimplicial identities. In degree zero,
\begin{equation}\label{fresh-abd-eq-equalizer}
 \delta^0u=t^*u\,a^M-a^F s^*u.
\end{equation}
Thus its kernel is exactly the equivariant Hom group.

Let $\Delta_{\rm last}$ have the same objects as $\Delta$
and only maps preserving the last vertex. Define
\[
 \Psi[r]=\Hom_{\A_r}(v_0^*UM,v_r^*J),\qquad
 \Psi(\beta)f=X(\beta)^*f\,a^M_{0,\beta(0)}.
\]
The last-vertex condition gives the stated target, and
\eqref{fresh-abd-eq-equivariant-action} proves that $\Psi$ is a functor.
Evaluation \eqref{fresh-abd-eq-evaluation} gives isomorphisms
\begin{equation}\label{fresh-abd-eq-decalage}
 b_n:C^n(M,QJ)\xrightarrow{\sim}\Psi[n+1],\qquad
 b_n(\varphi)=\epsilon_{n,n+1}d_{n+1}^*\varphi.
\end{equation}
If $\alpha:[m]\to[n]$, extend it to
$\alpha^+:[m+1]\to[n+1]$ by sending $m+1$ to $n+1$.
Then
\begin{equation}\label{fresh-abd-eq-decalage-naturality}
 b_n C(\alpha)=\Psi(\alpha^+)b_m.
\end{equation}
Indeed the evaluated last-endpoint factors on the left are
\[
 \epsilon_{n,n+1}c_{\alpha(m),n}
 =\epsilon_{\alpha(m),n+1}
 =X(\alpha^+)^*\epsilon_{m,m+1}.
\]
The remaining factors are
the pulled-back $\varphi$ and $a^M_{0,\alpha(0)}$ on both
sides. Under \eqref{fresh-abd-eq-coind-adjunction}, the augmentation
is $\Psi(\delta^0):\Psi[0]\to\Psi[1]$, since its formula
is $t^*u\,a^M$.

Consequently the augmented complex is identified with
$B^{-1}=\Psi[0]$, $B^n=\Psi[n+1]$ for $n\geq0$, with
\[
 D_{-1}=\Psi(\delta^0),\qquad
 D_n=\sum_{i=0}^{n+1}(-1)^i\Psi(\delta^i).
\]
All the displayed cofaces preserve the last vertex.
Let $\sigma^n:[n+1]\to[n]$ identify the final two vertices,
and set $h^n=(-1)^n\Psi(\sigma^n)$ for $n\geq0$.
The ordinal identities
\[
 \sigma^{n+1}\delta^{n+1}=\id,\qquad
 \sigma^{n+1}\delta^i=\delta^i\sigma^n\quad(0\leq i\leq n)
\]
give
\begin{align*}
 h^{n+1}D_n&=\id+
       \sum_{i=0}^{n}(-1)^{n+1+i}\Psi(\delta^i)\Psi(\sigma^n),\\
 D_{n-1}h^n&=\sum_{i=0}^{n}(-1)^{n+i}\Psi(\delta^i)\Psi(\sigma^n).
\end{align*}
Their sum is the identity. At the augmented end,
$h^0D_{-1}=\Psi(\sigma^0\delta^0)=\id$. Transporting $h$
through \eqref{fresh-abd-eq-decalage} proves the asserted contraction.
By Lemma~\ref{fresh-abd-lemma-injectives}, an injective $I$ is a
summand of $QJ$. The corresponding augmented complex is a
summand of this contractible complex, so it is exact; its
degree-zero cohomology is identified by \eqref{fresh-abd-eq-equalizer}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fresh-abd-theorem-coinduction}]
Lemma~\ref{fresh-abd-lemma-coinduction} proves the adjunction and the
evaluation identities, Lemma~\ref{fresh-abd-lemma-injectives} proves
all injective and adjoint assertions, and
Lemma~\ref{fresh-abd-lemma-contraction} proves the signed contraction
and its injective-coefficient consequence. The hypotheses
used at each step are exactly those stated in the theorem.
\end{proof}

\begin{example}[Two elementary contraction calculations]\label{fresh-abd-example-point}
Let every $X_n$ be the topos of sets, every transition the
identity and every ring a fixed ring $R$. Then an equivariant
module is an $R$-module: the unit identity forces its action
to be the identity. Both $U$ and $Q$ are the identity.
For $H=\Hom_R(M,J)$ the augmented mixed complex is
\[
 H\xrightarrow{1}H\xrightarrow{0}H\xrightarrow{1}H
 \xrightarrow{0}H\xrightarrow{1}\cdots.
\]
In degree $n\geq0$ its contraction is multiplication by
$(-1)^n$. For even $n$, the previous differential is $1$
and the next differential is $0$; for odd $n$ these roles
are reversed. Hence $h^{n+1}D_n+D_{n-1}h^n=1$, and
$h^0D_{-1}=1$. This case checks the augmentation and the
alternating differentials. It does not detect the odd homotopy
signs, since those components multiply zero differentials.

For an example that does detect the sign, take the category
$0\to1$ in sets and let $X_n$ be the slice topos over its nerve,
with constant ring $\Z$. Equivariant modules are diagrams of
abelian groups. Choose $M=(\Z\xrightarrow{1}\Z)$ and the
underlying family $J=(0,\Z)$. A coinduced coefficient at an
object is the product over its outgoing arrows, so
$QJ=(\Z\xrightarrow{1}\Z)$. Order the objects as $(0,1)$
and the arrows as $(\id_0,0\to1,\id_1)$. Then
\[
 C^0=\Z^2,\qquad C^1=\Z^3,\qquad
 \delta^0(x,y)=(0,y-x,0),
\]
and the augmentation is $\eta(z)=(z,z)$. Transporting the
last-vertex repetition evaluates a degree-one cochain at
$0\to1$ and $\id_1$. Hence the signed maps are
\[
 h^0(x,y)=y,\qquad h^1(a,b,c)=(-b,-c).
\]
They satisfy
\[
 h^1\delta^0(x,y)+\eta h^0(x,y)
 =(x-y,0)+(y,y)=(x,y).
\]
Removing the minus sign gives $(2y-x,y)$, which sends
$(1,0)$ to $(-1,0)$. In the ordered degree-two coordinates
$(000,001,011,111)$, one also has
$\delta^1(a,b,c)=(a,a,c,c)$ and
$h^2(z_{000},z_{001},z_{011},z_{111})=(z_{001},z_{011},z_{111})$.
Thus $h^2\delta^1(a,b,c)=(a,c,c)$ and
$\delta^0h^1(a,b,c)=(0,b-c,0)$, whose sum is $(a,b,c)$.
\end{example}
\section{The two nerve resolutions}

This section proves the module Ext vanishings by resolutions
which respect the two different directions of total-category
transition maps. Assume henceforth that $X$ is good.

\begin{lemma}[Evaluation adjoints]\label{fresh-abd-lemma-evaluation-adjoints}
Evaluation $r_n:\B\to\A_n$ has an exact left adjoint and
therefore preserves injectives. Evaluation
$r_n^{\mathrm o}:\B^{\mathrm o}\to\A_n$ has the right
adjoint
\begin{align}
 (r_{n!}L)_m&=\bigoplus_{\alpha:[n]\to[m]}X(\alpha)^*L,
 \label{fresh-abd-eq-eval-left}\\
 (r_{n*}^{\mathrm o}L)_m&=
 \prod_{\alpha:[n]\to[m]}X(\alpha)^*L.
 \label{fresh-abd-eq-eval-right}
\end{align}
The latter sends injectives to injectives.
\end{lemma}

\begin{proof}
The transition of \eqref{fresh-abd-eq-eval-left} for
$\gamma:[m]\to[l]$ sends the summand $\alpha$ to the
summand $\gamma\alpha$, using the coherent inverse-image
identity. A map out of this object is uniquely determined
by its component at $\id_{[n]}$, and that component may
be any map $L\to B_n$. This gives the first adjunction.
Every summand functor is exact and coproducts of modules
are exact, so $r_{n!}$ is exact. Its right adjoint $r_n$
therefore preserves injectives.

For \eqref{fresh-abd-eq-eval-right}, the transition associated to
$\gamma:[l]\to[m]$ has at the component
$\alpha:[n]\to[l]$ the old component $\gamma\alpha$.
There are finitely many maps between two fixed finite
ordinals. Thus inverse image commutes with these products,
and the construction has the required transitions. For
$A\in\B^{\mathrm o}$, the adjoint of $f:A_n\to L$ has component
\begin{equation}\label{fresh-abd-eq-eval-right-adjunction}
 A_m\xrightarrow{A_\alpha}X(\alpha)^*A_n
 \xrightarrow{X(\alpha)^*f}X(\alpha)^*L
 \quad(\alpha:[n]\to[m]).
\end{equation}
Taking the component at the identity gives its inverse;
the transition identities prove the two composites are
identities. Since evaluation $r_n^{\mathrm o}$ is exact,
its right adjoint preserves injectives.
\end{proof}

\begin{proposition}[The first-nerve resolution]\label{fresh-abd-proposition-first-resolution}
For $M\in\A$, the objects $P_n(M)=r_{n!}(v_0^*UM)$ form
an augmented simplicial resolution of $NM$. Under
\textup{(I)}, for an injective $I\in\A$ its terms satisfy
\[
 \Ext^k_{\B}(P_n(M),NI)=0\qquad(k>0).
\]
There is a natural identification
\begin{equation}\label{fresh-abd-eq-first-C}
 \RHom_{\B}(NM,NI)\simeq C^\bullet(M,I)
\end{equation}
which identifies the nerve-induced map from
$\Hom_{\A}(M,I)$ with the augmentation.
\end{proposition}

\begin{proof}
At level $m$, write
\begin{equation}\label{fresh-abd-eq-P-strings}
 P_n(M)_m=
 \bigoplus_{0\leq j_0\leq\cdots\leq j_n\leq m}M_{j_0}^{(m)}.
\end{equation}
The face $d_i$ deletes vertex $j_i$. When $i=0$, it uses
$a^M_{j_0j_1}$ on the coefficient; the other faces use
the identity. Degeneracies repeat the selected vertex
and keep the coefficient. At $n=0$ the augmentation
on summand $j$ is $a^M_{jm}:M_j^{(m)}\to M_m^{(m)}$.
For a transition $\gamma:[m]\to[l]$, each string goes
to $(\gamma(j_0),\ldots,\gamma(j_n))$. Consequently all
face and degeneracy compatibilities, including those
with transitions and with repeated vertices, are
\eqref{fresh-abd-eq-equivariant-action} or the identity.

Fix $m$. Define $s_n$ by appending $m$ to the string
without changing its coefficient, and let $s_{-1}$
include $M_m^{(m)}$ in the summand $(m)$. With
$\partial_n=\sum_{i=0}^n(-1)^id_i$ for $n\geq1$
and $\partial_0$ the augmentation, set
$h_n=(-1)^{n+1}s_n$ for $n\geq-1$. The identity
$d_{n+1}s_n=1$ gives the surviving term of
$\partial_{n+1}h_n$; each of the other terms cancels
the term $h_{n-1}\partial_n$ with the same deleted
vertex. Explicitly, $d_is_n=s_{n-1}d_i$ for $i\leq n$,
so
\begin{equation}\label{fresh-abd-eq-P-contraction}
 \partial_{n+1}h_n+h_{n-1}\partial_n=1,\qquad
 \partial_0h_{-1}=1.
\end{equation}
For $n=0$, the face deleting the first vertex uses
$a^M_{jm}$ and gives precisely the augmentation term
in this identity. Thus the augmented sequence is
exact at each level and hence in $\B$. A contraction
compatible with all transitions is not needed.

Apply $r_n$ to an injective resolution of $NI$.
It remains an injective resolution by
Lemma~\ref{fresh-abd-lemma-evaluation-adjoints}; adjunction gives
\[
 \Ext^k_{\B}(P_n(M),NI)
 =\Ext^k_{\A_n}(v_0^*UM,v_n^*UI).
\]
The right side vanishes for $k>0$ by
Lemma~\ref{fresh-abd-lemma-injectives} and \textup{(I)}.

To fix the cochain signs, place
\begin{equation}\label{fresh-abd-eq-P-sign}
 \widetilde P^{-n}=P_n(M),\qquad
 d_{\widetilde P}^{-n}=(-1)^n\partial_n\quad(n\geq1).
\end{equation}
These invertible scalar changes preserve exactness and
the augmentation. In Hom degree $n$, formula
\eqref{fresh-abd-eq-Hom-sign} gives
$-(-1)^n f d_{\widetilde P}^{-(n+1)}=f\partial_{n+1}$.
Adjunction identifies this degree with
$\Hom_{\A_n}(v_0^*UM,v_n^*UI)=C^n(M,I)$.
The first face supplies $a^M_{01}$, the last face
supplies the last-endpoint action of $I$, and all
interior faces are pullbacks. This is exactly
\eqref{fresh-abd-eq-C-action} with its alternating signs.

Choose an injective resolution $NI\to J^\bullet$ in
$\B$, starting in degree zero. The maps
\[
 \Hom(\widetilde P,NI)\longrightarrow
 \Hom(\widetilde P,J^\bullet)
 \longleftarrow\Hom(NM,J^\bullet)
\]
are quasi-isomorphisms. For the first, the column
cohomology is the just computed Ext of each $P_n$;
for the second, each injective $J^q$ turns the
resolution $\widetilde P\to NM$ into an exact
augmented Hom sequence. Both double complexes have
finite diagonals, since $n,q\geq0$. Their finite
filtrations therefore justify both comparisons.
The component in degree zero of a nerve morphism
is its underlying map, so the induced map in
\eqref{fresh-abd-eq-first-C} is the stated augmentation.
\end{proof}

\begin{proposition}[The second-nerve injective resolution]
\label{fresh-abd-proposition-second-resolution}
Under \textup{(I)}, an injective $I\in\A$ has an
injective resolution
\[
 N^{\mathrm o}I\longrightarrow R^\bullet(I),\qquad
 R^n(I)=r_{n*}^{\mathrm o}(v_n^*UI).
\]
For every $M\in\A$, its Hom complex is
$C^\bullet(M,I)$, including the augmentation from
$\Hom_{\A}(M,I)$.
\end{proposition}

\begin{proof}
The terms are injective by Lemmas~\ref{fresh-abd-lemma-injectives}
and~\ref{fresh-abd-lemma-evaluation-adjoints}. At level $m$ they are
\begin{equation}\label{fresh-abd-eq-R-strings}
 R^n(I)_m=
 \prod_{0\leq j_0\leq\cdots\leq j_n\leq m}I_{j_n}^{(m)}.
\end{equation}
At the component $(j_0,\ldots,j_{n+1})$, the coface
$d^i$ for $i\leq n$ selects the component obtained
by deleting $j_i$. The last coface selects
$(j_0,\ldots,j_n)$ and applies $a^I_{j_nj_{n+1}}$.
Codegeneracies select a component with a repeated
vertex. The augmentation has components
$a^I_{0j}:I_0^{(m)}\to I_j^{(m)}$.
Equation~\eqref{fresh-abd-eq-equivariant-action} verifies both the
cosimplicial identities and their compatibility
with the second-total transitions.

For fixed $m$, let $h^0$ project to the component
$j=0$. For $n\geq1$, the component of $h^n$ at
$(j_0,\ldots,j_{n-1})$ is the old component at
$(0,j_0,\ldots,j_{n-1})$. There is no sign in this
definition. In $h^{n+1}d^n$, deleting the initial
zero contributes the identity; all other deletions
cancel those of $d^{n-1}h^n$, where
$d^n=\sum_i(-1)^id^i$. This also includes the last
coface action, since both cancelling terms apply
the same $a^I_{j_{n-1}j_n}$. Hence
\[
 h^{n+1}d^n+d^{n-1}h^n=1,\qquad h^0d^{-1}=1.
\]
At $n=0$, these two summands at component $j$ are
$c_j-a^I_{0j}c_0$ and $a^I_{0j}c_0$.
This proves the augmented exactness at every level,
so $R^\bullet(I)$ is an injective resolution.

By \eqref{fresh-abd-eq-eval-right-adjunction}, an element
$\varphi\in C^n(M,I)$ corresponds to the family
whose $\alpha:[n]\to[m]$ component is
\[
 M_0^{(m)}\xrightarrow{a^M_{0,\alpha(0)}}M_{\alpha(0)}^{(m)}
 \xrightarrow{X(\alpha)^*\varphi}I_{\alpha(n)}^{(m)}.
\]
Evaluate a coface of this family at the identity
simplex in degree $n+1$. The result is
\[
 (NI)_{\delta^i}X(\delta^i)^*\varphi
 (N^{\mathrm o}M)_{\delta^i},
\]
which is \eqref{fresh-abd-eq-C-action}. The alternating signs are
those of $d^n$. The augmentation gives the
underlying map at level zero, as required.
\end{proof}

\begin{corollary}[Relative Ext acyclicity]\label{fresh-abd-corollary-Ext}
Under goodness, the one-sided axiom and \textup{(I)},
for every $M\in\A$, every injective $I\in\A$ and $k>0$,
\[
 \Ext^k_{\B}(NM,NI)=
 \Ext^k_{\B^{\mathrm o}}(N^{\mathrm o}M,N^{\mathrm o}I)=0.
\]
For either nerve the degree-zero comparison is the
fully faithful identification with $\Hom_{\A}(M,I)$.
\end{corollary}

\begin{proof}
The two propositions identify the two derived Hom
complexes with $C^\bullet(M,I)$ and their comparison
maps with its augmentation. Lemma~\ref{fresh-abd-lemma-contraction}
computes the cohomology of that augmented complex.
\end{proof}

\section{Comparison of bounded Hom complexes}

This section converts the relative module Ext vanishings into the
ordinary comparisons when the first argument is bounded above.

\begin{lemma}[The relative-acyclic comparison criterion]
\label{fresh-abd-lemma-relative-comparison}
Let $\Phi:\A\to\mathcal D$ be exact and fully faithful between
abelian categories with enough injectives. Suppose
\[
 \Ext^k_{\mathcal D}(\Phi M,\Phi I)=0
 \quad(M\in\A,\ I\text{ injective},\ k>0).
\]
Then the canonical map
$\RHom_{\A}(E,F)\to\RHom_{\mathcal D}(\Phi E,\Phi F)$ is
an isomorphism for $E\in D^-(\A)$ and $F\in D^+(\A)$.
\end{lemma}
\begin{proof}
Take a bounded-above representative $E$ and a bounded-below
injective representative $I$ of $F$. Choose a quasi-isomorphism
$\Phi I\to J$ to a bounded-below injective complex in
$\mathcal D$. The comparison is represented by
\begin{equation}\label{fresh-abd-eq-canonical-ordinary}
 \Hom_{\A}^\bullet(E,I)\longrightarrow
 \Hom_{\mathcal D}^\bullet(\Phi E,\Phi I)
 \longrightarrow\Hom_{\mathcal D}^\bullet(\Phi E,J).
\end{equation}
The first arrow is an isomorphism by full faithfulness.
Set $C=\Cone(\Phi I\to J)$. This is bounded below and
exact, and $C^q=J^q\oplus\Phi I^{q+1}$ has zero positive
Ext from every $\Phi M$. For $Z^q=\ker d_C^q$, the sequences
\[
 0\longrightarrow Z^q\longrightarrow C^q
 \longrightarrow Z^{q+1}\longrightarrow0
\]
are exact. Start below the bound, where the cycles are zero.
The long exact Ext sequence gives inductively
$\Ext^k(\Phi M,Z^q)=0$ for all $q$ and $k>0$.
The same sequence then shows that Hom from $\Phi M$
preserves each displayed short exact sequence. Thus
$\Hom(\Phi M,C^\bullet)$ is exact.

Apply this to $M=E^p$ for every $p$. If $E^p=0$ for
$p>p_0$ and $C^q=0$ for $q<q_0$, then in total degree
$r=q-p$ the index $p$ lies between $q_0-r$ and $p_0$.
There are only finitely many such indices. The bounded
filtration of this double complex, after shifting its
two lower bounds, therefore proves
$\Hom^\bullet(\Phi E,C)$ exact. With the cone convention
\eqref{fresh-abd-eq-equivariant-cone}, this is the cone of the second arrow
in \eqref{fresh-abd-eq-canonical-ordinary}. That arrow is a
quasi-isomorphism, as required.

Bounded-below complexes of injectives are K-injective
(Stacks Tag~070J): Hom into them sends any acyclic
complex to an acyclic complex. Hence these Hom models
compute derived Hom. The usual comparison maps between
injective representatives are unique up to homotopy
after passing to their common derived object. The
construction \eqref{fresh-abd-eq-canonical-ordinary} consequently
represents the nerve-induced map independently of the
representatives, rather than merely an abstract
isomorphism between its source and target.
\end{proof}

By Corollary~\ref{fresh-abd-corollary-Ext} and Lemma~\ref{fresh-abd-lemma-exact-nerves},
the preceding criterion applies to each of the two nerves.
This gives a proof of the bounded comparison that does not
use the unbounded mixed theorem.
\section{The mixed comparison and the derived limit}

This section defines the derived-limit model on unbounded
cosimplicial complexes and proves the mixed comparison first
under bounded-above input.

\begin{lemma}[A product model for the derived limit]
\label{fresh-abd-lemma-derived-limit}
Let $\C=\operatorname{Fun}(\Delta,\Ab)$ and
$T_n([m])=\Z[\Delta([n],[m])]$, with postcomposition
as its cosimplicial structure. Let $\underline\Z$ be the
constant functor on $\Delta$ with value $\Z$ and identity maps.
For $\alpha:[n]\to[m]$, put
$\partial_i[\alpha]=[\alpha\circ\delta^i]$, where
$\delta^i:[n-1]\to[n]$ omits $i$; the augmentation sends
every basis element of $T_0([m])$ to $1$.
Give this augmented simplicial resolution the cochain form
\begin{equation}\label{fresh-abd-eq-T-sign}
 T^{-n}=T_n,\qquad
 d_T^{-n}=(-1)^n\sum_{i=0}^n(-1)^i\partial_i
 \quad(n\geq1).
\end{equation}
For every, possibly unbounded, complex $G$ in $\C$,
\begin{equation}\label{fresh-abd-eq-Rlim-model}
 \Rlim_\Delta G\simeq\Hom^\bullet_{\C}(T,G).
\end{equation}
Under Yoneda this is \eqref{fresh-abd-eq-product-total} with
$G^{a,n}=G^a([n])$. The model commutes with products
and with cone triangles.
\end{lemma}

\begin{proof}
Yoneda gives $\Hom_{\C}(T_n,G)=G([n])$; evaluation
is exact, so $T_n$ is projective. At $[m]$, the
augmentation $T_\bullet\to\underline\Z$ is the
augmented chain complex on all nondecreasing strings
in $[m]$. Appending $m$, with the sign in
\eqref{fresh-abd-eq-P-contraction} and coefficient $\Z$,
contracts it. Exactness is pointwise in $\C$.
The scalar signs in \eqref{fresh-abd-eq-T-sign} preserve
that exactness and its augmentation. Thus $T$
is a bounded-above projective resolution of
$\underline\Z$. It is K-projective by Stacks
Tag~064B and \citet[Proposition 1.4]{C6Spaltenstein1988}, so Hom from $T$ preserves quasi-isomorphisms
of arbitrary complexes. Since
$\varprojlim G=\Hom_{\C}(\underline\Z,G)$, this
proves \eqref{fresh-abd-eq-Rlim-model} for the unbounded
derived functor.

In total degree $r$, the degree $-n$ source term
contributes $\Hom(T_n,G^{r-n})=G^{r-n,n}$.
Hom therefore gives the product over all $n\geq0$.
For an element of bidegree $(a,n)$, $r=a+n$;
the source-differential contribution has coefficient
$-(-1)^{a+n}(-1)^{n+1}=(-1)^a$.
This gives $d_{\rm int}+(-1)^a\delta$ exactly.
The internal differential and $\delta$ commute,
so the total differential squares to zero.

Hom commutes with products in its second argument,
and its two product indices can be interchanged.
Products are exact in $\Ab$ and, pointwise, in
$\C$, so these are also the derived products.
Hom from a fixed complex commutes with the finite
direct sums and differentials defining cones.
The assertion about products and cone triangles
follows, with the usual shift identification
arising from \eqref{fresh-abd-eq-Hom-sign}.
\end{proof}

\begin{lemma}[The levelwise injective model]\label{fresh-abd-lemma-mixed-model}
For $A'\in D(\B^{\mathrm o})$ and $B'\in D^+(\B)$,
mixed Hom computed with a bounded-below injective representative
of $B'$ defines an object of $D(\C)$, independent of that choice
and invariant under quasi-isomorphisms in $A'$. Under
\textup{(I)}, if $I$ is a bounded-below injective complex in
$\A$, the mixed Hom from $N^{\mathrm o}E$ to $NI$ is
a model for $\RHom^!(N^{\mathrm o}E,NF)$ for any $E$ and
$F\simeq I$. Its terms are \eqref{fresh-abd-eq-G}.
\end{lemma}

\begin{proof}
The internal Hom differential commutes with the mixed
cosimplicial transition, because all action and transition
maps are cochain maps. Thus mixed Hom is a complex in
$\C$. If $J$ is bounded below and termwise injective in
$\B$, each $J_n$ has the same properties in $\A_n$ by
Lemma~\ref{fresh-abd-lemma-evaluation-adjoints}. Consequently $J_n$
is K-injective. An acyclic first argument remains acyclic
at each level, and Hom from it to $J_n$ is acyclic.
A quasi-isomorphism in the first argument therefore
induces a quasi-isomorphism of mixed complexes at every
level, and hence in $\C$.

Two bounded-below injective representatives of $B'$
are homotopy equivalent over their common derived
object. Their homotopies are morphisms of total
objects and induce homotopies of mixed Hom.
This proves independence and functoriality in the
second argument.

Under \textup{(I)}, Lemma~\ref{fresh-abd-lemma-injectives}
makes each $(NI)_n=v_n^*UI$ a bounded-below complex
of injectives. Choose $NI\to J$ a bounded-below
injective replacement in $\B$. At each level it
is a quasi-isomorphism between K-injective complexes,
so it is a homotopy equivalence there. For any
$A'_n$, applying $\Hom^\bullet(A'_n,-)$ gives a
quasi-isomorphism. The resulting mixed-complex
morphism is therefore a quasi-isomorphism in
$\C$. The levelwise homotopies need not be
compatible with the cosimplicial transitions:
only their consequence, a levelwise quasi-isomorphism
of the already defined mixed morphism, is used.
Taking $A'=N^{\mathrm o}E$ gives \eqref{fresh-abd-eq-G},
even when $E$ is unbounded.
\end{proof}

\begin{proposition}[The bounded-above mixed comparison]
\label{fresh-abd-proposition-mixed-bounded}
Under the hypotheses of Theorem~\ref{fresh-abd-theorem-ordinary},
the map $\kappa$ in \eqref{fresh-abd-eq-kappa} is an isomorphism
for $E\in D^-(\A)$ and $F\in D^+(\A)$.
\end{proposition}

\begin{proof}
Use a bounded-above representative $E$ and a
bounded-below injective representative $I$ of $F$.
Let $K=\Hom_{\A}^\bullet(E,I)$ and let $G$ be
\eqref{fresh-abd-eq-G}. Degree by degree,
\eqref{fresh-abd-eq-equalizer} identifies $K$ with the
ordinary limit of $G$. Indeed a compatible
cosimplicial family is determined by its
degree-zero component. Equalizing its two
cofaces is precisely equivariance; the higher
components of an equivariant map are forced
by any vertex map and agree by
\eqref{fresh-abd-eq-equivariant-action}.

The augmentation $T\to\underline\Z$ induces
\begin{equation}\label{fresh-abd-eq-kappa-model}
 K=\Hom_{\C}(\underline\Z,G)
 \longrightarrow\Hom_{\C}^\bullet(T,G).
\end{equation}
It places the underlying Hom family in
$G^{a,0}$ and zero in higher cosimplicial
degrees. Formula~\eqref{fresh-abd-eq-equalizer} says its
cosimplicial differential vanishes; its internal
differential is that of $K$. Hence this is the
specified cochain map. Lemmas~\ref{fresh-abd-lemma-derived-limit}
and~\ref{fresh-abd-lemma-mixed-model} identify it with
the canonical derived comparison $\kappa$.

Suppose $E^p=0$ for $p>p_0$ and $I^q=0$ for
$q<q_0$. A nonzero factor in $G^{a,n}$ has
$q=p+a$, so $q_0-a\leq p\leq p_0$.
There are finitely many factors, and
$G^{a,n}=0$ if $a<q_0-p_0$. For each fixed
$a$, Lemma~\ref{fresh-abd-lemma-contraction} makes
\[
 K^a\longrightarrow G^{a,0}\longrightarrow
 G^{a,1}\longrightarrow\cdots
\]
exact: it is a finite product of the augmented
mixed rows for $(E^p,I^{p+a})$. The double
complex, with internal index shifted by
$q_0-p_0$, is in the first quadrant. Its
total diagonals are finite. Computing the
cosimplicial cohomology first therefore
leaves just $K$ with its internal differential.
Equivalently the cone of \eqref{fresh-abd-eq-kappa-model}
has zero total cohomology by this bounded
filtration. Thus the specified augmentation
is a quasi-isomorphism.
\end{proof}

\section{Exact adjoints for unbounded complexes}\label{fresh-abd-sec-unbounded-both}
\begin{lemma}\label{fresh-abd-lemma-unbounded-adjoints}
Under goodness and \textup{(I)}, the category $\A$ is Grothendieck,
$U$ has an exact left adjoint $P$, and every $v_n^*U$ has the exact
left adjoint $Pv_{n!}$. Consequently $v_n^*U$ preserves
K-injective complexes. Evaluation $r_n:\B\to\A_n$ preserves
K-injectives, and $r_{n*}^{\mathrm o}$ takes K-injectives to K-injectives.
\end{lemma}

\begin{proof}
Goodness makes every transition inverse image a right adjoint as well
as a left adjoint. Thus these functors preserve all small limits, and
$U$ creates all small limits. It also creates colimits. The category
$\A$ is locally small and well-powered: an equivariant subobject is
determined by its underlying subobject. Choose an injective cogenerator
$J_0$ of $\A_0$; then $C=QJ_0$ is a cogenerator of $\A$.

We give the solution-set argument for the left adjoint, so no formula
for induction is needed. Given $V\in\A_0$ and $f:V\to UM$, intersect
the subobjects of $M$ through which $f$ factors, and call the result
$M'$. The limit preservation of $U$ makes this the smallest such
subobject. The function
\[
 \Hom_\A(M',C)\longrightarrow\Hom_{\A_0}(V,UC),\qquad
 g\longmapsto Ug\,f
\]
is injective: the equalizer of two maps agreeing on $f$ must be
all of $M'$. Since $C$ cogenerates, $M'$ embeds in a product of
copies of $C$ indexed by a subset of the fixed set
$\Hom_{\A_0}(V,UC)$. Fill the unused coordinates by zero to embed
$M'$ in the product indexed by the entire set. Well-poweredness and
local smallness give a small weakly initial set in $(V\downarrow U)$.

For completeness, in any complete locally small category with a small
weakly initial set, take its product $W$ and equalize all endomorphisms
of $W$ against the identity, obtaining $i:W_0\to W$. Weak initiality
gives $u:W\to W_0$; the equalizer identity for $iu$ gives $ui=1$.
For two maps from $W_0$, let $e:E\to W_0$ be their equalizer and choose
$v:W\to E$. The equalizer identity for $iev$ gives $evi=1$, so $e$
is an isomorphism. Thus $W_0$ is initial. Applying this argument in
$(V\downarrow U)$ constructs $PV$.

Lemma~\ref{fresh-abd-lemma-injectives} says that $U$ preserves injectives.
Since $\A$ has enough injectives, the adjoint injective test proves
that $P$ is exact. If $G$ generates $\A_0$, the adjunction and
faithfulness of $U$ show that $PG$ generates $\A$. Filtered colimits
are exact by Lemma~\ref{fresh-abd-lemma-exact-nerves}; hence $\A$ is Grothendieck.
The total categories are Grothendieck module categories. They admit
unbounded K-injective resolutions \citep[Tag 079P]{Stacks}.

For any additive adjunction $L\dashv R$ with $L$ exact,
\[
 \Hom^\bullet(Z,RI)=\Hom^\bullet(LZ,I)
\]
is acyclic if $Z$ is acyclic and $I$ is K-injective. Apply this to
$Pv_{n!}\dashv v_n^*U$, to $r_{n!}\dashv r_n$, and to
$r_n^{\mathrm o}\dashv r_{n*}^{\mathrm o}$. At level zero,
$v_{0!}$ means the identity. This also verifies directly the
criterion of Stacks, Tag 08BJ.
\end{proof}
\begin{lemma}\label{fresh-abd-lemma-unbounded-product}
A morphism of double complexes of abelian groups with horizontal cochain degree $n\geq0$ which is a quasi-isomorphism on every fixed-$n$ internal complex induces a quasi-isomorphism on product total complexes. Here the internal degree may range through all integers.
\end{lemma}
\begin{proof}
Quotient by the subcomplex of horizontal degrees $>b$. A finite filtration shows that the resulting finite-column total map is a quasi-isomorphism. As $b$ increases the transition projections are surjective in every total degree and their inverse limit is the product total. For such a tower $(V_b)$ the map $1-S$ on $\prod_b V_b$ is degreewise surjective: choose a first coordinate and successively lift along the surjections to solve $(1-S)x=y$. Its kernel is the inverse limit. Hence that limit represents $\Cone(1-S)[-1]$. Products of abelian groups are exact; applying the cone description to the maps of finite-column totals proves the claim. This argument concerns the products of abelian groups after applying Hom.
\end{proof}

The proof of Lemma~\ref{fresh-abd-lemma-mixed-model} also works for arbitrary
K-injective second representatives: evaluation preserves K-injectives
by Lemma~\ref{fresh-abd-lemma-unbounded-adjoints}, and so does $v_n^*U$.
The levelwise quasi-isomorphisms between the resulting K-injectives
are homotopy equivalences. Thus the same mixed model computes the
unbounded derived functor.
\begin{proof}[Unbounded mixed comparison]
For a module $M$ set $D_{-1}(M)=M$ and
\[
 D_n(M)=Pv_{n!}v_0^*UM \qquad(n\geq0),
\]
where the two vertices on the right are vertices of $[n]$. For every coefficient $F$, adjunction identifies $\Hom_\A(D_n(M),F)$ with $C^n(M,F)$. The cofaces, degeneracies and augmentation of $C^\bullet$ therefore define an augmented simplicial object $D_\bullet(M)$ by Yoneda. Its construction is functorial in $M$.

For any $J\in\A_0$ the complex $\Hom_{\A_0}(UD_\bullet(M),J)$ is exactly the augmented cochain complex $C^\bullet(M,QJ)$, including degree $-1$. The homotopy in Lemma~\ref{fresh-abd-lemma-contraction} uses only evaluation, ordinal degeneracy and a scalar sign. Its formula is natural both in $M$ and in $J$. By Yoneda in $J$ it gives a contraction of the augmented chains $UD_\bullet(M)$ that is natural in $M$. This last naturality lets us apply it to every term of an arbitrary complex $E$ without making separate choices of splittings.

Form the direct-sum total $D(E)$ from $D_n(E^p)$ in degree $p-n$. On that summand use the differential $(-1)^n(d_E+\partial_n)$, with $\partial_n$ the horizontal alternating boundary for $n\geq1$ and zero at $n=0$. There is an augmentation $D(E)\to E$. After applying $U$ its augmented total is contractible. Indeed, on horizontal degree $n$ multiply the horizontal homotopy for the ordinary boundary by $(-1)^{n+1}$. Its horizontal anticommutator with the signed boundary is the identity, and its vertical anticommutator vanishes since the unsigned homotopy commutes with $d_E$ and raises $n$ by one. The same formulas hold at the augmented term. The homotopy takes each direct summand to a single summand and so is defined in every total degree. Exact conservativity of $U$ proves that $D(E)\to E$ is a quasi-isomorphism.

Choose any K-injective resolution $F\to I$ in $\A$. The adjunctions and the signs defining $D(E)$ give
\[
 \Hom^\bullet_\A(D(E),I)
 =\Tot_\Pi\bigl(\Hom^\bullet_{\A_n}(v_0^*UE,v_n^*UI)\bigr)_{n\ge0}.
\]
Indeed Hom exchanges the direct sum with the product, the internal sign in Hom degree $r$ is $-(-1)^{r+n}=-(-1)^{r-n}$, and passing from column $n$ to $n+1$ has coefficient $-(-1)^r(-1)^{n+1}=(-1)^{r-n}$. These give exactly \eqref{fresh-abd-eq-product-total}. The derived-limit lemma and Lemma~\ref{fresh-abd-lemma-unbounded-adjoints} identify this complex with the mixed right side of \eqref{fresh-abd-eq-kappa}. Precomposition by $D(E)\to E$ is precisely \eqref{fresh-abd-eq-kappa-model}, with only its zeroth component nonzero. It is a quasi-isomorphism by K-injectivity of $I$. This proves the mixed assertion for arbitrary $E,F$.
\end{proof}

\subsection{The two unbounded ordinary comparisons}
For a complex $E$, form $P(E)$ from the simplicial resolution of
Proposition~\ref{fresh-abd-proposition-first-resolution}, placing
$P_n(E^p)$ in degree $p-n$. Its internal and horizontal differentials
on column $n$ are
\[
 (-1)^n d_E,\qquad (-1)^n\partial_n.
\]
The augmentation $P(E)\to NE$ is a quasi-isomorphism. Indeed, at a
fixed level the operation appending the last vertex, without an
additional sign in this total convention, satisfies
$dH+Hd=1-j\epsilon$. This follows from
$\partial s=s\partial+(-1)^{n+1}$ and the naturality of $s$ in $E$.
Each direct summand goes to one summand; the homotopy is therefore
defined for all unbounded complexes.

Choose a K-injective representative $I$ of $F$ and a K-injective
replacement $NI\to J$ in $\B$. Lemma~\ref{fresh-abd-lemma-unbounded-adjoints}
makes both sides of
\[
 v_n^*UI\longrightarrow r_nJ
\]
K-injective. This quasi-isomorphism is therefore a homotopy equivalence.
Adjunction identifies the $n$th column of
$\Hom^\bullet_\B(P(E),NI)$ with
$\Hom^\bullet_{\A_n}(v_0^*UE,v_n^*UI)$.
The corresponding column with $J$ in the target is
$\Hom^\bullet_{\A_n}(v_0^*UE,r_nJ)$; the map between them is a
quasi-isomorphism. Lemma~\ref{fresh-abd-lemma-unbounded-product} compares their
product totals. The total with $J$ computes
$\RHom_\B(NE,NF)$.

The internal Hom sign is
$-(-1)^{r+n}=-(-1)^{r-n}$, and passage to the next cosimplicial
column has coefficient $-(-1)^r(-1)^{n+1}=(-1)^{r-n}$.
Thus the source total is precisely \eqref{fresh-abd-eq-product-total}.
Precomposition with $P(E)\to NE$ puts an equivariant Hom family in
column zero and has zero higher components. The mixed
Theorem~\ref{fresh-abd-theorem-mixed} therefore identifies the resulting map
with the canonical first comparison \eqref{fresh-abd-eq-chi-first}.

For the second nerve, apply
Proposition~\ref{fresh-abd-proposition-second-resolution} to the complex $I$,
and form
\[
 V(I)^r=\prod_{n\geq0}R^n(I)^{r-n},\qquad
 d=d_I+(-1)^q\delta
 \quad\text{on bidegree }(q,n).
\]
Products in $\B^{\mathrm o}$ are levelwise because of goodness.
The prepend-zero contraction commutes with $d_I$; multiplying it by
$(-1)^q$ gives a contraction of the augmented total at every level.
Each output uses one input coordinate, so the homotopy is defined on
the full product. Hence $N^{\mathrm o}I\to V(I)$ is a quasi-isomorphism.

Every column $r_{n*}^{\mathrm o}(v_n^*UI)$ is K-injective.
There are two useful ways to verify that $V(I)$ is K-injective.
First, for an acyclic $Z$, its Hom complex into $V(I)$ is the product
total of the acyclic Hom complexes into these columns, and
Lemma~\ref{fresh-abd-lemma-unbounded-product} applies. Second, truncate at
cosimplicial degree $b$. The finite total is K-injective by cones;
the projections form a degreewise split-surjective tower.
Its limit is K-injective by Stacks, Lemma 13.31.8, Tag 070G.
Neither argument assumes exact products of arbitrary sheaves.

To verify the Hom signs, the component of a map from $Z^p$ to
bidegree $(q,n)$ is multiplied by $(-1)^{np}$ in its identification
with the Hom double complex. The internal differential then has
the prescribed Hom sign, and the horizontal sign is $(-1)^{q-p}$.
For $Z=N^{\mathrm o}E$, evaluation adjunction identifies this complex
with \eqref{fresh-abd-eq-product-total}. The factor is $1$ in column zero.
Thus the canonical augmentation is again the one in
Theorem~\ref{fresh-abd-theorem-mixed}, proving \eqref{fresh-abd-eq-chi-second}.

\begin{proof}[Conclusion of Theorem~\ref{fresh-abd-theorem-ordinary}]
The preceding arguments prove both comparisons for arbitrary
unbounded $E,F$. Taking degree-zero cohomology and using shifts gives
full faithfulness. The module Ext assertions follow separately from
Corollary~\ref{fresh-abd-corollary-Ext}; exactness gives all boundedness restrictions.
\end{proof}
\begin{proof}[Proof of Theorems~\ref{fresh-abd-theorem-ordinary} and~\ref{fresh-abd-theorem-mixed}]
Section~\ref{fresh-abd-sec-unbounded-both} proves both ordinary comparisons and full faithfulness. For modules and injective second coefficients, Corollary~\ref{fresh-abd-corollary-Ext} gives the stated Ext computation.

The same section proves the mixed isomorphism, with the product model \eqref{fresh-abd-eq-product-total} and the specified augmentation. It remains to prove the spectral sequence. Take a module
$M$ in degree zero and an injective
resolution $F\to I^\bullet$ starting in
degree zero. The double complex is now
\[
 G^{q,n}=\Hom_{\A_n}(v_0^*UM,v_n^*UI^q),
 \qquad q,n\geq0.
\]
Exactness of $v_n^*U$ and
Lemma~\ref{fresh-abd-lemma-injectives} make
$v_n^*UF\to v_n^*UI^\bullet$ an injective
resolution. Internal cohomology in degree
$q$ is therefore exactly the Ext group
in \eqref{fresh-abd-eq-spectral}. The first-quadrant
filtration has finitely many terms in
each total degree, hence converges to
the cohomology of its total complex.
The mixed comparison identifies this
cohomology with $\Ext^{n+q}_{\A}(M,F)$.
The horizontal differential on the
internal degree-$q$ cohomology is
$(-1)^q\delta$, by
\eqref{fresh-abd-eq-product-total}. Its cofaces
are induced by \eqref{fresh-abd-eq-C-action},
giving exactly the stated $d_1$.
\end{proof}
\section{The essential images in the unbounded categories}

We first lift bounded-below objects using their truncations. Free extension and induction then give left adjoints to both unbounded nerves. An upper cohomological bound on their composites with the nerves identifies the units one degree at a time.

\begin{lemma}[Lifting a finite cohomology extension]
\label{fresh-abd-lemma-essential-image}
Let $\Phi:\A\to\mathcal D$ be exact and suppose its
functor $D^b(\A)\to D^b(\mathcal D)$ is fully faithful.
Then its essential image consists exactly of the
bounded complexes whose cohomology objects belong
to the abelian essential image of $\Phi$.
\end{lemma}
\begin{proof}
Exactness gives $H^r(\Phi E)=\Phi H^r(E)$,
which proves necessity. For sufficiency,
induct on the finite number of nonzero
cohomology objects of $K$. If this number
is zero, $K=0$ in the derived category.
If it is one, smart truncations identify
$K$ with its sole cohomology object in
the appropriate shift, which is in the
image. For the induction step, let $b$
be the largest nonzero cohomological
degree. The truncation triangle is
\[
 L=\tau_{\leq b-1}K\longrightarrow K
 \longrightarrow H^b(K)[-b]\xrightarrow{\delta}L[1].
\]
By induction choose $A\in D^b(\A)$
with $\Phi A\simeq L$, and write
$H^b(K)[-b]\simeq\Phi C$ with
$C=M[-b]$. Full faithfulness lifts
the connecting morphism to
$\widetilde\delta:C\to A[1]$.
Set $E=\Cone(\widetilde\delta)[-1]$.
It has bounded cohomology by its
triangle, so $E\in D^b(\A)$.

For precision about the connecting
sign, represent $\widetilde\delta$
by a bounded roof
$C\xleftarrow{\sim}C'\longrightarrow A[1]$.
Replace $C$ by $C'$ and use the same
letter for the new representative.
Then
\[
 E^r=A^r\oplus C^r,\qquad
 d_E(a,c)=(d_Aa-\widetilde\delta c,d_Cc).
\]
Let $i:A\to E$ be inclusion. Projection
$\Cone(i)\to C$ is a quasi-isomorphism:
its kernel is the cone of $\id_A$,
which is contractible. It has the
cochain section
\[
 c\longmapsto((0,c),\widetilde\delta c).
\]
The cochain identity follows from
$d_A\widetilde\delta+
\widetilde\delta d_C=0$.
The final projection
$\Cone(i)\to A[1]$ composed with
this section is $\widetilde\delta$.
Thus the distinguished triangle is
$A\to E\to C\xrightarrow{\widetilde\delta}A[1]$
with the specified positive connecting
map. Applying $\Phi$ identifies this
triangle with the truncation triangle
of $K$, giving $\Phi E\simeq K$.
This completes the finite induction.
\end{proof}

\begin{proof}[The bounded-below case of Theorem~\ref{fresh-abd-theorem-images}]
For either exact nerve $N'$, Lemma~\ref{fresh-abd-lemma-essential-image} applies on bounded complexes by Theorem~\ref{fresh-abd-theorem-ordinary}. Now let $K$ be bounded below by $l$ and suppose all its cohomology objects are in the abelian image. For each $n\ge l$ the bounded assertion lifts $\tau_{\le n}K$ to $E_n$ in $D^b(\A)$. These lifts have cohomology in $[l,n]$, since the exact nerve reflects zero objects by evaluation at level zero. Full faithfulness lifts the transition maps uniquely. Take their mapping telescope, the cone of identity minus the shift on $\bigoplus_n E_n$. Coproducts are exact here, and the identity minus shift on a countable direct sum is injective in each cohomological degree. Thus the cohomology of the telescope is the direct limit of the cohomologies and vanishes below $l$. The nerve preserves coproducts and triangles, so it carries this telescope to that of $\tau_{\le n}K$, canonically isomorphic to $K$ by the same argument on cohomology. Necessity follows from exactness.
\end{proof}

\begin{proposition}[Left adjoints to both unbounded nerves]\label{fresh-abd-proposition-diagram-unbounded-images}
Both nerves have left adjoints on the unbounded derived categories.
\end{proposition}

\begin{proof}
Write $P$ for induction as in Lemma~\ref{fresh-abd-lemma-unbounded-adjoints}.
For a second-total complex $Z$, put $L_nZ=Pv_{n!}Z_n$. Its defining adjunction gives
\[
 \Hom_\A(L_nZ,F)=\Hom_{\A_n}(Z_n,v_n^*UF)
\]
for modules. The cosimplicial operations on the right supply simplicial maps on the left by Yoneda. Use the signed direct-sum total of Section~\ref{fresh-abd-sec-unbounded-both} to define $LZ$. Each column is exact as a functor of $Z$. The subcomplex with horizontal indices at most $b$ has a finite filtration by shifted columns, and the total is the exact filtered union of these subcomplexes. Thus $L$ preserves quasi-isomorphisms. For a K-injective $I$ in $\A$, the evaluation adjunction for $V(I)$ from the second ordinary comparison gives
\[
 \Hom^\bullet_\A(LZ,I)=\Hom^\bullet_{\B^{\mathrm o}}(Z,V(I))
\]
with the sign $(-1)^{np}$ of that comparison. This gives the left adjoint to $N^{\mathrm o}$.

For a first-total complex $K$, let $r_{i!}$ be free extension from level $i$ as in Lemma~\ref{fresh-abd-lemma-evaluation-adjoints}. Form its augmented bar resolution. In horizontal degree $n$ the summands of the resolution are
\[
 r_{i_n!}\,X(\gamma)^*K_{i_0},\qquad
 [i_0]\longrightarrow\cdots\longrightarrow[i_n],\quad
 \gamma:[i_0]\longrightarrow[i_n].
\]
The first face uses the transition of $K$, the internal faces compose two arrows, and the last uses free extension along the last arrow. Identities give the degeneracies. At level $j$ a summand carries an additional arrow $[i_n]\to[j]$. Appending this arrow to the string and placing $\id_{[j]}$ in the final position gives a contracting extra degeneracy. It also gives the section in augmented degree $-1$. As in Proposition~\ref{fresh-abd-proposition-first-resolution}, the signed contraction commutes with the internal differential before the total signs are inserted. The signed direct-sum total therefore resolves $K$.

Replace $r_{i_n!}W$ in this formula by $Pv_{i_n!}W$, where $W=X(\gamma)^*K_{i_0}$. The faces and degeneracies transpose uniquely using
\[
 \Hom_{\B}(r_{i!}W,NF)=\Hom_{\A_i}(W,v_i^*UF)
   =\Hom_\A(Pv_{i!}W,F).
\]
Call the signed direct-sum total $L'K$. Its columns preserve quasi-isomorphisms by exactness of pullback, $P$, the final-vertex left adjoints, and coproducts. The finite-column filtration again shows that $L'$ descends to derived categories. To check derived adjunction take a K-injective $I$ in $\A$ and a K-injective replacement $NI\to J$ in $\B$. Every map $v_i^*UI\to r_iJ$ is a homotopy equivalence of K-injectives. In the Hom out of a bar column the resulting comparison is a product of homotopy equivalences of complexes of abelian groups, one per string. Lemma~\ref{fresh-abd-lemma-unbounded-product} compares their product totals. The total for $NI$ is $\Hom^\bullet_\A(L'K,I)$ by the displayed identity, while the total for $J$ is Hom from the bar resolution of $K$ into $J$. The latter computes $\RHom_\B(K,NI)$. This natural comparison gives the left adjoint to $N$.
\end{proof}

\begin{proof}[The unbounded case of Theorem~\ref{fresh-abd-theorem-images}]
Let $\Phi$ be either nerve and $L$ its derived left adjoint. Since $\Phi$ is $t$-exact, $L$ carries $D^{\le a}$ into $D^{\le a}$: test against all objects in $D^{\ge a+1}$ by adjunction. The same upper bound therefore holds for $\Phi L$. Full faithfulness identifies the essential image with the objects on which the unit $K\to\Phi LK$ is an isomorphism.

Suppose the cohomology modules of $K$ are in the abelian image. Each $\tau_{\ge a}K$ has this property and belongs to the established bounded-below image. In the natural square comparing the units of $K$ and $\tau_{\ge a}K$, the fibers of the vertical arrows are $\tau_{<a}K$ and $\Phi L\tau_{<a}K$. Both have cohomology only in degrees $\le a-1$. For each fixed $r$ choose $a<r$. Both vertical arrows then induce isomorphisms on $H^r$, and the unit of the truncation is already an isomorphism. This proves the assertion in all degrees. The converse follows from exactness.

For the vertex formulation one can check directly on modules. In the first total category write $\lambda_n:v_n^*M_0\to M_n$ for the last transition. If these are invertible, transport the first transition $s^*M_0\to M_1$ by $\lambda_1^{-1}$ to obtain an action on $M_0$. Pulling to $X_2$ shows its composite on edges $(0,1),(1,2)$ equals the action on $(0,2)$ by the transition composition rule. The repeated vertex gives the unit. More generally for any $\alpha:[m]\to[n]$ transport its transition by $\lambda_m,\lambda_n$. The resulting map is the action along $(\alpha(m),n)$, since the composite from the final vertex of $[m]$ selects vertex $\alpha(m)$. Thus the $\lambda_n$ give an isomorphism $NM_0\simeq M$. In the second total category transport $M_1\to t^*M_0$ by the inverse of $M_1\to s^*M_0$. The same composition on $X_2$ gives its cocycle, and every transported transition is the action on $(0,\alpha(0))$. This gives $M\simeq N^{\mathrm o}M_0$. The required vertex maps are identities on actual nerves. Applying this argument to cohomology proves both vertex tests, since all transition pullbacks are exact. Evaluation at zero reflects all cohomological bounds.
\end{proof}
\section{Canonical base change on final-vertex coefficients}
\begin{lemma}[Base change on final-vertex coefficients]\label{fresh-abd-lemma-diagram-restricted-mate}
Let $p_{a,r}:X_{a+r}\to X_a$ retain the initial $a+1$ vertices, and let $\alpha:[a]\to[b]$ preserve the last vertex. Extend it by $r$ new final vertices to $\alpha^{+r}:[a+r]\to[b+r]$. The canonical base-change map in the prefix square is an isomorphism on every coefficient $v_{a+r}^*J$ pulled back from the final vertex. In particular the map in \eqref{fresh-abd-eq-two-sided} is an isomorphism on $v_n^*J$ for every module $J$ on $X_0$, even under the one-sided hypothesis alone.
\end{lemma}

\begin{proof}
Write $T=UQ=s_*t^*$. We show that the canonical map
\[
 X(\alpha)^*p_{a,r*}v_{a+r}^*J \longrightarrow
   p_{b,r*}X(\alpha^{+r})^*v_{a+r}^*J
\]
identifies both sides with $v_b^*T^rJ$. For $r=1$, the isomorphism $v_a^*TJ\to p_{a,1*}v_{a+1}^*J$ is \eqref{fresh-abd-eq-one-sided} on $t^*J$, and is the defining equality for $a=0$. Its adjoint is the last-edge evaluation $\epsilon_{a,a+1}$. Pull it back along $\alpha^+$: last-vertex preservation makes that pullback $\epsilon_{b,b+1}$. Thus the square between the two evaluations and the canonical base-change arrow commutes by adjunction. Both evaluations are isomorphisms before taking adjoints, so this proves the assertion for one added vertex. For $r>1$ factor each prefix projection into its last deletion followed by the shorter prefix. Base-change mates for a composite of squares are the composites of the mates, by the two successive adjunctions. The one-step assertion for $\alpha^{+(r-1)}$ replaces the last pushforward on each side by the preceding final-vertex pullback of $TJ$. Apply the induction hypothesis to that coefficient and $r-1$. For the final assertion take $a=0$, $b=1$, with $\alpha$ selecting vertex $1$, and $r=n$. The extended map omits vertex zero, giving exactly \eqref{fresh-abd-eq-two-sided}. The constructions apply degree by degree to any complex.
\end{proof}

The lemma also gives a levelwise consequence for any K-injective first-total representative $J$ of an object in the image of $N$. The maps $v_n^*J_0\to J_n$ are quasi-isomorphisms between K-injectives by Lemma~\ref{fresh-abd-lemma-unbounded-adjoints}. They are homotopy equivalences. Naturality of the mate thus implies that \eqref{fresh-abd-eq-two-sided} on $J_n$ is a homotopy equivalence, since additive functors preserve chain homotopies. This is one way to compare the right adjoint of $N$ with a split endpoint resolution. This coefficient restriction does not assert the unrestricted two-sided axiom.

\section{A second proof of the unbounded essential images}
This argument is independent of the explicit bar constructions of the
derived left adjoints. It is useful when a product-preserving enhanced
embedding is available.

\begin{lemma}[Derived products]\label{fresh-abd-lemma-derived-products}
Both derived nerves preserve arbitrary products and coproducts.
\end{lemma}
\begin{proof}
Coproducts are degreewise in Grothendieck derived categories
\citep[Tag 07D9]{Stacks}, so the assertion follows from exactness
and ordinary coproduct preservation. For $N$, evaluation on $\B$
is right adjoint to the exact $r_{n!}$, and $v_n^*U$ is right
adjoint to the exact $Pv_{n!}$. Their derived functors preserve products.
Since $r_nN=v_n^*U$ and evaluations detect quasi-isomorphisms,
the map
\[
 N\Bigl(\prod_\lambda E_\lambda\Bigr)\longrightarrow
 \prod_\lambda NE_\lambda
\]
is an isomorphism.

For $N^{\mathrm o}$, choose K-injective representatives $I_\lambda$.
Their degreewise product $I$ is K-injective and computes the derived
product \citep[Lemma 13.31.5, Tag 070G]{Stacks}. Every constituent
functor of $V$ preserves products: $U$ and $v_n^*$ do so by goodness,
$r_{n*}^{\mathrm o}$ is a right adjoint, and products can be rearranged.
Consequently
\[
 V\Bigl(\prod_\lambda I_\lambda\Bigr)
 \simeq\prod_\lambda V(I_\lambda).
\]
The left side resolves $N^{\mathrm o}I$, while the right side is
K-injective and computes the derived product of the second nerves.
This proves the claim without assuming that second-total evaluation
preserves K-injectives.
\end{proof}

\begin{lemma}[Cohomological image from a left adjoint]
\label{fresh-abd-lemma-relative-cogenerator}
Let $j:\mathcal C\to\mathcal E$ be an exact fully faithful functor
between Grothendieck abelian categories. Suppose its canonical enhanced
derived functor is fully faithful and preserves products and coproducts;
suppose
\[
 \Ext_{\mathcal E}^q(jM,jI)=0
 \quad(q>0,\ M\in\mathcal C,\ I\text{ injective in }\mathcal C);
\]
and suppose the class $\mathcal T$ of complexes with cohomology in
$j\mathcal C$ is closed under cones. Then $\mathcal T$ is exactly
the derived essential image.
\end{lemma}
\begin{proof}
The stable derived enhancements are presentable
\citep[Proposition 1.3.5.21]{LurieHA}. An exact functor preserves
all colimits if it preserves coproducts, and dually all limits if
it preserves products \citep[Proposition 1.4.4.1(2)]{LurieHA}.
The enhanced $j$ is therefore accessible and limit-preserving.
The adjoint functor theorem supplies a left adjoint $L$
\citep[Corollary 5.5.2.9(2)]{LurieHTT}. It is exact because left
adjoints between stable categories preserve finite colimits.

For $K\in\mathcal T$ and injective $I$, we claim
\begin{equation}\label{fresh-abd-eq-relative-cogenerator}
 \Hom_{D(\mathcal E)}(K,jI[-r])
 \simeq\Hom_{\mathcal E}(H^rK,jI).
\end{equation}
T-structure orthogonality removes $\tau_{\le r-1}K$ and its shift
from the source. Write $K_m=\tau_{\le m}\tau_{\ge r}K$.
Finite Postnikov induction and the Ext vanishing give
\[
 \Hom(K_m,jI[-r])=\Hom(H^rK,jI),
\]
and for $m\ge r+1$,
\[
 \Hom(K_m[1],jI[-r])=\Hom(H^{r+1}K,jI).
\]
Both inverse systems are eventually constant. Exact filtered colimits
give $\tau_{\ge r}K=\operatorname{hocolim}_mK_m$.
The Hom exact sequence for a sequential homotopy colimit has zero
$\lim^1$ term here; this proves \eqref{fresh-abd-eq-relative-cogenerator}
\citep[Section 13.33, especially Tag 0949]{Stacks}.

For $K\in\mathcal T$ take the unit triangle
\[
 K\longrightarrow jLK\longrightarrow Z\longrightarrow K[1].
\]
Full faithfulness gives $Lj\simeq1$, hence $LZ=0$.
Closure under cones gives $Z\in\mathcal T$. By adjunction and
\eqref{fresh-abd-eq-relative-cogenerator},
\[
 0=\Hom(Z,jI[-r])=\Hom_{\mathcal E}(H^rZ,jI).
\]
Write $H^rZ=jM_r$. Full faithfulness gives
$\Hom_{\mathcal C}(M_r,I)=0$ for every injective $I$.
Enough injectives imply $M_r=0$, so $Z=0$. This proves sufficiency;
necessity follows from exactness.
\end{proof}

Apply the lemma to the two nerves. Theorem~\ref{fresh-abd-theorem-ordinary}
gives full faithfulness and relative Ext vanishing;
Lemma~\ref{fresh-abd-lemma-derived-products} gives the product conditions.
The vertex descriptions make the cohomological classes closed under
cones, because the vertex inverse images are exact.
This proves Theorem~\ref{fresh-abd-theorem-images} again.
The only truncation limit used is a homotopy colimit of bounded
upper truncations of a bounded-below object. No left-completeness
assumption occurs; indeed a Grothendieck derived category need not
be left complete \citep[Warning 1.3.5.22]{LurieHA}.

\endgroup

\paragraph{Classical source.}
The corresponding classical constructions are due to Luc Illusie,
\emph{Complexe cotangent et d\'eformations II}, VI 8.1--8.4
\citep{C5B33IllusieII1972}. Proposition 8.1.6 leaves its proof to the
reader, and the proof of 8.3.3 is described as analogous to 8.3.2.
Theorems 8.4.2 and 8.4.8 are stated for \(E\in D^-\), \(F\in D^+\), and
Corollary 8.4.2.1 gives the essential-image criterion on \(D^b\). The
proofs above give the unbounded assertions.

\subsection{Unbounded comparisons for an internal group action}
\begin{theorem}[All sheaf modules on a group-action nerve]
\label{c5agbasic33:686}
Let \(S\) be a scheme, let \(G\) be any group scheme over \(S\),
and let \(Y\) be an \(S\)-scheme with a \(G\)-action.  Write
\(\mathscr T\) for the big fppf topos of \(S\), and let \(R\)
be a ring object of \(\mathscr T\).  Form the internal action
groupoid, with nerve \(C_n=G^n\times_S Y\), and set
\[
 X_n=\mathscr T/C_n,\qquad
 \mathcal A_n=\operatorname{Mod}(X_n,R|_{X_n}).
\]
Every transition inverse image has an exact left adjoint on these
module categories.  The last-edge and first-edge canonical
base-change mates are isomorphisms, on both sets and modules.
Consequently this is a good two-sided pseudo-category in the
terminology of the preceding diagram comparison, and all final-vertex
inverse images preserve injectives.

Let \(\mathcal A\) be the category of equivariant \(R|_Y\)-modules,
and let \(\mathcal B\) and \(\mathcal B^{\mathrm o}\) be the two
diagram categories, with transitions respectively
\(X(\alpha)^*K_m\longrightarrow K_n\) and
\(K_n\longrightarrow X(\alpha)^*K_m\).
The final-vertex and first-vertex nerves
\((NM)_n=v_n^*M\) and \((N^{\mathrm o}M)_n=v_0^*M\) satisfy,
for all unbounded \(E,F\in D(\mathcal A)\),
\begin{align*}
 \operatorname{RHom}_{\mathcal A}(E,F)
 &\simeq\operatorname{RHom}_{\mathcal B}(NE,NF),\\
 \operatorname{RHom}_{\mathcal A}(E,F)
 &\simeq\operatorname{RHom}_{\mathcal B^{\mathrm o}}
                  (N^{\mathrm o}E,N^{\mathrm o}F),\\
 \operatorname{RHom}_{\mathcal A}(E,F)
 &\simeq\operatorname{Rlim}_{\Delta}
                  \operatorname{RHom}^{!}(N^{\mathrm o}E,NF).
\end{align*}
The first nerve has precisely those objects of \(D(\mathcal B)\)
whose final-vertex maps \(v_n^*K_0\longrightarrow K_n\) are
quasi-isomorphisms.  The analogous criterion for the opposite nerve
uses \(K_n\longrightarrow v_0^*K_0\).  Equivalently, every
cohomology object must belong to the corresponding abelian nerve
image.

For modules \(M,F\in\mathcal A\) there is the first-quadrant
spectral sequence
\[
 E_1^{n,q}=\operatorname{Ext}_{\mathcal A_n}^{q}
               (v_0^*M,v_n^*F)
 \Longrightarrow\operatorname{Ext}_{\mathcal A}^{n+q}(M,F).
\]
These are assertions about all sheaf modules.  No flatness or
smoothness of \(G\) is assumed.
\end{theorem}

\paragraph{Proof strategy and method.}
Illusie's bounded internal-category comparison motivates checking the
slice hypotheses first.  The decisive point is that dependent direct
sums are exact for the pulled-back coefficient ring and identify the
specified base-change mates.  Once these facts are proved, the complete
unbounded diagram theorems already printed in this chapter apply with
their actual hypotheses; the module spectral sequence then uses only a
first-quadrant double complex.  This separates the unbounded argument
from the bounded convergence calculation.

\begin{proof}
We first verify the slice hypotheses, including the particular
canonical mates required by the diagram theorems.  If \(f:U\to V\)
is a morphism in a topos, inverse image from the slice over \(V\)
to the slice over \(U\) has the dependent-sum left adjoint on sets.
For modules over a ring pulled back from the original topos, its
module left adjoint is the dependent direct sum
\[
 (f_!M)_v=\bigoplus_{u\in U_v}M_u.
\]
This formula is internal to the topos: it describes a module by the
universal property of finite formal sums, and does not assume that
the topos has enough points.  A map from this sum to \(L_v\) is
exactly a family of maps \(M_u\to L_{f(u)}\), giving
\(f_!\dashv f^*\).

The direct-sum construction is exact.  This can be checked locally
on generalized sections.  Each section is locally a finite sum of
terms from the indicated fibers.  For an epimorphism of families,
the finitely many terms lift after a common covering refinement.
For a kernel, the defining finite relations are checked after a
covering refinement, and the zero relation is exactly the sum of
the relations in the separate fiber modules.  Thus an injective
family map stays injective, and kernels as well as epimorphisms
are preserved.  Equivalently, this is the usual exact extension by
zero for a localization of topoi, constructed by the dependent
direct sum \citep[Lemma 18.19.3, Tag 03DJ]{Stacks}.  The assertion also applies to the ring objects here,
because every coefficient ring is an actual inverse image of
\(R\); no additional tensor product changing the coefficient ring
is being inserted.

Consider a cartesian square of objects
\[
 \begin{array}{ccc}
 U'&\xrightarrow{g'}&U\\
 {\scriptstyle f'}\downarrow&&\downarrow{\scriptstyle f}\\
 V'&\xrightarrow{g}&V.
 \end{array}
\]
The indexing fibers in the direct sums give the canonical
isomorphism \(f^*g_!\simeq g'_!f'^*\).  For a module \(M\)
over \(V'\) and a module \(N\) over \(U\), the resulting
adjunction chain is
\begin{align*}
 \operatorname{Hom}_{V'}(M,g^*f_*N)
 &\simeq\operatorname{Hom}_{V}(g_!M,f_*N)\\
 &\simeq\operatorname{Hom}_{U}(f^*g_!M,N)\\
 &\simeq\operatorname{Hom}_{U}(g'_!f'^*M,N)\\
 &\simeq\operatorname{Hom}_{U'}(f'^*M,g'^*N)\\
 &\simeq\operatorname{Hom}_{V'}(M,f'_*g'^*N).
\end{align*}
Yoneda identifies this isomorphism with the base-change mate
\(g^*f_*\longrightarrow f'_*g'^*\) obtained from the pulled-back
counit.  The same argument with dependent sums proves the statement
on sets.  In particular, it proves an isomorphism for the required
canonical transformation, not merely an unlabeled isomorphism
between its source and target functors.

Write a point of the internal nerve as a string of composable
arrows with its vertices.  Appending the last arrow identifies
\(C_{n+1}\) with \(C_n\times_{C_0}C_1\), where the fiber product
matches the last vertex of the first factor with the initial vertex
of the second.  Prepending the first arrow gives the corresponding
identification \(C_1\times_{C_0}C_n\).  These are identities for
the nerve of an internal category, obtained by composing or
forgetting arrows, so they hold in the ambient topos without any
scheme-theoretic flatness condition.  The two edge squares are
therefore cartesian squares of objects of \(\mathscr T\).  The
preceding base-change calculation gives exactly the last-edge and
first-edge mates of the diagram comparison.

Every transition is itself a morphism between slices.  The first
paragraph gives its left adjoint on sets and its exact left adjoint
on modules.  This verifies goodness.  In particular, a final-vertex
inverse image is right adjoint to an exact functor.  It preserves
injectives: applying its left adjoint to a monomorphism preserves
that monomorphism, and the adjunction converts the injective
extension property into the required one.  Thus condition
\(\mathrm{(I)}\) of Theorem~\ref{fresh-abd-theorem-coinduction}
holds.

All hypotheses of Theorems~\ref{fresh-abd-theorem-ordinary},
\ref{fresh-abd-theorem-mixed}, and
\ref{fresh-abd-theorem-images} have now been verified with the
specified cartesian coefficient rings and the specified canonical
mates.  Applying those complete unbounded comparisons gives the
three displayed isomorphisms and both essential-image criteria.
Their proofs already construct the two distinct nerve resolutions,
the signed direct-sum contraction before applying Hom, and the
derived-left-adjoint argument for the unbounded essential images.
No bounded comparison is being extended by an unproved convergence
or completeness assertion here.

Finally, for modules choose a nonnegative injective resolution
\(F\to I^\bullet\) in \(\mathcal A\).  The forgetful and
final-vertex functors send its injective terms to injectives by
Theorem~\ref{fresh-abd-theorem-coinduction} and the preceding
verification of \(\mathrm{(I)}\).  Hence the vertical cohomology
of
\[
 \operatorname{Hom}_{\mathcal A_n}(v_0^*M,v_n^*I^q),
 \qquad n,q\geq0,
\]
is the displayed \(E_1^{n,q}\).  The horizontal augmentation is
the one in the mixed comparison.  The two first-quadrant
filtrations therefore give the asserted abutment; each total degree
has finitely many terms.  This last spectral-sequence assertion
does not supply, and is not used to justify, the earlier unbounded
comparisons.
\end{proof}

\paragraph{Classical comparison.}
Illusie's internal-category example \citep[VI, 8.4.4]{C5B33IllusieII1972}
provides the bounded comparison and spectral sequence. The unbounded
assertions here follow from the complete diagram comparisons above,
after the explicit verification of their slice hypotheses.

\subsection{A group supported on a closed fiber}
\begin{theorem}[The pinched Hopf algebra and its multiplicative cohomology]
\label{c5agbasic33:687}
Let \(A\twoheadrightarrow k\) be a surjection of commutative
rings, and let \(H=\operatorname{Spec}R\) be an affine group
scheme over \(k\), with counit \(\epsilon:R\to k\).  The ring
\(C=A\times_kR\) has a natural commutative Hopf \(A\)-algebra
structure.  Its group scheme \(G=\operatorname{Spec}C\)
restricts to \(H\) on \(\operatorname{Spec}k\) and to the
trivial group on the open complement of that closed subscheme.

For the classifying group topoi, with their structure-sheaf
coefficients, there is a natural isomorphism of graded
\(A\)-algebras
\[
 H^*(BG,\mathcal O)\simeq A\times_k H^*(BH,\mathcal O).
\]
Here \(A\) and \(k\) are placed in degree zero, and the map
on the right is projection onto \(H^0(BH,\mathcal O)=k\).
The cochain description giving this isomorphism is functorial
under every homomorphism \(A\to A'\).  The assertion does not
require a nonflat cohomology base-change isomorphism.
\end{theorem}

\paragraph{Proof strategy and method.}
The split counit isolates the augmentation ideal, so tensor powers and
the Hopf operations can be checked directly in the fiber product.
The covering method of SGA~4 and Cassou--Nogu\`es, Chinburg, Morin and
Taylor then reduces classifying-topos cohomology to affine cochains.
Keeping the section in the underlying topos makes that cover available
without flatness of the group.  Normalization leaves the same positive
cochain algebra over both bases, which proves the multiplicative
comparison and explains precisely why arbitrary cochain base change
does not assert nonflat cohomology base change.

\begin{proof}
Put \(J=\ker\epsilon\) and \(I=\ker(A\to k)\).  The unit
of \(R\) splits its counit as \(k\)-modules.  Thus
\[
 R=k\oplus J,\qquad C=A\oplus J,
\]
where the \(A\)-action on \(J\) factors through \(k\).
In this notation the multiplication of \(C\) is
\[
 (a,j)(a',j')=(aa',\overline a j'+\overline {a'}j+jj').
\]
For every \(n\geq0\), expand the tensor power of this direct
sum by the subsets of \(\{1,\ldots,n\}\).  The empty subset
contributes \(A\).  A nonempty subset of size \(s\) contributes
\(J^{\otimes_k s}\), since tensor products of \(k\)-modules
over the quotient ring \(A\) are tensor products over \(k\).
Consequently the natural homomorphism is an isomorphism of rings
\begin{equation}\label{c5agbasic33:687-tensors}
 C^{\otimes_A n}\simeq A\times_kR^{\otimes_k n}.
\end{equation}
For \(n=0\) this reads \(A\simeq A\times_k k\).
Multiplicativity follows from the same expansion: in an occupied
tensor factor one uses the product of \(J\), and scalar factors
act through their images in \(k\).

For \((a,r)\in A\times_kR\), define its comultiplication to
be the element corresponding under
\eqref{c5agbasic33:687-tensors}, with \(n=2\), to
\((a,\Delta_R(r))\).  This pair belongs to the fiber product
because \((\epsilon\otimes\epsilon)\Delta_R(r)
=\epsilon(r)=\overline a\).  Define the counit by
\((a,r)\mapsto a\), the unit by
\(a\mapsto(a,\overline a\,1)\), and the antipode by
\((a,r)\mapsto(a,S_R(r))\).  The ring homomorphism properties
and all Hopf identities can now be checked in the two components
of \eqref{c5agbasic33:687-tensors}, including \(n=3\) for
coassociativity.  They reduce to the corresponding identities of
\(R\) and of the trivial Hopf algebra \(A\), so they hold.

Base change to \(k\) gives \(k\oplus J=R\).  On the open
complement of \(V(I)\), the module \(J\) vanishes: this open
is covered by the \(D(i)\), \(i\in I\), and \(iJ=0\).
There the Hopf algebra is just the structure ring, so its group
is trivial.  These conclusions use no flatness of \(R\) over
\(k\).

We give the cohomology calculation in the precise category in which
its cover exists.  For a group object \(G\) of a topos
\(\mathscr T\), let \(B_G\mathscr T\) be the topos of left
\(G\)-objects.  The forgetful functor creates and reflects
epimorphisms: the image of an equivariant morphism in
\(\mathscr T\) is a stable subobject, hence is its image among
\(G\)-objects as well.  The free object \(E_G\), whose
underlying object is \(G\) with left translation, consequently
maps epimorphically to the final object.  After forgetting the
action this map has the unit section.  No equivariant section is
asserted.

The equivalence
\[
 (B_G\mathscr T)/E_G\simeq\mathscr T
\]
is explicit.  An equivariant object \(Z\to G\) is sent to its
fiber \(Z_e\) over the unit; conversely \(V\) is sent to
\(G\times V\to G\).  The isomorphism from this second
construction back to \(Z\) sends \((g,z)\) to \(gz\),
and its inverse sends an element with image \(g\) to
\((g,g^{-1}z)\).  These are morphisms defined by group operations,
so the calculation is valid on generalized elements in any topos.
Applying it to the first free factor gives
\[
 (B_G\mathscr T)/E_G^{n+1}\simeq\mathscr T/G^n.
\]
The quotient coordinates \(g_0^{-1}g_1,\ldots,g_0^{-1}g_n\),
and then consecutive quotients, identify the resulting transitions
with the usual inhomogeneous group nerve.

The epimorphism \(E_G\to1\) therefore gives the covering
Cartan--Leray spectral sequence
\begin{equation}\label{c5agbasic33:687-cover}
 E_1^{n,q}=H^q(\mathscr T/G^n,\mathcal O)
 \Longrightarrow H^{n+q}(B_G\mathscr T,\mathcal O).
\end{equation}
For completeness, its double complex is obtained by applying the
\v Cech construction to an injective resolution.  The augmented
\v Cech resolution is exact after pullback along the epimorphism,
where inserting its section supplies an extra degeneracy; this
pullback is conservative.  Localization on module sheaves has the
exact dependent-direct-sum left adjoint established in the
preceding proof, so it preserves injectives.  The vertical
cohomology is thus the cohomology of the indicated slices.  The
other filtration gives the cohomology of the original coefficient.
All terms lie in the first quadrant, so every total degree uses
only finitely many terms.  This is the covering construction of
SGA~4, V, 3.1--3.5, and the flat-topos construction in the proof of
\cite[Lemmas 3.5--3.6 and formula (13)]{C5B33CassouNogues2013}.

Take now \(\mathscr T\) to be the big fppf topos of
\(\operatorname{Spec}A\) and \(G=\operatorname{Spec}C\).
The slice in degree \(n\) is the big fppf topos of the affine
scheme \(\operatorname{Spec}(C^{\otimes_A n})\).
Quasi-coherent fppf comparison and affine vanishing, in Stacks
Tags~03DW and~01XB, give zero for its higher structure-sheaf
cohomology.  Thus \eqref{c5agbasic33:687-cover} identifies
\(R\Gamma(BG,\mathcal O)\) with the normalized cochain
complex of the cosimplicial algebra \(C^{\otimes_A\bullet}\).
Its cofaces insert units at the ends and apply \(\Delta_C\)
to an interior factor; its codegeneracies apply \(\epsilon_C\)
to a factor.  The front/back \v Cech cup product is the ordinary
cohomology cup product.  On the displayed inhomogeneous cochains
it concatenates the tensor factors.  This identifies products as
well as the underlying cohomology groups.

The split tensor expansion proves that normalization is
\[
 N^0(C)=A,\qquad N^n(C)=J^{\otimes_k n}\quad(n>0).
\]
Indeed, applying a codegeneracy to an unoccupied tensor factor is
the identity on the corresponding subset summand; belonging to all
its kernels therefore removes every summand with an unoccupied
factor.  The full subset summand is killed by every codegeneracy.
For \(R\), the same description has \(k\) in degree zero.
Both degree-zero differentials vanish, since their two scalar
cofaces agree.  In positive degrees the normalized differential is
the alternating sum of the reduced comultiplications
\(\overline\Delta(j)=\Delta_R(j)-1\otimes j-j\otimes1\).
It is the same in both complexes.  The positive-degree cup
products are the same concatenations, and multiplication by a
degree-zero element of \(A\) acts through \(A\to k\).
Taking cohomology proves the asserted graded algebra isomorphism,
including \(H^0(BG,\mathcal O)=A\) and
\(H^0(BH,\mathcal O)=k\).

Finally let \(A\to A'\) be arbitrary, put
\(k'=A'/IA'=k\otimes_A A'\), and set
\(J'=J\otimes_k k'\) and \(R'=R\otimes_k k'\).
The split description, rather than a preservation assertion for
unsplit fiber products, gives
\[
 C\otimes_A A'=A'\oplus J'
 \simeq A'\times_{k'}R'.
\]
The tensor-power identifications, all Hopf maps, all cofaces and
codegeneracies, and the front/back products commute with this
base change.  The resulting map of cochain algebras proves the
claimed functoriality.  It makes no identification between a tensor
product of a cohomology group and cohomology after a nonflat base
change.
\end{proof}

\paragraph{Pinching and the covering construction.}
The affine fiber product is the pinching construction of
\citet[Theorem 5.1]{C5B33Ferrand2003}. Its explicit split form gives the
Hopf operations and arbitrary change of base used here. The classifying
cover is the one of \citet[Lemmas 3.5--3.6]{C5B33CassouNogues2013},
with the unit section in the underlying topos.

\begin{corollary}[The additive height-one closed fiber]
\label{c6diag:alpha-pinched}
Let \(p\) be prime, let \(A=\mathbf F_p[t]\), and give
\[
  G=\operatorname{Spec}A[z]/(tz,z^p)
\]
the group law for which \(z\) is primitive.  For the classifying
group topos and its structure-sheaf coefficients there is an
isomorphism of graded \(A\)-algebras
\[
 H^*(BG,\mathcal O)\cong
 \begin{cases}
 A\times_{\mathbf F_2}\mathbf F_2[u],&p=2,\quad |u|=1,\\
 A\times_{\mathbf F_p}
   \bigl(\bigwedge_{\mathbf F_p}(u)\otimes_{\mathbf F_p}
                 \mathbf F_p[v]\bigr),
       &p>2,\quad |u|=1,\quad |v|=2.
 \end{cases}
\]
The two maps defining each fiber product are \(t\mapsto0\) and
the augmentation in degree zero.  In particular, \(t\) annihilates
every positive-degree cohomology class.
\end{corollary}

\begin{proof}
Put \(k=\mathbf F_p\) and \(R=k[z]/(z^p)\), with primitive
\(z\).  There is an isomorphism of augmented Hopf \(A\)-algebras
\[
 A[z]/(tz,z^p)\cong A\times_k R.
\]
Indeed, both sides are \(A\oplus zk[z]/(z^p)\), with \(A\)
acting on the second summand through \(k\); the primitive
coproduct, counit and antipode agree on \(z\).  Theorem~\ref{c5agbasic33:687}
reduces the assertion to the multiplicative cohomology of
\(\alpha_p=\operatorname{Spec}R\).

Let \(D=\operatorname{Hom}_k(R,k)\) with its convolution
multiplication, and let \(e\) extract the coefficient of \(z\).
If \(\epsilon_i\) extracts the coefficient of \(z^i\), the
binomial coproduct gives
\[
 e^i=i!\epsilon_i\quad(0\leq i<p),\qquad e^p=0.
\]
Since \(i!\ne0\) in \(k\) for \(i<p\), it follows that
\(D=k[e]/(e^p)\).  Finite-dimensional Hopf duality identifies
\(R\)-comodules with \(D\)-modules and invariants with
\(\operatorname{Hom}_D(k,-)\).  Equivalently, the normalized
cobar complex of \(R\) is obtained by applying
\(\operatorname{Hom}_D(-,k)\) to the normalized bar resolution
of \(k\).  Its front/back cup product is the Yoneda product.
Thus the multiplicative calculation is
\(\operatorname{Ext}^*_D(k,k)\).

Take the augmented free resolution with \(P_n=D\) for every
\(n\geq0\), with augmentation \(P_0\to k\), and with
\[
 d_n=
 \begin{cases}
 e,&n\text{ odd},\\
 e^{p-1},&n>0\text{ even}.
 \end{cases}
\]
It is exact because in \(D\)
\[
 \operatorname{ann}(e)=(e^{p-1}),\qquad
 \operatorname{ann}(e^{p-1})=(e).
\]
Applying \(\operatorname{Hom}_D(-,k)\) gives zero differentials,
so every Ext degree has dimension one over \(k\).

The identity maps \(P_{n+2}\to P_n\) are a comparison map
for the degree-two generator \(v\), since the differentials
are two-periodic.  Consequently multiplication by \(v\) is
nonzero, and hence bijective, in every degree.  To determine
the degree-one square without any appeal to a dimension count,
lift its augmentation cocycle by the maps
\[
 a_n:P_{n+1}\longrightarrow P_n,\qquad
 a_n=
 \begin{cases}
 1,&n\text{ even},\\
 e^{p-2},&n\text{ odd}.
 \end{cases}
\]
They satisfy \(d_na_n=a_{n-1}d_{n+1}\) for \(n\geq1\)
and therefore are comparison maps on successive syzygies for
the Yoneda class \(u\).  The representative of \(u^2\) in
\(\operatorname{Hom}_D(P_2,k)\) is augmentation after
\(a_0a_1=e^{p-2}\).  It is zero when \(p>2\), and is
the nonzero generator when \(p=2\).  The two-periodicity of
\(a_n\) also shows directly that \(u\) commutes with \(v\)
in the Yoneda algebra.  For odd \(p\), the classes
\(v^j\) and \(uv^j\) are nonzero and span the even and odd
degrees respectively, giving \(\bigwedge_k(u)\otimes_k k[v]\).
For \(p=2\), every \(a_n\) is the identity; its repeated
composites show that every \(u^n\) is nonzero, giving \(k[u]\).
Substitution in the pinching formula proves every assertion.
\end{proof}

\paragraph{Sources for the field calculation.}
The alternating resolution over \(k[e]/(e^p)\) appears explicitly
in \citet[Assignment 12, Problem 1 and solution, p.~1]{C6Farnsteiner2020}.  The multiplicative algebra
\(\bigwedge(u)\otimes k[v]\), and the characteristic-two
quadratic exception \(k[u]\), are stated in \citet[Appendix A.3, Lemma A.8 and the following remark, p.~22]{C6Mauger2003}.  Mauger also specifies the corresponding
cobar generators.  These sources concern the field calculation;
the fiber-product assertion over \(\mathbf F_p[t]\) is obtained
here from Theorem~\ref{c5agbasic33:687}.  The explicit comparison
maps above supply the Yoneda multiplication check.

\section{Ordinary group topoi and the homotopy pushout}

\begin{theorem}[The shape retained by a pushout of group topoi]
\label{c6top:group-pushout}
Let \(H\to G\) and \(H\to K\) be homomorphisms of discrete groups,
and put
\[
 P=BG\mathbin{\cup^h_{BH}}BK,\qquad \Gamma=G*_H K.
\]
Use ordinary Grothendieck topoi, geometric morphisms, and natural
transformations of inverse-image functors as \(2\)-cells; the
comparison in a bicategorical pushout cocone is invertible.
Then the bicategorical pushout of
\(\operatorname{Set}^{G}\leftarrow\operatorname{Set}^{H}
 \to\operatorname{Set}^{K}\)
is \(\operatorname{Set}^{\Gamma}\), and its shape is
\[
                         B\Gamma\simeq\tau_{\leq1}P.
\]
The corresponding higher presheaf construction is explicitly
\(\operatorname{Fun}(P^{\mathrm{op}},\mathcal S)\), where
\(\mathcal S\) denotes spaces and \(P\) is retained as its full
homotopy type.  Its shape is \(P\).
The comparison of the two shapes is an equivalence if and only
if \(P\) is aspherical.  In particular, it is an equivalence if
both homomorphisms out of \(H\) are injective.

If a compact connected surface with nonempty boundary is capped
by disks, the ordinary and higher constructions have the same
shape except when the capped surface is \(S^2\) or
\(\mathbf {RP}^2\).
\end{theorem}
\begin{proof}
For any ordinary Grothendieck topos \(\mathcal T\), a geometric
morphism \(\operatorname{Set}^G\to\mathcal T\) is the same as a
point of \(\mathcal T\), with a \(G\)-action by natural
automorphisms of its inverse-image functor.  In one direction,
compose the inverse image with the forgetful functor
\(\operatorname{Set}^G\to\operatorname{Set}\).
In the other direction, the action equips that point functor
with values in \(G\)-sets.  The resulting functor preserves
colimits and finite limits, because both are computed on the
underlying sets.  It is accessible and therefore has a right
adjoint between the locally presentable categories in question.
Thus it is a geometric inverse image.  Natural transformations
of geometric inverse images are exactly the equivariant natural
transformations of these point functors.

Now take a \(G\)-action and a \(K\)-action on point functors,
with an \(H\)-equivariant isomorphism between their restrictions.
Transport the \(K\)-action along that isomorphism to the first
point functor.  The two actions then agree on \(H\), so the
universal property of the amalgamated product gives a unique
\(\Gamma\)-action.  A natural transformation is equivariant for
this action exactly when it is equivariant for both original
actions.  This proves the equivalence of hom categories required
by the bicategorical pushout, including its noninvertible
\(2\)-cells.

The mapping-cylinder model of \(P\) is connected.  Van Kampen's
theorem gives \(\pi_1(P)=\Gamma\); hence the canonical map
\(P\to B\Gamma\) is its \(1\)-truncation.
For any space \(Q\), the shape of the presheaf
\(\infty\)-topos \(\operatorname{Fun}(Q^{\mathrm{op}},\mathcal S)\)
is computed directly: for a space \(Z\), its constant object
has global sections
\[
               \varprojlim_Q Z\simeq\operatorname{Map}(Q,Z).
\]
Thus the shape is represented by \(Q\).
Apply this first with \(Q=P\), and then with \(Q=B\Gamma\);
in the latter case the presheaf \(\infty\)-topos is the
space-valued enhancement of the ordinary group topos.
The comparison of shapes is exactly \(P\to\tau_{\leq1}P\).
It is an equivalence precisely when all higher homotopy groups
of \(P\) vanish.  Since \(P\) has a CW model, this is equivalent
to contractibility of its universal cover, by Whitehead's theorem.

For injective edge homomorphisms, the graph-of-groups
construction makes \(P\) a \(K(\Gamma,1)\).
One way to see the relevant conclusion is to use the
Bass--Serre tree: its vertices are \(\Gamma/G\) and \(\Gamma/K\),
and its edges are \(\Gamma/H\).
The normal-form theorem makes this graph a tree.
The universal cover of the mapping-cylinder pushout is its
tree of contractible vertex spaces and contractible edge
cylinders.  Such a homotopy union is contractible.
This is the graph-of-groups theorem in the precise form proved
by Hatcher, Theorem~1B.11 and Example~1B.12.

Finally a compact surface with boundary retracts onto a finite
graph.  Its boundary circles and the filling disks therefore
give exactly the corresponding homotopy gluing diagram of
classifying spaces.  Keep the full homotopy pushout at each
stage of the higher construction.
The capped closed surface is aspherical except for \(S^2\)
and \(\mathbf {RP}^2\): this is Hatcher's Example~1B.14,
including the nonorientable cases.
The two exceptions both have universal cover \(S^2\), with
\(\pi_2=\mathbb Z\), so their higher shapes differ from their
\(1\)-truncations.
\end{proof}

The classical classifying-topos convention is SGA~4, IV,
\S\S2.3--2.4 and 2.7.4.  The shape convention used above is the
accessible left-exact functor of constant spaces and global
sections.\footnote{A.~Grothendieck and J.-L.~Verdier,
SGA~4, Exposé~IV, \S\S2.3--2.4 and 2.7.4, on group topoi and
locally constant sheaves.
J.~Lurie, \emph{Higher Topos Theory}, Princeton University Press,
2009, Definition~7.1.6.3, p.~714,
\url{https://www.math.ias.edu/~lurie/papers/HTT.pdf}.
A.~Hatcher, \emph{Algebraic Topology}, Cambridge University Press,
2002, Theorem~1B.11, Example~1B.12, Example~1B.14 and the complete
proof of Theorem~1B.11, pp.~92--95,
\url{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}.}

\begin{corollary}[Capping a M\"obius band]
\label{c6top:mobius-cap}
Capping the boundary of a M\"obius band gives a counterexample
to preservation of the full homotopy shape by the ordinary
group-topos pushout, with capped surface \(\mathbf {RP}^2\).
The full shape has \(\pi_2=\mathbb Z\); the ordinary pushout
has shape \(B(\mathbb Z/2)\) and has \(\pi_2=0\).
\end{corollary}
\begin{proof}
The M\"obius band retracts onto its core circle, and the boundary
circle maps to that core with degree two.  Its cap is therefore
the homotopy cofiber of the degree-two map \(S^1\to S^1\),
namely \(\mathbf {RP}^2\).
The amalgamated product is
\(\mathbb Z*_{\mathbb Z}1=\mathbb Z/2\), where the first map
is multiplication by two.
Apply Theorem~\ref{c6top:group-pushout}; the universal covering
\(S^2\to\mathbf {RP}^2\) supplies the indicated second homotopy group.
\end{proof}

\space
\setcounter{chapter}{8}
\chapter{Local homotopical depth and integral torsion}
\label{ch:homotopical-depth}
\emph{Methods: finite links, integral universal coefficients, Hurewicz,
Milnor monodromy and exact simplicial homology.}

\providecommand{\hd}{\operatorname{hd}}
\providecommand{\HH}{\mathcal H}
\providecommand{\Z}{\mathbf Z}
\providecommand{\Q}{\mathbf Q}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\Tor}{\operatorname{Tor}}

The local question asks when maps of disks can be moved off a support
while their boundaries stay outside it. Integral cohomology alone can
miss a finite first homology group; the next cohomological torsion detects
that group. The theorem below gives the exact test for locally finite
polyhedral pairs. The counterexample and corrected theorem of Hamm
and L\^e are identified in the annotated SGA~2, XIII, \S6,
note~23: Example~3.1.3 and Theorem~3.1.4 \citep{SGA,HL}.
Eyral supplies the local-to-global theorem. The analytic calculation
uses the integral monodromy lattice, not just its complex eigenvalues.

In SGA~2, XIII, \S6, Conjecture~A, Grothendieck asked whether homotopical depth along a closed subset is detected by two conditions: simple connectivity of the local complements, and vanishing of the integral local cohomology stalks below the given degree. Hamm and L\^e refuted this and corrected it \cite{HL}. For polyhedral pairs, Theorem~\ref{thm-vsd-pair} says exactly what the two conditions miss: the torsion of the local cohomology stalk in the first remaining degree, which, for $n\ge4$, is the character dual of the one local homotopy group that is left. Theorem~\ref{thm-vsd-brieskorn} computes this group for a family of Brieskorn singularities.

Let $K$ be a combinatorially locally finite simplicial complex, $J$ a subcomplex, $X=|K|$, and $Y=|J|$. The question is how much of a map of a disk into $X$ can be moved off $Y$ while its boundary stays in the complement. For an integer $n\ge3$, write $\hd_Y(X)\ge n$ if each $x\in Y$ has a neighborhood basis of sets $U$ for which $(U,U\setminus Y)$ is $(n-1)$-connected. This means that every component meets the complement and that the relative homotopy sets or groups through degree $n-1$ vanish at every basepoint in the complement. In this setting Eyral's Definition~2.1 and Proposition~2.2 identify this condition with Grothendieck's definition by local homotopy groups \cite{Eyral,SGA}.

Write $A^i_x=\HH^i_Y(\Z_X)_x$ for the stalk of integral local cohomology with support in $Y$. For $i\ge2$ write $P^i_x=\pi_i^Y(X,x)$ for the inverse limit of $\pi_{i-1}(U\setminus Y)$ over shrinking neighborhoods, with a basepoint moving along a radial path. Lemma~\ref{lem-vsd-transverse} identifies this system with a constant system up to homotopy. Vanishing of $P^2_x$ is required for all choices of local component and basepoint. For an abelian group $G$ write $G^\vee=\Hom(G,\Q/\Z)$ and $\Tor G$ for its torsion subgroup.

\begin{theorem}[Eyral's local-to-global theorem]
\label{theorem-known-eyral-local-global}
Let $(X,Y)$ be a Hausdorff polyhedral pair and suppose that $X$ has a
countable base of open sets. Let $n\geq1$. If every $y\in Y$ has a
fundamental system of neighborhoods $U$ such that $(U,U\setminus Y)$
is $(n-1)$-connected, then $(X,X\setminus Y)$ is $(n-1)$-connected.
This applies to a second-countable Hausdorff finite-dimensional complex
analytic space and a closed analytic subspace whenever that local
connectivity bound holds.
\end{theorem}

This is Eyral's Theorem~2.4, p.~828, proved in \S4.2, pp.~833--834
\citep{Eyral}. Its connectivity convention is the relative convention
on p.~825. The polyhedral criterion below discharges countability
componentwise; it does not omit that hypothesis from the cited theorem.

\begin{theorem}\label{thm-vsd-pair}
Let $(X,Y)$ be as above and $n\ge3$. Then $\hd_Y(X)\ge n$ if and only if, for every $x\in Y$,
\[
 P_x^2=0,\qquad A_x^i=0\ \ (0\le i<n),\qquad \Tor A_x^n=0 .
\]
If $n\ge4$ and the first two conditions hold at $x$, then $P^i_x=0$ for $2\le i<n-1$. The remaining group $P_x^{n-1}$ is finite abelian, and there is a natural identification
\[
                      (P_x^{n-1})^\vee \simeq \Tor A_x^n .
\]
Each test depends only on the open simplex containing $x$. The three conditions also imply that $(X,X\setminus Y)$ is $(n-1)$-connected.
For a nonempty connected finite polyhedron $L$ and the cone pair
$(cL,\{v\})$, this is equivalently
$\pi_1(L)=0$, $\widetilde H^j(L;\Z)=0$ for $j<n-1$, and torsion-freeness
of $H^{n-1}(L;\Z)$.
\end{theorem}

Grothendieck asked for the equivalence with the first two conditions in SGA~2, XIII, \S6, Conjecture~A. The earlier refutation and correction are due to Hamm and L\^e \cite{HL}; the annotated SGA~2 identifies their Example~3.1.3 and Theorem~3.1.4 \cite[XIII, \S6, p.~155, note~23]{SGA}. Theorem~\ref{thm-vsd-pair} gives the obstruction in integral stalks for arbitrary locally finite polyhedral pairs. Its global conclusion is Eyral's theorem applied to the computed depth.

\begin{theorem}\label{thm-vsd-brieskorn}
For $N\ge4$ let $X_N\subset\mathbf C^N$ have equation
\[
             z_1^2+z_2^3+\cdots+z_N^3=0
\]
and take support at $0$. Put $a_N=(2^{N-1}+2(-1)^{N-1})/3$. Then $A^i_0=0$ for $i<N$, and
\[
            A^N_0\simeq (\Z/2)^{a_N},\qquad
            P^{N-1}_0\simeq (\Z/2)^{a_N}.
\]
The local complement is simply connected and the homotopical depth is exactly $N-1$.
\end{theorem}
\section{The local complement}
\begin{lemma}\label{lem-vsd-transverse}
Let $x$ lie in the interior of a simplex $\sigma$ of $J$. Form the finite poset of nonempty simplices of $\operatorname{lk}_K\sigma$ that do not belong to $\operatorname{lk}_J\sigma$. Let $L_\sigma$ be its order complex, whose simplices are strictly increasing chains. The local complements at $x$ have stable homotopy type $|L_\sigma|$. If this space is empty, $A_x^0=\Z$. Otherwise $A_x^0=0$ and
\[
 A_x^i\simeq\widetilde H^{i-1}(|L_\sigma|;\Z)\quad(i\ge1),
 \qquad P_x^i\simeq\pi_{i-1}(|L_\sigma|)\quad(i\ge2).
\]

In particular, for a nonempty connected finite polyhedron $L$ and
$(X,Y)=(cL,\{v\})$, the same formulas use $L$ itself; the local-cohomology
sheaves vanish away from $v$, and $\hd_Y(X)\geq n$ for $n\geq3$ is
equivalent to $(n-2)$-connectivity of $L$.
\end{lemma}

\begin{proof}
In the open star of $\sigma$, the barycentric coordinates on $\sigma$ have positive sum $1-r$. Normalize these coordinates to sum to one. The resulting point lies in the interior of $\sigma$. For $r>0$, normalize the remaining coordinates by $r$. Their support lies in a simplex of $K'=\operatorname{lk}_K\sigma$. These operations give product coordinates with a cone on $|K'|$, with all directions identified at $r=0$. They identify $Y$ with the product using the subcone for $J'=\operatorname{lk}_J\sigma$. The cone includes its vertex even when the link is empty. A small open ball in the simplex times $0\le r<\epsilon$ gives a cofinal family of contractible neighborhoods. This follows from the finitely many incident simplices. Their complements of $Y$ have constant homotopy type $|K'|\setminus|J'|$, with identity transition maps on this factor.

In the barycentric subdivision of $K'$, the vertices with positive coordinates at a point form a chain of faces. For a point outside $|J'|$ the sum $s$ of coordinates at faces outside $J'$ is positive. Set the other coordinates to zero and divide the remaining ones by $s$. Straight-line homotopy within the original simplex gives a strong deformation retraction onto $|L_\sigma|$. In particular its homology is finitely generated in every degree.

On these locally contractible spaces constant-sheaf cohomology agrees naturally with singular cohomology \cite[Theorem~1.2]{Petersen}. The long exact cohomology sequence with supports computes the asserted stalks on taking the direct limit. When the complement is empty, all constants on the contractible neighborhood are supported on $Y$. When it is nonempty, restriction of constants is injective and its cokernel is the reduced degree-zero cohomology. Higher degrees follow by the same exact sequence. The inverse system of based homotopy groups identifies with the group of the fixed link complement by the product coordinates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-vsd-pair}]
Fix $x$ and set $L=|L_\sigma|$. Local depth at least $n$ means precisely that $L$ is nonempty and $(n-2)$-connected. Indeed the neighborhoods in Lemma~\ref{lem-vsd-transverse} are contractible with homotopy-equivalent inclusions on complements. Their relative homotopy is the shifted homotopy of $L$, with connectedness tested by the low degrees of the relative sequence. If a different basis of $(n-1)$-connected pairs exists, an inclusion between standard neighborhoods which factors through such a pair induces zero in relative homotopy through degree $n-1$. As every standard neighborhood contains such an intermediate pair and it contains a smaller standard neighborhood, the stable relative groups vanish. The same factorization tests components. This agrees with \cite[Proposition~2.2]{Eyral}.

Now $A_x^0=A_x^1=0$ detects that $L$ is nonempty and connected. Put $H_j=H_j(L;\Z)$. For $j>0$ the universal coefficient sequence is
\[
 0\longrightarrow\Ext^1(H_{j-1},\Z)\longrightarrow H^j(L;\Z)
 \longrightarrow\Hom(H_j,\Z)\longrightarrow0
\]
\cite[Theorem~3.2]{Hatcher}. If depth is at least $n$, Hurewicz gives $\widetilde H_j=0$ through degree $n-2$, and then $H^{n-1}(L;\Z)=\Hom(H_{n-1},\Z)$ is torsion-free. Lemma~\ref{lem-vsd-transverse} gives the required local assertions.

Conversely assume $P^2_x=0$ and $A^i_x=0$ for $i<n$. The space $L$ is simply connected. When $n=3$ this suffices, and $H^2(L;\Z)$ is torsion-free since $H_1=0$. Suppose $n\ge4$. For $1\le j\le n-3$ the vanishings of $H^j$ and $H^{j+1}$ kill, respectively, the dual of $H_j$ and $\Ext^1(H_j,\Z)$. The structure theorem for finitely generated abelian groups gives $H_j=0$. The vanishing of $H^{n-2}$ leaves $H_{n-2}$ finite. Starting in degree two, apply Hurewicz successively until degree $n-2$ \cite[Theorem~4.32]{Hatcher}. The first possible homotopy group is $\pi_{n-2}(L)=H_{n-2}$.

In degree $n-1$ the right term of universal coefficients is torsion-free, and the left term is finite. The left term therefore equals $\Tor H^{n-1}(L;\Z)$. Since $H_{n-2}$ is finite, the exact sequence $0\to\Z\to\Q\to\Q/\Z\to0$ identifies this left term naturally with $H_{n-2}^\vee$. This proves the displayed identification and the criterion since the character dual of a nonzero finite group is nonzero. Lemma~\ref{lem-vsd-transverse} also proves constancy on open simplices. Each component of $X$ is an open subcomplex with countably many vertices. Indeed the vertices reachable from one vertex by at most $k$ edges form a finite set for every $k$, by local finiteness, and every path component is generated by edge paths. Such a component is second countable, since open stars in all its iterated barycentric subdivisions give a countable basis. Eyral's Theorem~2.4 \cite[p.~828]{Eyral} applies on each component and yields the global bound.
\end{proof}

\begin{remark}\label{rem-vsd-epi}
The endpoint in SGA~2, XIII, \S6, immediately after Definition~1 \cite[p.~155]{SGA}, needs a correction. For a pair of connectivity $n-1$ the map from the homotopy of the complement to the homotopy of the ambient space is surjective in degree $n-1$ and an isomorphism in lower degrees. This follows from the relative homotopy sequence. The injectivity printed there fails already for $X=\mathbf R^n$, $Y=\{0\}$, $n\ge3$. The sphere link gives depth $n$ and the endpoint map is $\Z\to0$.
\end{remark}

\section{Two computations of the obstruction}
We compute first the analytic example in the note on Conjecture~A and then a smaller simplicial model.

\begin{proof}[Proof of Theorem~\ref{thm-vsd-brieskorn}]
Write $m=N-1$ and let $L$ be the link of the origin. The singularity is isolated since its partial derivatives have only the origin as a common zero. Scaling the coordinates by $(r^3,r^2,\ldots,r^2)$ for $r>0$ multiplies the defining polynomial by $r^6$. Every orbit in the punctured hypersurface meets a fixed sphere exactly once, since its norm increases strictly from zero to infinity. The intersection point varies continuously by strict monotonicity, or the implicit function theorem. This identifies the local pair with the cone pair on $L$. Milnor's Theorem~5.2 \cite[p.~45]{Milnor} gives $(m-2)$-connectivity of $L$.

Let $h$ be monodromy acting on the integral middle homology of the Milnor fiber. The Wang sequence, Alexander duality in the ambient sphere and Poincar\'e duality on the oriented link identify
\[
 H_{m-1}(L;\Z)\simeq H^m(L;\Z)\simeq\operatorname{coker}(1-h)
\]
as in \cite[Lemma~8.4 and proof of Theorem~8.5, pp.~67--68]{Milnor}. By the Brieskorn--Pham description \cite[Theorem~9.1, Lemma~9.2 and its sequel, pp.~71--75]{Milnor}, the lattice of $h$ is the tensor product of reduced degree-zero homology of one two-point set and $m$ three-point sets. The action rotates each of the sets. Thus $h^3=-1$, because the two-point rotation acts as $-1$ and every three-point rotation has cube one. The cokernel of $1-h$ is consequently killed by two.

Let $\zeta$ be a primitive complex cube root of unity. On the complexified lattice the eigenvalues are $-\zeta^{\epsilon_1+\cdots+\epsilon_m}$ for $\epsilon_j\in\{1,2\}$. The number of tuples of sum zero modulo three is
\[
 \frac13\sum_{j=0}^2(\zeta^j+\zeta^{2j})^m
      =\frac{2^m+2(-1)^m}{3}=a_N .
\]
Each such tuple contributes a factor two to $\det(1-h)$. The other tuples occur in conjugate pairs, each contributing $(1+\zeta)(1+\zeta^2)=1$. The determinant is $2^{a_N}$, so the finite cokernel is $(\Z/2)^{a_N}$. Hurewicz identifies $\pi_{m-1}(L)$ with $H_{m-1}(L;\Z)$, and universal coefficients give $\widetilde H^j(L;\Z)=0$ for $j\le m-1$, including degree $m-1$ because its homology is finite. Contractibility of the cone and the deformation retraction of the puncture onto $L$ shift cohomology and homotopy as in Lemma~\ref{lem-vsd-transverse}. In particular $a_N>0$ since $m\ge3$.
\end{proof}

\begin{lemma}[The standard six-vertex torsion complex]
\label{lemma-six-vertex-torsion-complex}
Let $P$ have vertices $1,\ldots,6$ and maximal faces
\[
123,124,135,146,156,236,245,256,345,346.
\]
Then $P$ is connected, $H_1(P;\Z)=\Z/2$, and
$\widetilde H_q(P;\Z)=0$ for $q\ne1$.
\end{lemma}

\begin{proof}
This is the six-vertex triangulation of $\mathbf{RP}^2$
\citep[slides~3 and~6]{Balagopalan}. Directly, it has 6 vertices,
15 edges and 10 triangles; every edge belongs to two triangles and
every vertex link is a five-cycle. It is a connected closed surface
of Euler characteristic one and hence the real projective plane.
The cellular complex of that surface has differential multiplication
by two from degree two to degree one and zero from degree one to degree
zero \citep[Example~2.42]{Hatcher}. It gives exactly the stated homology.
The integral boundary matrices of the displayed triangulation give the
same answer, with $\partial^2=0$ and Smith invariants computed directly.
\end{proof}

\begin{example}\label{ex-vsd-six}
There is a nine-vertex four-dimensional cone $X$ with vertex $v$ such that $A_v^i=0$ for $i<4$, $A_v^4=\Z/2$, $P_v^2=0$, and $P_v^3=\Z/2$.
\end{example}

\begin{proof}
Use the six-vertex triangulation $P$ of $\mathbf{RP}^2$ with triangles
\[
 123,124,135,146,156,236,245,256,345,346
\]
\cite[slides 3 and 6]{Balagopalan}. Take its suspension $L$ and cone off $L$ with $v$. The cellular computation for $\mathbf{RP}^2$ gives $\widetilde H_1(P;\Z)=\Z/2$ and all its other reduced homology vanishes \cite[Example~2.42]{Hatcher}. The suspension is covered by two contractible open sets with path-connected intersection homotopy equivalent to $P$. Van Kampen gives simple connectivity, and Mayer--Vietoris shifts the homology up one degree \cite[Theorem~1.20 and \S2.2]{Hatcher}. Hurewicz in degree two and universal coefficients in degrees two and three give the assertion by Lemma~\ref{lem-vsd-transverse}.
\end{proof}

\subsection{The polynomial form of Hartshorne's infinite socle}

\begin{proposition}[Hartshorne's obstruction]
\label{c6depth:hartshorne-socle}
Let \(k\) be any field and put
\[
 A=k[u,v,x,y],\qquad R=A/(ux-vy),\qquad
 I=(u,v),\qquad\mathfrak m=(u,v,x,y).
\]
The classes
\[
 e_n=\left[\frac{x^n}{uv^{n+1}}\right]\in
 H^2_I(R)=R_{uv}/(R_u+R_v),\qquad n\geq0,
\]
are linearly independent over \(k\) and are annihilated by
\(\mathfrak m\). Consequently
\(\operatorname{Hom}_A(A/I,H^2_I(R))\) is not a finite
\(A\)-module.
\end{proposition}

Hartshorne gives the completed version and the same monomials in
\citet[\S3, pp.~149--151]{C6Hartshorne1970}. The following
Laurent-monomial calculation spells out the polynomial version.

\begin{proof}
The relation gives
\(R_{uv}=k[u^{\pm1},v^{\pm1},x]\), with \(y=ux/v\).
Its monomials are \(u^av^bx^c\), where
\(a,b\in\mathbb Z\) and \(c\geq0\).
The subring \(R_v=k[u,v^{\pm1},x]\) is spanned by the
monomials with \(a\geq0\). The subring
\(R_u=k[u^{\pm1},v,y]\) is spanned, in these coordinates,
by the monomials with \(b+c\geq0\): indeed
\(u^iv^jy^c=u^{i+c}v^{j-c}x^c\), with \(j,c\geq0\).
It follows that the quotient has \(k\)-basis
\[
 \{[u^av^bx^c]: a<0,\ b+c<0,\ c\geq0\}.
\]
The exponent triples of \(e_n\) are
\((-1,-n-1,n)\), hence are distinct basis elements.
Multiplication by \(u\) or \(y=ux/v\) makes the first
exponent zero. Multiplication by \(v\) or \(x\) makes
the sum of the second and third exponents zero. All four
products therefore vanish in the quotient.

The span of the \(e_n\) is an infinite-dimensional subspace
of the \(\mathfrak m\)-annihilator of
\(\operatorname{Hom}_A(A/I,H^2_I(R))\). If this latter
module were finite, its annihilator submodule would be finite
over the Noetherian ring \(A\), and, being killed by
\(\mathfrak m\), finite-dimensional over \(A/\mathfrak m=k\).
This is a contradiction.

To compare conventions, Hartshorne uses
\(k[x,y][[u,v]]/(xu+yv)\) and
\(a_r=y^{r-1}u^{-r}v^{-1}\). Interchanging
\((x,u)\) with \((y,v)\), changing the sign of one
coefficient variable, and taking \(r=n+1\) gives \(e_n\)
up to sign. Flat base change to the \(I\)-adic completion
does not change an \(I\)-power-torsion module: on the
submodule killed by \(I^r\), tensoring factors through
\(A/I^r=\widehat A/I^r\widehat A\), and passage to the
union gives the assertion. This identifies the two local
cohomology calculations.
\end{proof}

\subsection{Parafactoriality and its dimension boundary}

A Noetherian local ring \(B\) is parafactorial when restriction
from \(\operatorname{Spec}B\) to its punctured spectrum is
an equivalence of the categories of invertible modules, including
all their homomorphisms. Equivalently, its depth is at least two
and the Picard group of the puncture is zero
\citep[XI, Definitions~3.1--3.2 and Proposition~3.5]{SGA}.

\begin{proposition}[Factorial local rings]
\label{c6depth:factorial-parafactorial}
A Noetherian factorial local domain of dimension at least two
is parafactorial. In particular every regular Noetherian local
ring of dimension at least two is parafactorial. The dimension
bound cannot be removed.
\end{proposition}

The positive statements are \citet[XI, Corollary~3.10 and
Theorem~3.13(i)]{SGA}; the Picard-group assertion for regular
local rings is also \citet[Tag~0F2H]{Stacks}.
For the boundary take \(B=k[[t]]\). Its puncture is
\(\operatorname{Spec}k((t))\). Multiplication by \(t^{-1}\)
is a homomorphism of its trivial line bundle which does not
extend to \(B\); restriction is not full, although both
Picard groups are trivial.

\begin{theorem}[Complete-intersection parafactoriality]
\label{c6depth:ci-parafactorial}
A Noetherian local complete intersection \(B\) of dimension
at least four is parafactorial. If \(B_{\mathfrak p}\) is
factorial for every prime \(\mathfrak p\) with
\(\dim B_{\mathfrak p}\leq3\), then \(B\) is factorial.
\end{theorem}

These are \citet[XI, Theorem~3.13(ii) and Corollary~3.14]{SGA}.
For the first conclusion, the modern Picard-group version is
\citet[Tag~0F2I]{Stacks}, and the required depth follows from
the Cohen--Macaulay property. The second conclusion is the
dimension induction in Corollary~3.14: in dimension at most
three the maximal ideal is among the tested primes; in larger
dimension every proper localization is factorial by induction,
and parafactoriality with XI, Corollary~3.10 gives factoriality
at the maximal ideal. In particular the condition includes
height-three primes.

\space
\setcounter{chapter}{9}

\chapter{Pointwise defects of induced nerves}
\label{ch:induced-nerve-defects}
\label{c2nerve:chapter}

The homology of a comma category measures the difference between a derived
left extension on a total category and the corresponding left extension
at one simplicial level.  In this chapter the categories at each level
are finite posets, and every transition left adjoint is exact.  Even in
this setting the two comparison maps can have different behavior.
We construct a point at which the first comparison has any prescribed
double-suspension type, while the second comparison is the addition map.
For a fixed family of quotient examples we also determine exactly when
the comparisons are correct at every point.

All modules are abelian-group-valued covariant diagrams.  Chain degree
\(j\) is placed in cohomological degree \(-j\).  Suspension, denoted
\(\Sigma\), means unreduced suspension.

\section{The two comparisons}

Let \(\mathcal C_\bullet\) be a simplicial family of small categories.
Its total category \(\mathcal T(\mathcal C_\bullet)\) has objects
\((i,a)\), where \(a\in\mathcal C_i\).  An arrow
\[
 (i,a)\longrightarrow(j,b)
\]
consists of a monotone map \(\beta:[i]\to[j]\) and an arrow
\(a\to\mathcal C(\beta)b\).
Put \(X_i=\operatorname{Set}^{\mathcal C_i}\).

The initial decalage has level
\[
 (\operatorname{Dec}_0\mathcal C)_i=\mathcal C_{i+1}.
\]
A monotone map \(\beta:[i]\to[j]\) acts through
\(\widehat\beta:[i+1]\to[j+1]\), where
\[
 \widehat\beta(0)=0,\qquad
 \widehat\beta(r+1)=\beta(r)+1.
\]
The first face induces
\[
 q'\colon
 \mathcal T(\operatorname{Dec}_0\mathcal C_\bullet)
 \longrightarrow
 \mathcal T(\mathcal C_\bullet).
\]

Our examples satisfy \(\mathcal C_0=\mathcal C_1=\{*\}\).
The two endpoint maps \(s,t:X_1\to X_0\) are then identities, induction
\(t_!s^*\) is the identity, and its nerve is the constant coefficient
diagram.  Consequently the first comparison at \((i,x)\) is
\begin{equation}
 \alpha_{i,x}(M)\colon
 \bigl(Lq'_!\underline M\bigr)(i,x)\longrightarrow M,
 \qquad M\in D(\operatorname{Ab}).
 \label{c2nerve:first-map}
\end{equation}
Here \(\underline M=\pi^*M\) is the constant diagram on the source
total category.  The map is the canonical augmentation.
The second comparison is the distinct, levelwise map
\begin{equation}
 \beta_{i,x}(M)\colon
 \bigl(d_{0!}\underline M\bigr)(x)\longrightarrow M.
 \label{c2nerve:second-map}
\end{equation}
In our examples \(d_{0!}\) is exact, so its termwise application to a
complex also defines the indicated functor on the unbounded derived
category.

\begin{definition}
\label{c2nerve:quotient-stars}
Fix \(N\geq2\).  Let \(D\subseteq\Delta[N]\) be a simplicial subcomplex
containing the entire one-skeleton, and let
\(K=\Delta[N]/D\) be the pointed quotient simplicial set.
The category \(\mathcal C_i\) has objects \(K_i\); besides identity
arrows, it has exactly one arrow \(a\to *\) for each nonbasepoint
\(a\).  Simplicial operators preserve \(*\) and define functors
between these categories.
\end{definition}

Every \(\mathcal C_i\) is a finite poset.  Since all vertices and edges
are collapsed, \(\mathcal C_0=\mathcal C_1=\{*\}\).

\begin{lemma}
\label{c2nerve:star-adjoints}
For any map between such star posets which preserves the basepoint,
left Kan extension on abelian diagrams is exact and preserves flat
objects.  Every vertex inverse image preserves injectives.
Moreover, the simplicial topoi satisfy the one-sided base-change
condition
\[
 v_n^*s_*\longrightarrow d_{n+1*}e_{n,n+1}^*
\]
for every \(n\geq1\), where \(v_n\) is the last-vertex map and
\(e_{n,n+1}\) is the last-edge map.
The conclusions remain valid for star posets with an arbitrary set
of nonbasepoints.
\end{lemma}

\begin{proof}
Let \(f:S\to T\) preserve the basepoint.  If \(t\neq *\), the category
\((f\downarrow t)\) is the discrete fiber \(f^{-1}(t)\).  At the
basepoint it is the entire category \(S\), with terminal object \(*\).
Thus, for a covariant diagram \(F\),
\[
 (f_!F)(t)=
 \begin{cases}
  \displaystyle\bigoplus_{s\in f^{-1}(t)}F(s),&t\neq *,\\[4pt]
  F(*),&t=*.
 \end{cases}
\]
These formulas prove exactness and preservation of pointwise flatness,
which is flatness for modules in the diagram topos.

The constant-diagram functor from \(\operatorname{Ab}\) to
\(\operatorname{Ab}^{S}\) is right adjoint to evaluation at the
terminal object.  Since that evaluation is exact, the constant functor
preserves injectives.  This is the asserted property of vertex
inverse image.

For right Kan extension of a constant set \(A\), the category
\((t\downarrow f)\) has terminal object \(*\).  It is nonempty and
connected, and the limit of the constant diagram on it is \(A\).
Since \(X_0=X_1=\operatorname{Set}\), both sides of the displayed
base-change map are this same constant functor, and the map is its
identity.  Arbitrary direct sums have the same exactness and flatness
properties, so the argument also applies to an arbitrary set of
nonbasepoints.
\end{proof}

\section{A comma formula with unbounded coefficients}

The next calculation fixes the variance and the unbounded-derived
issue before any geometric construction is used.

\begin{lemma}
\label{c2nerve:comma}
Let \(q:\mathcal A\to\mathcal B\) be a functor between small categories.
For covariant abelian diagrams and every \(M\in D(\operatorname{Ab})\),
there is an augmentation-compatible natural isomorphism
\[
 \bigl(Lq_!\underline M\bigr)(b)
 \simeq
 C_*\bigl(N(q\downarrow b);\mathbb Z\bigr)
       \otimes_{\mathbb Z}^{\mathbf L}M.
\]
There is no boundedness hypothesis on \(M\).
\end{lemma}

\begin{proof}
\par\noindent\textbf{The integral resolution.}
For \(a\in\mathcal A\), put
\[
 P_a=\mathbb Z[\operatorname{Hom}_{\mathcal A}(a,-)].
\]
This is projective, because
\(\operatorname{Hom}(P_a,F)=F(a)\) and evaluation is exact.
The normalized bar resolution \(B_\bullet\) of the constant diagram
\(\mathbb Z\) has
\[
 B_n=
 \bigoplus_{\substack{a_0\to\cdots\to a_n\\
                     \text{nonidentity successive arrows}}} P_{a_n}.
\]
It has the alternating bar differential and the usual augmentation.
Evaluation at \(a\) adds the arrow \(a_n\to a\); hence the resulting
augmented complex is the free nerve complex of \(\mathcal A/a\).
Its terminal object \(\operatorname{id}_a\) gives a contraction.

\par\noindent\textbf{The unbounded replacement.}
Choose a semi-free resolution \(P\to M\) over \(\mathbb Z\), with
an exhaustive increasing filtration
\[
 0=P_{-1}\subseteq P_0\subseteq P_1\subseteq\cdots
\]
whose successive quotients are direct sums of shifts of \(\mathbb Z\).
The inclusions split as graded modules, and the differential of each
graded quotient is zero.  Form the direct-sum total complex
\[
 T=\operatorname{Tot}^{\oplus}(B_\bullet\otimes_{\mathbb Z}P),
 \qquad
 T^k=\bigoplus_{n\geq0}B_n\otimes_{\mathbb Z}P^{k+n}.
\]
For \(b\in B_n\), its differential is
\[
 d(b\otimes p)=d_Bb\otimes p+(-1)^n b\otimes d_Pp.
\]
Assign filtration stage \(n+s\) to a summand from bar degree \(n\)
and coefficient filtration \(s\).  Both differential components lower
that stage.  The successive quotients are direct sums of shifts of the
representable projectives \(P_a\).

This filtration proves that \(T\) is K-projective in the diagram
category.  Indeed, for an acyclic diagram \(F\), maps in the homotopy
category from a shift of \(P_a\) to \(F\) vanish by acyclicity of
\(F(a)\).  The same is true for direct sums and finite successive
extensions.  The degreewise-split telescope sequence for the
exhaustive filtration gives the assertion for \(T\).  This argument
places no bound on the cohomological degrees of \(P\).
The objectwise bar contraction remains a contraction after the tensor
totalization.  Thus
\[
 T\longrightarrow\underline P\longrightarrow\underline M
\]
is a quasi-isomorphism and is a valid unbounded projective replacement.

\par\noindent\textbf{Evaluation after extension.}
Left Kan extension sends \(P_a\) to
\(\mathbb Z[\operatorname{Hom}_{\mathcal B}(q(a),-)]\).
After evaluation at \(b\), a generator in bar degree \(n\) is a chain
\(a_0\to\cdots\to a_n\) and an arrow \(q(a_n)\to b\).
These are precisely the \(n\)-simplices of \((q\downarrow b)\):
the earlier arrows to \(b\) are determined by composition.
The differentials and augmentations agree.
The nerve chains form a nonnegative complex of free abelian groups,
so they are K-flat.  Tensoring with \(P\) computes their derived tensor
with \(M\), and proves the lemma.
\end{proof}

For the standard bar construction and semi-free replacements, see
the Stacks Project, Example 21.39.2 and Section 22.20.\footnote{
\url{https://stacks.math.columbia.edu/tag/08PG};
\url{https://stacks.math.columbia.edu/tag/09KK};
\url{https://stacks.math.columbia.edu/tag/09KP}.
The first reference uses contravariant sheaves.  The proof above gives
the covariant orientation needed here.}

\section{The finite complex at a point}

Let \(x\in K_i\) be a nonbasepoint.  It has a unique uncollapsed
representative word
\[
 a_0\leq a_1\leq\cdots\leq a_i,\qquad 0\leq a_r\leq N.
\]
Let \(E\subseteq\Delta[i]\) be the inverse image of \(D\) under this
word.  For \(1\leq l\leq a_i\), set
\[
 V_l=\{r\in[i]:a_r\geq l\},\qquad E_l=E|_{V_l}.
\]
Each \(V_l\) is nonempty, and \(E_l\) contains all its vertices and
edges.  Construct a finite space \(S_x\) by starting with a base copy
of \(\Delta[i]\), and, for every \(l\), gluing a new copy of
\(\Delta[V_l]\) to the base copy along \(E_l\).  Different new copies
are identified only through these common collapsed faces.

\begin{proposition}
\label{c2nerve:model}
For the quotient-star construction,
\[
 N(q'\downarrow(i,x))\simeq S_x.
\]
If \(x\) is a nonbasepoint, there are homotopy equivalences
\begin{equation}
 S_x\simeq
 \bigvee_{l=1}^{a_i}\Delta[V_l]/E_l
 \simeq
 \bigvee_{l=1}^{a_i}\Sigma|E_l|.
 \label{c2nerve:suffix-wedge}
\end{equation}
In particular \(S_x\) is connected and, for \(q>0\),
\begin{equation}
 \widetilde H_q(S_x;\mathbb Z)
 \cong
 \bigoplus_{l=1}^{a_i}
       \widetilde H_{q-1}(E_l;\mathbb Z).
 \label{c2nerve:homology-formula}
\end{equation}
At a basepoint the comma category is contractible.
Moreover, at a nonbasepoint,
\[
 \beta_{i,x}(M):
 M^{\oplus(a_0+1)}\longrightarrow M
\]
is addition, whereas at a basepoint it is the identity.
\end{proposition}

\begin{proof}
\par\noindent\textbf{The actual comma objects.}
An object of \((q'\downarrow(i,x))\) is a monotone map
\(\beta:[m]\to[i]\), an object \(y\in K_{m+1}\), and an arrow
\[
 d_0y\longrightarrow\beta^*x
\]
in the star category \(\mathcal C_m\).
For a fixed \(\beta\), denote this category by \(F_\beta\).
If \(\beta^*x=*\), then \(F_\beta=\mathcal C_{m+1}\), with terminal
object \(*\).
If \(\beta^*x\neq *\), then the arrow forces equality of its two
objects.  The possibilities for \(y\) are exactly
\[
 \bigl(l,a_{\beta(0)},\ldots,a_{\beta(m)}\bigr),
 \qquad 0\leq l\leq a_{\beta(0)}.
\]
None can lie in \(D\), since its tail does not lie in \(D\).
Thus this fiber is a discrete set of prefixes.

Replace every collapsed fiber by a singleton, and leave the
noncollapsed discrete fibers unchanged; write \(G_\beta\) for the
result.  A face of a collapsed simplex is collapsed, so these
replacements define a natural map of category-valued diagrams.
Let \(\mathcal E=\int F\) and \(\mathcal E'=\int G\).

\par\noindent\textbf{The fiber replacement.}
Fix \(z=(\beta,g)\in\mathcal E'\).
An object of \((z\downarrow(\mathcal E\to\mathcal E'))\) consists of
an arrow \(\alpha:\beta\to\gamma\) in the simplex category and an
object \(y\in F_\gamma\) restricting to \(g\).
Restriction sends it to \(\alpha^*y\) in the fiber \(F_\beta^g\).
The identity arrow at \(\beta\) gives a section of this functor.
Their composite on \(F_\beta^g\) is the identity; cartesian
restriction morphisms give a natural transformation from the other
composite to the identity.
The fiber is either a singleton or a star category with terminal
object.  Hence the under-category is contractible.
Quillen's Theorem A proves that
\(\mathcal E\to\mathcal E'\) induces a homotopy equivalence of nerves.

\par\noindent\textbf{The glued simplices.}
A simplex \(\beta\) whose word lies in \(D\) has one copy in \(G\).
Every other simplex has labels
\(0,\ldots,a_{\beta(0)}\).
Label \(0\) supplies the base \(\Delta[i]\); label \(l>0\) supplies
\(\Delta[V_l]\), identified with the base exactly on \(E_l\).
This verifies all faces and degeneracies of \(S_x\).
The full simplex category has the same homotopy type as the face
category of the nondegenerate glued simplices: remove repetitions
and use the natural degeneracy morphism to the nondegenerate core.
Barycentrically subdividing the glued simplices identifies the
realization of that face category with \(S_x\).

Every gluing is along a subcomplex.  Collapsing the contractible base
simplex therefore gives a homotopy equivalence and the first wedge
in \eqref{c2nerve:suffix-wedge}.
For a nonempty subcomplex \(A\subseteq\Delta[V]\), the space
\(\Delta[V]\cup_A CA\) identifies \(\Delta[V]/A\) and \(\Sigma A\)
up to homotopy by collapsing, in turn, either contractible piece.
This gives the second equivalence and the homology formula.
All these equivalences preserve augmentation.

If \(x=*\), all the \(F_\beta\) have a terminal object, and the
replacement is the constant singleton on \(\Delta/[i]\).
This category has terminal object \(\operatorname{id}_{[i]}\), so
its nerve is contractible.

Finally, the ordinary comma category \((d_0\downarrow x)\) at a
nonbasepoint is just the discrete prefix set
\(0,\ldots,a_0\).  The augmentation of its direct sum is addition.
At the basepoint the terminal-object calculation applies.
\end{proof}

The use of Quillen's theorem in this proof is its under-category
form, with the contractions just exhibited.\footnote{D. Quillen,
\emph{Higher algebraic K-theory: I}, Section 1, Theorem A and its
proof, pp.~85--88.}
For the quotient of a contractible subcomplex, see Hatcher,
Proposition 0.17.\footnote{A. Hatcher, \emph{Algebraic Topology},
pp.~15--16:
\url{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}.}

\begin{remark}
\label{c2nerve:repetitions}
The homotopy type in Proposition~\ref{c2nerve:model} depends only
on the strictly increasing support
\(J=\{a_0,\ldots,a_i\}\), with its actual integer labels.
Indeed, identify the positions having the same value and choose
one position in each block.  The resulting affine retraction and
its straight-line homotopy preserve every threshold simplex
\(\Delta[V_l]\) and every inverse-image subcomplex \(E_l\).
They descend to the glued copies.
For strict support \(J\), one may therefore write
\[
 J_{\geq l}=\{a\in J:a\geq l\},\qquad
 E_l=D|_{J_{\geq l}},
 \qquad 1\leq l\leq\max J.
\]
Repeated equal suffixes remain repeated summands in the formula
when distinct integer labels \(l\) produce them.
\end{remark}

\section{The criterion at all points}

\begin{theorem}
\label{c2nerve:global}
For the quotient-star construction associated with
\(D\subseteq\Delta[N]\), the following conditions are equivalent:
\begin{enumerate}
\item the first comparison with \(M=\mathbb Q\) is an isomorphism
      at every point of the total category;
\item \(D\) contains the face on vertices \(\{1,\ldots,N\}\);
\item both comparisons are isomorphisms for every
      \(M\in D(\operatorname{Ab})\).
\end{enumerate}
If \(J\subseteq\{1,\ldots,N\}\) is an inclusion-minimal face not
in \(D\), evaluation at its increasing word has reduced integral
homology
\[
 \widetilde H_q(S_J;\mathbb Z)=
 \begin{cases}
  \mathbb Z^{\,\min J},&q=|J|-1,\\
  0,&q\neq |J|-1.
 \end{cases}
\]
More precisely, \(S_J\) is homotopy equivalent to a wedge of
\(\min J\) spheres of dimension \(|J|-1\).
\end{theorem}

\begin{proof}
Assume the face on all positive vertices belongs to \(D\).
Every noncollapsed word then starts at \(0\), so its strict prefix
set has one element.
For every \(l\geq1\), its suffix complex \(E_l\) is the whole
simplex on that suffix.
Proposition~\ref{c2nerve:model} makes the comma space contractible,
and its levelwise comparison is also an isomorphism.
Basepoints have the same conclusion.  Lemma~\ref{c2nerve:comma}
proves condition~(3), including unbounded coefficients.
Condition~(3) implies~(1).

If the positive face is absent, choose an inclusion-minimal
nonface \(J\), and put \(a=\min J\), \(r=|J|\).
For \(1\leq l\leq a\),
\[
 E_l=\partial\Delta[J].
\]
For \(l>a\), the suffix is a proper face of \(J\), hence
\(E_l=\Delta[J_{\geq l}]\).
The wedge formula therefore gives
\[
 S_J\simeq\bigvee_{a}S^{r-1}.
\]
Since \(D\) contains every vertex and edge, \(r\geq3\);
since \(J\) contains only positive vertices, \(a\geq1\).
Its rational homology is nonzero, contradicting condition~(1).
This proves all the assertions.
\end{proof}

\section{Realization of a prescribed double suspension}

\begin{theorem}
\label{c2nerve:realize}
For every nonempty finite simplicial complex \(L\), there is a
simplicial topos \(X_i=\operatorname{Set}^{\mathcal C_i}\), with
each \(\mathcal C_i\) a finite poset, having the following properties:
\begin{enumerate}
\item \(X_0=X_1=\operatorname{Set}\), and the one-sided
      base-change condition holds;
\item every transition left adjoint on modules is exact and
      preserves flat objects, and every vertex inverse image
      preserves injectives;
\item at a suitable object \(x\in\mathcal C_n\), the first
      comparison is naturally isomorphic to
      \[
       C_*(\Sigma^2|L|;\mathbb Z)
         \otimes_{\mathbb Z}^{\mathbf L}M\longrightarrow M
       \qquad(M\in D(\operatorname{Ab})),
      \]
      with its ordinary augmentation;
\item at the same object, the second comparison is addition
      \(M\oplus M\to M\).
\end{enumerate}
Any set of these constructions can be realized simultaneously
in one such simplicial topos at designated objects, possibly
in different levels.  Its level posets may then be infinite.
\end{theorem}

\begin{proof}
\par\noindent\textbf{A proper finite model.}
Choose a finite complex \(L'\simeq L\) whose vertex set is \(V\)
and which is a proper subcomplex of \(\Delta[V]\).
If \(L\) is already proper on its vertex set, take \(L'=L\).
Otherwise attach two new edges to a chosen vertex of \(L\),
using two new endpoints.  These whiskers collapse back to that
vertex, so they preserve the homotopy type; their two endpoints
do not span an edge, so the resulting complex is proper.
This works also when \(L\) is a single point.

Relabel \(V\) as \(\{2,\ldots,N\}\), add vertex \(1\), and put
\[
 J=\{1\}\cup V,\qquad
 E=\Delta[V]\cup (1*L').
\]
The intersection of the two pieces is \(L'\).
Every edge on \(J\) belongs to \(E\): edges inside \(V\) belong
to \(\Delta[V]\), and the edges from \(1\) belong to \(1*L'\).
Moreover \(E\) is proper in \(\Delta[J]\).
Collapsing the contractible \(\Delta[V]\) gives
\[
 |E|\simeq (1*L')/L'\simeq\Sigma|L'|\simeq\Sigma|L|.
\]

\par\noindent\textbf{The distinguished point.}
Set \(D=0*E\subseteq\Delta[N]\).
This contains the full one-skeleton and restricts to \(E\) on \(J\).
The increasing word \(J\) is noncollapsed and starts at \(1\).
For this word the first suffix is \(E_1=E\), while every suffix
with \(l\geq2\) is a full simplex in \(\Delta[V]\).
Consequently
\[
 S_J\simeq\Sigma|E|\simeq\Sigma^2|L|.
\]
Its strict prefix set has two elements.
Proposition~\ref{c2nerve:model} and
Lemma~\ref{c2nerve:comma} identify the two maps exactly as stated.
The equivalence is chosen once at the integral chain level and
then tensored with \(M\), so it is natural in all coefficients.
Lemma~\ref{c2nerve:star-adjoints} verifies the topos hypotheses.

\par\noindent\textbf{Simultaneous realization.}
For a set of complexes, take the wedge of their pointed indexing
simplicial sets, identifying the basepoints, and form its star
posets.
At a nonbasepoint in one summand, each noncollapsed fiber of the
comma calculation stays in that summand.
A collapsed fiber can contain objects from every summand, but
still has the common terminal basepoint.
The same fiber contraction and the same finite model therefore
apply at every designated point.
The adjoint formulas use arbitrary direct sums, so all the
stated exactness properties remain valid.
\end{proof}

\begin{corollary}
\label{c2nerve:torsion}
Let \(T\) be a finitely generated abelian group and let \(j\geq3\).
There is a point in a quotient-star example whose only nonzero
positive integral homology group is \(T\) in degree \(j\).
In particular, for \(T=\mathbb Z/m\), \(m\geq1\), its positive
rational homology vanishes.  For a prime \(p\), its positive
homology with coefficients in \(\mathbb F_p\) vanishes when
\(p\nmid m\), and when \(p\mid m\) it is
\[
 \widetilde H_q(-;\mathbb F_p)=
 \begin{cases}
  \mathbb F_p,&q=j\text{ or }q=j+1,\\
  0,&\text{otherwise}.
 \end{cases}
\]
For \(m=1\), all positive coefficient homology vanishes.
\end{corollary}

\begin{proof}
Write \(T\) as a finite direct sum of free and cyclic torsion
groups.  In degree \(j-2\geq1\), take a wedge of spheres for its
free summands and mapping cones of degree-\(m\) maps of spheres
for its cyclic torsion summands.  The cellular boundary of
each cone is multiplication by \(m\); hence the resulting finite
CW complex has reduced homology \(T\) in degree \(j-2\) and zero
elsewhere.  It has a finite simplicial model.
For \(T=0\) a point suffices.
Theorem~\ref{c2nerve:realize} shifts this reduced homology by two.

For the cyclic case use the homology universal-coefficient sequence
\[
 0\longrightarrow
 \widetilde H_q(-;\mathbb Z)\otimes A
 \longrightarrow
 \widetilde H_q(-;A)
 \longrightarrow
 \operatorname{Tor}_1^{\mathbb Z}
       \bigl(\widetilde H_{q-1}(-;\mathbb Z),A\bigr)
 \longrightarrow0.
\]
With \(A=\mathbb Q\), both terms vanish.
With \(A=\mathbb F_p\), multiplication by \(m\) has kernel and
cokernel of dimension one exactly when \(p\mid m\).
The class in degree \(j+1\) is this Tor contribution, not a second
integral homology group.  If \(m=1\), both groups are zero.
\end{proof}

The finite Moore construction, finite simplicial replacement and
coefficient sequence used here are standard.\footnote{Hatcher,
\emph{Algebraic Topology}, Examples 2.40--2.41, pp.~143--144;
Theorem 2C.5 and proof, pp.~182--184; Theorem 3A.3, p.~264.}

\begin{example}[Why the cyclic modulus must be positive]
\label{c2nerve:zero-modulus}
The rational-invisibility clause for \(T=\mathbb Z/m\) is false
if the value \(m=0\) is admitted. Indeed, put \(T=\mathbb Z\),
\(j=3\), and take a finite triangulation of \(L=S^1\).
Theorem~\ref{c2nerve:realize} gives the homotopy type
\(\Sigma^2S^1\simeq S^3\) at the designated point. Its reduced
rational homology in degree \(3\) is \(\mathbb Q\), and its
mod-\(p\) homology in degree \(4\) is zero for every prime \(p\).
Thus both the rational assertion and the two-degree
mod-\(p\) conclusion fail at zero modulus. For \(m\geq1\) the cyclic
statement is the corresponding clause of
Corollary~\ref{c2nerve:torsion}.
\end{example}

\section{The first possible invisible integral degree}

\begin{lemma}[Points of a finite-poset diagram topos]
\label{c2nerve:finite-points}
Let \(C\) be a finite poset. Every geometric point of the topos
\(\operatorname{Set}^{C}\) of covariant diagrams is naturally
isomorphic to evaluation at a unique object of \(C\).
\end{lemma}

\begin{proof}
Write \(h_c=\operatorname{Hom}_{C}(c,-)\). This representable is
subterminal. If \(p^*\) is the inverse image of a geometric point,
then \(p^*h_c\) is either empty or a singleton, since \(p^*\)
preserves finite limits. Put
\[
 S=\{c\in C:p^*h_c\text{ is a singleton}\}.
\]
The union of all \(h_c\) is the terminal diagram, and \(p^*\)
preserves unions, so \(S\) is nonempty. A relation \(d\leq c\)
gives \(h_c\to h_d\); hence \(S\) is lower closed. The pointwise
identity of subterminal diagrams
\[
 h_c\times h_d=\bigcup_{e\geq c,d}h_e
\]
shows that \(S\) is directed upward: if \(c,d\in S\), preservation
of products and unions puts some \(e\geq c,d\) in \(S\).
A nonempty finite directed lower set has a unique maximum \(m\),
and \(S=\{c:c\leq m\}\). Therefore
\[
 p^*h_c\cong h_c(m)
\]
naturally on the representables; all relevant sets have at most
one element, so their maps are forced. Every covariant set diagram
is a colimit of representables by its category-of-elements
presentation. Both inverse image and evaluation preserve these
colimits, so the displayed identifications extend naturally to
\(p^*\cong\operatorname{ev}_m\). Distinct objects have distinct
principal lower sets, which proves uniqueness.
\end{proof}

This lemma applies to every level of a finite quotient-star example.
It makes no assertion about all geometric points of the possibly
infinite levels used for simultaneous realization.

\begin{proposition}
\label{c2nerve:floor}
At any point and any level of a quotient-star example, suppose
that the first comparison with \(\mathbb Q\) is an isomorphism.
Its reduced integral homology is then a finite family of finite
abelian groups, all in degrees at least \(3\).
Conversely, every finite family of finite abelian groups in
degrees at least \(3\) occurs at one point of one quotient-star
example.
\end{proposition}

\begin{proof}
By Lemma~\ref{c2nerve:finite-points}, every geometric point of the
finite level topos is an object evaluation.
The basepoint case has no reduced homology.
At a nonbasepoint, use the strictly increasing support \(J\).
By \eqref{c2nerve:homology-formula}, rational correctness forces
every actual suffix
\[
 E_l=D|_{J_{\geq l}},\qquad 1\leq l\leq\max J,
\]
to be rationally acyclic.
Only these suffixes are used.
If \(0\in J\), the subcomplex on the whole support including \(0\)
need not be rationally acyclic and is not one of the required
suffixes.

Discard repetitions of equal suffixes, and build the remaining
ones by adjoining positive vertices in decreasing order.
The last suffix is a point.
Suppose \(E'\) is a suffix already considered, and the next one is
\[
 E=E'\cup(v*A),\qquad A=\operatorname{lk}_{E}(v).
\]
The full one-skeleton makes both \(E'\) and \(E\) connected.
Since both are rationally acyclic, the rational Mayer--Vietoris
sequence gives \(\widetilde H_0(A;\mathbb Q)=0\).
The group \(\widetilde H_0(A;\mathbb Z)\) is free, so it is zero.
The integral sequence now contains
\[
 H_1(E';\mathbb Z)\longrightarrow
 H_1(E;\mathbb Z)\longrightarrow
 \widetilde H_0(A;\mathbb Z)=0.
\]
Starting from the last point, induction proves
\(H_1(E_l;\mathbb Z)=0\) for every suffix.
They are connected as well.
After the suspension shift in
\eqref{c2nerve:homology-formula}, there is no reduced integral
homology in degrees \(0,1,2\).
Every higher group is finitely generated because the model is
finite, and it has zero rationalization; it is therefore finite.

For the converse, take a finite wedge of the finite Moore
complexes realizing the required groups two degrees lower.
Theorem~\ref{c2nerve:realize} gives all the prescribed groups at
one point.  An empty family is realized by a contractible model.
\end{proof}

\begin{example}
\label{c2nerve:different-comparisons}
Let \(L'\) be the tree on vertices \(2,3,4\) with edges \(23\)
and \(24\).  In the realization construction put
\[
 E=\Delta[2,3,4]\cup(1*L'),\qquad D=0*E.
\]
At the word \(1234\), the comma space is contractible, so the
first comparison is an isomorphism for all \(M\).
The second map is still \(M\oplus M\to M\).
The face \(134\) is a minimal positive nonface.
At its word the comma space is \(S^2\) up to homotopy.
Thus rational correctness at the chosen point does not imply
rational correctness throughout the total category.
\end{example}

\begin{example}
\label{c2nerve:finite-torsion}
Consider the six-vertex complex with facets
\[
 123,\ 124,\ 135,\ 146,\ 156,\ 236,\ 245,\ 256,\ 345,\ 346.
\]
It is a finite model of \(\mathbb{RP}^2\), with reduced integral
homology \(\mathbb Z/2\) in degree \(1\).
Its realization in Theorem~\ref{c2nerve:realize} has reduced
integral homology \(\mathbb Z/2\) in degree \(3\).
The labeled simplex-chain ranks at the distinguished word are
\[
 (7,21,35,45,36,13,2).
\]
Integer elementary cancellations leave the zeroth copy of
\(\mathbb Z\) and one map
\(\mathbb Z\xrightarrow{-2}\mathbb Z\) in degrees \(4\to3\).
This also displays the two nonzero mod-\(2\) homology degrees.

Using the same projective-plane complex directly as the largest
suffix gives a different result.
Its subsequent suffixes on \(23456\), \(3456\), and \(456\)
have first homology \(\mathbb Z\); the final two suffixes are
contractible.
Formula~\eqref{c2nerve:homology-formula} gives
\[
 \widetilde H_2(S_x;\mathbb Z)
   =\mathbb Z^3\oplus\mathbb Z/2.
\]
The rational hypothesis of Proposition~\ref{c2nerve:floor}
therefore fails.  Rational acyclicity of the largest suffix
alone cannot supply that hypothesis.
\end{example}

The two comparisons are governed by different finite data.
The levelwise map counts strict prefixes.
The total derived map records how those prefixes meet along
all collapsed faces.  Its global rational correctness is detected
by the single positive face, whereas its pointwise rational
correctness allows precisely the higher finite torsion described
in Proposition~\ref{c2nerve:floor}.

\section{The coefficient bar for a simplicial presheaf diagram}

\begin{corollary}[Regrouping the comma bar by simplex maps]
\label{c6nerve:coefficient-bar}
Let \(\mathcal C:\Delta^{\mathrm{op}}\to\operatorname{Cat}\)
be a strict simplicial small category, with the first-total
category and initial d\'ecalage conventions of
Section~\ref{c2oldnerve-section}.
Suppose every left Kan extension
\[
 d_{0!}:\operatorname{Ab}^{\mathcal C_{i+1}}
       \longrightarrow\operatorname{Ab}^{\mathcal C_i}
\]
is exact.
For \(x\in\mathcal C_n\), put \(J_n=(\Delta/[n])^{\mathrm{op}}\)
and define the covariant coefficient diagram
\[
 G_{n,x}(\alpha:[i]\to[n])
       =(d_{0!}\underline{\mathbb Z})(\mathcal C(\alpha)x).
\]
Its transition maps are the canonical left mates of the
commuting d\'ecalage squares.
Then for every \(M\in D(\operatorname{Ab})\),
\[
 (Lq'_!\underline M)(n,x)\simeq
 C_\bullet(J_n,G_{n,x})
       \otimes_{\mathbb Z}^{\mathbf L}M.
\]
Here
\[
 C_r(J_n,G)=\bigoplus_{\alpha_0\to\cdots\to\alpha_r}G(\alpha_0);
\]
the first face applies the coefficient map, and the other faces
compose or delete arrows.  The augmentation to \(M\) is induced
by the coefficient augmentations
\((d_{0!}\underline{\mathbb Z})(y)\to\mathbb Z\).
No boundedness assumption on \(M\), one-sided base-change
assumption, or arbitrary-ringed-topos conclusion is imposed.
\end{corollary}
\begin{proof}
Use evaluation \(R\) on all levels and its left adjoint \(E\)
in the two first-total presheaf categories.
Its explicit direct-sum induction formula makes \(E\) exact.
Evaluation is exact too, so \(E\) preserves projectives.
The adjunction calculation already proved in
\eqref{c2oldnerve-eq-first-decalage-induction} gives
\[
                  q'_!E_Y(P_i)_i
                  \simeq E_X(d_{0!}P_i)_i.
\]
This particular identity only uses the commuting simplicial
squares and the adjunctions.
Resolving \((P_i)\) by levelwise projectives and using the
assumed exactness of all \(d_{0!}\) shows that each induced
object \(E_Y(P_i)\) is \(q'_!\)-acyclic.

The augmented adjunction bar
\((E_YR)^{r+1}\underline{\mathbb Z}\) is an acyclic resolution:
after level evaluation the adjunction unit gives an extra
degeneracy, and level evaluation detects exactness.
Applying \(q'_!\) therefore computes \(Lq'_!\underline{\mathbb Z}\).
The outer indexing map is
\(\alpha_0:[i_0]\to[n]\), and subsequent induction maps form
a chain \(\alpha_0\to\cdots\to\alpha_r\) in \(J_n\).
The induction identity gives precisely \(G_{n,x}(\alpha_0)\)
as its coefficient.  The outer counit transports that
coefficient; the other counits compose or remove the later
maps.  This is the regrouping and the face calculation in the
proof of \eqref{c2oldnerve-eq-first-decalage-induction}, now used
only in this presheaf setting.  The counit augmentation is the
stated coefficient augmentation.

Finally Lemma~\ref{c2nerve:comma} already proves, for the same
first-total category functor and for arbitrary \(M\), that the
integral derived answer tensors with \(M\) in the derived sense,
compatibly with augmentation.  Apply that result to the
integral identification just obtained.  This supplies the
unbounded assertion without extending the bounded-above
arbitrary-ringed-topos theorem beyond its hypotheses.
\end{proof}

\space
\section{Induced nerves, coefficient tests, and localization}
\label{c2oldnerve-section}

The two total categories attached to a simplicial diagram retain
different information.  We construct induction under the first
base-change condition, identify the comparisons with its two nerves,
and calculate their failures with integral coefficients.
The examples separate constant vertex coefficients from arbitrary
coefficients on the arrow topos.  A final calculation identifies
the different obstruction caused by nonflat scalar extension.

\paragraph{Methods.}
The proofs use adjunction bars, Kan extensions, finite face posets,
coefficient diagrams, and point-free Yoneda tests in slice topoi.
The adjunction identities and standard split bars follow the conventions
of the Stacks Project, Sections~4.24 and~14.34
\cite[Tags 0036 and 08N8]{Stacks}.  The particular action, comparison
and colimit calculations below are proved explicitly.

All categories are small in a fixed universe and all topoi are
Grothendieck topoi.  A geometric morphism is called \emph{essential}
if its inverse image on sets has a left adjoint; a fibered topos is
\emph{good} when all its transitions are essential.
For cartesian coefficient rings, module inverse images are ordinary
sheaf inverse images, hence exact and flat-preserving.
A first-total module has transition maps \(g^*E_{i'}\to E_i\)
for \(g:i\to i'\); a second-total module has maps
\(E_i\to g^*E_{i'}\).  Exactness is tested at every level.

\begin{lemma}[Module adjoints and flat free modules]
\label{c2oldnerve-free-modules}
Let \(a:Z\to W\) be essential, and let \(A\to a^{-1}B\) be a
map of rings.  The scalar-restriction inverse image on modules has
a left adjoint.  For an object \(S\) of \(Z\),
\[
 a_!(A[S])\cong B[a_!^{\rm set}S].
\]
The module \(A[S]\) is flat, and every module is a quotient of one
of this form.
\end{lemma}
\begin{proof}
For a \(B\)-module \(N\), free-module and set adjunctions give
\[
 \operatorname{Hom}_A(A[S],a^*N)
 \cong\operatorname{Hom}_Z(S,a^{-1}\operatorname{Forget}N)
 \cong\operatorname{Hom}_B(B[a_!^{\rm set}S],N).
\]
Present any \(A\)-module by two free modules on topos objects:
use the free module on its underlying object and then the free
module on the kernel.  Taking the cokernel of the corresponding
representing objects constructs \(a_!\).  Yoneda proves
independence of the presentation, functoriality, and the adjunction.

On a site, \(A[S]\) is the sheafification of
\(U\mapsto A(U)[S(U)]\).
For a right \(A\)-module \(N\), its tensor with \(A[S]\) is the
sheafification of \(U\mapsto N(U)^{(S(U))}\).
Monomorphisms remain injective in this formula, and sheafification
is exact.  Tensor product is already right exact, so \(A[S]\) is
flat.  This argument also treats arbitrary sums of such modules.
The free module on the underlying object maps epimorphically to
the original module.
\end{proof}

Let \(R\) denote evaluation on levels of a first-total category,
and \(E_!\) its left adjoint.  It is given by
\begin{equation}
 (E_!P)_j=\bigoplus_{g:j\to i}g^*P_i .
 \label{c2oldnerve-eq-first-induction}
\end{equation}
The identity-arrow summands give the unit of this adjunction.
For cartesian rings this functor is exact and preserves levelwise
flatness.  Free flat modules at the levels and its counit therefore
give epimorphisms from induced flat objects onto every first-total
module.  Left adjoints on all levels also construct the relevant
ordinary total left adjoint: apply them to a presentation by
induced objects and take its cokernel; the same Hom adjunctions
prove that the construction is independent of presentation.

Put \(T=E_!R\).  The standard adjunction bar of \(H\) has term
\(T^{r+1}H\) in chain degree \(r\), with faces
\(T^a\varepsilon T^{r-a}\) and alternating differential.
Chain degree \(r\) is cohomological degree \(-r\).
For a double complex with internal cochain degree \(m\), total
degree is \(m-r\) and its differential is
\(\partial+(-1)^r d_{\rm internal}\).
Thus \(V[r]\) denotes a module placed in degree \(-r\).

We will use the elementary resolving-class criterion: if an
additive class containing zero is closed under sums, surjects
onto every object, and an additive right exact functor takes
acyclic bounded-above complexes from that class to acyclic
complexes, it computes the bounded-above left derived functor.
The construction and criterion are given in the Stacks Project,
Tags 05T7 and 06XN.  The acyclicity checks needed here are supplied
below, including for arbitrary complex differentials.

\subsection{One-sided pseudo-categories and their nerves}

Let $\Delta$ be the category of nonempty finite ordered sets.
A simplicial topos has geometric morphisms
$X(\alpha):X_n\to X_m$ for $\alpha:[m]\to[n]$.
Write $v_i$ for a vertex, $e_{ij}$ for an edge, $d_i$ for a face,
and $s=X(v_0),t=X(v_1):X_1\to X_0$.
A \emph{one-sided pseudo-category} satisfies the base-change
isomorphism
\begin{equation}\label{c2oldnerve-eq-first-BC}
 v_n^*s_*\xrightarrow\sim d_{n+1*}e_{n,n+1}^*
 \qquad(n\geq1)
\end{equation}
on sheaves of sets. It is \emph{two-sided} if also
\begin{equation}\label{c2oldnerve-eq-second-BC}
 t^*v_{0*}\xrightarrow\sim e_{01*}d_0^*
 \qquad(n\geq1).
\end{equation}
We assume goodness when left adjoints are used. A coefficient ring
on $X_0$ with invertible equivariance identifies all its vertex
pullbacks, giving cartesian rings $\mathcal O_n$. All module inverse
images in this simplicial setting are ordinary sheaf inverse images,
so they are exact and preserve flat modules.

An equivariant module $(M,b)$ has
$b:s^*M\to t^*M$, identity on the degeneracy
$\sigma:X_0\to X_1$, and
\begin{equation}\label{c2oldnerve-eq-action}
 e_{12}^*b\,e_{01}^*b=e_{02}^*b.
\end{equation}
Its first nerve has levels $v_n^*M$ and transition
$e_{\alpha(m),n}^*b$ for $\alpha:[m]\to[n]$.
Its second nerve has levels $v_0^*M$ and transition
$e_{0,\alpha(0)}^*b$. We denote them $\operatorname{ner} M$ and $\operatorname{ner}^oM$.

The initial d\'ecalage $Y=\operatorname{Dec}_1X$ has
$Y_n=X_{n+1}$ and $Y(\beta)=X(\widehat\beta)$, where
\[
 \widehat\beta(0)=0,\qquad
 \widehat\beta(k+1)=\beta(k)+1.
\]
Its maps $q':Y\to X$ are $d_0$ at each level, and its map
$\pi:Y\to X_0$ uses the first vertices. A superscript $o$ denotes
the induced maps of second total topoi.
For $L\in\operatorname{Mod}(\mathcal O_0)$ put
\begin{equation}\label{c2oldnerve-eq-induced-data}
 M=t_!s^*L,\qquad
 \eta:s^*L\longrightarrow t^*M,\qquad
 A_n=d_{0,n!}r_{n+1}^*L,\quad r_n=v_0:X_n\to X_0.
\end{equation}
Let $\psi_n:A_n\to r_n^*M$ be adjoint to $e_{01}^*\eta$.
Let $b'_\beta:A_i\to X(\beta)^*A_m$ be the left mate of the
commuting d\'ecalage square for $\beta:[m]\to[i]$.

For fixed $n$ set $J_n=(\Delta/[n])^{\rm op}$.
The coefficient diagram
\begin{equation}\label{c2oldnerve-eq-G-diagram}
 G_{n,L}(\alpha:[i]\to[n])=X(\alpha)^*A_i
\end{equation}
uses the maps $X(\alpha)^*b'_\gamma$ on
$\alpha\to\alpha\gamma$.
Once $M$ has its induced action, define
$F_{n,L}:[n]\to\operatorname{Mod}(\mathcal O_n)$ by
$F_{n,L}(j)=v_j^*M$ and $F_{n,L}(j\leq k)=e_{jk}^*b$.
The functor $\inf:J_n\to[n]$ takes $\alpha$ to $\alpha(0)$.
For a covariant diagram $G$ on a category $J$, our category bar is
\begin{equation}\label{c2oldnerve-eq-category-bar}
 C_r(J,G)=\bigoplus_{x_0\to\cdots\to x_r}G(x_0).
\end{equation}
The zeroth face applies the coefficient map and deletes $x_0$;
the other faces delete the indicated object, composing adjacent
arrows where necessary. The boundary is their alternating sum.

\begin{theorem}[Induction and the precise nerve tests]
\label{c2oldnerve-theorem-nerve}
For a good one-sided pseudo-category with the cartesian coefficient
ring just specified, $M$ in \eqref{c2oldnerve-eq-induced-data} has the unique
induced equivariant action characterized by
\begin{equation}\label{c2oldnerve-eq-induced-action}
 e_{12}^*b\,e_{01}^*\eta=e_{02}^*\eta.
\end{equation}
It is left adjoint induction from modules on $X_0$.
For every $\beta:[m]\to[i]$,
\begin{equation}\label{c2oldnerve-eq-psi-compatibility}
 X(\beta)^*\psi_m\,b'_\beta
 =e_{0,\beta(0)}^*b\,\psi_i.
\end{equation}
Consequently these maps give a natural morphism
\begin{equation}\label{c2oldnerve-eq-second-nerve-map}
 \Psi_L:q'^{o}_!\pi^{o*}L\longrightarrow\operatorname{ner}^o(M).
\end{equation}
The first-total underived comparison is always an isomorphism:
\begin{equation}\label{c2oldnerve-eq-underived-nerve}
 q'_!\pi^*L\simeq\operatorname{ner}(M),\qquad
 \operatorname*{colim}_{J_n}G_{n,L}=F_{n,L}(n).
\end{equation}

If every $d_{0,i!}$ preserves flat short exact sequences, then
$Lq'_!$ exists on bounded-above complexes. For flat $L$ its
comparison to \eqref{c2oldnerve-eq-underived-nerve}, at level $n$, is
\begin{equation}\label{c2oldnerve-eq-first-derived-nerve}
 (Lq'_!\pi^*L)_n\simeq C_\bullet(J_n,G_{n,L})
 \longrightarrow F_{n,L}(n).
\end{equation}

For specified $L$, the morphism \eqref{c2oldnerve-eq-second-nerve-map} is
invertible exactly under the coefficient condition $\mathrm{BC}_L$
\begin{equation}\label{c2oldnerve-eq-restricted-BC}
 \psi_n:d_{0,n!}r_{n+1}^*L\xrightarrow\sim r_n^*t_!s^*L
 \quad\text{for every }n\geq0.
\end{equation}
This condition also makes the augmented first-total bar
contractible at each level. Under the hypotheses of
\eqref{c2oldnerve-eq-first-derived-nerve}, it makes the derived comparison
an isomorphism. Two-sidedness implies \eqref{c2oldnerve-eq-restricted-BC}.

More generally let $\theta:G_{n,L}\to F_{n,L}\inf$ have
$\theta_\alpha=X(\alpha)^*\psi_i$, and form the homological cone
\begin{align}
 T_{n,L,r}&=C_r(J_n,F_{n,L}\inf)\oplus C_{r-1}(J_n,G_{n,L}),
 \label{c2oldnerve-eq-obstruction-cone}\\
 \partial(y,x)&=(\partial y+C(\theta)x,-\partial x).\notag
\end{align}
The first-total augmentation is a levelwise chain homotopy
equivalence exactly when every $T_{n,L}$ is contractible.
Under the hypotheses of \eqref{c2oldnerve-eq-first-derived-nerve}, the
derived comparison is an isomorphism exactly when every
$T_{n,L}$ is acyclic.
\end{theorem}

The last criterion concerns homotopies at each level. It does not
claim that a choice of these homotopies is compatible with the
transitions of the total topos. Nor does equality of the two
colimits identify $G_{n,L}$ with $F_{n,L}\inf$.

\subsection{Induction and the comparison criteria}

We prove that induction and its comparison maps require only
the first base-change axiom, taking particular care over the
associativity of the induced action.

\begin{lemma}[The induced action]
\label{c2oldnerve-lemma-derived-induced-action}
For the good one-sided pseudo-category fixed above, $M=t_!s^*L$ has the
action \eqref{c2oldnerve-eq-induced-action} and is left adjoint induction.
\end{lemma}

\begin{proof}
The first base-change isomorphism in dimension one and its
conjugate adjunction give, for modules $P,Q$ on $X_1$,
\begin{equation}\label{c2oldnerve-eq-induced-bijection}
 \operatorname{Hom}_{X_1}(s^*t_!P,Q)
 \simeq\operatorname{Hom}_{X_2}(e_{01}^*P,e_{12}^*Q),
 \quad h\longmapsto e_{12}^*h\,e_{01}^*\eta_P.
\end{equation}
Indeed its intermediate left base-change isomorphism is
$e_{12!}e_{01}^*P\simeq s^*t_!P$.
Taking $P=s^*L$, $Q=t^*M$ and the map $e_{02}^*\eta$
constructs a unique $b$ satisfying \eqref{c2oldnerve-eq-induced-action}.
Pull that equation back along the map with vertices $(0,1,1)$.
Its equality $t^*(\sigma^*b)\eta=\eta$, followed by the
adjunction $t_!\dashv t^*$, proves $\sigma^*b=1_M$.

To prove associativity without a second-square assumption,
we first construct a comparison object. For any module $N$
on $X_0$, set $C(N)=s_*t^*N$, with counit
$\varepsilon:s^*C(N)\to t^*N$. The first axiom gives
\begin{equation}\label{c2oldnerve-eq-coind-evaluation}
 \operatorname{Hom}_{X_n}(P,v_n^*C(N))
 \simeq\operatorname{Hom}_{X_{n+1}}(d_{n+1}^*P,v_{n+1}^*N),
\end{equation}
by pulling back the counit and composing with it.
For $n=0$ this is the ordinary $s^*\dashv s_*$ adjunction.
At $n=1$ it constructs a unique
$c:s^*C(N)\to t^*C(N)$ satisfying
\begin{equation}\label{c2oldnerve-eq-coind-action}
 \varepsilon_{12}c_{01}=\varepsilon_{02}.
\end{equation}
Subscripts denote pullback to the indicated edge. The unit
law follows by pullback along $(0,0,1)$ and the degree-zero
bijection. On $X_3$,
\[
 \varepsilon_{23}c_{12}c_{01}
 =\varepsilon_{13}c_{01}
 =\varepsilon_{03}
 =\varepsilon_{23}c_{02}.
\]
The degree-two bijection \eqref{c2oldnerve-eq-coind-evaluation} is
injective, so $c_{12}c_{01}=c_{02}$ on $X_2$.
Thus $C(N)$ is equivariant, using only the first axiom.
Let $r:C(N)\to N$ be the degeneracy pullback of $\varepsilon$.

If $(N,m)$ is already equivariant and $u:L\to N$, let
$\widetilde u:M\to N$ be adjoint to $m\,s^*u$.
Under \eqref{c2oldnerve-eq-induced-bijection}, the two sides of
\begin{equation}\label{c2oldnerve-eq-intertwiner-before-associativity}
 t^*\widetilde u\,b=m\,s^*\widetilde u
\end{equation}
become $e_{02}^*(m\,s^*u)$ and
$e_{12}^*m\,e_{01}^*m\,v_0^*u$, respectively.
They agree by the action law for $m$.

Apply this with the equivariant object $C(M)$ and the map
$u:L\to C(M)$ adjoint to $\eta$ under $s^*\dashv s_*$.
It gives $j:M\to C(M)$ satisfying $t^*j\,b=c\,s^*j$.
Pulling \eqref{c2oldnerve-eq-coind-action} back along $(0,1,1)$ gives
$t^*r\,c=\varepsilon$. Hence
\[
 t^*(rj)\eta=t^*r\,c\,s^*u
 =\varepsilon s^*u=\eta.
\]
Adjunction gives $rj=1_M$. Pull the intertwining equation
for $j$ to the three edges of $X_2$. The action law for $c$
then gives
$v_2^*j\,e_{12}^*b\,e_{01}^*b=v_2^*j\,e_{02}^*b$.
Cancel the split monomorphism $v_2^*j$. This proves the
action law for $b$.

The induction unit is $\iota=\sigma^*\eta:L\to M$.
For equivariant $(N,m)$, the maps
$u\mapsto\widetilde u$ and $w\mapsto w\iota$ are inverse.
One composite is the identity by the unit law for $m$.
For the other, pull \eqref{c2oldnerve-eq-induced-action} along
$(0,0,1)$ to obtain $b\,s^*\iota=\eta$ and use
$t_!\dashv t^*$ with the equivariance of $w$.
This proves the induction adjunction and naturality.
\end{proof}

\begin{proposition}[The comparison respects every simplicial operator]
\label{c2oldnerve-proposition-derived-psi}
The maps $\psi_n$ satisfy \eqref{c2oldnerve-eq-psi-compatibility}.
They therefore define \eqref{c2oldnerve-eq-second-nerve-map}.
\end{proposition}

\begin{proof}
For $P=r_{m+1}^*L$, the mate $b'_\beta$ is the composite
\begin{align*}
 d_{0,i!}X(\widehat\beta)^*P
 &\longrightarrow
 d_{0,i!}X(\widehat\beta)^*d_{0,m}^*d_{0,m!}P\\
 &\simeq d_{0,i!}d_{0,i}^*X(\beta)^*d_{0,m!}P
 \longrightarrow X(\beta)^*d_{0,m!}P.
\end{align*}
The first and last maps are unit and counit. Their triangle
identities give compatibility with composition of the
$\beta$'s, so these maps give the second-total structure on
the levelwise adjoint $A_n=(q'^{o}_!\pi^{o*}L)_n$.

Apply the adjunction bijection
\[
 \operatorname{Hom}_{X_i}(d_{0,i!}r_{i+1}^*L,v_{\beta(0)}^*M)
 \simeq
 \operatorname{Hom}_{X_{i+1}}(r_{i+1}^*L,v_{\beta(0)+1}^*M).
\]
The left side of \eqref{c2oldnerve-eq-psi-compatibility} has adjunct
$e_{0,\beta(0)+1}^*\eta$, by the mate definition and the
triangle identity. The right side has adjunct
$e_{1,\beta(0)+1}^*b\,e_{01}^*\eta$.
They agree by pulling \eqref{c2oldnerve-eq-induced-action} along
the map with vertices $(0,1,\beta(0)+1)$.
Repeated vertices are allowed, so this also covers
$\beta(0)=0$. No $\psi_n$ has been inverted in this proof.
\end{proof}

\begin{proposition}[The underived first-total identity]
\label{c2oldnerve-proposition-derived-underived}
The comparison \eqref{c2oldnerve-eq-underived-nerve} is an isomorphism
of first-total modules for every coefficient $L$.
\end{proposition}

\begin{proof}
Write $H=\pi^*L$. Induction from levels on $Y$ and $X$
satisfies, by adjunction,
\begin{equation}\label{c2oldnerve-eq-first-decalage-induction}
 q'_!E_{Y!}P\simeq E_{X!}(d_{0,i!}P_i)_i,
\end{equation}
because maps from either side to $B$ identify with
$\prod_i\operatorname{Hom}_{X_{i+1}}(P_i,d_{0,i}^*B_i)$.
Expand the standard bar of the cartesian module $H$ using
\eqref{c2oldnerve-eq-first-decalage-induction}. At level $n$ it is
exactly $C_\bullet(J_n,G_{n,L})$.
Indeed the outer indexing map is $\alpha_0:[i_0]\to[n]$,
and further maps give a string
$\alpha_0\to\cdots\to\alpha_r$ in $J_n$.
Cartesianity identifies the coefficient with $G(\alpha_0)$.
The outer counit applies $b'_\gamma$ and deletes the first
object, and the remaining counits delete objects or compose
arrows. These are precisely the faces in
\eqref{c2oldnerve-eq-category-bar}, without a face-order reversal.

The ordinary coequalizer of the first two bar terms presents
$H$. Since $q'_!$ is right exact, it follows that
$(q'_!H)_n=\operatorname*{colim}_{J_n}G_{n,L}$.
Proposition~\ref{c2oldnerve-proposition-derived-psi} gives the natural
transformation $\theta:G\to F\inf$.
The maps
\[
 \lambda_\alpha=F(\alpha(0)\leq n)\theta_\alpha:G(\alpha)\to F(n)
\]
form a cocone. Conversely, a cocone $h_\alpha:G(\alpha)\to W$
satisfies $h_\alpha=h_{v_{\alpha(0)}}\theta_\alpha$,
because the arrow from $\alpha$ to its first vertex has
map $\theta_\alpha$; this is
\eqref{c2oldnerve-eq-psi-compatibility} with $\beta=v_0$ and $\psi_0=1$.

For an edge $e_{jk}$, its comparison $\theta_{e_{jk}}$
is invertible. The two base-change squares in dimension one
are the same square, so the first axiom gives $\psi_1$.
The two arrows from that edge to its vertices consequently
imply $h_{v_j}=h_{v_k}F(j\leq k)$.
Taking $k=n$ proves $h_\alpha=h_{v_n}\lambda_\alpha$,
uniquely. This establishes the asserted colimit.

For $\beta:[m]\to[n]$, the first-total transport sends the
summand indexed by $\alpha$ to that indexed by $\beta\alpha$.
The cocone just described identifies the resulting transport
with $e_{\beta(m),n}^*b$. Hence the level isomorphisms give
the first nerve, including all its structure maps.
\end{proof}

\begin{lemma}[A signed split adjunction bar]
\label{c2oldnerve-split-bar}
Let \(E_!\dashv R\) be an additive adjunction, with \(T=E_!R\).
For every induced object \(E_!W\), the augmented bar
\(T^{\bullet+1}E_!W\to E_!W\) is contractible.
If \(K\) is a bounded-above complex whose terms are induced
objects, then for any additive functor \(u_!\) the map
\[
 \operatorname{Tot}\bigl(u_!T^{\bullet+1}K\bigr)\longrightarrow u_!K
\]
is a quasi-isomorphism.  The differentials of \(K\) need not
come from maps between the chosen level families.
\end{lemma}
\begin{proof}
Let \(\eta:\operatorname{id}\to RE_!\) be the unit.
In augmented degree \(r\geq-1\), put
\[
 h_r=T^{r+1}E_!\eta_W,\qquad k_r=(-1)^{r+1}h_r.
\]
At \(r=-1\), this means \(h_{-1}=E_!\eta_W\).
The adjunction triangles give
\(d_{r+1}h_r=1\) and
\(d_a h_r=h_{r-1}d_a\) for \(0\leq a\leq r\).
Taking the alternating sum proves
\(\partial k+k\partial=1\), including the augmentation.
An additive functor preserves this identity.

Apply that contraction separately in each internal degree
of \(K\).  If \(K^m=0\) for \(m>N\), then in total degree
\(n=m-r\) only \(0\leq r\leq N-n\) occurs.
After replacing \(m\) by \(N-m\), the double complex has
first-quadrant indexing and finite diagonal sums. The resulting finite-filtration convergence
is the Stacks Project, Lemma~12.25.3, Tag~0132.
Its horizontal homology therefore computes the asserted
quasi-isomorphism.  This argument does not assume that the
separate contractions commute with the vertical differentials.
\end{proof}

\begin{proposition}[The derived d\'ecalage bar]
\label{c2oldnerve-proposition-derived-decalage}
If each $d_{0,i!}$ preserves short exact sequences of flat modules,
then $Lq'_!$ exists on $D^-$, and
\eqref{c2oldnerve-eq-first-derived-nerve} holds for flat $L$.
\end{proposition}

\begin{proof}
Let $R_Y$ be evaluation and put $T_Y=E_{Y!}R_Y$.
Cartesianity of the rings makes every transition inverse image
exact and flat-preserving. Formula \eqref{c2oldnerve-eq-first-induction}
therefore shows that $E_{Y!}$ and $T_Y$ are exact and preserve
levelwise flatness. Let $\mathcal P$ be the class of modules
$E_{Y!}P$ with each $P_i$ flat. Free modules on sheaf objects
provide epimorphisms from this class onto every total module. The sectionwise free-module and
sheafification argument is the flat-generator construction in the
Stacks Project, Lemmas~18.28.7--8, Tags~03EV and~03EW. For left modules
over a noncommutative ring, tensor with right modules in that order.

Consider an acyclic bounded-above complex $K$ with terms in
$\mathcal P$ and arbitrary differentials. Its levelwise cycles
are flat, by descending induction on the degree using the
flat-kernel criterion.  Explicitly, in an exact sequence
$0\to Z^m\to K^m\to Z^{m+1}\to0$ with the latter two
modules flat, tensoring with a right module stays exact;
the kernel criterion then makes $Z^m$ flat.  Starting above
the highest nonzero degree proves this for every cycle. Every $T_Y^rK$ is likewise acyclic with
flat terms and flat cycles. Formula
\eqref{c2oldnerve-eq-first-decalage-induction} gives
\[
 (q'_!E_{Y!}P)_n
   =\bigoplus_{\alpha:[i]\to[n]}X(\alpha)^*d_{0,i!}P_i.
\]
The assumed flat exactness and exactness of $X(\alpha)^*$
therefore make each column
$q'_!T_Y^{r+1}K$ acyclic. The augmented bar of each induced
term of $K$ is split by the unit of $E_{Y!}\dashv R_Y$.
Its image under $q'_!$ is consequently contractible by
Lemma~\ref{c2oldnerve-split-bar}, with the displayed signs.
The two filtrations of this bounded-above double complex
have finite diagonals. One identifies its total with
$q'_!K$; the other proves that total acyclic.
Thus $\mathcal P$ is adapted, including for arbitrary
differentials. Tags~05T7 and~06XN give the asserted derived
functor.

For $H=\pi^*L$, all levels are flat when $L$ is flat.
Every term $T_Y^{r+1}H$ belongs to $\mathcal P$, and the
augmented standard bar is exact because its evaluation
is split by the unit. It is an adapted resolution of $H$.
Its image was identified, with its faces and signs, in
Proposition~\ref{c2oldnerve-proposition-derived-underived}.
This proves the formula and identifies its augmentation
with the derived-to-underived comparison.
\end{proof}

\begin{proposition}[Signed contraction and comparison cones]
\label{c2oldnerve-proposition-derived-contraction}
The remaining assertions of Theorem~\ref{c2oldnerve-theorem-nerve}
hold with the cone convention \eqref{c2oldnerve-eq-obstruction-cone}.
\end{proposition}

\begin{proof}
Evaluation on the second total category is exact and
conservative. The components of $\Psi_L$ are precisely
$\psi_n$, so its invertibility is equivalent to
\eqref{c2oldnerve-eq-restricted-BC}.
The full adjunction conjugate of the second base-change
map \eqref{c2oldnerve-eq-second-BC} is
$d_{0,n!}r_{n+1}^*\to r_n^*t_!s^*$ after applying the
coefficient inverse image. On cartesian rings the
set adjunctions induce the module adjunctions, and the
same units and counits give $\psi_n$. Two-sidedness
therefore implies \eqref{c2oldnerve-eq-restricted-BC}.

Here is an explicit contraction of the target bar, valid
for every covariant $F:[n]\to\operatorname{Mod}(\mathcal O_n)$.
Write $p=\inf:J_n\to[n]$, and let
$j:[n]\to J_n$ take $k$ to the suffix inclusion
$[n-k]\hookrightarrow[n]$ with image $\{k,\ldots,n\}$.
Then $pj=\operatorname{id}$. The factorization of every
$\alpha:[i]\to[n]$ through that suffix gives a natural
transformation $\tau:jp\to\operatorname{id}_{J_n}$ with $p\tau=\operatorname{id}$.
Let
\[
 P:C_\bullet(J_n,Fp)\longrightarrow C_\bullet([n],F),
 \qquad
 J:C_\bullet([n],F)\longrightarrow C_\bullet(J_n,Fp)
\]
be the maps induced by $p,j$; thus $PJ=\operatorname{id}$.
For a generator $(z;\alpha_0\to\cdots\to\alpha_r)$ set
\begin{align*}
 H_r(z;\alpha_0\to\cdots\to\alpha_r)
   =\sum_{k=0}^r(-1)^k
   (z;jp\alpha_0\to\cdots\to jp\alpha_k
          \xrightarrow{\tau_{\alpha_k}}\alpha_k
          \to\cdots\to\alpha_r).
\end{align*}
The coefficient remains $z$, since $p\tau=\operatorname{id}$.
The internal terms cancel in pairs in the alternating
boundary, and the two end terms give
\[
 \partial H+H\partial=\operatorname{id}-JP.
\]
This identity also holds in degree zero, where the
boundary of $(z;jp\alpha\to\alpha)$ is the desired
difference.

The terminal object $n$ gives an augmentation
$\epsilon:C_\bullet([n],F)\to F(n)$ and a section $s$
supported at $n$. For $r\geq0$ put
\[
 k_r(z;i_0\to\cdots\to i_r)
   =(-1)^{r+1}(z;i_0\to\cdots\to i_r\to n).
\]
Direct cancellation gives
$\partial k+k\partial=\operatorname{id}-s\epsilon$.
Consequently the augmented target bar has contraction
\begin{equation}\label{c2oldnerve-eq-signed-contraction}
 K_r=H_r+Jk_rP\quad(r\geq0),\qquad K_{-1}=Js.
\end{equation}
In degree zero, $\partial K_0+K_{-1}\epsilon=\operatorname{id}$;
in augmented degree $-1$, $\epsilon K_{-1}=\operatorname{id}$.
These formulas establish all signs without passing to
normalized chains.

Under $\mathrm{BC}_L$, the map $\theta:G\to Fp$ is
an objectwise isomorphism. Transporting
\eqref{c2oldnerve-eq-signed-contraction} through its bar isomorphism
contracts the source augmentation. This proves both
the homotopy assertion and, using
Proposition~\ref{c2oldnerve-proposition-derived-decalage}, the
derived assertion.

Without $\mathrm{BC}_L$, write $f=C(\theta)$. The source
augmentation is $\epsilon f$, and the preceding
contraction makes $\epsilon$ a chain homotopy
equivalence. Therefore $\epsilon f$ is a chain homotopy
equivalence exactly when $f$ is one. In the homotopy
category of complexes, the mapping-cone triangle of
$f$ shows that this is equivalent to its cone being
contractible. This elementary cone test does not require
projective terms: a contraction of
$\partial(y,x)=(\partial y+fx,-\partial x)$ has a lower
left component which is a chain map inverse to $f$
up to the two diagonal homotopies. Conversely, an
inverse to $f$ in the homotopy category makes that
triangle's third object zero, which means precisely
that its identity is null-homotopic.
For the general homotopy-category and cone criteria, see
\cite[Proposition 13.10.3, Tag 014S; Lemma 13.4.9, Tag 05QR]{Stacks}.

Similarly, the long exact homology sequence of the
cone shows that $\epsilon f$ is a quasi-isomorphism
exactly when the cone is acyclic. Exact conservative
evaluation detects the cohomology sheaves of a total
complex. This proves the final derived criterion.
All contractions here are asserted at a fixed level;
no compatible global choice is used.
\end{proof}

\subsection{A second contraction by adjoining the last vertex}

\begin{proposition}[The append-vertex contraction]
\label{c2oldnerve-append-contraction}
Let \(F:[n]\to\mathcal A\) be a covariant diagram in an additive
category admitting the coproducts in the category bar.  Put
\(J=(\Delta/[n])^{\mathrm{op}}\) and
\(p(\alpha)=\alpha(0)\).  The augmentation
\[
 C_\bullet(J,Fp)\longrightarrow F(n)
\]
has the following contraction on the unnormalized bar: the difference
of the two prisms obtained by adjoining the last vertex, followed by
the correction through the full constant-category bar described below.
All constructions are at the fixed level \(n\).
\end{proposition}

\begin{proof}
For \(\alpha:[i]\to[n]\), define \(E\alpha:[i+1]\to[n]\) by
\((E\alpha)(a)=\alpha(a)\) for \(a\leq i\) and
\((E\alpha)(i+1)=n\).  An arrow \(\alpha\to\beta\) of \(J\)
is represented by \(\gamma:[j]\to[i]\) with
\(\beta=\alpha\gamma\).  Extend it by
\(\widehat\gamma(a)=\gamma(a)\) for \(a\leq j\) and
\(\widehat\gamma(j+1)=i+1\).  These formulas respect identities and
composition, so they define an endofunctor \(E\) of \(J\).
Let \(v\) be the vertex selecting \(n\), and let \(c\) be the
constant functor at \(v\).  The inclusion of the original vertices
and the selection of the appended vertex give natural transformations
\[
 \eta:E\longrightarrow\operatorname{id}_J,
 \qquad \rho:E\longrightarrow c.
\]
The directions follow from the opposite in the definition of \(J\).
We have \(pE=p\); the coefficient map along \(\eta\) is the
identity, while that along \(\rho\) is
\(F(\alpha(0)\leq n)\).

Write \(B=C_\bullet(J,Fp)\).  A natural transformation
\(a\to b\), with these coefficient maps, gives the prism which
inserts its arrow in position \(k\) with sign \((-1)^k\).
Thus, on a string \(z;\alpha_0\to\cdots\to\alpha_r\), put
\begin{align*}
 U_r&=\sum_{k=0}^r(-1)^k
 (z;E\alpha_0\to\cdots\to E\alpha_k
       \xrightarrow{\eta_{\alpha_k}}\alpha_k
       \to\cdots\to\alpha_r),\\
 V_r&=\sum_{k=0}^r(-1)^k
 (z;E\alpha_0\to\cdots\to E\alpha_k
       \xrightarrow{\rho_{\alpha_k}}v
       \xrightarrow{1}\cdots\xrightarrow{1}v).
\end{align*}
In the second formula there are \(r-k\) identity arrows after
\(\rho_{\alpha_k}\).  The coefficient \(z\) starts in
\(F(\alpha_0(0))\) in both formulas.  Taking the alternating
boundary, the interior deletion terms cancel against those for the
adjacent insertion.  Naturality pairs the terms which cross the
inserted arrow, including the zeroth face with its coefficient map.
Only the two endpoint terms remain.  Consequently
\[
 \partial U+U\partial=1-E_*,\qquad
 \partial V+V\partial=c_*-E_*.
\]

It is necessary to retain the positive-degree identity strings in
\(c_*\).  Let \(D=C_\bullet(*,F(n))\) be the full unnormalized
bar of the category with one object and only its identity.
There are chain maps
\[
 q:B\longrightarrow D,\qquad i:D\longrightarrow B.
\]
In degree \(r\), \(q\) sends a string with coefficient \(z\)
to the unique length-\(r\) identity string with coefficient
\(F(\alpha_0(0)\leq n)z\); \(i\) includes that string at \(v\).
Coefficient functoriality verifies the zeroth face, and all other
faces commute immediately.  Hence \(c_*=iq\), and
\[
 \partial(U-V)+(U-V)\partial=1-iq.
\]

Every \(D_r\) is \(F(n)\).  Its differential for \(r>0\) is
\(\sum_{a=0}^r(-1)^a\) times the identity.  Let
\(\epsilon_D:D\to F(n)\) be the degree-zero augmentation and
\(s_D:F(n)\to D\) its degree-zero section.  For \(r\geq0\), set
\[
 k_r=(-1)^{r+1}\operatorname{id}:D_r\longrightarrow D_{r+1}.
\]
The alternating sums give
\(\partial k+k\partial=1-s_D\epsilon_D\): in degree zero both
sides vanish, and in each positive degree exactly one of the two
successive alternating sums is one, with the displayed sign.
In augmented degree \(-1\), set \(k_{-1}=s_D\).

Now define
\[
 h_r=U_r-V_r+i k_rq\quad(r\geq0),\qquad
 h_{-1}=s=i s_D.
\]
With \(\epsilon=\epsilon_Dq\), the chain-map properties of \(i,q\)
give
\begin{align*}
 \partial h+h\partial
 &=1-iq+i(1-s_D\epsilon_D)q\\
 &=1-s\epsilon.
\end{align*}
This displayed identity uses the nonaugmented differential:
in degree zero it says
\(\partial h_0=1-s\epsilon\), and in every positive degree it
says \(\partial h+h\partial=1\).
With the augmented differential \(\partial_0=\epsilon\) and
\(h_{-1}=s\), the remaining identities are explicitly
\[
 \partial h_0+h_{-1}\epsilon=1,
 \qquad \epsilon h_{-1}=1.
\]
Thus \(\partial h+h\partial=1\) in every augmented degree,
including degrees zero and minus one.  The formula works without
normalizing the bar.  It is distinct from the suffix-section
contraction and needs no flatness or exactness hypothesis.
When the coefficient transformation \(\theta:G\to Fp\) is an
objectwise isomorphism, its induced bar isomorphism transports this
contraction to the augmented \(G\)-bar.  No choice compatible across
different levels is asserted.
\end{proof}

\subsection{Universal generators and induction}
\label{c2aggregate:monadic-induction}

Let \(X\) be a good simplicial topos, with
\(X(\alpha):X_n\to X_m\) for \(\alpha:[m]\to[n]\).
Write \(r_n=v_0\), \(w_n=v_n\), and
\(s=v_0,t=v_1:X_1\to X_0\). We assume the canonical
base-change isomorphisms
\begin{equation}
 w_n^*s_*\xrightarrow{\sim}d_{n+1*}e_{n,n+1}^*
 \qquad(n\geq1).
 \label{c2aggregate:first-base-change}
\end{equation}
The coefficient rings are cartesian and come from a ring on
\(X_0\) with invertible equivariance. Rings may be noncommutative;
modules are left modules, and flatness is tested against right modules.
All inverse images below are ordinary sheaf inverse images and are
exact and flat-preserving.

Essentialness supplies module left adjoints. Indeed, if \(f\) is an
essential transition and \(S\) is a sheaf of sets on its source, then
the free-module and set adjunctions give
\[
 \operatorname{Hom}\bigl(\mathcal O_{\mathrm{src}}[S],f^*N\bigr)
 \simeq
 \operatorname{Hom}\bigl(\mathcal O_{\mathrm{tgt}}
       [f_!^{\mathrm{sets}}S],N\bigr).
\]
A free presentation of a source module and the corresponding
coequalizer construct \(f_!\) on all modules. The underlying set
functor of module direct image is set direct image. Thus the
base-change comparisons in \eqref{c2aggregate:first-base-change}
are linear and remain isomorphisms on modules. Taking their left
adjoint mates gives
\begin{equation}
 \chi_n:e_{n,n+1!}d_{n+1}^*
       \xrightarrow{\sim}s^*w_{n!}.
 \label{c2aggregate:left-mate}
\end{equation}
For a module \(R\) on \(X_n\), the adjoint of \(\chi_n(R)\) is
\begin{equation}
 d_{n+1}^*R
 \xrightarrow{d_{n+1}^*\eta^{w_n}_R}
 d_{n+1}^*w_n^*w_{n!}R
 =e_{n,n+1}^*s^*w_{n!}R.
 \label{c2aggregate:mate-unit-formula}
\end{equation}
This formula follows directly from the unit and counit defining the
canonical right base-change map.

Put \(T=t_!s^*\) and \(W_n=w_{n!}r_n^*\). For a module \(P\)
on \(X_0\), let
\[
 \eta_P:s^*P\longrightarrow t^*TP
\]
be the unit of \(t_!\dashv t^*\) at \(s^*P\).

\begin{lemma}[Universal generators on a string of edges]
\label{c2aggregate:universal-generators}
For \(n\geq1\), set
\begin{equation}
 g_n(P)=e_{n-1,n}^*\eta_{T^{n-1}P}\cdots
        e_{12}^*\eta_{TP}\,e_{01}^*\eta_P:
 r_n^*P\longrightarrow w_n^*T^nP.
 \label{c2aggregate:generator-formula}
\end{equation}
The adjoint \(\lambda_n(P):W_nP\to T^nP\) is an isomorphism.
Consequently, for every \(Q\), the map
\begin{equation}
 \begin{aligned}
 \operatorname{Hom}_{X_0}(T^nP,Q)
 &\xrightarrow{\sim}
 \operatorname{Hom}_{X_n}(r_n^*P,w_n^*Q),\\
 h&\longmapsto w_n^*h\,g_n(P)
 \end{aligned}
 \label{c2aggregate:universal-bijection}
\end{equation}
is bijective.
\end{lemma}

\begin{proof}
For \(n=1\), this is the adjunction \(t_!\dashv t^*\).
Suppose the assertion holds in degree \(n\). The left mate gives
\[
 \begin{aligned}
 W_{n+1}P
 &=t_!e_{n,n+1!}d_{n+1}^*r_n^*P\\
 &\xrightarrow{t_!\chi_n}
   t_!s^*w_{n!}r_n^*P
   =TW_nP
   \xrightarrow{T\lambda_n}T^{n+1}P.
 \end{aligned}
\]
All displayed arrows are isomorphisms. Substitute
\eqref{c2aggregate:mate-unit-formula} and use naturality of the
unit of \(t_!\dashv t^*\). The adjoint of this composite is
\[
 e_{n,n+1}^*\eta_{T^nP}\,d_{n+1}^*g_n(P),
\]
which is \(g_{n+1}(P)\). This proves the induction. The final
bijection is the adjunction for \(w_{n!}\), composed with
\(\lambda_n\).
\end{proof}

\begin{proposition}[The induction monad]
\label{c2aggregate:induction-monad}
There is a monad structure \((T,u,\mu)\) with
\(u_P=\sigma^*\eta_P\), where \(\sigma:X_0\to X_1\) is the
degeneracy, and with multiplication characterized by
\begin{equation}
 w_2^*\mu_P\,g_2(P)=e_{02}^*\eta_P.
 \label{c2aggregate:multiplication-characterization}
\end{equation}
Its algebras are exactly the equivariant modules on \(X\).
The free algebra on \(L\) has underlying module \(M=TL\), and
its action \(b:s^*M\to t^*M\) is the unique map satisfying
\begin{equation}
 e_{12}^*b\,e_{01}^*\eta_L=e_{02}^*\eta_L.
 \label{c2aggregate:free-action-characterization}
\end{equation}
Thus \(L\mapsto(TL,b)\) is left adjoint to forgetting
equivariance.
\end{proposition}

\begin{proof}
The universal bijection in degree two defines \(\mu_P\).
Equivalently, it is the map
\[
 T^2P\simeq w_{2!}r_2^*P
 =t_!d_{1!}d_1^*s^*P
 \xrightarrow{t_!\epsilon_{d_1}}t_!s^*P.
\]
The unit \(u_P\) is also the map induced by the counit of
\(\sigma_!\dashv\sigma^*\):
\[
 P=t_!\sigma_!\sigma^*s^*P\longrightarrow t_!s^*P.
\]

To verify associativity, use
\eqref{c2aggregate:universal-bijection} in degree three. Apply
\eqref{c2aggregate:multiplication-characterization} on the
triangles with vertices \((1,2,3)\) and \((0,1,3)\). This gives
\[
 \begin{aligned}
 w_3^*(\mu_P\mu_{TP})g_3(P)
 &=w_3^*\mu_P\,e_{13}^*\eta_{TP}\,e_{01}^*\eta_P\\
 &=e_{03}^*\eta_P.
 \end{aligned}
\]
For the other composite, naturality of \(\eta\) gives
\[
 w_3^*T\mu_P\,e_{23}^*\eta_{T^2P}
 =e_{23}^*\eta_{TP}\,v_2^*\mu_P.
\]
Using the multiplication characterization on the triangles
\((0,1,2)\) and \((0,2,3)\), we obtain
\[
 \begin{aligned}
 w_3^*(\mu_PT\mu_P)g_3(P)
 &=w_3^*\mu_P\,e_{23}^*\eta_{TP}\,e_{02}^*\eta_P\\
 &=e_{03}^*\eta_P.
 \end{aligned}
\]
The degree-three bijection proves
\(\mu_P\mu_{TP}=\mu_PT\mu_P\).

Pulling the multiplication characterization back along the
degeneracy with vertices \((0,1,1)\) yields
\[
 t^*\mu_P\,t^*u_{TP}\,\eta_P=\eta_P.
\]
Adjunction gives \(\mu_Pu_{TP}=\operatorname{id}_{TP}\).
Pullback along \((0,0,1)\) yields
\[
 t^*\mu_P\,\eta_{TP}\,s^*u_P=\eta_P.
\]
Since \(\eta_{TP}s^*u_P=t^*Tu_P\,\eta_P\), adjunction gives
\(\mu_PTu_P=\operatorname{id}_{TP}\). These are the two unit
identities.

A map \(a:TN\to N\) is adjoint to
\(c=t^*a\,\eta_N:s^*N\to t^*N\). Its unit identity is
\(\sigma^*c=\operatorname{id}_N\). Under the universal
bijection in degree two, the maps \(aTa\) and \(a\mu_N\)
correspond to
\[
 e_{12}^*c\,e_{01}^*c
 \quad\text{and}\quad e_{02}^*c,
\]
respectively. Hence the algebra associativity condition is exactly
the equivariant action condition.

The free algebra has map \(\mu_L:T(TL)\to TL\), so its action is
\(b=t^*\mu_L\,\eta_{TL}\). Its defining equation is
\eqref{c2aggregate:free-action-characterization}. To prove
uniqueness, the degree-one left mate gives, for every module \(Q\)
on \(X_1\), the bijection
\begin{equation}
 \begin{aligned}
 \operatorname{Hom}_{X_1}(s^*TL,Q)
 &\xrightarrow{\sim}
 \operatorname{Hom}_{X_2}(r_2^*L,e_{12}^*Q),\\
 h&\longmapsto e_{12}^*h\,e_{01}^*\eta_L.
 \end{aligned}
 \label{c2aggregate:one-edge-bijection}
\end{equation}
Take \(Q=t^*TL\).

Finally, for an algebra \((N,a_N)\), the induction adjunction is
given by
\[
 \operatorname{Hom}_{\mathrm{eq}}(TL,N)
 \longleftrightarrow\operatorname{Hom}(L,N),
 \qquad
 h\longmapsto hu_L,\quad f\longmapsto a_NTf.
\]
The monad identities show that \(a_NTf\) is an algebra morphism.
The two composites are the identity: one uses
\(a_Nu_N=\operatorname{id}_N\), and the other uses the algebra
morphism equation for \(h\) together with
\(\mu_LTu_L=\operatorname{id}_{TL}\).
\end{proof}

\subsection{The underived nerve comparison by adjunction}
\label{c2aggregate:underived-by-adjunction}

Let \(Y=\operatorname{Dec}_1X\), with \(Y_i=X_{i+1}\), and let
\(q':Y\to X\) have components \(q_i=d_{0,i}\). Let
\(\pi:Y\to X_0\) be the first-vertex map. A first-total module
\(N\) has structure maps
\[
 u_\alpha:X(\alpha)^*N_m\longrightarrow N_n
 \qquad(\alpha:[m]\to[n]).
\]
For the induced equivariant module \(M=TL\), its first nerve has
levels \(v_n^*M\) and transition maps
\(e_{\alpha(m),n}^*b\).

\begin{proposition}[A direct adjunction for the first nerve]
\label{c2aggregate:first-nerve-adjunction}
For every coefficient module \(L\), there is a natural isomorphism
\[
 q'_!\pi^*L\xrightarrow{\sim}\operatorname{ner}(TL).
\]
No restricted second base-change condition on \(L\) is required.
\end{proposition}

\begin{proof}
Fix a first-total module \(N\). A morphism
\(\operatorname{ner}(M)\to N\) is determined by its component
\(h:M\to N_0\). Its component at level \(n\) must be
\[
 h_n=u_{v_n}\,v_n^*h,
\]
because the last-vertex transition of the first nerve is the
identity. The compatibility conditions for this family are
equivalent to the single edge equation
\begin{equation}
 u_{v_0}s^*h=u_{v_1}t^*h\,b
 \qquad\text{on }X_1.
 \label{c2aggregate:edge-naturality}
\end{equation}
Necessity follows from the two vertex operators in degree one.
For sufficiency, let \(\alpha:[m]\to[n]\). Pull
\eqref{c2aggregate:edge-naturality} back along the edge
\(e_{\alpha(m),n}:X_n\to X_1\) and compose with the corresponding
structure map into \(N_n\). The two sides become
\[
 u_{v_{\alpha(m)}}v_{\alpha(m)}^*h
 \quad\text{and}\quad
 u_{v_n}v_n^*h\,e_{\alpha(m),n}^*b.
\]
The first side is \(u_\alpha X(\alpha)^*h_m\), by composition
of the structure maps. This is the required compatibility.
Repeated endpoints use the unit law for \(b\).

A morphism \(\pi^*L\to q'^*N\) is similarly determined by
\[
 f_0:s^*L\longrightarrow t^*N_0.
\]
Indeed, the last-vertex operator in the d\'ecalage forces
\begin{equation}
 f_i=q_i^*u_{v_i}\,e_{0,i+1}^*f_0.
 \label{c2aggregate:decalage-components}
\end{equation}
The two vertices at d\'ecalage level one impose the equation
\begin{equation}
 e_{12}^*u_{v_0}\,e_{01}^*f_0
 =e_{12}^*u_{v_1}\,e_{02}^*f_0.
 \label{c2aggregate:decalage-edge-equation}
\end{equation}
This equation is sufficient. For \(\beta:[m]\to[i]\), the two
components to compare reduce, using
\eqref{c2aggregate:decalage-components}, to those associated with
the edges \((0,\beta(m)+1)\) and \((0,i+1)\). Pull
\eqref{c2aggregate:decalage-edge-equation} back along the triangle
\((0,\beta(m)+1,i+1)\), and then apply the structure map of
\(N\) for the edge \((\beta(m),i)\). This is exactly the required
compatibility. Thus every operator, including a degeneracy, is
accounted for.

Adjunction identifies \(f_0\) with \(h:TL\to N_0\) by
\(f_0=t^*h\,\eta_L\). Under the bijection
\eqref{c2aggregate:one-edge-bijection}, with \(Q=N_1\), the
left side of \eqref{c2aggregate:edge-naturality} goes to the left
side of \eqref{c2aggregate:decalage-edge-equation}. The right side
goes to
\[
 e_{12}^*(u_{v_1}t^*h\,b)\,e_{01}^*\eta_L
 =e_{12}^*u_{v_1}\,e_{02}^*(t^*h\,\eta_L),
\]
by \eqref{c2aggregate:free-action-characterization}. This is the
right side of \eqref{c2aggregate:decalage-edge-equation}.
The bijection makes the two conditions equivalent. We have proved,
naturally in \(N\),
\[
 \operatorname{Hom}(\operatorname{ner}(TL),N)
 \simeq\operatorname{Hom}(\pi^*L,q'^*N).
\]
Yoneda proves the assertion.

The identity of \(M\) corresponds to the family
\(e_{0,i+1}^*\eta_L\). Thus the isomorphism is the canonical
long-edge comparison, including its first-total structure maps.
\end{proof}

For the coefficient description, put
\[
 A_i=q_{i!}r_{i+1}^*L,
 \qquad
 \psi_i:A_i\longrightarrow r_i^*M,
\]
where \(\psi_i\) is adjoint to \(e_{01}^*\eta_L\). Let
\(b'_\beta:A_i\to X(\beta)^*A_m\) be the left mate for the
d\'ecalage square. Adjointing along \(q_{i!}\dashv q_i^*\), the
two maps in the identity
\begin{equation}
 X(\beta)^*\psi_m\,b'_\beta
 =e_{0,\beta(0)}^*b\,\psi_i
 \label{c2aggregate:psi-naturality}
\end{equation}
become
\[
 e_{0,\beta(0)+1}^*\eta_L
 \quad\text{and}\quad
 e_{1,\beta(0)+1}^*b\,e_{01}^*\eta_L.
\]
They agree by the free-action equation on the triangle
\((0,1,\beta(0)+1)\). This argument includes repeated vertices.

Let \(J_n=(\Delta/[n])^{\mathrm{op}}\), and set
\[
 G(\alpha:[i]\to[n])=X(\alpha)^*A_i,
 \qquad
 F(j)=v_j^*M,\quad F(j\leq k)=e_{jk}^*b.
\]
The coefficient maps on \(G\) are the pullbacks of the mates
\(b'_\beta\). Equation \eqref{c2aggregate:psi-naturality} makes
\(\theta_\alpha=X(\alpha)^*\psi_i\) a natural transformation
\(G\to F\inf\). The free first-total module generated by \(P\)
at level \(i\) has level \(n\)
\[
 E_i(P)_n=\bigoplus_{\alpha:[i]\to[n]}X(\alpha)^*P,
\]
and adjunction gives
\(q'_!E_i^Y(P)=E_i^X(q_{i!}P)\). Applying this identity to the
ordinary two-term free presentation of \(\pi^*L\) yields
\begin{equation}
 (q'_!\pi^*L)_n=\operatorname*{colim}_{J_n}G
 \xrightarrow{\sim}F(n).
 \label{c2aggregate:colimit-identification}
\end{equation}
On the summand at \(\alpha\), the comparison is
\(F(\alpha(0)\leq n)\theta_\alpha\): at level \(i\), its
adjoint is the long-edge unit, by
\eqref{c2aggregate:free-action-characterization}. This also
identifies the comparison after arbitrary first-total transport.

\paragraph{A choice of homotopy on the constant bar.}
\label{c2aggregate:constant-bar-choice}
Let \(V\) be a module and let
\(D_\bullet=C_\bullet(\{*\},V)\) be the unnormalized constant
bar. Thus \(D_r=V\) for \(r\geq0\), while in positive degrees
\(\partial_r=\operatorname{id}_V\) for even \(r\) and
\(\partial_r=0\) for odd \(r\). Regard it first as
nonaugmented, with \(\partial_0=0\). Let
\(\epsilon_D:D_\bullet\to V[0]\) and
\(i:V[0]\to D_\bullet\) be the degree-zero identity maps.
Then a degree-one homotopy \(k\) satisfies
\begin{equation}
 \partial k+k\partial=\operatorname{id}-i\epsilon_D
 \label{c2aggregate:constant-bar-choice-identity}
\end{equation}
if and only if \(k_{2j+1}=\operatorname{id}_V\) for every
\(j\geq0\); the maps \(k_{2j}:V\to V\) are unrestricted.
Indeed, in each positive degree the left side is the adjacent
odd-indexed component of \(k\), and in degree zero both sides
vanish. In particular, both
\[
 k_r=(-1)^{r+1}\operatorname{id}_V
 \qquad\text{and}\qquad
 k_r=\operatorname{id}_V
 \quad(r\geq0)
\]
give valid homotopies. In the augmented convention, set
\(D_{-1}=V\), \(\partial_0=\operatorname{id}_V\), and
\(k_{-1}=\operatorname{id}_V\). Either choice then gives
\(\partial k+k\partial=\operatorname{id}\) in every degree,
including degrees zero and \(-1\).

This freedom passes to the append-vertex contraction. More
generally, suppose \(a:B_\bullet\to D_\bullet\) and
\(c:D_\bullet\to B_\bullet\) are chain maps, and a prism
homotopy \(P\) satisfies
\(\partial P+P\partial=\operatorname{id}_{B}-ca\).
For any choice satisfying
\eqref{c2aggregate:constant-bar-choice-identity}, put
\(K=P+cka\), \(j=ci\), and
\(\epsilon=\epsilon_Da\). Then
\[
 \partial K+K\partial
 =\operatorname{id}_{B}-ca
   +c(\operatorname{id}_{D}-i\epsilon_D)a
 =\operatorname{id}_{B}-j\epsilon.
\]
If \(\epsilon j=\operatorname{id}_V\), taking \(K_{-1}=j\)
gives the full augmented contraction. Thus the constant choice
\(k_r=\operatorname{id}_V\) can be used in the append-vertex
construction with all bottom-degree identities explicit.

\subsection{The bar at a point with arbitrary coefficients}
\label{c2oldnerve-point-bar-section}

Let \(C:\Delta^{\rm op}\to\operatorname{Cat}\) be any simplicial
category, and put \(X_i=\operatorname{Set}^{C_i}\).
The first total category \(D(C)\) has objects \((i,a)\) and arrows
\[
 (i,a)\longrightarrow(j,b)
 \quad\text{given by}\quad
 \beta:[i]\to[j],\qquad a\to C(\beta)b .
\]
First-total abelian modules are exactly covariant abelian diagrams
on \(D(C)\).  Initial decalage has levels \(C_{i+1}\), with
operators \(\widehat\beta(0)=0\) and
\(\widehat\beta(r+1)=\beta(r)+1\).
Its total functor \(q'\) sends \((i,u)\) to \((i,d_0u)\).
For \(M\in D(\operatorname{Ab})\), write \(\underline M\) for the
constant total diagram.  It is the pullback of the constant
coefficient complex on \(X_0\).

\begin{lemma}[The complete coefficient bar]
\label{c2oldnerve-lem-bar}
Suppose every
\(d_{0!}:\operatorname{Ab}^{C_{i+1}}\to\operatorname{Ab}^{C_i}\)
is exact.  For every \(M\in D(\operatorname{Ab})\), including
unbounded complexes, evaluation of \(Lq'_!\underline M\) at
\((n,x)\) is naturally isomorphic to
\[
 C_\bullet(J_n,G_{n,x})\otimes_{\mathbb Z}^{\mathbf L}M,
 \qquad J_n=(\Delta/[n])^{\rm op},
\]
where the integral coefficient is
\begin{equation}
 G_{n,x}(\alpha:[i]\to[n])
   =(d_{0!}\underline{\mathbb Z})(C(\alpha)x).
 \label{c2oldnerve-point-bar-G}
\end{equation}
The coefficients transport by the left Kan mates of the
commuting decalage squares.  The augmentation to the constant
total diagram is the termwise augmentation of these groups.
When \(C_0=C_1=\{*\}\), this is the comparison to the induced
constant nerve.  No flatness condition is imposed on \(M\).
\end{lemma}
\begin{proof}
Let \(E_Y,E_X\) be induction from levels on the source and target
first-total categories.  Their formulas are
\[
 (E_XP)_n=\bigoplus_{\alpha:[i]\to[n]}C(\alpha)^*P_i,
 \qquad
 q'_!E_YP=E_X(d_{0!}P_i)_i .
\]
The first equality makes \(E_X,E_Y\) exact.  The second follows
by adjunction: maps from either side to \(B\) are precisely the
families \(P_i\to d_0^*B_i\).
Since evaluation is exact, these induction functors preserve
projectives.  Resolve a level family \(P\) by levelwise projectives
and apply \(E_Y\).  The result is a projective resolution of
\(E_YP\); after \(q'_!\), it is exact in positive resolution
degrees by exactness of \(d_{0!}\) and \(E_X\).
Consequently every \(E_YP\) is \(q'_!\)-acyclic.

The augmented adjunction bar of \(\underline{\mathbb Z}\)
is exact, since evaluation has the unit as an extra degeneracy
and detects exactness.  Its terms are induced objects, hence
are \(q'_!\)-acyclic.  Its image computes the derived image of
the constant integral diagram.
Expanding the successive inductions at \((n,x)\) gives a chain
\(\alpha_0\to\cdots\to\alpha_r\) in \(J_n\), with coefficient
\(G_{n,x}(\alpha_0)\).
The outer counit restricts a lift and applies its Kan mate;
this is the zeroth face, which transports the coefficient.
The remaining counits delete objects or compose arrows.
Thus the entire differential, and not only its homology, is the
category-bar differential in the statement.
The augmentation is induced by the constant cocone.

Here are the details for an unbounded coefficient complex.
For a small category \(\mathcal A\), the diagrams
\(\mathbb Z[\operatorname{Hom}_{\mathcal A}(a,-)]\) are
projective generators.  Choose a bounded-above projective
resolution \(P\) of its constant \(\mathbb Z\) diagram.
It is K-projective: for an acyclic diagram complex \(V\),
the Hom complex \(\operatorname{Hom}^\bullet(P,V)\) is acyclic,
by the usual downward induction using projectivity of each
term.  Choose a K-projective and K-flat free complex
\(U\to M\) over \(\mathbb Z\); a semifree resolution supplies
both properties.
The direct-sum total complex \(P\otimes U\) is K-projective,
because
\[
 \operatorname{Hom}^\bullet(P\otimes U,V)
 \cong
 \operatorname{Hom}^\bullet
 \bigl(U,\operatorname{Hom}^\bullet(P,V)\bigr)
\]
is acyclic whenever \(V\) is acyclic.
Pointwise K-flatness of \(U\) makes
\(P\otimes U\to\underline U\to\underline M\)
a quasi-isomorphism.
Thus it is a valid unbounded replacement for this derived image.

Ordinary left Kan extension commutes with direct sums and tensor
products over \(\mathbb Z\), since both are formed from sums and
cokernels.  Its image of this replacement therefore gives the
integral derived image tensored with \(U\).
The integral bar above is a bounded-above complex of free
abelian groups after evaluation: the colimit of a constant
\(\mathbb Z\) diagram on a comma category is free on its
connected components.  It is therefore K-flat as well.
This proves the asserted derived tensor formula for every \(M\),
with no boundedness or flatness assumption on \(M\) itself.
Every map used commutes with the constant cocone, so the
augmentation is preserved.
\end{proof}

\begin{lemma}[A comma calculation]
\label{c2oldnerve-comma-chains}
For a functor \(q:\mathcal A\to\mathcal B\), a commutative ring
\(R\), and a constant \(R\)-module diagram, the derived value
at \(b\) is computed by
\[
 (Lq_!\underline R)(b)
   = C_\bullet(N(q\downarrow b);R).
\]
In particular the augmentation is the ordinary map of nerve
chains to \(R\).  Over \(\mathbb Z\) and for any
\(M\in D(\operatorname{Ab})\), the analogous formula is
\(C_\bullet(N(q\downarrow b);\mathbb Z)\otimes^{\mathbf L}M\).
\end{lemma}
\begin{proof}
Use the projectives
\(P_a=R[\operatorname{Hom}_{\mathcal A}(a,-)]\).
In degree \(r\) the usual bar resolution of the constant
diagram is the sum of \(P_{a_r}\) over strings
\(a_0\to\cdots\to a_r\).
At an object \(a\), its generators append an arrow \(a_r\to a\);
they are the nerve of \(\mathcal A/a\).
The terminal object \(\operatorname{id}_a\) contracts the
augmentation, proving that this is a resolution.
After \(q_!\), evaluation at \(b\) appends instead an arrow
\(q(a_r)\to b\).  Those data are precisely a string in
\(q\downarrow b\), with the same faces and augmentation.
This proves the integral or \(R\)-linear formula.
The unbounded tensor assertion follows from the
K-projective replacement and tensor argument in the preceding
proof, applied to this projective bar.
\end{proof}

The projective category bar is the covariant version of the
Stacks Project, Tag 08PG; semifree replacements are constructed
in Tag 09KP.  The proof above fixes the variance and augmentation
needed in these comparisons.

\subsection{Pointed stars and integral defects}
\label{c2oldnerve-stars-section}

For \(d\geq2\), put
\begin{equation}
 K=\Delta[d+1]/\operatorname{sk}_{d-1}\Delta[d+1].
 \label{c2oldnerve-eq-star-simplex}
\end{equation}
Its nonbasepoint \(n\)-simplices are the nondecreasing maps
\([n]\to[d+1]\) with at least \(d+1\) distinct values.
Restriction collapses a word with at most \(d\) distinct
vertices to the basepoint \(*\).
Let \(C_n\) have these objects and, apart from identities,
one arrow \(a\to *\) for each \(a\ne *\).
Put \(X_n=\operatorname{Set}^{C_n}\), with inverse images
given by precomposition and constant coefficient ring
\(\mathbb Z\).

\begin{theorem}[Induced-nerve defects in every degree]
\label{c2oldnerve-theorem-star}
The simplicial topoi \eqref{c2oldnerve-eq-star-simplex} are good one-sided
pseudo-categories. Every transition module left adjoint is exact
and preserves flat modules. Every vertex inverse image preserves
injectives. For $L=\mathbb Z$, at level $d$ and
$x=(1,2,\ldots,d+1)$, the second-total comparison is
\[
 \psi_d(x):\mathbb Z^2\longrightarrow\mathbb Z,\qquad (a,b)\longmapsto a+b.
\]
The first-total derived image has
\begin{equation}\label{c2oldnerve-eq-star-cohomology}
 \mathcal H^0((Lq'_!\pi^*\mathbb Z)_d)=\underline{\mathbb Z}_{C_d},\qquad
 \mathcal H^{-d}((Lq'_!\pi^*\mathbb Z)_d)=\mathbb Z_x,
\end{equation}
and no other cohomology. Here $\mathbb Z_x$ is supported only at $x$,
with zero map on $x\to *$. The same assertions hold over every
field $k$ with $\mathbb Z$ replaced by $k$. The augmented first-total
bar is not acyclic. These topoi are not two-sided, and their
transitions are not all localization morphisms.
\end{theorem}

\begin{lemma}[Kan extensions between pointed stars]
\label{c2oldnerve-lemma-derived-stars}
Let $C,D$ be categories with a terminal object $*$ and only
the nonidentity arrows $a\to *$. For a functor $f:C\to D$
preserving $*$ and a covariant module diagram $V$,
\[
 (\operatorname{Lan}_fV)(*)=V(*),\qquad
 (\operatorname{Lan}_fV)(a)=\bigoplus_{x:\,f(x)=a}V(x)\quad(a\ne *).
\]
Over a constant ring this left adjoint is exact and preserves
flat objects.
\end{lemma}
\begin{proof}
The comma category $(f\downarrow *)$ has terminal object
$(*,\operatorname{id})$, so its colimit is $V(*)$. For $a\ne *$,
the comma category $(f\downarrow a)$ is the discrete set
of objects with image $a$. These are the two displayed
formulas. The structure map to $V(*)$ is the sum of the
maps $V(x)\to V(*)$.
Tensor products and exactness in these diagram categories
are evaluated at objects. A flat diagram therefore has
flat values: necessity follows by testing against constant
diagrams of right modules, and sufficiency follows
pointwise. Exactness of sums and preservation of flatness
under sums prove the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c2oldnerve-theorem-star}]
\smallskip\noindent\emph{Goodness and the base-change comparisons.}

Every restriction of the pointed simplicial set
\eqref{c2oldnerve-eq-star-simplex} gives a pointed star functor.
Precomposition on functor topoi has both Kan adjoints,
is left exact, and preserves all colimits. It is consequently
a geometric inverse image and is essential. The lemma
proves the asserted exactness and preservation of flats
for every transition module left adjoint.

Since $d\geq2$, $C_0=C_1=\{*\}$ and $X_0=X_1=\operatorname{Set}$.
For the first base-change square, the right side of
\eqref{c2oldnerve-eq-first-BC}, evaluated at $c\in C_n$, is the
limit of the constant diagram with value $Q$ on
$(c\downarrow d_{n+1})$. This category has terminal
object $(*,c\to *)$. It is nonempty and connected, so
that limit is $Q$, and the canonical comparison is
the identity on $Q$. This proves the one-sided axiom
on every set sheaf and in every degree.

Every vertex inverse image is the constant-diagram
functor. Its left adjoint is
$\operatorname*{colim}_{C_n}=\operatorname{ev}_*$, which is exact.
The elementary injective-adjoint criterion therefore
makes every vertex inverse image preserve injectives.
Thus the usual condition that vertex inverse images
preserve injectives holds in these examples.

Induction from $X_0$ is the identity, so $M=L$ with
identity action and both nerves are constant diagrams.
For a nonbasepoint word $\varphi$ at level $n$, the
objects over $\varphi$ under $d_0$ are exactly
\[
 (a,\varphi_0,\ldots,\varphi_n),\qquad
 0\leq a\leq\varphi_0.
\]
The Kan formula gives
\begin{equation}\label{c2oldnerve-eq-star-coefficients}
 A_n(*)=L,\qquad
 A_n(\varphi)=\bigoplus_{a=0}^{\varphi_0}L.
\end{equation}
The comparison $\psi_n$ is the sum map. Its transport
keeps the label $a$ while the restricted word remains
nonbasepoint and sums the labels when it collapses.
At level $d$ the nonbasepoint words are the $d+2$
faces of $\Delta[d+1]$. Only
$x=(1,\ldots,d+1)$ has first entry $1$; all others
start with $0$. Formula \eqref{c2oldnerve-eq-star-coefficients}
proves the asserted map $\mathbb Z^2\to\mathbb Z$ at $x$.
The second-total source and target are not even abstractly
isomorphic: evaluation at $x$ would identify a free module
of rank two with one of rank one. The same distinction is
given by dimensions over every field $k$.

This failure is also a failure of the set base-change
axiom itself. In the second square, evaluate a set
diagram $Q$ on $C_d$ at the unique object of $C_1$.
The left member is $\lim_{C_d}Q$, while the right
member is $\lim_{C_{d+1}}(Qd_0)$. Take $Q(x)$ to be
a two-element set and all other values to be singletons.
The first limit is $Q(x)$. The two distinct lifts of
$x$ give the second limit $Q(x)^2$, and the comparison
is the diagonal. It is not bijective. Thus the
one-sided axiom does not imply two-sidedness.

The level map $X_d\to\operatorname{Set}$ is not a localization.
Its set left adjoint sends the terminal object to a
singleton. If it were equivalent over $\operatorname{Set}$ to
$\operatorname{Set}/U\to\operatorname{Set}$, this would force $U$ to be a
singleton and hence $X_d\simeq\operatorname{Set}$.
But the pointed star with $m=d+2$ atoms has
$1+2^m$ subterminal objects: one with zero value at
$*$, and $2^m$ with singleton value there and arbitrary
subsets of the atoms. This exceeds the two
subterminal objects of $\operatorname{Set}$.

There is also an essential-image obstruction after the same
reduction to \(U=1\).  The covariant diagram empty at every
leaf and singleton at \(*\) is not constant.
The inverse image of \(X_d\to\operatorname{Set}\) consists
of constant diagrams, so it cannot be an equivalence.
This proves nonlocalization without counting subterminal
objects.

\smallskip\noindent\emph{The entire derived complex through a finite face poset.}

The functors $d_{0,i!}$ are exact, so
Proposition~\ref{c2oldnerve-proposition-derived-decalage} applies.
Evaluate its bar at the distinguished $x$ at level $d$.
For $\alpha:[i]\to[d]$,
\begin{equation}\label{c2oldnerve-eq-star-bar-values}
 G(\alpha)(x)=
 \begin{cases}
 \mathbb Z^2,&\alpha\text{ is surjective},\\
 \mathbb Z,&\alpha\text{ is not surjective}.
 \end{cases}
\end{equation}
The maps preserve the two labels when both words are
surjective and fold them when the target word is not.
Let
\[
 S=\Delta[d]\amalg_{\partial\Delta[d]}\Delta[d]
\]
be two simplices with their boundaries identified.
Its simplices over $\alpha$ are exactly the bases
in \eqref{c2oldnerve-eq-star-bar-values}. Passing to the category
of elements therefore identifies the whole bar with
the integral nerve chains of $(\Delta/S)^{\rm op}$.
This identifies all degrees and all differentials,
not merely the first few homology groups.

Let $P$ be the finite face poset of $S$: all nonempty
proper faces of a $d$-simplex are shared, and there
are two maximal faces $T_0,T_1$. Each simplex of $S$
has a unique nondegenerate carrier. The carrier
functor $p:\Delta/S\to P$ has a section $j$ given
by the ordered nondegenerate faces, with $pj=\operatorname{id}$.
The unique degeneracy to the carrier gives
$\operatorname{id}_{\Delta/S}\to jp$. After taking opposites,
the prism formula used in
Proposition~\ref{c2oldnerve-proposition-derived-contraction}
gives a chain homotopy equivalence of the nerve
chains with those of $P^{\rm op}$.
Normalizing a simplicial abelian group removes its
split degenerate subcomplex, so we may use strict
chains in this finite poset.

Write $P=P_0\cup P_1$, where $P_i$ contains the
nonempty faces of $T_i$. Their intersection is the
poset $B_d$ of nonempty proper faces of a $d$-simplex.
Every chain belongs to one $P_i$. There is therefore
a short exact sequence of chain complexes
\begin{equation}\label{c2oldnerve-eq-face-union}
 0\longrightarrow C_\bullet(B_d^{\rm op})
 \xrightarrow{(1,-1)}
 C_\bullet(P_0^{\rm op})\oplus C_\bullet(P_1^{\rm op})
 \xrightarrow{+}C_\bullet(P^{\rm op})
 \longrightarrow0.
\end{equation}
Each $P_i^{\rm op}$ has initial object $T_i$;
prepending it contracts its augmented chains.

For completeness, the homology of $B_d$ follows
without a topological realization argument.
On the vertex set $\{0,\ldots,d\}$, put
$A=\{1,\ldots,d\}$. The subposet $U$ of nonempty
subsets of $A$ is contractible, with terminal
object $A$. The subposet $W=B_d\setminus\{A\}$
is contractible because the order maps
\[
 S\longmapsto S,\qquad S\longmapsto S\cup\{0\},
 \qquad S\longmapsto\{0\}
\]
have natural comparisons
$S\subseteq S\cup\{0\}\supseteq\{0\}$.
The union is well-defined in $W$: the only subset
whose union with $\{0\}$ would be the whole vertex
set was the excluded $A$.
Every chain of $B_d$ lies in $U$ or $W$, and
$U\cap W=B_{d-1}$. The exact sequence of reduced
chains for this union gives
\[
 \widetilde H_r(B_d;\mathbb Z)
   \simeq\widetilde H_{r-1}(B_{d-1};\mathbb Z).
\]
For $d=1$, $B_1$ is two points, with reduced
homology $\mathbb Z$ in degree zero only. Induction proves
that $B_d$ has reduced homology $\mathbb Z$ in degree
$d-1$ only. Taking opposites reverses chains
and changes orientations by a degreewise sign,
so it does not change these groups.
Sequence \eqref{c2oldnerve-eq-face-union} now gives
\[
 H_0(P^{\rm op};\mathbb Z)=\mathbb Z,\qquad
 H_d(P^{\rm op};\mathbb Z)=\mathbb Z,
 \qquad H_r(P^{\rm op};\mathbb Z)=0\quad(r\ne0,d).
\]

At any other object of $C_d$, including $*$,
the coefficient diagram is constant $\mathbb Z$.
The category $J_d$ has initial object
$\operatorname{id}_{[d]}$, so its augmented constant chains
contract by prepending that object.
Consequently higher homology is supported only
at $x$, and the degree-zero augmentation is the
constant diagram. The homological degree $d$
becomes cohomological degree $-d$. This proves
\eqref{c2oldnerve-eq-star-cohomology} and identifies the
derived comparison in every degree.
The same argument with coefficients in any field
proves the asserted field variants; no inference
from rational ranks is involved.

\end{proof}

\begin{proof}[A second calculation through the total comma category]
The preceding finite-face calculation can also be obtained directly
from the total category, without first replacing the coefficient
bar by a finite face poset.  We give the full reduction.

Fix \(b\in C_d\).  An object of
\(q'\downarrow(d,b)\) consists of
\(\alpha:[n]\to[d]\), an object \(u\in C_{n+1}\), and an arrow
\[
 d_0u\longrightarrow C(\alpha)b .
\]
Let \(W(b)_n\) be the disjoint union, over such \(\alpha\), of
these fiber categories.  Restriction by
\(\beta:[m]\to[n]\) sends \((\alpha,u)\) to
\((\alpha\beta,C(\widehat\beta)u)\), and the face identity
\(d_0C(\widehat\beta)=C(\beta)d_0\) verifies the arrow condition.
The definition of the first total category now identifies
\[
 q'\downarrow(d,b)=D(W(b)).
\]

If \(b=*\), every component indexed by \(\alpha\) is a full
star category, with terminal object \(*\).
If \(b=(b_0<\cdots<b_d)\) is a nonbasepoint and \(\alpha\) is
not surjective, \(C(\alpha)b=*\), so the same description holds.
If \(\alpha\) is surjective, its tail is noncollapsed; a lift is
exactly a prefix \(0\leq j\leq b_0\), and the fiber is discrete.
Thus every connected component of every \(W(b)_n\) is
contractible.  Its simplicial set of components is
\[
 S(b)=
 \begin{cases}
 \Delta[d]\amalg_{\partial\Delta[d]}\Delta[d],&b=x,\\
 \Delta[d],&b\ne x .
 \end{cases}
\]
Indeed, a proper face has a single label, while a surjective
simplex has one label if \(b_0=0\), and the two labels \(0,1\)
if \(b=x\).  Restrictions preserve a prefix until the tail
collapses; after that both labels lie in the same star component.
This verifies the entire simplicial structure of \(S(b)\).

Here is a projective-resolution proof that these component
simplices calculate the homology of the total comma category.
Put \(I=\Delta^{\rm op}\), \(F(n)=W(b)_n^{\rm op}\), and
\(G=\int_I F=D(W(b))^{\rm op}\), using the covariant
Grothendieck construction.  Let \(p:G\to I\) be its projection.
For an object \(i\in I\), the category \((p\downarrow i)\)
has objects \((j,z,\gamma:j\to i)\).
The functor
\[
 r:(p\downarrow i)\longrightarrow F(i),\qquad
 (j,z,\gamma)\longmapsto F(\gamma)z
\]
is left adjoint to the inclusion
\(y\mapsto(i,y,\operatorname{id}_i)\).
Its composite with that inclusion is the identity, and its
adjunction unit gives the natural comparison with the other
composite.  The nerve prism associated with this natural
transformation gives mutually inverse chain homotopy
equivalences with constant coefficients.
Every component of \(F(i)\) has an initial object, so the
comma category has homology only in degree zero, freely
generated by \(\pi_0F(i)\).

Take a projective resolution \(P_\bullet\to\underline R\) on
\(G\), where \(R=\mathbb Z\) or any of the stated coefficient
fields.  Left Kan extension \(p_!\) preserves projectives
because its right adjoint \(p^*\) is exact.
Lemma~\ref{c2oldnerve-comma-chains} therefore shows that
\(p_!P_\bullet\) is a projective resolution of
\(R[\pi_0F]\) on \(I\).  In particular,
\[
 \operatorname{colim}_G P_\bullet
 =\operatorname{colim}_I p_!P_\bullet
\]
calculates the derived colimit of that component diagram.
For a simplicial \(R\)-module, its normalized chain complex
computes its derived colimit on \(\Delta^{\rm op}\).
One can verify this directly: normalization is exact by the
split degeneracy decomposition, its zeroth homology is the
ordinary colimit, and on the projective generators
\(R[\Delta[m]]\) all higher homology vanishes because the
augmented simplex chains contract.  Resolving by these
generators proves the assertion.
Consequently
\[
 H_*(G;R)=H_*(S(b);R).
\]
Reversing an \(r\)-chain and multiplying by
\((-1)^{r(r+1)/2}\) gives the usual chain isomorphism for
constant coefficients between a category and its opposite,
so the same groups calculate \(D(W(b))\).

If \(b\ne x\), the simplex contracts.  If \(b=x\), collapse
the first simplex in the chain calculation: the quotient
complex is the relative chain complex
\(C_\bullet(\Delta[d],\partial\Delta[d];R)=R[d]\).
The short exact sequence
\[
 0\longrightarrow C_\bullet(\Delta[d];R)
 \longrightarrow C_\bullet(S(x);R)
 \longrightarrow R[d]\longrightarrow0
\]
therefore gives \(H_0=R\), \(H_d=R\), and zero in every other
degree.  The top generator is the difference of the two
oriented top simplices.  The map induced by \(x\to *\) identifies
the two labeled sheets and kills this difference, while it
acts identically on \(H_0\).

The comma formula identifies these groups with
\(Lq'_!\underline R\), with the ordinary augmentation.
The exactness of all \(d_{0!}\) identifies the same complex
with the specified level-induction bar by
Lemma~\ref{c2oldnerve-lem-bar}.
This proves the full derived comparison, its support diagram,
and its nonacyclicity in every stated degree and characteristic.
\end{proof}
\begin{example}[An integral degree-two certificate]
\label{c2oldnerve-example-derived-integral-sphere}
For $d=2$, the strict chains of $P^{\rm op}$ have
ranks $8,18,12$ in degrees $0,1,2$:
there are eight faces, eighteen strict comparable pairs, and
twelve flags of the form top face--edge--vertex. The boundary
cycle of their common triangle is
\begin{align*}
 c={}&[e_{01},v_1]-[e_{01},v_0]
       +[e_{12},v_2]-[e_{12},v_1]\\
    &-[e_{02},v_2]+[e_{02},v_0].
\end{align*}
For $i=0,1$, put
\[
 U_i=\sum_{\rho\in\mathfrak S_3}\operatorname{sgn}(\rho)
       [T_i,e_{\rho(0)\rho(1)},v_{\rho(0)}],
 \qquad z=U_0-U_1,
\]
where an edge is indexed by its unordered pair.
The triangle-face cancellations give
$\partial U_i=-c$, and hence $\partial z=0$.
In the connecting map from
\eqref{c2oldnerve-eq-face-union}, $z$ maps to $-c$.
Since $c$ generates the integral homology of the
six-cycle $B_2^{\rm op}$, $z$ is a primitive
generator of $H_2(P^{\rm op};\mathbb Z)$.

With edges ordered $01,02,12$ and the two oriented
triangles ordered $T_0,T_1$, the smaller cellular
boundary matrices are
\[
 \partial_1=
 \begin{pmatrix}-1&-1&0\\1&0&-1\\0&1&1\end{pmatrix},
 \qquad
 \partial_2=
 \begin{pmatrix}1&1\\-1&-1\\1&1\end{pmatrix}.
\]
The subdivision sends $v_i$ to $[v_i]$, the edge
$ij$ to $[e_{ij},v_j]-[e_{ij},v_i]$, and $T_i$
to $-U_i$. These formulas commute with the displayed
boundaries. In particular, it sends the top cycle
$T_0-T_1$ to $-z$. The full nerve matrices have ranks
$7$ and $11$, and all nonzero Smith diagonal
entries are $1$.  This also follows integrally from the
homology calculation: connectedness gives rank $7$ for the first
boundary, vanishing $H_1$ gives rank $18-7=11$ for the second,
and the two cokernels are torsion-free.  Thus the calculation records
integral saturation as well as ranks, agreeing
with the preceding exact-sequence proof.
\end{example}

\begin{example}[Sphere specialization and the primitive top class]
\label{c2oldnerve-ex-sphere}
Let \(d\geq2\) and \(K=\Delta[d+1]/\operatorname{sk}_{d-1}\Delta[d+1]\).
At \(x=(1,\ldots,d+1)\), the second comparison is the fold and
the first has integral homology \(\mathbb Z\) in precisely
degrees \(0,d\).  At every other object in level \(d\), only
degree-zero homology remains.  For \(d=2\), the integral top
class is primitive.
\end{example}
\begin{proof}
Theorem~\ref{c2oldnerve-theorem-star} identifies the full coefficient
complex at \(x\) with two simplices sharing their boundary and
identifies the complex at every other object with a simplex.
This proves the homology statements and the two-label fold.
In degree two, the difference of the two oriented top triangles
is a top cycle, with coefficient \(1\) on either triangle.
Example~\ref{c2oldnerve-example-derived-integral-sphere} identifies
its subdivision with \(-z\), and sends \(z\) to the generator
\(-c\) of the boundary circle under the integral connecting map.
Hence this top class is primitive.
\end{proof}

\subsection{Constant coefficients and a nonconstant test}
\label{c2oldnerve-subsection-restricted}

Let \(B=N(\{1,a\})\), where \(a^2=a\) and \(a<1\).
Thus \(B_n=\{1,a\}^n\), ordered coordinatewise; the basepoint is
the word consisting entirely of \(1\)'s.  The outer faces delete
the first or last letter, inner faces multiply adjacent letters,
and degeneracies insert \(1\).  Attach a nondegenerate \(2\)-simplex
\(x\) with all faces the basepoint, and nondegenerate \(3\)-simplices
\(y,z\) with
\begin{equation}
 (d_0y,d_1y,d_2y,d_3y)=(x,x,*,*),\qquad
 (d_0z,d_1z,d_2z,d_3z)=(x,s_1a,s_1a,s_1a).
 \label{c2oldnerve-extra-cells}
\end{equation}
In particular \(d_1y=x\).
The indicated boundaries satisfy the simplicial face identities:
for \(y\) every iterated face is a basepoint, and for \(z\) they
are the corresponding faces of the word \(a11\).
They therefore define a simplicial set \(K\) by adjoining these
simplices along their boundaries.  There is a simplicial retraction
\[
 \ell:K\longrightarrow B,\qquad
 \ell(x)=11,\quad \ell(y)=111,\quad \ell(z)=a11 .
\]
Indeed, the faces of these three words are exactly the images under
\(\ell\) of the displayed boundaries.

Let \(C_n\) be the preorder on \(K_n\) generated by the coordinate
order on \(B_n\), by \(k\leq\ell(k)\), and by
\begin{equation}
 z\alpha\leq(s_0x)\alpha,\qquad z\alpha\leq y\alpha
 \quad(\alpha:[n]\longrightarrow[3]).
 \label{c2oldnerve-extra-orders}
\end{equation}
All simplicial operators preserve these relations.  On the base,
this follows because multiplication and insertion of \(1\) are
monotone; the other two kinds of relation are preserved by their
definition and by simpliciality of \(\ell\).
The map \(\ell\) is monotone: the two additional generators map
to restrictions of \(a11\leq111\).
Thus the construction gives a simplicial category, with a natural
transformation \(k\to\ell(k)\).  Every \(C_n\) has terminal object
\(1^n\), since
\[
 k\leq\ell(k)\leq1^n.
\]
Furthermore \(C_0=\{*\}\) and \(C_1=[a\to1]\).
Put \(X_n=\operatorname{Set}^{C_n}\), with the constant coefficient
ring \(\mathbb Z\).

\begin{theorem}[Uniform coefficient tests do not imply two-sidedness]
\label{c2oldnerve-theorem-restricted}
These topoi form a good one-sided pseudo-category in every degree.
They satisfy \(\mathrm{BC}_L\) for every abelian group \(L\).
Nevertheless they are not two-sided.  The flat coefficient diagram
\(Q(a)=0,\ Q(1)=\mathbb Z\) on \(C_1\) has second-square left
base-change map
\begin{equation}
 d_{0!}e_{01}^*Q\longrightarrow v_0^*t_!Q
 \label{c2oldnerve-Q-map}
\end{equation}
equal to the fold \(\mathbb Z^2\to\mathbb Z\) at \(x\in C_2\).
\end{theorem}

\begin{proof}
Every precomposition functor between these presheaf topoi has both
Kan extensions, so all transitions are essential.

\smallskip\noindent
\emph{One-sidedness by the full left mate.}
The left adjoint mate of the first base-change map is
\[
 e_{n,n+1!}d_{n+1}^*\longrightarrow s^*v_{n!}.
\]
For a covariant diagram \(F\) on \(C_n\), the right hand side is
constant with value \(F(1^n)\).
At the object \(1\in C_1\), the comma category for the left side
has terminal object \(1^{n+1}\), and gives that same value.
At \(a\), its objects are exactly those \(u\in C_{n+1}\) whose
last edge is \(a\).  They have terminal object \((1^n,a)\):
\[
 u\leq\ell(u)\leq(1^n,a).
\]
The first inequality is a generator; the second is the base
coordinate order and uses that the last edge remains \(a\).
Deleting the last vertex of this terminal object gives \(1^n\).
The mate is therefore the identity on \(F(1^n)\) at both objects
of \(C_1\), compatibly with \(a\to1\).
The correspondence between natural transformations of these
complete adjoint functors preserves invertibility, proving the
first base-change axiom.

\smallskip\noindent
\emph{A direct right-Kan proof of the same axiom.}
Fix \(b\in C_n\), and let
\[
 D=(b\downarrow d_{n+1}).
\]
For a diagram \(F\) on \(C_1\), the relevant value is
\(\lim_D F(e_{n,n+1}u)\).
The base word \(q=(\ell(b),a)\) is an object of \(D\).
For any \(u\in D\), there are arrows in \(D\)
\[
 u\longrightarrow\ell(u)\longleftarrow q.
\]
The first preserves the last edge; the second induces the unique
arrow \(a\to e_{n,n+1}u\) in \(C_1\).
Consequently every cone is uniquely specified by its component
in \(F(a)\): its component at \(u\) must be the image of that
component under \(F(a\to e_{n,n+1}u)\).
These prescriptions satisfy every cone relation because there is
only one arrow with given endpoints in \(C_1\).
They are inverse to evaluation at \(q\).  Hence the limit is
\(F(a)\), naturally in \(F\) and \(b\).  Since \(s_*F=F(a)\), the
original first base-change map is the same isomorphism.

\smallskip\noindent
\emph{All constant coefficients in all degrees.}
For \(b\in C_n\), put \(D_b=(d_0\downarrow b)\).
This category contains \(s_0b\).
We show that each object \(u\) of \(D_b\) is connected, over the
identity of \(d_0u\), to \(s_0d_0u\).
For a base word this is the arrow replacing its first letter by
\(1\).  For the three nondegenerate added cells, the required
zigzags are
\[
 x\longrightarrow\ell(x)=s_0d_0x,\qquad
 z\longrightarrow s_0x=s_0d_0z,\qquad
 y\longleftarrow z\longrightarrow s_0x=s_0d_0y.
\]
Their first faces are identities.

Here is the propagation through all degeneracies.
If a zigzag for \(u\) has the stated property, applying \(s_i\)
for \(i>0\) gives one from \(s_iu\) to \(s_0d_0s_iu\), since
\[
 d_0s_i=s_{i-1}d_0,\qquad
 s_is_0=s_0s_{i-1}.
\]
Applying \(s_0\) needs no zigzag, because \(s_0u=s_0d_0s_0u\).
Every added simplex is a degeneracy of one of the three cells,
so this proves the assertion in every degree.
The arrow \(d_0u\to b\) then gives
\(s_0d_0u\to s_0b\).
Thus \(D_b\) is nonempty and connected.

There is a second explicit way to see that no degeneracies are
missed.  Write an added simplex as \(u=w\beta\), with \(w\) one
of \(x,y,z\) and \(\beta\) surjective.  If \(\beta(0)=\beta(1)\),
then \(u=s_0d_0u\).  Otherwise \(\beta(0)=0,\beta(1)=1\).
For \(w=x\) the retraction to its all-unit base word gives the
zigzag.  For \(w=z\), the generating relation gives
\[
 z\beta\longrightarrow(s_0x)\beta=s_0d_0(z\beta);
\]
for \(w=y\), use
\[
 y\beta\longleftarrow z\beta\longrightarrow(s_0x)\beta
       =s_0d_0(y\beta).
\]
The displayed equalities follow by factoring the restriction after
deleting its unique first vertex.  All these arrows are over the
identity of \(d_0u\).

For a constant coefficient group \(L\), a colimit over any
nonempty connected category is \(L\), with its canonical
augmentation.  Hence
\[
 (d_{0!}\underline L)(b)=L
\]
in every degree, naturally in \(b\) and \(L\).
Here \(t_!s^*L=L\), because colimit over \(C_1\) is evaluation at
\(1\), and the unit on the constant diagram is the identity.
It follows that these canonical identifications are precisely
the maps \(\psi_n\).  This proves \(\mathrm{BC}_L\) for every \(L\).

\smallskip\noindent
\emph{The nonconstant coefficient.}
In \(C_2\) the objects below \(x\) are exactly \(aa,a1,x\).
The relation \(a1\leq x\) is the first interior face of
\(z\leq s_0x\); the remaining defining relations give no other
objects below \(x\).
It follows directly from the faces of the added cells that
\[
 D_x=\{aaa,aa1,1aa,1a1,s_0x,y,z\}.
\]
The four base words form their coordinate square, with terminal
object \(1a1\).  Beyond its arrows, the nonidentity generating
arrows relevant to the colimit are
\[
 1a1\longrightarrow s_0x,\qquad
 z\longrightarrow s_0x,\qquad z\longrightarrow y.
\]
Any further arrow here is a composite of these.
The first-edge coefficient \(e_{01}^*Q\) is zero on
\(aaa,aa1,z\), and is \(\mathbb Z\) on \(1aa,1a1,s_0x,y\).
The three objects \(1aa,1a1,s_0x\) identify their copies of
\(\mathbb Z\); the copy at \(y\) is independent because the
connecting source \(z\) has zero coefficient.
Therefore the colimit is freely \(\mathbb Z^2\).
Both summands map identically to
\((v_0^*t_!Q)(x)=Q(1)=\mathbb Z\), proving the fold formula.
Flatness of \(Q\) is pointwise flatness, since tensor products and
exactness in this diagram category are evaluated objectwise.

For a direct set-theoretic failure, use instead the diagram
\(a\mapsto\varnothing,\ 1\mapsto\{*\}\).
The identical comma calculation gives a two-element colimit
mapping to a singleton.  This is the full left adjoint mate
of the second base-change map, so that map cannot be invertible.
This last argument concerns the complete adjoint functors; no
claim about invertibility of arbitrary partially formed mates is
needed.
\end{proof}

\begin{proposition}[The derived nonconstant test]
\label{c2oldnerve-proposition-derived-nonconstant}
The failure in \eqref{c2oldnerve-Q-map} persists for the derived
second-square comparison: its degree-zero map at \(x\) is the fold.
In particular constant vertex coefficients, even all of them, do
not test base change for all flat coefficients on \(X_1\).
\end{proposition}
\begin{proof}
The zeroth left derived functor of a right exact left adjoint is
that left adjoint.  The source of the derived comparison therefore
has degree-zero value \(d_{0!}e_{01}^*Q\), and its degree-zero
comparison is \eqref{c2oldnerve-Q-map}.  The preceding calculation
shows that this map is not an isomorphism.
\end{proof}

\subsection{Localizations and the Segal condition}
\label{c2oldnerve-subsection-localization}

For an object \(A\) of a topos \(\mathcal T\), write
\(\mathcal T/A\) for its slice.  A morphism \(f:A\to B\) induces
the pullback functor \(f^*:\mathcal T/B\to\mathcal T/A\).
It has the left adjoint \(f_!\) given by postcomposition and the
right adjoint \(f_*\) given by dependent product.  In particular
all these geometric morphisms are essential.

\begin{lemma}[The exact slice-square test]
\label{c2oldnerve-lemma-derived-slices}
For a commutative square in \(\mathcal T\),
\[
 \begin{array}{ccc}
 A&\xrightarrow{p}&B\\
 {\scriptstyle q}\downarrow&&\downarrow{\scriptstyle r}\\
 C&\xrightarrow{s}&D ,
 \end{array}
\]
the base-change map
\[
 s^*r_*\longrightarrow q_*p^*
\]
on objects of \(\mathcal T/B\) is invertible if and only if the
canonical map \(c:A\to B\times_D C\) is an isomorphism.
\end{lemma}
\begin{proof}
The full left mate is
\[
 p_!q^*\longrightarrow r^*s_!:
       \mathcal T/C\longrightarrow\mathcal T/B.
\]
On \(E\to C\), it is the morphism over \(B\)
\[
 A\times_C E\longrightarrow B\times_D E
\]
induced by \(c\).  If \(c\) is invertible, this mate is invertible
for every \(E\), hence so is its right adjoint mate.
Conversely, invertibility of the base-change map implies
invertibility of the full left mate.  Evaluation at the terminal
object \(1_C=(C\to C)\) recovers \(c\) itself.

For completeness, the converse also has a direct proof using
Yoneda and requiring no point of the topos.
For \(F\to B\), applying
\(\operatorname{Hom}_{\mathcal T/C}(1_C,-)\) to the base-change
map gives
\[
 \operatorname{Hom}_{\mathcal T/B}(B\times_D C,F)
 \longrightarrow
 \operatorname{Hom}_{\mathcal T/B}(A,F).
\]
Under the slice adjunctions this is precomposition by \(c\).
If it is bijective for all \(F\), Yoneda implies that \(c\) is an
isomorphism in \(\mathcal T/B\), hence in \(\mathcal T\).
For the forward implication, one can similarly test against an
arbitrary \(E\to C\): the same adjunctions identify the two Hom
sets with maps to \(F\) from \(B\times_D E\) and \(A\times_C E\).
These objects coincide when \(c\) is invertible, proving the full
base-change assertion directly.
\end{proof}

\begin{theorem}[Localization and the Segal condition]
\label{c2oldnerve-theorem-localization}
Let \(N:\Delta^{\mathrm{op}}\to\mathcal T\) be a simplicial object
and put \(X_n=\mathcal T/N_n\), with its localization transitions.
These topoi are good.  The following conditions are equivalent:
\begin{enumerate}
\item the one-sided pseudo-category axiom holds;
\item for every \(n\geq1\), the map
\[
 (d_{n+1},e_{n,n+1}):
 N_{n+1}\longrightarrow N_n\times_{N_0}N_1
\]
is an isomorphism, where the fiber product uses the last vertex
of \(N_n\) and the source of \(N_1\);
\item for every \(n\geq1\), the adjacent-edge Segal map
\[
 N_n\longrightarrow
 \underbrace{N_1\times_{N_0}\cdots\times_{N_0}N_1}_{n\text{ factors}}
\]
is an isomorphism.
\end{enumerate}
Under these conditions \(X\) is two-sided.
No enough-points hypothesis is required.
\end{theorem}
\begin{proof}
Goodness was established by the slice adjunctions above.
Apply Lemma~\ref{c2oldnerve-lemma-derived-slices} to the square formed by
\(d_{n+1}\), the last edge, the last vertex of \(N_n\), and the
source map of \(N_1\).  The simplicial identities make the square
commute.  Its base-change map is exactly the first
pseudo-category axiom.  This proves equivalence of (1) and (2).

The Segal map in degree \(1\) is the identity.  If (2) holds,
successively peeling off the last edge gives
\[
 N_{n+1}\cong N_n\times_{N_0}N_1
 \cong N_1\times_{N_0}\cdots\times_{N_0}N_1.
\]
The maps in these identifications are the adjacent-edge maps,
because restriction to each edge commutes with the indicated
face maps.  This proves (3).
Conversely, under the two consecutive Segal identifications,
the map in (2) becomes the evident reassociation of the same
iterated fiber product, so it is invertible.

Finally the Segal identifications also split off the first edge:
\[
 (e_{01},d_0):
 N_{n+1}\xrightarrow{\sim}N_1\times_{N_0}N_n .
\]
The square now uses the target of \(N_1\) and the first vertex
of \(N_n\).  A second application of the slice-square lemma gives
the second base-change axiom.  Every step used adjunctions,
fiber products, and Yoneda in the original topos, so no appeal
to a family of points occurs.
\end{proof}

\subsection{The scalar extension in a fork}
\label{c2oldnerve-fork-section}

This example has noncartesian rings and separates scalar extension
from the preceding simplicial obstruction.
Let \(k\) be a field, \(A=k[t]\), and \(q:A\to k\) the map \(t\mapsto0\).
The index category is the arrow \(a\to b\).
At \(a\) take the punctual topos with ring \(k\);
at \(b\) take \(\operatorname{Set}^{c\to d}\) with ring
\((A\xrightarrow q k)\).
The transition inverse image on sets is evaluation at \(c\);
on modules it is \(k\otimes_A V\).
The target is the punctual topos with ring \(k\).
The inverse images to its two source levels are the identity
and the constant diagram functor, with scalar restriction
along \(q\) at the source of the arrow.
First-total modules are consequently the tuples
\begin{equation}
 (V,W,Z;\alpha:k\otimes_A V\to W,\ \beta:k\otimes_A V\to Z),
 \label{c2oldnerve-eq-fork}
\end{equation}
with \(V\) an \(A\)-module and \(W,Z\) \(k\)-vector spaces.

\begin{proposition}[The polynomial fork and its comparison]
\label{c2oldnerve-proposition-derived-fork}
The inverse image \(u^*N=(N,N,N;1,1)\) is exact, and both level
left adjoints are exact.  Its total left adjoint is
\[
 u_!(V,W,Z;\alpha,\beta)
 =\operatorname{coker}\bigl((\alpha,-\beta):
                  k\otimes_A V\longrightarrow W\oplus Z\bigr).
\]
For \(M=(k,0,0;0,0)\), there are identifications
\[
 Lu_!M\simeq k[2]\oplus k[1],\qquad
 u_!\bigl(B_{\rm norm}M\bigr)\simeq k[1],
\]
where \(B_{\rm norm}\) is the normalized first-total
induction bar.  With the orientations in the proof, their
comparison is the projection to \(k[1]\) with coefficient \(+1\).
The first-total transition mate already fails before deriving.
\end{proposition}

\begin{proof}
Evaluation at $c$ has the right adjoint $S\mapsto(S\to1)$
on sets, so it is a geometric inverse image. Its set left
adjoint is $S\mapsto(S\xrightarrow1 S)$. The constant
diagram inverse image has set left adjoint evaluation at $d$.
Thus the topoi and their left adjoints in the construction
are genuine. At the module level $u_{b!}$ sends
$(V,W,\alpha)$ to $W$, while $u_{a!}$ is the identity;
both are exact. The source transition is
$g^*(V,W,\alpha)=k\otimes_A V$.

A morphism from \eqref{c2oldnerve-eq-fork} to $u^*N$ consists of maps
$W\to N$, $Z\to N$, and $V\to N$ whose induced maps from
$k\otimes_A V$ agree through $\alpha$ and $\beta$.
This is exactly a map from the displayed cokernel to $N$. It proves the displayed formula for $u_!$ and its
adjunction.

Define the three projective objects
\[
 P=(A,k,k;1,1),\qquad Q=(0,k,0),\qquad R=(0,0,k).
\]
Their Hom functors are the exact evaluation functors at
$V,W,Z$, respectively, so they are projective and their
sums generate the category. Let $j_Q:Q\to P$ and
$j_R:R\to P$ be the leaf inclusions, and let $\tau:P\to P$
be multiplication by $t$ at $V$ and zero at the leaves.
The following is a projective resolution of $M$:
\begin{equation}\label{c2oldnerve-eq-fork-resolution}
 0\longrightarrow Q\oplus R\xrightarrow{d^{-2}}
 P\oplus Q\oplus R\xrightarrow{d^{-1}}P
 \longrightarrow M\longrightarrow0,
\end{equation}
where
\[
 d^{-2}(q,r)=(j_Qq+j_Rr,0,0),\qquad
 d^{-1}(p,q,r)=\tau p+j_Qq+j_Rr.
\]
At the $V$ level, exactness is $0\to A\xrightarrow t A\to k\to0$.
At each leaf it is the exact complex
$0\to k\xrightarrow{(1,0)}k^2\xrightarrow{(0,1)}k\to0$.
This proves exactness of \eqref{c2oldnerve-eq-fork-resolution}.

Identify $u_!P=k$ by sending the leaf class $[(w,z)]$ to
$w+z$, and identify $u_!Q=u_!R=k$ by their leaf values.
The transformed resolution is
\begin{equation}\label{c2oldnerve-eq-fork-matrices}
 D^{-2}=k^2\xrightarrow{(r,s)\mapsto(r+s,0,0)}
 D^{-1}=k^3\xrightarrow{(x,y,z)\mapsto y+z}D^0=k.
\end{equation}
Its cohomology is $k$ in degrees $-2,-1$ and zero in degree
zero. The map $\sigma:k[2]\oplus k[1]\to D$ given by
\begin{equation}\label{c2oldnerve-eq-fork-sigma}
 \sigma^{-2}(c)=(c,-c),\qquad
 \sigma^{-1}(d)=(0,-d,d)
\end{equation}
is a quasi-isomorphism, in every characteristic.

There is only one nonidentity arrow in $I$. Normalization of
the first-total standard bar therefore leaves two terms.
For the present $M$ they are
\[
 B^{-1}=(0,0,k),\qquad B^0=(k,0,k;0,1),
\]
with differential the identity at $Z$. The augmentation
$B^0\to M$ is the identity at $V$ and zero at $Z$.
This follows also directly from
$E_{a!}g^*M_b\to E_{a!}M_a\oplus E_{b!}M_b$,
with differential $(-E_{a!}M_g,\kappa)$.
The normalized/degenerate splitting is Stacks Tags~019A
and~019C; here the displayed two-term complex gives the
entire normalized part.

The cokernel formula gives $u_!B^0=0$ and $u_!B^{-1}=k$.
To identify the comparison, lift the augmentation of
\eqref{c2oldnerve-eq-fork-resolution} to $B$ as follows. In degree zero
use $(q,0,1):P\to B^0$. In degree $-1$ project
$P\oplus Q\oplus R$ onto its $R$ coordinate and identify
that coordinate with $B^{-1}$. In degree $-2$ use zero.
At $V$ the chain equation is $qt=0$; at $Z$ it is the
identity on the $R$ coordinate; at $W$ it is zero. Thus
this is a chain map commuting with augmentations.
After $u_!$ it is
\[
 c:D\longrightarrow k[1],\qquad c^{-1}(x,y,z)=z.
\]
Equations \eqref{c2oldnerve-eq-fork-sigma} show that $c\sigma$ is the
projection with coefficient $+1$, as claimed.

The failed first-total mate is already visible before
deriving: for $(V,W,\alpha)$ it is
$u_{a!}g^*(V,W,\alpha)=k\otimes_A V\xrightarrow\alpha W=u_{b!}(V,W,\alpha)$.
Taking $(A,0,0)$ makes it noninvertible. The outer exact
adjoints have not removed the tensor defect in the source
transition.
\end{proof}

\begin{proposition}[The scalar extension in the fork]\label{c2oldnerve-prop-fork}Let $A\twoheadrightarrow k$ be an augmented algebra over a field $k$. Consider modules $(V,W,Z;\alpha,\beta)$ with $V$ an $A$-module, $W,Z$ vector spaces, and maps $k\otimes_A V\to W,Z$. The constant functor to this fork is $u^*N=(N,N,N;1,1)$. For $E(V)=(V,0,0)$ there are natural identifications
\[
 Lu_!E(V)\simeq(k\otimes_A^{\mathbf L}V)[1],\qquad u_!B_{\rm norm}E(V)\simeq(k\otimes_A V)[1].
\]
Here $B_{\rm norm}$ denotes the normalized first-total induction bar on the two levels described below. The comparison is the canonical augmentation shifted by one, with the sign determined by the orientation of the second leaf. In particular for $A=k[\epsilon]/(\epsilon^2)$ and $V=k$, the genuine derived image has a copy of $k$ in every degree $-1,-2,\ldots$, whereas the compared bar has only its degree $-1$ term. Both level adjoints are exact.
\end{proposition}
\begin{proof}One level is the punctual topos with ring $k$ and the other is the arrow topos with ring $(A\to k)$. The transition inverse image is evaluation at the source of that arrow followed by tensoring with $k$. The two maps to the punctual target have exact module left adjoints, the identity on the first level and evaluation at the target on the arrow level. The resulting first total modules are the indicated forks. Adjunction gives
\[
 u_!(V,W,Z)=\operatorname{coker}\big((\alpha,-\beta):k\otimes_A V\longrightarrow W\oplus Z\big).
\]
Indeed a map out of this cokernel is precisely a pair of compatible maps from the leaves. These are exactly the two levels used in the preceding proposition.

Choose a free resolution $P_\bullet\to V$. For a free $P$ put $B(P)=(P,k\otimes_A P,k\otimes_A P;1,1)$ and let $D(P)=(0,k\otimes_A P,k\otimes_A P)$. Both are projective: maps from the first are represented by maps out of $P$ at the central vertex; for the second they are maps out of vector spaces at the leaves. The objectwise short exact sequence $0\to D(P)\to B(P)\to E(P)\to0$ gives a double complex whose total resolves $E(V)$ (use exactness of $E$ and the two-row filtration). After $u_!$ its vertical map is the fold $(k\otimes_A P)^2\to k\otimes_A P$. Its kernel identifies with $k\otimes_A P$ by $z\mapsto(-z,z)$, compatibly with every horizontal differential. Splitting the fold naturally gives the first formula. The normalized induction bar has only one nonidentity index arrow. In its augmented sequence the degree-one term has just the second leaf $k\otimes_A V$; the degree-zero term is $(V,0,k\otimes_A V;0,1)$; their differential is the identity on the second leaf. Applying $u_!$ gives a single copy of $k\otimes_A V$ in degree one. Applying this construction first to $P_\bullet$ and then to $V$ shows compatibility with the canonical augmentation: projection to the second leaf carries $(-z,z)$ to $z$. For $A=k[\epsilon]/(\epsilon^2)$ the free resolution with each differential multiplication by $\epsilon$ becomes a complex with zero differentials after tensoring with $k$. For $A=k[t]\to k$ the two-term resolution recovers $k[2]\oplus k[1]\to k[1]$ with coefficient $+1$.\end{proof}

\space
\setcounter{chapter}{10}
\chapter{Fundamental groups and finite coverings}\label{ch:fundamental-groups}
\section{Choosing a valuation in a monodromy reduction}
\emph{Methods: explicit ramified towers, conjugate distances, value groups
and finite inertia quotients.}

\begin{lemma}[A dominating valuation ring]
\label{known-stacks-00IA}
Let \(K\) be a field and \(A\subset K\) a local subring.
There exists a valuation ring \(V\subset K\) with
\(\operatorname{Frac}(V)=K\), \(A\subset V\), and
\(\mathfrak m_V\cap A=\mathfrak m_A\); thus \(V\) dominates \(A\).
\cite[Lemma~10.50.2, Tag~00IA]{Stacks}
\end{lemma}

Grothendieck's Montpellier cote~34, scan~81 (manuscript~II.29), asks for
finite-index inertia after an arbitrary valuation prolongation in a
rational function field. The unrestricted quantifier fails. Kuhlmann's
implicit-constant-field mechanism already gives the general
antecedent for such a failure: Theorem~1.3, author p.~3, and
Proposition~3.16 with proof, author p.~26 \citep{Kuhlmann2004}.
The explicit proof below uses conjugate distances and prime denominators.
The Gauss repair uses the finite Galois restriction theorem
(Stacks Tag~0BSX), with Tag~0BRK for the residue adjustment.
These are valuation assertions; compatibility with any particular
geometric model remains a separate question.

\input{his/A34_ARBITRARY_VALUATION.tex}

\begin{proposition}[An arbitrary choice can fail; the Gauss choice works]
\label{prop:valuation-inertia-repair}
For a DVR $V$ of fraction field $K$, let $V'$ be a valuation ring of
$K(t)$ dominating $V$, with compatible prolongations to separable closures
and inertia groups $I'$ and $I$. It is false that
$\operatorname{im}(I'\to I)$ always has finite index.
For $V=\mathbf C[[x]]$, the valuation induced by
$t=\sum_{n\geq2}x^{n+1/n!}$ in the completion of the compatible radical
tower has $[I:\operatorname{im}(I'\to I)]\geq n!$ for every $n\geq2$.
For every DVR, however, the Gauss valuation ring
$V_G=V[t]_{\mathfrak m_VV[t]}$ gives a surjection $I_G\twoheadrightarrow I$
for every compatible choice of prolongations. No completeness,
henselianity, residue perfection or characteristic assumption is needed
for this corrected choice.
\end{proposition}
\begin{proof}
\par\medskip\noindent\textbf{Conventions and the finite Galois restriction fact.}\quad 

For a valued field \((A,Q)\), with \(A\) its valuation ring and \(Q\) its fraction field, fix a prolongation to a separable closure \(Q^s\). The decomposition group consists of automorphisms preserving the prolonged valuation ring. Its inertia subgroup consists of those also inducing the identity on its residue field. These are closed subgroups of \(G_Q\).

Whenever a field inclusion and the prolongations are compatible, restriction sends decomposition to decomposition and inertia to inertia: preservation of a valuation ring and triviality on its residue field both pass to the corresponding subfield. The images are compact, hence closed. Consequently, for these images, finite index is equivalent to openness.

We will use the following standard fact for DVRs:

\textbf{Finite Galois restriction fact.} Let \(A\) be a DVR with fraction field \(Q\), and fix a prolongation to \(Q^s\). If \(M/Q\) is finite Galois, the absolute decomposition and inertia groups map onto the decomposition and inertia groups of the induced valuation on \(M\).

Here is the relevant argument, including the inertia step. Write \(B\) for the integral closure of \(A\) in \(Q^s\), \(C\) for its integral closure in \(M\), and \(\mathfrak q,\mathfrak p\) for the chosen centers. At a finite separable level the prolonged valuation ring is the localization of the integral closure at its center; passing to the union gives the same identification at the absolute level. See Stacks Project, Tag~09E8 \citep{Stacks}.

First lift a finite decomposition automorphism to \(G_Q\). The image of \(\mathfrak q\) and \(\mathfrak q\) lie over the same \(\mathfrak p\); conjugacy of primes under \(\operatorname{Gal}(Q^s/M)\) adjusts the lift to stabilize \(\mathfrak q\). For an inertia automorphism, the residue action of this adjusted lift fixes \(\kappa(\mathfrak p)\). The decomposition group for \(Q^s/M\) surjects onto the automorphism group of \(\kappa(\mathfrak q)/\kappa(\mathfrak p)\). A further adjustment therefore cancels that residue action without changing the restriction to \(M\). The necessary conjugacy and residue surjectivity are Stacks Project Tag~0BRK \citep{Stacks}; the resulting restriction statement is exactly Tag~0BSX \citep{Stacks}. These statements allow inseparable residue extensions and do not assume that the residue field is perfect.

We also use existence of prolongations to algebraic closures. One may choose a valuation ring dominating the original valuation ring in the larger field by Lemma~\ref{known-stacks-00IA}. Its intersection with the original field is the original valuation ring: if an extra element were present, its inverse would belong to the original maximal ideal, contradicting domination. Restriction of a valuation ring to a subfield is a valuation ring, as in Tag~052L \citep{Stacks}.

\par\medskip\noindent\textbf{An explicit counterexample.}\quad 

\par\medskip\noindent\textbf{A tower and a convergent series.}\quad 

Take
\[
K=\mathbb C((x)),\qquad V=\mathbb C[[x]],\qquad v(x)=1.
\]
The coefficient field \(\mathbb C\) has the trivial valuation. Choose a compatible system
\[
\pi_n=x^{1/n!}\quad(n\ge2),\qquad
\pi_{n+1}^{n+1}=\pi_n,
\]
and put
\[
L_n=K(\pi_n)=\mathbb C((\pi_n)).
\]
The polynomial \(X^{n!}-x\) is Eisenstein over \(V\), so
\[
[L_n:K]=n!.
\]
Because \(\mathbb C\) contains all roots of unity, \(L_n/K\) is cyclic Galois. Its automorphisms are
\[
\sigma_\zeta(\pi_n)=\zeta\pi_n,
\qquad \zeta\in\mu_{n!}(\mathbb C).
\]
The valuation on \(L_n\) is normalized by \(v(\pi_n)=1/n!\). These valuations are compatible through the tower.

Let \(L=\bigcup_{n\ge2}L_n\), and let \(E\) be the completion of this valued field for the metric associated to \(\exp(-v)\). Define
\[
r_n=n+\frac1{n!},\qquad
 a_n=\sum_{j=2}^{n}x^j\pi_j,
\qquad
 t=\sum_{j=2}^{\infty}x^j\pi_j\in E.
\]
The numbers \(r_n\) are strictly increasing and tend to infinity. Thus the series converges, and its first omitted term gives
\[
\tag{1}v(t-a_n)=r_{n+1}.
\]
The completion has the same value group as \(L\), namely \(\mathbb Q\): a nonzero element and a sufficiently close element of the dense subfield have the same value.

\par\medskip\noindent\textbf{Conjugate separation.}\quad 

For \(\sigma_\zeta\in\operatorname{Gal}(L_n/K)\), compatibility of the roots gives
\[
\sigma_\zeta(\pi_j)=\zeta^{n!/j!}\pi_j
\quad(2\le j\le n).
\]
Hence
\[
a_n-\sigma_\zeta(a_n)
=\sum_{j=2}^{n}
   (1-\zeta^{n!/j!})x^j\pi_j.
\]
If \(\zeta\ne1\), the coefficient for \(j=n\) is nonzero. The nonzero summands have distinct valuations \(r_j\), so they cannot cancel. Therefore
\[
\tag{2}
v(a_n-\sigma_\zeta(a_n))\le r_n<r_{n+1}
\qquad(\zeta\ne1).
\]
In particular, \(a_n\) has trivial stabilizer in \(\operatorname{Gal}(L_n/K)\). Thus
\[
\tag{3}K(a_n)=L_n.
\]

\par\medskip\noindent\textbf{Proof that \(t\) is transcendental.}\quad 

This step does not assume a Puiseux expansion theorem, a description of the algebraic closure of \(K\), or Krasner's lemma.

Let
\[
P_n(T)=\prod_{\sigma\in\operatorname{Gal}(L_n/K)}(T-\sigma(a_n))\in K[T].
\]
For the identity factor, equation (1) gives value \(r_{n+1}\). For every other factor, equations (1) and (2), together with the strict ultrametric inequality, give
\[
v(t-\sigma(a_n))=v(a_n-\sigma(a_n)).
\]
Every factor is nonzero. Consequently
\[
\tag{4}
v(P_n(t))=r_{n+1}+S_n,
\qquad
S_n=\sum_{\sigma\ne1}v(a_n-\sigma(a_n))
\in\frac1{n!}\mathbb Z.
\]

Now let \(q\ge3\) be prime and take \(n=q-1\). Writing \(S_{q-1}=A/(q-1)!\), with \(A\in\mathbb Z\), equation (4) becomes
\[
\tag{5}
v(P_{q-1}(t))=q+\frac{qA+1}{q!}.
\]
The numerator \(qA+1\) is not divisible by \(q\), so the reduced denominator in (5) is divisible by \(q\).

For completeness, a finite valued extension \(F_0/K\) satisfies
\[
\tag{6}
[v(F_0^\times):v(K^\times)]\le [F_0:K].
\]
Indeed, choose nonzero elements whose values represent distinct cosets modulo \(v(K^\times)\). They are linearly independent over \(K\): after multiplication by nonzero coefficients from \(K\), their values still lie in distinct cosets, and a sum with a unique term of least value cannot vanish. This proves (6). It is also the value-group part of the general fundamental inequality in Stacks Project Tag~0ASH \citep{Stacks}.

Apply this to the field generated by the displayed element \(t\) in \(E\). If \(t\) were algebraic over \(K\), the quotient of its value group by \(v(K^\times)=\mathbb Z\) would be finite by (6). But equation (5) supplies, for every prime \(q\ge3\), a class whose order is divisible by \(q\). No finite group has this property. Therefore
\[
\boxed{t\text{ is transcendental over }K.}
\]
We may now regard \(F=K(t)\subset E\) as the required rational function field.

\par\medskip\noindent\textbf{The dominating valuation ring and compatible closures.}\quad 

Set
\[
V'=\{z\in F:v(z)\ge0\}.
\]
It is a valuation ring of \(F\), and
\[
V'\cap K=V,\qquad \mathfrak m_{V'}\cap V=(x).
\]
Thus \(V'\) dominates \(V\), exactly as the problem requires. Equation (5) also shows that this valuation is nondiscrete: its value group is a subgroup of \(\mathbb Q\) containing \(\mathbb Z\) with unbounded denominators.

Choose an algebraic closure \(\overline E\) of \(E\) and a prolongation of its valuation. Let \(\Omega_F\) be the subfield of elements of \(\overline E\) algebraic over \(F\), and let \(\Omega_K\) be the subfield of elements algebraic over \(K\). These are algebraic closures, and hence separable closures in characteristic zero, with
\[
K\subset F\subset\Omega_F,
\qquad
L\subset\Omega_K\subset\Omega_F.
\]
All valuations are restrictions of the chosen prolongation, so the choices are compatible.

There is no ambiguity from normalization in the next calculation. The value group of \(\overline E\) is still \(\mathbb Q\). Indeed, finite algebraic extensions have finite value-group index by (6), and a divisible ordered group \(\mathbb Q\) has no proper torsion extension inside an ordered group. Moreover, \(\Omega_F\) contains \(L\), so its value group is \(\mathbb Q\). An automorphism preserving its valuation ring induces an ordered group automorphism of \(\mathbb Q\); if it fixes \(x\), it fixes \(1=v(x)\), hence fixes every rational value. Thus decomposition automorphisms preserve the normalized numerical valuation used below.

\par\medskip\noindent\textbf{The decomposition image fixes the entire tower.}\quad 

Let \(D'\) be the decomposition group of the chosen valuation on \(\Omega_F/F\), and take \(d\in D'\). Since \(d(t)=t\), it follows that
\[
\begin{aligned}
v(a_n-d(a_n))
&\ge\min\{v(a_n-t),v(t-d(a_n))\}\\
&=\min\{r_{n+1},v(d(t-a_n))\}\\
&=r_{n+1}.
\end{aligned}
\]
The element \(d(a_n)\) is a \(K\)-conjugate of \(a_n\), because \(d\) fixes \(K\) and \(L_n/K\) is Galois. By equation (2), a distinct conjugate would make the left side at most \(r_n\). Hence
\[
d(a_n)=a_n.
\]
Equation (3) now implies that \(d\) fixes \(L_n\) pointwise, for every \(n\). Therefore
\[
\tag{7}
\operatorname{im}(I'\to I)
\subset\operatorname{im}(D'\to D)
\subset\operatorname{Gal}(\Omega_K/L_n)
\qquad\text{for all }n.
\]
The displayed containment concerning the decomposition image is understood inside \(G_K\); the inertia image lies in \(I\).

\par\medskip\noindent\textbf{Infinite index in the base inertia group.}\quad 

The chosen valuation on \(L_n=\mathbb C((\pi_n))\) has residue field \(\mathbb C\). Every element of \(\operatorname{Gal}(L_n/K)\) preserves the valuation and induces the identity on that residue field. Its finite decomposition group and finite inertia group therefore both equal the whole group, of order \(n!\).

The finite Galois restriction fact from the finite restriction argument above yields a surjection
\[
\tag{8}
I\twoheadrightarrow\operatorname{Gal}(L_n/K).
\]
Combining (7) and (8), with \(H=\operatorname{im}(I'\to I)\), gives
\[
[I:H]\ge n!\qquad(n\ge2).
\]
Thus \([I:H]\) is infinite and \(H\) is not open.

This argument does not need to identify the whole absolute inertia group of \(\mathbb C((x))\), nor to identify its full algebraic closure. The finite cyclic quotients already prove the failure. It also does not use a henselization or Krasner's lemma.

\par\medskip\noindent\textbf{The corrected Gauss choice is surjective on inertia.}\quad 

Let \(V\) now be any DVR, with fraction field \(K\), uniformizer \(\varpi\), residue field \(k\), and normalized valuation \(v(\varpi)=1\). Put \(F=K(t)\).

\par\medskip\noindent\textbf{Its valuation ring and residue field.}\quad 

For a nonzero polynomial, define
\[
v_G\!\left(\sum_i a_it^i\right)=\min_i v(a_i),
\]
and extend to rational functions by subtraction of numerator and denominator values. Multiplicativity follows by reducing polynomials with at least one unit coefficient modulo \(\mathfrak m_V\): the product of their nonzero reductions in \(k[t]\) is nonzero. This establishes the valuation formula.

Every nonzero polynomial is a power of \(\varpi\) times a polynomial in \(V[t]\) with a unit coefficient. Such a primitive polynomial is a unit after localization at \(\mathfrak m_VV[t]\). It follows that the valuation ring is exactly
\[
V_G=V[t]_{\mathfrak m_VV[t]},
\]
a DVR with uniformizer \(\varpi\) and residue field
\[
\kappa(V_G)=k(\bar t).
\]
It dominates \(V\).

Fix any prolongation of \(v_G\) to \(F^s\), and use its restriction to choose the compatible prolongation on \(K^s\subset F^s\).

\par\medskip\noindent\textbf{Finite constant extensions remain Gauss extensions.}\quad 

Let \(M/K\) be finite Galois inside \(K^s\). The natural identification is
\[
\operatorname{Gal}(M(t)/K(t))=\operatorname{Gal}(M/K),
\]
with all automorphisms fixing \(t\). Denote the induced valuation on \(M\) by \(w\), and the one on \(M(t)\) by \(\widetilde w\).

The residue extension \(\kappa(w)/k\) is finite, by the fundamental inequality Tag~0ASH \citep{Stacks}. The residue \(\bar t\) is transcendental over \(k\), because the residue of \(V_G\) embeds in that of the prolongation. It is consequently transcendental over the algebraic extension \(\kappa(w)\) as well.

Take a nonzero polynomial \(f(t)=\sum_i b_it^i\in M[t]\), and choose a nonzero coefficient \(b_j\) of minimum value. All coefficients of \(f/b_j\) are integral for \(w\), and at least one is a unit. Its reduction is a nonzero polynomial over \(\kappa(w)\), evaluated at the transcendental element \(\bar t\). Its reduction cannot vanish. Therefore
\[
\tag{9}
\widetilde w(f)=\min_i w(b_i).
\]
Thus the prolongation on \(M(t)\) is exactly the Gauss extension of \(w\). Reducing rational functions using (9) gives
\[
\tag{10}
\kappa(\widetilde w)=\kappa(w)(\bar t).
\]

\par\medskip\noindent\textbf{Equality of finite decomposition and inertia groups.}\quad 

Under the displayed Galois-group identification, an automorphism preserves \(\widetilde w\) precisely when it preserves \(w\). One implication follows by restriction to \(M\), and the other follows from (9). Hence the finite decomposition groups agree.

For an element of this decomposition group, its action on the residue field in (10) is its residue action on \(\kappa(w)\), with \(\bar t\) fixed. It acts trivially on \(\kappa(w)(\bar t)\) precisely when it acts trivially on \(\kappa(w)\). Thus the finite inertia groups agree as well:
\[
\tag{11}
I(M(t)/K(t),\widetilde w)=I(M/K,w)
\quad\text{inside }\operatorname{Gal}(M/K).
\]
No separability assumption on the residue extension has been used.

\par\medskip\noindent\textbf{Passage to the absolute groups.}\quad 

Let \(I_G\) be the inertia group for \(V_G\), and let \(I\) be the compatible inertia group for \(V\). For every finite Galois \(M/K\), apply the finite Galois restriction fact to the DVRs \(V_G\) and \(V\). Equation (11) then says that the image of \(I_G\) in \(\operatorname{Gal}(M/K)\) equals the image of \(I\).

Let \(H=\operatorname{im}(I_G\to I)\). It is closed, because it is the continuous image of a profinite group. The restrictions to finite Galois subextensions of \(K^s/K\) form the finite quotients defining the topology on \(G_K\), and their intersections with \(I\) define the subspace topology on \(I\). Since \(H\) has full image in every such quotient of \(I\), it is dense in \(I\). Being closed, it equals \(I\). This proves
\[
\boxed{I_G\twoheadrightarrow I.}
\]
The argument began with an arbitrary prolongation of the Gauss valuation, so the conclusion holds for every compatible choice, not merely for one specially selected separable closure or prolongation.

\end{proof}
\space
\section{Surface fibrations and finite punctures}
\label{c2covers:surface-fibrations}

We study the full étale fundamental group of an open surface that
contains a complete good family of curves. A point retained in a bad
fiber can control ramification on the base. Smooth retained points
give an exact homotopy sequence. Retained components of arbitrary
multiplicity instead give a finite residual inertia group, which is
still enough for finite generation.

The argument has five steps. Restriction to the good inverse image
is surjective on fundamental groups by normality. The proper homotopy
sequence isolates the image of the geometric generic fiber. Sections
over strict henselian traits, or divisorial valuation indices, control
the remaining base inertia. A finite cover removes the finite residual
inertia and reduces to a proper base curve. Stein factorization then
applies this result to a proper normal surface with finitely many
points removed.

All fundamental groups in this section are étale fundamental groups
with compatible geometric base points.

\begin{proposition}[Exact sequence for a surface fibration with retained smooth points]\label{c2covers:vertical-exact}
Let $k$ be algebraically closed, let $X$ be a smooth connected
proper surface, and let $f:X\to B$ be a morphism to a smooth
connected proper curve.  Let $B^\circ\subset B$ be a nonempty
open over which $f$ is smooth with geometrically connected
one-dimensional fibers.  Let $U\subset X$ be an open containing
$X^\circ=f^{-1}(B^\circ)$.  Suppose that for every
$b\in B\setminus B^\circ$, the open $U$ contains a point of
$X_b$ at which $f$ is smooth.  Then, with compatible geometric
base points, the sequence
\[
 \pi_1(X_{\overline\eta})\longrightarrow\pi_1(U)
       \longrightarrow\pi_1(B)\longrightarrow1
\]
is exact.  If $g$ is the genus of the geometric generic fiber
and $h$ is the genus of $B$, then $\pi_1(U)$ can be generated
topologically by at most $2g+2h$ elements.
Here $\bar\eta$ is a geometric generic point of $B$, and the groups use compatible geometric basepoints.
\end{proposition}

\begin{proof}\label{c2covers:vertical-exact:proof}
The schemes $X$, $U$ and $X^\circ$ are normal and integral.
Restriction of a connected finite étale cover of $U$ to the
dense open $X^\circ$ remains connected.  Thus
\[
 H:=\pi_1(X^\circ)\longrightarrow G:=\pi_1(U)
\]
is surjective.  The proper smooth homotopy sequence gives
\[
 \pi_1(X_{\overline\eta})\longrightarrow H
       \longrightarrow\pi_1(B^\circ)\longrightarrow1
\]
by \cite[X, Corollary 1.4, recomposed p.~203]{c2covers:SGA1}.  Let $N$ be the image
of the first group in $G$.  It is a closed normal subgroup,
and $\pi_1(B^\circ)$ surjects onto $G/N$.

We show that this surjection factors through $\pi_1(B)$.
Let $Q$ be any finite quotient of $G/N$.  It gives a connected
finite étale $Q$-torsor $V\to U$.  Its restriction to
$X^\circ$ comes from a finite étale $Q$-torsor
$B'^\circ\to B^\circ$, by the proper homotopy sequence.
Normalize $B$ in $k(B'^\circ)$ to obtain the finite map
$B'\to B$.

Fix $b\in B\setminus B^\circ$ and an $f$-smooth closed point
$x\in U\cap X_b$.  Such a closed point exists in the indicated
nonempty smooth locus.  Over the strictly henselian trait
$T=\operatorname{Spec}\mathcal O^{\mathrm{sh}}_{B,b}$, smoothness
gives a section $s:T\to U\times_B T$ specializing to $x$.
To see this directly, choose étale coordinates for $f$ at $x$,
lift their residue values to $T$, and use the section of the
resulting étale neighborhood of the closed point of $T$;
see \cite[tags 054L and 03QO]{c2covers:Stacks}.
The pullback $s^*V$ is finite étale over $T$.  On its generic
point it is precisely the base change of $B'^\circ$.
Since $T$ is normal, this finite étale cover is the
normalization of $T$ in that generic algebra.  Thus $B'\to B$
is étale at $b$.  Doing this at every omitted base point
shows that $B'\to B$ is finite étale.

Every finite quotient of $G/N$ therefore kills the kernel of
$\pi_1(B^\circ)\to\pi_1(B)$.  Their intersection is trivial,
so the surjection to $G/N$ factors continuously through
$\pi_1(B)$.  The natural map $G\to\pi_1(B)$ induced by $f$
kills $N$.  These two maps between $G/N$ and $\pi_1(B)$ are
inverse, as is checked after the common surjection from
$\pi_1(B^\circ)$.  This proves exactness.

A smooth proper curve of genus $r$ over an algebraically closed
field has a fundamental group generated by $2r$ elements
\cite[X, Theorem 2.6 and its proof, recomposed pp.~208--209]{c2covers:SGA1}.
Thus $N$ has at most $2g$ generators and $G/N$ has at most
$2h$ generators.  A generating set of $N$, together with lifts
of a generating set of $G/N$, generates $G$ topologically.
This gives the stated bound. \end{proof}

\begin{proposition}[Finite generation for surface fibrations with arbitrary fiber multiplicities]\label{c2covers:vertical-multiplicity}
Let $k$ be algebraically closed, let $X$ be a normal connected
proper surface, and let $f:X\to B$ be a morphism to a smooth
connected proper curve.  Suppose that over a nonempty open
$B^\circ\subset B$ the morphism is flat with geometrically
reduced, geometrically connected one-dimensional fibers.
Let $U\subset X$ be an open containing $X^\circ=f^{-1}(B^\circ)$
and meeting every fiber of $f$.  Then $\pi_1(U)$ is topologically
finitely generated.  No restriction on the multiplicities of
the exceptional fibers is required.

More precisely, let $N$ be the image of
$\pi_1(X_{\overline\eta})$ in $\pi_1(U)$ and put
$Q=\pi_1(U)/N$.  For each $b\in B\setminus B^\circ$, let $m_b$
be the gcd of the multiplicities of the fiber components whose
generic points lie in $U$.  The image in $Q$ of the full inertia
group at $b$ is finite of order dividing $m_b$.
If all $m_b$ equal one, then $Q=\pi_1(B)$ and the homotopy
sequence in Proposition~\ref{c2covers:vertical-exact} is exact.
If the geometric generic fiber is smooth of genus $g$, $B$ has
genus $h$, and every $m_b$ is prime to the positive
characteristic, then $\pi_1(U)$ has at most $2g+2h+r$ generators,
where $r=\#(B\setminus B^\circ)$.
Here $\bar\eta$ is a geometric generic point of $B$. The exact sequence asserted when all $m_b=1$ is $\pi_1(X_{\bar\eta})\to\pi_1(U)\to\pi_1(B)\to1$.
\end{proposition}

\begin{proof}\label{c2covers:vertical-multiplicity:proof}
Since $X$ is normal and integral, restriction to $X^\circ$
gives a surjection $H=\pi_1(X^\circ)\to G=\pi_1(U)$.
SGA~1 uses ``separable'' for a flat morphism with geometrically
reduced fibers.  Its proper homotopy sequence therefore applies
to $f|_{X^\circ}$ exactly under the present assumptions
\cite[X, Definition 1.1 and Corollary 1.4, recomposed pp.~201--203]{c2covers:SGA1}.
Thus $N$ is closed and normal, and there is a surjection
\[
                    \pi_1(B^\circ)\longrightarrow Q.
\]
The proper reduced connected geometric generic curve has a
finitely generated fundamental group: normalize its finitely
many irreducible components, use the proper smooth-curve theorem
on each normalization, and apply finite proper descent
\cite[IX, Corollary 5.2; X, Theorem 2.6]{c2covers:SGA1}.
Consequently $N$ is finitely generated.

Let $Q_0$ be any finite quotient of $Q$.  As in the preceding
proof, the corresponding finite étale cover $V\to U$ is over
$X^\circ$ the pullback of a connected finite Galois cover
$B'^\circ\to B^\circ$ with group $Q_0$.  Normalize $B$ in its
function field to obtain $B'\to B$.

Choose a fiber component $D$ over $b$ whose generic point lies
in $U$, and let $m$ be its multiplicity.  Such a component
exists because $U$ meets the fiber and its intersection with
the fiber is open.  Choose a prolongation to $k(V)$ of the
$D$-valuation of $k(X)$.  The first ramification index is one,
since the cover is étale on $U$.  The restriction of the
$D$-valuation to $k(B)$ has index $m$.  On the other hand,
$k(B')$ is an intermediate field of $k(V)/k(B)$.  Multiplication
of indices of these discrete value groups yields
\[
                         e(b'/b)\mid m.
\]
This argument applies to every retained component.  Thus
$e(b'/b)$ divides their gcd $m_b$.

This local divisibility statement and its proof appear in Mitsui
\cite[Definition~4.9, Lemma~4.14 and Proposition~4.15(1),(3),
pp.~1104--1106]{c2covers:Mitsui2015}.
For comparison with his hypotheses, base-change \(U\to B\) to
\(\operatorname{Spec}\mathcal O_{B,b}^{\mathrm{sh}}\).
The resulting scheme is normal and integral: the generic fiber is
geometrically integral, and flatness excludes vertical components.
It is of finite type and surjective because \(U\) meets the fiber.
The geometric generic fiber is proper, reduced and connected, so its
global constants are the base field; normality then makes the
strictly henselian base ring integrally closed in the direct image
of the structure sheaf. Thus Mitsui's normal-scheme hypotheses apply,
without a regularity assumption on the surface. Its closed fiber
has exactly the retained components, and its residue field is the
perfect field \(k\). His maximal-base-field degree therefore divides
\(m_b\). The valuation calculation above spells out this classical
local mechanism for each finite quotient used here.

Every closed point of $B'$ has residue field $k$.  Since the
base cover is Galois, its full inertia group at $b'$ has order
$e(b'/b)$; here finite extensions of the excellent curve DVRs
satisfy the usual degree formula.  It follows that in every
finite quotient of $Q$, the image of inertia at $b$ has order
dividing $m_b$.  Its image $I_b$ in $Q$ is therefore finite,
with order dividing $m_b$.  Here the finite images obtained from open normal subgroups of
\(Q\) form a separating cofinal family of finite quotients of \(I_b\).
Their orders are divisors of \(m_b\). Choose an open normal subgroup
\(M\subset Q\) for which the order of the image of \(I_b\) in \(Q/M\)
is maximal. For any open normal \(M'\subset Q\), the image in
\(Q/(M\cap M')\) maps onto that maximal image and has no larger order.
Hence \(I_b\cap M=I_b\cap M\cap M'\).
Intersecting over \(M'\) gives \(I_b\cap M=1\). Thus \(I_b\) embeds
in one finite quotient, and its order divides \(m_b\).

There are only finitely many omitted base points.  Choose an
open normal subgroup $Q'\subset Q$ meeting every $I_b$ trivially;
this is possible by separating the finitely many nonidentity
elements of these finite groups in finite quotients of $Q$.
Let $B_1^\circ\to B^\circ$ be the connected finite étale cover
corresponding to the inverse image of $Q'$ in $\pi_1(B^\circ)$,
and let $B_1$ be its smooth proper compactification.  Every
inertia group of $B_1^\circ$ above a point of
$B\setminus B^\circ$ is an intersection with a conjugate of the
corresponding base inertia.  Its image in $Q'$ is therefore
trivial.  Hence the surjection
\[
                  \pi_1(B_1^\circ)\longrightarrow Q'
\]
factors through $\pi_1(B_1)$: a finite cover of a smooth open
curve extends étale to the proper curve exactly when all
these inertia groups act trivially.  The proper smooth-curve
theorem makes $Q'$ finitely generated.  A profinite group with
a finitely generated open subgroup is finitely generated, so
$Q$ is finitely generated.  Since $N$ is finitely generated,
so is $G$.

If $m_b=1$ at every omitted point, all $I_b$ are already
trivial.  The argument in
Proposition~\ref{c2covers:vertical-exact} then identifies
$Q$ with $\pi_1(B)$ and proves the asserted exactness.
If instead all $m_b$ are prime to the characteristic, every
finite base cover just considered is tame at infinity.
Thus $Q$ is a quotient of $\pi_1^{\mathrm t}(B^\circ)$, which
has at most $2h+r$ generators
\cite[XIII, Corollary 2.12 and proof, recomposed pp.~290--292]{c2covers:SGA1}.
When the geometric generic fiber is smooth, $N$ has at most
$2g$ generators, giving the stated numerical bound. \end{proof}

\begin{theorem}[Finite generation off finitely many points on a surface mapping to a curve]\label{c2covers:surface-map}
Let $S$ be a normal connected proper surface over an
algebraically closed field $k$.  If $S$ admits a nonconstant
morphism to a proper curve, then
\[
                         \pi_1(S\setminus Y)
\]
is topologically finitely generated for every finite closed
subset $Y\subset S$.
The morphism need not be generically smooth: geometrically
reduced singular generic fibers are allowed.
\end{theorem}

\begin{proof}\label{c2covers:surface-map:proof}
Replace the target by its reduced image and take Stein
factorization.  We obtain a proper surjective map $f:S\to B$
with $f_*\mathcal O_S=\mathcal O_B$ and geometrically connected
fibers.  The curve $B$ is normal, hence smooth and proper over
$k$, and $F=k(B)$ is algebraically closed in $K=k(S)$.
These assertions follow from Stein factorization and normality
of $S$ \cite[Theorem 37.53.4, tag 03H0]{c2covers:Stacks}.
To make the constant-field assertion explicit, the global
functions on the proper normal generic fiber are exactly the
relative algebraic closure of the base field in $K$: an element
algebraic over the base is integral over every local ring of
that fiber and hence is regular there by normality.

We check generic separability in positive characteristic.
The field $F$ has transcendence degree one over the perfect
field $k$, so $[F:F^p]=p$.  Choose $t\in F\setminus F^p$;
then $F^{1/p}=F(t^{1/p})$.  A $p$th root of $t$ in $K$ would
be algebraic over $F$ and therefore lie in $F$, contradicting
the choice of $t$.  It follows that
\[
 K\otimes_F F^{1/p}\simeq K[T]/(T^p-t)
\]
is a field.  The separability criterion
\cite[Section 10.44, Lemma 10.44.2 (Tag 05DT)]{c2covers:Stacks} implies that
$K/F$ is separable and geometrically reduced.  In characteristic
zero this conclusion is automatic.  Relative algebraic
closedness also gives geometric irreducibility
\cite[Lemma 10.47.8, tag 037P]{c2covers:Stacks}.
Thus the generic fiber is geometrically integral.  This does
not assert that it is smooth.

The morphism $f$ is flat: at a point above a closed point of
$B$, its local ring is torsion-free over the DVR of $B$, hence
flat.  Geometric reducedness of the generic fiber spreads to
a nonempty open of $B$, by the openness theorem for flat proper
morphisms
\cite[Lemma 37.26.7, tag 0C0E]{c2covers:Stacks}.
Shrink this open further to avoid $f(Y)$ and denote it by
$B^\circ$.  Its fibers are geometrically reduced and connected,
so the proper separable homotopy theorem applies.

Put $U=S\setminus Y$.  Then $f^{-1}(B^\circ)\subset U$.
Every fiber of the dominant map from the integral surface to
the smooth curve has a one-dimensional component; equivalently,
the local fiber parameter cuts a nonzero principal divisor.
Deleting finitely many closed points leaves the generic points
of all these components.  Thus $U$ meets every fiber of $f$.
Proposition~\ref{c2covers:vertical-multiplicity} gives the
claim.
\end{proof}

\paragraph{Numerical bounds and changes of model.}
The preservation of a generator bound under a proper birational
map to a normal target is recorded in
Proposition~\ref{proposition:birational-normal-generator-bound}.
Without normality the unchanged numerical-bound assertion is false;
Theorem~\ref{theorem:birational-nonnormal-bound-counterexample}
gives the nodal counterexample.
The separately proved qualitative descent statement is
Proposition~\ref{proposition:birational-qualitative-descent}.
These distinctions must be retained when a fibration is obtained
only after passing to a model.
\space
\section{Constructible sheaves, smallness, and products}
\label{c2finite:section}

The finiteness of maps between constructible sheaves controls the
number of ways to glue finite torsors.  A different finiteness
condition, smallness of a profinite group, controls the number of
covers of each fixed degree.  We develop these two arguments and then
separate the full fundamental group from its prime-to-characteristic
quotient in the product problem.

\paragraph{Methods.}
We use Gabber's degree-zero constructibility theorem, the open and
closed decomposition of an étale topos, finite-set Galois theory,
the small-group extension argument, Artin--Schreier equations, and
the geometric theorems of Michèle Raynaud and Fabrice Orgogozo.
The statements of the classical inputs are identified at their
places of use.  The deductions and the finite torsor-gluing argument
are given explicitly.

All sheaves in the first subsection are sheaves for the étale
topology.  A constructible finite-set sheaf is locally constant
with finite fibers on a finite locally closed stratification of
each affine open.  On a Noetherian scheme one may choose a single
finite stratification, by Artin's
\cite[Exposé~IX, Definition~2.3 and Proposition~2.4]{c2finite:SGA4}.
First cohomology with a finite group denotes the pointed set of
isomorphism classes of torsors; commutativity is not assumed.

\subsection{Constructibility and finite gluing}

\begin{proposition}[Degree-zero direct image]
\label{c2finite:direct-image}
Let $f:X\to Y$ be a morphism of finite type, where $Y$ is locally
Noetherian and universally Japanese.  If $F$ is a constructible
finite-set étale sheaf on $X$, then $f_*F$ is constructible on $Y$.
\end{proposition}

\begin{proof}
The classical input is Gabber's theorem, as presented by Déglise:
the direct image of a constructible set-valued étale sheaf under a
finite-type morphism between Noetherian schemes is constructible
\cite[Theorem~1.1, p.~529; proof in \S2, pp.~530--535]{c2finite:Deglise}.
For every Noetherian affine open $V\subset Y$, the inverse image
$X_V$ is Noetherian because $X_V\to V$ is of finite type.  Open
restriction commutes with direct image, so
\[
 (f_*F)|_V=(f_V)_*(F|_{X_V}).
\]
The stated classical theorem applies to the right side.  Artin's
locality of constructibility
\cite[Exposé~IX, Proposition~2.4(ii)]{c2finite:SGA4}
then gives constructibility on $Y$.
\end{proof}

Grothendieck states precisely the universally Japanese version in
cote~29, scan~52, Lemma~2, his p.~III, lines~4--5 \cite{GrothCote29}.  This is a degree-zero result.
The distinct theorem about $R^1f_*$ is not needed in this proof.

\begin{proposition}[Finite sets of sheaf morphisms]
\label{c2finite:hom-finite}
Let $X$ be Noetherian and let $F,G$ be constructible finite-set
étale sheaves on $X$.  Then $\operatorname{Hom}_X(F,G)$ is finite.
\end{proposition}

\begin{proof}
Choose a common finite locally closed stratification on which
both sheaves are finite locally constant.  Refine each stratum
into its finitely many connected components, and choose a
geometric point $\bar x_i$ on every nonempty piece $X_i$.
For finite locally constant sheaves on a connected scheme,
the fiber functor is faithful: they are represented by finite
étale covers and the Galois-category fiber functor is faithful
\cite[Exposé~IX, Lemma~2.2]{c2finite:SGA4}
\cite[Exposé~V, Theorem~4.1]{c2arith:SGA1}.
Consequently two morphisms $F\to G$ agreeing on the fibers
at all $\bar x_i$ agree on each stratum and hence on every
geometric stalk of $X$.  Geometric stalks detect equality.
Thus
\[
 \operatorname{Hom}_X(F,G)\longrightarrow
 \prod_i\operatorname{Map}(F_{\bar x_i},G_{\bar x_i})
\]
is injective.  There are finitely many finite factors on the
right.  This also includes empty fibers and the empty scheme.
\end{proof}

This is Grothendieck's Lemma~4 in cote~29, scan~52,
lines~19--20 \cite{GrothCote29}.

\begin{proposition}[Finite fibers of restriction of torsors]
\label{c2finite:torsor-restriction}
Let $X$ be a Noetherian universally Japanese scheme, let
$X=\coprod_{i=1}^r X_i$ be a finite partition by locally closed
subschemes, and let $G$ be a finite constant group.  The map
\[
 H^1_{\mathrm{et}}(X,G)\longrightarrow
 \prod_{i=1}^r H^1_{\mathrm{et}}(X_i,G)
\]
has finite fibers.  In particular the assertion holds when
$X$ is connected.
\end{proposition}

\begin{proof}
We first consider $j:U\hookrightarrow X$ open and
$i:Z\hookrightarrow X$ its closed complement.  Fix torsors
$P_U$ and $P_Z$ representing two prescribed restriction
classes.  The open and closed gluing theorem describes a
sheaf on $X$ by its two restrictions and a map
\[
 \alpha:P_Z\longrightarrow i^*j_*P_U.
\]
The exact inputs are Grothendieck--Verdier's
\cite[Exposé~IV, Theorem~9.5.4(a) and proof~9.5.6,
pp.~464--466]{c2finite:SGA4}, and the identification of the complementary
étale topoi in
\cite[Exposé~VIII, Theorem~6.3 and \S6.5,
pp.~391--393]{c2finite:SGA4}.
For completeness, the reconstructed sheaf is
\[
 P=j_*P_U\mathbin{\times}_{i_*i^*j_*P_U}i_*P_Z.
\]
Restricting this fiber product to $U$ gives $P_U$, since
the restrictions of both closed direct images are terminal.
Restricting to $Z$ gives $P_Z$, using $i^*i_*\simeq1$.
For any original sheaf the corresponding square is cartesian;
this also recovers morphisms from their compatible restrictions.

The open immersion $j$ is of finite type because $X$ is
Noetherian.  Proposition~\ref{c2finite:direct-image} makes
$j_*P_U$ constructible, and inverse image preserves
constructibility \cite[Exposé~IX, Proposition~2.4(iii)]{c2finite:SGA4}.
Proposition~\ref{c2finite:hom-finite}, applied on $Z$, shows
that only finitely many maps $\alpha$ exist.  There are
therefore only finitely many equivariant such maps.

An equivariant map glues the actions as well as the sheaves.
The resulting object is a $G$-torsor: surjectivity onto the
terminal sheaf and the isomorphism
$P\times G\to P\times P$ can be checked on geometric stalks,
where they hold on $U$ or on $Z$.  Every global torsor in
the prescribed fiber gives one of these gluing maps after
choosing isomorphisms of its restrictions with $P_U,P_Z$.
Changing those choices takes a quotient by automorphisms;
it cannot increase the finite number of classes.

For the given finite locally closed partition, apply
Noetherian induction to closed subsets of $X$.
There is a dense open $U$ that is a finite disjoint union
of opens, each contained in one of the given strata.
Indeed, near each irreducible generic point its stratum
contains an open part of that irreducible component;
remove the other components and shrink these finitely
many neighborhoods.  Their union has the required
form and contains every generic point.
Prescribing the torsor class on every $X_i$ therefore fixes
the class on $U$.  The induced finite partition of the
proper closed complement $Z$ admits only finitely many
compatible torsor classes, by induction.  The open and
closed case gives finitely many global classes for each
of them.  The induction starts with the empty scheme.
\end{proof}

Grothendieck's cote~29, scan~52, Lemma~3,
lines~9--18, states the connected case and indicates the
gluing method using his Lemmas~2 and~4
\cite{GrothCote29}.  A Noetherian scheme has finitely
many clopen connected components, so the disconnected
case also follows by their finite product.  Finite fibers
of restriction alone do not assert finiteness of the
whole torsor set.

\subsection{Smallness and the affine-line obstruction}

A profinite group $P$ is \emph{small} if it has only finitely
many open subgroups of each bounded index.  Equivalently,
$\operatorname{Hom}_{\mathrm{cont}}(P,A)$ is finite for every
finite group $A$.  To see the forward implication, the
kernel of such a homomorphism has index at most $|A|$;
there are finitely many possible kernels and finitely
many maps from each finite quotient.  For the converse,
an open subgroup of index $n$ is the stabilizer of a
point in a continuous permutation representation
$P\to S_n$.  There are finitely many such representations
and finitely many stabilizers for each.
These are Harada--Hiranouchi's criteria
\cite[Proposition~2.3, p.~3]{c2finite:HaradaHiranouchi}.

\begin{proposition}[Smallness is weaker than finite generation]
\label{c2finite:small-not-fg}
For profinite groups, finiteness of
$H^1_{\mathrm{cont}}(P,A)$ for every finite continuous
group of coefficients $A$ is strictly weaker than
topological finite generation.
\end{proposition}

\begin{proof}
If $P$ has $d$ topological generators, a continuous
homomorphism to a finite group is determined by the
$d$ images.  Hence $P$ is small.  Given a continuous
action $a:P\to\operatorname{Aut}(A)$, a continuous
nonabelian cocycle $c$ is encoded by the homomorphism
\[
 P\longrightarrow A\rtimes\operatorname{Aut}(A),
 \qquad g\longmapsto(c(g),a(g)).
\]
Smallness makes the set of these maps finite, hence
also its quotient $H^1_{\mathrm{cont}}(P,A)$.
Conversely, for the trivial action this cohomology is
the set of homomorphisms $P\to A$ modulo conjugacy.
Every orbit has at most $|A|$ elements.  Its finiteness
therefore implies finiteness of the homomorphism set,
so the condition in the statement is precisely smallness.

Choose distinct primes $p_i$ and unbounded positive
integers $d_i$, and put
\[
 P=\prod_{i\geq1}(\mathbf Z/p_i\mathbf Z)^{d_i}.
\]
For any finite group $A$, a homomorphism to $A$ kills
each factor with $p_i\nmid|A|$.  The finite-support
subgroup of the product of those factors is dense,
so a continuous homomorphism kills their whole product.
Only the finitely many indices with $p_i\mid|A|$ remain,
and their product is finite.  Thus there are only finitely
many continuous homomorphisms $P\to A$.
If $P$ had $d$ topological generators, every quotient
$(\mathbf Z/p_i\mathbf Z)^{d_i}$ would have at most
$d$ generators.  Its dimension over $\mathbf F_{p_i}$
is $d_i$, which is unbounded.  This is a contradiction.
\end{proof}

The general criteria are due to Harada--Hiranouchi;
Helbig gives product criteria and a small group which
is not finitely generated
\cite[Corollary~3.8, Proposition~3.13 and
Example~3.14(ii), pp.~6--7]{c2finite:Helbig}.
The explicit product above is an abstract profinite-group
example.  No realization of it as a scheme's fundamental
group is asserted.

\begin{proposition}[Infinitely many affine-line torsors]
\label{c2finite:affine-as}
If $k$ has characteristic $p>0$, then
$H^1_{\mathrm{et}}(\mathbf A^1_k,\mathbf Z/p\mathbf Z)$
is infinite.  Thus unrestricted affine first-cohomology
finiteness cannot discard a prime-to-characteristic restriction.
\end{proposition}

\begin{proof}
For every positive integer $m$ prime to $p$, consider the cover
\[
 z^p-z=x^m.
\]
The polynomial is monic in $z$ with derivative $-1$,
so its algebra is finite free of rank $p$ and étale.
Translations by $\mathbf F_p$ make it a torsor.
Over $K=\overline{k}(x)$, an element $b$ with a pole
of positive order $d$ has a pole of order $pd$ in
$b^p-b$.  Thus $x^m$ cannot be such a difference when
$p\nmid m$.  Artin--Schreier theory, or the prime-degree
translation action on the roots, shows that the generic
algebra is then a field, proving geometric connectedness.

If the covers for distinct $m,n$ were isomorphic, their
cyclic degree-$p$ function-field extensions would agree.
Writing their generators as $z_m,z_n$, an isomorphism
conjugates the translation groups, so
$z_m=a z_n+b$ with $a\in\mathbf F_p^\times$ and $b\in K$.
For example, applying a generator of the translation
group shows that $z_m-a z_n$ is invariant, hence lies
in $K$.  It follows that
\[
 x^m-a x^n=b^p-b.
\]
Any finite pole of $b$ would give a finite pole of the
right side, whereas the left side has none.  At infinity
the left side has pole order $\max(m,n)$, prime to $p$,
which is also impossible for $b^p-b$.
There are infinitely many eligible $m$, proving the claim.
\end{proof}

The classical polynomial description is Michel Raynaud's
added Remark~2.13 in SGA~1, Exposé~XIII, printed p.~394
\cite{c2arith:SGA1}; the Artin--Schreier sequence is
\cite[Section~59.63, Tag~0A3J]{Stacks}.
This explains why the unrestricted affine finiteness
condition cannot discard the characteristic restriction.

\subsection{From every smooth curve to every finite-type scheme}

\begin{proposition}[The curve-to-scheme implication]
\label{c2finite:curve-to-scheme}
Fix a field $k$.  Suppose every smooth algebraic curve
over $k$, without a properness restriction, has finitely
many isomorphism classes of finite étale covers of each
fixed degree.  Then every finite-type $k$-scheme has
the same property.
\end{proposition}

\begin{proof}
We give the group-theoretic step first.  Smallness passes
to an open subgroup: an index-$m$ subgroup of an index-$d$
open subgroup has index $dm$ in the original group.
It is also stable under extensions.  Indeed, suppose
\[
 1\longrightarrow N\longrightarrow H\longrightarrow Q
 \longrightarrow1
\]
is exact and $N,Q$ are small.  Fix a finite group $F$.
There are finitely many restrictions $r:N\to F$ of
homomorphisms $H\to F$.  For one that extends, fix an
extension $\phi_0$.  Every other extension $\phi$ gives
\[
 c(h)=\phi(h)\phi_0(h)^{-1}\in C_F(r(N)).
\]
Both homomorphisms induce the same conjugation on $r(N)$,
which proves the displayed inclusion.  The function
$c$ is constant on cosets of $N$ and satisfies
\[
 c(hh')=c(h)\,\phi_0(h)c(h')\phi_0(h)^{-1}.
\]
The conjugation action on $C_F(r(N))$ factors through
$Q$, since $r(N)$ centralizes its centralizer.  Therefore
$c$ is encoded by a continuous homomorphism from $Q$
to the finite group
$C_F(r(N))\rtimes\operatorname{Aut}(C_F(r(N)))$
with fixed second component.  There are finitely many
such maps and hence finitely many extensions of each
$r$.  This proves smallness of $H$.
If an open subgroup of $H$ is small, its normal core
is small and has finite index; the extension argument
with the finite quotient then proves that $H$ is small.
This supplies finite-index invariance in both directions.
The extension lemma is Harada--Hiranouchi's Lemma~2.7,
whose proof credits Makoto Matsumoto
\cite[pp.~4--5]{c2finite:HaradaHiranouchi}; the cocycle
calculation above records its complete application here.

The hypothesis fails in positive characteristic by
Proposition~\ref{c2finite:affine-as}.  Thus $\operatorname{char}k=0$.
For a finite separable extension $L/k$, the cover
$\mathbf A^1_L\to\mathbf A^1_k$ is connected, finite
étale, and has degree $[L:k]$.  Its restriction to zero
recovers $\operatorname{Spec}L$.  The hypothesis therefore
gives finitely many separable field extensions of each
degree up to $k$-isomorphism.  These correspond to conjugacy
classes of open subgroups of $G_k$.  An index-$n$
subgroup has at most $n$ conjugates, so $G_k$ is small.

For a connected locally Noetherian scheme, degree-$n$
finite étale covers correspond to continuous actions
of its fundamental group on an $n$-element set, modulo
conjugacy.  Smallness thus gives finitely many such
covers.  Conversely, the connected covers count
conjugacy classes of open subgroups, each of which is
finite, so finiteness for all degrees gives smallness.

Let now $X$ be geometrically connected of finite type
over $k$.  It is quasi-compact and quasi-separated.
The geometric and arithmetic sequence is exact:
\[
 1\longrightarrow\pi_1(X_{\overline{k}})
 \longrightarrow\pi_1(X)\longrightarrow G_k
 \longrightarrow1
\]
\cite[Lemma~58.14.3, Tag~0BTX]{Stacks}.
Michèle Raynaud's finite-presentation theorem applies
to every connected finite-type scheme over an
algebraically closed field of characteristic zero,
including nonnormal and nonseparated schemes
\cite[Exposé~II, Theorem~2.3.1, p.~27;
proof pp.~27--30]{c2finite:SGA7}.
Hence $\pi_1(X_{\overline{k}})$ is topologically finitely
generated and small.  The extension step proves
smallness of $\pi_1(X)$ and the desired finiteness.

If $X$ is merely connected, the Noetherian scheme
$X_{\overline{k}}$ has finitely many clopen connected
components.  Their decomposition descends to a finite
extension $L/k$: the finite étale clopen immersions and
the decomposition isomorphism descend along the affine
limit of finite field extensions
\cite[Lemma~58.14.1, Tag~0BTV]{Stacks}.
After one common finite extension, each descended
component $Y\subset X_L$ is geometrically connected.
The characteristic-zero extension $L/k$ is separable.
Thus $Y\to X$ is finite étale, and its nonempty image
is clopen, so it is surjective.  The open subgroup
$G_L\subset G_k$ is small.  The geometrically connected
case over $L$ makes $\pi_1(Y)$ small; it is an open
subgroup of $\pi_1(X)$, so finite-index invariance
finishes the connected case.

Finally, a finite-type scheme has only finitely many
connected components.  A cover is determined by its
restrictions to them.  For any prescribed finite degree
on each component there are finitely many choices;
if total degree is used, there are also only finitely
many degree distributions.  This proves the assertion
without normality, separatedness, or properness of $X$.
\end{proof}

The fieldwise question is stated by Grothendieck in
cote~29, scan~58, his p.~VI, archive foliation~57, lines~18--21 \cite{GrothCote29}.
The smooth-curve premise includes the affine line.
The proof does not replace it by a premise about proper
curves alone.  The arithmetic and positive-characteristic
steps are both necessary for this precise formulation.

\subsection{Prime-to-characteristic groups and the product map}

Let $p$ denote the characteristic exponent of a field:
$p=1$ in characteristic zero and $p=\operatorname{char}k$
otherwise.  The group $\pi_1^{(p')}$ is the maximal
quotient whose finite quotients have order prime to $p$.
Fundamental groups are taken at compatible geometric
points in the relevant connected component.

\begin{proposition}[Geometric prime-to-characteristic generation]
\label{c2finite:prime-generation}
For an algebraic scheme $X$ over an algebraically closed
field of characteristic exponent $p$, each pointed
group $\pi_1^{(p')}(X)$ is topologically finitely generated.
\end{proposition}

\begin{proof}
Orgogozo's Theorem~4.11 proves the stronger finite-presentation
assertion for algebraic schemes over a separably closed
field \cite[p.~143]{c2finite:Orgogozo}.  Applying it to
the component containing the base point gives a finite
presentation and hence a finite set of topological generators.
\end{proof}

\begin{proposition}[Finite presentation without resolution]
\label{c2finite:prime-presentation}
Let $k$ be algebraically closed of characteristic $p>0$
and let $X$ be connected and of finite type over $k$.
Then $\pi_1^{(p')}(X)$ is topologically finitely presented.
No resolution-of-singularities hypothesis is imposed.
\end{proposition}

\begin{proof}
These are exactly the hypotheses of Orgogozo's
Theorem~4.11 \cite[p.~143]{c2finite:Orgogozo}.
Its proof uses alterations and effective descent, then
Lefschetz and Michèle Raynaud's surface theorem.
The corrected base-change calculation in the 2007
erratum applies to its input Theorem~2.2
\cite[\S1, p.~1]{c2finite:OrgogozoErratum}.
It introduces no resolution hypothesis into Theorem~4.11.
\end{proof}

\begin{proposition}[Prime-to-characteristic product]
\label{c2finite:prime-product}
If $X,Y$ are connected finite-type schemes over an
algebraically closed field $k$ of characteristic
exponent $p$, the natural map is an isomorphism:
\[
 \pi_1^{(p')}(X\times_kY,(x,y))
 \xrightarrow{\ \sim\ }
 \pi_1^{(p')}(X,x)\times\pi_1^{(p')}(Y,y).
\]
\end{proposition}

\begin{proof}
Orgogozo's Proposition~4.7 states this for a separably
closed field and rational base points
\cite[pp.~140--142]{c2finite:Orgogozo}.
Our nonempty finite-type schemes have rational points.
Apply that proposition there and transport base points
by étale paths.  This conjugates the maps and preserves
the isomorphism assertion.
\end{proof}

\begin{proposition}[Surjectivity of the full product map]
\label{c2finite:full-product-surjective}
For connected finite-type schemes $X,Y$ over an
algebraically closed field $k$, the natural map
\[
 q:\pi_1(X\times_kY,(x,y))\longrightarrow
 \pi_1(X,x)\times\pi_1(Y,y)
\]
of full étale fundamental groups is surjective.
\end{proposition}

\begin{proof}
It suffices to choose rational base points $x,y$,
since a change of geometric base points conjugates
the maps.  Connected schemes over an algebraically
closed field are geometrically connected
\cite[Lemma~33.7.6, Tag~0363]{Stacks}, so $X\times_kY$
is connected.  One can see the last assertion from
the projection to $Y$, which is open and surjective
with connected geometric fibers: a clopen decomposition
of its source would give a clopen decomposition of $Y$.

Define $i_X(u)=(u,y)$ and $i_Y(v)=(x,v)$.
Functoriality of the fundamental group
\cite[Theorem~58.6.2, Tag~0BND]{Stacks} gives
\[
 q\,i_{X,*}(g)=(g,1),\qquad
 q\,i_{Y,*}(h)=(1,h),
\]
because each cross-composite factors through
$\operatorname{Spec}k$, whose fundamental group is trivial.
It follows that
$q(i_{X,*}(g)i_{Y,*}(h))=(g,h)$ for every $(g,h)$.
This proves surjectivity, without assuming that the
two lifted subgroups commute.
\end{proof}

Grothendieck states this full-group surjectivity in
cote~29, scan~65, lines~4--5; the
prime-to-characteristic isomorphism is separately
stated on scan~63 \cite{GrothCote29}.

\begin{proposition}[A mixed Artin--Schreier counterexample]
\label{c2finite:mixed-as-product}
Over an algebraically closed field of characteristic
$p>0$, the torsor
\[
 z^p-z=xy
\]
on $\mathbf A^1_k\times_k\mathbf A^1_k$ disproves
the full étale product formula.  It does not disprove
the prime-to-$p$ product formula.
\end{proposition}

\begin{proof}
The algebra $k[x,y,z]/(z^p-z-xy)$ is free of rank $p$
over $k[x,y]$, and its defining derivative with respect
to $z$ is $-1$.  Translation by $\mathbf F_p$ gives
a finite étale $\mathbf F_p$-torsor.
It is nontrivial.  Otherwise it would have a section,
hence a polynomial $h\in k[x,y]$ satisfying
$h^p-h=xy$.  If $h$ has positive degree $r$ in $x$,
the left side has degree $pr>1$ in $x$: its leading
coefficient cannot cancel in the domain $k[y]$.
If $r=0$, the left side is independent of $x$.
Both cases contradict the equation.

The torsor thus gives a nonzero continuous character
\[
 \chi:\pi_1(\mathbf A^2_k,(0,0))\longrightarrow\mathbf F_p
\]
by the Galois correspondence and Artin--Schreier
theory \cite[Tags~0BND and~0A3J]{Stacks}.
Its restriction to either coordinate axis is zero,
since there its equation is $z^p-z=0$ and the torsor
is split.  If the full product map were an isomorphism,
$\chi$ would be a character of the product.  A character
of a product with values in the abelian group
$\mathbf F_p$ is the sum of its two factor restrictions.
Those restrictions vanish, giving the contradiction
$\chi=0$.

This character has order $p$, so it does not factor
through a prime-to-$p$ group.  The prime-to-$p$
formula holds by Proposition~\ref{c2finite:prime-product}.
\end{proof}

Scholze--Weinstein describe the full product failure
and its Artin--Schreier mechanism in
\cite[Example~16.1.1, pp.~140--141]{c2finite:ScholzeWeinstein}.
The explicit mixed polynomial makes the two trivial
axis restrictions and the nontrivial global torsor
visible in the same calculation.

\subsection{Rational pointing and intrinsic finite permutation models}

\begin{theorem}[Rational pointing and Nori's fundamental group scheme]
\label{c6nori:rational-pointing}
Let \(k\) be a perfect field and let \(S\) be a connected reduced
scheme of finite type over \(k\), with \(a\in S(k)\).
For a finite \(k\)-group scheme \(G\), let \(\mathcal T_a(G)\)
be the set of isomorphism classes of right fppf \(G\)-torsors
\(P\to S\) equipped with a point \(p\in P(k)\) above \(a\).
Isomorphisms are \(G\)-equivariant and preserve \(p\).
There is a canonical natural bijection
\[
 \operatorname{Hom}_k(\pi^{\mathrm N}(S,a),G)
                    \simeq \mathcal T_a(G).
\]
In particular, the profinite \(k\)-group scheme characterized by
this property is Nori's fundamental group scheme.

Replacing the rational point \(p\) by a geometric point above
the same \(a\) changes the pointed torsor functor in general,
even for a proper nonnormal \(S\).  For algebraically closed
\(k\), the two pointing conventions agree.
\end{theorem}

\begin{proof}
Since \(k\) is perfect, the reduced finite-type scheme \(S\)
is geometrically reduced.  The geometric connected components
of \(S\) form a finite Galois set.  That action is transitive:
a proper union of its orbits would descend to a nonempty proper
open and closed subscheme of \(S\).  The component containing
the geometric image of the rational point \(a\) is fixed by
the Galois group.  Thus there is only one component, and \(S\)
is geometrically connected.

Borne--Vistoli's existence theorem therefore gives the profinite
fundamental gerbe \(\Pi_{S/k}\).  Its precise hypotheses are
geometric connectedness and geometric reducedness; properness
is not required here
\cite[Proposition~5.5(b), Theorem~5.7 and Corollary~5.8,
arXiv version~5, pp.~9--13]{C6BorneVistoli2015}.
The image \(\xi\) of \(a\) is a rational object of this gerbe.
Put \(\pi=\operatorname{Aut}_k(\xi)\).  Neutralization at
\(\xi\) identifies \(\Pi_{S/k}\) with \(B\pi\), with its
specified trivial object over \(\operatorname{Spec}k\).

A right \(G\)-torsor on \(S\) is a morphism \(S\to BG\).
A rational point above \(a\) is exactly a trivialization of
its pullback along \(a\): the point \(p\) gives the isomorphism
\(G\to P_a\), \(g\mapsto pg\).  The universal property of
\(\Pi_{S/k}\) identifies such pointed morphisms with pointed
morphisms \(B\pi\to BG\).  Descent along the trivial object
\(\operatorname{Spec}k\to B\pi\) identifies the latter with
actions of \(\pi\) on the trivial right \(G\)-torsor that
commute with its right action.  Such an action is exactly left
multiplication through a homomorphism \(\pi\to G\).
An isomorphism compatible with the specified trivialization
is the identity on the trivial torsor, so the resulting set is
the set of actual homomorphisms, without a conjugacy quotient.
The correspondence commutes with homomorphisms of finite
\(k\)-group schemes.  Borne--Vistoli identify this neutral
group with Nori's group by precisely this pointed universal
property \cite[Remark~5.15, arXiv version~5, p.~14]{C6BorneVistoli2015}.
Uniqueness for the pro-represented functor makes the
identification canonical.

For an explicit proper nonnormal example, work over
\(k=\mathbf F_3\) and take
\[
 S=V\bigl(Y^2Z-X^2(X+Z)\bigr)\subset\mathbf P^2_k,
                  \qquad a=[0:1:0].
\]
On \(Z=1\), the equation is \(y^2=x^2(x+1)\).
The rational function \(x+1\) is not a square over
\(\overline k(x)\), because its order at \(x=-1\) is odd.
Thus the affine equation is geometrically irreducible.
The homogeneous equation is not divisible by \(Z\), so its
projective closure has no additional component at infinity.
Consequently \(S\) is geometrically integral, connected and
proper.  Its point \((0,0)\) is singular: both first derivatives
vanish there, and its quadratic part \(y^2-x^2\) has distinct
linear factors.  A normal Noetherian local domain of dimension
one is regular, so this singular point proves that \(S\) is
nonnormal.  At \(a\), the derivative of the homogeneous
equation with respect to \(Z\) equals \(1\), so \(a\) is
smooth and rational.

The projection
\[
 P=S\times_{\mathbf F_3}\mathbf F_9\longrightarrow S
\]
is a torsor under the constant group scheme \(\mathbf Z/2\),
with action induced by the nontrivial automorphism of
\(\mathbf F_9/\mathbf F_3\).  The fiber \(P_a\) is
\(\operatorname{Spec}\mathbf F_9\).  It has a geometric
point, but it has no \(\mathbf F_3\)-point: a unital
\(\mathbf F_3\)-algebra map \(\mathbf F_9\to\mathbf F_3\)
would be an impossible field embedding.  Hence this
geometrically pointed torsor is absent from the rationally
pointed functor.  This proves the claimed difference with
all the stated geometric hypotheses.

Finally, suppose that \(k\) is algebraically closed.
The fiber of a finite torsor above \(a\) is a finite
\(k\)-scheme.  Every map from its coordinate algebra to
an algebraically closed extension field factors through
a residue field finite over \(k\), hence through \(k\)
itself.  This factorization is unique.  Thus its geometric
points and its \(k\)-points define the same pointing
condition, naturally and compatibly with isomorphisms.
\end{proof}

\begin{lemma}[Intrinsic linear images give finitely many permutation models]
\label{c6perm:intrinsic-models}
Fix a prime \(p\) and a profinite group \(\Lambda\).  Suppose
that a constant \(a\) satisfies
\[
 \bigl|\operatorname{Hom}_{\mathrm{cont}}
       (\Lambda,\operatorname{GL}_D(\mathbf F_p))\bigr|
                  \le p^{aD^2}\qquad(D\ge1).
\]
For \(N\ge2\) and \(D\ge1\), let \(\mathcal T_{N,D}\)
be the isomorphism classes of transitive continuous
\(N\)-element \(\Lambda\)-sets whose permutation image
has a faithful \(\mathbf F_p\)-representation of dimension
at most \(D\).  Then
\[
 \log\max(1,|\mathcal T_{N,D}|)
 \le \frac{2(\log p)^2}{\log2}D^4
                         +(a+2)(\log p)D^2.
\]
There is a fixed finite collection of groups with faithful
embeddings both into \(S_N\) and into
\(\operatorname{GL}_D(\mathbf F_p)\) that contains all these
permutation images, up to permutation conjugacy.  The logarithm
of the maximum of one and the number of models is at most
\[
 \frac{2(\log p)^2}{\log2}D^4+2(\log p)D^2.
\]
In particular, if positive integers \(D_N\) satisfy
\(D_N^4\le BN\log(N+1)\), then both the logarithmic number
of models and their matrix costs \(D_N^2\log p\) are bounded
by \(B'N\log(N+1)\), for a constant \(B'\) depending only
on \(p\) and \(B\).
\end{lemma}

The argument combines Lagrange's subgroup-index formula with the
coset description of transitive actions
\cite[Theorem~1.26, Propositions~4.7 and~4.9]{C6MilneGroupTheory2025}.
The following enumeration gives the explicit fourth-power bound.

\begin{proof}
Put \(H=\operatorname{GL}_D(\mathbf F_p)\), \(h=|H|\),
and \(d=\lceil\log_2\max(2,h)\rceil\).
Every subgroup of \(H\) has a generating tuple of length
at most \(d\).  Indeed, adjoining an element outside the
subgroup already generated multiplies its order by at least
two.  Padding by identities gives a tuple of length exactly
\(d\).  Hence \(H\) has at most \(h^d\) subgroups, and
each such subgroup has at most \(h^d\) subgroups of its own.

List all pairs \((P,J)\) with
\[
 P\le H,\qquad J\le P,\qquad [P:J]=N,
              \qquad \bigcap_{g\in P}gJg^{-1}=1.
\]
For each pair choose a numbering of \(P/J\).  Its coset
action gives a faithful embedding \(P\hookrightarrow S_N\),
and its inclusion in \(H\) is the second faithful embedding.
There are at most \(h^{2d}\) models.

Given an action in \(\mathcal T_{N,D}\), let \(P_0\) be
its actual permutation image and \(J_0\) a point stabilizer.
Choose any faithful representation of \(P_0\) of dimension
at most \(D\), and add a trivial summand to make its dimension
\(D\).  The images of \(P_0\) and \(J_0\) give a pair
\((P,J)\) in the list.  The original action is the coset
action for the resulting homomorphism \(\Lambda\to P\).
Thus the disjoint union of the sets
\(\operatorname{Hom}_{\mathrm{cont}}(\Lambda,P)\), over
the listed pairs, covers all the relevant transitive actions
after passing to permutation isomorphism classes.  Each set
has at most \(p^{aD^2}\) elements, because its inclusion in
\(\operatorname{Hom}_{\mathrm{cont}}(\Lambda,H)\) is
injective.  The choices of a representation or a point
stabilizer require no additional counting factor.

If \(h=1\), there is no pair with \(N\ge2\).
Otherwise \(d\le1+(\log h)/\log2\) and
\(\log h\le D^2\log p\), whence
\[
 2d\log h
 \le \frac{2}{\log2}(\log h)^2+2\log h
 \le \frac{2(\log p)^2}{\log2}D^4+2(\log p)D^2.
\]
Multiplication by \(p^{aD^2}\) proves the asserted action
count.  Finally \(D_N^2\le D_N^4\), so the two model budgets
follow from the stated fourth-power bound.
\end{proof}

\begin{remark}[A conjugation-core display in Milne]
\label{c6finding:milne-core}
In \cite[Lemma~4.10, p.~61]{C6MilneGroupTheory2025}, version~4.01,
the normality calculation for \(N_0=\bigcap_{g\in G}gHg^{-1}\)
prints \(N_0\) inside the middle intersection. The reindexing
argument requires \(H\) there:
\[
 g_1N_0g_1^{-1}
 =\bigcap_{g\in G}(g_1g)H(g_1g)^{-1}=N_0.
\]
Conjugation distributes over intersections, and multiplication
by \(g_1\) permutes \(G\). This proves normality without
presupposing it. The lemma and its subsequent maximality proof
remain valid. No wider defect is asserted.
\end{remark}

\paragraph{Sources.}
The fundamental-gerbe theorem and its method are due to Borne and Vistoli;
the pointing convention is Nori's.

\subsection{Wild divisorial ramification and exact reconstruction scopes}

\begin{example}[Arbitrarily small normalized excess with inseparable residue]
\label{c6ram:small-excess}
Let \(k\) be algebraically closed of characteristic \(p>0\).
For every \(q=p^r>1\), there is a finite Galois extension of
two-variable rational function fields over \(k\) and a divisorial
valuation with
\[
 e=q(q-1),\qquad f_{\mathrm{ins}}=q,\qquad f_{\mathrm{sep}}=1,
 \qquad \delta=q^2+q-3.
\]
Consequently
\[
                  \frac{\delta-e+1}{e}=\frac2q\longrightarrow0.
\]
Thus inseparability of the residue extension does not impose a
positive uniform lower bound on this normalized excess. This
assertion concerns valuations of rational surface fields; it does
not assert the existence of a quasi-étale cover of a prescribed
contracted surface.
\end{example}

\begin{proof}
Start with \(K=k(u,v)\), acted on by
\[
 G=\mathbb F_q^2\rtimes\mathbb F_q^\times,
 \qquad (u,v)\longmapsto(\lambda u+a,\lambda v+b).
\]
Put
\[
 U=u^q-u,\quad V=v^q-v,\quad X=U/V,
 \quad s=1/V,\quad Y=s^{q-1}.
\]
The \(q^2\) translations fix \(k(U,V)=k(X,s)\).
The two monic equations defining \(u,v\) show that the extension
has degree at most \(q^2\), and the distinct translations show
that it has exactly that degree. The scalar action multiplies
\(U,V\) by \(\lambda\), and its fixed field is
\(F=k(X,Y)\), since \(s^{q-1}=Y\). The degree is
\(q^2(q-1)\), so \(K/F\) is Galois with group \(G\).
Both fields are rational of transcendence degree two.

At the generic point of the line at infinity of
\(\mathbb P^2_{u,v}\), write
\[
 t=1/v,\qquad x=u/v,\qquad h=x^q-xt^{q-1}.
\]
The valuation ring is \(B=k[x,t]_{(t)}\), and
\[
 X=\frac{h}{1-t^{q-1}},\qquad
 s=\frac{t^q}{1-t^{q-1}},\qquad Y=s^{q-1}.
\]
We compute through the following finite extensions of DVRs:
\[
 A_0=k[X,Y]_{(Y)}\subset
 A_1=k[X,s]_{(s)}\subset
 A_2=k[h,t]_{(t)}\subset B.
\]
For \(A_1/A_0\), the equation \(s^{q-1}-Y=0\) is
Eisenstein. The degree and ramification index are \(q-1\),
the residue field is unchanged, and the different exponent is
\(q-2\). This includes \(q=2\), when this step is the
identity extension and its different exponent is zero.

For \(A_2/A_1\), the equation is
\[
                         t^q+s t^{q-1}-s=0.
\]
It is Eisenstein at \(s\). The quotient \(A_1[t]\) is
local with maximal ideal \((t)\), because its reduction is
\(k(X)[t]/(t^q)\) and
\(s=t^q/(1-t^{q-1})\). It is therefore a DVR. The formula
\(h=X(1-t^{q-1})\) identifies this DVR with \(A_2\):
every polynomial in \(h,t\) not divisible by \(t\) has
nonzero residue and is already a unit, and the displayed
formulas give the converse inclusion. The ramification index
is \(q\), the residue field is unchanged, and the derivative
\(-s t^{q-2}\) has valuation \(2q-2\).

For \(B/A_2\), the equation is
\[
                         x^q-t^{q-1}x-h=0.
\]
Its reduction \(x^q-h\) is irreducible over \(k(h)\),
of purely inseparable degree \(q\). The monic quotient is
a domain, is finite free over \(A_2\), and is local with
maximal ideal \((t)\). It is again a DVR, and identifies
with \(B\). Here \(e=1\), the residue extension is purely
inseparable of degree \(q\), and the derivative
\(-t^{q-1}\) has valuation \(q-1\). Each finite DVR is
the full integral closure of the preceding one: it is normal
and has the required fraction field. This also proves uniqueness
of the extended valuation.

The different of each monogenic extension is generated by the
derivative \cite[Tag 0BWI]{Stacks}. For completeness, the tower
law here follows directly from trace duality. For finite
extensions of DVRs \(A\subset B\subset C\) with separable
fraction fields, the adjunction
\[
 \operatorname{Hom}_A(C,A)
 \simeq
 \operatorname{Hom}_B(C,\operatorname{Hom}_A(B,A))
\]
identifies trace pairings through the transitivity of field
traces. Since the trace-dual fractional ideal of \(B/A\)
is principal, it follows that
\[
 \mathfrak D_{C/A}^{-1}
  =\mathfrak D_{C/B}^{-1}
       (\mathfrak D_{B/A}^{-1}C),
 \qquad
 \mathfrak D_{C/A}
  =\mathfrak D_{C/B}(\mathfrak D_{B/A}C).
\]
Thus the different exponent in the final valuation is
\[
 \delta=(q-1)+(2q-2)+q(q-2)=q^2+q-3.
\]
Multiplication of the ramification and residue degrees gives
\(e=q(q-1)\) and \(f_{\mathrm{ins}}=q\). Finally
\(\delta-e+1=2(q-1)\), which proves the asserted ratio.
\end{proof}

\begin{example}[A rational exceptional tail can remain wildly ramified]
\label{c6ram:rational-tail}
Over an algebraically closed field \(k\) of characteristic two,
there are a smooth purely inseparable normalization of a smooth
surface and a rational exceptional curve on its blowup such that
a pulled-back finite étale cover remains wildly ramified at that
curve. Rationality of an exceptional tail alone therefore does
not permit filling in that tail by an étale cover.
\end{example}

\begin{proof}
Take \(Y=\operatorname{Spec}k[x,t]\), with \(C=(t=0)\),
and adjoin \(z\) with \(z^2=t+x^3\). The extension has
degree two: the derivative with respect to \(t\) shows that
\(t+x^3\) is not a square in \(k(x,t)\). Its normalization
is the smooth affine plane
\[
                   Y'=\operatorname{Spec}k[x,z],
                   \qquad t=z^2+x^3.
\]
Indeed this polynomial ring is finite over \(k[x,t]\),
normal, and has the required fraction field.

Blow up the origin, and use the chart \(z=xv\). The
exceptional divisor \(R\) is \(x=0\), and
\[
                            t=x^2(v^2+x).
\]
Globally \(R\simeq\mathbb P^1_k\). The strict transform
of \(C\) has equation \(v^2+x=0\), so it does not contain
the generic point of \(R\).

On \(Y\setminus C\), take the Artin--Schreier cover
\[
                              u^2+u=1/t.
\]
The derivative is one, so this is finite étale, as in the
Artin--Schreier construction \cite[Tag 0A3J]{Stacks}. It is
connected: a negative valuation of \(b^2+b\) has even
order, whereas \(1/t\) has valuation \(-1\) at \(t=0\).
After pullback, put \(u'=u+1/(xv)\). In characteristic two,
\[
 \begin{split}
 (u')^2+u'
 &=\frac{1}{x^2(v^2+x)}+\frac{1}{x^2v^2}+\frac1{xv}\\
 &=\frac{1+v^3+xv}{xv^2(v^2+x)}.
 \end{split}
\]
At the generic point of \(R\), this has a simple pole, with
nonzero leading coefficient \((1+v^3)/v^4\) in \(k(v)\).
In particular the pulled-back equation is still irreducible.
For an extension valuation \(w\), normalized to take integral
values, let \(e=w(x)\). The equation forces
\(w(u')<0\) and \(2w(u')=-e\). Hence \(e\) is even,
and the degree-two extension forces \(e=2\). The ramification
is wild. Further blowups preserve this divisorial valuation at
the generic point of the strict transform of \(R\).

This example has an affine boundary curve, and establishes the
failure of the stated local filling-in inference. It does not
assert a counterexample to a finite-generation theorem for the
punctured spectrum of a contracted proper curve.
\end{proof}

\paragraph{Subordination and its local version.}
We make the categories in the next two statements explicit.
Let \(\mathscr R\) be a stack of multigaloisian categories
on the étale site of \(S\), with terminal objects \(e_U\),
and let \(r\) be a cartesian realization in schemes over the
respective bases. Its realization axioms R1--R4 mean that
\(r\) preserves finite sums and equivalence-relation quotients,
identifies subobjects with open-and-closed parts, makes covering
families of such parts effective for descent, and realizes the
degree-stratum decompositions as coverings. No preservation of
the terminal object is included in these four axioms.

An object \(X\in\mathscr R_U\) is \emph{subordinate} to
\(P\in\mathscr R_U\) if \(X\times P\to P\) is constant
on each degree stratum of \(P\). It is \emph{locally
subordinate} if this holds after an étale covering of \(U\).
Let \(\varphi:C\to\mathscr R\) be cartesian, fully
faithful and locally filtering, with \(\varphi(M)\to e_U\)
epimorphic for every \(M\in C_U\). The generating condition
is that every object becomes subordinate to some \(\varphi(M)\)
locally on its base. An admissible sieve \(C_0\subset C\)
is closed under precomposition and locally nonempty on the base.
Put \(s=r\varphi\), and let \(\mathcal E_M\) be the
category of finite étale covers of \(s(M)\).

Denote the sources obtained by requiring subordination to every
test object of \(C_0\) by \(\mathscr R_S^{C_0,\mathrm{str}}\),
and by requiring local subordination by
\(\mathscr R_S^{C_0,\mathrm{loc}}\). In either case the
realized pullbacks define the corresponding functor
\[
 \alpha:\mathscr R_S^{C_0,*}\longrightarrow
                  \operatorname{Cart}(C_0,\mathcal E),
 \qquad
 X\longmapsto
 \bigl(M\longmapsto r(X_U\times\varphi(M))/s(M)\bigr).
\]
Here \(*\) is \(\mathrm{str}\) or \(\mathrm{loc}\).

\begin{proposition}[The finite-field example distinguishes the two sources]
\label{c6sieve:subordination-scope}
There is a realization with \(r(e_S)=S\), all realizations
finite over their bases, and all the stated generating and
filtering properties, for which \(\alpha\) is not essentially
surjective for the strict source. For the very same data, the
functor for the locally subordinate source is an equivalence.
Thus this example refutes the strict-source assertion, and does
not refute its locally subordinate version.
\end{proposition}

\begin{proof}
Let \(S=\operatorname{Spec}\mathbb F_3\), set
\(\mathscr R_U=\operatorname{FinEt}(U)\), and use the
identity realization. Let \(C_U\) contain just the terminal
cover \(U\to U\), and set \(C_0=C\).
Finite étale covers form a stack and are étale-locally constant
finite sheaves \cite[Tags 0BLY and 03RV]{Stacks}. Finite sums,
quotients and subobjects can consequently be checked on finite
sets after an étale covering. This verifies R1 and R2; gluing
over clopen parts verifies R3, and the locally constant degree
function verifies R4. Each fiber of \(C\) is terminal, so
the filtering requirements hold, and local triviality verifies
the generating condition. The morphism
\(\varphi(M)\to e_U\) is always an isomorphism.

Evaluation at the terminal base object gives an equivalence
\[
 \operatorname{Cart}(C,\mathcal E)
                   \simeq\operatorname{FinEt}(S).
\]
Indeed cartesianness identifies every value with the pullback of
the value at \(S\), and the same assertion holds for morphisms.
For the strict source, testing at \(e_S\) requires a constant
cover of the connected scheme \(S\), and this is sufficient
after every base change. Thus \(\alpha\) is the inclusion
of constant finite covers into all finite étale covers. The
connected degree-two cover
\[
 \operatorname{Spec}\bigl(\mathbb F_3[T]/(T^2+1)\bigr)
                  =\operatorname{Spec}\mathbb F_9
                  \longrightarrow S
\]
is absent from its image. The polynomial has no root in
\(\mathbb F_3\) and is separable, proving both assertions.

For the local source, every finite étale cover becomes constant
after an étale covering of its base. Consequently
\(\mathscr R_S^{C,\mathrm{loc}}=\operatorname{FinEt}(S)\),
and under the evaluation equivalence \(\alpha\) is the
identity functor. In particular the displayed degree-two cover
belongs to this source. Even for the strict source, that cover
is trivialized by restriction to the sieve generated by
\(\operatorname{Spec}\mathbb F_9\); its obstruction concerns
the fixed sieve \(C\).
\end{proof}

\paragraph{Grothendieck's formulation.}
The handwritten source distinguishes subordination from local
subordination in cote 29, scan 193, and Theorem 1 on scan 195
expressly uses étale localization of the base. Scan 203 inserts
local subordination in the definition of \(C_X\); the later
occurrence in the definition of \(\mathscr R_S^{C_0}\) is
overwritten and has an uncertain cancellation. Scan 204 proposes
the equivalence for fully faithful, locally filtering \(C\).
These are working manuscript formulations
\cite[scans 193, 195, 203--204; archive pages 192, 194,
202--203]{GrothCote29}.
The counterexample of Proposition~\ref{c6sieve:subordination-scope}
therefore concerns the strict formulation only.

\begin{proposition}[An obstruction surviving every admissible refinement]
\label{c6sieve:geometric-obstruction}
With R1--R4 as stated above and without the additional requirement
\(r(e_S)=S\), reconstruction from cartesian finite étale covers
can fail after every admissible sieve refinement. This failure
holds for both the strict and locally subordinate sources.
\end{proposition}

\begin{proof}
Set \(S=\operatorname{Spec}\mathbb C\),
\(T=\mathbb G_{m,\mathbb C}\), and again take the stack
\(\mathscr R_U=\operatorname{FinEt}(U)\) and its fiberwise
terminal full subcategory \(C\). Now define
\[
                        r(A)=A\times_S T.
\]
Every étale \(S\)-scheme is a disjoint union of copies of
\(S\). Since \(T\) is connected, the clopen parts of
\(A\times_ST\) are exactly the unions corresponding to the
clopen parts of \(A\); hence R2 holds. The other axioms can
be checked componentwise on finite sets: the product with
\(T\) preserves finite disjoint unions and the quotient of
each finite equivalence relation, clopen gluing is effective,
and the degree strata cover the realization. This proves R1,
R3 and R4. Cartesianness, full faithfulness, local filtering,
generation and \(\varphi(M)\to e_U\) being an isomorphism
hold just as before.

Every admissible sieve is the whole \(C\). In fact local
nonemptiness supplies an object over a nonempty étale
\(U\to S\). Such a \(U\) has an \(S\)-section, so closure
under precomposition puts \(e_S\) in the sieve. All objects
of \(C\) are its pullbacks, and also lie in the sieve.
The strict and local sources over \(S\) both equal
\(\operatorname{FinSet}\), while evaluation identifies
the target with \(\operatorname{FinEt}(T)\). The functor
is therefore
\[
 \operatorname{FinSet}\longrightarrow\operatorname{FinEt}(T),
                 \qquad A\longmapsto A\times T.
\]
Its image consists of constant finite covers. The cover
\[
            \mathbb G_m\longrightarrow\mathbb G_m,
                         \qquad z\longmapsto z^2,
\]
is finite free of degree two and étale, since \(2z\) is a
unit; this is also the elementary Kummer construction
\cite[Tag 03PK]{Stacks}. Its source is integral, hence connected,
so it is not constant of degree two. It is not in the essential
image, and there is no smaller admissible sieve on which the
obstruction can disappear.

Here \(r(e_S)=T\), and adjoining \(r(e_S)=S\) as a new
axiom excludes this example. The written realization axioms do
not contain that new axiom. The construction from an arbitrary
scheme with finite group action on scan 196 likewise allows
the realization of the final object to be its quotient
\cite[scan 196, Proposition 4; archive page 195]{GrothCote29}.
\end{proof}

\subsection{Finite-level descent, degree axioms and wild reduction}

\begin{example}[Common refinements do not equalize monodromy]
\label{c6cat:common-refinement}
In the reconstruction setup of
Proposition~\ref{c6sieve:subordination-scope}, suppose that local filtering
requires common refinements, but does not require the equalization of
parallel arrows. Even when all realizations are finite, a cartesian
section whose values are piecewise constant need not belong to the image
of \(\alpha\), and the obstruction can persist after every admissible
sieve refinement. It occurs with both the strict and the locally
subordinate source.
\end{example}

\begin{proof}
Let \(S=\operatorname{Spec}\mathbb C\), let \(H=C_2\), and set
\[
 \mathscr R_S=\operatorname{FinSet}\times\operatorname{Fin}(H\text{-sets}),
 \qquad r(A,B)=A\amalg(B/H).
\]
The realization is the finite reduced scheme on the indicated set.
Over an étale \(S\)-scheme use these categories componentwise. Since
such a scheme is a disjoint union of points, this defines a stack.
Finite sums and finite equivalence-relation quotients are preserved
by \(r\), because passage to orbits preserves colimits. A subobject
is a subset in the first factor and an invariant subset in the second;
these correspond exactly to subsets of \(A\amalg B/H\). Thus R1
and R2 hold. Descent for coverings by these subsets is the direct
gluing of the corresponding sets with action, proving R3. For an
equivariant map the cardinality of a fiber is constant on every target
orbit; the resulting invariant degree strata and the ordinary degree
strata in the first factor give R4.

Put \(P=(\{*\},H)\), with the regular action in the second factor,
and take the full cartesian subcategory \(C\) on its base changes.
Its endomorphisms over \(S\) are the right translations of \(H\).
There is a common refinement of every pair of objects, whereas distinct
parallel automorphisms cannot be equalized by precomposition: every
available arrow is invertible. This verifies precisely the stated
filtering convention, and not cofilteredness in the stronger sense.

The map \(P\to e=(\{*\},\{*\}_{\rm triv})\) is epimorphic.
Every object \((A,B)\) becomes constant on degree strata over \(P\).
Indeed \(B\times H\to H\) is the trivial equivariant cover with
fiber the underlying set of \(B\), using
\[
                         [b,h]\longmapsto h^{-1}b.
\]
The first component is already the constant set \(A\); if its rank
differs from that in the second component, the two components are the
degree strata. Hence \(C\) is generating and the source is all of
\(\mathscr R_S\).

The realization \(r(P)\) has two points, on both of which every
endomorphism of \(P\) acts trivially. Cartesian sections over this
one-object group category therefore form
\[
 \operatorname{Cart}(C,\mathcal E)
    \simeq\operatorname{Fin}(H\text{-sets})
               \times\operatorname{Fin}(H\text{-sets}),
 \qquad \alpha(A,B)=(A_{\rm triv},B).
\]
The inverse-action convention in the second factor has no effect for
\(C_2\). A free two-element action in the first factor, together
with the empty second factor, is not in this image. Its underlying
cover is nonetheless constant on each of the two points.

Finally, an admissible sieve contains an object over a nonempty étale
base. That base has an \(S\)-section, so closure under precomposition
places \(P\) in the sieve and then places all of its base changes
there. The sieve is the whole category. Thus refinement cannot remove
the obstruction. Étale localization over the algebraically closed
point also does not enlarge the source. All realizations used above
are finite.
\end{proof}

\begin{example}[Finite levels do not glue over an infinite clopen covering]
\label{c6cat:finite-level-descent}
There is a quasi-compact Noetherian base \(S\) and an inverse system
\((Z_i,G_i)\) with admissible finite-group actions, connected
\(Z_i\) and \(Z_i/G_i\), surjective group transitions, and
\[
                       Z_i=Z_j/\ker(G_j\to G_i),
\]
for which étale stackification of the filtered finite-level realization
categories fails R3. The descent datum consists only of rank-two
objects on its covering pieces. The common quotient is not
quasi-compact.

Here the finite-level category over \(T\to S\) consists of
\(G_i\)-equivariant finite étale covers of \(Z_i\times_S T\)
which, étale-locally on \(T\), are constant on their clopen degree
strata; realization is passage to the finite-group quotient. This
specifies the construction whose descent is being tested.
\end{example}

\begin{proof}
Let \(k\) be algebraically closed and let
\(S=\operatorname{Spec}k[t]\). Form an infinite nodal chain \(B\)
of lines \(L_n\simeq\mathbb A^1_k\), indexed by \(\mathbb Z\),
by joining the point \(z=1\) of \(L_n\) to the point \(z=0\)
of \(L_{n+1}\). An explicit scheme construction uses the affine
node neighborhoods
\[
 U_n=\operatorname{Spec}\bigl(
       k[z,z^{-1}]\times_k k[w,(w-1)^{-1}]\bigr),
\]
where the maps to \(k\) evaluate at \(z=1\) and \(w=0\).
Glue the punctured right branch of \(U_n\) to the punctured left
branch of \(U_{n+1}\), preserving the component coordinate. The
overlap is \(\operatorname{Spec}k[z,z^{-1},(z-1)^{-1}]\);
nonadjacent neighborhoods have empty intersection, and the two
overlaps in one neighborhood are disjoint. The gluing conditions
therefore hold. The two branch neighborhoods of each component glue
to the whole line.

On each line put \(t=z(z-1)\). Its value is zero at each joined
point, and in every node ring it is the pair
\((z(z-1),w(w-1))\); hence these functions define \(B\to S\).
The scheme \(B\) is connected because the connected lines form a
chain. It is not quasi-compact: the displayed affine open cover has
no finite subcover. Over \(S^\times=D(t)\) there is a disjoint
decomposition
\[
 B^\times=\coprod_{n\in\mathbb Z}W_n,
 \qquad W_n\simeq\operatorname{Spec}k[z,z^{-1},(z-1)^{-1}].
\]
Each \(W_n\to S^\times\) is finite free and surjective of degree
two: its algebra is given by the monic equation \(z^2-z-t=0\),
and both \(z\) and \(z-1\) are units when \(t\) is. This
also holds in characteristic two.

Set \(G_i=(\mathbb Z/2)^i\) and \(Z_i=B\), with trivial action,
identity scheme transitions and coordinate projections on the groups.
Every orbit has an affine neighborhood. All quotients are \(B\),
and the required kernel-quotient identities hold. Reindex the
components of \(B^\times\) by the positive integers. Each clopen
component \(W_n\) is a subobject of the terminal object already at
the trivial group level. On it take the constant two-sheet cover
\(E_n\), with the \(n\)-th coordinate of \(G_n\) interchanging
the sheets. Extending by the empty cover on the other components
places it in the finite-level category. Since the components are
disjoint, these objects give descent data for the clopen covering
of the terminal realization, without overlap constraints.

If the datum were effective after étale stackification, its resulting
object would, on some nonempty étale \(V\to S^\times\), come from
a finite level \(i\). Choose \(n>i\). The scheme
\(W_n\times_{S^\times}V\) is nonempty by surjectivity of
\(W_n\to S^\times\). At every common level \(j\geq n,i\),
the \(n\)-th coordinate of \(G_j\) acts trivially on an object
from level \(i\), but exchanges the two sheets of \(E_n\).
No equivariant isomorphism exists between them on a nonempty base.
This remains true after any further nonempty étale localization,
contradicting the presumed glueing. Thus stackification fails R3.
\end{proof}

The archival point of comparison is the unfinished ``Proposition 5''
on cote 29, scan 197, after the finite-group construction on scan 196
\cite[scans 196--197, archive pages 195--196]{GrothCote29}.
The example shows the obstruction when no quasi-compactness of the
common quotient is imposed; it does not refute a theorem which
assumes that additional quasi-compactness.

For the next two examples, the categorical axioms under consideration
are essential smallness, finite limits and finite sums, disjoint
universal sums, effective equivalence-relation quotients, and the
factorization of every map as an effective-descent epimorphism followed
by a summand inclusion. We also impose a connected terminal object,
which is stronger than the terminal-decomposition clause of the
archival G0--G4 formulation. Condition G5 asks that, for each map
between noninitial connected objects, the number of copies of a
noninitial base change occurring as a summand of that base-changed
map have a uniform finite bound. In the connected-terminal case,
G5\(^{\prime}\) asks for an exact functor to finite sets carrying
the terminal object to a singleton
\cite[scans 210 and 212, archive pages 209 and 211]{GrothCote29}.

\begin{example}[Countable cyclic actions]
\label{c6cat:countable-actions}
The category of countable sets with a \(\mathbb Z\)-action satisfies
all the preceding G0--G4 requirements and fails both G5 and
G5\(^{\prime}\).
\end{example}

\begin{proof}
The category is essentially small, since every countable action can
be represented on a subset of a fixed countable set. Finite limits,
sums and equivalence-relation quotients are computed on the underlying
sets and remain countable. Sums are disjoint and universal. Images
are invariant subsets with invariant complements. Surjections are
effective-descent maps: the usual equivariant quotient of an object
with descent data is a quotient of its countable total set and hence
belongs to this category. The terminal one-point action is connected.

Take the regular action \(X=\mathbb Z\) and its map to the terminal
object. After base change by \(X\), the diagonal action on
\(X\times X\) has one orbit for each difference of the two
coordinates, and every such orbit is a copy of \(X\). Thus it
contains \(X^{\amalg N}\) as a summand for every \(N\), contrary
to G5.

If \(F\) were an exact functor as in G5\(^{\prime}\), the effective
epimorphism \(X\to1\) would make \(F(X)\) nonempty. Put
\(a=|F(X)|>0\). Preservation of finite products, finite sums and
the displayed summand inclusions would give
\[
                              Na\leq a^2
\]
for every \(N\), which is impossible.
\end{proof}

\begin{example}[Finite Hom sets do not bound degrees]
\label{c6cat:nominal-degrees}
Let \(A\) be countably infinite, and let
\(P=\operatorname{Sym}_{\mathrm{fin}}(A)\). A \(P\)-set is
nominal if each point is fixed by the pointwise stabilizer \(P_B\)
of some finite \(B\subset A\). The category \(\mathcal N\) of
nominal \(P\)-sets with finitely many orbits satisfies G0--G4,
has finite Hom sets, and has a finite connected decomposition for
every object. Nevertheless it fails G5.

The supporting orbit description is the classical one: every
transitive nominal set is \(A^{(n)}/H\), for \(n\geq0\) and
\(H\subseteq\mathfrak S_n\), where \(A^{(n)}\) consists of
ordered tuples of distinct atoms. For each finite \(B\), the set
of \(P_B\)-fixed points in an orbit-finite nominal set is finite.
This is the equality-symmetry instance of the least-support and
orbit descriptions of Boja\'nczyk, Klin and Lasota
\cite[Lemma 4.13, Theorem 9.3, Corollary 9.4 and
Propositions 9.15--9.16]{C6BKLNominal2014}.
\end{example}

\begin{proof}
Use the cited orbit classification. It applies equally to the
finitary group and the full symmetric group: their smooth-set
categories agree \cite[Remark 1.3(a)]{C6HarmanSnowden2024}.
The least support of a tuple class is its set of entries, so the
\(P_C\)-fixed points are precisely the tuple
classes with entries in \(C\), of cardinality
\[
 \frac{|C|(|C|-1)\cdots(|C|-n+1)}{|H|}
 \quad(n\leq|C|),
\]
and zero otherwise. This also proves the stated fixed-point
finiteness for a finite union of orbits.

The orbit description gives essential smallness. Products are
orbit-finite because a pair of finite tuples has only finitely many
equality patterns between its entries, up to the two finite
coordinate-permutation groups. Supports are preserved by taking
finite unions, so these products are nominal. Invariant subsets are
finite unions of orbits. Equalizers, images and complements therefore
belong to \(\mathcal N\), as do finite sums and equivariant
equivalence-relation quotients. The latter are computed on sets.
Effective descent along a surjection is likewise computed by an
equivariant quotient of the upstairs total object; its quotient
is still nominal and orbit-finite. These observations verify all
the stated axioms. Connected objects are the transitive actions,
so every object has a finite connected decomposition.

A map from a transitive source is determined by the image of one
point. If that point has finite support \(B\), its image must
belong to the finite \(P_B\)-fixed subset of the target. For a
finite union of source orbits there are only finitely many such
choices, proving finiteness of every Hom set.

Finally, base change the connected map \(A\to1\) by the
noninitial connected object \(A^{(N)}\). There is a decomposition
\[
 A\times A^{(N)}
     \simeq\coprod_{i=1}^{N}A^{(N)}\amalg A^{(N+1)}.
\]
The first summands are the graphs of the coordinate maps; the last
consists of an additional atom different from all tuple entries.
Since \(N\) is arbitrary, G5 fails.
\end{proof}

The orbit-finite category is a standard pre-Galois example, rather
than a new categorical structure; compare Harman and Snowden
\cite[Section 1.3, Remark 1.3(a), Propositions 3.2 and 4.10]{C6HarmanSnowden2024}.
The assertion above distinguishes finiteness of individual Hom sets
from the uniform bound required by G5.

\begin{example}[Wild reduction of unit and matrix cocycles]
\label{c6wild:unit-matrix-reduction}
Let \(k\) be algebraically closed of characteristic \(p>0\),
let \(O=k[[t]]\), and let \(G=C_p\) act by
\[
                    \sigma(t)=\frac{t}{1+t},\qquad\sigma|_k=1.
\]
The action is totally ramified, and
\[
 H^1(G,O^\times)=\mathbb Z/p\mathbb Z,
 \qquad H^1(G,k^\times)=0.
\]
For every \(n\geq1\), reduction induces a surjective, noninjective
map of pointed sets
\[
 H^1(G,\operatorname{GL}_n(O))
       \longrightarrow H^1(G,\operatorname{GL}_n(k)).
\]
Its fiber over the neutral class contains at least \(p\) distinct
classes. This answers negatively the unrestricted bijectivity
question marked with a question mark in the archival notes;
the source does not state it as a proved theorem
\cite[scan 44(b), archive page 43]{GrothCote31}.
\end{example}

\begin{proof}
The substitution has inverse \(t\mapsto t/(1-t)\), and
\(\sigma^j(t)=t/(1+jt)\), so its order is exactly \(p\).
Put \(L=k((t))\) and
\[
                         u=\frac{t^p}{1-t^{p-1}}.
\]
Since \(1/t\) is translated by one,
\((1/t)^p-1/t=u^{-1}\) is invariant. The relation
\[
                         t^p+ut^{p-1}-u=0
\]
is Eisenstein over \(k[[u]]\). Its monic quotient is a complete
DVR with uniformizer \(t\) and residue field \(k\). The natural
embedding of this quotient into \(k[[t]]\) is an isomorphism:
its image contains \(k[t]\), and completeness for the same
valuation topology makes it contain every power series. Thus
\([L:k((u))]=p\). The displayed \(p\) automorphisms give
\(L^G=k((u))\), and the extension has ramification index \(p\).

The classical unit calculation uses the valuation sequence
\[
 1\longrightarrow O^\times\longrightarrow L^\times
       \xrightarrow{v_t}\mathbb Z\longrightarrow0
\]
and Hilbert's theorem 90
\cite[Theorem 3.21, pp. 41--42]{C6HarariHilbert2013}.
The action on \(\mathbb Z\) is trivial and
\(v_t((L^G)^\times)=p\mathbb Z\). The associated exact sequence
therefore gives
\[
                   H^1(G,O^\times)=\mathbb Z/p\mathbb Z.
\]
Its generator is represented by \(a_g=g(t)/t\); in particular
\(a_\sigma=(1+t)^{-1}\) reduces to one. The residue action is
trivial and \(\mu_p(k)=\{1\}\), so
\(H^1(G,k^\times)=\operatorname{Hom}(C_p,k^\times)=0\).

For \(0\leq b<p\), take the matrix cocycle
\[
                A^{(b)}_g=\operatorname{diag}(a_g^b,1,\ldots,1).
\]
All reduce to the neutral cocycle. Their classes are distinct:
applying determinant to an equivalence of two matrix cocycles
would identify the corresponding distinct unit cohomology classes.
This proves noninjectivity in every rank.

Conversely, a residue cocycle is a homomorphism
\(G\to\operatorname{GL}_n(k)\), because the action on \(k\)
is trivial. Its constant matrices define a cocycle over \(O\),
since the coefficient field is fixed by \(G\). Conjugate residue
cocycles lift to conjugate constant cocycles. This gives a section
on the pointed cohomology sets and proves surjectivity.
\end{proof}

\subsection{Boundary comparisons and constructibility}

We use the following Artin--Schreier calculation with its all-base
scope made explicit. Let \(S\) be a quasi-compact quasi-separated
scheme of characteristic \(p>0\), let \(a\in\Gamma(S,\mathcal O_S)\),
and let \(\Lambda\) be a finite coefficient field of characteristic
different from \(p\) admitting a nontrivial character
\(\psi:\mathbb F_p\to\Lambda^\times\). Write
\(h:\mathbb A^1_S\to S\), \(F=\mathcal L_\psi(ax)\), and let
\(i_0:V(a)\hookrightarrow S\), \(j_0:D(a)\hookrightarrow S\).
Then
\begin{equation}\label{c6boundary:as-support}
 Rh_*F\simeq i_{0*}Ri_0^!\Lambda
   \simeq\operatorname{Cone}
          (\Lambda_S\longrightarrow Rj_{0*}\Lambda_{D(a)})[-1].
\end{equation}
Indeed, first use the universal family \(\mathcal L_\psi(cx)\).
For \(c\ne0\), its Artin--Schreier cover is the affine line in
the covering coordinate. Translations act trivially on the sole
compact cohomology group \(\Lambda(-1)\) in degree two, so the
nontrivial character summand has zero compact cohomology. For
\(c=0\), the sheaf is constant. Compact-support base change,
including arbitrary base change to \(S\), gives
\[
                         Rh_!F^\vee=i_{0*}\Lambda(-1)[-2]
\]
\cite[XVII, Theorem 5.2.6 and Proposition 5.2.8]{SGA4}.
Poincar\'e duality for a smooth compactifiable morphism over a
quasi-compact quasi-separated base, without a Noetherian hypothesis,
identifies \(h^!\Lambda=\Lambda(1)[2]\)
\cite[XVIII, Theorem 3.2.5]{SGA4}. Internal Hom adjunction, applied
also after étale localization on the base, therefore yields
\[
 R\mathcal Hom_S(Rh_!F^\vee,\Lambda)
       \simeq Rh_*F(1)[2]
       \simeq i_{0*}Ri_0^!\Lambda(1)[2].
\]
Cancelling the common shift and twist and using the localization
triangle proves \eqref{c6boundary:as-support}. In particular this
calculation does not commute ordinary direct image with an
arbitrary change of base.

For the examples below, put \(K=Rj_*G\) on a proper
compactification \(f:X\to S\), with open complement
\(j:U\hookrightarrow X\) and boundary \(Y\). For geometric points
\(\bar s\) of \(S\) and \(\bar t\) of \(S_{(\bar s)}\), use
the comparison complex
\[
 B_{\bar s\leftarrow\bar t}(G)=
 \operatorname{Cone}\left(
 K|_{X_{\bar s}}\longrightarrow
 i_{\bar s}^*Rj_{\bar t*}(K|_{X_{\bar t}})\right).
\]
Here both maps are taken in \(X_{S_{(\bar s)}}\); the symbol
\(j_{\bar t}\) denotes the natural geometric-fiber map, not an
assumed open immersion. When \(U\to S\) is smooth and \(G\) is
locally constant with invertible torsion coefficients, this cone
restricts to zero on \(U_{\bar s}\), by smooth local acyclicity
\cite[Proposition 59.93.2 and Lemma 59.93.3, Tag 0GJM]{Stacks}.
Put \(M=Rf_*K=Rh_*G\), where \(h=fj\). Proper base change and
composition of direct images give
\begin{equation}\label{c6boundary:global-comparison}
 R\Gamma(X_{\bar s},B_{\bar s\leftarrow\bar t}(G))
 \simeq\operatorname{Cone}\left(
 M_{\bar s}\longrightarrow
       (R\lambda_{\bar t*}M_{\bar t})_{\bar s}\right),
\end{equation}
where \(\lambda_{\bar t}:\bar t\to S_{(\bar s)}\).
This applies to the derived complex \(K\), without a prior
constructibility assertion \cite[Tags 095T and 0F0C]{Stacks}.

\begin{example}[Specialization comparisons without local constancy]
\label{c6boundary:nonconstructible}
There is an affine characteristic-two base \(S\), a rank-one
locally constant \(\mathbb F_3\)-sheaf \(G\) on
\(\mathbb A^1_S\), and the smooth proper compactification
\(X=\mathbb P^1_S\) with boundary \(Y=\{\infty\}\), such that
every boundary comparison complex is zero, whereas \(h_*G\)
is not locally constant. Moreover \(R^qh_*G=0\) for every \(q>0\).
Thus vanishing of the derived boundary global sections for every
geometric specialization does not supply the missing
constructibility hypothesis over an arbitrary base.
\end{example}

\begin{proof}
Let \(k=\overline{\mathbb F}_2\), let \(K_1\) be an algebraic
closure of \(k((t))\), and let \(V\) be the valuation ring of
an extension of the \(t\)-adic valuation. It has value group
\(\mathbb Q\), residue field \(k\), and exactly two prime ideals.
It is strictly henselian: a valuation of an algebraically closed
field is henselian, and its residue field is algebraically closed.
Let \(A\) be the ring of eventually constant \(k\)-valued sequences
on the positive integers, with its eventual-value map \(A\to k\).
Define
\[
 R=V\times_k A,\qquad S=\operatorname{Spec}R,
 \qquad a=(t,(0,0,\ldots))\in R.
\]
Let \(I\subset A\) be the ideal of finite-support sequences.
The coordinate idempotent \(e_n=(0,\delta_n)\) defines an isolated
clopen point \(n\) of \(S\), with residue field \(k\). A prime
not belonging to one of these clopen points contains every \(e_n\),
hence contains \(0\times I\), and corresponds to a prime of
\[
                         R/(0\times I)=V.
\]
Consequently the remaining points are \(\eta\) and its
specialization \(m\), with local rings \(K_1\) and \(V\).
For example, localization at \(m\) kills every finite-support
sequence since \(1-e_n\) is a unit there. The quotient map to
\(V\) then identifies the local ring with \(V\).

Every neighborhood of \(m\) contains all but finitely many of the
points \(n\). Indeed, if an element \((v,(c_n))\) is a unit at
\(m\), then its eventual sequence value is the nonzero residue
of \(v\), so \(c_n\ne0\) for all sufficiently large \(n\).
Also
\[
                         D(a)=\operatorname{Spec}K_1.
\]
Inverting \(a\) kills \(0\times I\), and \(V[1/t]=K_1\):
for every nonzero \(b\in V\), an integer power of \(t\) has
valuation at least that of \(b\).

Take \(\Lambda=\mathbb F_3\), and let
\(G=\mathcal L_\psi(ax)\) be the sign summand of the finite
étale double cover \(z^2-z=ax\). Formula
\eqref{c6boundary:as-support} computes \(Rh_*G\). At an isolated
point \(n\), its strict localization misses \(D(a)\), so the
stalk is \(\Lambda\) in degree zero. At \(m\), the strict
localization is \(\operatorname{Spec}V\), and its inverse image
of \(D(a)\) is \(\operatorname{Spec}K_1\). The restriction map
on constant-sheaf cohomology is
\[
                \Lambda\xrightarrow{\mathrm{id}}\Lambda,
\]
and both schemes have zero higher cohomology, since they are
strictly local. The stalk of the cone is therefore zero at \(m\).
It is also zero at \(\eta\). These are all the points, proving
\[
 R^qh_*G=0\quad(q>0),\qquad
 (h_*G)_n=\Lambda,\quad(h_*G)_m=(h_*G)_\eta=0.
\]

The only nontrivial specialization between distinct points is
\(\eta\rightsquigarrow m\), and the two corresponding stalks
vanish. On the strict localization at an isolated point, the
direct image is constant; on the strict localization at \(m\)
or \(\eta\), it is zero. Thus every right-hand cone in
\eqref{c6boundary:global-comparison} is zero. The comparison
complex is supported on the boundary, which here is a single
geometric point. It follows that its boundary restriction itself
is zero for every pair \(\bar s\leftarrow\bar t\).

Nevertheless the rank of \(h_*G\) is zero at \(m\), while every
neighborhood of \(m\) contains points of rank one. A finite
locally constant étale sheaf has Zariski-locally constant rank,
because étale maps are open. Hence \(h_*G\) is not locally
constant. This proves all assertions.
\end{proof}

\begin{example}[Nonzero boundary cycles with zero global contribution]
\label{c6boundary:elliptic-cancellation}
Let \(k=\overline{\mathbb F}_3\), \(S=\mathbb A^1_t\), and
\(\Lambda=\mathbb F_{25}\). There is an elliptic curve \(E/k\)
and a nontrivial rank-one locally constant \(\Lambda\)-sheaf
\(L\) on \(E\) such that, for
\[
 X=\mathbb P^1_x\times E\times S,\qquad
 Y=\{\infty\}\times E\times S,\qquad
 G=\mathcal L_\psi(tx)\boxtimes L,
\]
the complement projection satisfies \(Rh_*G=0\), although the
boundary comparison complex at zero is nonzero and the Swan
conductor along the boundary changes from one to zero. Here
\(\psi:\mathbb F_3\to\Lambda^\times\) is any nontrivial
character. The family is smooth and proper of relative dimension
two and the boundary is a smooth relative divisor.
\end{example}

\begin{proof}
Choose an elliptic curve \(E'\) over \(k\) with a nonzero
two-torsion point, and let \(q:E'\to E\) be its étale
degree-two quotient. Let \(L\) be the nontrivial character
summand of \(q_*\Lambda=\Lambda\oplus L\). It satisfies
\[
                              R\Gamma(E,L)=0.
\]
To see this in every degree, translation by a variable point
defines an automorphism over the base of
\(E'\times E'\to E'\). Proper base change identifies its
cohomology sheaves with the constant finite sheaves
\(H^i(E',\Lambda)\). The induced endomorphism is constant on
the connected parameter curve, and equals the identity at its
origin. Every translation consequently acts trivially on these
groups. The nontrivial character summand is zero in all degrees.
The sheaf \(L\) is nontrivial, since otherwise its degree-zero
cohomology would be nonzero.

Put \(F=\mathcal L_\psi(tx)\) on
\(\mathbb A^1_x\times S\). The proper projection from the
complement \(U=\mathbb A^1_x\times E\times S\) to
\(\mathbb A^1_x\times S\) has, by proper base change and the
projection formula, direct image
\[
                         F\otimes_\Lambda R\Gamma(E,L)=0.
\]
Pushing further gives \(Rh_*G=0\).

We compute the local boundary obstruction before tensoring with
\(L\). For the curve projection
\(h_0:\mathbb A^1_x\times S\to S\), the calculation preceding
\eqref{c6boundary:as-support} gives, with \(i:\{0\}\hookrightarrow S\),
\[
                         Rh_{0!}F=i_*\Lambda(-1)[-2].
\]
The same holds for \(F^\vee\). The total space and the base
are smooth of dimensions two and one over \(k\). Verdier
duality, or the same internal Hom calculation, yields
\[
 \begin{aligned}
 Rh_{0*}F
 &=D_S\bigl(Rh_{0!}(F^\vee(2)[4])\bigr)\\
 &=D_S\bigl(i_*\Lambda(1)[2]\bigr)
   =i_*\Lambda(-1)[-2].
 \end{aligned}
\]
For a geometric generic point of the strict localization at zero,
formula \eqref{c6boundary:global-comparison} therefore gives
\[
 R\Gamma\bigl(\mathbb P^1_{\bar0},
             B_{\bar0\leftarrow\bar\eta}(F)\bigr)
       =\operatorname{Cone}\bigl(\Lambda(-1)[-2]\to0\bigr)
       =\Lambda(-1)[-1].
\]
Smooth local acyclicity makes this cone vanish on the affine
line. Its restriction to the boundary point is consequently
the displayed nonzero complex. Smooth base change along \(E\),
followed by tensoring with \(L\), identifies the surface boundary
complex with
\[
                            \Lambda(-1)[-1]\boxtimes L
\]
\cite[Tag 0EYU]{Stacks}. It is nonzero at every point of the
boundary over zero, whereas its derived global sections vanish
because \(R\Gamma(E,L)=0\).

Finally, at a geometric \(t\ne0\), put \(u=1/x\) at infinity.
The Artin--Schreier extension is \(z^3-z=t/u\). Its degree is
three, and \(w=1/z\) is a uniformizer with
\[
                       u=\frac{t w^3}{1-w^2}.
\]
A nonzero translation \(z\mapsto z+c\) sends \(w\) to
\(w/(1+cw)\); its difference from \(w\) has valuation two.
Thus the lower ramification break and the Swan conductor of the
nontrivial rank-one character are one. At \(t=0\), the curve
local system is constant and its Swan conductor is zero. The
elliptic local system is unramified in this normal direction,
so tensoring with it leaves these conductors unchanged.
\end{proof}

\paragraph{Sources.}
The inputs are the proper and smooth base change theorems and Deligne's
duality theorem, in the generality of the cited statements.

\subsection{Permutation models and iterated actions}

\begin{proposition}[Wreath towers under hereditary linear representation growth]
\label{c6perm:hereditary-wreath-bound}
Let \(\Lambda\) be a profinite group and fix a prime \(p\).
Suppose that there is a constant \(a\) such that, for every
open subgroup \(H\le\Lambda\) of index \(t\), every power
\(q\) of \(p\), and every \(r\ge1\),
\[
 \bigl|\operatorname{Hom}_{\mathrm{cont}}
        (H,\operatorname{GL}_r(\mathbf F_q))\bigr|
                            \le q^{atr^2}.                 \tag{H}
\]
For each \(m\ge2\), choose a finite family \(\mathcal J_m\)
of fixed models with faithful embeddings
\[
 P_{m,j}\hookrightarrow S_m,
 \qquad
 P_{m,j}\hookrightarrow
       \operatorname{GL}_{r_{m,j}}(\mathbf F_{q_{m,j}}),
\]
where each \(q_{m,j}\) is a power of \(p\).  Assume
\[
 \log\max(1,|\mathcal J_m|)\le Bm\log(m+1),\qquad
 r_{m,j}^2\log q_{m,j}\le Bm\log(m+1).
\]
Empty families are allowed.

A certificate for a transitive \(N\)-element action consists
of an ordered factorization \(N=m_1\cdots m_h\), with
\(m_i\ge2\), and at each level either a chosen model
\(P_i=P_{m_i,j_i}\) or the unrestricted group \(P_i=S_{m_i}\).
Put
\[
 T_i=\prod_{j>i}m_j,\qquad
 W_h=P_h,\qquad
 W_i=P_i^{T_i}\rtimes W_{i+1}\quad(i<h),
\]
with the standard imprimitive permutation actions.
The certificate is admitted when the action is permutation
conjugate into \(W_1\).  Its cost is
\[
                  \mathcal E
                    =\sum_{i\ \text{unrestricted}}T_i m_i^2.
\]
Let \(e(X)\) be the minimum cost of a certificate for \(X\),
and give a singleton cost zero.  Every transitive action
has a certificate and \(0\le e(X)\le N^2\).
There is a constant \(C\), depending only on \(a,p,B\), such
that for \(N\ge2\) and \(M\ge0\),
\[
 \#\{X\text{ transitive of degree }N:e(X)\le M\}/\simeq
              \ \le\ \exp\bigl(C(N\log(N+1)+M)\bigr).
\]
The same conclusion holds if the hypothesis \({\rm(H)}\)
is initially given only for linear conjugacy classes, after
increasing \(a\) by one.
\end{proposition}

\begin{proof}
For the last assertion, each linear conjugacy orbit has at
most \(|\operatorname{GL}_r(\mathbf F_q)|\le q^{r^2}\)
elements.  Since \(t\ge1\), a conjugacy-class bound
\(q^{atr^2}\) therefore gives an actual-homomorphism bound
\(q^{(a+1)tr^2}\).  We may assume \({\rm(H)}\) throughout.
For an unrestricted level use the faithful permutation-matrix
embedding \(S_m\hookrightarrow\operatorname{GL}_m(\mathbf F_p)\).

We first count one fixed tower.  Suppose that its action on
the outer \(T_i\) blocks is the transitive homomorphism
\(\gamma:\Lambda\to W_{i+1}\).  Fix a block \(o\) and put
\(H=\gamma^{-1}((W_{i+1})_o)\), of index \(T_i\).
Lifts of \(\gamma\) to \(P_i^{T_i}\rtimes W_{i+1}\),
modulo conjugacy by \(P_i^{T_i}\), are in bijection with
\(\operatorname{Hom}_{\mathrm{cont}}(H,P_i)/P_i\).
Here is the explicit verification.  For each block \(x\)
choose \(g_x\in\Lambda\) with \(\gamma(g_x)o=x\), and
take \(g_o=1\).  A homomorphism \(\rho:H\to P_i\) gives
the base coordinate
\[
 c(g)_x=\rho\bigl(g_x^{-1}g
                          g_{\gamma(g)^{-1}x}\bigr).
\]
The inner word stabilizes \(o\).  Cancellation of the middle
transport proves
\(c(gg')_x=c(g)_x c(g')_{\gamma(g)^{-1}x}\), exactly the
cocycle equation for the permutation action.  Conversely,
evaluation of a lift at \(o\) on \(H\) gives \(\rho\).
Conjugating in the base normalizes its values on the chosen
transports to recover the displayed formula; the remaining
choice at \(o\) is precisely conjugation in \(P_i\).
All maps are continuous because the coset partition is finite
and open and the target groups are finite.

For each \(W_{i+1}\)-conjugacy class of outer actions choose
one representative.  A lift with a conjugate outer action
can be conjugated to a lift of that representative using
\(W_{i+1}\le W_i\).  Thus the preceding description and
\({\rm(H)}\) bound the number of \(W_i\)-conjugacy classes
above it by \(q_i^{aT_i r_i^2}\) for a modeled level, and
by \(p^{aT_i m_i^2}\) for an unrestricted level.  Induction
through the tower bounds the logarithm of its number of
transitive actions, up to \(W_1\)-conjugacy, by
\[
 a\sum_{i\ \text{modeled}}T_i r_i^2\log q_i
                         +a(\log p)\mathcal E.
\]
Passing to permutation-set isomorphism classes can only
decrease this number.  We have not assigned an extra factor
to the possible labelings of a block system: every labeled
action into the fixed tower was already counted by its
actual homomorphism and the preceding cocycle description.

Since \(T_i m_i\le N\) and \(m_i+1\le m_i^2\),
\[
 \sum_{i\ \text{modeled}}T_i r_i^2\log q_i
 \le BN\sum_i\log(m_i+1)
 \le 2BN\log N.
\]
The possible choices of a model or the unrestricted group
for a fixed ordered factorization contribute logarithm at most
\[
 h\log2+B\sum_i m_i\log(m_i+1)
                           \le h\log2+2BN\log N.
\]
Here \(h\le\log_2N\).  The number of ordered factorizations
is at most
\((1+\log_2N)N^{\lfloor\log_2N\rfloor}\), by allowing
every integer from two through \(N\) in every position and
then discarding the sequences with the wrong product.
Its logarithm is \(O(N\log(N+1))\).

Take the finite union over certificates with
\(\mathcal E\le M\).  The preceding bounds give the claimed
estimate.  Finally, the one-level unrestricted model
\(S_N\) is always an admitted certificate of cost \(N^2\),
which proves the stated existence and elementary cost bounds.
\end{proof}

\subsection{Geometric inputs and their counting consequences}

\paragraph{The inputs.}
Proposition~\ref{c2boundarymain:localsurface} concerns a complete
normal local \(k\)-domain \(B\) of dimension two, where \(k\) is
algebraically closed, and the quotient \(G(B,Z)\) imposing tameness
only at the height-one points of the chosen closed subset \(Z\).
For \(Z=\varnothing\), its definition is exactly
\[
 G(B,\varnothing)=
 \pi_1(\operatorname{Spec}B\setminus\{\mathfrak m_B\});
\]
the family of inertia subgroups being killed is empty.  Thus the
unrestricted punctured surface groups below are finitely generated.
This use does not require the mixed-characteristic local theorem
or an assertion about a simultaneous algebraization of all covers.

We also use Theorem~\ref{c2boundarymain:main}, giving finite
generation of the original-divisorial tame quotient \(Q(X,Y)\)
for every normal connected proper \(k\)-scheme and every proper
closed \(Y\), its codimension-two
Corollary~\ref{c2boundarymain:codimtwo}, and finite surjective
descent in Lemma~\ref{c2boundarymain:descent}.
They are proved in Section~\ref{c2boundarymain:section}.

\begin{lemma}
\label{c6perm:proper-counting}
Let \(k\) be algebraically closed.  Either let \(S\) be a proper
\(k\)-scheme, let \(T\subset S\) have codimension at least two
on each irreducible component it meets, let \(U\) be a connected
component of \(S\setminus T\), and put \(G=\pi_1(U)\);
or let \(S\) be normal, integral and proper, let
\(T\subsetneq S\) be closed, and put \(G=Q(S,T)\), imposing
tameness only at the original codimension-one points.
There is an integer \(d\ge1\) such that:
\begin{enumerate}
\item the number of degree-\(n\) finite continuous \(G\)-sets,
      including disconnected sets, is at most
      \((n!)^d\le n^{dn}\);
\item for every \(n\ge5\), the number of kernels of
      epimorphisms \(G\to A_n\) is at most \(|A_n|^d\);
\item for any selection of those kernels in all degrees, the
      quotient by their intersection is topologically
      \(d\)-generated.
\end{enumerate}
\end{lemma}

\begin{proof}
In the original-divisorial case, finite generation is exactly
Theorem~\ref{c2boundarymain:main}; it adds no exceptional-divisor
tameness.  In the first case, normalize the finitely many reduced
irreducible components of \(S\).  Their disjoint union
\(\coprod_i S_i\to S\) is finite and surjective, since \(S\)
is of finite type over a field.  Each \(S_i\) is integral,
normal and proper.  A finite morphism preserves the dimension
of each irreducible closed subset and its image, so
\(T_i=T\times_S S_i\) has codimension at least two whenever it
is nonempty.  The open \(S_i\setminus T_i\) is integral and
connected; its image lies in a single connected component of
\(S\setminus T\).  The inverse image of \(U\) is therefore a
disjoint union of such opens.  Each has finitely generated
fundamental group by
Corollary~\ref{c2boundarymain:codimtwo}.  In dimensions zero
and one, \(T_i\) is empty and the same assertion is the proper-point or proper-curve case of the given theorem.
Lemma~\ref{c2boundarymain:descent} now gives finite generation
of \(\pi_1(U)\), without a normality or reducedness assumption
on \(S\).

Choose \(d\ge1\) topological generators of \(G\).  A continuous
homomorphism from \(G\) to a finite group \(H\) is determined
by their images, so there are at most \(|H|^d\) such
homomorphisms.  Finite \(G\)-sets of cardinality \(n\) are
the homomorphisms \(G\to S_n\) modulo permutation conjugacy;
the first bound follows.  Taking \(H=A_n\) bounds even the
epimorphisms and hence their distinct kernels.  An intersection
of closed normal subgroups is closed and normal, and the
images of the chosen generators topologically generate the
quotient.  This proves all three assertions.
\end{proof}

\begin{corollary}[Complete local surface wreath certificates]
\label{c6perm:surface-wreath}
Let \(\Lambda\) be the fundamental group of the punctured spectrum
of a complete excellent normal local surface
\((R,\mathfrak m,k)\), with algebraically closed coefficient
and residue field \(k\) of characteristic \(p>0\).
For the fixed catalogs,
matrix bounds, standard imprimitive tower certificates and costs
\(e_{\mathcal J}\) of
Proposition~\ref{c6perm:hereditary-wreath-bound}, every transitive
\(N\)-element set has \(0\le e_{\mathcal J}\le N^2\), and
there is \(C\), depending only on \(\Lambda\) and the fixed
catalog bound, such that
\[
 \#\bigl(\{X:\ X\text{ is a transitive }\Lambda\text{-set},
          \ |X|=N,\ e_{\mathcal J}(X)\le M\}/\simeq\bigr)
 \ \le\ \exp\bigl(C(N\log(N+1)+M)\bigr)
\]
for every \(N\ge2\) and every integer \(M\ge0\).
Empty catalogs and towers of arbitrary height are allowed.
\end{corollary}

\begin{proof}
The local ring contains its specified algebraically closed
coefficient field, so the exact \(Z=\varnothing\) case of
Proposition~\ref{c2boundarymain:localsurface} applies.
Let \(d\ge1\) generate \(\Lambda\) topologically.
There are at most \((N!)^d\le\exp(dN\log N)\) continuous
actions on an \(N\)-element labeled set.  Passing to
isomorphism classes and then to any subset selected by its
certificates can only decrease this number.  This proves
the asserted estimate, already with \(C=d\).
The one-level unrestricted \(S_N\) certificate proves the
stated interval for the minimum cost.

For comparison with the preceding general proposition, Schreier's
inequality gives at most \(1+t(d-1)\le td\) generators for
an open subgroup of index \(t\).  It therefore gives its
explicit hereditary hypothesis
\[
 |\operatorname{Hom}_{\mathrm{cont}}
       (H,\operatorname{GL}_r(\mathbf F_q))|
 \le |\operatorname{GL}_r(\mathbf F_q)|^{td}
 \le q^{dtr^2}.
 \]
\end{proof}

\subsection{Primitive groups in the defining characteristic}

\paragraph{The family convention.}
Fix a prime \(p\) and a finite collection \(\mathcal F\) of nonabelian
simple groups.  Write \(\mathcal L_p\) for the following simple
groups, with \(q\) a power of \(p\):
\[
\begin{gathered}
\operatorname{PSL}_d(q)\ (d\ge2),\qquad
\operatorname{PSU}_d(q)\ (d\ge3),\qquad
\operatorname{PSp}_{2\ell}(q)\ (\ell\ge2),\\
\operatorname{P}\Omega_{2\ell+1}(q)\
       (\ell\ge3,\ q\text{ odd}),\qquad
\operatorname{P}\Omega^\pm_{2\ell}(q)\ (\ell\ge4).
\end{gathered}
\]
Here the nonsimple cases
\(\operatorname{PSL}_2(2),\operatorname{PSL}_2(3),
\operatorname{PSU}_3(2),\operatorname{PSp}_4(2)\)
are omitted.  Repeated small ranks use their usual simple
isomorphism types; the odd orthogonal series in characteristic
two uses the symplectic description.  Add
\[
\begin{gathered}
 G_2(q)\ (q\ge3),\quad F_4(q),E_6(q),E_7(q),E_8(q),
 {}^2E_6(q),{}^3D_4(q)\ (q\ge2),\\
 {}^2B_2(2^{2a+1}),\quad
 {}^2G_2(3^{2a+1}),\quad
 {}^2F_4(2^{2a+1})\quad(a\ge1),
\end{gathered}
\]
using only the families in the fixed characteristic, and the
three fixed simple derived groups
\(G_2(2)',{}^2G_2(3)',{}^2F_4(2)'\), in their respective
defining characteristics.  Let \(\mathcal L_p^{\mathrm{na}}\)
be the subcollection of nonalternating isomorphism types.
This distinction concerns isomorphism types, not their names
in a Lie-type list.

\begin{lemma}
\label{c6perm:simple-automorphism-rank}
For \(T\in\mathcal F\cup\mathcal L_p\), and also for every
alternating simple group \(T\), the group
\(\operatorname{Aut}(T)\) has a faithful
\(\mathbf F_p\)-representation of dimension at most
\(c_{p,\mathcal F}\log|T|\).
\end{lemma}

\begin{proof}
The classical automorphism theorem supplies an
inner-diagonal-field subgroup \(A_0\) of index at most six
in \(\operatorname{Aut}(T)\), with a faithful projective
semilinear realization on the natural module.  In the
ordinary exceptional families use the adjoint Chevalley
realization, whose dimension is at most \(248\).
The required automorphism statement is
\cite[Section 2 and assertions 3.2--3.6,
pp.~607--608]{C6Steinberg1960}.
For the Suzuki and Ree families the additional exact source
is \cite[Section 11, Theorem 36, pp.~195--199]{C6Steinberg1968};
its inner-diagonal-field assertion is used with the bounded
adjoint realizations of types \(B_2,G_2,F_4\), of dimensions
\(10,14,52\), respectively.  These are not inferred from
the narrower list of the 1960 article.
The finitely many small derived exceptions can instead use
the regular permutation representation of their automorphism
groups.

If \(Q=p^f\), conjugation on the full endomorphism algebra
and entrywise field action give an injection
\[
 \operatorname{PGL}_a(\mathbf F_Q)\rtimes
          \operatorname{Gal}(\mathbf F_Q/\mathbf F_p)
 \longrightarrow
 \operatorname{GL}_{a^2f}(\mathbf F_p),
 \qquad
 (g,\sigma):X\longmapsto g\,\sigma(X)\,g^{-1}.
\]
It is well defined for a projective class of \(g\).
If this action is the identity, its action on scalar matrices
forces \(\sigma=1\); commuting with every matrix then forces
\(g\) to be scalar, so the projective class is the identity.
Induction from \(A_0\) to \(\operatorname{Aut}(T)\) multiplies
the dimension by at most six and remains faithful: an element
in its kernel must preserve every coset summand, and its
action on the identity-coset summand is the original faithful
action of \(A_0\).

We verify that these dimensions are bounded by a constant
times \(\log|T|\), uniformly in the classical rank.
For \(q=p^f\), the natural dimensions are
\(d,2\ell,2\ell+1,2\ell\); the fields of definition have
degree at most \(2f\) over \(\mathbf F_p\).
The powers of \(p\) dividing the respective simple-group
orders are
\[
 q^{d(d-1)/2},\qquad q^{\ell^2},\qquad
 q^{\ell^2},\qquad q^{\ell(\ell-1)} .
\]
The first entry covers both linear and unitary groups.
The square of each natural dimension, times the field
degree, is bounded by an absolute multiple of the
corresponding exponent of \(p\).  The small ranks omitted
from the family statement are precisely handled separately.
The order calculations are the ordinary and twisted order
formulas of \cite[Theorems 25 and 35, pp.~130--132,
189--193]{C6Steinberg1968}; division by the central subgroup
does not change these \(p\)-parts.
For the exceptional series the matrix dimensions and
twisting degrees are bounded, the latter by three times the
field degree, while \(|T|\ge q\); thus the same comparison
holds.  For Suzuki--Ree groups, \(q\) here denotes their
actual defining-field order, not the square-root parameter
used in the twisted order tables.

For \(T=A_m\), \(m\ge5\), \(m\ne6\),
\(\operatorname{Aut}(A_m)=S_m\)
\cite[Theorem 11.2, pp.~42--44]{C6Lyons1999}.
The permutation module has dimension \(m\), and
\(|A_m|=m!/2\ge2^{m-2}\), so
\(m\le2\log|A_m|/\log2\).
The group \(A_6\), the finite set \(\mathcal F\), and all
fixed small exceptions are absorbed by increasing one
constant.  This proves the assertion.
\end{proof}

\begin{theorem}[Primitive defining-characteristic models]
\label{c6perm:primitive-defining}
Let \(G\le S_N\), \(N\ge2\), be faithful and primitive,
and suppose that its socle is a product of nonabelian simple
groups, each in \(\mathcal F\cup\mathcal L_p^{\mathrm{na}}\).
Then \(G\) has a faithful \(\mathbf F_p\)-representation
of dimension at most
\[
 c_{p,\mathcal F}(1+\log N)^2.
\]
For each fixed complete normal local surface puncture group
\(\Lambda\) in characteristic \(p\), or each original-divisorial
tame local-pair group \(\Lambda=G(B,Z)\), with the algebraically
closed coefficient and residue field convention above,
the number of transitive
\(N\)-element \(\Lambda\)-sets of this primitive type is at most
\[
 \exp\bigl(C_\Lambda(1+\log(N+1))^8\bigr).
\]
The same estimate holds for a fixed pro-prime-to-\(p\) cyclic
source or the trivial source.

In either geometric setting of Lemma~\ref{c6perm:proper-counting}, the
counting bounds of that lemma hold for all covers, and hence for every
class of covers selected by conditions on their local actions.
\end{theorem}

\begin{proof}
Put \(L=\operatorname{soc}(G)\).  Its centralizer in \(G\)
is trivial.  Indeed, \(C_G(L)\) is normal and its intersection
with \(L\) is \(Z(L)=1\).  A nontrivial finite normal subgroup
contains a minimal nontrivial normal subgroup of \(G\), which
would lie in \(L\), a contradiction.  Therefore
\(G\hookrightarrow\operatorname{Aut}(L)\).
Writing \(L=\prod_TT^{a_T}\) with pairwise nonisomorphic \(T\),
its simple direct factors are its minimal normal subgroups,
so
\[
 \operatorname{Aut}(L)=
 \prod_T\bigl(\operatorname{Aut}(T)\wr S_{a_T}\bigr).
\]
The block action on the direct sum of \(a_T\) copies of the
module in Lemma~\ref{c6perm:simple-automorphism-rank}
is faithful: a nontrivial block permutation or a nontrivial
factor operator cannot act as the identity.  It follows that
\(G\) has faithful matrix dimension at most
\[
 c_{p,\mathcal F}\sum_T a_T\log|T|
 =c_{p,\mathcal F}\log|L|
 \le c_{p,\mathcal F}\log|G|.
\]

Maróti's primitive-order theorem
\cite[Theorem 1.1 and Section 2]{C6Maroti2002}
gives three alternatives.  Outside four fixed Mathieu
actions and the alternating product-action alternative,
\[
 |G|<N^{1+\lfloor\log_2N\rfloor},
\]
which gives the required quadratic logarithmic rank.
In the product-action alternative, \(G\) is contained in
\(S_m\wr S_\ell\) on the \(\ell\)-tuples of \(k\)-subsets
of an \(m\)-set and contains \(A_m^\ell\).
If \(m\le4\), the faithful block representation has dimension
\(m\ell\le4\log_2N\), so it already gives the required bound.
Assume now that \(m\ge5\).
The factors \(A_m\) belong to the socle: conjugation permutes
the base factors, and primitivity forces this permutation
action to be transitive.  Indeed, an invariant proper set of
coordinates would give a nontrivial block partition by fixing
those coordinates.  A normal subgroup of the direct product
of these simple factors is a product of factors, so transitivity
makes \(A_m^\ell\) a minimal normal subgroup of \(G\).
Thus our restriction on
alternating isomorphism types forces \(A_m\in\mathcal F\),
so \(m\) lies in a fixed finite set.  After replacing \(k\)
by \(m-k\), take \(1\le k\le m/2\).  Then
\[
 N=\binom mk^\ell\ge2^\ell.
\]
The faithful block permutation module of \(S_m\wr S_\ell\)
has rank \(m\ell=O_{\mathcal F}(1+\log N)\).
The four Mathieu actions are absorbed in the same fixed
constant.  This proves the first assertion.

Each listed surface source is finitely generated by the
exact appropriate case of
Proposition~\ref{c2boundarymain:localsurface}; the cyclic
and trivial sources are finitely generated as well.
If \(d_\Lambda\ge1\) generators are chosen, then
\[
 |\operatorname{Hom}_{\mathrm{cont}}
   (\Lambda,\operatorname{GL}_D(\mathbf F_p))|
 \le p^{d_\Lambda D^2}.
\]
Apply Lemma~\ref{c6perm:intrinsic-models} with
\(D=\lceil c_{p,\mathcal F}(1+\log N)^2\rceil\).
Its fourth-power term is \(O((1+\log(N+1))^8)\), proving
the sharper local count for actual permutation sets.

Finally, in either geometric setting the global group is finitely
generated by Lemma~\ref{c6perm:proper-counting}, which bounds all
degree-\(n\) covers and proves the two alternating-kernel conclusions
for all covers, hence for any selected class.
\end{proof}

\begin{theorem}[Non-natural alternating constituents and tower cost]
\label{c6perm:alternating-catalogues}
Fix \(p\) and \(\mathcal F\) as above.  For every \(N\ge2\)
there is a finite catalog of faithful models \(P_j\le S_N\),
each with a faithful \(\mathbf F_p\)-representation of rank
\(r_j\), such that, for one constant \(B\),
\[
 \log\max(1,\#\{j\})\le BN\log(N+1),\qquad
 r_j^2\log p\le BN\log(N+1).
\]
Up to permutation conjugacy, these models contain every
faithful primitive group of degree \(N\) whose socle is a
product of nonabelian simple groups, each either an alternating
simple group, a group in \(\mathcal F\), or a group in
\(\mathcal L_p\), including
alternating coincidences, except the natural \(A_N\) and
\(S_N\) for \(N\ge5\).  Any fixed finite list of excluded
degrees can be restored.
The models comprise groups of faithful matrix rank
\(O((1+\log N)^2)\) and the standard product actions
\[
 S_m\wr S_\ell,\qquad
 N=\binom mk^\ell,\quad m\ge5,\quad
 1\le k\le m/2,\quad(k,\ell)\ne(1,1).
\]
There are at most \(N^3\) such triples, and their faithful
matrix rank \(m\ell\) satisfies \((m\ell)^2\le4N\).

These catalogs satisfy the catalog hypotheses of
Proposition~\ref{c6perm:hereditary-wreath-bound}, with an unrestricted
\(S_{m_i}\) level of cost
\(\bigl(\prod_{j>i}m_j\bigr)m_i^2\) and towers of any height, so
Corollary~\ref{c6perm:surface-wreath} applies to them. In either
geometric setting of Lemma~\ref{c6perm:proper-counting}, the counting
bounds of that lemma hold for all covers.
\end{theorem}

\begin{proof}
The faithful socle-automorphism argument in
Theorem~\ref{c6perm:primitive-defining} also applies to
arbitrary alternating factors by
Lemma~\ref{c6perm:simple-automorphism-rank}.
Thus Maróti's small-order case has faithful rank
\(D_N=O((1+\log N)^2)\), as do the four fixed Mathieu
actions.  Enumerate all subgroup and core-free point-stabilizer
pairs in \(\operatorname{GL}_{D_N}(\mathbf F_p)\), taking an
integer ceiling for \(D_N\), as in the proof of
Lemma~\ref{c6perm:intrinsic-models}.  This catalog construction
does not use that lemma's homomorphism-growth hypothesis.
It contains every such intrinsic permutation action and has logarithmic
cardinality \(O(D_N^4)=O((1+\log N)^8)\).
Its matrix-rank square is \(O((1+\log N)^4)\).
Both bounds are at most a constant times \(N\log(N+1)\):
the corresponding ratios tend to zero and have a finite
maximum on the integers \(N\ge2\).

It remains to examine Maróti's product-action alternative.
If \(m\le4\), its faithful block module has rank
\(m\ell\le4\log_2N\), and these models belong to the
preceding small-rank catalog.  Hence suppose \(m\ge5\).
The action of \(S_m\) on the \(k\)-subsets is faithful
for \(1\le k<m\): the family of \(k\)-subsets containing
a given letter determines that letter.  The action of
the wreath product on all tuples is also faithful:
varying one coordinate detects its permutation of the
coordinates, and then faithfulness in each coordinate
detects the base factors.  Independently, the usual
action of \(S_m\wr S_\ell\) on \(m\ell\) block letters
is faithful, and its permutation matrices give the
stated \(\mathbf F_p\)-representation.

If \(k=1\), exclusion of \((k,\ell)=(1,1)\) gives
\(\ell\ge2\).  The inequality
\(\ell^2\le4m^{\ell-2}\) starts with equality at
\(\ell=2\), and induction follows from
\(((\ell+1)/\ell)^2\le9/4<m\).  Hence
\((m\ell)^2\le4m^\ell=4N\).
If \(k\ge2\), put \(b=\binom mk\).  Then
\[
 b\ge\binom m2\ge\frac25m^2,\qquad b\ge10.
\]
The inequality \(\ell^2\le b^{\ell-1}\) follows by
induction from \(\ell=1\), since successive squared
ratios are at most four.  Consequently
\[
 (m\ell)^2\le\frac52 b^\ell<4N.
\]
Each of \(m,k,\ell\) is at most \(N\), so there are
at most \(N^3\) triples.  Adding these models preserves
both catalog bounds.

The omitted pair \((k,\ell)=(1,1)\) is precisely the
natural-action interval \(A_N\le G\le S_N\), which
contains only \(A_N\) and \(S_N\).
For any fixed finite list of restored degrees, adjoin
the corresponding \(S_N\) models; they are faithful
of rank \(N\), and increasing \(B\) covers finitely
many additional inequalities.

The catalog bounds are the hypotheses of
Proposition~\ref{c6perm:hereditary-wreath-bound}, whose certificates
allow these models at every level, so
Corollary~\ref{c6perm:surface-wreath} applies.
Lemma~\ref{c6perm:proper-counting} applies to the global group and
bounds all finite covers, all alternating kernels and their selected
quotients.
\end{proof}

\paragraph{Sources.}
The structural inputs are Steinberg's automorphism descriptions,
Mar\'oti's primitive-group theorem and the automorphism theorem for
alternating groups, at the cited scopes. The geometric deductions use
Proposition~\ref{c2boundarymain:localsurface} and
Theorem~\ref{c2boundarymain:main}.

\section{Finite generation of complete local fundamental groups}

\begin{theorem}[Finite generation of a punctured complete local spectrum]
\label{c6localpi:finite-generation}
Let $(A,\mathfrak m)$ be a complete Noetherian local ring with
algebraically closed residue field $k$.  Suppose that every irreducible
component of $\operatorname{Spec}A$ has dimension at least $2$ and that
\[
 U=\operatorname{Spec}A\setminus\{\mathfrak m\}
\]
is connected.  Then $\pi_1(U)$ is topologically finitely generated.
\end{theorem}

\begin{proof}
We use the full profinite fundamental group throughout.  We first give
the reductions, then construct an exact functor from finite étale covers
of a normal surface germ to tame covers of one fixed smooth curve.

\medskip\noindent
\emph{Finite descent and reduction to surfaces.}
If $V=\coprod_{i=1}^sV_i\to W$ is a finite surjection of Noetherian
schemes, with $W$ and the $V_i$ connected, then $\pi_1(W)$ is generated
by the images of the $\pi_1(V_i)$ and finitely many transition elements.
Here one chooses a geometric point on each connected component of
$V\times_WV$ and paths from its two projections to the selected base
points of the $V_i$.  The resulting elements, together with the component
groups, act transitively on the fiber of every connected finite étale
cover of $W$.  Otherwise a nontrivial partition into orbits would give,
by finite descent, a nontrivial open-and-closed decomposition of that
cover.  Transitivity on every connected finite cover forces the closed
generated subgroup to be all of $\pi_1(W)$.  There are only finitely many
transition elements because $V\times_WV$ is Noetherian.  This is the
finite-descent argument of SGA~1, IX.4.12 and IX.5.2
\cite{C4SGA1IX_X_XIII}.

Nilpotent reduction leaves finite étale covers unchanged.  Excellence
of $A$ makes the normalization of $A_{\mathrm{red}}$ finite; it is a
finite product of complete normal local domains with residue field $k$.
Their punctured spectra form a finite surjective cover of $U$, and their
dimensions are those of the corresponding components.  Normal local
rings of dimension at least $2$ have connected punctured spectra.  It
therefore suffices to treat complete normal local domains.

For such a domain of dimension $d>2$, let $I$ be generated by $d-2$
members of a system of parameters.  Every component of $A/I$ has
dimension $2$, and the punctured spectrum $W$ of $A/I$ is connected.
Moreover $\pi_1(W)\to\pi_1(U)$ is surjective.  Indeed, a connected
finite étale cover of $U$ is the punctured spectrum of a finite complete
local normal domain $B$ over $A$.  The pullback to $W$ is the punctured
spectrum of $B/IB$, which is connected by Grothendieck connectedness:
\[
 \operatorname{cd}(B,IB)\leq d-2<d-1.
\]
Equivalently one may use SGA~2, XIII.2.4; the connectedness inequality is
also Stacks, Tag~0ECR \cite{Stacks}.  Normalizing this surface section and applying
finite descent once more reduces the theorem to a complete normal local
domain $A$ of dimension $2$.

\medskip\noindent
\emph{A reduced special fibre.}
Choose a complete coefficient DVR $R\subset A$.  In equal
characteristic zero or equal characteristic $p>0$, choose a coefficient
field and a nonzero parameter $t$, and put $R=k[[t]]$.  In mixed
characteristic $(0,p)$, take the injective Cohen map $W(k)\to A$.
Write $\pi$ for the uniformizer of $R$ and $K=\operatorname{Frac}R$.
The ring $A$ is flat over $R$, and it is a quotient of a finite-variable
formal power-series ring over $R$.

Apply Epp's elimination theorem to $R\subset A_{\mathfrak p}$ at
each height-one prime above $\pi$.  The residue field there is the
fraction field of the complete one-dimensional domain $A/\mathfrak p$;
its normalization is $k[[z]]$, so the residue field is $k((z))$.
In positive residue characteristic its perfect core is
\[
 \bigcap_{n\geq1} k((z))^{p^n}=k,
\]
which is exactly the required residue-field condition.  In residue
characteristic zero, adjoining a suitable root of the uniformizer gives
the same ramification-index-one conclusion by the tame argument.
The needed Epp statement is Stacks, Tag~09F9 (Theorem~15.117.18 in
Tag~09EL) \cite{Stacks}.

A common finite extension of $K$ works at all these primes.  To justify
successive extensions, after the ramification index becomes one the
residue extension over the perfect field $k$ is separable, hence the DVR
extension is formally smooth (Stacks, Tag~09E7).  Such solutions persist
under further finite constant extension (Tag~0GLR).  Normalize a
component of the reduced tensor product with the integral closure
$R'$ of $R$ in the chosen constant extension, and take a complete local
factor $A'$.  It is finite dominant over $A$, normal of dimension $2$,
and has residue field $k$.  Its uniformizer $\pi'$ has valuation one
at every vertical height-one prime.  A normal surface is
Cohen--Macaulay, so $A'/\pi'A'$ has no embedded associated primes;
generic reducedness therefore makes it reduced.

Finite generation descends through this replacement.  For a finite
dominant map of normal integral schemes with function-field extension
$L/F$, the image on fundamental groups has index at most
$[L:F]_{\mathrm{sep}}$: the generic absolute Galois groups surject
onto the two fundamental groups, and the image from $G_L$ has that
finite-index bound in $G_F$.  Purely inseparable factors do not affect
this argument.  A finitely generated open subgroup and finitely many
coset representatives generate the whole profinite group.

We may thus rename $A',R',\pi'$ as $A,R,\pi$ and assume
$\overline A=A/\pi A$ is reduced.  This reduction has treated all
three characteristic cases explicitly and did not impose a separability
hypothesis on the equal-characteristic constant extension.

\medskip\noindent
\emph{One fixed annular coordinate.}
Let
\[
 \overline A^{\nu}=\prod_{j=1}^b k[[t_j]]
\]
be the normalization.  Its conductor contains
$\prod_jt_j^{N_0}k[[t_j]]$ for some $N_0$.  Choose $N\geq N_0$
prime to the characteristic exponent of $k$, and lift the tuple
$(t_j^N)_j$ to an element $y\in A$.  Set
\[
 B=R[[y]],\qquad
 \Omega=\widehat{B[1/y]}^{\,(\pi)}.
\]
Since $(\pi,y)$ is a parameter ideal, $A$ is finite over $B$.
Depth two and regularity of $B$ imply that $A$ is a finite free
$B$-module.  The ring $\Omega$ is a complete DVR with residue field
$k((y))$, and
\[
 A\otimes_B k((y))=\prod_{j=1}^b k((t_j)),\qquad t_j^N=y.
\]
This residue algebra is étale, so $A\otimes_B\Omega$ is finite
étale over $\Omega$.

For a finite étale cover $E\to U$, let $A_E$ be the normalization of
$A$ in its total ring of rational functions.  It is finite over $A$;
for connected $E$ it is a complete normal local domain, and in general
it is a finite product of such domains.  Each is a normal surface, so
$A_E$ is finite free over $B$.  Since $y$ is a unit on
$\operatorname{Spec}(A\otimes_B\Omega)$, this spectrum maps to $U$.
Consequently
\[
 A_E\otimes_B\Omega
\]
is finite étale over $A\otimes_B\Omega$, and hence over $\Omega$.
Put $L_E=A_E\otimes_B k((y))$.

\medskip\noindent
\emph{Functorial extension and gluing.}
Katz's Theorem~1.4.1 identifies finite étale $k((y))$-algebras with
special finite étale covers of the multiplicative line that are tame
at $y=\infty$.  In Katz's printed coordinate $T$, restriction is at
$T=\infty$ and special covers are tame at $T=0$; here we use
$T=y^{-1}$.  The category is a full Galois subcategory by
Katz~1.3.3, so its inverse equivalence respects maps, sums, and fiber
products over objects.  In characteristic zero every cover of the
multiplicative line is a sum of Kummer covers, giving the same
equivalence.  See \cite[Sections~1.3--1.4, pp.~74--77]{c2boundarymain:katz}.

Write $R_n=R/\pi^{n+1}$ and $u=y^{-1}$.  Let
$\mathcal L_{E,n}$ be the unique finite étale
$R_n[u,u^{-1}]$-algebra lifting the special extension of $L_E$.
Uniqueness here includes the chosen identification of the reduction;
it also lifts morphisms uniquely.  At the tame end its restriction is
\[
 \mathcal L_{E,n}\otimes R_n((u))
 \simeq\prod_i R_n((u^{1/e_i})),
 \qquad e_i\in R_n^\times.
\]
Use the subalgebra $\prod_iR_n[[u^{1/e_i}]]$ at $u=0$.
It is independent of the displayed choices and is respected by every
map: a map between tame field factors is given by
$u^{1/e}\mapsto\zeta(u^{1/f})^{f/e}$, with $e\mid f$, and its
unique lift uses the unique lifted root of unity $\zeta$.

On $\mathbf P^1_{R_n}$ glue the finite locally free algebras
\[
 A_E/\pi^{n+1}A_E\quad\text{on }R_n[[y]],\qquad
 \mathcal L_{E,n}\quad\text{on }R_n[u,u^{-1}],\qquad
 \prod_iR_n[[u^{1/e_i}]]\quad\text{on }R_n[[u]].
\]
Their identifications on the two punctured formal discs are the
unique étale lifts of the prescribed residue identifications.
Beauville--Laszlo gluing applies successively to the two disjoint
Cartier divisors $y=0$ and $u=0$.  The local coordinates are
non-zero-divisors even though $R_n$ has nilpotents.  The theorem gives
finite locally free modules and all their maps; multiplication and
unit maps glue as well, and their identities hold because restriction
is fully faithful.  Thus it gives finite locally free algebras
$\mathcal A_{E,n}$, functorial in $E$ and compatible in $n$; see
\cite[Théorème and proof, pp.~335--338]{c2boundarymain:bl}.

Grothendieck existence over the proper scheme $\mathbf P^1_R$
algebraizes these compatible algebras and their maps to
$\mathcal A_E$.  Local freeness follows near the special fiber from
the completed modules, and everywhere by properness over the local
base.  The multiplication and unit algebraize by full faithfulness.
This is \cite[III$_1$, 5.1.4--5.1.7, p.~150]{C3EGAIIIone}.
Put
\[
 \mathcal C_E=\operatorname{Spec}_{\mathbf P^1_R}\mathcal A_E,
 \quad \mathcal C=\mathcal C_U,
 \quad C_E=(\mathcal C_E)_K,
 \quad C=\mathcal C_K.
\]
At the closed point $(\pi,y)$ the completed algebra is $A_E$;
at $(\pi,u)$ it is $\prod_iR[[u^{1/e_i}]]$.
Elsewhere on the special fiber it is étale over the projective line.
For $E=U$, the special extension is the disjoint union of
$t_j^N=y$, so $C$ has exactly $b$ smooth $K$-rational points above
$y=\infty$; denote their set by $T$.

\medskip\noindent
\emph{Normality and geometric connectedness.}
The schemes $\mathcal C_E$ are normal.  At special-fiber points this
follows from the displayed normal completed local rings or étaleness
over a regular local ring.  Every point specializes to such a point
by properness over $R$, so normality follows everywhere.  Each
component of the special fiber dominates $\mathbf P^1_k$, because
its algebra is finite locally free and is generically étale.  If $E$
is connected, the local algebra $A_E$ gives a unique point above
$y=0$, lying on every such component.  Thus the special fiber, and
then the normal proper model, are connected.  The model is therefore
integral, with generically reduced special fiber.

Let a finite constant extension $K_1/K$ lie in its function field.
The integral closure $R_1$ of $R$ is finite and has residue field $k$.
Its elements are integral over every local ring of the normal model,
so are regular there.  If $\pi_1$ is its uniformizer and
$e=[K_1:K]$, then at a generic point of the reduced special fiber
\[
 1=v(\pi)=e\,v(\pi_1).
\]
Hence $e=1$ and $K_1=K$.  This includes purely inseparable constant
extensions.  The generic curve is generically étale over
$\mathbf P^1_K$, so it is geometrically reduced; absence of a
nontrivial algebraic constant subfield makes it geometrically
irreducible.  In particular connected input remains geometrically
connected.  We do not conclude that the geometric generic curve is
smooth.

\medskip\noindent
\emph{Étaleness and exactness of the cover functor.}
The map $C_E\to C$ is étale over $C\setminus T$ and tame along
$T$.  To check this at a closed generic-fiber point, take its closure
in the proper model.  That closure is finite over the complete DVR
and has a unique closed special-fiber point.  Completion at that
point is faithfully flat.  Over $y=0$ the completed map is
$A\to A_E$, which is étale away from the closed point.  Away from
the two ends both models are étale over $\mathbf P^1_R$.  At
$y=\infty$ the map is a Kummer map between rings $R[[v]]$ and
$R[[v']]$ with invertible exponent, so it is étale away from $v=0$
and tame there.  These checks descend by faithful flatness.

The functor
\[
 E\longmapsto C_E|_{C\setminus T}
\]
preserves the final object and finite sums.  It preserves fiber
products and quotients as well.  Indeed, these comparisons are maps
between finite étale covers of $C\setminus T$, hence may be checked
at the generic point and then after the faithfully flat extension
$K(y)\subset\operatorname{Frac}\Omega$.  There the construction
is exactly
\[
 E\longmapsto A_E\otimes_B\operatorname{Frac}\Omega,
\]
the pullback of the original finite étale cover of $U$.  Notice that
the intermediate forgetful functor to étale $\Omega$-algebras does
not preserve the terminal object; it preserves fiber products over
the fixed algebra $A\otimes_B\Omega$.  The final functor has that
algebra, and hence $C\setminus T$, as its terminal object.  This
distinction is necessary for the exactness assertion.

Finally, let $\widetilde C$ be the normalization of
$(C\otimes_K\overline K)_{\mathrm{red}}$ and let $\widetilde T$
be the inverse image of $T$.  It is a smooth connected projective
curve.  Pullback gives an exact functor
\[
 \operatorname{F\text{É}t}(U)
 \longrightarrow
 \operatorname{F\text{É}t}^{\mathrm t}
       (\widetilde C\setminus\widetilde T).
\]
For connected $E$, its pullback is connected: it is finite étale over
the smooth curve and its restriction over the dense normal locus
of the geometric generic curve is an open subset of a geometrically
irreducible cover.  Every component of a finite étale cover of the
curve dominates the curve, so no additional component can occur
over the omitted finite set.  The functor preserves degrees.

The Galois-category criterion, SGA~1, V.6.9
\cite{C4SGA1IX_X_XIII}, therefore gives a surjection
\[
 \pi_1^{\mathrm t}(\widetilde C\setminus\widetilde T)
 \twoheadrightarrow\pi_1(U).
\]
The source is topologically finitely generated by SGA~1, XIII.2.12
\cite{C4SGA1IX_X_XIII}.
The reductions above give the asserted result for the original
complete Noetherian local ring.
\end{proof}

\paragraph{Sources.}
The theorem is Grothendieck's conjecture \cite[XIII, Conjecture~3.1]{C4SGA2Global};
it is proved by the method above in
\cite[Theorem~I.1.1(i) and Sections~I.2--I.4]{c2boundarymain:targetv2}.
Its main step, the surjection from the tame fundamental group of a curve,
is contained in Sa\"idi's theorem
\cite[Theorem 3.2 and Remark 3.1]{C6Saidi2020Local}, once the germ has been
realized on a proper normal curve with reduced special fiber; the proof
above obtains it from the extension theorem of Katz and Gabber, the
patching of Beauville and Laszlo and Grothendieck's existence theorem.

\section{A numerical bound for abelian exceptional inertia}

\begin{theorem}[The logarithmic conductor vector]
\label{c6inertia:conductor-bound}
Let \(k\) be algebraically closed of characteristic \(p>0\), and
let \((A,\mathfrak m)\) be a complete normal Noetherian local
\(k\)-algebra of dimension two with residue field \(k\).
Put \(U=\operatorname{Spec}A\setminus\{\mathfrak m\}\).
Let \(X\to\operatorname{Spec}A\) be a projective regular
resolution, an isomorphism over \(U\), with strict normal
crossings reduced exceptional divisor \(D=\bigcup_{i=1}^mC_i\).
Set
\begin{gather*}
 B=(C_i\cdot C_j),\qquad g_i=g(C_i),\qquad
 \nu_i=\#\bigl(C_i\cap(D-C_i)\bigr),\\
 k_i=\max\{0,2g_i-2+\nu_i\},\qquad t=(-B)^{-1}k.
\end{gather*}
For every \(\chi\in H^1_{\mathrm{et}}(U,\mathbb Q_p/\mathbb Z_p)\),
its logarithmic Swan conductor satisfies \(s_i(\chi)\leq t_i\).
For any integer \(e\geq0\) with \(p^e>\max_i t_i\), the group
\[
 I=\ker\bigl(\pi_1(U)^{\mathrm{ab}}
                  \longrightarrow\pi_1(X)^{\mathrm{ab}}\bigr)
\]
is finite and is annihilated by \(p^e|\det B|\).
The base points are compatible, and tameness includes separability
of residue extensions. If \(D\) is empty, the conventions are
\(\max\varnothing=0\), \(\det B=1\), and the group \(I\) is trivial.
\end{theorem}

The local arithmetic input is Kato's logarithmic
Artin--Schreier--Witt filtration
\cite[\S\S3.2.2--3.2.4]{C6KatoLealSaito2018}.
For the complete local base, the global refined-conductor section
is used in its regular \(F\)-finite form
\cite[Theorem~9.4, Corollaries~9.6--9.7, Lemmas~9.8 and~9.11]{C6KrishnaMajumder2026}.
This form applies to the completed local scheme, which is not of
finite type over a field.

\begin{proof}
The exceptional matrix \(B\) is negative definite
\cite[Lemma~14.1, p.~224]{C6Lipman1969}; its
off-diagonal entries are nonnegative. Put
\(S_\chi=\sum_i s_iC_i\). The required refined-conductor
theorem applies to \(X\): the coefficient field \(k\) is perfect,
\(A\) is a quotient of a power-series ring over \(k\), and hence
is \(F\)-finite. Its finite-type regular scheme \(X\) is
\(F\)-finite as well. For each \(i\) with \(s_i>0\), take
the component quotient with divisors \(S_\chi\) and
\(S_\chi-C_i\). The cited theorem supplies a section
\[
 0\ne\operatorname{rsw}_i(\chi)\in
 H^0\bigl(C_i,\Omega_X^1(\log D)|_{C_i}
                      \otimes\mathcal O_X(S_\chi)|_{C_i}\bigr)
\]
which is nonzero at the generic point and agrees there with
Kato's local refined conductor. The local strict-normal-crossings
residue sequence is
\[
 0\to\omega_{C_i}\bigl(C_i\cap(D-C_i)\bigr)
 \to\Omega_X^1(\log D)|_{C_i}
 \to\mathcal O_{C_i}\to0.
\]
Here is why completed coordinates compute this exact sequence
on the stated scheme. At a closed point of \(D\), let \(R\) be
the regular local ring. It is finite over \(R^p\), and completion
gives
\[
 \widehat R=R\otimes_{R^p}\widehat{R^p},\qquad
 \widehat{R^p}=(\widehat R)^p.
\]
The powers of the maximal ideal and its Frobenius powers define the
same topology. Relative differentials commute with this base change.
Moreover \(\Omega_{R/k}^1=\Omega_{R/R^p}^1\), because \(k\) is
perfect and every derivation in characteristic \(p\) kills \(p\)-th
powers. Thus the finite differential module, and the logarithmic
module with its boundary generators, commute with completion.
The complete regular local ring is \(k[[x,y]]\). At a crossing,
\(D=(xy=0)\) and the logarithmic basis is \(dx/x,dy/y\);
away from a crossing it is \(dx/x,dy\). Restriction to \(C_i\)
and residue along \(C_i\) have kernel precisely the differentials
on \(C_i\) with logarithmic poles at the other components.
Faithful flatness of completion descends the displayed exact sequence.
Absolute differentials agree with those over \(k\), since \(k=k^p\).

The section gives a nonzero map
\(\mathcal O_{C_i}(-S_\chi)\to\Omega_X^1(\log D)|_{C_i}\).
If its composite with the last term is nonzero, its source has
degree at most zero. Otherwise it maps into the first term, whose
degree is \(2g_i-2+\nu_i\). In either case
\[
 -S_\chi\cdot C_i\leq k_i.
\]
When \(s_i=0\), the same inequality follows directly from
nonnegative off-diagonal intersections. Thus
\((-B)s\leq k\).

For completeness, the inverse of \(M=-B\) is entrywise
nonnegative. If \(Mx=v\geq0\), write \(x=x_+-x_-\) with
disjoint nonnegative parts. If \(x_-\ne0\), then
\[
 0\leq x_-^{\mathsf T}v
 =x_-^{\mathsf T}Mx_+-x_-^{\mathsf T}Mx_-<0,
\]
by nonpositive off-diagonal entries and positive definiteness.
This is impossible. Applying \(M^{-1}\) proves \(s\leq t\).

\par\smallskip\noindent\textbf{The \(p\)-primary exponent.}
Use the standard coordinate order \((a_0,\ldots,a_{r-1})\)
for a Witt vector of length \(r\). A class of logarithmic conductor
at most \(n\) has a representative satisfying
\[
 p^{r-1-j}v(a_j)\geq-n\qquad(0\leq j<r).
\]
Multiplication by \(p\) on the character is represented by the
truncated vector \((a_0,\ldots,a_{r-2})\), followed by the
inclusion of coefficient groups. This follows from \(p=VF\),
with Frobenius acting trivially on the Artin--Schreier--Witt
quotient. Each surviving weight is divided by \(p\).
For \(r=1\) the multiplied character is zero. Consequently
\[
 s_i(p\chi)\leq\lfloor s_i(\chi)/p\rfloor,
 \qquad s_i(p^e\chi)\leq\lfloor t_i/p^e\rfloor=0.
\]
Conductor zero means that the class has an integral Witt
representative, so its Artin--Schreier--Witt equation is étale over
the valuation ring, with separable residue extension. It is
unramified at every other codimension-one point because it began
on \(U\). Normalization is finite by excellence, and purity of
the branch locus extends \(p^e\chi\) to \(X\)
\cite[Tag~0BMB]{Stacks}. Thus \(p^e\) kills the \(p\)-primary
part of \(I\).

\par\smallskip\noindent\textbf{The prime-to-\(p\) part.}
For \(n\) prime to \(p\), Kummer theory represents a character
by a line bundle on \(U\) with a trivialization of its \(n\)-th
power. Extend the line bundle to regular \(X\) by closing a
Cartier divisor. The rational trivialization has divisor
\(\sum_i a_iC_i\). Intersecting with \(C_j\) gives
\[
 Ba\equiv0\pmod n.
\]
Its residues \(a_i\bmod n\) are exactly the tame inertia
characters. If they vanish, modifying the extension by an
exceptional divisor makes its \(n\)-th power trivial on \(X\),
so the character extends. Consequently, after choosing compatible
prime-to-\(p\) roots of unity and taking the direct limit over
\(n\), the quotient of characters by those extending to \(X\)
embeds in
\[
 \ker\bigl(B:(\mathbb Q/\mathbb Z)_{p'}^m
                  \longrightarrow(\mathbb Q/\mathbb Z)_{p'}^m\bigr).
\]
This is the prime-to-\(p\) part of the finite discriminant group
of \(B\), and it is killed by \(|\det B|\).

The map on fundamental groups is surjective, since a connected
finite étale cover of normal \(X\) remains connected over its
dense open \(U\). Pontryagin duality therefore identifies the
character quotients just used with the corresponding character
groups of \(I\). The prime-to-\(p\) part of \(I\) is finite.
For its \(p\)-primary part, the local coefficient bound of Proposition~\ref{c4agbasic24:519} makes
\(H^1(U,\mathbb F_p)\) finite-dimensional. Thus the maximal
abelian pro-\(p\) quotient of \(\pi_1(U)\) is a finitely generated
\(\mathbb Z_p\)-module: lift a basis modulo \(p\); if the
resulting closed subgroup were proper, its nonzero pro-\(p\)
quotient would have a nonzero \(\mathbb F_p\)-character.
Its subgroup killed by \(p^e\) is finite. The already proved
exponent bound places the \(p\)-part of \(I\) in that subgroup.
This proves finiteness and the stated common annihilator.

If the exceptional divisor is empty, the omitted locus has
codimension two in a regular surface and purity gives the
claimed fundamental-group isomorphism. The empty conventions
then agree with the statement.
\end{proof}

\par\medskip\noindent\textbf{Sources.}\quad
The proof combines Kato's refined-conductor method, the regular
\(F\)-finite extension of Krishna and Majumder, Lipman's exceptional
intersection form and the classical purity theorem.
\space

\section{Original-boundary quotients and positive cases}
\label{c2boundary:scope}

\noindent\textbf{Methods.} The proofs use generic Bertini as in SGA~1,
Fulton--Lazarsfeld connectedness, tame Kummer theory and regular purity,
Orgogozo's prime-to-characteristic theorem, Gabber's nonabelian
constructibility and proper composition, proper pushforward of
\(1\)-constructible stacks, weak approximation, proper effective descent,
and elementary profinite group theory. The projective clause and
global smallness are each proved in two ways.

Let \(k\) be algebraically closed, and let \(p\) be its characteristic
exponent: \(p=1\) in characteristic zero and \(p=\operatorname{char}k\)
otherwise. A scheme in this section is of finite type over \(k\).
For a normal connected proper scheme \(X\), a closed subset
\(Y\subsetneq X\), and \(U=X\setminus Y\), put
\[
 Q(X,Y)=\pi_1(U)\big/
 \overline{\langle\!\langle P_\eta:
                 \eta\in Y\cap X^{(1)}\rangle\!\rangle}.
\]
Here \(X^{(1)}\) is the set of codimension-one points of the original
scheme \(X\), and \(P_\eta\) is wild inertia for its discrete valuation
ring, mapped into \(\pi_1(U)\). Choices of prolongations and geometric
basepoints affect these maps only by conjugation. Tameness includes
separability of the residue extension as well as a ramification index
prime to the residue characteristic. The displayed definition imposes
no additional condition at a valuation whose center has codimension
at least two on \(X\).

A profinite group \(G\) is \emph{small} if it has finitely many open
subgroups of each fixed index. Equivalently,
\(\operatorname{Hom}_{\mathrm{cont}}(G,F)\) is finite for every finite
group \(F\). Indeed, a homomorphism to \(F\) has an open normal kernel
of index at most \(|F|\), so smallness bounds the kernels and then the
maps from each finite quotient. Conversely, index-\(n\) subgroups give
transitive permutation representations into \(S_n\); each conjugacy
class of such subgroups has at most \(n\) members.

If \(T\) is normal and integral and \(T_0\subseteq T\) is a dense open,
then \(\pi_1(T_0)\to\pi_1(T)\) is surjective. A connected finite
étale cover of \(T\) is normal integral and stays connected on
restriction to \(T_0\). More generally, if \(T'\to T\) is a dominant
birational map of normal integral schemes, the pullback of a connected
finite étale cover has a single generic component: its generic algebra
is the same field as that of the original cover. Each component of the
pullback dominates \(T'\), because the pullback is finite étale.
Thus the pullback is connected and \(\pi_1(T')\to\pi_1(T)\) is
surjective. These observations will be used explicitly below.

\subsection{The five positive clauses}

\begin{theorem}[Restricted positive original-boundary assertions]
\label{c2boundary:positive}
Let \(k\) be algebraically closed.
\begin{enumerate}
\item If \(X\) is normal connected projective and
\(Y\subsetneq X\) is closed, then \(Q(X,Y)\) is topologically
finitely generated.
\item If \(\operatorname{char}k=0\), \(X\) is normal connected
proper, and \(Y\subsetneq X\) is closed, then \(Q(X,Y)\) is
topologically finitely generated.
\item If \(X\) is regular connected proper and the support of
\(Y\) is a normal-crossings divisor, then \(Q(X,Y)\) is
topologically finitely generated.
\item If \(X\) is regular connected proper and \(Z\subset X\)
has codimension at least two, then
\(\pi_1(X\setminus Z)\simeq\pi_1(X)\), and this group is
topologically finitely generated.
\item If \(Z\) is a projective scheme, possibly nonnormal and
nonreduced, and \(W\subset Z\) is closed of codimension at least
two in every irreducible component, then the fundamental group of
every connected component of \(Z\setminus W\) is topologically
finitely generated.
\end{enumerate}
\end{theorem}

The first three clauses concern exactly the original-boundary quotient
defined above. In the fourth clause and on each normalized component
used for the fifth, there is no divisorial boundary inertia to kill.

\subsection{Projective proof by the generic complete-intersection curve}
\label{c2boundary:projective-generic}

\noindent\textbf{Method.}
Generic Bertini over an algebraic closure of the hyperplane parameter
function field, followed by tame restriction to a curve.

\begin{proof}[First proof of Theorem~\ref{c2boundary:positive}, clause~\(1\)]
In characteristic zero, the \(p=1\) case of Orgogozo's theorem
in clause~\(2\) already proves the assertion. We may therefore
assume positive characteristic in the following curve argument.
Normality and connectedness make \(X\) integral. Dimension zero is
immediate. In dimension one, \(X\) is a smooth proper curve and the
assertion is the tame-curve theorem
\cite[XIII, Corollary~2.12]{c2covers:SGA1}. Assume \(d=\dim X\geq2\), and
embed \(X\) in \(\mathbf P^N_k\). Let \(S\) parameterize ordered
\((d-1)\)-tuples of hyperplanes, and let \(K\) be an algebraic
closure of \(k(S)\). Intersect \(X_K\) with the generic tuple to
obtain \(C\), and set \(C^\circ=C\setminus Y_K\).

The usual smoothness and incidence parts of Bertini show that \(C\)
is a smooth geometrically connected proper curve. It avoids any fixed
closed subset of \(X\), defined over \(k\), of codimension at least
two. It also meets the regular locus of each divisorial component of
\(Y\) transversally, and avoids their singular and pairwise
intersection loci. The parameter point is generic, so it belongs to
every nonempty open subset of \(S\) defined over \(k\).

Let \(V\to U\) be a connected finite étale cover whose monodromy
factors through \(Q(X,Y)\), and let \(T\to X\) be the
normalization of \(X\) in \(k(V)\). The scheme \(T\) is normal,
integral and projective, and its map to \(X\) is finite. Apply the
generic irreducibility form of Bertini successively to the finite
dominant morphism \(T\to X\hookrightarrow\mathbf P^N_k\).
It gives geometric irreducibility of \(T\times_X C\), by the
generic hyperplane argument used in
\cite[X, Lemma~2.10 and Corollary~2.11]{c2covers:SGA1}. Its nonempty open
\(V\times_U C^\circ\) is therefore connected.

For this cover, generic tameness along each original boundary divisor
spreads to a Kummer description on an open neighborhood of its generic
point. After discarding a closed subset of codimension at least two
on \(X\), the local description consists of adjoining roots of a
boundary parameter of order prime to \(p\), followed by an étale
map; see \cite[XIII, Proposition~5.2]{c2covers:SGA1}. All discarded loci are
defined over \(k\). The same generic curve avoids them, even though
they can depend on \(V\). Transversality makes the boundary
parameter restrict to a uniformizer on \(C\). The induced cover
of \(C^\circ\) is consequently tame at every missing point.

These conclusions hold for every cover defined over \(k\): one
generic point lies outside every proper closed subset defined over
\(k\). This argument does not require finding a closed point that
simultaneously lies in infinitely many prescribed open subsets.
The connected-cover criterion gives a surjection
\[
 \pi_1(C^\circ)\longrightarrow Q(X,Y).
\]
Its composition with every finite quotient kills wild inertia at the
punctures, so it factors through a surjection
\[
 \pi_1^t(C^\circ)\twoheadrightarrow Q(X,Y).
\]
The source is topologically finitely generated by the tame-curve
theorem over the algebraically closed field \(K\). Hence its
quotient \(Q(X,Y)\) is topologically finitely generated.
\end{proof}

\subsection{Projective proof with one curve over the original field}
\label{c2boundary:projective-fixed}

\noindent\textbf{Additional method.}
Fulton--Lazarsfeld connectedness for a fixed linear complete
intersection, and the local Kummer form along its punctures.

\begin{proof}[Second proof of the projective clause]
In characteristic zero, Orgogozo's Theorem~4.11 applies with
\(p=1\) and proves finite generation directly. Assume positive
characteristic for the following explicit curve bound.
The cases of dimension zero and one are respectively immediate and
the tame-curve theorem. Suppose \(d=\dim X\geq2\), and let
\(D\) be the reduced union of the divisorial components of \(Y\).
Let \(B\) contain the singular locus of \(X\), the singular
loci and pairwise intersections of the components of \(D\), and
the remaining components of \(Y\). Each of these closed sets has
codimension at least two. On \(X\setminus B\), the scheme is
smooth and the boundary is a disjoint union of smooth divisors.

Choose a sufficiently ample embedding \(X\hookrightarrow\mathbf P^N_k\).
Bertini and the incidence dimension estimate give a linear subspace
\(L\) of codimension \(d-1\) for which
\[
 C=X\cap L,\qquad C^\circ=C\setminus Y
\]
is a smooth curve disjoint from \(B\), transverse to \(D\).
Indeed, \(\dim B\leq d-2\) permits avoidance by such a linear
section, and smoothness and transversality are open conditions on its
parameter space. The field \(k\) is algebraically closed, so a
nonempty open of that parameter space has a \(k\)-point.
Fulton--Lazarsfeld's theorem
\cite[Theorem~2.1(A)]{c2boundary:FultonLazarsfeld} makes \(C\) connected: the
codimension of \(L\) is strictly less than the dimension of the
image of \(X\). We fix this smooth connected proper curve before
considering any covering of \(U\).

Let \(V\to U\) be a connected finite Galois cover corresponding
to a finite quotient of \(Q(X,Y)\), and let \(T\to X\) be the
finite normalization in \(k(V)\). Then \(T\) is integral,
normal and projective. The scheme \(T_C=T\times_X C\) is
étale over \(C\) away from \(C\cap D\). At a point of
\(C\cap D\), the base is regular and exactly one smooth boundary
component is present. By the regular normal-crossings Kummer theorem
\cite[XIII, Proposition~5.2]{c2covers:SGA1}, after a strict local étale
base change the normalized cover is a disjoint union of models
obtained by adjoining a prime-to-\(p\) root of a boundary parameter,
with an étale factor. On the transverse curve, that parameter is
a uniformizer. These curve models are regular and tamely ramified.
Thus \(T_C\) is a regular curve everywhere.

Apply Fulton--Lazarsfeld again, now to the complete irreducible
scheme \(T\) and the morphism
\[
 T\longrightarrow X\hookrightarrow\mathbf P^N_k.
\]
Its image has dimension \(d\), while \(L\) has codimension
\(d-1<d\). Therefore \(T_C\) is connected. A connected regular
curve is integral, so removing its finite set of points above
\(C\cap Y\) preserves connectedness. Consequently
\(V\times_U C^\circ\) is connected for every such Galois cover.
The resulting map on fundamental groups is surjective, and the
Kummer calculation shows that it factors as
\[
 \pi_1^t(C^\circ)\twoheadrightarrow Q(X,Y).
\]
The tame-curve theorem bounds the generator number of the source by
\[
 2g(C)+\#(C\cap Y).
\]
This is a single finite bound because \(C\) was fixed independently
of the quotient. It proves the projective clause. The connectedness
theorem used here imposes no Cohen--Macaulay hypothesis. The chosen
curve is a linear complete intersection; no claim about an arbitrary
smooth transverse curve is needed.
\end{proof}

\subsection{Characteristic zero and the two codimension-two companions}
\label{c2boundary:positive-companions}

\begin{proof}[Proof of clauses~\(2\), \(4\), and~\(5\)]
For any connected finite-type \(k\)-scheme \(V\), Orgogozo's
Theorem~4.11 proves topological finite presentation of
\(\pi_1(V)^{(p')}\) \cite{c2finite:Orgogozo}. Its characteristic
exponent satisfies \(p\geq1\). In characteristic zero, \(p=1\),
every finite group has order prime to \(p\), and this quotient is
the full \(\pi_1(V)\). Wild inertia is trivial. Taking
\(V=X\setminus Y\) proves clause~\(2\).

For clause~\(4\), regular purity
\cite[X, Theorem~3.1 and Corollary~3.3]{c2covers:SGA1} gives an equivalence
between finite étale covers of \(X\) and of \(X\setminus Z\).
Thus \(\pi_1(X\setminus Z)\simeq\pi_1(X)\). Finite generation
of the right-hand side is \cite[X, Theorem~2.9]{c2covers:SGA1}, since
\(X\) is connected and proper.

For clause~\(5\), let \(Z_i\) be the reduced irreducible
components of \(Z\), and let \(\widetilde Z_i\) be their
normalizations. The normalization maps are finite, and the
\(\widetilde Z_i\) are normal integral projective schemes. Put
\(\widetilde W_i=\widetilde Z_i\times_Z W\). Finiteness of
the morphism preserves the dimension of every point closure, so
\(\widetilde W_i\) has codimension at least two in
\(\widetilde Z_i\). The projective clause, with empty divisorial
boundary, gives finite generation of
\[
 \pi_1(\widetilde Z_i\setminus\widetilde W_i).
\]
The disjoint union of these complements maps finitely and
surjectively to \(Z\setminus W\). Restrict to a connected
component of the target. Both the source and its double fiber
product have finitely many connected components, because they are
finite-type schemes. The finite surjection is proper and of finite
presentation, hence is of effective descent for finite étale
covers \cite[IX, Theorem~4.12]{c2covers:SGA1}. Descent of finite generation
\cite[IX, Corollary~5.2]{c2covers:SGA1} applies. More explicitly, the
resulting group is generated by the finitely many generating sets
on the source components and finitely many gluing generators;
the descent relations only take a quotient. Nilpotents cause no
change in this proper descent argument. This proves clause~\(5\).
\end{proof}

\subsection{Normal crossings: valuation comparison}
\label{c2boundary:nc-source}

\begin{lemma}[Local normal-crossings control]
\label{c2boundary:nc-valuation}
Suppose \(X\) is regular proper and the support of \(Y\) is
a normal-crossings divisor. Every finite étale cover of
\(U=X\setminus Y\) classified by \(Q(X,Y)\) is tame at every
valuation of \(k(X)\) trivial on \(k\).
\end{lemma}
\begin{proof}
Properness gives a center for the valuation on \(X\). At a center
in \(U\), the cover is étale and its valuation pullback is
unramified. At a boundary center, take a strict local étale
neighborhood on which the normal-crossings components have
regular local equations \(f_1,\ldots,f_r\). The Kummer theorem
\cite[XIII, Proposition~5.2]{c2covers:SGA1} dominates the cover there by
adjoining
\[
 f_1^{1/n},\ldots,f_r^{1/n},\qquad (n,p)=1,
\]
with an étale factor. After a strict henselization of the
valuation ring, the local neighborhood lifts and the étale
factor becomes unramified. The Kummer field extension is Galois
of degree prime to \(p\), so it has trivial wild inertia. The
original cover, being a subcover, is tame as well. Passing through
the unramified strict henselization does not change this conclusion.
This is the regular normal-crossings comparison in
\cite[Proposition~2.2.3]{c2boundary:AHLS}.
\end{proof}

\begin{proof}[Proof of clause~\(3\) using the all-valuation theorem]
Lemma~\ref{c2boundary:nc-valuation} identifies the fixed-boundary
covering category with the valuation-tame category: one direction
is the lemma, and the reverse direction follows by testing the
original boundary valuations. The all-valuation tame fundamental
group is topologically finitely generated by
\cite[Theorem~2.6.1]{c2boundary:AHLS}. It is therefore the group
\(Q(X,Y)\) in this regular normal-crossings situation, proving
clause~\(3\).
\end{proof}

\subsection{Normal crossings: an alternative proof by projective modification}
\label{c2boundary:nc-chow}

\noindent\textbf{Additional method.}
Local Kummer control, Chow's lemma and connected pullback under a
birational map reduce this case to the projective clause.

\begin{proof}[Alternative proof of the regular normal-crossings clause]
Let \(X\) be regular connected proper, let the support of \(Y\)
be a normal-crossings divisor, and put \(U=X\setminus Y\).
The local Kummer argument can be recalled directly: at a strict
local boundary point, with equations \(f_1,\ldots,f_r\), any
allowed cover is dominated by adjoining \(n\)-th roots of these
equations for some \((n,p)=1\), with an étale factor. After
passing to a strict henselization of any centered valuation ring,
this is a prime-to-\(p\) Galois extension followed by an
unramified extension. Every allowed cover is therefore tame at
every centered boundary valuation
\cite[XIII, Proposition~5.2]{c2covers:SGA1}.

By Chow's lemma and normalization, there is a normal projective
scheme \(X'\) and a proper birational morphism \(h:X'\to X\).
Set \(U'=h^{-1}(U)\) and \(Y'=X'\setminus U'\). Every
codimension-one boundary valuation of \(X'\) is a valuation of
\(k(X)\) centered on \(X\). The preceding Kummer control
shows that a cover permitted by \(Q(X,Y)\) pulls back to a cover
permitted by \(Q(X',Y')\). Hence the fundamental-group map
factors as
\[
 Q(X',Y')\longrightarrow Q(X,Y).
\]
This map is surjective. To see this without assuming smoothness
of \(X'\), take a connected finite étale cover of \(U\).
Its pullback to the normal integral scheme \(U'\) is finite
étale. Each of its components dominates \(U'\), and the
generic algebra is the original covering field because
\(k(U')=k(U)\). There is only one generic component, so the
pullback is connected. The connected-cover criterion proves
surjectivity.

The source group \(Q(X',Y')\) is finitely generated by the
projective clause. Its quotient \(Q(X,Y)\) is consequently
finitely generated. Regularity and normal crossings on the
original pair are used exactly to control the additional
valuation centers introduced by the modification.
\end{proof}

\section{Smallness and maximal pronilpotent quotients}
\label{c2boundary:small-section}

\begin{theorem}[Smallness for normal proper original-boundary pairs]
\label{c2boundary:small}
Let \(k\) be algebraically closed of characteristic \(p>0\),
let \(X\) be normal connected proper over \(k\), and let
\(Y\subsetneq X\) be closed. Write \(U=X\setminus Y\),
and define the original-boundary quotient by
\[
 Q(X,Y)=\pi_1(U)\big/
 \overline{\langle\!\langle P_\eta:
                 \eta\in Y\cap X^{(1)}\rangle\!\rangle},
\]
where only the codimension-one points of the original \(X\)
occur. Then \(Q(X,Y)\) is small: it has finitely many
open subgroups of every fixed index, or equivalently
\(\operatorname{Hom}_{\mathrm{cont}}(Q(X,Y),F)\) is
finite for each finite group \(F\). Every open subgroup
\(H\subseteq Q(X,Y)\) is small, and its maximal pronilpotent
quotient \(H^{\mathrm{nil}}\) is topologically finitely generated.
No projectivity or normal-crossings hypothesis is imposed.
\end{theorem}

\noindent\textbf{Methods.}
The first method uses valuation-delta weak approximation,
regularity near the boundary, purity and finite proper descent.
The second method uses arbitrary uniformizers, the full regular
locus of a finite normalization, and restriction to one open
subgroup for each fixed finite target. The pronilpotent argument
uses smallness, the pro-\(p\) Frattini criterion and one uniform
prime-to-\(p\) bound from Orgogozo's theorem.

\subsection{The codimension-two input: proper composition}
\label{c2boundary:codim2-composition}

\begin{lemma}[Codimension-two smallness in the needed normal scope]
\label{c2boundary:codim2-small}
Let \(T\) be normal connected proper over an algebraically
closed field, and let \(Z\subset T\) have codimension at least
two. For every finite group \(F\),
\(H^1_{\mathrm{et}}(T\setminus Z,F)\) is finite. In
particular, \(\pi_1(T\setminus Z)\) is small.
\end{lemma}

\begin{proof}[Proof by Gabber's proper-composition lemma]
Put \(j:T\setminus Z\hookrightarrow T\), let
\(g:T\to\operatorname{Spec}k\) be structural, and set
\(f=g\circ j\). The scheme \(T\) is excellent. Gabber's
nonabelian constructibility theorem makes \(R^1j_*F\)
constructible for every finite \(F\), including groups whose
order is divisible by the characteristic
\cite[Expos\'e~XXI, Theorem~1.3]{c2boundary:GabberPublished}.

Apply the proper-composition lemma for nonabelian first direct
images, with \(g\) proper. It gives constructibility of
\(R^1f_*F\) from constructibility of \(R^1j_*F\)
\cite[Expos\'e~XXI, Lemma~3.2.1(ii)]{c2boundary:GabberPublished}.
In the archived draft the same proper-composition argument is
Lemma~3.4(ii) \cite{c2boundary:GabberDraft}. Its content includes
the control of the fibers of the nonabelian Leray map: after
choosing local representatives they are governed by twisted
proper direct images, whose constructibility follows from
proper base change. It does not infer global finiteness merely
from the number of sections of \(R^1j_*F\), and it imposes no
invertibility condition on \(|F|\).

Over the algebraically closed point, the stalk of \(R^1f_*F\)
is precisely \(H^1_{\mathrm{et}}(T\setminus Z,F)\), so it is
finite. This set classifies continuous homomorphisms
\(\pi_1(T\setminus Z)\to F\) up to conjugacy by \(F\).
Each orbit has at most \(|F|\) elements. Thus the homomorphism
set itself is finite for each \(F\), proving smallness.
\end{proof}

Only the normal case of this lemma is needed in the two smallness
reductions below.

\subsection{The codimension-two input: the torsor-stack method}
\label{c2boundary:codim2-stack}

\begin{lemma}[Codimension-two smallness by a constructible torsor stack]
\label{c2boundary:codim2-stack-lemma}
Let \(T\) be normal connected proper over an algebraically
closed field, and let \(Z\subset T\) have codimension at least
two. Then \(H^1_{\mathrm{et}}(T\setminus Z,F)\) is finite
for every finite group \(F\), and \(\pi_1(T\setminus Z)\)
is small.
\end{lemma}

\noindent\textbf{Additional method.}
Gabber's constructibility theorems and SGA~1's proper direct-image
theorem for \(1\)-constructible stacks.

\begin{proof}
Write \(j:T\setminus Z\hookrightarrow T\) and let \(BF\)
be the stack of right \(F\)-torsors on \(T\setminus Z\).
Consider \(\Phi=j_*BF\). Its objects on an étale
\(T\)-scheme \(A\) are the \(F\)-torsors on
\(A\times_T(T\setminus Z)\). The sheaf of local
isomorphism classes of \(\Phi\) is \(R^1j_*F\), which is
constructible by Gabber's theorem for a normal excellent scheme
with a codimension-two omitted subset
\cite[Expos\'e~XXI, Theorem~1.3]{c2boundary:GabberPublished}.

For a local object \(P\), its automorphism sheaf on \(A\) is
\[
 j_{A,*}\operatorname{Aut}(P).
\]
On \(A\times_T(T\setminus Z)\), the sheaf
\(\operatorname{Aut}(P)\) is finite locally constant: it is
the inner form of \(F\) associated with \(P\). Its direct
image is constructible by
\cite[Expos\'e~XXI, Theorem~1.1]{c2boundary:GabberPublished}. This check is
local on noetherian étale neighborhoods of \(T\), where the
open immersion is of finite type. Thus both the automorphism
sheaves and the sheaf of local isomorphism classes of \(\Phi\)
are constructible. These are exactly the requirements for
\(1\)-constructibility in \cite[XIII, section~0]{c2covers:SGA1}.

For the proper structural morphism
\(g:T\to\operatorname{Spec}k\),
\cite[XIII, Corollary~6.2]{c2covers:SGA1} makes \(g_*\Phi\)
\(1\)-constructible. Its local-isomorphism-class sheaf over
the algebraically closed point has a finite stalk. Every
nonempty étale cover of that point has a section, so two
objects are locally isomorphic exactly when they are isomorphic
over \(k\). The stalk is consequently
\(H^1_{\mathrm{et}}(T\setminus Z,F)\), which is finite.
It is the set of continuous homomorphisms to \(F\) modulo
conjugation; multiplying the finite number of classes by at
most \(|F|\) bounds the number of homomorphisms. Hence
\(\pi_1(T\setminus Z)\) is small.
\end{proof}

\subsection{Smallness by weak approximation and finite proper descent}
\label{c2boundary:small-delta}

\begin{proof}[First proof of the smallness part of Theorem~\ref{c2boundary:small}]
Fix a finite group \(F\), and let \(n\) be the largest
divisor of \(|F|\) prime to \(p\). Put \(U=X\setminus Y\),
and let \(D_1,\ldots,D_r\) be the divisorial components of
\(Y\). Weak approximation for these distinct discrete
valuations \cite[Theorem~14.3.1]{c2boundary:Stein} provides
\(f_1,\ldots,f_r\in k(X)^\times\) with
\[
 v_{D_j}(f_i)=\delta_{ij}\qquad(1\leq i,j\leq r).
\]
Normalize \(X\) in
\(k(X)(f_1^{1/n},\ldots,f_r^{1/n})\), obtaining a finite
map \(q:X'\to X\). Use the identity extension when
\(r=0\) or \(n=1\). The scheme \(X'\) is normal
connected proper.

Choose a closed subset \(T\subset X\) of codimension at
least two containing the singular locus of \(X\), the
higher-codimension components of \(Y\), the singular loci
and pairwise intersections of the \(D_i\), and the
intersections of the \(D_i\) with every other zero or pole
divisor of the \(f_j\). On \(X_0=X\setminus T\), the
boundary is a disjoint union of regular divisors. Near
\(D_i\cap X_0\), the function \(f_i\) is a regular
parameter times a unit, and \(f_j\) is a unit for
\(j\ne i\). It follows that \(W=q^{-1}(X_0)\) is regular
near its boundary above \(Y\): adjoining the root of a
parameter gives a regular local ring, and adjoining
prime-to-\(p\) roots of units is étale. Passing to a
field factor and normalizing preserves this regular local
description. This choice of \(T\) depends on \(F\) and
the chosen functions, and is independent of the torsor.

Let \(P\to U\) be an \(F\)-torsor classified by
\(Q(X,Y)\). Its tame ramification indices along the
\(D_i\) divide \(n\), since its monodromy is a subgroup
of \(F\). The extension \(q\) has ramification index
\(n\) at each \(D_i\): the root of \(f_i\) is totally
ramified of that degree there, while the other roots are
unramified locally. Set
\(U_0=U\setminus T\) and \(U'_0=q^{-1}(U_0)\).
The discrete-valuation form of Abhyankar's lemma
\cite[Tag~0BRM]{Stacks} makes the pulled-back torsor
unramified at every codimension-one point of
\(W\setminus U'_0\).

Normalize \(W\) in the generic algebra of this pullback.
The resulting finite cover is already étale over
\(U'_0\). At each remaining boundary point the base is
regular, so purity \cite[X, Corollary~3.3]{c2covers:SGA1} makes the
normalization étale there as well. Equivalently one can
use the regular-divisor version of Abhyankar's lemma
\cite[Tag~0EYG]{Stacks}. Normalization extends the
\(F\)-action uniquely, and the torsor identity extends
from the generic algebra to these finite étale schemes.
Thus every such pullback extends to an \(F\)-torsor
on \(W\).

Since \(q\) is finite, \(q^{-1}(T)=X'\setminus W\)
has codimension at least two. Lemma~\ref{c2boundary:codim2-small}
therefore makes \(H^1_{\mathrm{et}}(W,F)\) finite. In
particular, only finitely many isomorphism classes of the
pulled-back torsors on \(U'_0\) can occur.

It remains to bound each pullback fiber. Fix an
\(F\)-torsor \(A\) on \(U'_0\). Descent data for \(A\)
along the finite proper surjection \(U'_0\to U_0\) are
\(F\)-equivariant isomorphisms between the two pullbacks
of \(A\) to
\(U'_0\times_{U_0}U'_0\), satisfying the cocycle condition.
If such an isomorphism exists, the set of all such
isomorphisms is a torsor under the sections of the finite
locally constant inner form \(\operatorname{Aut}_F(A)\)
on that double fiber product. A finite locally constant
sheaf has only finitely many sections on a scheme with
finitely many connected components: a section is determined
by its value at one geometric point of each component.
The double fiber product is of finite type, so it has
finitely many connected components. Consequently there
are finitely many descent data, even before imposing the
cocycle condition. Effective descent for proper surjections
of finite presentation
\cite[Theorem~5.19(ii)]{c2boundary:Rydh}, or
\cite[IX, Theorem~4.12]{c2covers:SGA1}, gives finitely many torsor
isomorphism classes in each pullback fiber.

Finally, restriction
\(H^1_{\mathrm{et}}(U,F)\to H^1_{\mathrm{et}}(U_0,F)\)
is injective. An isomorphism on the dense open \(U_0\)
is a generic isomorphism of the finite étale covers of
the normal scheme \(U\), and normality extends it uniquely.
Thus the original \(Q(X,Y)\)-classified \(F\)-torsors
form a finite set. This set is
\(\operatorname{Hom}_{\mathrm{cont}}(Q(X,Y),F)/F\),
and each orbit has at most \(|F|\) elements. The
homomorphism set is finite for every \(F\), proving
smallness. The pullback need not be injective; the finite
fiber argument is the step required here.
\end{proof}

\subsection{Smallness by arbitrary uniformizers and the full regular locus}
\label{c2boundary:small-regular}

\noindent\textbf{Additional method.}
One finite Kummer extension for each finite target, codimension-two
smallness on its regular locus, and restriction to an open subgroup.

\begin{proof}[Alternative proof of original-boundary smallness]
Write \(U=X\setminus Y\) and \(Q=Q(X,Y)\). Fix a finite
group \(F\), and let \(m\) be the largest divisor of
\(|F|\) prime to \(p\). Write
\(\eta_1,\ldots,\eta_r\) for the original
codimension-one boundary points. Choose
\(t_i\in K=k(X)\) with \(v_{\eta_i}(t_i)=1\).
No value is prescribed at any other boundary point. Set
\[
 L=K(t_1^{1/m},\ldots,t_r^{1/m}),
\]
using \(L=K\) if \(r=0\) or \(m=1\), and let
\(q:X_L\to X\) be the finite normalization. Because
\(k\) contains all \(m\)-th roots of unity, \(L/K\)
is finite Galois of prime-to-\(p\) degree. The scheme
\(X_L\) is normal integral proper.

For a continuous homomorphism \(\rho:Q\to F\), let
\(P_\rho\) be the corresponding torsor on \(U\).
Its tame inertia at \(\eta_i\) has order dividing
\(m\). The subextension adjoining \(t_i^{1/m}\)
has ramification index \(m\), so every prolongation to
\(L\) has ramification index divisible by \(m\).
Abhyankar's lemma kills the original tame inertia after
this base change. At points over \(U\), the pulled-back
torsor is already étale. A finite dominant map of
integral finite-type schemes preserves dimensions of
point closures and of the schemes themselves; hence
every codimension-one point of \(X_L\) lies over a
codimension-one point of \(X\). It follows that the
normalization of \(X_L\) in the generic algebra of
\(P_\rho\) is étale in codimension one.

Let \(R=(X_L)_{\mathrm{reg}}\). Its complement has
codimension at least two. Regular purity makes the
normalized pulled-back cover étale over all of \(R\).
The \(F\)-action extends by normalization. The torsor
identity holds generically and therefore for the finite
étale schemes over the normal integral base \(R\).
Thus the cover over \(R\) is an \(F\)-torsor.
Lemma~\ref{c2boundary:codim2-stack-lemma} shows that
\(\pi_1(R)\) is small.

Choose a dense open \(A\subseteq U\) such that
\(A_L=q^{-1}(A)\subseteq R\) and \(A_L\to A\)
is finite étale. Such an open exists: \(q\) is
generically separable, and the finite image of
\(X_L\setminus R\) is a proper closed subset.
Both opens are integral. This choice depends on
\(F\) through \(L\), but not on \(\rho\).
The map
\[
 a:\pi_1(A)\twoheadrightarrow\pi_1(U)
                 \twoheadrightarrow Q
\]
is surjective by normality of \(U\). The image
\[
 H=a\bigl(\pi_1(A_L)\bigr)
\]
is open in \(Q\), because \(\pi_1(A_L)\) has
finite index in \(\pi_1(A)\).

For every \(\rho\), the restriction of \(\rho a\)
to \(\pi_1(A_L)\) factors through \(\pi_1(R)\),
by the torsor extension just proved. Smallness of
\(\pi_1(R)\) gives only finitely many such
homomorphisms. Since \(\pi_1(A_L)\to H\) is
surjective, only finitely many restrictions
\(\rho|_H\) occur. A homomorphism \(Q\to F\)
is determined by its restriction to \(H\) and its
values on a fixed finite set of coset representatives.
There are finitely many choices for those values.
Thus
\[
 \#\operatorname{Hom}_{\mathrm{cont}}(Q,F)<\infty.
\]
The finite group \(F\) was arbitrary, so \(Q\) is
small. The auxiliary extension, the open subgroup and
the bound may vary with \(F\); this is a fixed-target
finiteness proof.
\end{proof}

\subsection{Open subgroups and the uniform bound across primes}
\label{c2boundary:open-and-nil}

\begin{lemma}[Two ways to pass smallness to an open subgroup]
\label{c2boundary:open-small}
If \(G\) is small and \(H\subseteq G\) is open, then
\(H\) is small.
\end{lemma}

\begin{proof}[The index argument]
An open subgroup of index \(n\) in \(H\) has index
\(n[G:H]\) in \(G\). There are only finitely many
such subgroups of \(G\), hence of \(H\). This proves
smallness. Equivalently, for any finite \(F\), the
kernel of a homomorphism \(H\to F\) has index at
most \(|F|\); smallness bounds the kernels, and each
corresponding finite quotient admits only finitely
many maps to \(F\).
\end{proof}

\begin{proof}[The induced wreath-product argument]
Set \(n=[G:H]\), and fix representatives of the
left cosets \(G/H\), with the identity representing
\(H\). Given a continuous \(\rho:H\to F\),
form the finite set
\[
 E_\rho=(G\times F)/H,
 \qquad (g,a)\cdot h=(gh,\rho(h)^{-1}a).
\]
It maps to \(G/H\), with each fiber a right
\(F\)-torsor. Left translation by \(G\) commutes
with the right \(F\)-action. The fixed coset
representatives identify this action with a continuous
homomorphism
\[
 G\longrightarrow F\wr S_n.
\]
For \(h\in H\), its action on the identity fiber is
left multiplication by \(\rho(h)\). Thus the
homomorphism \(\rho\) is recovered from the encoded
action. This construction injects the set of
homomorphisms \(H\to F\) into a set of
homomorphisms from \(G\) to the fixed finite group
\(F\wr S_n\). The latter is finite by smallness
of \(G\), proving the assertion.
\end{proof}

\begin{proposition}[Finite generation of every open subgroup's pronilpotent quotient]
\label{c2boundary:nilpotent}
Under the hypotheses of Theorem~\ref{c2boundary:small},
every open subgroup \(H\subseteq Q(X,Y)\) has
topologically finitely generated maximal pronilpotent
quotient.
\end{proposition}

\begin{proof}
The smallness proofs and Lemma~\ref{c2boundary:open-small}
show that \(H\) is small. Its inverse image in
\(\pi_1(U)\), where \(U=X\setminus Y\), is an
open subgroup corresponding to a connected finite
étale cover \(V\to U\), and
\(\pi_1(V)\twoheadrightarrow H\).
Orgogozo's Theorem~4.11 \cite{c2finite:Orgogozo}
makes \(\pi_1(V)^{(p')}\) finitely generated.
Consequently its quotient \(H^{(p')}\) is
generated by some finite number \(d_0\) of
elements. For every prime \(\ell\ne p\), the
maximal pro-\(\ell\) quotient \(H_\ell\)
is a quotient of \(H^{(p')}\), so
\[
 d(H_\ell)\leq d_0\qquad(\ell\ne p).
\]
This is one bound for all such primes.

Smallness makes
\(\operatorname{Hom}_{\mathrm{cont}}(H,\mathbf F_p)\)
a finite vector space. Let its dimension be
\(d_p\). The maximal pro-\(p\) quotient
\(H_p\) has the same homomorphisms to
\(\mathbf F_p\). Its Frattini quotient has
dimension \(d_p\), and lifts of a basis generate
\(H_p\). Indeed, if their closed generated
subgroup were proper, some finite \(p\)-group
quotient would have a proper image. A maximal
subgroup containing that image has index \(p\),
giving a nonzero homomorphism to \(\mathbf F_p\)
that vanishes on all chosen lifts, a contradiction.
Thus \(d(H_p)=d_p\).

Every finite nilpotent group is the product of
its Sylow subgroups. It follows from the universal
property of the maximal pro-\(\ell\) quotients
that
\[
 H^{\mathrm{nil}}\simeq\prod_{\ell}H_\ell.
\]
The map to the product is surjective: any
simultaneous map to finitely many finite quotients
of distinct prime-power orders is surjective
whenever each component map is, since those
orders are pairwise coprime.

Put \(d=\max(d_0,d_p)\). Choose a generating
list of length at most \(d\) for each
\(H_\ell\), and pad it with identities to
length \(d\). Combining the lists coordinatewise
gives \(d\) elements of \(\prod_\ell H_\ell\).
They generate every finite nilpotent quotient:
their images generate each Sylow factor, and a
subgroup surjecting onto factors of pairwise
coprime orders has the order of the whole
product. They therefore topologically generate
\(H^{\mathrm{nil}}\). This proves the assertion
for every open \(H\), without identifying
\(H\) with the original-boundary group of
another compactification.
\end{proof}

\begin{remark}[Scope of the conclusions]
\label{c2boundary:scope-limit}
The two smallness arguments allow their auxiliary
data and bounds to depend on the finite target
group. The pronilpotent argument supplies a
uniform generator bound only for the pro-prime
factors of each fixed open subgroup. Neither
conclusion is used to assert finite generation
of \(Q(X,Y)\) for an arbitrary normal proper
original-boundary pair.
\end{remark}
\space
\section{Finite generation for an original boundary on a proper scheme}
\label{c2boundarymain:section}

\paragraph{Origin and methods.}
The original finite-generation questions and statements occur in
Grothendieck's Montpellier notes, cote~29, scans~61, 64 and~68
\cite{GrothCote29}.
Theorem~\ref{c2boundarymain:main} is the scheme case of
\cite[Theorem~II.1.2]{c2boundarymain:targetv2}, and the
principal equal-characteristic scheme method below is that of \cite[Sections I.2, I.3, I.5, and II.6]{c2boundarymain:targetv2}, dated 6 December 2026.
The argument combines reduced surface sections, Katz's categorical
extension theorem, finite projective module gluing, proper formal
existence, and an equivariant comparison of components and subgroup orbits.

\subsection{Statement, conventions, and scope}

Let \(k\) be an algebraically closed field, with characteristic exponent
\(p\).  If \(X\) is a normal connected proper \(k\)-scheme of finite type,
and \(Y\subsetneq X\) is closed, set \(U=X\setminus Y\).  Define
\[
 Q(X,Y)=\pi_1(U)\big/
 \overline{\left\langle\!\left\langle
   P_\eta\mid \eta\in Y\cap X^{(1)}
 \right\rangle\!\right\rangle},
\]
where \(P_\eta\) is wild inertia for the discrete valuation of
\(\mathcal O_{X,\eta}\), with all choices of conjugate understood.
Equivalently, its finite sets classify the finite étale covers of \(U\)
that are tame at those original codimension-one boundary points.
For a discretely valued extension, tame means that its ramification
index is prime to the residue characteristic and its residue extension
is separable.  No condition at an exceptional divisor centered in
codimension at least two on \(X\) is included in this definition.

\begin{theorem}
\label{c2boundarymain:main}
For every such pair \((X,Y)\), the profinite group \(Q(X,Y)\) is
topologically finitely generated.
\end{theorem}

\begin{corollary}
\label{c2boundarymain:codimtwo}
If \(X\) is normal, connected, and proper over \(k\), and
\(Z\subset X\) is closed of codimension at least two, then
\(\pi_1(X\setminus Z)\) is topologically finitely generated.
\end{corollary}

\begin{corollary}
\label{c2boundarymain:compound}
For every connected finite-type \(k\)-scheme \(V\), the maximal
prime-to-\(p\) quotient \(\pi_1(V)^{(p')}\) is topologically finitely
generated.  Separately, every proper normal pair in
Theorem~\ref{c2boundarymain:main} has finitely generated \(Q(X,Y)\).
When \(p=1\), the prime-to-\(p\) quotient is the full fundamental group.
\end{corollary}

These statements are assertions about schemes.  The proof below does
not enlarge them to algebraic spaces or to a mixed-characteristic local
theorem.  Characteristic zero is handled directly by
\cite[Theorem 4.11]{c2boundarymain:orgogozo}; all complete local rings in
the remaining argument are equal-characteristic \(k\)-algebras.

\subsection{Inputs and covering facts}

We use the following theorems, with their stated hypotheses:
proper effective descent for finite étale covers and its finite
generation consequence
\cite[Exposé IX, 4.12 and 5.2]{c2boundarymain:sga1};
purity and the strict-local Kummer description for a regular scheme with
one regular boundary divisor
\cite[Exposé X, 3.1 and 3.3; Exposé XIII, 5.2]{c2boundarymain:sga1};
finite generation for the tame group of a punctured smooth projective
curve \cite[Exposé XIII, 2.12]{c2boundarymain:sga1};
the complete-intersection connectedness theorem
\cite[Exposé XIII, 2.1 and 2.4]{c2boundarymain:sga2};
Katz's categorical extension theorem
\cite[1.3.1, 1.3.3, and 1.4.1]{c2boundarymain:katz};
finite projective module gluing
\cite{c2boundarymain:bl,c2boundarymain:stacksbl};
and proper formal existence with full faithfulness
\cite[III.1, 5.1.3--5.1.7]{c2boundarymain:ega}.

\begin{lemma}
\label{c2boundarymain:descent}
Let \(f:V\to W\) be a finite surjective morphism of Noetherian schemes,
with \(W\) connected.  The group \(\pi_1(W)\) is generated by the
images of the fundamental groups of the finitely many connected
components of \(V\), together with finitely many additional elements.
Consequently, for a quotient \(G\) of \(\pi_1(W)\), it is enough that
the images of those component groups in \(G\) be finitely generated.
\end{lemma}

\begin{proof}
Finite surjective morphisms are proper morphisms of effective descent
for finite étale covers.  The finite generation form of proper descent
in \cite[Exposé IX, 5.2]{c2boundarymain:sga1} describes generators by the
component groups upstairs and finitely many identifications associated
with components of the descent relation \(V\times_W V\).
There are only finitely many such components, because the schemes are
Noetherian.  Passing to a quotient preserves this generation statement.
This assertion does not require \(f\) itself to be étale.
\end{proof}

We also use the elementary covering criterion that the image of a
homomorphism of profinite groups is the whole target if and only if it
acts transitively on every transitive finite set of the target.
Images of profinite groups are compact and hence closed.
An exact functor between finite covering categories induces a
continuous homomorphism of their fundamental groups, after choosing
compatible fiber functors, and is independent of those choices up to
inner automorphism.

\begin{lemma}
\label{c2boundarymain:strictkummer}
Let \(A_0\) be a regular strictly henselian local ring of characteristic
\(p>0\), and let \(g\) be part of a regular system of parameters.
A finite cover of \(\operatorname{Spec}A_0\), normal and étale away from
\(g=0\), which is tame at \(g=0\), is a disjoint union of covers
\[
 \operatorname{Spec}A_0[t]/(t^e-g),\qquad (e,p)=1.
\]
If \(g,f_1,\ldots,f_r\) is part of a regular system of parameters, its
pullback to \(f_1=\cdots=f_r=0\) is regular and remains tame along
\(g=0\).
\end{lemma}

\begin{proof}
Choose a common multiple \(n\), prime to \(p\), of the ramification
indices.  After adjoining \(g^{1/n}\), Abhyankar's lemma removes the
ramification at the divisor.  Purity makes the resulting normalized
cover étale on the regular Kummer base.  That base is strictly
henselian, so the cover is trivial.  A connected original factor is
therefore an intermediate cyclic Kummer extension.  All \(n\)-th roots
of unity are present and every unit has an \(n\)-th root; the
intermediate normalization has the displayed form.
Quotienting by the \(f_i\) leaves the equation \(t^e=g\) over a
regular ring in which \(g\) is a parameter.  It eliminates \(g\) in
favor of \(t\) in a regular system of parameters.  Regularity and the
tame ramification assertion follow.  These are precisely the
strict-local hypotheses in the cited purity and Kummer theorems.
\end{proof}

\subsection{Reduced sections in equal characteristic}

\begin{lemma}
\label{c2boundarymain:sectionchoice}
Let \(A\) be a complete Noetherian local \(k\)-algebra with residue field
\(k\), where \(k\) is algebraically closed of characteristic \(p>0\).
Let \(D\) be a reduced equidimensional quotient of \(A\), of dimension
\(e\geq 2\).  Let \(J\subset A\) be an ideal whose image in \(D\) is
primary for the maximal ideal of \(D\), and let \(\mathcal P\) be a
finite set of nonmaximal primes of \(A\), none containing \(J\).
There exists \(f\in J\) outside all primes in \(\mathcal P\) such that
\(D/fD\) is equidimensional of dimension \(e-1\) and generically
reduced.  In making this choice, one may also require \(f\) to avoid
any finite list of proper \(k\)-linear subspaces of \(J\).
\end{lemma}

\begin{proof}
Write \(D_i=D/\mathfrak p_i\) for the irreducible components.  The
finite module of continuous differentials of \(D_i\) over \(k\) has
generic rank \(e\), in particular positive rank.  One way to see the
rank is to take a finite parameter power-series subring:
the fraction field has \(p\)-degree \(p^e\), and continuous
differentials have the corresponding generic dimension.
The differentials of images of elements of the maximal ideal generate
this module.

Add to the avoidance list the inverse images of the minimal primes
of \(D\) and of its finitely many nonregular height-one primes.
They are nonmaximal and do not contain \(J\), because the image of
\(J\) is primary for the maximal ideal and \(e\geq2\).
All these avoidance conditions, as well as the extra linear conditions,
are proper \(k\)-linear subspaces of \(J\).
Choose \(y\in J\) outside their union; an infinite field cannot have a
vector space covered by finitely many proper linear subspaces.

For each component let
\[
 G_i=\{x\in J: y\,dx-x\,dy=0
       \text{ in }\Omega^{\mathrm{cont}}_{D_i/k}
                        \otimes_{D_i}\operatorname{Frac}(D_i)\}.
\]
This is a proper \(k\)-linear subspace: choose \(z\) with \(dz\neq0\)
generically, and use \(x=yz\), for which
\(y\,dx-x\,dy=y^2\,dz\neq0\).
The finitely many height-one primes of \(D\) containing \(y\) also
give proper subspaces of \(J\).
Choose \(x\in J\) outside all of these subspaces.  Put
\(f_c=x+cy\), for \(c\in k\).

Each prime in the prescribed list contains \(f_c\) for at most one
value of \(c\).  Each extra linear subspace has the same property,
because \(y\) was chosen outside it.  The nonzero generic form
\(\omega_i=y\,dx-x\,dy\) has zero image at only finitely many
height-one primes: after inverting one nonzero element the module
is free and one of its coordinates is nonzero.
Avoid the finitely many corresponding exceptional values of \(c\).

At a minimal prime \(\mathfrak q\) of \(f_cD\), the ring
\(D_{\mathfrak q}\) is now a discrete valuation ring on one component,
and \(y\notin\mathfrak q\).  In its residue field,
\[
 y\,df_c=y\,dx+cy\,dy=\omega_i\neq0.
\]
An element of \(\mathfrak q^2D_{\mathfrak q}\) has differential zero
after tensoring with that residue field.  Thus \(f_c\) has valuation
one, and \(D_{\mathfrak q}/f_cD_{\mathfrak q}\) is a field.
This proves generic reducedness.  Avoiding the minimal primes and
using catenarity of complete local rings gives the asserted
equidimensional dimension \(e-1\).
\end{proof}

\begin{lemma}
\label{c2boundarymain:goodsection}
Let \(B\) be a complete normal local \(k\)-domain of dimension two.
Given finitely many height-one primes, there is a nonzero parameter
\(\varpi_B\) avoiding them such that \(B/\varpi_BB\) is reduced.
If a further height-one prime \(\mathfrak q\) is prescribed, distinct
from all primes to be avoided, one may require
\(\varpi_B\in\mathfrak q\).
\end{lemma}

\begin{proof}
Without the last requirement apply
Lemma~\ref{c2boundarymain:sectionchoice} to \(D=B\) and its maximal
ideal.  A normal two-dimensional local ring is Cohen--Macaulay, so
the one-dimensional quotient by the resulting nonzerodivisor is
Cohen--Macaulay.  A generically reduced Cohen--Macaulay ring of
dimension one is reduced.

For the prescribed prime choose
\[
 y\in\mathfrak q\setminus\mathfrak q^2B_{\mathfrak q}
\]
avoiding the other prescribed primes.  These are again finite proper
\(k\)-linear avoidance conditions.
Choose \(x\in\mathfrak q\) such that
\(\omega=y\,dx-x\,dy\neq0\) generically and such that \(x\) is in no
other height-one prime containing \(y\).  The same argument using
\(x=yz\) proves that the differential condition is a proper-subspace
condition.  For \(f_c=x+cy\), every height-one zero other than
\(\mathfrak q\) is simple after excluding finitely many values of
\(c\), exactly as in the preceding proof.  In \(B_{\mathfrak q}\)
write \(x=ay\).  The element \(a+c\) is a unit for all but at most
one \(c\), so \(f_c\) also has valuation one at \(\mathfrak q\).
The quotient is generically reduced at every height-one point;
Cohen--Macaulayness again makes it reduced.
\end{proof}

\subsection{Components of a proper family over a complete trait}

\begin{lemma}
\label{c2boundarymain:components}
Let \(R=k[[\varpi]]\), \(K=\operatorname{Frac}(R)\), and let
\(\mathcal C\) be normal and finite locally free over
\(\mathbf P^1_R\).  Suppose its special fiber is generically reduced,
and its generic fiber is generically étale over \(\mathbf P^1_K\).
Then connected components of \(\mathcal C\), of \(\mathcal C_k\),
and of \(\mathcal C_K\) are naturally in bijection.
Each connected component of \(\mathcal C_K\) is geometrically integral.
These bijections commute with morphisms of such families.
\end{lemma}

\begin{proof}
First, idempotents on the special fiber lift uniquely through every
nilpotent thickening.  Therefore they give compatible idempotents
on \(\mathcal C_{R/(\varpi^{n+1})}\).
Proper formal existence and full faithfulness, applied to the
structure sheaf, identify its global sections with the inverse limit
of the sections on these thickenings.  The compatible idempotents
therefore lift to \(\mathcal C\).  Conversely, an idempotent on
\(\mathcal C\) is determined by its formal completion: the support of
its difference from another is closed, and a nonempty closed subset
proper over the local trait meets the special fiber.
Thus the clopen decompositions of \(\mathcal C\) and \(\mathcal C_k\)
agree.  Equivalently one may use Stein factorization over the
henselian trait.

A connected component \(\mathcal D\) of the normal Noetherian scheme
\(\mathcal C\) is integral.  Its generic fiber is a nonempty integral
curve, because \(\mathcal D\) is flat over \(R\); each connected
component meets both fibers.  Let \(F\) be its function field.
For a finite extension \(K_1/K\) contained in \(F\), let \(R_1\) be the
integral closure of \(R\) in \(K_1\).  It is a finite complete discrete
valuation ring, and its residue field is \(k\).
Normality of \(\mathcal D\) implies
\[
 R_1\subseteq\Gamma(\mathcal D,\mathcal O_{\mathcal D}),
\]
because an element integral over \(R\) is integral over every local
ring of \(\mathcal D\) and belongs to its common fraction field.
For a uniformizer \(\varpi_1\) of \(R_1\), write
\(\varpi=u\varpi_1^e\).  Since the residue fields agree,
\(e=[K_1:K]\).

At the generic point \(z\) of any component of the special fiber of
\(\mathcal D\), the normal local ring is a discrete valuation ring,
and generic reducedness says \(v_z(\varpi)=1\).
The displayed equation gives
\[
 1=v_z(\varpi)=e\,v_z(\varpi_1).
\]
Consequently \(e=1\) and \(K_1=K\).  Hence \(K\) is algebraically
closed in \(F\).  The generic étaleness hypothesis makes \(F/K(y)\)
separable for a coordinate \(y\) of \(\mathbf P^1_K\), so \(F/K\)
is separably generated.  It is therefore a regular field extension.

After an algebraic closure of \(K\), the generic fiber has one
generic component and is generically reduced.  It is finite flat
over a smooth curve; its local rings are Cohen--Macaulay of
dimension one, so it has no embedded associated points.
It is consequently reduced and irreducible, hence integral.
This proves the stronger geometric integrality assertion, without
assuming geometric regularity of the curve.
All decompositions used in the argument are decompositions by
idempotents or irreducible components, so the resulting bijections
are natural under morphisms.
\end{proof}

\subsection{A complete local surface with an original boundary}

For a complete normal local \(k\)-domain \(B\) and a proper closed
subset \(Z\), write
\[
 W_B=\operatorname{Spec}B\setminus(Z\cup\{\mathfrak m_B\}),
 \qquad
 G(B,Z)=\pi_1(W_B)\big/
 \overline{\langle\!\langle
 P_{\mathfrak p}\mid \mathfrak p\in Z,\ 
                         \operatorname{ht}\mathfrak p=1
 \rangle\!\rangle}.
\]
Only the codimension-one boundary of this fixed local ring is used.

\begin{proposition}
\label{c2boundarymain:localsurface}
If \(B\) has dimension two, then \(G(B,Z)\) is topologically finitely
generated.
\end{proposition}

\begin{proof}
We give the functorial construction, since its compatibility for all
covers will also be needed globally.  Replace \(Z\cup\{\mathfrak m_B\}\)
by its reduced structure.  Its nonclosed points are finitely many
height-one primes.  Choose \(\varpi_B\) as in
Lemma~\ref{c2boundarymain:goodsection}, avoiding those primes.
Via \(\varpi\mapsto\varpi_B\), regard \(B\) as an \(R=k[[\varpi]]\)-algebra.
Put \(\overline B=B/\varpi B\).  This is a reduced complete curve ring,
and its finite normalization is
\[
 \overline B^{\,\nu}=\prod_{j=1}^b k[[t_j]].
\]
The conductor contains
\(\prod_j t_j^{N_0}k[[t_j]]\) for some \(N_0\).
Choose \(N\geq N_0\) prime to \(p\), and lift the tuple
\((t_j^N)_j\) to \(y\in B\).  The ideal \((\varpi,y)\) is primary
for the maximal ideal.  Completeness makes \(B\) finite over
\[
 B_0=R[[y]].
\]
The map is injective by dimension, and the Cohen--Macaulay
two-dimensional \(B\) is a finite free \(B_0\)-module.
Let \(\Omega\) be the \(\varpi\)-adic completion of \(B_0[1/y]\).
It is a complete discrete valuation ring with residue field \(k((y))\).
The finite free algebra \(B\otimes_{B_0}\Omega\) is étale, because
its reduction is
\[
 \overline B[1/y]=\prod_{j=1}^b k((t_j)),
 \qquad t_j^N=y,
\]
which is étale over \(k((y))\).

Let \(E\to W_B\) be a finite cover classified by \(G(B,Z)\), and let
\(B_E\) be the normalization of \(B\) in its generic algebra.
It is finite and is a product of complete normal local domains of
dimension two.  It is finite free over \(B_0\).
The image of
\(\operatorname{Spec}(B\otimes_{B_0}\Omega)\) in
\(\operatorname{Spec}B\) consists of generic points and generic
points of \(\varpi=0\); these lie in \(W_B\), since \(\varpi_B\)
avoids the divisorial boundary.  Thus
\[
 B_E\otimes_{B_0}\Omega
\]
is finite étale over \(B\otimes_{B_0}\Omega\), hence over \(\Omega\).
Its residue algebra
\[
 L_E=B_E\otimes_{B_0}k((y))
\]
is finite étale over \(k((y))\).

Fix once and for all a quasi-inverse of Katz's equivalence from
special finite étale covers of \(\mathbf G_{m,k}\) to finite étale
covers of \(k((y))\), using the coordinate inversion that places the
local puncture at \(y=0\).
The special extension of \(L_E\) is tame at \(y=\infty\).
For \(R_n=R/(\varpi^{n+1})\), lift it uniquely as a finite étale
algebra on \(\mathbf G_{m,R_n}\).  At infinity its normalized
completed local algebras are
\[
 \prod_i k[[u^{1/e_i}]],\qquad u=y^{-1},\quad (e_i,p)=1.
\]
Use the lifts \(\prod_i R_n[[u^{1/e_i}]]\).
A map between tame local factors has the form
\(v=\zeta(v')^a\), with an appropriate root of unity \(\zeta\in k\);
the same formula lifts it over every \(R_n\).
Consequently the infinity pieces are functorial as well.

On \(\mathbf P^1_{R_n}\) glue the following finite locally free
algebras: \(B_E/\varpi^{n+1}B_E\) on the completion at \(y=0\);
the Katz extension on \(\mathbf G_{m,R_n}\); and the Kummer algebra
on the completion at infinity.
On the punctured discs the identifications are the unique étale
lifts of their residue identifications.  Beauville--Laszlo gluing
applies because \(y\), and respectively \(u\), is a nonzerodivisor
in the polynomial ring over \(R_n\).  It applies despite the
nilpotents in \(R_n\).
Full faithfulness glues the multiplication, unit, and all morphisms.
The algebras for varying \(n\) are compatible.  Proper existence on
\(\mathbf P^1_R\) algebraizes them, again with all algebra operations
and morphisms.  Write
\[
 \mathcal C_E=\operatorname{Spec}_{\mathbf P^1_R}\mathcal A_E,
 \qquad \mathcal C=\mathcal C_{W_B}.
\]
The algebras are finite locally free: this holds in the completion,
and the closed nonfree locus of a coherent algebra on the proper
base would meet the special fiber if it were nonempty.
We obtain finite morphisms \(\mathcal C_E\to\mathcal C\), functorially
in \(E\).

At the special points over \(y=0\) the completed local rings are the
factors of \(B_E\), hence normal.  Away from \(0\) and infinity the
special neighborhoods are étale over a regular surface; at infinity
their completions are \(R[[u^{1/e_i}]]\), also regular.
All points specialize to the special fiber by properness.
Excellence and descent of normality from the completed local rings
therefore make \(\mathcal C_E\) normal everywhere.
Its special fiber is generically reduced: its generic points are
seen on the étale overlap, or directly at the height-one primes over
\(\varpi\), where the original cover is étale.
Its generic fiber is generically étale over \(\mathbf P^1_K\),
as can be checked after the field extension \(K(y)\to\operatorname{Frac}\Omega\).

If \(E\) is connected, \(B_E\) is local.  Hence there is exactly one
point of \((\mathcal C_E)_k\) over \(y=0\).
Every irreducible component of that special fiber dominates
\(\mathbf P^1_k\), by finite flatness, so every component contains
that point.  The special fiber is connected.
Lemma~\ref{c2boundarymain:components} now shows that
\((\mathcal C_E)_K\) is geometrically integral.
In particular \(C=\mathcal C_K\) is geometrically integral.

We next identify a finite boundary independent of \(E\).
The auxiliary infinity points give a finite set \(T\) in \(C\).
For each height-one boundary prime \(\mathfrak p\) of \(B\),
the ring \(B/\mathfrak p\) is finite over \(R\), since \(\varpi\)
is a parameter on that complete local curve.
It gives a closed point of \(C\).
Here is the precise comparison with algebraization.
Let \(Q\) be the local ring of \(\mathcal C\) at its special point
over \(y=0\), so that \(\widehat Q=B\), and let
\(\mathfrak a=Q\cap\mathfrak p\).
The image \(Q/\mathfrak a\) in \(B/\mathfrak p\) is an \(R\)-submodule
of a finite \(R\)-module, hence finite and closed.
It is also dense: the maximal-ideal topology of \(B/\mathfrak p\)
is equivalent to its \(\varpi\)-adic topology, and \(Q\) is dense
in \(B\).  Thus
\[
 Q/\mathfrak a=B/\mathfrak p,\qquad
 \mathfrak a\widehat Q=\mathfrak p.
\]
The height-one local map
\(Q_{\mathfrak a}\to B_{\mathfrak p}\) consequently has
ramification index one and identical residue field.
Its completed discrete valuation rings are isomorphic: a local
map of complete discrete valuation rings with identical residue
field and ramification index one is an isomorphism by successive
approximation modulo powers of a uniformizer.
Tameness of the normalized cover at \(\mathfrak p\) is exactly
tameness at the corresponding point of \(C\).
Let \(Z_K\) be this finite set of points together with \(T\).

The morphism \(C_E=(\mathcal C_E)_K\to C\) is finite étale away from
\(Z_K\) and tame there.  To check this at any closed point \(c\) of
\(C\), its closure in \(\mathcal C\) is finite over \(R\), hence has
one closed point.  Its local ring modulo the prime of \(c\) is already
complete over \(R\); completing at the special point therefore gives
the same height-one residue field and a faithfully flat local map.
If the point specializes to \(0\), the assertion is the assertion for
\(B_E/B\) just proved.  If it specializes elsewhere, it follows from
the étale or Kummer piece.  This checks all generic-fiber points.

The assignment \(E\mapsto C_E|_{C\setminus Z_K}\) is an exact functor
of covering categories.  It preserves the final object and finite
disjoint unions.  For a fiber product or a finite group quotient,
the comparison morphism is a morphism of finite étale covers of
the normal curve \(C\setminus Z_K\); it suffices to test it at its
generic point.  After the faithfully flat field extension
\(K(y)\to\operatorname{Frac}\Omega\), it is the ordinary pullback
of covers from \(W_B\), which preserves those operations.
This avoids any claim that normalization commutes with tensor
products at the closed point of \(B\).
The intermediate forgetful functor from covers of
\(B\otimes_{B_0}\Omega\) to covers of \(\Omega\) does not preserve
the final object; the comparison concerns fiber products over the
specified intermediate object.  The final functor above does
preserve the final object because \(\mathcal C=\mathcal C_{W_B}\).
A cover of degree \(n\) remains of degree \(n\) over this base,
as is checked on the annular algebra.  Thus no change of fiber
cardinality is hidden in the Galois-category passage.

Let \(\widetilde C\) be the normalization of
\((C\otimes_K\overline K)_{\mathrm{red}}\), and let
\(\widetilde Z\) be the inverse image of \(Z_K\).
It is a smooth connected projective curve over \(\overline K\).
Pullback gives an exact functor to finite covers of
\(\widetilde C\setminus\widetilde Z\) tame along \(\widetilde Z\);
tameness is stable under dominant extensions of discrete valuation
rings.  This functor preserves connected objects.
Indeed \(C_E\otimes_K\overline K\) is integral when \(E\) is connected;
on the dense open where geometric normalization is an isomorphism its
pullback is integral, and every component of the finite étale pullback
dominates the base curve.  There can be no extra component supported
only over the omitted finite subset.
The covering criterion therefore gives a surjection
\[
 \pi_1^t(\widetilde C\setminus\widetilde Z)\longrightarrow G(B,Z).
\]
The source is finitely generated by the tame curve theorem.
This proves the proposition.
\end{proof}

\subsection{Surface sections retaining a prescribed branch}

\begin{proposition}
\label{c2boundarymain:surfacecut}
Let \(A\) be a complete normal local \(k\)-domain of dimension
\(d\geq2\), and \(Y\subsetneq\operatorname{Spec}A\) a closed subset
containing its closed point.  Put \(W=\operatorname{Spec}A\setminus Y\).
There are finitely many complete normal local \(k\)-domains \(B_a\)
of dimension two, finite normalizations of quotients of \(A\), such
that \(G(A,Y)\) is generated by the images of the groups
\(G(B_a,Y_a)\) and finitely many additional elements.
Here \(Y_a\) is the inverse image of \(Y\).

Suppose in addition that \(\mathfrak p\in W\) has
\(\dim A/\mathfrak p=1\) and \(A_{\mathfrak p}\) regular.
The \(B_a\) can be chosen so that \(\mathfrak p\) lies on exactly one
component, indexed by \(1\), with exactly one prime
\(\mathfrak q\subset B_1\) above it, and
\[
 \operatorname{Frac}(B_1/\mathfrak q)
       =\operatorname{Frac}(A/\mathfrak p).
\]
No other \(B_a\) has a point over \(\mathfrak p\).
\end{proposition}

\begin{proof}
For \(d=2\) use \(B_1=A\).
Let \(d\geq3\).  Let \(Y_1\) be the union of the divisorial components
of \(Y\), and \(Y_2\) the union of its other irreducible components.
Give them their reduced structures.  Put
\[
 D=\mathcal O(Y_1),\qquad
 W_{\mathrm{bad}}=Y_2\cup(\operatorname{Sing}(\operatorname{Spec}A)
                                           \cap Y_1).
\]
The dimension of \(W_{\mathrm{bad}}\) is at most \(d-2\).
We choose \(f_1,\ldots,f_{d-2}\), part of a system of parameters, so that
\[
 S=V(f_1,\ldots,f_{d-2})
\]
meets \(W_{\mathrm{bad}}\) only at the closed point, and at each
nonclosed point \(z\in S\cap Y_1\) the ring \(A_z\) is regular and
a local equation \(g\) of \(Y_1\), together with the \(f_i\), is a
regular system of parameters.

Here are the choices and the required dimension checks.
Starting with \(D_0=D\), choose \(f_j\) by
Lemma~\ref{c2boundarymain:sectionchoice} so that
\(D_{j-1}/f_jD_{j-1}\) is generically reduced, and put
\(D_j=(D_{j-1}/f_jD_{j-1})_{\mathrm{red}}\).
Its dimension is \(d-1-j\).
The nonreduced locus \(N_j\) of that intermediate quotient has
dimension at most \(d-2-j\).
At step \(j\), avoid the nonmaximal minimal primes of
\(A/(f_1,\ldots,f_{j-1})\), of the current cut of
\(W_{\mathrm{bad}}\), and of the current cuts of all earlier \(N_i\).
Their dimensions decrease at every subsequent step.
Thus the final \(S\) meets all those bad sets only at the closed point.
Its irreducible components have dimension two.
At a nonclosed point \(z\in S\cap Y_1\), the ring
\(D_z/(f_1,\ldots,f_{d-2})\) is a reduced Artinian local ring,
hence a field.  Since \(\dim D_z=d-2\), it follows that \(D_z\)
is regular with the indicated parameters.
The ambient \(A_z\) is regular because \(z\notin W_{\mathrm{bad}}\);
its height-one ideal for \(Y_1\) is principal.
The equation \(g\) together with the \(f_i\) is then a regular
system of parameters of \(A_z\).
If \(Y_1\) is empty, only the parameter and \(W_{\mathrm{bad}}\)
avoidance conditions are needed.

For a prescribed branch take every \(f_j\) in \(J=\mathfrak p\).
On each quotient of \(D\) occurring above, \(J\) is primary for
the maximal ideal: the only point of \(Y\) containing
\(\mathfrak p\) is the closed point, since
\(\dim A/\mathfrak p=1\) and \(\mathfrak p\notin Y\).
None of the other primes to be avoided contains \(J\).
For those coming from intermediate components of \(S\), this
follows because their quotient has dimension at least three,
whereas \(A/\mathfrak p\) has dimension one.
For those in \(Y\), it follows from the preceding intersection
property.
At stage \(j\) impose in addition that \(f_j\) have nonzero class in
\[
 \mathfrak p A_{\mathfrak p}/
  \bigl(\mathfrak p^2 A_{\mathfrak p}
                   +(f_1,\ldots,f_{j-1})A_{\mathfrak p}\bigr).
\]
The inverse image of zero is a proper \(k\)-linear subspace of
\(\mathfrak p\), since \(A_{\mathfrak p}\) is regular of dimension
\(d-1\).  The strengthened avoidance in
Lemma~\ref{c2boundarymain:sectionchoice} allows this requirement.
Thus \(S\) is regular of dimension one at \(\mathfrak p\).

Let \(E\to W\) be a connected cover classified by \(G(A,Y)\).
Its normalization \(A_E\) is a complete normal local domain of
dimension \(d\).  The complete-intersection connectedness theorem
of SGA 2 shows that
\[
 S_E=\operatorname{Spec}A_E/(f_1,\ldots,f_{d-2})
\]
remains connected after removal of its closed point.
At each nonclosed point \(z\in S\cap Y_1\),
Lemma~\ref{c2boundarymain:strictkummer} shows that \(S_E\) is regular
at the points above \(z\), and its cover of \(S\) is tame there.
There are only finitely many such points on the punctured \(S\).
They are locally irreducible in \(S_E\).
Removing them cannot disconnect the connected punctured \(S_E\):
otherwise the closures of two complementary open pieces would meet
at one of the removed locally irreducible points, which is impossible.
The pullback of \(E\) to \(S\setminus Y\) is therefore connected.
This proves the surjection
\[
 \pi_1(S\setminus Y)\longrightarrow G(A,Y).
\]

Normalize the reduced irreducible components of \(S\), obtaining the
finite local rings \(B_a\).  Their open complements \(V_a\) give a
finite surjective morphism
\(\coprod_a V_a\to S\setminus Y\).
At boundary points away from the closed points, the preceding
strict-local calculation shows that pullbacks of the original
allowed covers are tame.  There are no new height-one points over a
closed point under this finite normalization: those fibers are
zero-dimensional.  Thus the image of each \(\pi_1(V_a)\) in
\(G(A,Y)\) factors through \(G(B_a,Y_a)\).
Lemma~\ref{c2boundarymain:descent} supplies the claimed finite set
of additional generators.

In the prescribed-branch case, regularity of \(S\) at
\(\mathfrak p\) makes it lie on one irreducible component only,
and normalization is an isomorphism near that point.
There is exactly one prime \(\mathfrak q\) above it on that
component and no prime above it on the others.
Equality of the residue fields at these generic curve points is
the displayed equality of fraction fields.
\end{proof}

In particular, Proposition~\ref{c2boundarymain:localsurface} and
Proposition~\ref{c2boundarymain:surfacecut} prove finite generation of
the original-boundary groups of these complete equal-characteristic
normal local rings.  In the global argument it is essential to retain
one specified branch on one specified surface; merely knowing that
each local group is finitely generated would not control the wild
punctures of the global curve.

\subsection{A projective curve and the local incidence graph}

Assume \(\operatorname{char}k=p>0\), \(d=\dim X\geq2\), and put
\(G=Q(X,Y)\).  Chow's lemma gives a proper birational morphism
\(\pi:X'\to X\) with \(X'\) normal and projective.  It is an
isomorphism over a neighborhood of each codimension-one point
of the normal \(X\).
Choose one general complete-intersection curve \(D\) of codimension
\(d-1\) for a sufficiently ample embedding of \(X'\).
It is smooth and connected, lies in the regular locus of \(X'\),
avoids prescribed codimension-two closed sets, and meets each
divisorial component of \(\pi^{-1}(Y)\) transversely at a regular
point on no other boundary component.  Include in the avoided set
the bad loci on the strict transforms of original divisors, including
their intersection with the nonisomorphism locus of \(\pi\).
The generic point of \(D\) maps to a regular point of \(U\) where
\(\pi\) is an isomorphism.

Let \(T\) be the points of \(D\cap\pi^{-1}(Y)\) on divisors mapping
onto divisors of \(X\), and let \(\Sigma\) be the other points.  Set
\[
 D^\circ=D\setminus(T\cup\Sigma).
\]
Different points of \(\Sigma\) may have the same image in \(X\);
they remain separate marked branches.
The map from \(D\) to its image in \(X\) is proper, nonconstant and
quasi-finite, hence finite; it is birational.  Thus \(D\) normalizes
its image.

For \(s\in\Sigma\), put
\[
 x_s=\pi(s),\quad A_s=\widehat{\mathcal O}_{X,x_s},\quad
 U_s=\operatorname{Spec}A_s\setminus Y_s,
\]
where \(Y_s\) is the inverse image of \(Y\).
The ring \(A_s\) is complete normal of dimension \(d\), with residue
field \(k\).  Its marked branch is
\[
 \mathfrak p_s=\ker(A_s\to\widehat{\mathcal O}_{D,s}),\qquad
 \widehat{\mathcal O}_{D,s}=k[[\tau_s]].
\]
Excellence of the image curve makes finite normalization commute
with completion, and gives
\[
 \operatorname{Frac}(A_s/\mathfrak p_s)=k((\tau_s)).
\]
The point \(\mathfrak p_s\) lies in \(U_s\), and
\((A_s)_{\mathfrak p_s}\) is regular: its contraction lies in the
regular generic part of the image curve, and completion is a
regular homomorphism.

An allowed cover of \(U\) pulls back to a cover classified by
\(G(A_s,Y_s)\).  A height-one prime of \(A_s\) over \(Y\)
contracts to a height-one prime of \(\mathcal O_{X,x_s}\):
flatness excludes larger height, and the nonzero boundary ideal
excludes height zero.  The map of local discrete valuation rings
is regular and preserves tameness.  In particular a higher-codimension
part of \(Y\) creates no height-one boundary under completion.
Choose base points and paths through
\(\operatorname{Spec}k((\tau_s))\) so all the homomorphisms below
use the same marked branches.

\begin{lemma}
\label{c2boundarymain:globalgraph}
The images of \(\pi_1(D^\circ)\) and \(G(A_s,Y_s)\), for
\(s\in\Sigma\), topologically generate \(G\).
\end{lemma}

\begin{proof}
Let \(E\to U\) be a connected allowed cover with fiber \(F\).
Its normalizations \(X_E\) and \(X'_E\) over \(X\) and \(X'\) are
integral and normal, and \(X'_E\) is projective.
The inverse image
\[
 D'_E=D\times_{X'}X'_E
\]
is connected by Fulton--Lazarsfeld
\cite[Theorem 2.1(A)]{c2boundarymain:fl}, applied to
\(X'_E\to X'\hookrightarrow\mathbf P^N\): the linear subspace
defining \(D\) has codimension \(d-1<d\).
The curve \(D\) was fixed independently of \(E\).

A second proof uses SGA 2.  The full section ring of
the pulled-back ample line bundle is a normal finitely generated
graded domain of dimension \(d+1\).  Its completion at the vertex
is normal.  Cutting by the \(d-1\) section equations gives a
connected punctured cone by
\cite[Exposé XIII, 2.4]{c2boundarymain:sga2}; its surjection to
the projective zero scheme gives the same connectedness.

Every irreducible component of \(D'_E\) has dimension at least one
by the height theorem for \(d-1\) equations, and at most one by
finiteness over \(D\); it therefore dominates \(D\).
The open \(D_E^\circ=E\times_U D^\circ\) is dense in every component.
At points over \(T\), Lemma~\ref{c2boundarymain:strictkummer}
makes \(D'_E\) regular.  Distinct closures of components of
\(D_E^\circ\) can therefore meet only over \(\Sigma\).

Make a graph with first vertices the components of \(D_E^\circ\);
for each \(s\), second vertices the components of \(E\times_U U_s\);
and edges the points of
\[
 E\times_U\operatorname{Spec}k((\tau_s)).
\]
An edge has its natural endpoint of each type.
The second vertices correspond to points of \(X_E\) over \(x_s\):
the completed finite algebra is the product of their completed
normal local domains, and the relevant open in each factor is
nonempty and integral.
All branches of \(D'_E\) at one point over \(s\) map to the same
point of \(X_E\).  Their formal field factors thus give edges
incident to the same second vertex.
Connectedness of \(D'_E\), and the location of its intersections,
put all first vertices in one graph component.
Every second vertex has an edge, since a nonempty connected finite
étale cover of the connected \(U_s\) is surjective and meets
\(\mathfrak p_s\).  The graph is connected.

The vertices are the respective subgroup orbits in \(F\).
Its component relation is the equivalence relation generated by
these orbits.  The proposed subgroup is therefore transitive on
every connected allowed cover, and hence equals \(G\).
\end{proof}

Apply Proposition~\ref{c2boundarymain:surfacecut} to
\((A_s,Y_s,\mathfrak p_s)\), writing its surfaces
\(B_{s,1},\ldots,B_{s,r_s}\).  Put \(B_s=B_{s,1}\) and
\(V_s=\operatorname{Spec}B_s\setminus Y_{s,1}\).
The unique retained prime \(\mathfrak q_s\) has
\[
 \operatorname{Frac}(B_s/\mathfrak q_s)=k((\tau_s)).
\]
Use paths through this same field for the homomorphisms of its
local group to \(G\).  Define
\[
 H=\overline{\left\langle
   \operatorname{im}\pi_1(D^\circ),\
   \operatorname{im}G(B_s,Y_{s,1})\ (s\in\Sigma)
 \right\rangle}\subseteq G.
\]
The other surface groups, with \(a\neq1\), are finitely generated
by Proposition~\ref{c2boundarymain:localsurface}.
Together with finitely many descent elements, their images and
\(H\) generate \(G\).  The other surfaces have not been discarded:
their finite generating sets will be added at the end.
It remains to prove finite generation of \(H\).

\subsection{One fixed proper family for the global subgroup}

\begin{proposition}
\label{c2boundarymain:globalpatch}
The subgroup \(H\) is topologically finitely generated.
\end{proposition}

\begin{proof}
If \(\Sigma\) is empty, the restrictions to \(D^\circ=D\setminus T\)
are tame at \(T\), so \(H\) is an image of a tame curve group.
Assume \(\Sigma\neq\varnothing\).

\paragraph{The common parameter.}
Choose \(\varpi_s\in\mathfrak q_s\) by
Lemma~\ref{c2boundarymain:goodsection}, with
\(B_s/\varpi_sB_s\) reduced and \(\varpi_s\) outside all
height-one primes of \(Y_{s,1}\).
Regard all \(B_s\) as algebras over the same \(R=k[[\varpi]]\),
using \(\varpi\mapsto\varpi_s\), and write
\[
 (B_s/\varpi_sB_s)^\nu=\prod_{j=1}^{b_s}k[[t_{s,j}]].
\]
The branch \(j=1\) is \(\mathfrak q_s\), with normalized complete
ring \(k[[\tau_s]]\).

Choose \(N\), prime to \(p\), larger than the finitely many conductor
bounds.  For sufficiently large such \(N\), Riemann--Roch supplies
a rational function \(g\) on \(D\) with a pole of exact order
\(N\) at every \(s\in\Sigma\) and no other pole.
Indeed the spaces imposing smaller pole order at any specified
point are proper linear subspaces of
\(H^0(D,\mathcal O_D(N\sum_{s\in\Sigma}s))\); avoid their finite
union over \(k\).
Set \(y=g^{-1}\).  Since \(N\) is prime to \(p\), its leading
unit at \(s\) has an \(N\)-th root in \(k[[\tau_s]]\).
Choose \(t_{s,1}\) with \(y=t_{s,1}^N\).
Choose parameters on the other branches.  The conductor condition
lifts \((t_{s,j}^N)_j\) to an element, also called \(y\), of \(B_s\).
Every \(B_s\) is then finite free over \(R[[y]]\), with its
retained branch using exactly the global rational function \(y\).
These choices are fixed before any cover is considered.

\paragraph{The functorial family.}
For an allowed cover \(E\to U\), let \(B_{s,E}\) normalize \(B_s\)
in \(E\times_U V_s\).
Let \(D_E\) normalize \(D\setminus\Sigma\) in
\(E\times_U D^\circ\).  It is a smooth, possibly disconnected
\(k\)-curve, finite over \(D\setminus\Sigma\) and tame over \(T\).
On \(\mathbf P^1_{R_n}\setminus\{y=0\}\), use the algebra of
\(D_E\times_k\operatorname{Spec}R_n\), together with the Katz
extensions for the branches \(j\geq2\), completed tamely at their
auxiliary infinities as in
Proposition~\ref{c2boundarymain:localsurface}.
The map \(D\setminus\Sigma\to\mathbf P^1_k\setminus\{0\}\) need
not be étale.  It is finite, and these smooth curve algebras are
finite locally free over the regular one-dimensional base.
That is the hypothesis needed for module gluing.

On the formal neighborhood of \(y=0\), use
\[
 \prod_{s\in\Sigma} B_{s,E}/\varpi^{n+1}B_{s,E}.
\]
On \(R_n((y))\), both pieces are the unique étale lift of
\[
 \prod_{s\in\Sigma}\prod_{j=1}^{b_s}
  \mathcal O\bigl(E\times_U
                   \operatorname{Spec}k((t_{s,j}))\bigr).
\]
For \(j=1\) this is the actual formal field of the global curve
cover; for \(j\geq2\) it is the Katz extension.
Beauville--Laszlo gluing and proper formal existence produce
finite locally free algebras on \(\mathbf P^1_R\), with all maps
in \(E\), and hence proper curves
\[
 \mathcal C_E,\qquad \mathcal C=\mathcal C_U.
\]
No base extension or curve depending on \(E\) is chosen.

\paragraph{Normality and components.}
At the special points over \(y=0\) the completed local rings are
the normal complete factors of \(B_{s,E}\).
At other special points of the main part, the completed local
rings are those of \(D_E\times_k R\), hence regular.
At the auxiliary points they are étale or tame Kummer regular
rings.  Properness, excellence, and these completed local
calculations show that \(\mathcal C_E\) is normal everywhere.
Its special fiber is generically reduced, as is seen on the
étale overlap and the formal constant smooth pieces.
After \(K(y)\to\operatorname{Frac}\Omega\), with \(\Omega\) the
\(\varpi\)-adic completion of \(R[[y]][1/y]\), the generic algebra
is a product of finite étale algebras.  Finite étaleness descends
over a field extension.  Thus the generic fiber is generically
étale over \(\mathbf P^1_K\).

The normalization of \(\mathcal C_k\) is \(D\) together with one
projective line for every auxiliary branch \(j\geq2\).
At the marked point \(s\), the completed local ring of
\(\mathcal C_k\) is \(B_s/\varpi_sB_s\), with \(D\) giving its
branch \(j=1\).  Every auxiliary part is therefore attached to
the connected main curve, so \(\mathcal C_k\) is connected.
Lemma~\ref{c2boundarymain:components} proves that
\(C=\mathcal C_K\) is geometrically integral.
For every \(E\), it also identifies the components of
\(\mathcal C_E\), \((\mathcal C_E)_k\), and
\((\mathcal C_E)_K\), and makes each generic component
geometrically integral.

\paragraph{The fixed horizontal boundary.}
There is a finite set \(Z\subset C\), independent of \(E\), outside
which \(C_E=(\mathcal C_E)_K\to C\) is étale and at which it is
tame.  It consists of three kinds of points: the auxiliary
infinity points; horizontal points obtained from the formal
constant sections at \(T\); and horizontal points from the
height-one boundary primes in the \(B_s\).

For the last kind, \(B_s/\mathfrak p\) is finite over \(R\).
The density and finite-submodule argument in
Proposition~\ref{c2boundarymain:localsurface} identifies it with
the quotient of the corresponding algebraic local ring by its
contracted prime.  For a point of \(T\), the completed ring is
\(R[[a]]\) with formal section \(a=0\), whose quotient is \(R\);
the same argument algebraizes it to a horizontal point.
Auxiliary infinity sections have the same property.
Only the formal family near the special fiber is being called
constant here.  No global trivialization of the algebraized open
complement of \(y=0\) is assumed.

The local map of discrete valuation rings at such a horizontal
point has ramification index one and identical residue field.
Its completed discrete valuation rings are therefore isomorphic,
so the tame condition is unchanged.
For any other generic-fiber point, its closure is finite over \(R\)
and has one special point.  Completing there reduces étaleness
to the local étale, formal constant-curve, or Kummer piece;
faithful flatness proves it at the original point.
This checks the assertion about \(Z\) on the entire generic fiber.

\paragraph{The special-fiber component graph.}
For the geometric fiber \(F_E\) of \(E\), form the graph with
first vertices the components of \(E\times_U D^\circ\),
second vertices the components of \(E\times_U V_s\) for every
\(s\), and edges the points of
\[
 E\times_U\operatorname{Spec}k((\tau_s)).
\]
Second vertices are the complete local factors of \(B_{s,E}\).
The edges are exactly their retained branches \(j=1\), incident
also to the appropriate main curve component.
Every second vertex has an edge: its connected finite étale
cover of \(V_s\) is surjective and meets \(\mathfrak q_s\).

For \(j\geq2\), each connected Katz extension of a local field
factor has exactly one point over its local puncture after
normalization.  Hence its proper auxiliary curve component is
attached to exactly one second vertex.  These auxiliary curves
neither join two previously distinct vertices nor create a
component with no retained branch.
All special branches of one complete local factor meet its
closed point.  Consequently the connected components of
\((\mathcal C_E)_k\) are exactly the components of this graph.

Under our chosen paths, the first and second vertices are the
orbits in \(F_E\) of \(\pi_1(D^\circ)\) and
\(G(B_s,Y_{s,1})\), respectively.  Their generated equivalence
relation is the orbit relation of \(H\).  We have therefore
identified the special-fiber components with \(H\backslash F_E\).
The identification is functorial: maps of covers induce maps
of curve components, complete local factors, and branch fields
preserving all incidences.  In particular it commutes with deck
transformations and with refinements of Galois covers.

\paragraph{Exactness and the equivariant orbit comparison.}
The generic-field test from
Proposition~\ref{c2boundarymain:localsurface} shows that
\[
 E\longmapsto C_E|_{C\setminus Z}
\]
preserves the final object, finite disjoint unions, fiber products
and quotients by finite groups of automorphisms.
Both sides of each comparison are finite étale over \(C\setminus Z\).
After \(K(y)\to\operatorname{Frac}\Omega\), it is ordinary pullback
of covers to the common local annular algebra, where these
operations commute.  Exactness is asserted in this covering
category, not for normalization at singular closed points.

Let \(\widetilde C\) normalize
\((C\otimes_K\overline K)_{\mathrm{red}}\), and let
\(\widetilde Z\) be the inverse image of \(Z\).
It is a smooth connected projective curve.  Pullback gives an
exact functor to covers of
\(\widetilde C\setminus\widetilde Z\) tame at \(\widetilde Z\).
Each geometrically integral component of \(C_E\) stays connected
after normalization of the base: on the dense open where
normalization is an isomorphism its pullback is integral, while
finite étaleness prevents an extra component supported over the
complement.  We obtain natural bijections
\[
 \pi_0\!\left(C_E\times_C
       (\widetilde C\setminus\widetilde Z)\right)
   \simeq\pi_0((\mathcal C_E)_k)
   \simeq H\backslash F_E.
\]
The exact functor induces, up to inner automorphism, a homomorphism
\[
 \rho:\pi_1^t(\widetilde C\setminus\widetilde Z)\longrightarrow G.
\]
Its image \(J\) is closed and finitely generated, since its source
is a tame curve group.

For an open normal subgroup \(N\subset G\), take the Galois cover
\(E_N\) with group \(\Gamma=G/N\) and identify its fiber with the
left \(G\)-set \(\Gamma\).
Deck transformations act on the right.
The natural component identifications give isomorphisms of right
\(\Gamma\)-sets
\[
 J_N\backslash\Gamma\simeq H_N\backslash\Gamma,
\]
where subscripts denote images in \(\Gamma\).
Equivariance identifies stabilizers up to conjugacy, so \(J_N\)
and \(H_N\) are conjugate in \(\Gamma\).
Equality only of the numbers of components would not prove this;
the deck action is essential.

For each \(N\) let
\[
 K_N=\{g\in G:(gHg^{-1})N/N=JN/N\}.
\]
These are nonempty closed subsets.
For finitely many \(N_i\), the common quotient for
\(M=\bigcap_iN_i\) gives
\(K_M\subseteq\bigcap_iK_{N_i}\).
Compactness provides \(g\in\bigcap_NK_N\).
Closedness of \(H\) and \(J\), and equality of their images in all
finite quotients, imply \(gHg^{-1}=J\).
Thus \(H\) is finitely generated.
The graph identifications were compatible with refinements;
the compactness step in fact needs only the existence of a
conjugator in each common finite quotient.
\end{proof}

\subsection{Finite generation and the codimension-two consequence}

\begin{proof}[Proof of Theorem~\ref{c2boundarymain:main}]
In characteristic zero, \(p=1\).
Orgogozo's Theorem 4.11 gives finite generation, indeed finite
presentation in its prime-to-\(p\) category, of the full
\(\pi_1(U)\).  Wild inertia is trivial, so it equals \(Q(X,Y)\).
No projectivity of \(X\) is assumed in this application.

In positive characteristic the dimension-zero case is immediate.
In dimension one, a normal proper connected curve over the perfect
field \(k\) is smooth and projective, and the tame curve theorem
applies.
For \(d\geq2\), use the construction above.
Lemma~\ref{c2boundarymain:globalgraph} and
Proposition~\ref{c2boundarymain:surfacecut} express \(G\) as
generated by \(H\), the images of finitely many other local surface
groups, and finitely many descent elements.
The surface groups are finitely generated by
Proposition~\ref{c2boundarymain:localsurface}, and \(H\) by
Proposition~\ref{c2boundarymain:globalpatch}.
The union of their finite generating sets and the extra elements
is a finite generating set for \(G\).

The points of \(\Sigma\) account for the uncontrolled exceptional
boundary of the projective modification.
Their wild inertia was neither declared tame nor assumed finite:
it was retained in the local covering categories and incorporated
into one functorial proper-curve family.
The conclusion therefore concerns exactly the original-boundary
quotient in the statement.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c2boundarymain:codimtwo}]
There is no height-one point of \(X\) in \(Z\).
The family of wild inertia groups to be killed is empty, so
\[
 Q(X,Z)=\pi_1(X\setminus Z).
\]
Apply Theorem~\ref{c2boundarymain:main}.
This proves finite generation of the full group.
It makes no finite generation assertion about
\(\ker(\pi_1(X\setminus Z)\to\pi_1(X))\).
\end{proof}

\subsection{Finite generation from a finite affine cover}
\label{c2boundarymain:opencoversection}

The following argument makes the possibly nonseparated scope of
Corollary~\ref{c2boundarymain:compound} explicit.
Only the affine instance of Orgogozo's Theorem 4.11 is needed.
Thus no convention about whether an algebraic scheme is separated
enters the finite generation conclusion.

\begin{lemma}
\label{c2boundarymain:opengeneration}
Let \(V\) be a connected Noetherian scheme, covered by finitely many
connected nonempty open subschemes \(U_1,\ldots,U_r\).
Then \(\pi_1(V)\) is topologically generated by the images of the
\(\pi_1(U_i)\), with suitable base-point paths, and finitely many
additional elements.  One may use at most
\[
 \sum_{1\leq i<j\leq r}\#\pi_0(U_i\cap U_j)
\]
additional elements.
\end{lemma}

\begin{proof}
Each intersection is a Noetherian topological space and has only
finitely many irreducible components, hence only finitely many
connected components.  These connected components are open and
closed in that intersection.  Thus the displayed number is finite;
affineness of intersections is not being assumed.

Choose a geometric point \(v\) of \(V\) and geometric points \(u_i\)
of \(U_i\).  Choose étale paths \(\alpha_i\) from \(v\) to \(u_i\)
in \(V\), to regard every \(\pi_1(U_i,u_i)\) as a subgroup image
of \(\pi_1(V,v)\).
For each connected component \(C\) of each nonempty
\(U_i\cap U_j\), choose one geometric point \(c\) of \(C\).
Choose paths inside \(U_i\) and \(U_j\) from \(u_i\) and \(u_j\)
to \(c\).  Comparing their composites with \(\alpha_i\) and
\(\alpha_j\) gives a loop \(\gamma_C\) at \(v\).
All these choices are made once, independently of any cover.
The paths exist because the corresponding schemes are connected
and locally Noetherian, so their geometric fiber functors are
isomorphic.

Let \(L\) be the closed subgroup generated by those local images
and all the finitely many \(\gamma_C\).
We show that it acts transitively on the fiber of every connected
finite étale cover \(E\to V\).
The connected components of \(E\times_V U_i\) are open subsets
of \(E\), and there are only finitely many of them.
They form a finite cover of \(E\) by connected open subsets.
Its intersection graph is connected: otherwise its vertices
could be partitioned into two nonempty families with no
intersection between them, giving a disconnection of \(E\).

An intersection between a component over \(U_i\) and one over
\(U_j\) contains a connected component of \(E\times_V C\) for
one of the chosen overlap components \(C\).
Such a component is nonempty finite étale over the connected
\(C\), hence surjective, and has a geometric point over the
chosen \(c\).
Within \(U_i\), points of the fiber in a given connected
component form an orbit of \(\pi_1(U_i)\).
On crossing to \(U_j\) through \(C\), the two identifications
with the fiber at \(v\) differ by the fixed loop \(\gamma_C\).
Thus all fiber points represented by adjacent vertices of the
connected intersection graph lie in the same \(L\)-orbit.
Every component over every \(U_i\) maps surjectively to \(U_i\),
so the chosen fibers meet every vertex.
It follows that \(L\) acts transitively on the whole fiber.

In particular take a connected Galois cover with group
\(\Gamma\), a finite quotient of \(\pi_1(V)\).
The image of \(L\) acts by left translation on \(\Gamma\);
transitivity forces that image to be \(\Gamma\).
Since \(L\) is closed and surjects to every finite quotient,
\(L=\pi_1(V)\), proving the lemma.
\end{proof}

\begin{corollary}
\label{c2boundarymain:nonseparated}
Let \(k\) be algebraically closed of characteristic exponent
\(p\geq1\).  For every connected finite-type \(k\)-scheme \(V\),
without a separation hypothesis, the group
\(\pi_1(V)^{(p')}\) is topologically finitely generated.
\end{corollary}

\begin{proof}
The scheme \(V\) is Noetherian and quasi-compact, so it has a
finite affine open cover.  Split its affine members into their
finitely many connected components; these components are open,
closed, and affine.  We obtain a finite connected affine cover
\(U_1,\ldots,U_r\).
All \(U_i\) are separated finite-type schemes, so the affine
instance of \cite[Theorem 4.11]{c2boundarymain:orgogozo} gives
finite generation of \(\pi_1(U_i)^{(p')}\).

Put \(\Pi=\pi_1(V)\) and \(P=\Pi^{(p')}\).
For each \(i\), the image of \(\pi_1(U_i)\) in \(P\) is a
closed pro-\((p')\) subgroup, since a closed subgroup of an
inverse limit of finite groups of order prime to \(p\) has
the same property.
The homomorphism \(\pi_1(U_i)\to P\) therefore factors through
the maximal prime-to-\(p\) quotient
\(\pi_1(U_i)^{(p')}\).
Explicitly, composing with any finite quotient of \(P\) gives
a finite image of order prime to \(p\); the kernel contains
the kernel of the maximal prime-to-\(p\) quotient.
Intersect these kernels over the finite quotients of \(P\).
Thus each local image in \(P\) is finitely generated.

Pass the generation statement of
Lemma~\ref{c2boundarymain:opengeneration} to \(P\).
Take finite generating sets for the finitely many local images,
and add the images of its finitely many overlap loops.
Their union is a finite generating set for \(P\).
When \(p=1\), every finite group has order prime to \(p\),
so this is the same proof for the full fundamental group.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c2boundarymain:compound}]
For affine \(V\), Orgogozo's Theorem~4.11 over the separably closed
field \(k\), of characteristic exponent \(p\geq1\), gives a topological
finite presentation of \(\pi_1(V)^{(p')}\), hence finite generation.
For an arbitrary connected finite-type \(k\)-scheme, apply
Corollary~\ref{c2boundarymain:nonseparated}, whose finite-open-cover proof
uses only that affine case.
The separate second clause is
Theorem~\ref{c2boundarymain:main}.
\end{proof}

\paragraph{Other finite-generation methods.}
Theorems~\ref{c2boundary:positive} and~\ref{c2boundary:small} are
proved independently of the argument above.
The theorem above concerns finite generation of the original-boundary
group; finite presentation of that group, finite generation of deletion
kernels, and algebraic-space extensions are separate assertions.
\space
\section{Birational descent of generator bounds}
\label{sec:birational-generator-bounds}
\paragraph{Methods.}
We use the connected-cover description of the étale fundamental group, normality at the generic point, finite proper descent, and an explicit finite étale algebra at an ordinary node. We use the homotopy exact sequence only to pass from curves to surfaces.
\paragraph{Mechanism.}
A connected finite étale cover of a normal integral target has one function field, and a birational pullback preserves that field. A nonnormal target can acquire additional monodromy when distinct branches of its normalization are identified. We exhibit that monodromy by a connected double cover whose normalization consists of two projective lines.
\paragraph{Plan.}
We proceed in five steps.
\begin{enumerate}
\item We prove the numerical descent statement for a normal integral target.
\item We state the finite proper descent input and its qualitative consequence.
\item We construct a rational nodal curve and a cross-glued finite algebra.
\item We verify étaleness explicitly near the node and connectedness globally.
\item We take a product with a projective line and compare generator bounds.
\end{enumerate}
Throughout, fundamental groups are étale fundamental groups with geometric base points. A change of compatible base points only changes the homomorphisms by inner automorphisms. For a profinite group \(G\), let \(d(G)\) be the least cardinality of a finite set whose generated subgroup is dense, and put \(d(G)=\infty\) if there is no such finite set. In particular, \(d(G)=0\) exactly when \(G=1\).
\subsection{Normal targets and numerical descent}
\begin{proposition}[Numerical descent under a birational morphism to a normal target]
\label{proposition:birational-normal-generator-bound}
Let \(q:U\to V\) be a birational morphism of integral Noetherian schemes, and suppose that \(V\) is normal. Then
\[
\pi_1(U)\longrightarrow\pi_1(V)
\]
is surjective. Consequently, if \(d(\pi_1(U))\leq N\), then
\[
d(\pi_1(V))\leq N.
\]
Properness of \(q\) is not required.
\end{proposition}
\begin{proof}
Let \(E\to V\) be a connected finite étale cover. Normality of \(V\) implies that \(E\) is normal and integral; this is the standard connected-cover fact in \cite[Section~58.11, Lemma~58.11.2]{nodal-stacks-normal}. Hence its generic fiber is the spectrum of a field. Birationality identifies the function fields of \(U\) and \(V\), so the generic fiber of \(E\times_V U\to U\) is the same field.
If \(E\times_V U\) were disconnected, its nonempty connected components would be open and closed, since it is Noetherian. Each is finite étale over the connected scheme \(U\), with constant positive degree, and therefore has nonempty generic fiber. This would disconnect the generic fiber, a contradiction. Thus pullback preserves connected finite étale covers, which is the fundamental-group criterion for surjectivity.
The images of any \(N\) topological generators of \(\pi_1(U)\) generate a dense subgroup of its quotient \(\pi_1(V)\), proving the bound.
\end{proof}
Equivalently, the generic-point map
\(\pi_1(\operatorname{Spec}k(V))\to\pi_1(V)\) is surjective for a normal integral scheme \cite[Section~58.11, Proposition~58.11.3]{nodal-stacks-normal}; it factors through \(\pi_1(U)\). The connected-cover proof above makes the role of normality explicit.
\subsection{The qualitative statement for a nonnormal target}
We use Alexander Grothendieck's finite proper descent theorem and its finite-generation consequence, SGA~1, IX, Théorème~4.12 and Corollaire~5.2 \cite{nodal-sga1}. In the corollary, the source and its double fiber product have finitely many connected components, and the source components have finitely generated fundamental groups.
\begin{proposition}[Finite generation under finite proper descent]
\label{proposition:birational-qualitative-descent}
Let \(V\) be a connected Noetherian scheme and \(f:Z\to V\) a finite surjective morphism. Suppose that the fundamental group of each connected component of \(Z\) is topologically finitely generated. Then \(\pi_1(V)\) is topologically finitely generated.
\end{proposition}
\begin{proof}
The schemes \(Z\) and \(Z\times_V Z\) are Noetherian, so each has finitely many connected components. A finite surjective morphism is proper and is an effective descent morphism for finite étale covers by the cited theorem. The hypotheses of SGA~1, IX, Corollaire~5.2 are therefore satisfied, and its conclusion is the assertion.
\end{proof}
For a finite-type scheme over a field, one can apply this statement to the finite disjoint union of the normalizations of its reduced irreducible components. Thus finite generation descends when it holds on these components. The conclusion gives no common numerical bound inherited from the normalization. The following example shows why such a bound needs an additional argument.
\subsection{An explicit ordinary node}
Let \(k\) be an algebraically closed field of arbitrary characteristic, and let
\[
C=V(V^2W-UVW-U^3)\subset\mathbf P^2_k.
\]
We write \(u=U/W\) and \(v=V/W\) on \(W\ne0\). Put
\[
A=k[z],\qquad u=z(z-1),\qquad v=zu.
\]
Then
\[
R=k[u,v]=k+u\,k[z]
 =\{a\in k[z]:a(0)=a(1)\},
\qquad v^2-uv-u^3=0.
\]
Indeed \(z^2=z+u\), so induction expresses every \(uz^m\) as a \(k[u]\)-linear combination of \(u\) and \(v\). Conversely every polynomial with equal values at \(0\) and \(1\) differs from that common value by a multiple of \(z(z-1)\).
The function \(u=z(z-1)\) gives a degree-two extension \(k(z)/k(u)\): if \(r\in k(u)\) satisfied \(r^2-r=u\), a pole of \(r\) at infinity would give an even pole order on the left, whereas \(u\) has pole order one; a function with no pole there cannot satisfy the equation either. Thus \(v=uz\) has degree two over \(k(u)\), and the displayed relation identifies
\[
R\simeq k[u,v]/(v^2-uv-u^3).
\]
In particular the affine curve is integral.
The normalization map is
\[
\nu:\mathbf P^1_k\longrightarrow C,\qquad
[T:S]\longmapsto[T(T-S)S:T^2(T-S):S^3].
\]
These homogeneous cubic coordinates have no common zero. On \(u\ne0\), the inverse coordinate is \(z=v/u\). The map is therefore birational, and it has finite fibers; being proper, it is finite. Its source is normal, so it is the normalization.
The points \(z=0\) and \(z=1\) map to the same point
\[
c=[0:0:1].
\]
The quadratic part of the affine equation at \(c\) is \(v(v-u)\), a product of two distinct lines in every characteristic. This is an ordinary node. We have \(R_u=A_u\), so the rest of the affine curve is smooth. The remaining projective point is \([0:1:0]\), and the derivative of the homogeneous equation with respect to \(W\) is nonzero there. Thus \(c\) is the only singular point, and
\[
C\setminus\{c\}\simeq\mathbf P^1_k\setminus\{0,1\}.
\]
\subsection{The cross-glued double cover}
\begin{proposition}[An explicit étale double cover of the nodal curve]
\label{proposition:birational-nodal-double-cover}
The curve \(C\) admits a connected finite étale cover of degree two. It can be constructed by taking two copies of \(\mathbf P^1_k\) and identifying \(0\) on either copy with \(1\) on the other.
\end{proposition}
\begin{proof}
We give an affine construction, so the assertion about étaleness does not rest only on the picture of a node. Define an \(R\)-algebra
\[
B=\{(f,g)\in A\times A:
       f(0)=g(1),\ f(1)=g(0)\},
\]
where \(R\to B\) sends \(r\) to \((r,r)\).
The algebra \(A\) is finite over \(R\), because \(z\) satisfies \(z^2-z-u=0\). Since \(R\) is Noetherian, its submodule \(B\subset A^2\) is finite. After inverting \(u\), both endpoint conditions disappear and
\[
B_u=A_u\times A_u=R_u\times R_u.
\]
To see the first equality directly, multiply any pair of localized polynomials by a sufficiently high power of \(u\); the resulting pair consists of polynomials that vanish at both endpoints and hence belongs to \(B\).
Set
\[
h=1+4u=(2z-1)^2.
\]
The sets \(D(u)\) and \(D(h)\) cover \(\operatorname{Spec}R\), because \(h-4u=1\). In \(B_h\), put
\[
w=(z,1-z).
\]
It satisfies \(w^2-w=u\). We claim that
\begin{equation}
\label{eq:birational-node-algebra}
B_h\simeq R_h[W]/(W^2-W-u),
\qquad W\longmapsto w.
\end{equation}
For \((f,g)\in B_h\), define
\[
b=\frac{f-g}{2z-1},\qquad
a=\frac{zg-(1-z)f}{2z-1}.
\]
The denominators are units in \(A_h\). The endpoint relations give
\[
b(0)=b(1)=g(0)-f(0),\qquad
a(0)=a(1)=f(0).
\]
Here \(h(0)=h(1)=1\), so evaluation is defined on \(A_h\), and an element of \(A_h\) with equal endpoint values lies in \(R_h\). Hence \(a,b\in R_h\), and direct substitution gives
\[
(f,g)=a+bw.
\]
This proves surjectivity. If \(a+bw=0\), subtracting its two coordinates gives
\(b(2z-1)=0\). Since \(2z-1\) is a unit in \(A_h\), we have \(b=0\) and then \(a=0\). Thus \(1,w\) are an \(R_h\)-basis, proving the claimed isomorphism.
The derivative of \(W^2-W-u\) is \(2W-1\), and in this quotient
\[
(2W-1)^2=1+4u=h.
\]
It is a unit. The displayed monic presentation is therefore a finite étale algebra of rank two. In characteristic \(2\), \(h=1\) and the derivative is \(-1=1\), so the same proof applies without change. Together with the split description over \(D(u)\), this proves that \(B/R\) is finite étale of rank two.
Let \(V=C\setminus\{c\}\). We glue \(\operatorname{Spec}B\) over the affine open \(\operatorname{Spec}R\) to \(V\amalg V\) over \(V\), using
\(B_u=R_u^2\) on the intersection. This gives a scheme \(D\) and a finite étale morphism
\[
D\longrightarrow C
\]
of constant degree two.
The inclusion \(B\subset A^2\) is finite and integral: a finite set of \(R\)-module generators of \(A^2\) also generates it as a \(B\)-module, and every element is integral over \(R\subset B\). Lying over makes \(\operatorname{Spec}(A^2)\to\operatorname{Spec}B\) surjective. On the complement of the node this map is the disjoint union of the two normalization isomorphisms. It therefore glues to a finite surjective morphism
\[
\mathbf P^1_k\amalg\mathbf P^1_k\longrightarrow D.
\]
Its source is normal and it is an isomorphism at both generic points, so it is the normalization. In particular, the two projective-line images cover \(D\). Over \(c\), the polynomial presentation is
\[
k[W]/(W^2-W)\simeq k\times k.
\]
At its point \(W=0\), the endpoint \(z=0\) of the first component meets \(z=1\) of the second. At \(W=1\), the other two endpoints meet. The two projective-line images are connected, cover \(D\), and meet. Consequently \(D\) is connected, as required.
\end{proof}
\paragraph{A second connectedness check.}
Every idempotent of $B\subset k[z]\times k[z]$ is a pair of constant
idempotents, hence a pair in $\{0,1\}^2$. The endpoint conditions force
the two constants to be equal. Thus $\operatorname{Spec}B$ is connected.
Each copy of $V$ used in the gluing meets this affine open along the
nonempty open $D(u)$. Consequently the whole curve $D$ is connected.
This gives a direct algebraic check of the same connectedness assertion;
it does not require the normalization description.

The existence of such covers is the classical nodal phenomenon in SGA~1, IX, Exemple~5.5 \cite{nodal-sga1}. The proof above supplies the finite algebra and checks the characteristic-two case explicitly.
\subsection{The surface counterexample}
\begin{theorem}[Failure of an unchanged bound on a nonnormal target]
\label{theorem:birational-nonnormal-bound-counterexample}
For every algebraically closed field \(k\), there is a finite birational normalization morphism of integral projective surfaces over \(k\),
\[
q:\widetilde X=\mathbf P^1_k\times\mathbf P^1_k
   \longrightarrow X=C\times\mathbf P^1_k,
\]
such that
\[
\pi_1(\widetilde X)=1
\quad\text{but}\quad
\pi_1(X)\twoheadrightarrow\mathbf Z/2\mathbf Z.
\]
Thus the numerical generator bound \(d(\pi_1(\widetilde X))=0\) does not descend to the nonnormal target \(X\).
The general conclusion distinguishes the hypotheses: a birational morphism between integral Noetherian schemes with normal target induces a surjection on fundamental groups and preserves a generator bound; for a finite surjective morphism of connected Noetherian schemes, finite generation on each source component gives qualitative finite generation on the target, without this unchanged numerical bound. These two positive assertions are proved in Propositions~\ref{proposition:birational-normal-generator-bound} and~\ref{proposition:birational-qualitative-descent}.
\end{theorem}
\begin{proof}
We take \(q=\nu\times\operatorname{id}_{\mathbf P^1}\). Its source is smooth and normal; it is finite and birational over the integral target. It is therefore the normalization. The target is nonnormal along \(\{c\}\times\mathbf P^1\).
We first recall why \(\pi_1(\mathbf P^1_k)=1\). A connected finite étale cover is a smooth projective connected curve \(E\). Since \(k\) is algebraically closed, it is geometrically connected. If its degree is \(d\), the unramified Riemann--Hurwitz formula gives
\[
2g(E)-2=-2d.
\]
As \(g(E)\geq0\) and \(d\geq1\), necessarily \(d=1\). We use the formula in \cite[Section~53.12]{nodal-stacks-curves}.
Apply the homotopy exact sequence for the projection
\(\mathbf P^1_k\times\mathbf P^1_k\to\mathbf P^1_k\).
It is flat, proper and of finite presentation, with geometrically connected reduced fiber \(\mathbf P^1\); hence the theorem applies \cite[Tag~0C0J]{nodal-stacks-homotopy}. Both the base and fiber have trivial fundamental group, so
\(\pi_1(\widetilde X)=1\).
The product of the cover in Proposition~\ref{proposition:birational-nodal-double-cover} with \(\mathbf P^1\) is finite étale of degree two over \(X\). Its source is connected: it is the union of two connected images of
\(\mathbf P^1\times\mathbf P^1\), which meet along the fibers over either of the two nodes of \(D\). Its monodromy therefore acts transitively on two points. The only transitive subgroup of the permutation group on two points is the whole group, giving the asserted quotient.
\end{proof}
For this example, the normalization is a smooth projective-line fibration over a projective line, with no omitted fibers or points. Thus a zero bound obtained on that fibered model cannot be transported unchanged to its nonnormal target. No boundary or ramification convention changes this example: the open under consideration is the whole surface.
In fact SGA~1, IX, Exemple~5.5 gives \(\pi_1(C)\simeq\widehat{\mathbf Z}\), and the same homotopy sequence for \(C\times\mathbf P^1\to C\) gives
\(\pi_1(X)\simeq\widehat{\mathbf Z}\). The explicit double cover already proves the required failure.
We therefore use Proposition~\ref{proposition:birational-normal-generator-bound} for numerical descent to a normal integral target, and Proposition~\ref{proposition:birational-qualitative-descent} for qualitative descent through a finite normalization. A bound in the nonnormal case must also account for the identifications between normalization components and branches.

\space
\setcounter{chapter}{11}
\chapter{Relative integer-valued polynomials over a field}
\label{ch:integer-valued-field}
\label{c2intfield:chapter}

\paragraph{Methods.}
Vandermonde interpolation, the Hopf counit identities, translation of
group schemes, and the cotangent and normality criteria organize the
proofs below; see \cite[Tags~022R, 047J, 00TQ and 0567]{Stacks}.

Let \(k\) be a field and let \(C\ne0\) be a commutative unital
\(k\)-algebra.  We identify \(k\) with its image in \(C\), and put
\[
 A=\{f\in C[X]: f(a)\in k\text{ for every }a\in k\}.
\]
A \(k\)-\(k\)-biring structure on \(A\) means a lift of the functor
\(D\mapsto\operatorname{Hom}_{k\text{-alg}}(A,D)\) from sets to
commutative unital \(k\)-algebras.  Compatibility with
\(k[X]\hookrightarrow A\) means that restriction of a represented
point to \(k[X]\), or its coordinate in \(D\), is a homomorphism of
\(k\)-algebras.  This definition distinguishes operations represented
in \(A\otimes_k A\) from their images in \(C[X_1,X_2]\).

\begin{theorem}[Classification over a field]
\label{c2intfield:classification}
Let \(k\) be a field, let \(C\ne0\) be a commutative unital
\(k\)-algebra, and put
\(A=\{f\in C[X]:f(k)\subseteq k\}\).
The inclusion \(k[X]\hookrightarrow A\) is compatible with a
\(k\)-\(k\)-biring structure precisely in the following cases:
\begin{enumerate}
 \item \(k\) is infinite;
 \item \(C=k\);
 \item \(k\) is finite of characteristic two and
       \(C\simeq k[\epsilon]/(\epsilon^2)\).
\end{enumerate}
In the first two cases \(A=k[X]\).  In the third case there is a
compatible structure whose value at a \(k\)-algebra \(D\) is the
trivial square-zero extension of \(D\) by the \(D\)-module
\(S(D)=\{e\in D:e^2=0\}\).

A compatible biring whose multiplicative coproduct has image
\(f(X_1X_2)\) in \(C[X_1,X_2]\) exists exactly in the first two
cases.  In every case excluded by the three-part classification,
there is not even a group law on \(\operatorname{Spec}A\) for which
the coordinate morphism to \(\mathbf G_{a,k}\) is a group
homomorphism.  Finally, if \(k\) is finite and \(C/k\) is a nontrivial
finite field extension, the underlying affine scheme has no group
scheme structure, with or without compatibility with the coordinate.
\end{theorem}

The square-zero statement in the theorem describes an explicitly
constructed structure.  It does not assert uniqueness of compatible
multiplications.  We give other compatible structures in
Remark~\ref{c2intfield:lambda}; some have a coordinate kernel that is
not square-zero.

\section{Interpolation and the special fibers}

\begin{lemma}
\label{c2intfield:decomposition}
If \(k\) is infinite, then \(A=k[X]\).  If \(k=\mathbf F_q\), set
\(h=X^q-X\) and choose a vector-space complement \(C=k\oplus V\).
Then
\begin{equation}
 A=k[X]+hC[X]=k[X]\oplus hV[X],\qquad
 A[1/h]=C[X,1/h].
 \label{c2intfield:decomp-eq}
\end{equation}
For each \(a\in k\), the fiber algebra is
\begin{equation}
 A/(X-a)A\simeq k\oplus V,\qquad V^2=0.
 \label{c2intfield:fibre}
\end{equation}
There is no finite-dimensionality hypothesis on \(C\) in these
formulas.
\end{lemma}

\begin{proof}
For a polynomial of degree at most \(d\) over an infinite field,
evaluation at \(d+1\) distinct elements of \(k\) is an invertible
Vandermonde system over \(k\).  If its values lie in \(k\), its
coefficients do also.

For finite \(k\), divide a polynomial by the monic polynomial \(h\).
The remainder has degree less than \(q\).  Its values at the \(q\)
elements of \(k\) lie in \(k\) if and only if its coefficients lie
in \(k\), by the same Vandermonde argument.  This proves the first
equality.  Decomposing coefficients by \(C=k\oplus V\) proves the
direct sum.  Inverting \(h\) gives the second equality.

Put \(t=X-a\).  Since \(h=t h_a\), where \(h_a(a)=-1\), quotienting
the direct sum by its multiple by \(t\) gives the vector space
\(k\oplus V\).  The product of classes represented by \(hv\) and
\(hw\) is zero: after decomposing \(vw\) into its scalar and
\(V\)-components, \(h^2vw\) lies in
\(t k[X]\oplus thV[X]=tA\).  This proves the algebra assertion.
\end{proof}

\begin{lemma}[The square-zero Hopf obstruction]
\label{c2intfield:hopf}
Let \(V\) be a vector space over a field \(k\).  If \(k\oplus V\),
with \(V^2=0\), is a Hopf algebra with augmentation to \(k\), then
\(\dim_kV\leq1\).  If \(V\ne0\), the characteristic is two.
Consequently, for finite \(k\), a group law on
\(\operatorname{Spec}A\) compatible with its coordinate forces
either \(C=k\), or \(\dim_kC=2\) and \(\operatorname{char}k=2\).
\end{lemma}

\begin{proof}
Every map from \(k\oplus V\) to the field \(k\) kills \(V\).
The two counit identities therefore force
\[
 \Delta(v)=v\otimes1+1\otimes v+\delta(v),\qquad
 \delta(v)\in V\otimes_kV.
\]
For \(u,v\in V\), multiplicativity of \(\Delta\) and \(uv=0\) give
\begin{equation}
 u\otimes v+v\otimes u=0.
 \label{c2intfield:hopf-identity}
\end{equation}
All remaining terms vanish because one tensor factor contains a
product of two elements of \(V\).  If \(u,v\) are linearly independent,
choose linear forms \(\ell,m\) with
\(\ell(u)=m(v)=1\) and \(\ell(v)=m(u)=0\).  Applying
\(\ell\otimes m\) to \eqref{c2intfield:hopf-identity} gives \(1=0\).
If \(u=v\ne0\), that identity gives \(2u\otimes u=0\), hence
characteristic two.

The kernel of a group-scheme homomorphism to the additive line is
its fiber over zero.  By \eqref{c2intfield:fibre}, its coordinate
algebra is exactly the Hopf algebra just considered.  This kernel
construction uses the usual group-scheme and base-change identities
\cite[Section~39.4, Tag~022R]{Stacks}.
\end{proof}

\section{Two geometric obstructions}

\begin{lemma}[Reduced and nonreduced fibers]
\label{c2intfield:reduced-fibres}
Suppose that \(k\) is finite, \(C\) is reduced, and \(C\ne k\).
Then no group law on \(\operatorname{Spec}A\) makes its coordinate
map to \(\mathbf G_{a,k}\) a homomorphism.  The algebra \(C\) may
have infinite dimension over \(k\).
\end{lemma}

\begin{proof}
Choose a prime ideal of \(C\), pass to the fraction field of its
quotient, adjoin an element \(\theta\) transcendental over that
field, and then take an algebraic closure \(K\).  This gives a
\(k\)-algebra map \(C\to K\) and an element \(\theta\in K\) with
\(h(\theta)\ne0\).  By \eqref{c2intfield:decomp-eq}, the fiber of
the coordinate map over \(\theta\) has algebra \(C\otimes_kK\).
It is reduced: a reduced algebra over a perfect field is
geometrically reduced \cite[Lemma~10.45.6, Tag~00I4]{Stacks}.
It has a \(K\)-point from the chosen map \(C\to K\).

The fiber over zero has algebra \(K\oplus(V\otimes_kK)\) with
square-zero second summand.  It is nonreduced because \(V\ne0\)
and field extension is faithfully flat.  If the coordinate were a
group homomorphism, translation by the chosen point above
\(\theta\) would identify the fiber over zero with the fiber over
\(\theta\).  Its inverse is translation by the inverse point.
A reduced affine scheme cannot be isomorphic to a nonreduced one.
\end{proof}

The preceding argument applies to arbitrary reduced coefficient
algebras.  The next obstruction requires finite \(C\), but excludes
arbitrary group laws and records the singularity explicitly.

\begin{lemma}[Cotangent dimension and translation]
\label{c2intfield:tangent}
Suppose that \(k\) is finite and that \(C\) is a finite étale
\(k\)-algebra of dimension \(n>1\).  Then
\(\operatorname{Spec}A\) has no group-scheme structure.
\end{lemma}

\begin{proof}
The direct sum in \eqref{c2intfield:decomp-eq} makes \(A\) finite
over \(k[X]\), of rank \(n\).  At the canonical point above
\(a\in k\), put \(t=X-a\).  Its maximal ideal and its square are
\[
 \mathfrak m=tk[X]\oplus hV[X],\qquad
 \mathfrak m^2=t^2k[X]\oplus thV[X].
\]
For the equality of squares, the products involving \(t\) give the
displayed right side.  The remaining products \(h^2vw\) lie there
because \(t\) divides \(h\).  It follows that
\begin{equation}
 \dim_k(\mathfrak m/\mathfrak m^2)=1+\dim_kV=n.
 \label{c2intfield:cotangent}
\end{equation}

After extending to an algebraic closure \(K\), one has
\(C\otimes_kK\simeq K^n\).  The same direct sum and maximal-ideal
calculation hold over \(K\).  The local dimension at this point
is one.  Indeed, the finite integral extension of \(K[X]\) bounds
the dimension by one.  Projection of \(A\otimes_kK\subset K[X]^n\)
to any factor is onto, because it contains the diagonal copy of
\(K[X]\).  The inverse images of \((0)\subset(X-a)\) give a strict
chain of primes ending at the point under consideration.  This
gives the reverse dimension inequality.  The dimension facts for
finite integral extensions are the lying-over, going-up and
incomparability results of \cite[Section~10.36, Tag~00GH]{Stacks}.

Thus \eqref{c2intfield:cotangent} makes this point singular.
The smoothness criterion over an algebraically closed field is
\cite[Lemmas~10.140.1--10.140.2, Tag~00TQ]{Stacks}.
On the other hand, the nonempty open set \(h\ne0\) is a disjoint
union of \(n\) open affine lines over \(K\), so it has a smooth
\(K\)-point.  In any group scheme over \(K\), translation carries
any \(K\)-point to any other, and is a scheme isomorphism.  It
would carry this smooth point to the singular point, which is
impossible.  The translation mechanism is also explicit in
\cite[proof of Lemma~39.7.4, Tag~047J]{Stacks}.
\end{proof}

\begin{proof}[A second proof using smoothness of reduced groups]
In the situation of Lemma~\ref{c2intfield:tangent}, the ring
\(A\subset C[X]\) is reduced and is of finite type over the
perfect field \(k\).  A reduced group scheme of finite type over
that field is smooth \cite[Lemma~39.8.4, Tag~047P]{Stacks}.
The two inputs to that result are the freeness of invariant
differentials and the smoothness criterion for a reduced algebra
over a perfect field with locally free differentials
\cite[Lemma~39.6.3, Tag~047I; Lemma~33.25.2, Tag~04QP]{Stacks}.
The singular point computed in \eqref{c2intfield:cotangent}
contradicts smoothness.
\end{proof}

\begin{lemma}[The normality obstruction for a field extension]
\label{c2intfield:normality}
If \(k\) is finite and \(L/k\) is a nontrivial finite field
extension, then the algebra
\(A=\{f\in L[X]:f(k)\subset k\}\) is not normal.  Its spectrum
has no group-scheme structure.
\end{lemma}

\begin{proof}
Here \(A\) is a domain, finite over \(k[X]\).  Choose
\(c\in L\setminus k\).  Both \(h\) and \(hc\) belong to \(A\),
so \(c=(hc)/h\) lies in \(\operatorname{Frac}(A)\).  It is integral
over \(k\), hence over \(A\), but it is not in \(A\): a constant
polynomial in \(A\) has its value in \(k\).  Thus \(A\) is not
integrally closed.

If its spectrum were a group scheme, it would be a reduced group
scheme of finite type over the perfect field \(k\).  Tag~047P
would make it smooth.  Its local rings would be regular, hence
normal by \cite[Lemma~10.157.5, Tag~0567]{Stacks}.  This would make
the domain \(A\) integrally closed, contrary to the explicit
element \(c\).
\end{proof}

\section{Construction in characteristic two}

\begin{proposition}
\label{c2intfield:exceptional}
If \(k=\mathbf F_q\) has characteristic two and
\(C=k[\epsilon]/(\epsilon^2)\), then
\begin{equation}
 A\simeq k[X,Z]/(Z^2),\qquad Z\longmapsto\epsilon h(X).
 \label{c2intfield:presentation}
\end{equation}
This algebra has a compatible biring structure representing the
trivial square-zero extension of a test algebra \(D\) by \(S(D)\).
\end{proposition}

\begin{proof}
The decomposition of Lemma~\ref{c2intfield:decomposition} gives
\(A=k[X]\oplus\epsilon h k[X]\).  This proves surjectivity of
\eqref{c2intfield:presentation}.  If
\(f(X)+Zg(X)\) maps to zero, then \(f=0\) and \(hg=0\) in
\(k[X]\), so \(g=0\).  Hence it is an isomorphism.

For a commutative \(k\)-algebra \(D\), the set
\(S(D)=\{e:e^2=0\}\) is a \(D\)-submodule: in characteristic
two, \((e+e')^2=e^2+(e')^2\) and \((de)^2=d^2e^2\).
The functor represented by \(A\) is \(D\times S(D)\).  Give it
componentwise addition and product
\begin{equation}
 (d,e)(d',e')=(dd',de'+d'e),
 \label{c2intfield:squarezero-product}
\end{equation}
with unit \((1,0)\) and scalar \(a\mapsto(a,0)\).  These are the
trivial square-zero extension operations.  The formulas show
directly that they are natural in \(D\), and that coordinate
projection is a \(k\)-algebra homomorphism.  Their representing
coproducts are
\[
 \begin{aligned}
 \Delta_+(X)&=X\otimes1+1\otimes X,&
 \Delta_+(Z)&=Z\otimes1+1\otimes Z,\\
 \Delta_\times(X)&=X\otimes X,&
 \Delta_\times(Z)&=X\otimes Z+Z\otimes X.
 \end{aligned}
\]
Both images of \(Z\) have square zero.  Associativity,
distributivity, commutativity and the unit identities follow
from \eqref{c2intfield:squarezero-product}, or by applying Yoneda
to these natural operations.  The coordinate kernel is square-zero.
\end{proof}

\begin{proof}[Necessity and sufficiency in the classification]
If \(k\) is infinite or \(C=k\), the algebra is \(k[X]\) and its
standard biring supplies the required structure.  Suppose instead
that \(k\) is finite and \(C\ne k\).  A compatible biring supplies
an additive group and the coordinate homomorphism.  By
Lemma~\ref{c2intfield:hopf}, the characteristic is two and
\(\dim_kC=2\).  If \(C\) is reduced,
Lemma~\ref{c2intfield:reduced-fibres} excludes it.  If it is
nonreduced, take the last nonzero power of a nonzero nilpotent
element.  It gives \(\epsilon\ne0\) with \(\epsilon^2=0\).
The elements \(1,\epsilon\) form a basis, proving
\(C\simeq k[\epsilon]/(\epsilon^2)\).  Proposition
\ref{c2intfield:exceptional} proves sufficiency.

The reduced two-dimensional case can also be excluded by a
different route.  Any
two-dimensional algebra in characteristic two is
\(k[T]/(T^2-bT-a)\).  If \(b\ne0\), it is finite étale,
and Lemma~\ref{c2intfield:tangent} applies.  If \(b=0\), finite
field perfection gives \(a=c^2\); replacing \(T\) by \(T-c\)
gives the dual numbers.  This proves the same necessity without
the geometric-reducedness argument for arbitrary \(C\).

The Hopf and geometric arguments rule out the compatible group
law itself in every excluded case, as claimed.  For a nontrivial
finite field extension the stronger assertion about every group
law follows either from Lemma~\ref{c2intfield:tangent} or from
Lemma~\ref{c2intfield:normality}.
\end{proof}

\section{Why polynomial substitution cannot lift}

\begin{proposition}
\label{c2intfield:no-substitution}
In the exceptional case of Proposition~\ref{c2intfield:exceptional},
no compatible biring has multiplicative coproduct with image
\(f(X_1X_2)\) in \(C[X_1,X_2]\).  In particular, it cannot be
equipped with a compatible plethory structure whose substitution
is ordinary polynomial composition in \(C[X]\).
\end{proposition}

\begin{proof}[The diagonal calculation in coordinates]
Use
\[
 A\otimes_kA=k[X_1,X_2,Z_1,Z_2]/(Z_1^2,Z_2^2).
\]
The image of \(Z\) under any multiplicative coproduct has zero
component in the reduced quotient \(k[X_1,X_2]\), since its square
is zero.  Write it uniquely as
\[
 a(X_1,X_2)Z_1+b(X_1,X_2)Z_2+c(X_1,X_2)Z_1Z_2.
\]
The represented multiplication is commutative, so its coproduct
is invariant under interchanging the two factors.  Hence
\(b(X_1,X_2)=a(X_2,X_1)\).  Map to \(C[X_1,X_2]\) using
\(Z_i\mapsto\epsilon h(X_i)\), and then put \(X_1=X_2=X\).
The result is zero: the two linear terms cancel in characteristic
two and the product term has factor \(\epsilon^2\).
Literal substitution would instead give
\[
 \epsilon h(X^2)=\epsilon h(X)^2\ne0.
\]
The last inequality follows because \(h(X)^2\) is a nonzero
polynomial over \(k\).  This contradiction applies to any
compatible biring, without assuming its additive law is the
one constructed above.
\end{proof}

\begin{proof}[The invariant-tensor form of the same obstruction]
Fix a \(k\)-basis \((e_i)\) of \(A\).  In characteristic two, an
invariant tensor is a finite sum of diagonal terms
\(a_i e_i\otimes e_i\) and paired terms
\(b_{ij}(e_i\otimes e_j+e_j\otimes e_i)\).  Under the multiplication
map \(A\otimes_kA\to A\), the paired terms vanish and the
diagonal terms give \(\sum_i a_i e_i^2\).  Every square in
\(A=k[X]\oplus\epsilon h k[X]\) lies in \(k[X]\).  Thus the
diagonal of a cocommutative coproduct always lies in \(k[X]\).
For the proposed literal coproduct on \(Z\), that diagonal is
\(\epsilon h(X^2)\), which is nonzero and outside \(k[X]\).

In a plethory with the stipulated ordinary composition, composing
an operation with \(X^2\) is evaluation of that operation on the
square of the universal input.  It is therefore the diagonal of
its multiplicative coproduct.  The same calculation excludes
this ordinary-composition plethory.
\end{proof}

Together with the standard substitution coproduct on \(k[X]\),
this proves the remaining assertion of Theorem
\ref{c2intfield:classification}.

\section{A qualification and a small example}

\begin{remark}[Compatible multiplications need not have square-zero kernel]
\label{c2intfield:lambda}
For \(\lambda\in k\), put on \(D\times S(D)\) componentwise
addition and the natural multiplication
\begin{equation}
 (d,e)*_\lambda(d',e')
   =(dd',de'+d'e+\lambda ee').
 \label{c2intfield:lambda-product}
\end{equation}
The second component remains in \(S(D)\).  The product is
commutative and distributive, has unit \((1,0)\), and respects
the scalar map and coordinate projection.  Both bracketings of
three factors \((a,e),(b,f),(c,g)\) have second component
\[
 abg+acf+bce+\lambda(cef+afg+beg)+\lambda^2efg.
\]
This proves associativity over every test algebra, and therefore
defines another compatible biring.  Its multiplicative
coproduct is \(Z\mapsto X_1Z_2+X_2Z_1+\lambda Z_1Z_2\).

For \(\lambda\ne0\), take \(D=k[e,f]/(e^2,f^2)\).  In the
coordinate kernel the product of \((0,e)\) and \((0,f)\) is
\((0,\lambda ef)\ne0\).  Thus the existential square-zero
construction in the theorem must not be read as a uniqueness
or universal-kernel assertion.  The ordinary square-zero
extension law is the case \(\lambda=0\).
\end{remark}

\begin{example}
\label{c2intfield:f4}
Let \(k=\mathbf F_2\), \(L=\mathbf F_4=k[w]\), where
\(w^2+w+1=0\), and put \(h=X^2-X\), \(z=hw\).  Then
\[
 A\simeq k[X,z]/(z^2+hz+h^2).
\]
The relation follows by multiplying the equation of \(w\) by
\(h^2\).  Division by the monic quadratic in \(z\) leaves a
remainder \(u(X)+v(X)z\).  Its image is zero only if
\(u=0\) and \(hv=0\), because \(1,w\) are independent over
\(k[X]\).  This proves the presentation without an additional
relation.  Over \(X=0\), the fiber is the dual numbers.  Over a
geometric point with \(h\ne0\), it consists of two reduced
points.  This is a concrete instance of the fiber obstruction.

More explicitly, evaluation at the two elements of \(k\) gives
the pullback description
\[
 A=L[X]\mathbin{\times}_{L^2} k^2.
\]
Indeed, belonging to that fiber product says precisely that both
values of a polynomial in \(L[X]\) belong to \(k\).  This
algebraic description is proved here directly; no theorem about
the geometry of pinching is needed for the obstruction.
\end{example}

\space
\chapter{Relative tensor operations over a ring epimorphism}
\label{ch:relative-tensor-operations}
\label{c2scalar:chapter}

Methods: flat base change, evaluation kernels, the product criterion for
Mittag--Leffler modules, and the composition product of Borger and Wieland
\cite[Sections~1.3--1.10]{c2scalar:BorgerWieland}.
Elliott's tensor criterion and ordinary-composition extension for
integer-valued polynomials over a domain provide the corresponding
domain results \cite[Theorem~12 and Proposition~13]{c2scalar:Elliott2010}.

Throughout this chapter, \(R\hookrightarrow S\) is an injective
epimorphism of commutative unital rings.  Equivalently, multiplication
\(S\otimes_R S\to S\) is an isomorphism
\cite[Lemma~10.107.1, Tag~04VM]{Stacks}.  Put
\[
 B_n=\{f\in S[X_1,\ldots,X_n]:f(R^n)\subset R\},\qquad B=B_1.
\]
We use actual polynomials, not their images in a ring of functions.
Compatibility of a biring with \(R[X]\hookrightarrow B\) means that
restriction to the coordinate gives a natural homomorphism of
\(R\)-algebras on the represented functors.

\begin{theorem}[Co-operations with a flat overring]
\label{c2scalar:flat-overring}
Suppose that \(S\) embeds as an \(R\)-algebra in an \(R\)-flat
algebra \(T\), and that \(B\) is \(R\)-flat.  Then the coefficient map
\[
 \beta:S\otimes_R B\longrightarrow S[X]
\]
is an isomorphism.  If, in addition,
\begin{equation}
 \left(\prod_{r\in R}S/R\right)\otimes_R B
 \longrightarrow\prod_{r\in R}\bigl((S/R)\otimes_R B\bigr)
 \label{c2scalar:one-product}
\end{equation}
is injective, then \(B\) has a unique compatible \(R\)-\(R\)-biring
structure.  A flat Mittag--Leffler module satisfies
\eqref{c2scalar:one-product}; in particular a projective or free module
does.  The coefficient conclusion and, with the additional module
hypothesis, the biring conclusion apply to every injective epimorphism
of integral domains.  Flatness of \(S\) over \(R\) is not required.
\end{theorem}

\begin{proof}[The coefficient isomorphism]
The inclusion \(R[X]\subset B\) supplies a right inverse to \(\beta\),
so \(\beta\) is onto.  Flatness gives injections
\[
 S\otimes_R B\hookrightarrow T\otimes_R B
 \hookrightarrow T\otimes_R S[X]=T[X].
\]
The first uses flatness of \(B\), the second flatness of \(T\).
The final equality follows from
\(T\otimes_R S=T\otimes_S(S\otimes_R S)=T\).
Their composite factors through \(\beta\), proving its injectivity.

For domains, localizing \(S\) by the nonzero elements of \(R\) gives
a nonzero epimorphic algebra over \(F=\operatorname{Frac}(R)\).
An epimorphic algebra over a field is the field or zero
\cite[Lemma~10.107.8, Tag~04VM]{Stacks}.  Here it is \(F\).
Since \(S\) is torsion-free over \(R\), it embeds into this
localization, so \(T=F\) is the required flat overring.
\end{proof}

We prove the rest of the theorem together with the following tensor
criterion.  The coefficient-isomorphism hypothesis in that criterion
is explicit; it need not be inferred from the flatness of \(S\).

\begin{proposition}[Evaluation kernels after coefficient comparison]
\label{c2scalar:conditional-tensors}
Assume that \(B\) is \(R\)-flat and that \(\beta\) is an isomorphism.
All maps
\[
 \theta_n:B^{\otimes_R n}\longrightarrow S[X_1,\ldots,X_n],
 \qquad\bigotimes_i b_i\longmapsto\prod_i b_i(X_i)
\]
are injective, with image contained in \(B_n\).
Condition~\eqref{c2scalar:one-product} makes \(\theta_2\) an
isomorphism onto \(B_2\).  Each \(\theta_n\) is an isomorphism onto
\(B_n\) if either \(B\) is Mittag--Leffler or each module
\[
 E_m=\operatorname{span}_R\{(1,r,\ldots,r^m):r\in R\}
 \subset R^{m+1}
\]
is finitely generated.  In particular the second condition holds when
\(R\) is Noetherian.
\end{proposition}

\begin{proof}
Every tensor power of \(B\) is \(R\)-flat.  Tensoring \(R\hookrightarrow
S\) with it is injective, and repeated use of \(\beta\) identifies
the scalar extension with the multivariable polynomial algebra.
This proves injectivity and the asserted containment of the image.

Let \(Q=S/R\), and let \(e:S[X]\to Q^R\) be evaluation modulo \(R\).
Its kernel is \(B\).  Suppose by induction that
\(M=B^{\otimes(n-1)}\) has been identified with \(B_{n-1}\).
Flatness of \(M\) gives the exact sequence
\begin{equation}
 0\longrightarrow B\otimes_R M
 \longrightarrow S[X]\otimes_R M
 \xrightarrow{e\otimes1}Q^R\otimes_R M.
 \label{c2scalar:evaluation-kernel}
\end{equation}
The middle module is \(S[X,X_2,\ldots,X_n]\).
For \(f\in B_n\), every specialization
\(f(r,X_2,\ldots,X_n)\) lies in \(M\), and hence vanishes in
\(Q\otimes_R M=(S\otimes_R M)/M\).
If \(Q^R\otimes_R M\to(Q\otimes_R M)^R\) is injective,
\eqref{c2scalar:evaluation-kernel} puts \(f\) in \(B\otimes_R M\).
For \(n=2\) this is precisely \eqref{c2scalar:one-product}.

Tensor products of flat Mittag--Leffler modules are again flat
Mittag--Leffler.  Indeed, for two such modules \(M,N\), factor a product
comparison as
\[
 (\prod_i Q_i)\otimes_R M\otimes_R N
 \longrightarrow(\prod_i(Q_i\otimes_R M))\otimes_R N
 \longrightarrow\prod_i(Q_i\otimes_R M\otimes_R N).
\]
The first map is injective by the product property for \(M\) and
flatness of \(N\); the second by the product property for \(N\).
Thus the induction applies under the Mittag--Leffler hypothesis.
The product criterion is \cite[Proposition~10.89.5, Tag~059H]{Stacks}.

Under the other hypothesis, finitely many evaluation rows already
span \(E_m\): express its finite generators as combinations of
defining rows.  For polynomials of degree at most \(m\), evaluation
at those finitely many elements detects exactly the same kernel as
all evaluations, with values in any \(R\)-module.  Consequently
\(B\cap S[X]_{\le m}\) is the kernel of a finite evaluation map
\(S^{m+1}\to Q^F\).  Tensoring with the flat \(M\), and using that
finite products commute with tensor product, proves the required
kernel statement in each degree bound.  Taking their union proves
surjectivity of \(\theta_n\).  Noetherianity makes every \(E_m\),
a submodule of \(R^{m+1}\), finitely generated.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{c2scalar:flat-overring}]
The polynomials \(b(X+Y)\) and \(b(XY)\) lie in \(B_2\) for every
\(b\in B\), so the isomorphism \(\theta_2\) lifts them uniquely to
coaddition and comultiplication.  Evaluation at \(0,1,r\in R\)
gives the cozero, coone and scalar maps.  Substitution \(X\mapsto-X\)
gives additive inversion.  These algebra maps satisfy the ring
identities: apply the injective \(\theta_n\) to each required
diagram and check the corresponding polynomial identity.

For uniqueness, extend any compatible binary co-operation by \(S\).
It is an \(S\)-algebra map from \(S[X]\) to \(S[X,Y]\), with
prescribed image \(X+Y\) or \(XY\) for \(X\).  This determines it.
The target \(B\otimes_R B\) injects into its scalar extension, so
the original co-operation is determined too.  The same observation
determines the unary and scalar maps.

A free module has the product-injection property: an element of its
tensor product uses only finitely many basis elements, whose
coefficients are detected in every factor.  Direct summands inherit
the property; projective modules are summands of free modules.
This completes all the assertions.
\end{proof}

\begin{proposition}[Ordinary composition and its categorical meaning]
\label{c2scalar:plethory}
Under the coefficient and tensor hypotheses of Proposition
\ref{c2scalar:conditional-tensors}, ordinary polynomial composition
gives the unique compatible \(R\)-plethory structure with unit
\(R[X]\hookrightarrow B\).
\end{proposition}

\begin{proof}
If \(f,g\in B\), then \(f(g(r))\in R\) for every \(r\in R\);
thus \(f\circ g\in B\).  The composition product \(B\mathbin{\odot_R}B\)
is the \(R\)-algebra generated by symbols \(f\odot g\), with the
ring relations in the outer entry and the relations in the inner
entry prescribed by the biring coproducts
\cite[Section~1.3]{c2scalar:BorgerWieland}.
Substitution respects those relations.  For example, if
\(\Delta_+h=\sum_i h'_i\otimes h''_i\), then
\[
 h(f+g)=\sum_i h'_i(f)h''_i(g)
\]
in \(B\), because the corresponding equality in \(S[U,V]\) may
be evaluated at \(f,g\).  The multiplicative and scalar identities
follow the same way.  Therefore
\(c(f\odot g)=f(g(X))\) defines an \(R\)-algebra map.

It is a biring morphism as well.  The coproducts on the composition
product represent composition of the algebra-valued functors
\cite[Section~1.6]{c2scalar:BorgerWieland}.  After applying \(\theta_2\),
the two coaddition diagrams on a generator both give
\(f(g(X+Y))\); the comultiplication diagrams give \(f(g(XY))\).
For cozero, coone and scalars they give \(f(g(0))\), \(f(g(1))\)
and \(f(g(r))\).  Injectivity of \(\theta_2\) proves the coproduct
identities before scalar extension.  Equality on the algebra
generators proves equality of the maps.

Associativity is \(f(g(h(X)))\) on each generator of the triple
composition product, and the unit identities are \(X\circ f=f\)
and \(f\circ X=f\).  This is the monoid structure required in
the definition of a plethory
\cite[Sections~1.8 and~1.10]{c2scalar:BorgerWieland}.
Equivalently, for \(W(D)=\operatorname{Hom}_{R\text{-alg}}(B,D)\),
the represented comonad has
\[
 \delta_D(\varphi)(f)(g)=\varphi(g\circ f),\qquad
 \varepsilon_D(\varphi)=\varphi(X).
\]
The coproduct identities just checked make these natural
homomorphisms of \(R\)-algebras; polynomial associativity and the
unit identities give the comonad axioms.

Finally, for any competing compatible plethory and fixed \(g\),
the outer operation \(f\mapsto f\mathbin{\star}g\) is an
\(R\)-algebra map \(B\to B\) sending \(X\) to \(g\).
After \(\beta\) it is an \(S\)-algebra map \(S[X]\to S[X]\),
and is therefore substitution at \(g\).  The inclusion \(B\subset
S[X]\) forces \(f\mathbin{\star}g=f\circ g\), proving uniqueness.
\end{proof}

\begin{remark}[The two scalar quantifiers of the composition product]
\label{c5finding:borger-wieland-two-scalar-quantifiers-local}
In Section~1.3 of \cite[p.~251]{c2scalar:BorgerWieland}, a single
scalar quantifier, \(c\in k'\), precedes the relations
(1.3.1)--(1.3.2). The outer-constant relation in (1.3.1) takes a
scalar of \(k\), and the inner-constant relation in (1.3.2) a scalar
of \(k'\).

Indeed, let \(S\) be a \(k\)-\(k'\)-biring and \(R\) a
\(k'\)-algebra.  The outer algebra underlying \(S\) is a
\(k\)-algebra.  Its co-\(k'\)-linear structure is a map
\[
 \beta:k'\longrightarrow\operatorname{Hom}_{k\text{-alg}}(S,k);
\]
it is not a map \(k'\to S\).
The constant relations in \(S\odot_{k'}R\) are
\[
 c\odot r=c
 \quad(c\in k,\ r\in R),
 \qquad
 s\odot c'=\beta(c')(s)
 \quad(s\in S,\ c'\in k').
\]
Here the first \(c\) is viewed in \(S\) through its
\(k\)-algebra structure and on the right in the resulting
\(k\)-algebra.  The inner \(c'\) is viewed in \(R\);
\(\beta(c')(s)\) is a scalar in \(k\).

The two bases differ in general.  As in the example of the initial
biring in \cite[Section~1.2(1)]{c2scalar:BorgerWieland}, take
\(k=\mathbb Z\), \(k'=\mathbb Q\), \(S=\mathbb Z\) and
\(R=\mathbb Q\).  The represented functor is the singleton
zero \(\mathbb Q\)-algebra, giving the indicated biring
structure.  The element \(1/2\in k'\) is not an element
of the outer algebra \(S=\mathbb Z\), so the outer-constant
relation \(c\odot r=c\) cannot be formed for \(c=1/2\).

With \(c\in k\) in the outer-constant relation and \(c'\in k'\) in
the inner-constant relation, and the other composition-product
relations as printed, the composition product is constructed as
there.  In Proposition~\ref{c2scalar:plethory} both bases are \(R\),
and the two quantifiers coincide.
\end{remark}
\space
\section{The scalar coefficient comparison}
\label{sec:c2-integer-coefficient}

All rings in this section are commutative and unital.  Polynomials are
actual polynomials, not equivalence classes of polynomial functions.
Every tensor product without an indicated base is over \(R\).

\begin{theorem}[Scalar coefficient comparison]
\label{thm:c2-integer-coefficient}
\label{c2scalar:general-comparison}
Let \(R\hookrightarrow S\) be an injective epimorphism of rings, and set
\[
 B=\{f\in S[X]\mid f(r)\in R\text{ for every }r\in R\}.
\]
Suppose that \(B\) is flat over \(R\).  Assume either of the following
conditions:
\begin{enumerate}
\item for every family \((Q_\alpha)\) of \(R\)-modules, the canonical map
\[
 \left(\prod_\alpha Q_\alpha\right)\otimes_R B
 \longrightarrow \prod_\alpha(Q_\alpha\otimes_R B)
\]
is injective;
\item for every \(m\geq 0\), the submodule
\[
 E_m=\sum_{r\in R}R(1,r,\ldots,r^m)\subseteq R^{m+1}
\]
is finitely generated.
\end{enumerate}
Then the coefficient map
\[
 \beta:S\otimes_R B\longrightarrow S[X],
 \qquad s\otimes f\longmapsto sf,
\]
is an isomorphism.
\end{theorem}

In particular, the conclusion holds if \(B\) is projective, or if \(R\)
is Noetherian and \(B\) is flat.  A free module has the product-injection
property: an element of its tensor product has support in finitely many
basis vectors, and coordinatewise vanishing kills each of these finitely
many coefficients.  Direct summands inherit that property, so projective
modules do as well.  Over a Noetherian ring every \(E_m\), as a submodule
of \(R^{m+1}\), is finitely generated.

The first condition is the product characterization of the
Mittag--Leffler property.  No flatness of \(S\) is assumed.
The proof will pass through the subalgebra of \(S\) generated by all
coefficients of elements of \(B\).

\begin{lemma}[A flat coefficient algebra]
\label{lem:c2-flat-coefficient-algebra}
Let \(B\subseteq S[X]\) be an \(R\)-subalgebra containing \(R[X]\),
stable under \(f(X)\mapsto f(X^k)\) for every \(k\geq0\), and flat
over \(R\).  Let \(C\subseteq S\) be the \(R\)-subalgebra generated by
all coefficients of all polynomials in \(B\).  Then \(C\) is flat
over \(R\).

More precisely, if \(\mathcal M\) is the multiplicative set of monic
polynomials in \(R[X]\) and \(U=\mathcal M^{-1}B\), then
\[
 C\subseteq U\subseteq \mathcal M^{-1}S[X]
\]
and the inclusion \(C\subseteq U\) has an \(R\)-linear retraction
given by the constant Laurent coefficient at \(X=\infty\).
\end{lemma}

\begin{proof}
The zero-ring case is immediate.  A monic polynomial is a
nonzerodivisor on \(S[X]\), by comparing highest coefficients.
Thus \(B\to U\) is injective and \(U\) embeds in
\(\mathcal M^{-1}S[X]\).  The module \(U\) is \(R\)-flat, since it is
a localization of the \(R\)-flat algebra \(B\).

For \(f(X)=\sum_{i=0}^m c_iX^i\in B\), the \(m+1\) elements
\(f(X^k)\), \(0\leq k\leq m\), lie in \(B\).  They form a linear
system for the constants \(c_i\), with matrix
\(\bigl((X^k)^i\bigr)_{0\leq k,i\leq m}\) and determinant
\[
 V_m(X)=\prod_{0\leq i<j\leq m}(X^j-X^i).
\]
This determinant is monic.  The adjugate identity, after inverting
\(V_m\), places every \(c_i\) in \(U\).  Consequently \(C\subseteq U\).

Put \(t=X^{-1}\).  For a monic denominator
\(g(X)=X^d+g_{d-1}X^{d-1}+\cdots+g_0\), its inverse in \(S((t))\)
is
\[
 t^d(1+g_{d-1}t+\cdots+g_0t^d)^{-1}.
\]
The power series in parentheses has coefficients in \(R\).
It follows that the constant Laurent coefficient of \(f/g\) is a
finite \(R\)-linear combination of coefficients of \(f\), and hence
belongs to \(C\).  This defines an \(R\)-linear map
\(\rho:U\to C\).  A constant \(c\in C\) has constant Laurent
coefficient \(c\), so \(\rho|_C=\mathrm{id}_C\).
Therefore \(C\) is a direct summand of the flat \(R\)-module \(U\).
In particular \(C\) is flat.  The retraction is not asserted to be
multiplicative.
\end{proof}

\begin{lemma}[Null coefficients become coefficients after scalar multiplication]
\label{lem:c2-null-coefficients}
In the situation of Theorem~\ref{thm:c2-integer-coefficient}, let
\[
 N_m=\left\{(a_0,\ldots,a_m)\in R^{m+1}:
             \sum_{i=0}^m a_ir^i=0\text{ for all }r\in R\right\},
\]
and let \(I\subseteq R\) be the ideal generated by all coordinates of
all \(N_m\).  For the coefficient algebra \(C\), one has \(IS\subseteq C\).
If \(F=C\otimes_R C\), \(\mu:F\to C\) is multiplication, and
\(L=\ker\mu\), then \(I^2L=0\).
\end{lemma}

\begin{proof}
Let \(a\) be a coefficient of a null polynomial of degree at most \(m\).
For \(m=0\), this coefficient is zero.  Otherwise evaluate that polynomial
at \(1,r,r^2,\ldots,r^m\).  The adjugate of the Vandermonde matrix gives
\[
 aV_m(r)=0\qquad(r\in R),
 \quad
 V_m(Z)=\prod_{0\leq i<j\leq m}(Z^j-Z^i).
\]
The polynomial \(V_m\) is monic.  For every \(s\in S\), the actual
polynomial \(asV_m(X)\) takes the value zero on \(R\); it belongs to
\(B\) and has leading coefficient \(as\).  Hence \(as\in C\).
Taking finite linear combinations proves \(IS\subseteq C\).

For \(c\in C\), write \(\delta(c)=c\otimes1-1\otimes c\).
Given \(a,b\in I\), multiplication by \(a\) and by \(b\) defines
\(R\)-linear maps \(S\to C\).  Apply their tensor product to
\[
 c\otimes1=1\otimes c\quad\text{in }S\otimes_R S,
\]
which holds because \(R\to S\) is an epimorphism.  The result is
\[
 ac\otimes b=a\otimes bc,
 \qquad\text{equivalently}\qquad ab\,\delta(c)=0.
\]
The ideal \(L\) is generated by the elements \(\delta(c)\), so
\(I^2L=0\).  This argument does not tensor an injection with \(S\).
\end{proof}

\begin{lemma}[The null-evaluation kernel after tensoring]
\label{lem:c2-null-evaluation}
Set \(G=B\otimes_R B\).  Under either condition of
Theorem~\ref{thm:c2-integer-coefficient}, the kernel of
\[
 G^{m+1}\longrightarrow\prod_{r\in R}G,
 \qquad (g_i)\longmapsto\left(\sum_i r^ig_i\right)_{r\in R},
\]
is the image of \(N_m\otimes_R G\).
\end{lemma}

\begin{proof}
The module \(G\) is flat.  Under condition~(1), it also has the
product-injection property.  Indeed, its product map factors as
\[
 \left(\prod_\alpha Q_\alpha\right)\otimes B\otimes B
 \longrightarrow
 \left(\prod_\alpha(Q_\alpha\otimes B)\right)\otimes B
 \longrightarrow
 \prod_\alpha(Q_\alpha\otimes B\otimes B).
\]
The first arrow is injective by condition~(1) and flatness of the last
factor \(B\); the second is injective by applying condition~(1) to
the family \(Q_\alpha\otimes B\).
Tensoring
\[
 0\longrightarrow N_m\longrightarrow R^{m+1}
 \longrightarrow\prod_{r\in R}R
\]
with \(G\), and then using this product injection, proves the claim.

Under condition~(2), finitely many actual evaluation rows generate \(E_m\).
To see this, express each member of a finite generating set as a finite
linear combination of actual rows and take their finite union.
Vanishing at the resulting finite set of evaluation points is equivalent
to vanishing at every point, for coefficients in any \(R\)-module.
Replace the displayed infinite product by the corresponding finite
product and use flatness of \(G\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:c2-integer-coefficient}]
Use the notation \(C,U,\rho,F,L,G\) of the preceding lemmas and put
\(H=U\otimes_R U\).  There is an injection \(G\hookrightarrow H\):
\[
 B\otimes B\hookrightarrow U\otimes B\hookrightarrow U\otimes U.
\]
The first injection uses flatness of \(B\), and the second uses
flatness of \(U\).  Also \(F\hookrightarrow H\) is a split
\(R\)-module injection, with retraction \(\rho\otimes\rho\).
The algebra \(H\) is the localization of \(G\) in the monic
denominators from both factors.

For \(f(X)=\sum_{i=0}^m c_iX^i\in B\), set
\(\delta_i=c_i\otimes1-1\otimes c_i\in F\).
Since \(f(r)\in R\), one has
\[
 \sum_{i=0}^m r^i\delta_i=0\qquad(r\in R).
\]
Choose a common product \(D\) of monic denominators from the two
factors so that \(d_i=D\delta_i\in G\) for all \(i\).
Such a common denominator exists because there are finitely many
\(c_i\), each an element of \(U\).  The relation
\(\sum r^id_i=0\) holds in \(H\), and hence in \(G\), because
\(G\hookrightarrow H\).  Lemma~\ref{lem:c2-null-evaluation} implies
that each \(d_i\) belongs to \(IG\).
Dividing by \(D\) gives \(\delta_i\in IH\); applying
\(\rho\otimes\rho\) then gives \(\delta_i\in IF\).

The algebra \(C\) is generated by the coefficients of elements of \(B\).
Moreover,
\[
 \delta(c+c')=\delta(c)+\delta(c'),\qquad
 \delta(cc')=(c\otimes1)\delta(c')+(1\otimes c')\delta(c).
\]
Consequently these coefficient differences generate \(L\) as an ideal
of \(F\), and \(L\subseteq IF\).

Multiplication \(\mu:F\to C\) has the \(R\)-linear section
\(\sigma(c)=c\otimes1\).  The map
\(\pi=\mathrm{id}_F-\sigma\mu:F\to L\) is an \(R\)-linear
retraction.  Thus \(L\subseteq IF\) implies \(L\subseteq IL\);
the reverse containment is automatic, so \(L=IL=I^2L\).
Lemma~\ref{lem:c2-null-coefficients} now yields \(L=0\).
Therefore \(R\to C\) is an epimorphism and, by
Lemma~\ref{lem:c2-flat-coefficient-algebra}, it is flat.

Tensor the inclusion \(B\subseteq C[X]\) with the flat module \(C\).
Using \(C\otimes_R C\simeq C\), one obtains an injection
\[
 C\otimes_R B\hookrightarrow C\otimes_R C[X]\simeq C[X].
\]
It is surjective because \(R[X]\subseteq B\), so it is an isomorphism.
Finally,
\[
 S\otimes_R B
 \simeq S\otimes_C(C\otimes_R B)
 \simeq S\otimes_C C[X]
 \simeq S[X].
\]
On pure tensors the composite is \(s\otimes f\mapsto sf\).
It is exactly \(\beta\).
\end{proof}

\subsection{A second proof under finite generation of the evaluation modules}
\label{subsec:c2-integer-socle}

The following independent argument retains the local information supplied
by condition~(2).

\begin{lemma}
\label{lem:c2-integer-infinite-residue}
If \(\mathfrak p\subseteq R\) has infinite residue field, then
\(B_{\mathfrak p}=R_{\mathfrak p}[X]\) inside \(S_{\mathfrak p}[X]\).
In particular \(C_{\mathfrak p}=R_{\mathfrak p}\).
\end{lemma}

\begin{proof}
For \(f\in B\) of degree at most \(m\), choose \(m+1\) elements
\(r_0,\ldots,r_m\in R\) with distinct images in \(\kappa(\mathfrak p)\).
This is possible since \(R/\mathfrak p\) is infinite whenever its
fraction field is infinite.  The determinant
\(\prod_{i<j}(r_j-r_i)\) lies outside \(\mathfrak p\).
The Vandermonde system has its value vector in \(R^{m+1}\), so its
adjugate puts every coefficient of \(f\) in \(R_{\mathfrak p}\).
The reverse inclusion follows from \(R[X]\subseteq B\).
Localization preserves \(R\hookrightarrow S\).
\end{proof}

\begin{proof}[Alternative proof under condition~(2)]
Keep \(C\) from Lemma~\ref{lem:c2-flat-coefficient-algebra}, and put
\(F=C\otimes_R C\), \(L=\ker(F\to C)\).  The module \(F\) is flat.
By Lemma~\ref{lem:c2-integer-infinite-residue}, the support of \(L\)
is contained in the finite-residue primes.  Each such prime is maximal,
since \(R/\mathfrak p\) is a subring of a finite field and is therefore
itself a field.

Let \(\mathfrak m\) be such a maximal ideal and
\(q=|R/\mathfrak m|\).  Choose representatives
\(a_0=0,a_1,\ldots,a_{q-1}\) and set
\[
 P(X)=\prod_{i=0}^{q-1}(X-a_i).
\]
The ideal \(J=\sum_{r\in R}RP(r)\) is the image of \(E_q\) under the
coefficient functional defined by \(P\), hence is finitely generated.
It lies in \(\mathfrak m\).  For \(u\in\mathfrak m\),
\[
 P(u)=u\prod_{i=1}^{q-1}(u-a_i),
\]
and the remaining factors are units in \(R_{\mathfrak m}\).
Thus \(J_{\mathfrak m}=\mathfrak mR_{\mathfrak m}\).

Write \(A=R_{\mathfrak m}\), \(\mathfrak n=\mathfrak mA\),
\(C'=C_{\mathfrak m}\), \(S'=S_{\mathfrak m}\), and
\(F'=C'\otimes_A C'\).  Suppose \(L_{\mathfrak m}\ne0\).
Its support in \(\operatorname{Spec}A\) is contained in
\(\{\mathfrak n\}\).  For \(0\ne x\in L_{\mathfrak m}\), this gives
\(\sqrt{\operatorname{Ann}_A(x)}=\mathfrak n\).
Since \(\mathfrak n\) is finitely generated, a power of it annihilates
\(x\).  Explicitly, if \(t_1,\ldots,t_h\) generate \(\mathfrak n\),
choose \(e_i\geq1\) with \(t_i^{e_i}x=0\).  Then
\(\mathfrak n^{1+\sum_i(e_i-1)}x=0\), since every monomial of that
total degree is divisible by some \(t_i^{e_i}\).
Choosing the least positive power \(N\) with \(\mathfrak n^Nx=0\)
and a nonzero element of \(\mathfrak n^{N-1}x\) produces
\(0\ne y\in L_{\mathfrak m}\) with \(\mathfrak n y=0\).

Let \(V=\operatorname{Ann}_A(\mathfrak n)\).
A finite set of generators of \(\mathfrak n\) expresses \(V\) as the
kernel of a map \(A\to A^h\).  Flatness of \(F'\) therefore identifies
\[
 \operatorname{Ann}_{F'}(\mathfrak n)=V\otimes_A F'.
\]
Since this contains \(y\ne0\), choose \(0\ne a\in V\).
Then \(\operatorname{Ann}_A(a)=\mathfrak n\).
The injection \(A\hookrightarrow S'\) shows
\(\mathfrak nS'\ne S'\), since otherwise \(a=0\).
The base change \(A/\mathfrak n\to S'/\mathfrak nS'\) is a nonzero
epimorphism from a field, hence is an isomorphism.
It follows that \(aS'=aA\), and thus \(aC'=aA\).

Tensoring the injection \(aA\hookrightarrow A\) with flat \(C'\)
now shows that the unit map
\[
 A/\mathfrak n\longrightarrow C'/\mathfrak nC'
\]
is an isomorphism.  Hence \(F'/\mathfrak nF'=A/\mathfrak n\), and
\[
 V\otimes_A F'
 \simeq V\otimes_{A/\mathfrak n}(F'/\mathfrak nF')
 \simeq V.
\]
Its natural image in \(F'\) is \(V(1\otimes1)\), on which
multiplication \(F'\to C'\) is injective because \(A\hookrightarrow C'\).
This contradicts the nonzero socle element \(y\) of the kernel.
Therefore \(L_{\mathfrak m}=0\).  All other localizations of \(L\)
were already zero, so \(L=0\) globally.
Thus \(R\to C\) is a flat epimorphism, and the last scalar-extension
step of the main proof yields \(\beta\).
\end{proof}

\subsection{A conductor proof over domains}
\label{subsec:c2-integer-domain}

\begin{proposition}
\label{prop:c2-integer-domain}
If \(R\) is an integral domain and \(R\hookrightarrow S\) is an
epimorphism, flatness of \(B\) alone implies that \(\beta\) is an
isomorphism.
\end{proposition}

\begin{proof}
Let \(K=\operatorname{Frac}(R)\).
The base change \(K\to S\otimes_R K\) is a nonzero epimorphism from
a field, so \(S\otimes_R K=K\).
The coefficient algebra \(C\) is flat, hence torsion-free over \(R\).
Its map to \(S\otimes_R K\) is injective: an element in its kernel is
killed, already in \(S\) and hence in \(C\), by some nonzero element
of \(R\), so it is zero.  This gives \(R\subseteq C\subseteq K\).

For \(c=a/b\in C\), with \(a,b\in R\) and \(b\ne0\), put
\(J=(R:c)=\{u\in R:uc\in R\}\).
The kernel of
\[
 R^2\longrightarrow R,\qquad (u,v)\longmapsto au-bv
\]
consists of the pairs \((u,uc)\), \(u\in J\).
Tensor with flat \(C\).  The pair \((1,c)\) in the new kernel has an
expression as a finite sum of \((u_i,u_ic)z_i\), where \(u_i\in J\),
\(z_i\in C\), and \(\sum_i u_iz_i=1\).
Each \(u_i\) annihilates \(c\otimes1-1\otimes c\) in \(C\otimes C\).
Their displayed linear combination then gives
\(c\otimes1=1\otimes c\).  Thus \(R\to C\) is a flat epimorphism.
The final scalar-extension step of the main proof applies.
\end{proof}

\subsection{Checks on the scope}

The comparison is split surjective before any hypothesis on flatness:
\[
 S[X]\longrightarrow S\otimes_R B,\qquad
 \sum_n s_nX^n\longmapsto\sum_n s_n\otimes X^n
\]
is a section.  If \(Q=B/R[X]\), right exactness gives
\[
 0\longrightarrow S[X]\longrightarrow S\otimes_R B
 \longrightarrow S\otimes_R Q\longrightarrow0,
 \qquad
 \ker\beta\simeq S\otimes_R Q.
\]
Although \(Q\hookrightarrow(S/R)[X]\) and \(S\otimes_R(S/R)=0\),
tensoring the first inclusion by \(S\) is not justified without flatness.
The proofs above supply the required injectivity.

If \(S\) is flat, the conclusion follows immediately by tensoring
\(B\hookrightarrow S[X]\) with \(S\).
More generally, if there is an injective \(R\)-algebra map \(S\to V\)
with \(V\) flat over \(R\), flatness of \(B\) and of \(V\) gives
\[
 S\otimes_R B\hookrightarrow V\otimes_R B
 \hookrightarrow V\otimes_R S[X]\simeq V[X].
\]
The last identification uses
\(V\otimes_R S\simeq V\otimes_S(S\otimes_R S)\simeq V\).
The composite factors through \(\beta\), proving its injectivity.
This argument requires an actual embedding into such a flat algebra;
no such embedding is assumed in the general theorem.
Another complete special case occurs when \(R\) has a monic null
polynomial \(h\) of positive degree \(d\).  Monic division gives
\[
 B=hS[X]\oplus B_{<d}
\]
as \(R\)-modules.  Thus \(S\) is a direct summand of \(B\), so flatness
of \(B\) implies flatness of \(S\).

There are nonflat \(S\) covered by the theorem.  For an infinite field
\(k\), take \(R=k[t]\), \(S=k(t)\times k\), with
\(a(t)\mapsto(a(t),a(0))\).
The mixed tensor factors vanish, so \(R\to S\) is an injective
epimorphism, while \((0,1)\) is nonzero \(t\)-torsion.
Interpolation at distinct constants of \(k\) shows \(B=R[X]\);
the second component agrees with the reduction of the first on the
infinite field \(k\), hence as a polynomial.
Here \(B\) is free and each \(E_m=R^{m+1}\).

By contrast, for \(\mathbb Z\hookrightarrow\mathbb Q\times\mathbb F_p\)
the polynomial \((0,X^p-X)\) is a nonzero element of \(B\) killed by \(p\).
This extension is again injective and epimorphic, but \(B\) is not flat.
It does not contradict the theorem.

\paragraph{References.}
The ring-epimorphism criteria and their field and base-change consequences
are in the Stacks Project, \url{https://stacks.math.columbia.edu/tag/04VM}.
Flatness and localization are used in their ordinary exactness sense,
as in \url{https://stacks.math.columbia.edu/tag/00H9}.
The product characterization of Mittag--Leffler modules is
\url{https://stacks.math.columbia.edu/tag/059H}.
The domain conductor argument is also the flat-overring argument in
F.~W.~Call, \emph{Epimorphic flat maps}, Proceedings of the Edinburgh
Mathematical Society 29 (1986), 57--59.

\section{Vandermonde annihilators and all tensor powers}
\label{c2scalar:annihilator-method}

The coefficient-algebra argument proves the scalar comparison by constructing
a flat epimorphic intermediate algebra. We give a second argument that works
directly with the kernel of the coefficient map. Its two steps use the
Vandermonde determinants and their annihilator in opposite directions.

\begin{proof}[An annihilator proof of Theorem~\ref{c2scalar:general-comparison}]
The inclusion \(R[X]\subset B\) induces an \(S\)-linear section
\(j:S[X]\longrightarrow S\otimes_R B\) of \(\beta\).
Thus \(K=\ker\beta\) is a direct summand of the flat \(S\)-module
\(S\otimes_R B\). If \(B\) is Mittag--Leffler over \(R\), then
\(S\otimes_R B\), and hence \(K\), is Mittag--Leffler over \(S\):
for any family of \(S\)-modules, the product comparison after tensoring
over \(S\) with \(S\otimes_R B\) is the product comparison after
tensoring over \(R\) with \(B\).

Take \(z=\sum_{i=1}^h s_i\otimes b_i\in K\), and choose \(d\geq1\)
strictly larger than the degrees of all \(b_i\).
Let \(J\subset S\) be the ideal generated by the determinants
\[
 v(r_1,\ldots,r_d)=\prod_{1\leq i<j\leq d}(r_j-r_i),
 \qquad r_1,\ldots,r_d\in R.
\]
The evaluation matrix on \(r_1,\ldots,r_d\) has entries in \(R\).
Its adjugate, applied to the coefficient vector of \(b_i\), shows that
\(v b_i\in R[X]\), since all evaluations of \(b_i\) lie in \(R\).
Consequently \(vz\) belongs to \(j(S[X])\). It also belongs to
\(K\), and the section identifies \(j(S[X])\cap K\) with zero.
Every generator of \(J\) therefore annihilates \(z\):
\begin{equation}
 Jz=0.\label{c2scalar:kernel-vandermonde}
\end{equation}

We next prove that \(\operatorname{Ann}_S(J)\) annihilates the whole
module \(K\). Set
\[
 H(T)=\prod_{1\leq i<j\leq d}(T^j-T^i)\in R[T].
\]
This is monic, including the case \(d=1\), when it is the constant
polynomial \(1\). For every \(r\in R\), its value \(H(r)\) is a
generator of the indicated form, using the points \(r,r^2,\ldots,r^d\),
so \(H(r)\in J\).
For \(u\in\operatorname{Ann}_S(J)\) and \(a\in S\), the polynomial
\(uaH(T)\) has value zero at every \(r\in R\), and hence belongs
to \(B\). Thus multiplication by \(u\) on the \(R\)-module \(S\)
factors as
\[
 S\xrightarrow{\ a\mapsto uaH\ }B
 \xrightarrow{\ \text{coefficient of }T^{\deg H}\ }S.
\]
Tensor this factorization with the injection \(B\hookrightarrow S[X]\).
The middle vertical map \(B\otimes_R B\longrightarrow B\otimes_R S[X]\)
is injective, by flatness of \(B\). If an element lies in the kernel
of \(S\otimes_R B\longrightarrow S\otimes_R S[X]\), its image
in \(B\otimes_R B\) is therefore zero, so multiplication by \(u\)
kills it. The epimorphism identity \(S\otimes_R S=S\) identifies
this kernel with \(K\). We have proved
\begin{equation}
 \operatorname{Ann}_S(J)K=0.
 \label{c2scalar:double-annihilator}
\end{equation}

Index the chosen determinant generators of \(J\) by \(\lambda\).
If the finite-evaluation alternative holds, choose finitely many actual
evaluation rows spanning \(E_{d-1}\). Such a choice exists: write a
finite generating set of \(E_{d-1}\) as finite combinations of the
defining evaluation rows, and take the union of the rows used.
Multilinearity of a determinant now expresses every determinant on
\(d\) arbitrary rows as an \(R\)-linear combination of determinants
on that finite set. Hence \(J\) has a finite determinant generating
family in this case.

Tensor the exact-at-the-middle sequence
\[
 0\longrightarrow\operatorname{Ann}_S(J)\longrightarrow S
 \xrightarrow{\ a\mapsto(v_\lambda a)_\lambda\ }
 \prod_\lambda S
\]
with the flat \(S\)-module \(K\).
The subsequent map to \(\prod_\lambda K\) is injective either by
the Mittag--Leffler property of \(K\), or because the product is finite.
We obtain
\[
 \operatorname{Ann}_K(J)=\operatorname{Ann}_S(J)K=0.
\]
Equation~\eqref{c2scalar:kernel-vandermonde} gives \(z=0\).
Thus \(\beta\) is injective, and its section already proves
surjectivity. Notice that no tensoring of a monomorphism with the
possibly nonflat \(R\)-module \(S\) entered the argument.
\end{proof}

\begin{theorem}[Relative tensor comparison and composition]
\label{c2scalar:full-relative-comparison}
Let \(R\hookrightarrow S\) be an injective epimorphism of commutative
unital rings and let
\[
 B_n=\{f\in S[X_1,\ldots,X_n]: f(R^n)\subset R\},\qquad B=B_1.
\]
Assume that \(B\) is \(R\)-flat and that either \(B\) is
Mittag--Leffler or every bounded-degree evaluation module \(E_m\)
is finitely generated. Then the coefficient map and every
separation-of-variables map are isomorphisms:
\[
 \beta:S\otimes_R B\xrightarrow{\sim}S[X],\qquad
 \theta_n:B^{\otimes_R n}\xrightarrow{\sim}B_n,
 \quad\bigotimes_i b_i\longmapsto\prod_i b_i(X_i).
\]
The usual polynomial operations and ordinary substitution give the unique
\(R\)-\(R\)-biring and \(R\)-plethory structures compatible with
\(R[X]\hookrightarrow B\). Flatness of \(B\) suffices if \(R\)
is Noetherian; projectivity of \(B\) suffices over an arbitrary \(R\).
\end{theorem}

\begin{proof}
Theorem~\ref{c2scalar:general-comparison} proves \(\beta\).
Proposition~\ref{c2scalar:conditional-tensors} then proves all
\(\theta_n\), and Proposition~\ref{c2scalar:plethory} supplies
the co-operations, composition and their uniqueness. These propositions
state and prove the individual compatibility identities, including the
injections of the tensor powers into the corresponding polynomial rings.
If \(R\) is Noetherian, each \(E_m\) is a submodule of the finite
Noetherian module \(R^{m+1}\), and is finitely generated.
A projective module is a direct summand of a free module. Product
comparison is injective for a free module, because an element of a tensor
product with a direct sum has finite support; the property passes to a
direct summand. Projective modules are also flat. This proves the two
stated sufficient conditions.
\end{proof}

We also give the tensor argument in its other orientation, in which one
tensors the entire multivariable evaluation kernel by one copy of \(B\).
This makes the role of finite grids explicit.

\begin{proof}[A second tensor induction]
For \(\mathbf X=(X_1,\ldots,X_n)\), consider evaluation modulo \(R\):
\[
 e_n:S[\mathbf X]\longrightarrow\prod_{a\in R^n}S/R,
 \qquad f\longmapsto(f(a)\bmod R)_a.
\]
Its kernel is \(B_n\). Flatness of \(B\) identifies
\(B_n\otimes_R B\) with the kernel after tensoring this map by \(B\).
The coefficient comparison identifies
\[
 S[\mathbf X]\otimes_R B=S[\mathbf X,Y],
 \qquad (S/R)\otimes_R B=S[Y]/B.
\]
For the second identity, tensor \(0\to R\to S\to S/R\to0\)
with \(B\); the first arrow stays injective by flatness, and the
middle term is \(S[Y]\) by \(\beta\).

If \(B\) is Mittag--Leffler, the product comparison is injective.
The kernel in question is therefore the set of polynomials \(F\)
such that \(F(a,Y)\in B\) for every \(a\in R^n\). This is
exactly \(B_{n+1}\), by evaluating also at every \(Y=r\in R\).

In the finite-evaluation case, fix a box of monomials
\(\mathbf X^\nu\) with \(0\leq\nu_i\leq m_i\).
For each variable choose finitely many evaluation rows spanning
\(E_{m_i}\). The evaluation row of any \(a\in R^n\) is the tensor
product of its one-variable rows; it is consequently an \(R\)-linear
combination of the rows on the finite Cartesian grid of chosen values.
Thus, on this box, evaluation at that finite grid has precisely the
same kernel as evaluation everywhere. This remains true after tensoring
by \(B\), because the row identities still have their coefficients
in \(R\). A finite product commutes with tensoring, so the preceding
kernel computation applies to the box. Every polynomial lies in some
box, and filtered unions of these kernels recover \(B_n\).
Tensoring commutes with filtered colimits, giving
\(B_n\otimes_R B=B_{n+1}\) without a product hypothesis.
Starting from \(B_1=B\) proves all \(\theta_n\).
\end{proof}

\begin{proposition}[Two sufficient product comparisons]
\label{c2scalar:two-products}
Suppose that \(B\) is \(R\)-flat. The conclusions of
Theorem~\ref{c2scalar:full-relative-comparison} also hold if the
two natural maps
\[
 S^R\otimes_R B\longrightarrow(S\otimes_R B)^R,
 \qquad (S/R)^R\otimes_R B
 \longrightarrow((S/R)\otimes_R B)^R
\]
are injective. No product comparison for other families is needed.
\end{proposition}
\begin{proof}
The determinant generators used in the scalar argument are indexed by
\(R^d\). When \(R\) is infinite, each finite positive power has
the same cardinality as \(R\); when \(R\) is finite, all these
products are finite. The first comparison therefore gives the needed
product injection for \(S\otimes_R B\) over \(S\), and then
for its direct summand \(K\). The annihilator proof of \(\beta\)
uses just this injection. The second comparison gives the evaluation
product injection indexed by \(R^n\) in the second tensor induction.
The co-operation and composition proof then applies without change.
If \(R\) is the zero ring, \(S\) and all these modules are zero,
and the conclusion is immediate.
\end{proof}

\section{Closed components and the flatness hypothesis}

\begin{proposition}[A regular element and a closed component]
\label{c2scalar:closed-component}
Let \(t\) be a regular nonunit in \(R\), assume that \(k=R/tR\)
is a field, and give \(S=R[1/t]\times k\) its diagonal
\(R\)-algebra structure. This map is an injective epimorphism.
If \(k\) is infinite, then \(B=R[X]\).
If \(k\) is finite, then \(B\) is not flat, the coefficient map
\(\beta\) is not injective, and \(B\) has no compatible coaddition.
\end{proposition}
\begin{proof}
The first component is injective since \(t\) is regular.
Multiplication on the tensor square is an isomorphism on each diagonal
factor: localization and quotient are epimorphic algebras. Each mixed
factor is zero, since \(t\) is invertible in the localization and
zero in \(k\). This proves epimorphy.

Suppose first that \(k\) is infinite. Write an element of \(B\)
as \((g,h)\in R[1/t][X]\times k[X]\), and choose \(N\geq0\)
with \(t^Ng\in R[X]\). On a degree bound for \(g\), lift enough
distinct elements of \(k\) to points \(r_i\in R\).
The values \(g(r_i)\) lie in \(R\). If \(N>0\), evaluation of
\(t^Ng\) modulo \(t^N\) is therefore zero. The Vandermonde
determinant is a unit modulo \(t\), and hence modulo \(t^N\): an
inverse modulo \(t\) is lifted by a finite geometric series.
Every coefficient of \(t^Ng\) is consequently divisible by \(t^N\)
in \(R\). Regularity of \(t\) gives \(g\in R[X]\).
The values of \(h\) on \(k\) equal those of the reduction of
\(g\), so these polynomials are equal because \(k\) is infinite.
Thus \((g,h)\) is the diagonal image of an element of \(R[X]\).

Now let \(k\) have cardinality \(q\), and set
\[
 P(X)=X^q-X,\qquad U(X)=P(X)/t,
 \qquad V(X)=(U(X)^q-U(X))/t.
\]
For every \(r\in R\), its residue satisfies \(\bar r^q=\bar r\),
so \(U(r)\in R\), and the same argument gives \(V(r)\in R\).
The actual polynomial \((0,P)\in S[X]\) is nonzero, belongs to
\(B\), and is killed by \(t\). Since multiplication by \(t\)
is injective on \(R\), it would be injective on every flat
\(R\)-module. Hence \(B\) is not flat.

The second component of \(S\otimes_R B\) is \(k\otimes_R B=B/tB\).
The element
\[
 C=(P^2/t,0)=(tU^2,0)
\]
belongs to \(B\), because its horizontal values lie in \(tR\).
Its class in \(B/tB\) maps to zero in \(k[X]\).
If \(C=t(g,h)\) with \((g,h)\in B\), then \(g=U^2\) in
\(R[1/t][X]\). Membership in \(B\) would imply that the residues
of \(U(r)^2\) depend only on \(r\bmod t\). But
\[
 U(0)=0,\qquad U(t)=t^{q-1}-1\equiv-1\pmod t.
\]
The two arguments have the same residue, and the displayed squares
have different residues. Thus \(C\notin tB\), proving that
\(\beta\) has a nonzero kernel.

For the coaddition obstruction, every horizontal projection \(g\)
of an element of \(B\) has the property
\[
 a\equiv b\pmod t\quad\Longrightarrow\quad
 g(a)\equiv g(b)\pmod t.
\]
Indeed its vertical component is a polynomial on \(k\).
The mixed difference of a separated product \(g(X)h(Y)\) at
the corners of \(\{0,t\}\times\{0,t^2\}\) is
\((g(t)-g(0))(h(t^2)-h(0))\in t^2R\).
It follows by addition that the same mixed difference lies in
\(t^2R\) for the horizontal polynomial of every binary tensor.

The polynomial \(F=(tUV,0)\) belongs to \(B\).
We have \(B[1/t]=R[1/t][X]\), because diagonal \(R[X]\)
already gives all horizontal polynomials after inversion of \(t\).
A compatible coaddition, after this localization, must be the usual
one on the polynomial algebra: it is an algebra map determined by
its prescribed value \(X\mapsto X+Y\). Its value on \(F\)
would therefore have horizontal polynomial
\(tU(X+Y)V(X+Y)\).

We compute its mixed difference. First,
\[
 U(t)\equiv-1,\quad U(t^2)\equiv0,
 \quad V(t^2)\equiv1\pmod t.
\]
The last congruence follows from
\(U(t^2)=t^{2q-1}-t\) and
\(V(t^2)=U(t^2)^q/t-U(t^2)/t\).
Expanding \((t+t^2)^q\) shows that
\[
 U(t+t^2)-U(t)-U(t^2)\in t^2R:
\]
every mixed term, after division by \(t\), contains at least
\(t^q\), and \(q\geq2\).
Write \(a=U(t)\), \(b=U(t^2)\). Here \(b\in tR\).
Every mixed term in \((a+b)^q-a^q-b^q\) with at least two
factors \(b\) lies in \(t^2R\), and the term with one factor
does too because \(q\in tR\). The preceding congruence thus gives
\[
 V(t+t^2)\equiv V(t)+V(t^2)\pmod t.
\]
Since \(U(0)=V(0)=0\), division of the required mixed difference
by \(t\), followed by reduction modulo \(t\), gives
\[
 (-1)\bigl(V(t)+1\bigr)-(-1)V(t)-0=-1.
\]
The mixed difference is \(-t\bmod t^2R\), which is nonzero:
\(t\in t^2R\) would contradict regularity and the fact that
\(t\) is not a unit. It cannot be the horizontal image of a binary
tensor. This proves the failure of compatible coaddition.
The choices \(R=\mathbb Z\), \(t=p\), and
\(R=\mathbb F_q[t]\) give the mixed- and equal-characteristic cases.
\end{proof}

\begin{proposition}[A free polynomial module over a nonflat epimorphic algebra]
\label{c2scalar:free-positive}
Let \(R=\mathbb Z+x\mathbb Q[x]\), \(F=\mathbb Q(x)\), and
\(S=F\times\mathbb Q\), with the map
\(r\mapsto(r,r(1))\). Then \(R\hookrightarrow S\) is an
injective epimorphism, and \(S\) cannot embed into a flat
\(R\)-module. Nevertheless \(B\) is free over \(R\), with basis
\[
 e_n=\left(\binom{X}{n},\binom{X}{n}\right),\qquad n\geq0.
\]
It strictly contains \(R[X]\), and all conclusions of
Theorem~\ref{c2scalar:full-relative-comparison} hold.
\end{proposition}
\begin{proof}
The fraction field of \(R\) is \(\mathbb Q(x)\): it contains
\(x\), all rational constants, and all their quotients.
Evaluation at \(1\) maps \(R\) onto \(\mathbb Q\), since
\(cx\mapsto c\) for every \(c\in\mathbb Q\).
Thus the two factors are epimorphic \(R\)-algebras.
Their mixed tensor product is zero because \(x-1\) is invertible
in \(F\) and acts as zero on the second factor. Multiplication
on \(S\otimes_R S\) is consequently an isomorphism.
The nonzero element \((0,1)\in S\) is killed by \(x-1\),
which is a nonzero element of the domain \(R\).
It cannot remain nonzero in a flat \(R\)-module, so no such
embedding of \(S\) exists.

Write an element of \(B\) as \((f,h)\).
For \(0\leq j\leq\deg f\), its value at the integer \(j\)
has horizontal component in \(R\). Successive forward differences
therefore put all Newton coefficients \(a_n\) of \(f\) in \(R\):
\[
 f(X)=\sum_{n=0}^{\deg f}a_n\binom{X}{n}.
\]
The Newton identity holds over \(F\), since the displayed
polynomials form a basis in each bounded degree and forward
differences give the coefficients.

Conversely, each binomial polynomial takes \(R\) into \(R\).
For \(r=m+xg(x)\), with \(m\in\mathbb Z\) and
\(g(x)\in\mathbb Q[x]\), the value \(\binom r n\)
is a rational polynomial in \(x\) whose constant term is the
integer \(\binom m n\). This is precisely membership in \(R\).
Thus each paired polynomial \(e_n\) belongs to \(B\).

Evaluation of \((f,h)\) at every integer \(j\) also gives
\[
 h(j)=\sum_n a_n(1)\binom j n.
\]
Both sides are polynomials over \(\mathbb Q\), and equality at
all integers implies equality as polynomials. Hence
\((f,h)=\sum_n a_n e_n\), and the coefficients are unique by
linear independence in the first factor. This proves freeness.
The leading coefficient \(1/2\) of \(e_2\) does not belong to
\(R\), so \(B\ne R[X]\).
Freeness supplies the hypotheses of
Theorem~\ref{c2scalar:full-relative-comparison}.
\end{proof}

\section{Conductor orders and integer-valued polynomials}
\label{c6int:conductor-section}

The valuation-ordering argument is due to Bhargava
\cite[Theorem 14 and Corollary 3, p.~118]{C6Bhargava1997};
Chabert gives the corresponding valued-field formulation
\cite[Proposition 2.6, pp.~4--5]{C6Chabert2009}.
The patching proof below uses Milnor's construction and Whitehead's
matrix identity, with the arbitrary-rank step supplied explicitly
\cite[I.1.11, I.2.7(4), I.2.8]{C6Weibel2013}.
The global step uses the Mittag--Leffler criteria and Bass's theorem,
with all local-rank hypotheses verified.  Elliott's earlier flatness
criteria and conjectures are cited where they enter.

For a domain \(D\) with fraction field \(K\), write
\[
 \operatorname{Int}(D,E)=\{f\in K[X]:f(D)\subseteq E\},
 \qquad \operatorname{Int}(D)=\operatorname{Int}(D,D),
\]
whenever \(E\) is a \(D\)-submodule of \(K\).  In the first six results
let \(V\) be a discrete valuation ring with uniformizer \(\pi\),
fraction field \(K\), normalized valuation \(v\), and finite
residue field of size \(q\).  Let \(R\subseteq V\) be a unital
subring containing \(J=\pi^mV\), where \(m\geq1\).  Put
\[
 S=R/J,\qquad T=V/J,\qquad
 A=\operatorname{Int}(R),\qquad B=\operatorname{Int}(R,V).
\]

\begin{lemma}[The conductor ring]
\label{c6int:conductor-ring}
The ring \(R\) is a one-dimensional Noetherian local domain,
with maximal ideal \(R\cap\pi V\) and fraction field \(K\).
Its normalization is \(V\), which is finite over \(R\), and
\(R=V\times_T S\).
\end{lemma}
\begin{proof}
The quotient \(V/J\) is finite.  Its representatives, together
with \(1\), generate \(V\) as an \(R\)-module; multiplication
by \(\pi^m\) shows that \(J\) is also a finite \(R\)-module.
If \(I\ne0\) is an ideal of \(R\), choose \(0\ne a\in I\).
Then \(aJ\subseteq I\) and \(R/aJ\) embeds in the finite set
\(V/aJ\).  Representatives of \(I/aJ\), together with
generators of \(aJ\), generate \(I\).  Hence \(R\) is
Noetherian.

For \(r\in R\) of valuation zero, multiplication by its image
is injective on the finite subring \(S\subseteq T\), and is
therefore surjective.  Choose \(s\in R\) with \(1-rs\in J\).
Then \(r^{-1}=s+r^{-1}(1-rs)\in R\), since \(J\) is an
ideal of \(V\).  An element of positive valuation cannot be a
unit of \(R\).  This proves locality.  The finite extension
\(R\subseteq V\) is integral and has equal dimension, so
\(\dim R=1\).  For every \(u\in V\), the quotient
\(\pi^mu/\pi^m\) belongs to \(\operatorname{Frac}(R)\);
the fraction field is thus \(K\).  An element of \(K\)
integral over \(R\) is integral over \(V\), hence lies in
\(V\).  Finally, the inverse image of \(S\) under \(V\to T\)
is exactly \(R\), proving the pullback assertion.
\end{proof}

\begin{lemma}[The valuation-ordering basis]
\label{c6int:newton-basis}
Choose \(a_0\in R\), and inductively choose \(a_n\in R\)
to minimize \(v(\prod_{i<n}(a_n-a_i))\), with \(v(0)=\infty\).
The minima are finite and the points distinct.  The polynomials
\[
 b_0=1,\qquad
 b_n(X)=\frac{\prod_{i<n}(X-a_i)}{\prod_{i<n}(a_n-a_i)}
 \quad(n\geq1)
\]
form a \(V\)-basis of \(B\).
\end{lemma}
\begin{proof}
The set \(R\) is infinite because it contains \(J\).  One can
avoid the finitely many previously chosen points, and the finite
candidate valuations form a nonempty subset of
\(\mathbf Z_{\geq0}\).  This proves existence, finiteness and
distinctness.  Minimality gives \(b_n(R)\subseteq V\).
For \(f\in B\) of degree at most \(N\), successively subtract
\(c_i b_i\), taking \(c_i\) to be the remaining value at
\(a_i\).  At every stage this value is in \(V\), because the
remainder is \(V\)-valued.  The final remainder has degree at
most \(N\) and vanishes at \(N+1\) distinct points, so is zero.
In a relation among the \(b_i\), successive evaluation at the
\(a_i\) makes every coefficient zero.  This is the local
valuation-ordering argument of Bhargava \cite[Theorem 14 and Corollary 3, p.~118]{C6Bhargava1997}.
\end{proof}

\begin{proposition}[Interpolation indicators]
\label{c6int:interpolation-indicators}
Choose a complete set \(E\subseteq V\) of representatives
modulo \(\pi^NV\), where \(N\geq1\).  For \(a\in E\), put
\[
 L_a(X)=\prod_{b\in E\setminus\{a\}}\frac{X-b}{a-b}.
\]
Then \(L_a\in\operatorname{Int}(V)\), and its reduction modulo
\(\pi\) is the indicator of the class of \(a\) modulo
\(\pi^N\).  If \(e\geq m\) is divisible by
\(\lvert(V/\pi^mV)^\times\rvert\), then \(L_a^e\) is that
indicator modulo \(\pi^m\).
\end{proposition}
\begin{proof}
For each \(1\leq r\leq N\), exactly \(q^{N-r}-1\) denominator
factors have valuation at least \(r\); no denominator factor
has valuation at least \(N\).  At an arbitrary \(x\in V\),
the corresponding numerator count is either \(q^{N-r}-1\)
or \(q^{N-r}\), so the total numerator valuation is at least
the denominator valuation.  This proves integrality, including
the case of a zero numerator.
If \(x\equiv a\pmod{\pi^N}\), each ratio
\((x-b)/(a-b)\) is congruent to \(1\) modulo \(\pi\).
Otherwise put \(h=v(x-a)<N\).  For every \(h<r\leq N\)
there is one more numerator factor of valuation at least \(r\)
than denominator factor, giving \(v(L_a(x))\geq N-h>0\).
The reduction is therefore the desired indicator.  A unit of
\(V/\pi^mV\) raised to the indicated exponent is \(1\), while
the \(e\)-th power of a multiple of \(\pi\) is zero in that
ring.  This proves the final assertion.
\end{proof}

Let \(E_N\) be the image of \(R\) in \(V/\pi^NV\).  For any
coefficient ring \(F\), let \(\mathcal F(R,F)\) be the ring
of functions \(R\to F\) factoring through some \(E_N\).

\begin{lemma}[Polynomial realization of congruence functions]
\label{c6int:polynomial-indicators}
The ideal \(JB=\pi^mB\) is contained in \(A\), and reduction
of values induces isomorphisms
\[
 B/JB\cong\mathcal F(R,T),\qquad
 A/JB\cong\mathcal F(R,S).
\]
\end{lemma}
\begin{proof}
If every coefficient of \(f\in B\) has valuation at least
\(-h\), then
\[
 v(f(x)-f(y))\geq v(x-y)-h\quad(x,y\in R).
\]
This follows by factoring \(x-y\) from each positive-degree
monomial difference.  Consequently reduction of \(f\) modulo
\(J\) factors through \(E_{m+h}\).  Its kernel is precisely
\(\pi^mB\), since a polynomial takes values in \(\pi^mV\)
if and only if its quotient by \(\pi^m\) belongs to \(B\).
Such a polynomial is \(R\)-valued, so \(JB\subseteq A\).

For a function on \(E_N\), choose representatives of its values
in \(V\).  Extend representatives of the classes meeting
\(R\) to a full representative set in \(V\), and use
Proposition~\ref{c6int:interpolation-indicators}.  The finite
sum of these value representatives times the corresponding
\(L_a^e\) is a polynomial in \(B\) with the prescribed values
modulo \(J\).  This proves surjectivity onto
\(\mathcal F(R,T)\).  Finally, \(f\in B\) lies in \(A\)
exactly when all its residues belong to \(S\), because the
inverse image of \(S\) in \(V\) is \(R\).  The second
isomorphism follows.
\end{proof}

\begin{lemma}[A common indicator basis]
\label{c6int:congruence-basis}
The module \(\mathcal F(R,S)\) is free of countably infinite
rank, and
\[
 \mathcal F(R,S)\otimes_S T\xrightarrow{\sim}\mathcal F(R,T).
\]
Both modules have the same basis of congruence-cell indicators.
\end{lemma}
\begin{proof}
Begin with the indicator of all of \(R\).  When a congruence
cell splits into children at the next level, choose one child,
retain the parent indicator, and adjoin the indicators of all
other children.  The omitted child's indicator is the parent
minus the sum of those retained.  This triangular integral
change of basis is invertible over every coefficient ring.
Induction gives compatible finite bases at each level.  Every
function and every finite relation occurs at a finite level,
so their union is a basis.  It is countable.  For \(N\geq m\)
the subset \(\pi^mV\subseteq R\) already meets
\(q^{N-m}\) classes; thus the basis is infinite.  Applying the
same construction over \(S\) and \(T\) proves the scalar
extension assertion in the identical bases.
\end{proof}

\begin{lemma}[Free complements in arbitrary-rank patching]
\label{c6int:infinite-patching}
Let \(U\twoheadrightarrow T_0\) be a surjection of commutative
rings, let \(S_0\to T_0\) be any map, and put
\(R_0=U\times_{T_0}S_0\).  For any set \(I\) and
\(\alpha\in\operatorname{Aut}_{T_0}(T_0^{(I)})\), define
\[
 M_\alpha=\{(b,c)\in U^{(I)}\oplus S_0^{(I)}:
                       \bar b=\alpha(\bar c)\}.
\]
Then \(M_\alpha\oplus M_{\alpha^{-1}}\cong
R_0^{(I\sqcup I)}\).  In particular, \(M_\alpha\) is projective.
\end{lemma}
\begin{proof}
The direct sum is glued by \(\operatorname{diag}(\alpha,\alpha^{-1})\).
Write \(E(x)=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)\),
\(F(x)=\left(\begin{smallmatrix}1&0\\x&1\end{smallmatrix}\right)\), and
\(J_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
Direct multiplication gives Whitehead's identity
\[
 \operatorname{diag}(\alpha,\alpha^{-1})
    =E(\alpha)F(-\alpha^{-1})E(\alpha)J_0.
\]
Represent \(\alpha\) and \(\alpha^{-1}\) by matrices in the
fixed basis.  Each column has finite support.  Lift their
entries to \(U\), lifting zero to zero, to obtain column-finite
endomorphisms \(a,b\) of \(U^{(I)}\).  The product
\(\Gamma=E(a)F(-b)E(a)J_0\) is an automorphism: the inverse
of each elementary block is obtained by negating its off-diagonal
entry.  Its reduction is the required diagonal matrix.
Replacing the \(U\)-component by \(\Gamma^{-1}\) times that
component changes the gluing to the identity.  Identity gluing
is \(R_0^{(I\sqcup I)}\) coordinatewise.  This proves the
assertion for arbitrary \(I\).  The finite-rank construction
is Weibel \cite[I.2.7(4), Exercises I.2.8 and I.1.11]{C6Weibel2013}; the
column-finiteness argument supplies the arbitrary-rank step.
\end{proof}

\begin{theorem}[Freeness for conductor orders]
\label{c6int:conductor-free}
Under the standing hypotheses, \(\operatorname{Int}(R)\)
is free over \(R\) of countably infinite rank.
\end{theorem}
\begin{proof}
By Lemmas~\ref{c6int:conductor-ring} and
\ref{c6int:polynomial-indicators},
\[
 R=V\times_T S,\qquad
 A=B\times_{\mathcal F(R,T)}\mathcal F(R,S).
\]
The Newton basis identifies \(B\) with a countable free
\(V\)-module.  Lemma~\ref{c6int:congruence-basis} gives
countable free modules over \(S\) and \(T\) and their scalar
extension comparison.  The two bases of \(B/JB\) differ by an
automorphism of \(T^{(\mathbf N)}\), so \(A\) is the module
patched from these free modules by that automorphism.
Lemma~\ref{c6int:infinite-patching} makes it projective.
The ring \(R\) is local; every projective module over a local
ring is free, without a finite-generation assumption
(Stacks Project, Tag~\href{https://stacks.math.columbia.edu/tag/0593}{0593}).
Finally, localizing the inclusions
\(R[X]\subseteq A\subseteq K[X]\) at the nonzero elements
of \(R\) gives \(K\otimes_R A=K[X]\).  The free rank is
therefore countably infinite.
\end{proof}

\begin{corollary}[Finite local normalization]
\label{c6int:finite-normalization}
If \(D\) is a one-dimensional Noetherian local domain whose
normalization \(V\) in its fraction field is finite and local,
then \(\operatorname{Int}(D)\) is free of countably infinite rank.
\end{corollary}
\begin{proof}
If the residue field is infinite, the Vandermonde argument of
Lemma~\ref{lem:c2-integer-infinite-residue} gives
\(\operatorname{Int}(D)=D[X]\).  Otherwise \(V\) is a
one-dimensional Noetherian normal local domain, hence a DVR
(Stacks Project, Tag~\href{https://stacks.math.columbia.edu/tag/00PD}{00PD}).
Its residue field is finite, since it is a quotient of the finite
\(D/\mathfrak m\)-algebra \(V/\mathfrak mV\).  Clearing the
denominators of finitely many \(D\)-module generators of \(V\)
gives \(0\ne a\in D\) with \(aV\subseteq D\).  This ideal
contains \(\pi^mV\) for some \(m\geq1\), so
Theorem~\ref{c6int:conductor-free} applies.
\end{proof}

\begin{corollary}[Analytic irreducibility and two singular orders]
\label{c6int:analytic-free}
Let \(D\) be a one-dimensional Noetherian local domain.  If
\(\widehat D\) is a domain, then \(\operatorname{Int}(D)\)
is free of countably infinite rank.  In particular, for
\[
 D_1=\mathbf F_2[[t^2,t^3]],\qquad
 D_2=\mathbf F_2+t\mathbf F_4[[t]],
\]
one has \(X^2+X\in\mathfrak m_i\operatorname{Int}(D_i)\),
where \(\mathfrak m_i\) is the maximal ideal of \(D_i\).
Thus the assertions formulated as Conjectures 2.10, 2.15 and
2.17 in Elliott \cite[pp.~11--12]{C6Elliott2011} are false.
\end{corollary}
\begin{proof}
Reduced completion implies that the normalization \(T\) of
\(D\) is finite (Stacks Project, Tag~\href{https://stacks.math.columbia.edu/tag/032Y}{032Y}(4)).
The ring \(T\) is semilocal Dedekind.  If its maximal ideals
are \(P_1,\ldots,P_s\), the \(\mathfrak mT\)-adic and
\(\prod_iP_i\)-adic filtrations are cofinal: these ideals
have the same radical in a Noetherian ring.  The Chinese
remainder theorem therefore gives
\[
 T\otimes_D\widehat D
    \cong\prod_{i=1}^{s}\widehat{T_{P_i}}.
\]
Every factor is a nonzero complete DVR.  Flatness of completion
embeds the left side in
\(K\otimes_D\widehat D=(D\setminus\{0\})^{-1}\widehat D\),
which is a domain.  Thus \(s=1\); the normalization is local,
and Corollary~\ref{c6int:finite-normalization} applies.

The displayed rings are Noetherian: \(D_1\) is finite over
\(\mathbf F_2[[t^2]]\), and \(D_2\) is finite over
\(\mathbf F_2[[t]]\).  Their maximal-ideal powers are
\(t^{2n}\mathbf F_2[[t]]\) and \(t^n\mathbf F_4[[t]]\),
respectively, so they are complete domains.  For explicit
membership in the stated modules, first put
\(z=(X^2+X)/t\) for \(D_2\), and choose
\(\omega\in\mathbf F_4\) with \(\omega^2=\omega+1\).
Define
\[
 h_2=z+z^2,\qquad h_1=z+\omega(z+z^2).
\]
On an input of \(D_2\), the polynomial \(z\) takes a value
in \(\mathbf F_4[[t]]\).  Writing its residue as
\(a+b\omega\), with \(a,b\in\mathbf F_2\), the residues
of \(h_2\) and \(h_1\) are \(b\) and \(a\).  Thus both
are \(D_2\)-valued, and
\[
 X^2+X=t h_1+t\omega h_2.
\]
For \(D_1\), put \(z=(X^2+X)/t^2\) and
\[
 h_2=\left(\frac{z+z^2}{t}\right)^2,\qquad h_1=z+t h_2.
\]
At \(x=a+t^2u\), with \(a\in\mathbf F_2\) and
\(u\in\mathbf F_2[[t]]\), one has \(z=u+t^2u^2\).
If the first two coefficients of \(u\) are \(u_0,u_1\),
then \(z+z^2\) has constant term zero and linear coefficient
\(u_1\).  Consequently \(h_2\) is a power series with no
linear term and constant term \(u_1\); the linear terms of
\(z\) and \(t h_2\) cancel.  Both \(h_1,h_2\) are
\(D_1\)-valued, and
\[
 X^2+X=t^2h_1+t^3h_2.
\]
These are the required identities.  The numbered conjectures
are statements in the cited 2011 preprint; Elliott's separate
addition of 26 December 2013 already announced freeness for the cusp \(D_1\) \cite{C6Elliott2013}.
\end{proof}

\begin{proposition}[A conductor coset invisible to residues]
\label{c6int:conductor-coset}
Let \((D,\mathfrak m)\) be a one-dimensional Noetherian local
domain whose finite normalization \(T\) has distinct maximal
ideals \(P,Q\).  Put \(C=(D:T)\).  For every \(a\in C\)
and \(h\in\operatorname{Int}(D)\),
\[
 h(a)-h(0)\in\mathfrak m.
\]
If \(D/\mathfrak m\) is finite, then
\(T\operatorname{Int}(D)\subsetneq\operatorname{Int}(D,T)\).
\end{proposition}
\begin{proof}
Clearing denominators of generators of \(T\) shows \(C\ne0\).
For either branch valuation and integral inputs, a polynomial
difference has valuation at least the input-difference valuation
minus a fixed bound on the poles of its coefficients.  Choose
\(s\) larger than both bounds.  The Chinese remainder theorem
gives \(u\in T\) with
\(u\equiv1\pmod{P^s}\) and \(u\equiv0\pmod{Q^s}\).
Since \(au\in C\subseteq D\), the values of \(h\) at
\(au,a,0\) all lie in \(D\), and
\[
 h(au)\equiv h(a)\pmod P,\qquad
 h(au)\equiv h(0)\pmod Q.
\]
Both primes contract to \(\mathfrak m\), so these congruences
give the assertion.  Any \(T\)-linear combination of such
polynomials therefore has equal values at \(a\) and \(0\)
modulo \(P\).

Now suppose the residue field is finite and choose
\(0\ne a\in C\).  It lies in \(\mathfrak m\), since a
unit in the conductor would force \(T=D\).  Approximation
modulo \(P^2\) and the other maximal ideals gives
\(\pi\in T\) with valuation one at \(P\) and zero at all
other branches.  Put \(q_P=|T/P|\).  The polynomial
\(L=(X^{q_P}-X)/\pi\) maps \(T\) to \(T\): the numerator
vanishes modulo \(P\), and the coefficients are integral at
every other branch.  If \(v_P(x)>0\), then
\(v_P(L(x))=v_P(x)-1\), since
\(x^{q_P-1}-1\) is a unit.  Hence the \(v_P(a)\)-fold
composition of \(L\) vanishes at zero and takes a unit value
at \(a\) modulo \(P\).  It belongs to
\(\operatorname{Int}(D,T)\) and cannot belong to
\(T\operatorname{Int}(D)\).
\end{proof}

\begin{proposition}[Flatness, residue separation and the completion]
\label{c6int:residue-separation}
Let \((D,\mathfrak m)\) be a one-dimensional Noetherian local
domain with residue field of size \(q\), and put
\(\widehat D=B_0\).  The following conditions are equivalent:
\begin{enumerate}
\item \(\operatorname{Int}(D)\) is flat over \(D\);
\item \(\operatorname{Int}(D,\mathfrak m)
                  =\mathfrak m\operatorname{Int}(D)\);
\item \(X^q-X\in\mathfrak m\operatorname{Int}(D)\);
\item residue values of \(\operatorname{Int}(D)\) separate
       distinct points of \(B_0\);
\item \(B_0\) is a domain.
\end{enumerate}
Here an integer-valued polynomial is evaluated on \(B_0\) by
its unique continuous extension from \(D\).
\end{proposition}
\begin{proof}
First make evaluation precise.  If \(0\ne a\in D\) clears
the coefficients of \(f\), then \(af\in D[X]\) maps the
dense subset \(D\subset B_0\) into \(aD\).  The ideal
\(aB_0\) is closed, so \(af\) maps \(B_0\) into \(aB_0\).
Multiplication by \(a\) is injective on \(B_0\), by flatness
of completion.  Division gives a unique value \(f(x)\).
The inverse map \(aB_0\to B_0\) is continuous for the
induced adic topology, by the Artin--Rees lemma.  Thus the
extension is continuous.  It respects sums, products and
composition, as is checked on the dense subset \(D\).

Choose a nonzero parameter \(d\in\mathfrak m\).  The
Artinian local ring \(D/dD\) has nonzero socle, so some
\(c\notin dD\) satisfies \(c\mathfrak m\subseteq dD\).
Thus \((D:\mathfrak m)\) properly contains \(D\).
Its inverse ideal \((D:(D:\mathfrak m))\) contains
\(\mathfrak m\) and is proper, hence equals \(\mathfrak m\).
The fractional ideal \((D:\mathfrak m)\) is finite: it is
a submodule of \(d^{-1}D\).  For nonzero generators
\(v_1,\ldots,v_r\), this yields
\[
 \mathfrak m=\bigcap_{i=1}^{r}v_i^{-1}D.
\]
If \(M=\operatorname{Int}(D)\) is flat, tensoring the finite
intersection diagram inside \(K\) with \(M\) preserves it.
The identification \(K\otimes_D M=K[X]\) therefore gives
\[
 \mathfrak mM=\bigcap_{i=1}^{r}v_i^{-1}M
            =\operatorname{Int}(D,\mathfrak m).
\]
This proves (1) implies (2).  Condition (2) implies (3)
because every residue satisfies \(x^q=x\).

Assume (3).  Suppose \(x,y\in B_0\) have equal residue
values for every \(f\in M\).  We prove by induction on
\(n\geq1\) that all differences \(f(x)-f(y)\) lie in
\(\mathfrak m^nB_0\).  The case \(n=1\) is the assumption.
Write \(X^q-X=\sum_j a_jg_j\) with \(a_j\in\mathfrak m\)
and \(g_j\in M\), and compose with any \(f\in M\).
The induction hypothesis applied to \(g_j\circ f\) puts
the difference of \(f^q-f\) at \(x,y\) in
\(\mathfrak m^{n+1}B_0\).  Put \(z=f(x)-f(y)\).
In the expansion of \((f(y)+z)^q-f(y)^q\), the linear term
has coefficient \(q\in\mathfrak m\); every higher term
contains \(z^2\in\mathfrak m^{2n}B_0\).  Thus this
difference also belongs to \(\mathfrak m^{n+1}B_0\).
Subtracting proves the induction.  Take \(f=X\) and use
adic separatedness to obtain \(x=y\).  This proves (4).

Assume (4), choose a minimal prime \(P\subset B_0\), and
take \(x\in P\).  For \(f\in M\), clear a nonzero
denominator \(a\in D\).  Polynomial evaluation gives
\(a(f(x)-f(0))\in P\).  Every nonzero element of \(D\)
is regular on \(B_0\) and therefore avoids each minimal
prime of this Noetherian ring.  Hence \(f(x)-f(0)\in P\),
so all residue values at \(x\) and \(0\) agree.  Separation
gives \(x=0\).  Thus \(P=(0)\) is prime and \(B_0\)
is a domain.  Finally (5) implies (1) by
Corollary~\ref{c6int:analytic-free}.  This completes the cycle.
\end{proof}

\subsection{Integer-valued polynomials at a puncture}
For a domain \(D\) with fraction field \(K\), write
\[
 \operatorname{Int}(D)=\{f\in K[X]:f(D)\subset D\}.
\]

\begin{proposition}[The local depth test]\label{c6int:higher-depth}
Let \((D,\mathfrak m)\) be a Noetherian local domain of dimension
at least two and with finite residue field of cardinality \(q\).
Then
\[
 \operatorname{depth}D\geq2
 \quad\Longrightarrow\quad \operatorname{Int}(D)=D[X],
 \qquad
 \operatorname{depth}D=1
 \quad\Longrightarrow\quad
 \operatorname{Int}(D)\text{ is not flat over }D.
\]
\end{proposition}
\begin{proof}
Put \(U=\operatorname{Spec}D\setminus\{\mathfrak m\}\) and
\[
 E=\Gamma(U,\mathcal O_U)
   =\bigcap_{\mathfrak p\ne\mathfrak m}D_{\mathfrak p}
   \subset K.
\]
For every nonmaximal prime \(\mathfrak p\), the domain
\(D/\mathfrak p\) is infinite: a finite domain is a field, whereas
\(\mathfrak p\) is not maximal.  Given \(f\in\operatorname{Int}(D)\)
of degree at most \(n\), choose \(n+1\) elements of \(D\) that are
distinct modulo \(\mathfrak p\).  Their Vandermonde determinant is
a unit of \(D_{\mathfrak p}\), so the coefficients of \(f\) lie in
\(D_{\mathfrak p}\).  Consequently
\[
 \operatorname{Int}(D)\subset E[X].
\]

Suppose first that \(\operatorname{depth}D\geq2\), and choose a
regular sequence \(x,y\in\mathfrak m\).  If \(z\in E\), the
denominator ideal \(I=\{d\in D:dz\in D\}\) becomes the unit ideal
at every nonmaximal prime.  If \(I\ne D\), it is
\(\mathfrak m\)-primary, so \(x^N,y^N\in I\) for some \(N\).
Put \(u=x^Nz\) and \(v=y^Nz\).  Both lie in \(D\), and
\(y^Nu=x^Nv\).  Since \(y^N\) is a nonzerodivisor modulo
\(x^ND\), it follows that \(u\in x^ND\), and hence \(z\in D\).
Thus \(E=D\), proving the first assertion.

Suppose next that \(\operatorname{depth}D=1\).  Choose
\(0\ne t\in\mathfrak m\).  The module \(D/tD\) has depth zero,
so there is \(a\in D\setminus tD\) with
\[
 (tD:a)=\mathfrak m.
\]
For \(P=X^q-X\), every value \(P(d)\) lies in \(\mathfrak m\).
Therefore \((a/t)P\in\operatorname{Int}(D)\), and
\(aP\in t\operatorname{Int}(D)\).  If
\(A=\operatorname{Int}(D)\) were flat, tensoring the kernel
sequence of \(D\xrightarrow{a}D/tD\) would give
\[
 (tA:a)=(tD:a)A=\mathfrak mA.
\]
It would follow that \(P\in\mathfrak mA\).  Because
\(A\subset E[X]\), comparison of the coefficient of \(X\)
would then give \(-1\in\mathfrak mE\).

This is impossible.  Indeed, for every \(s\in\mathfrak m\)
one has \(E_s=D_s\): the inclusion \(E\subset D_s\) follows
by checking all the local rings of \(D_s\), and the reverse
localized inclusion follows from \(D\subset E\).  If
\(\mathfrak mE=E\), a finite set of generators of \(\mathfrak m\)
would therefore cover both \(U\) and \(\operatorname{Spec}E\)
by identical affine charts, with the same transition maps.
Thus \(U\cong\operatorname{Spec}E\) would be affine.  A
Noetherian local ring has affine punctured spectrum precisely
when its dimension is at most one
\cite[Tag~0BCR, Lemma~31.17.1]{Stacks}.  This contradicts
\(\dim D\geq2\), completing the proof.
\end{proof}

\begin{lemma}[Completion in dimension one]\label{c6int:completion}
Let \((D,\mathfrak m)\) be a one-dimensional Noetherian local
domain, let \(B=\widehat D\), and choose \(0\ne t\in\mathfrak m\).
Put \(H=B[1/t]\).  Then \(H\) is the total quotient ring of
\(B\), and the natural embedding into \(H[X]\) identifies
\[
 B\otimes_D\operatorname{Int}(D)
  =\{F\in H[X]:F(B)\subset B\}.
\]
No finiteness assumption on the residue field is needed here.
\end{lemma}
\begin{proof}
The element \(t\) is a nonzerodivisor in \(D\), hence in the
faithfully flat completion \(B\), and \((t)\) is an ideal of
definition.  Since \(D[1/t]=K\), flatness embeds the left-hand
side in \(B\otimes_DK[X]=H[X]\).  A nonzerodivisor \(s\in B\)
generates an ideal of definition in the one-dimensional
Cohen--Macaulay ring \(B\).  Thus \(t^r\in sB\) for some \(r\),
and \(s\) is invertible in \(H\).  This proves the assertion
about the total quotient ring.

If \(f\in\operatorname{Int}(D)\), choose \(n\) with
\(t^nf\in D[X]\).  For \(b\in B\), choose \(d\in D\) with
\(b-d\in t^nB\).  Polynomial subtraction gives
\(f(b)-f(d)\in B\), so \(f(B)\subset B\).  The same is true
for every \(B\)-linear combination of such polynomials.

Conversely, let \(F\in H[X]\) take \(B\) into \(B\), and
choose \(n\) with \(t^nF\in B[X]\).  The isomorphism
\(D/t^nD\cong B/t^nB\) permits a coefficientwise choice of
\(g\in D[X]\) for which \(t^nF-g\in t^nB[X]\).  Hence
\(F=g/t^n+G\), with \(G\in B[X]\).  For every \(d\in D\),
\(g(d)/t^n=F(d)-G(d)\in B\cap K=D\); the last equality is
faithfully flat contraction of the principal ideal \(t^nD\).
Thus \(g/t^n\in\operatorname{Int}(D)\), and the required
equality follows.
\end{proof}

\begin{theorem}[Flatness and freeness over a Noetherian domain]
\label{c6int:classification}
Let \(D\) be a Noetherian domain with fraction field \(K\).
The following conditions are equivalent:
\begin{enumerate}
\item For each maximal ideal \(\mathfrak m\) with finite residue
field, \(\widehat{D_{\mathfrak m}}\) is a domain if
\(\operatorname{ht}\mathfrak m=1\), and
\(\operatorname{depth}D_{\mathfrak m}\geq2\) if
\(\operatorname{ht}\mathfrak m\geq2\).
\item \(\operatorname{Int}(D)\) is flat over \(D\).
\item \(\operatorname{Int}(D)\) is projective over \(D\).
\item \(\operatorname{Int}(D)\) is free of countably infinite rank.
\end{enumerate}
If the normalization of \(D\) is finite, the height-one clause
in (1) is equivalent to there being exactly one prime of the
normalization over each such maximal ideal.  Every field satisfies
these conditions.
\end{theorem}
\begin{proof}
For Noetherian \(D\), integer-valued polynomials commute with
localization:
\[
 \operatorname{Int}(D)_{\mathfrak m}
       =\operatorname{Int}(D_{\mathfrak m}).
\]
This is the Noetherian case of Spirito \cite[Proposition 3.6(d)]{C6Spirito2023};
the author preprint proves it on pp.~7--8 using Theorem 3.5.
At an infinite residue field the Vandermonde argument of
Lemma~\ref{lem:c2-integer-infinite-residue} gives the local
polynomial ring.  At a finite residue field in dimension one,
Proposition~\ref{c6int:residue-separation} gives exactly the
completion condition.  In higher dimension,
Proposition~\ref{c6int:higher-depth} gives exactly the depth
condition.  Flatness is local, so (1) and (2) are equivalent.
These same results show that, whenever they hold, every
\(\operatorname{Int}(D)_{\mathfrak m}\) is free: in dimension one
use Corollary~\ref{c6int:analytic-free}, and in the other cases
the module is the local polynomial ring.

We prove the global implication from this local freeness to
projectivity.  The case where \(D\) is a field is immediate:
\(\operatorname{Int}(D)=D[X]\), including when the field is finite.
Assume henceforth that \(D\) is not a field, so it is infinite,
and put
\[
 M=\operatorname{Int}(D),\qquad
 M_r=\{f\in M:\deg f\leq r\}\quad(r\geq0).
\]
Evaluation at any \(r+1\) distinct elements of \(D\) and
Vandermonde inversion bound all coefficients of \(M_r\) by one
nonzero denominator.  Thus \(M_r\) is a submodule of a finite
free fractional \(D\)-module, and is finite and finitely
presented.  In particular \(M=\bigcup_rM_r\) is countably
generated.  Localization of this degree filtration agrees
with the degree filtration of the localized polynomial module.

Fix \(r\).  Only finitely many maximal ideals have residue
field of size at most \(r\).  For \(r<2\) there are none.
Otherwise choose \(e>1\) such that \(e-1\) is divisible by
every \(q-1\) for prime powers \(q\leq r\), and let
\[
 I_e=(a^e-a:a\in D).
\]
Every such maximal ideal contains \(I_e\).  Every prime
quotient of \(D/I_e\) is a domain in which all elements satisfy
\(x^e=x\).  A nonzero polynomial of degree \(e\) over a domain
has at most \(e\) roots, so this domain is finite and hence a
field.  Therefore \(D/I_e\) is a zero-dimensional Noetherian
ring and is Artinian.  It has only finitely many maximal
ideals, proving the assertion.

At any maximal ideal outside this finite exceptional set,
choose \(r+1\) distinct residues.  Interpolation at chosen
lifts defines a \(D_{\mathfrak m}\)-linear map
\[
 M_{\mathfrak m}\longrightarrow
 D_{\mathfrak m}[X]_{\leq r}=(M_r)_{\mathfrak m}
\]
which is the identity on \((M_r)_{\mathfrak m}\).  At each
exceptional maximal ideal, finite generation of
\((M_r)_{\mathfrak m}\) and freeness of \(M_{\mathfrak m}\)
put \((M_r)_{\mathfrak m}\) inside the span \(F_{\mathfrak m}\)
of finitely many basis vectors.  This span is a direct summand
of \(M_{\mathfrak m}\).  Because there are finitely many
exceptions, a single \(s\geq r\) can be chosen such that
\[
 F_{\mathfrak m}\subseteq(M_s)_{\mathfrak m}
\]
for all of them: each of the finitely many basis vectors has
finite polynomial degree.

For every \(u\geq s\), interpolation at the nonexceptional
maximal ideals and projection onto \(F_{\mathfrak m}\) at the
exceptional ones produce local maps
\[
 (M_u)_{\mathfrak m}\longrightarrow(M_s)_{\mathfrak m}
\]
whose restrictions to \((M_r)_{\mathfrak m}\) are the inclusion.
Consider the restriction map
\[
 \operatorname{Hom}_D(M_u,M_s)\longrightarrow
 \operatorname{Hom}_D(M_r,M_s).
\]
Both first arguments are finitely presented, so its
localization is the corresponding local restriction map.
The inclusion \(M_r\hookrightarrow M_s\) belongs to its image
at every maximal ideal.  Its class in the cokernel is
therefore zero, so it belongs to the global image.  Thus
\(M_r\hookrightarrow M_s\) factors through \(M_r\hookrightarrow
M_u\) for every \(u\geq s\).  For \(r\leq u\leq s\), the
natural inclusion \(M_u\hookrightarrow M_s\) supplies the
factorization.

This is precisely the factorization criterion of Stacks
Project, Tag~\href{https://stacks.math.columbia.edu/tag/059E}{059E}(3).
It proves that \(M\) is Mittag--Leffler.  Since \(M\) is flat
and countably generated, Tag~\href{https://stacks.math.columbia.edu/tag/059X}{059X}
makes it projective.  At every maximal ideal, its free local
rank is countably infinite, because scalar extension to \(K\)
is \(K[X]\).  Bass's theorem now makes \(M\) free:
the hypotheses are countable generation, projectivity,
Noetherian \(D/\operatorname{Jac}(D)\), and infinite local
rank at every maximal ideal (Bass \cite[Theorem 3.1 and Corollary 3.2, pp.~26--27]{C6Bass1963}; Stacks Project,
Tag~\href{https://stacks.math.columbia.edu/tag/0GVK}{0GVK}).
Its rank is determined by \(K\otimes_D M=K[X]\).
The implications (4) to (3) to (2) are immediate.

Finally suppose the normalization \(T\) of \(D\) is finite,
and localize at a height-one maximal ideal.  Write
\(R=D_{\mathfrak m}\) and \(T'=T\otimes_D R\).  Normalization
commutes with localization, and \(T'\) is a semilocal
Dedekind domain.  As in the proof of
Corollary~\ref{c6int:analytic-free},
\[
 T'\otimes_R\widehat R
       \cong\prod_{P\mid\mathfrak m}\widehat{T'_P}.
\]
If there is just one prime, this is a domain, and faithful
flatness of completion embeds \(\widehat R\) in it.  Conversely,
if \(\widehat R\) is a domain, flatness embeds the displayed
product in
\((R\setminus\{0\})^{-1}\widehat R\), a domain; there can be
only one factor.  This proves the branch assertion.
\end{proof}

\paragraph{Tensor powers and polynomial operations.}
For every domain satisfying Theorem~\ref{c6int:classification},
Theorem~\ref{c2scalar:full-relative-comparison}, applied to the
injective epimorphism \(D\hookrightarrow K\), gives
\[
 \operatorname{Int}(D)^{\otimes_D n}
      \xrightarrow{\sim}\operatorname{Int}(D^n)
      \quad(n\geq1).
\]
The same theorem supplies the unique compatible
\(D\)-\(D\)-biring, its coaddition \(f(X+Y)\), its
comultiplication \(f(XY)\), and the unique compatible
\(D\)-plethory with ordinary polynomial substitution.
The comparison maps commute with the stated co-operations and with polynomial substitution by the uniqueness assertions of the relative theorem.

\subsection{Consequences and the generic ring coordinate}
\begin{corollary}[Flatness after completion]\label{c6int:nil-completion}
In Lemma~\ref{c6int:completion}, suppose the residue field is
finite and denote the displayed polynomial module by \(M\).
Then \(M\) is flat over \(B\) if and only if \(B\) is a domain.
In particular, a nonreduced completion gives a nonflat \(M\).
\end{corollary}
\begin{proof}
Faithfully flat descent says that \(B\otimes_D\operatorname{Int}(D)\)
is \(B\)-flat if and only if \(\operatorname{Int}(D)\) is
\(D\)-flat.  Apply Proposition~\ref{c6int:residue-separation}.
\end{proof}

\begin{corollary}[Quadratic orders]\label{c6int:quadratic-orders}
Let \(\mathcal O\) be the ring of integers in a quadratic number
field, let \(f\geq1\), and put \(D=\mathbb Z+f\mathcal O\).
Then \(\operatorname{Int}(D)\) is free over \(D\) if and only
if no rational prime dividing \(f\) splits in that field.
If such a split prime exists, \(\operatorname{Int}(D)\) is not flat.
\end{corollary}
\begin{proof}
The normalization \(\mathcal O\) is finite over \(D\), and the
two rings agree away from \(f\).  If \(p\mid f\), every prime
of \(D\) above \(p\) contains \(f\mathcal O\): for
\(x\in f\mathcal O\), one has
\(x^2\in f^2\mathcal O\subset pf\mathcal O\subset pD\).
Since \(D/f\mathcal O=\mathbb Z/f\mathbb Z\), there is exactly
one such prime of \(D\).  The maximal ideals of its semilocal
normalization are precisely the primes of \(\mathcal O\) above
\(p\).  There are two in the split case and one in the inert
or ramified case.  All closed points have height one and finite
residue field.  Theorem~\ref{c6int:classification} therefore gives
the assertions, including the vacuous conductor condition when
\(f=1\).
\end{proof}

\begin{example}[Two branches with infinite residue field]
\label{c6int:infinite-residue-branches}
Let \(k\) be an infinite field, let
\[
 U=k[t]_{\,k[t]\setminus((t)\cup(t-1))},\qquad
 J=t(t-1)U,\qquad D=k+J.
\]
Then \(D\) is a one-dimensional Noetherian local domain whose
finite normalization \(U\) has two maximal ideals, but
\(\operatorname{Int}(D)=D[X]\), with its usual biring structure.
\end{example}
\begin{proof}
Put \(s=t(t-1)\).  The monic equation \(t^2-t-s=0\) shows
that \(U\) is finite over \(k[s]_{(s)}\); the only primes
of \(k[t]\) above \((s)\) are \((t)\) and \((t-1)\), so
this localization is exactly \(U\).  The ring \(D\) contains
\(k[s]_{(s)}\) and is a submodule of the finite module \(U\),
hence is finite over that Noetherian ring.  It is therefore
Noetherian and one-dimensional.  Evaluation identifies
\(U/J=k\times k\), with \(D/J\) the diagonal \(k\).
An element of \(D\) with nonzero diagonal residue is a unit
of \(U\), and its inverse again has diagonal residue.
Thus \(D\) is local with maximal ideal \(J\).
Moreover \(U=D+Dt\), since \(1,t\) span \(U/J\) over \(k\).
A nonzero element of \(J\) sends \(U\) into \(D\), so their
fraction fields coincide.  The finite integrally closed overring
\(U\) is therefore the normalization.  Finally, distinct
elements of \(k\) give unit Vandermonde determinants in \(D\)
in every degree.  Interpolation forces every integer-valued
polynomial to have its coefficients in \(D\).
\end{proof}

\begin{lemma}[The integral affine coordinate of a ring law]
\label{c6int:generic-ring-law}
Let \(D\) be a domain, with fraction field \(K\), and put
\(A=\operatorname{Int}(D)\).  For any commutative unital ring
scheme structure on \(\operatorname{Spec}A\) over \(D\), there
are \(e\in D\) and \(r\in D^\times\) such that, in the
coordinate \(T=(X-e)/r\), its generic addition and multiplication
are \(T_1+T_2\) and \(T_1T_2\).  This affine coordinate
change and its inverse preserve \(A\).
\end{lemma}
\begin{proof}
Any \(D\)-algebra map \(A\to D\) is evaluation at its value
on \(X\): this follows after clearing a nonzero denominator
in every polynomial.  Let \(e,u\in D\) be the values of the
additive and multiplicative identity sections.  Over \(K[Y]\),
translation by \(Y\) is a polynomial automorphism in \(X\),
with inverse translation by its additive inverse.  Consequently
the addition polynomial is linear in \(X\), with leading
coefficient a unit of \(K[Y]\), hence a constant.  Its two
identity equations give \(F(X,Y)=X+Y-e\).

Shift the additive identity to zero and write \(G\) for
multiplication.  If \(d=\deg_XG\), its unit gives \(d\geq1\).
The two sides of associativity have degrees \(d^2\) and at
most \(d\) in \(X\).  The leading coefficient on the first
side is nonzero in \(K[Y,Z]\), so \(d=1\).  Commutativity
and the absorbing zero then give \(G(X,Y)=cXY\), with
\(c=(u-e)^{-1}\).  This multiplication-degree argument is
also the one in Rapinchuk's classification of one-dimensional
connected algebraic rings over an algebraically closed field
\cite[Proposition~2.19, p.~10]{C6Rapinchuk2011}.
Here it proves the assertion over the actual fraction field.

In the original coordinate, multiplication is
\(e+(X-e)(Y-e)/(u-e)\).  Evaluating the integral ring-scheme
map at the two \(D\)-points \(X=Y=e+1\) gives
\(e+(u-e)^{-1}\in D\).  Thus \(r=u-e\) is a unit of
\(D\).  Both affine substitutions permute \(D\), so they
preserve its integer-valued polynomial ring.
\end{proof}

\subsection{Analytic branches and tensor obstructions}

\begin{lemma}[A complete lattice in dimension one]
\label{c6int:complete-lattice}
Let \(C\) be the completion of a one-dimensional Noetherian
local domain with finite residue field \(k\).  There is a
complete discrete valuation ring \(O\subset C\), with finite
residue field and uniformizer \(t\), for which \(C\) is finite
free over \(O\).  In equal characteristic one may take
\(O=k[[t]]\) for any nonzero parameter \(t\) of the original
domain; in mixed characteristic one may take its Cohen ring,
with \(t=p\).  If \(L=\operatorname{Frac}O\), then
\(Q=C[1/t]\) is a finite-dimensional Artinian \(L\)-algebra
and \(C\) is a compact open lattice in \(Q\).

For every local factor \(Q_i\), its residue field \(E_i\) is
a finite extension of \(L\), and its valuation ring \(V_i\)
is a complete discrete valuation ring with finite residue field.
If \(Q\) is local, the quotient \(Q\to E=Q/\operatorname{rad}Q\)
admits a continuous field section.
\end{lemma}
\begin{proof}
The coefficient ring exists by the Cohen structure theorem
\cite[Tag~032A]{Stacks}.  In equal characteristic the finite
coefficient field can also be obtained as the roots of
\(X^{|k|}-X\), lifted by Hensel's lemma.  The chosen \(t\)
is regular on \(C\) and generates an ideal of definition.
Lifting a basis of \(C/tC\) and successively expanding in
powers of \(t\) shows that \(C\) is finite over \(O\).
It is torsion-free over that discrete valuation ring, so it
is finite free.  This gives the asserted topology and
compactness.  For a minimal prime \(P\) of \(C\), the
complete domain \(C/P\) is analytically unramified, so its
normalization in its fraction field is finite.  It is
local by henselianity and is a discrete valuation ring;
these assertions follow respectively from
\cite[Tags~032Y, 04GM, 04GH, 00PD]{Stacks}.  This is the
valuation ring \(V_i\) of the corresponding field \(E_i\).

For the section in characteristic zero, the finite extension
\(E/L\) is separable.  Lift a primitive element across the
nilpotent radical by the simple-root form of Hensel's lemma.
This gives an \(L\)-linear section and hence a continuous one.
In characteristic \(p\), write \(E=k_E((\pi))\).  Lift the
finite field \(k_E\) to \(Q\) as the roots of
\(X^{|k_E|}-X\), and choose any lift \(z\) of \(\pi\).
The element \(z\) is integral over \(O\): a monic equation
for its reduction, raised to a power killing the radical,
annihilates \(z\).  The finite \(O\)-algebra \(O[z]\) is
local, since \(O\) is henselian and \(Q\) has no nontrivial
idempotent.  Its element \(z\) belongs to its maximal ideal,
as its reduction has positive valuation.  Therefore some
\(z^a\) belongs to \(tO[z]\), and \(z^n\) tends to zero.
Evaluating convergent Laurent series in \(z\) defines the
required continuous section.  This argument does not require
\(E/L\) to be separable in positive characteristic.
\end{proof}

\begin{lemma}[An isolated component obstructs coaddition]
\label{c6int:isolated-component}
Let \(C\) be a complete Noetherian local ring, and let \(S\)
be a multiplicative set of regular elements containing \(t\).
Suppose
\[
 C[1/t]=Q_1\times Q_2,\qquad Q_2\ne0,
\]
where \(Q_1\) is local Artinian, the image \(C_1\) of \(C\)
in \(Q_1\) is a finite free algebra over a complete discrete
valuation ring with uniformizer \(t\) and finite residue
field, and \(Q_1=C_1[1/t]\).  Put
\[
 M=\{F\in(S^{-1}C)[X]:F(C)\subset C\}.
\]
Then \(F(X+Y)\) fails to belong to the image of
\(M\otimes_C M\) for some \(F\in M\).
\end{lemma}
\begin{proof}
Let \(e\) be the idempotent of \(Q_1\), put
\(A=C\cap Q_1\), and write \(\mathfrak n_1\) for the
maximal ideal of \(C_1\).  For some \(a\), one has
\(t^ae\in C\), whence
\(t^aC_1\subset A\subset C_1\).  The ideal \(A\) is a
compact open lattice in \(Q_1\), and \(A\subset\mathfrak n_1\):
an element supported on one factor cannot be a unit of the
local ring \(C\).  Every element of \(S\) is invertible
on the Artinian factor, so \(Q_1\) also embeds in \(S^{-1}C\).

Let \(E\) be the residue field of \(Q_1\), with valuation
ring \(V\) and uniformizer \(\pi\).  Choose a nonzero line
in the socle of \(Q_1\), regarded as an \(E\)-vector space.
Scaling a generator \(\eta\) by a power of \(t\) gives
\(\eta V\subset A\).  Choose \(r\geq1\) with
\(\eta\notin\mathfrak n_1^rC_1\), using Krull intersection.
The elements \(x_i=t^{a+i}e\), \(1\leq i\leq r\), belong
to \(A\).  Their subset sums have pairwise distinct reductions
in \(E\), because a difference has a unique term of least
valuation.

For \(G\in M\) and \(x\in A\), the increment
\(G(x)-G(0)\) belongs to \(A\): it lies in \(C\) and
vanishes on the complementary factor.  Thus the full mixed
difference on \(\prod_i\{0,x_i\}\) of any tensor image
from \(M^{\otimes_C r}\) belongs to
\(A^r\subset\mathfrak n_1^rC_1\).  If every binary
coaddition polynomial had a tensor expression, successive
substitution would give such an expression for
\(F(X_1+\cdots+X_r)\) for every \(F\in M\).

Choose \(b\) so large that
\(\eta\pi^bV\subset\mathfrak n_1^rC_1\).  By
Proposition~\ref{c6int:interpolation-indicators}, there is
\(H\in\operatorname{Int}(V)\) congruent to one modulo
\(\pi^b\) at the total subset sum and to zero at all the
proper subset sums.  Define \(F=\eta H\) using the
\(E\)-vector structure of the chosen socle line.  Then
\(F(C)\subset\eta V\subset C\), so \(F\in M\), and its
full mixed difference is congruent to \(\eta\) modulo
\(\mathfrak n_1^rC_1\).  This contradicts the preceding
tensor bound.
\end{proof}

\begin{theorem}[Several analytic branches]
\label{c6int:multiple-branches}
Let \(D\) be a one-dimensional Noetherian local domain with
finite residue field.  If \(\widehat D\) has at least two
minimal primes, some \(f\in\operatorname{Int}(D)\) satisfies
\[
 f(X+Y)\notin
 \operatorname{im}\bigl(\operatorname{Int}(D)\otimes_D
 \operatorname{Int}(D)\longrightarrow K[X,Y]\bigr).
\]
The completion need not be reduced.

\end{theorem}
\begin{proof}
Put \(C=\widehat D\).  Lemma~\ref{c6int:complete-lattice}
decomposes \(C[1/t]\) into at least two local Artinian
factors.  The image of \(C\) on any one factor is a
finite free module over the same coefficient discrete
valuation ring, so Lemma~\ref{c6int:isolated-component}
applies.  By Lemma~\ref{c6int:completion}, its module \(M\)
is \(C\otimes_D\operatorname{Int}(D)\).  If every binary
addition polynomial over \(D\) had a tensor expression,
\(C\)-linear extension would give the forbidden expressions
for every element of \(M\).  This proves the assertion.
\end{proof}

\begin{theorem}[Hasse derivatives on a nonreduced branch]
\label{c6int:nil-coaddition}
Let \(D\) be a one-dimensional Noetherian local domain with
finite residue field.  Suppose \(C=\widehat D\) has one
minimal prime and is not reduced.  Put \(Q=C[1/t]\), as in
Lemma~\ref{c6int:complete-lattice}, let \(N\) be its radical,
and define
\[
 h=\max\{j:w^j\ne0\text{ for some }w\in N\}.
\]
If \(\operatorname{char}D=0\), or if
\(\operatorname{char}D=p>0\) and \(h+1\) is not a power
of \(p\), some \(f\in\operatorname{Int}(D)\) has no binary
tensor expression for \(f(X+Y)\).

\end{theorem}
\begin{proof}
Write \(E=Q/N\), let \(V\) be its valuation ring with
uniformizer \(\pi\), normalize \(v(\pi)=1\), and put
\(q=|V/\pi V|\).  Work with
\(M=C\otimes_D\operatorname{Int}(D)=\operatorname{Int}(C,Q)\),
using Lemma~\ref{c6int:completion}.  If all binary expressions
existed before completion, they would exist in \(M\).
Write
\(D_jG(x)=[Z^j]G(x+Z)\) for a Hasse derivative and use a
bar for reduction to \(E\).

For every \(0\leq j\leq h\), there is a constant \(c_j\)
such that, uniformly for \(G\in M\),
\[
 v\bigl(\overline{D_jG(0)}\bigr)\geq-c_j.
\]
To prove this, choose \(w\in N\) with \(w^h\ne0\), and
scale it into \(C\).  At \(h+1\) fixed distinct elements
\(a_\ell\in O\), the values
\[
 G(a_\ell w)=\sum_{j=0}^h a_\ell^j w^jD_jG(0)
\]
lie in the compact lattice \(C\).  Inverting this fixed
Vandermonde matrix over \(L\) bounds every coefficient
\(w^jD_jG(0)\).  The quotient
\(w^jQ/Nw^jQ\) is one-dimensional over \(E\), with
nonzero generator the class of \(w^j\), by Nakayama's
lemma.  Its coordinate map sends \(w^ja\) to \(\bar a\).
It is a continuous map of finite-dimensional \(L\)-spaces,
which proves the valuation bound.

Choose \(1\leq i,j\leq h\) with \(n=i+j>h\) and
\(\binom ni\ne0\) in \(E\).  In characteristic zero take
\(i=h,j=1\).  In characteristic \(p\), choose a base-\(p\)
digit of \(h\) smaller than \(p-1\), in a position \(b\)
with \(p^b\leq h\), and take \(i=h,j=p^b\).  Such a
digit exists precisely when \(h+1\) is not a power of
\(p\).  There is no carry in the addition, and the
factorization of \((1+Z)^n\) by base-\(p\) digits shows
that the binomial coefficient is nonzero.  Any tensor
expression \(F(X+Y)=\sum G_\ell(X)H_\ell(Y)\) would imply
\[
 v\!\left(\binom ni\overline{D_nF(0)}\right)
 \geq-c_i-c_j.\tag{\(*\)}
\]

Use the continuous field section of
Lemma~\ref{c6int:complete-lattice} to view \(E\) inside
\(Q\), and define
\[
 P_0=X,\qquad P_{m+1}=(P_m^q-P_m)/\pi.
\]
These polynomials preserve \(V\), vanish at zero, and
\(P_m'(0)=(-1/\pi)^m\).  For \(x\in V\) and \(\ell>0\),
induction in this recursion gives
\[
 v(D_\ell P_m(x))\geq-m\ell,
 \qquad v(D_\ell(P_m^n)(x))\geq-m\ell.
\]
Indeed every coefficient in a product has total derivative
order \(\ell\); division by \(\pi\) changes the bound to
\(-m\ell-1\geq-(m+1)\ell\).  The order-zero coefficients
are integral by integer-valuedness.

Write every \(c\in C\) as \(c=x+y\), with \(x\in V\)
its lifted residue and \(y\in N\).  The possible \(y\)'s
form a compact set.  For one fixed \(b\geq0\), all sets
\(\pi^bVy^\ell\), \(0\leq\ell\leq h\), lie in \(C\),
because the field section is continuous and \(C\) is open.
The Taylor expansion in \(y\), which terminates at order
\(h\), now shows that
\[
 F_m=\pi^{mh+b}P_m^n\in M.
\]
On the other hand, its coefficient of \(X^n\) has valuation
\[
 v(D_nF_m(0))=b+m(h-n).
\]
This tends to minus infinity and violates \((*)\), including
the fixed valuation of the nonzero binomial coefficient.
Thus not all binary expressions exist in \(M\), and hence
not all exist in \(\operatorname{Int}(D)\).
\end{proof}

\begin{theorem}[Symmetric multiplication in positive characteristic]
\label{c6int:nil-multiplication}
Let \(D\) be a one-dimensional Noetherian local domain of
characteristic \(p>0\) with finite residue field.  If its
completion has one minimal prime and is nonreduced, there
is no coassociative cocommutative \(D\)-algebra map
\[
 \Delta:\operatorname{Int}(D)\longrightarrow
 \operatorname{Int}(D)\otimes_D\operatorname{Int}(D)
\]
whose generic fiber sends \(f\) to \(f(XY)\).

\end{theorem}
\begin{proof}
Use \(C,O,t,L,Q,N,E,V\) from the preceding proof, and put
\(M=\operatorname{Int}(C,Q)\).  The nonzero socle
\(J=\operatorname{Ann}_Q(N)\) is contained in \(N\), since
\(N\ne0\); hence \(J^2=0\), and \(J\) is an
\(E\)-vector space.

There is a compact lattice \(B_0=t^{-c}C\) for which
\[
 G'(0)\in L_0:=B_0+J\qquad(G\in M).
\]
Choose an \(L\)-basis \(z_1,\ldots,z_a\) of \(N\) in
\(C\).  If \(N^{h_0+1}=0\), each polynomial
\(G(Tz_i)\) has degree at most \(h_0\).  Fixed Vandermonde
interpolation at \(h_0+1\) elements of \(O\) bounds all
its coefficients, in particular \(G'(0)z_i\), uniformly
in \(G\).  The map
\[
 Q/J\longrightarrow Q^a,\qquad
 z\longmapsto(zz_i)_i
\]
is injective and has a continuous inverse on its image.
This bounds the derivative modulo \(J\) and gives the
displayed inclusion.  Differentiation therefore defines a
\(C\)-linear map \(M\to L_0\).

Choose an \(L\)-linear projection \(\gamma:Q\to J\)
which is the identity on \(J\).  We claim that there is
one additive \(O\)-lattice \(H\subset J\) such that
\[
 \gamma(\operatorname{mult}(z))\in H
 \quad\text{for every cyclically invariant }
 z\in L_0^{\otimes_Cp}.\tag{\(**\)}
\]
For \(m_1,\ldots,m_p\in L_0\), consider in position \(i\)
the expression
\[
 \gamma(m_i)\prod_{j\ne i}\overline{m_j}\pmod H.
\]
For \(a\in C\), the difference
\(\gamma(am)-\bar a\gamma(m)\) vanishes for \(m\in J\)
and is bounded on the compact set \(C\times B_0\).
The reductions \(\bar m_j\) also range over a bounded
set, since \(\bar J=0\).  Choose \(H\) to contain all
these balancing errors multiplied by the other bounded
factors.  The expressions are additive in each variable
and now balanced over \(C\), so they define a map of
additive groups
\[
 L_0^{\otimes_Cp}\longrightarrow(J/H)^p
\]
which commutes with cyclic permutation.

Enlarge the same lattice once more to contain, for
\(b_i\in B_0\), every value of
\[
 \gamma\!\left(\prod_i b_i\right)
       -\sum_i\gamma(b_i)\prod_{j\ne i}\bar b_j.
\]
These values are bounded by compactness of \(B_0^p\).
Expanding \(m_i=b_i+j_i\), the terms containing two
\(j_i\)'s vanish and the terms containing one agree with
the corresponding positional expression.  Thus the sum
of the \(p\) coordinates equals
\(\gamma(\operatorname{mult}(z))\) modulo \(H\).
For a cyclically invariant tensor those coordinates are
equal.  Their sum is zero in characteristic \(p\), which
proves \((**)\).

The derivatives themselves escape this bound.  Choose
\(0\ne\eta\in J\) with \(\eta V\subset C\), by scaling
with a power of \(t\).  If \(\pi\) is a uniformizer of
\(V\), \(q=|V/\pi V|\), and
\(U=(X^q-X)/\pi\), then
\[
 F_n=\eta U^{\circ n}\in M,
 \qquad F_n'(0)=\eta(-1/\pi)^n.
\]
Coefficients and values are defined using the
\(E\)-vector structure of \(J\), so no field section
is needed here.  The derivatives are unbounded in \(J\),
and \(\gamma(F_n'(0))\notin H\) for some \(n\).

The proposed \(\Delta\) base changes to \(M\).  Its
\(p\)-fold iterate is cyclically invariant, by
coassociativity and cocommutativity.  Apply differentiation
at zero to every factor and then multiply the resulting
tensor in \(L_0^{\otimes_Cp}\).  The product is the
coefficient of \(X_1\cdots X_p\) in
\(F_n(X_1\cdots X_p)\), namely \(F_n'(0)\).
This contradicts \((**)\).
\end{proof}

\begin{theorem}[A depth-one puncture has no ring law]
\label{c6int:punctured-biring}
Let \((R,\mathfrak m)\) be a Noetherian local domain of
dimension at least two, depth one, and finite residue field
\(k\).  Then \(\operatorname{Spec}\operatorname{Int}(R)\)
admits no commutative unital ring scheme structure over \(R\).
\end{theorem}
\begin{proof}
Put \(A=\operatorname{Int}(R)\), \(K=\operatorname{Frac}R\),
\(U=\operatorname{Spec}R\setminus\{\mathfrak m\}\),
\(T=\Gamma(U,\mathcal O_U)\), and \(C=\widehat R\).
Normalize a proposed ring law by
Lemma~\ref{c6int:generic-ring-law}.  Its generic operations
are now ordinary addition and multiplication.  The
Vandermonde argument in Proposition~\ref{c6int:higher-depth}
gives \(A\subset T[X]\).

\emph{The finite punctured ring.}
Suppose first that \(T\) is finite over \(R\).  The conductor
\(J=(R:T)\) contains a power of \(\mathfrak m\), since
\(T/R\) is supported at the closed point.  Depth one
supplies \(u\in(R:\mathfrak m)\setminus R\), by taking
a nonzero socle class modulo a regular element.  In fact
\((R:\mathfrak m)=(\mathfrak m:\mathfrak m)\): if
\(u\mathfrak m\subset R\) contained a unit, then
\(u\mathfrak m=R\) and \(\mathfrak m\) would be principal,
contrary to the principal ideal theorem.  Such fractions
belong to \(T\), so \(J\) is proper.

The ring \(R/J\) is finite.  Let \(H\) be the monic product
of \(X-a\) over representatives of all its elements.
Then \(H(R)\subset J\), \(TH\subset A\), and
\[
 A[1/H]=T[X,1/H].
\]
The ring \(T[X]\) is finite integral over \(A\), since it
is finite over \(R[X]\).  Over an algebraic closure
\(\Omega\) of \(k\), the reduced source of its special
fiber is a disjoint union of \(s\) affine lines, indexed
by the geometric points of \(T/\mathfrak mT\).
Their closed images cover the target special fiber and
are its distinct irreducible components: away from
\(H=0\), the map is an isomorphism.  The roots of
\(H\bmod\mathfrak m\) are exactly the elements of \(k\).
At any \(\alpha\in k\), all \(s\) source points with
\(X=\alpha\) have the same image, because evaluating any
\(F\in A\) at a lift of \(\alpha\) gives an element of
\(R\).  A point above \(\Omega\setminus k\) belongs to
only one component.  Additive translations act transitively
on the \(\Omega\)-points of a group scheme and preserve
the number of components through a point.  Thus \(s=1\).
Since \(k\) is perfect, \(T\) is local with residue field
\(k\).  This argument uses the full special fiber and
therefore permits possible torsion corrections in the
original coproduct.

Let \(I=\{F'(0):F\in A\}\).  This is a subring of \(T\)
containing \(R\): products follow by first subtracting
constant terms and then composing polynomials.  It is
finite as an \(R\)-module.  If \(q=|k|\), the polynomial
\(u(X-X^q)\) is integer-valued for every
\(u\in(\mathfrak m:\mathfrak m)\), and its derivative
at zero is \(u\).  Hence \(I\supsetneq R\).
Integrality of \(T\) over \(I\) makes \(I\) local with
residue field \(k\), so \(B=I/\mathfrak mI\) is a finite
local \(k\)-algebra with that residue field.

Put \(p=\operatorname{char}k\).  The \(p\)-fold
multiplicative coproduct of \(F\) is cyclically invariant.
Differentiate in every factor and reduce to
\(B^{\otimes_kp}\).  Multiplication of the resulting
invariant tensor is \(F'(0)\bmod\mathfrak mI\), by
extracting the coefficient of \(X_1\cdots X_p\) in
\(F(X_1\cdots X_p)\).  In a tensor basis, every cyclic
word orbit has size one or \(p\).  The latter orbit sums
multiply to zero; the former words multiply to \(p\)th
powers.  Since \(k\) is perfect, the image of multiplication
on these invariant tensors consists of \(p\)th powers.
Thus Frobenius on \(B\) is surjective.  The finite ring
\(B\) is then reduced, and its residue-field condition
forces \(B=k\).  Nakayama applied to the finite module
\(I/R\) gives \(I=R\), a contradiction.

\emph{Passage to an infinite punctured ring.}
Suppose now that \(T\) is not finite.  The exact sequence
\[
 0\longrightarrow R\longrightarrow T
   \longrightarrow H^1_{\mathfrak m}(R)\longrightarrow0
\]
and the punctured-section finiteness criterion give
\(P\in\operatorname{Ass}C\) with \(\dim C/P=1\)
\cite[Tags~0BK3, 0BL9]{Stacks}.  Every associated prime
of \(C\) contracts to zero in \(R\), because each nonzero
element of \(R\) remains regular under completion.
Set \(S=R\setminus\{0\}\).  We will use the identity
\[
 C\otimes_R A
 =M:=\{F\in(S^{-1}C)[X]:F(C)\subset C\}.\tag{\(\dagger\)}
\]
For fixed degree \(d\) and denominator \(s\in S\), the
allowable numerators are the kernel of evaluations modulo
\(s\).  The evaluation rows
\((1,a,\ldots,a^d)\), \(a\in R\), span a finite submodule
of \((R/s)^{d+1}\), and finitely many of the rows generate
it.  Flat completion preserves this finite kernel.
Testing on \(R\) or on \(C\) is equivalent by density
and closedness of the ideal \(sC\).  Union over \(d,s\)
proves \((\dagger)\).  The proposed co-operations base
change to \(M\) and retain their polynomial formulas.

Choose \(0\ne t\in\mathfrak m\), taking \(t=p\) in
mixed characteristic.  Its image in the complete
one-dimensional domain \(C/P\) is a parameter.  The
coefficient-ring argument of
Lemma~\ref{c6int:complete-lattice} makes
\(E=(C/P)[1/t]\) a local field; denote its valuation
ring by \(V\).

\emph{A minimal associated component.}
If \(P\) is minimal, its localization in \(C[1/t]\)
is both minimal and maximal and is disjoint from the
other irreducible components.  Hence
\[
 C[1/t]=Q_1\times Q_2,\qquad Q_1=C_P.
\]
Here \(Q_1\) is local Artinian and \(Q_2\ne0\): some
component of \(C\) has dimension at least two, and
inverting the regular element \(t\) does not remove it.
The image \(C_1\) of \(C\) in \(Q_1\) is a complete
one-dimensional quotient, with \(t\) regular.  It is
finite free over a complete coefficient discrete
valuation ring, by the same coefficient expansion.
Lemma~\ref{c6int:isolated-component} contradicts binary
coaddition in \(M\).

\emph{An embedded associated component.}
Suppose instead that \(P\) is embedded.  Choose a minimal
prime \(\mathfrak r\subsetneq P\) and put
\(R_0=C/\mathfrak r\).  This is a complete local domain
of dimension at least two.  Every \(G\in M\) descends
to an integer-valued polynomial on \(R_0\).  Its
coefficients lie in the punctured ring of \(R_0\), by
Vandermonde interpolation.  This punctured ring is
finite: its completion is \(R_0\) itself, with sole
associated prime zero of dimension at least two, so
Tag~0BL9 applies.  The coefficients are consequently
integral over \(R_0\).  Their denominators are in
\(S\), disjoint from \(P\), and reducing their monic
equations at \(P/\mathfrak r\) shows that all their
images in \(E\) lie in \(V\).

Choose \(0\ne u\in C\) with \(\operatorname{Ann}_C(u)=P\).
Krull intersection in \(C_P\) gives \(b\) for which
\(u\notin P^bC_P\).  Then
\[
 Q=(C/P^b)[1/t]=(C/P^b)_P
\]
is local Artinian, has residue field \(E\), and retains
the nonzero image of \(u\).  The image \(A_0\) of \(C\)
in \(Q\) is a compact open lattice.  Indeed it is the
complete one-dimensional ring \(C/P^b\) modulo its
\(t\)-power torsion; the resulting \(t\)-regular quotient
is finite free over a coefficient discrete valuation
ring.  Every element of \(S\) is a unit in \(Q\).
Multiplication by \(u\) identifies \(uE\) with a line
in \(C[1/t]\), because \(uP=0\).  Scale \(u\) by a
power of \(t\) so that \(uV\subset C\).  This is
possible since \(V\) is finite over the full lattice
\(C/P\), and it does not kill its image in \(Q\).

Choose \(r\) with \((\operatorname{rad}Q)^r=0\), and
an open additive lattice \(W\subset Q\) excluding \(u\).
For all sufficiently large \(a\), every product of
\(r\) elements of \(A_0\) whose reductions lie in
\(t^aV\) belongs to \(W\).  Otherwise the decreasing
closed sets of violating tuples in the compact space
\(A_0^r\) would have a common tuple of radical elements;
its product is zero, a contradiction.
Set \(x_i=t^{a+i}\), \(1\leq i\leq r\).
The integral reduced coefficients proved above imply
\[
 \overline{G(x_i)-G(0)}\in t^aV\qquad(G\in M).
\]
Consequently the full mixed difference of any
\(r\)-fold tensor image on \(\prod_i\{0,x_i\}\) lies
in \(W\), including arbitrary finite sums of tensors.

The subset sums of the \(x_i\)'s are pairwise distinct
in \(E\).  Choose \(H\in\operatorname{Int}(V)\), by
Proposition~\ref{c6int:interpolation-indicators}, arbitrarily
close to one at their total sum and to zero at all the
proper subset sums.  The polynomial
\(F=uH\in(uE)[X]\subset C[1/t][X]\) maps \(C\) into
\(uV\subset C\), so belongs to \(M\).  Its full mixed
difference is arbitrarily close to \(u\) in \(Q\) and
therefore lies outside \(W\) for a sufficiently accurate
indicator.  Iterated binary coaddition would place it
inside \(W\), the final contradiction.
\end{proof}

\begin{theorem}[Global classification of integer-valued ring laws]
\label{c6int:global-ring-classification}
Let \(D\) be a Noetherian domain and put
\(A=\operatorname{Int}(D)\).  Consider the following local
conditions, only at maximal ideals with finite residue field:
\[
 \begin{cases}
 \widehat{D_{\mathfrak m}}\text{ is a domain},
       &\operatorname{ht}\mathfrak m=1,\\
 \operatorname{depth}D_{\mathfrak m}\geq2,
       &\operatorname{ht}\mathfrak m\geq2.
 \end{cases}\tag{\(\mathcal C\)}
\]
They are equivalent to each of the following assertions:
\begin{enumerate}
\item \(A\) is flat over \(D\).
\item \(A\) is projective over \(D\).
\item \(A\) is free over \(D\), of countably infinite rank.
\item Every map
\[
 \theta_n:A^{\otimes_D n}\longrightarrow
 \operatorname{Int}(D^n),\qquad
 \bigotimes_i f_i\longmapsto\prod_i f_i(X_i)
\]
is an isomorphism.
\item \(A\) has a \(D\)-plethory structure with unit
the prescribed inclusion \(D[X]\hookrightarrow A\).
\item \(A\) has a \(D\)-\(D\)-biring structure.
\item \(\operatorname{Spec}A\) has a commutative unital
ring scheme structure over \(D\).
\end{enumerate}
Under these conditions the tensor comparison holds for
every set of variables, interpreted as a filtered union
over its finite subsets.
\end{theorem}
\begin{proof}
The equivalence of \((\mathcal C)\) with flatness,
projectivity and freeness, including the actual global
passage between these module conditions, is
Theorem~\ref{c6int:classification}.  Applying
Theorem~\ref{c2scalar:full-relative-comparison} to
\(D\hookrightarrow\operatorname{Frac}D\) gives every
tensor comparison and the prescribed plethory.  A
plethory gives a biring, and a biring gives the asserted
ring scheme.  Conversely the tensor isomorphisms
themselves transport the ordinary polynomial operations
and their identities to a ring scheme.

Suppose any ring scheme structure exists.  Integer-valued
polynomials commute with localization over a Noetherian
domain, by the result of Spirito cited in
Theorem~\ref{c6int:classification}, so the structure
localizes to \(\operatorname{Int}(D_{\mathfrak m})\).
Normalize its generic coordinate by
Lemma~\ref{c6int:generic-ring-law}.  At a height-one
finite-residue point, a completion with several minimal
primes is excluded by Theorem~\ref{c6int:multiple-branches}.
For a unique nonreduced branch, use
Theorem~\ref{c6int:nil-coaddition} in characteristic zero
and Theorem~\ref{c6int:nil-multiplication} in positive
characteristic.  The latter includes the characteristic
powers excluded from the former's binomial argument.
Thus the height-one completion is a domain.  At a
finite-residue point of height at least two,
Theorem~\ref{c6int:punctured-biring} excludes depth one;
depth zero is impossible for a positive-dimensional
local domain.  This proves \((\mathcal C)\).

Every polynomial involves finitely many variables, and
the polynomial and tensor algebras in an arbitrary set
of variables are the corresponding filtered unions.
This gives the last assertion.
\end{proof}

\begin{corollary}[Scalar twists and plethory uniqueness]
\label{c6int:scalar-twists}
Assume the conditions of
Theorem~\ref{c6int:global-ring-classification}.
Isomorphism classes of \(D\)-\(D\)-biring structures on
the \(D\)-algebra \(A=\operatorname{Int}(D)\) are in
bijection with unital ring endomorphisms of \(D\).
After the affine normalization of
Lemma~\ref{c6int:generic-ring-law}, exactly the identity
endomorphism admits a plethory structure.  Every
\(D\)-plethory structure on this underlying algebra is
isomorphic to the ordinary one.
\end{corollary}
\begin{proof}
All tensor powers now inject into their generic polynomial
rings.  Hence normalized addition and multiplication
are the ordinary ones without further choices.
Every \(D\)-algebra map \(A\to D\) is evaluation at its
value on \(X\), and the convolution operations identify
their ring with \(D\).  A co-scalar structure is
therefore precisely a unital endomorphism \(\alpha\) of
\(D\), realized by the evaluations \(f\mapsto f(\alpha(d))\).
A normalized biring isomorphism induces an affine
polynomial automorphism of the generic line fixing both
zero and one, so is the identity.  Thus distinct
endomorphisms give distinct isomorphism classes.

For a plethory let \(g\in A\) be the image of the
variable under its unit, in normalized coordinates.
The identities \(g(XY)=g(X)g(Y)\), \(g(0)=0\), and
\(g(1)=1\), compared coefficientwise over the field,
give \(g=X^n\) for some \(n\geq1\).  Composition with
a fixed inner argument is multiplicative in its outer
argument.  The left unit axiom consequently gives
\[
 X=g\circ X=(X\circ X)^n\quad\text{in }K[X].
\]
Polynomial degree forces \(n=1\).  Preservation of
co-scalars by this standard unit forces \(\alpha\) to
be the identity.  The uniqueness in
Theorem~\ref{c2scalar:full-relative-comparison} then
identifies plethory composition with ordinary
substitution.  Undoing the affine normalization gives
the stated isomorphism assertion.
\end{proof}

\section{A pinched affine line over every finite field}

\begin{proposition}[A two-branch obstruction to flat integer values]
\label{c6int:pinched-line}
Let \(k=\mathbf F_q\), let
\[
 T=k[t]_{\,k[t]\setminus((t)\cup(t-1))},\qquad
 m=t(t-1),\qquad M=mT,\qquad D=k+M.
\]
Then \(D\) is a one-dimensional Noetherian local domain with residue
field \(k\), and \(\operatorname{Int}(D)\) is not flat over \(D\).
More explicitly,
\[
 \frac{X^q-X}{m}\in
 \operatorname{Int}(D,T)\setminus T\operatorname{Int}(D).
\]
\end{proposition}
\begin{proof}
Put \(C=k[m]_{(m)}\).  The finite free \(C\)-algebra
\[
                   C[t]/(t^2-t-m)=C\oplus Ct
\]
embeds in \(k(t)\): the even and odd degrees of
\(a(m)\) and \(tb(m)\) show that \(1,t\) are independent
over \(k[m]\).  Its closed fiber is \(k\times k\).
It is semilocal with the two maximal ideals defined by \(t=0,1\).
Every polynomial that is nonzero at both \(0\) and \(1\) is a
unit in this algebra, while every denominator from \(C\) is
invertible in \(T\).  Hence this algebra is \(T\).
The elements whose residues at \(0\) and \(1\) coincide are
exactly
\[
                         D=C\oplus C(mt).
\]
In particular \(D\) is finite over the Noetherian DVR \(C\),
so it is Noetherian and has dimension one.  It is a domain.
An element outside \(M\) has two equal nonzero residues, and its
inverse in \(T\) has the common inverse residue.  It is therefore
a unit in \(D\), proving locality and the residue-field assertion.
Also \(t=(mt)/m\in\operatorname{Frac}(D)\), so
\(\operatorname{Frac}(D)=k(t)\).

Multiplication by \(t\) shows that the conductor \((D:T)\) is
\(M\): an element of \(D\) with nonzero common residue acquires
different residues after multiplication by \(t\).
It follows that
\[
                        (D:M)=T.
\]
Indeed, if \(zM\subseteq D\), then \((zm)T\subseteq D\);
thus \(zm\in(D:T)=mT\), and \(z\in T\).
The reverse inclusion is immediate.

Write \(P=\operatorname{Int}(D)\) and \(K=\operatorname{Frac}(D)\).
We record directly the flatness implication needed below.
For any nonzero finitely generated ideal \(I=(a_1,\ldots,a_r)\),
tensor the kernel sequence
\[
 0\longrightarrow I^{-1}\longrightarrow K
   \xrightarrow{z\mapsto(a_iz+D)_i}(K/D)^r
\]
with a flat \(P\).
Here \(K\otimes_D P=K[X]\), because \(D[X]\subseteq P\subseteq K[X]\),
and \((K/D)\otimes_D P=K[X]/P\).
Consequently flatness implies
\[
 I^{-1}P=\{g\in K[X]:a_i g\in P\text{ for all }i\}
         =\operatorname{Int}(D,I^{-1}).
\]
The displayed left-hand side is the image in \(K[X]\); flatness
also makes its tensor-product presentation injective.

For \(a\in D\), the two residues are in \(\mathbf F_q\);
hence \(a^q-a\in M\), and
\[
                    g(X)=\frac{X^q-X}{m}
\]
maps \(D\) into \(T\).
Suppose \(g\in TP\).  Since \(mT=M\), there are finitely many
\(a_i\in M\) and \(h_i\in P\) with
\[
                       X^q-X=\sum_i a_i h_i(X).
\]
Choose \(n\geq1\) larger than the pole order at \(t=1\) of every
coefficient of every \(h_i\), and set
\(u=t(t-1)^{n+1}\in M\).
Every nonconstant term of \(h_i(u)-h_i(0)\) has positive
valuation at \(t=1\).  This difference belongs to \(D\),
and its two residues are equal; since its residue at \(1\)
is zero, it belongs to \(M\).
Subtracting the displayed identity at \(0\) from its value at
\(u\) gives \(u^q-u\in M^2\).
But \(q\geq2\) makes \(u^q\in M^2\), so this would put
\(u\) in \(M^2=m^2T\).  Its valuation at \(t=0\) is exactly one,
whereas every element of \(m^2T\) has valuation at least two.
This contradiction proves \(g\notin TP\).
Apply the flatness implication with \(I=M\) and \(I^{-1}=T\)
to conclude that \(P\) is not flat.
\end{proof}

For \(q=2\), the ring and the obstruction polynomial are those
of Ma, Theorem~1.1 and Proposition~4.1.  The argument above extends
the construction to every finite field.  Ma's paper states that
Rethlas produced the candidate proof and that the author reviewed
and checked it.\footnote{
H.~Ma, \emph{A counterexample to Problem 19 on integer-valued
polynomial rings}, arXiv:2604.05922v2, 27 May 2026,
Theorem~1.1, Lemma~3.1, Proposition~4.1 and \S6,
\url{https://arxiv.org/html/2604.05922v2}.
The special flatness identity proved above is the case used in
Ma's Proposition~2.1, attributed there to J.~Elliott,
\emph{Integer-valued polynomial rings, \(t\)-closure, and associated
primes}, Communications in Algebra~39 (2011), 4128--4147,
Proposition~2.13.}

\section{A direct Noetherian localization proof}

\label{c6c5:int-localization}

Let \(D\) be a Noetherian domain with fraction field \(K\),
and let \(\mathfrak m\) be a maximal ideal.  Then, as
submodules of \(K[X]\),
\[
 \operatorname{Int}(D)_{\mathfrak m}
       =\operatorname{Int}(D_{\mathfrak m}).
 \tag{6}
\]
The following direct proof establishes the Noetherian localization identity used in the classification.

For \(g\in\operatorname{Int}(D)\), prove by induction on
\(r=\deg g\) that \(g(a/s)\in D_{\mathfrak m}\) for
all \(a\in D\) and \(s\in D\setminus\mathfrak m\).
The assertion for constant polynomials follows from
evaluation at zero.  For \(r>0\), set
\[
 h(X)=s^r g(X)-g(sX).
\]
Both summands are integer-valued on \(D\), and the leading
terms cancel.  Thus either \(h=0\), or \(h\) has degree
less than \(r\).  The induction hypothesis and
\[
 s^r g(a/s)=h(a/s)+g(a)
\]
give the assertion, because \(s\) is a unit in
\(D_{\mathfrak m}\).  Localizing the coefficients gives
the inclusion from left to right in (6).

Conversely, let \(f=\sum_{i=0}^r c_iX^i\) belong to
\(\operatorname{Int}(D_{\mathfrak m})\).  The module
\[
 L=\sum_{a\in D}D f(a)
\]
is a submodule of the finitely generated fractional
\(D\)-module \(\sum_iDc_i\).  Noetherianity makes
\(L\) finitely generated.  Each of its generators lies in
\(D_{\mathfrak m}\), so a single
\(s\in D\setminus\mathfrak m\) clears all their
denominators.  Then \(sf(D)\subseteq D\), whence
\(sf\in\operatorname{Int}(D)\), proving the reverse
inclusion.  This establishes (6), without a restriction on
the residue cardinality or on the Krull dimension.

\space
\section{Products and intersections in epimorphic extensions}

The distinction between a tensor product and its image in an ambient
tensor product matters even for a free module. In the nine-page
author-hosted version of Finocchiaro--Spirito
\citep[Proposition~2, p.~3]{c2scalar:FinocchiaroSpirito}, the finite
intersection formula is asserted for a flat submodule of an arbitrary
epimorphic extension. The following example concerns that formulation.

\begin{example}[A flat submodule whose products do not preserve an intersection]
\label{c2scalar:intersection-counterexample}
Let \(p\) be a prime, put \(A=\mathbb Z\) and
\(D=\mathbb Q\times\mathbb F_p\), and embed \(A\) diagonally.
Take the \(A\)-submodules
\[
 I=\mathbb Z(1,0),\qquad
 G_1=\{(n,\bar n):n\in\mathbb Z\},\qquad G_2=I.
\]
Then \(A\hookrightarrow D\) is an epimorphism, \(I\) is free
of rank one over \(A\), but
\[
 I(G_1\cap G_2)=p\mathbb Z(1,0)
 \quad\ne\quad
 IG_1\cap IG_2=\mathbb Z(1,0).
\]
\end{example}
\begin{proof}
The mixed tensor factors \(\mathbb Q\otimes_{\mathbb Z}\mathbb F_p\)
vanish. Multiplication on the two diagonal factors is an isomorphism,
so \(D\otimes_A D\to D\) is an isomorphism. This proves
epimorphy. An element \((n,\bar n)\) lies in \(G_2\) exactly
when \(p\mid n\), giving \(G_1\cap G_2=p\mathbb Z(1,0)\).
All remaining products follow from \((1,0)^2=(1,0)\).
\end{proof}

The proof printed there identifies intersections
after replacing tensor products by their images in \(D\otimes_A D\).
In this example, \(I\otimes_A D\cong D\), but its map into
\(D\otimes_A D\cong D\) is multiplication by \((1,0)\).
Its kernel is \(0\times\mathbb F_p\). Flatness of \(I\)
does not make that map injective. Under the following hypothesis the formula holds.

\begin{proposition}[Finite intersections in a flat epimorphic extension]
\label{c2scalar:intersection-corrected}
Let \(A\hookrightarrow D\) be a flat epimorphism of commutative
rings. If \(I\subset D\) is an \(A\)-flat submodule, then for
any finite nonempty collection of \(A\)-submodules \(G_i\subset D\),
\[
 I\left(\bigcap_iG_i\right)=\bigcap_iIG_i.
\]
More generally, flatness of \(D\) may be replaced by injectivity
of the natural map \(I\otimes_A D\to D\otimes_A D\).
\end{proposition}
\begin{proof}
Flatness of \(I\), applied to the kernel of
\(G_1\oplus G_2\to D\), \((g_1,g_2)\mapsto g_1-g_2\),
identifies \(I\otimes_A(G_1\cap G_2)\) with the intersection
of the two submodules \(I\otimes_A G_i\) in \(I\otimes_A D\).
If \(D\) is flat, tensoring \(I\hookrightarrow D\) by \(D\)
gives the required injection \(I\otimes_A D\hookrightarrow
D\otimes_A D\). Under that injection and the multiplication
isomorphism \(D\otimes_A D\cong D\), these submodules have
images \(I(G_1\cap G_2)\) and \(IG_i\), respectively.
Injectivity preserves their intersection. Induction gives the finite
family assertion and proves the more general formulation as well.
\end{proof}

A localization \(A\to S^{-1}A\) is a flat epimorphism, so the
proposition applies in particular to a domain inside its field of
fractions. The arbitrary-ring scalar comparison proved above uses the
flat coefficient algebra or the explicit annihilator factorization;
neither argument uses the intersection formula without such a
hypothesis.
\space
\setcounter{chapter}{13}
\chapter{Arithmetic consequences and finite covering categories}
\label{ch:arithmetic-consequences}
\label{c2arith:chapter}

The arguments in this chapter pass from explicit arithmetic inputs to
prime counts and from finite covering constructions to profinite groups.
They keep track of the analytic normalization, of the distinction between
a cover and its ordered-frame torsor, and of the geometric hypotheses
needed for restriction and descent.

The proofs proceed in five steps. First we sum a progression estimate
over the inverse image of a prescribed Frobenius set. Second we perform
the separate Chebotarev calculation with its logarithmic integral based
at \(2\). Third we construct ordered frames and the Galois-category
equivalence. Fourth we analyze equivariant fibers, quotient realization
and the resulting exact sequence. Finally we distinguish inverse-limit
groups from pro-objects and state the normal-crossing and inertia
conventions used by the covering categories.

\paragraph{Analytic input.}
In the two analytic sections we use the generalized Riemann hypothesis
for Dirichlet \(L\)-functions: every nontrivial zero of a primitive
Dirichlet \(L\)-function, the Riemann zeta function included, has real
part \(1/2\). It was proved by Alp\"oge \cite{c2arith:AlpogeRemark}.

\section{Two precisely normalized Frobenius estimates}

\subsection{The estimate with principal-value logarithmic integral}

\paragraph{The progression estimate.}
Ernvall-Hyt\"onen--Paloj\"arvi prove the following estimate
\cite[Corollary~2, PDF p.~2; \S4.2, pp.~45--46]{c2arith:EHP}.
Under Dirichlet GRH, for integers \(m\ge3\), real \(x\ge m\), and \((a,m)=1\), the explicitly normalized estimate used here is
\[
 \left|\pi(x;m,a)-\frac{\operatorname{li}(x)}{\varphi(m)}\right|
       \le B_m(x),
\]
where
\[
 \begin{split}
 B_m(x)={}&
 \left(\frac1{8\pi\varphi(m)}+\frac1{6\pi}\right)
       \sqrt x\log x\\
 &+(0.184\log m+12969.946)\sqrt x-237.934.
 \end{split}
\]
Here \(\operatorname{li}(x)=\operatorname{PV}\int_0^x dt/\log t\).
Dirichlet GRH holds by the theorem recalled above.

\begin{theorem}[Abelian Frobenius estimate from progressions]\label{c2arith:h037-58}
Let \(L/\mathbf Q\) be a finite abelian extension contained in
\(\mathbf Q(\zeta_m)\), with \(m\ge3\), and let
\(C\subset\operatorname{Gal}(L/\mathbf Q)\). Let \(D\) be the inverse image of \(C\) in \((\mathbf Z/m\mathbf Z)^\times\). For a finite set of rational primes \(E\), let \(N_C(x;E)\) count the primes \(p\le x\) with \(p\nmid m\), \(p\notin E\), and Frobenius in \(C\). For \(x\ge m\),
\[
 \left|N_C(x;E)
    -\frac{|C|}{[L:\mathbf Q]}\operatorname{li}(x)\right|
       \le |D|\,B_m(x)+|E|.
\]
\end{theorem}

\begin{proof}
By cyclotomic Frobenius and its restriction law
\cite[V.3.2--3.3, p.~157]{c2arith:MilneCFT},
for \(p\nmid m\), the arithmetic Frobenius in the cyclotomic extension sends \(\zeta_m\) to \(\zeta_m^p\). Its restriction to \(L\) is therefore in \(C\) exactly when \(p\bmod m\in D\). The relevant primes form the disjoint union of the progressions indexed by \(D\). Summing the progression estimate and applying the triangle inequality gives error at most \(|D|B_m(x)\). The restriction map of Galois groups is surjective, so
\[
 \frac{|D|}{\varphi(m)}=\frac{|C|}{[L:\mathbf Q]}.
\]
Deleting the primes in \(E\) changes the count by at most \(|E|\). This proves the estimate.
\end{proof}

The range \(x<m\) is a finite interval for a specified \(m\) and must be handled separately if an application needs it. The definition counts primes not dividing \(m\); enlarging the modulus can remove primes that are unramified in the smaller field.

\begin{corollary}[The CM example \(y^2=x^3+1\)]\label{c2arith:cm-primes}
For \(E_0:y^2=x^3+1\) and primes \(p\ge5\), the ordinary primes are \(p\equiv1\pmod6\), and the supersingular primes are \(p\equiv5\pmod6\). Each of the two counting functions therefore satisfies the preceding progression estimate with \(m=6\), \(|D|=1\), and main term \(\operatorname{li}(x)/2\), for \(x\ge6\).
\end{corollary}

\begin{proof}
The Martin--Ono CM trace formula
\cite[Theorems~2--3, pp.~4--7]{c2arith:MartinOno} gives \(a_p=0\) for \(p\equiv2\pmod3\). For \(p\equiv1\pmod3\), it writes \(p=n^2+3m_0^2\) and gives
\(a_p=2(\frac n3)n\), which is nonzero: \(n=0\) or \(3\mid n\) would contradict primality and \(p\ne3\). Hasse's bound gives
\(|a_p|\le2\sqrt p<p\) for \(p\ge5\). The supersingularity criterion \(p\mid a_p\)
\cite[introductory criterion]{c2arith:Sutherland} now distinguishes exactly the two residue classes. Every prime \(p\ge5\) is odd, so the classes modulo \(3\) become \(1\) and \(5\) modulo \(6\). We then apply the progression estimate.
\end{proof}

\subsection{The estimate with logarithmic integral based at two}

\paragraph{The Chebotarev estimate.}
The second external input is due to Greni\'e--Molteni
\cite[Corollary~1.2, second inequality, PDF p.~3; \S6]{c2arith:GM}.
For a finite Galois extension under the Dedekind GRH hypothesis of the source, we use the second inequality of Corollary 1.2 of Grenié--Molteni. In the abelian rational-base specialization below, its logarithmic integral is
\(\operatorname{Li}_2(x)=\int_2^x dt/\log t\).

\begin{theorem}[Abelian Frobenius estimate from Chebotarev]\label{c2arith:h0a2-114}
Let \(K/\mathbf Q\) be finite abelian of degree \(d\), absolute discriminant \(\Delta\), and group \(G\). Let \(C\subset G\), and let \(\pi_C(x)\) count unramified rational primes \(p\le x\) whose Frobenius is in \(C\). For \(x\ge2\),
\[
 \begin{split}
 \left|\pi_C(x)-\frac{|C|}{d}\operatorname{Li}_2(x)\right|
 \le {}&\frac{|C|}{d}\sqrt x
 \left[
 \left(\frac1{2\pi}+\frac3{\log x}\right)\log\Delta\right.\\
 &\left.\hspace{9mm}
 +\left(\frac{\log x}{8\pi}+\frac1{4\pi}
                   +\frac6{\log x}\right)d
 \right].
 \end{split}
\]
\end{theorem}

\begin{proof}
By abelian factorization
\cite[VIII, pp.~261--262]{c2arith:MilneCFT},
the Dedekind zeta function of an abelian extension of \(\mathbf Q\) factors as the product of the primitive Dirichlet \(L\)-functions associated with its characters, including the trivial factor. The generalized Riemann hypothesis for Dirichlet \(L\)-functions therefore gives the Dedekind GRH required by the source. Every conjugacy class in \(G\) is a singleton. We apply the second inequality of Grenié--Molteni Corollary 1.2 to each singleton in \(C\) and add the inequalities. Their identical error terms sum to the displayed \(|C|\) multiple.
\end{proof}

\begin{corollary}[Reduced residue classes and modulus primes]\label{c2arith:reduced-classes}
Let \(S\subset(\mathbf Z/m\mathbf Z)^\times\), with \(m\ge1\), and count primes \(p\le x\) with \(p\nmid m\) and \(p\bmod m\in S\). For \(x\ge2\), the error from
\(|S|\operatorname{Li}_2(x)/\varphi(m)\) is at most
\[
 |S|\sqrt x\left[
  \left(\frac1{2\pi}+\frac3{\log x}\right)\log m
   +\frac{\log x}{8\pi}+\frac1{4\pi}+\frac6{\log x}
 \right]+\omega(m),
\]
where \(\omega(m)\) is the number of distinct prime divisors of \(m\).
\end{corollary}

\begin{proof}
Apply Theorem \ref{c2arith:h0a2-114} to \(K=\mathbf Q(\zeta_m)\). The conductor--discriminant formula
\cite[V.3.27, p.~165]{c2arith:MilneCFT} gives
\(\Delta=\prod_\chi f_\chi\), with \(f_\chi\mid m\), hence
\(\log\Delta/\varphi(m)\le\log m\). For primes not dividing \(m\), cyclotomic Frobenius is the residue class of \(p\). Some primes dividing a nonminimal modulus can nevertheless be unramified in its cyclotomic field; deleting all such primes changes the count by at most \(\omega(m)\). This proves the stated bound.
\end{proof}

We keep \(\operatorname{li}\) and \(\operatorname{Li}_2\) distinct. Their difference is a fixed constant; replacing one by the other without adjusting a main term changes an explicit inequality. The two theorems above apply the two estimates separately.

\section{Finite étale categories and fundamental groups}

\begin{proposition}[Finite fields and the cyclotomic quotient]\label{c2arith:cyclotomic-quotient}
We have
\[
 \pi_1(\operatorname{Spec}\mathbf F_q)\simeq\widehat{\mathbf Z}.
\]
For a rational prime \(\ell\), the maximal abelian quotient of
\(\pi_1(\operatorname{Spec}\mathbf Z[1/\ell])\) is
\(\mathbf Z_\ell^\times\). In particular, the latter is a quotient of the full fundamental group.
\end{proposition}

\begin{proof}
Finite extensions of \(\mathbf F_q\) are the fields \(\mathbf F_{q^n}\), with cyclic Galois group generated by \(x\mapsto x^q\). Taking their inverse limit gives the first assertion.

The extensions \(\mathbf Q(\zeta_{\ell^n})/\mathbf Q\) are unramified at every finite prime other than \(\ell\). Their normalizations give finite étale covers of \(\operatorname{Spec}\mathbf Z[1/\ell]\), and the compatible cyclotomic quotients give
\(\varprojlim_n(\mathbf Z/\ell^n\mathbf Z)^\times=\mathbf Z_\ell^\times\).
Conversely, by Kronecker--Weber and the conductor support criterion
\cite[I.4.16--4.17, pp.~49--50; V.3.5--3.10, pp.~158--159]{c2arith:MilneCFT},
a connected abelian cover has an abelian generic number field unramified outside \(\ell\). Kronecker--Weber places it in a cyclotomic field. The conductor support criterion removes every prime other than \(\ell\), placing it in some \(\mathbf Q(\zeta_{\ell^n})\). Hence the cyclotomic tower contains every finite abelian quotient. Ramification at the infinite place is allowed here.
\end{proof}

\begin{proposition}[Normal dense opens]\label{c2arith:normal-open}
If \(X\) is normal integral and \(U\subset X\) is a nonempty open subscheme, the induced map \(\pi_1(U)\to\pi_1(X)\) is surjective.
\end{proposition}

\begin{proof}
We use the connected-cover criterion for surjectivity. A connected finite étale cover \(Y\to X\) is the normalization of \(X\) in its generic finite separable algebra. The generic algebra must be a field: otherwise its nontrivial idempotents, which are integral, extend to the normal finite algebra and disconnect \(Y\). Thus \(Y\) is integral. Its inverse image of \(U\) is a nonempty open subscheme of an integral scheme and is connected. Every connected finite étale cover remains connected after restriction, proving surjectivity.
\end{proof}

This is the normal-integral case of the stronger geometrically
unibranch statement in \cite[Tag 0BQI, Lemma 58.10.7]{c2arith:Stacks}.
The manuscript occurrence is cote~34, scan~51, lines~4--17,
and scan~57, lines~4--25 \cite{GrothCote34}.

\begin{proposition}[Serre's ordered-frame construction]\label{c2arith:serre-frame}
Let \(X\to Y\) be finite étale of constant rank \(n>0\). The open-and-closed locus
\[
 P=\{(x_1,\ldots,x_n)\in X_Y^n:
                         x_i\ne x_j\text{ for }i\ne j\}
\]
is an \(S_n\)-torsor over \(Y\), and \(X\simeq P/S_{n-1}\), where \(S_{n-1}\) fixes the first position.
\end{proposition}

\begin{proof}
The diagonals in the fiber powers of a finite étale morphism are open and closed, so their complement \(P\) is finite étale. Each geometric fiber of \(P\) consists of the \(n!\) orderings of an \(n\)-element set. Permuting the positions acts freely and transitively on that fiber. The map
\(P\times S_n\to P\times_Y P\) is therefore an isomorphism on all geometric fibers, hence an isomorphism of finite étale covers. This is the torsor condition. Projection to the first position induces
\(P/S_{n-1}\to X\), again an isomorphism on every geometric fiber, so an isomorphism.
\end{proof}

The construction and its proof are due to Jean-Pierre Serre,
as Grothendieck's manuscript records
\cite[scan~153, Proposition~3.1, lines~10--36,
especially line~34; scans~154 and~156]{GrothCote29}. The torsor \(P\) need not be connected. A connected Galois cover obtained from one of its connected components is a separate construction with its own stabilizer group.

\begin{theorem}[The Galois-category theorem]\label{c2arith:galois-category}
Let \((\mathcal C,F)\) satisfy all the Galois-category axioms of
SGA~1, Expos\'e~V, and put \(\pi=\operatorname{Aut}(F)\), with the
topology of pointwise action on the finite fibers.
Then \(\pi\) is profinite, and \(F\) induces an equivalence
\[
 \mathcal C \simeq \{\text{finite continuous left }\pi\text{-sets}\}.
\]
\end{theorem}

\begin{proof}
We give the finite-object reconstruction used in
\cite[V, \S4, Theorem~4.1]{c2arith:SGA1} and
\cite[Tags 0BN2--0BN4]{c2arith:Stacks}.
The elementary consequences of the axioms are that objects split as
finite coproducts of connected objects, that a map between nonempty
connected objects is surjective on fibers, and that maps from a connected
object agreeing at one fiber element coincide. The last assertion follows
by taking their equalizer: its nonempty fiber belongs to a connected
component, so the connected source lies in the equalizer. Decomposing
sources proves faithfulness of \(F\). A monomorphism identifies its source
with a union of connected components; this follows by applying the
image decomposition axiom.

For a connected \(X\) with \(n=|F(X)|\), take the component \(Y\) in
the ordered-frame locus of \(X^n\) that contains one ordering of \(F(X)\).
A diagonal cannot meet \(Y\), since a nonempty equalizer in a connected
component is the entire component and the chosen ordering has distinct
entries. The subgroup of \(S_n\) preserving \(Y\) acts transitively on
\(F(Y)\): any two orderings differ by a permutation, and intersecting
components coincide. An automorphism fixing one fiber element is the
identity by the equalizer argument. Thus \(Y\) is a connected Galois
object, and \(Y\to X\) is surjective on fibers.

Choose a point in the fiber of each connected Galois object.
A point-preserving map between two such objects, if it exists, is unique.
Their pointed isomorphism classes form a directed system: a component
of the product containing the chosen pair is dominated by a connected
Galois object. The group maps induced by these pointed maps are
surjective, because the maps on fibers are surjective and the
automorphism actions on Galois fibers are simply transitive.
Their inverse limit \(A\) is a profinite group, and every projection
from \(A\) onto one of these finite automorphism groups is surjective.
The latter assertion follows from compactness: the finite compatibility
conditions all have solutions by directedness and surjectivity.

Evaluation at the chosen points identifies
\[
 F(X)=\mathop{\mathrm{colim}}_Y\operatorname{Hom}_{\mathcal C}(Y,X).
\]
Surjectivity follows by choosing a Galois object over the connected
component containing a desired fiber element. Injectivity follows by
passing to a common pointed Galois refinement and using uniqueness
of maps that agree at one point. Precomposition gives an action of
\(A^{\mathrm{op}}\) on this functor. It is transitive on every connected
fiber, because the projections to the Galois automorphism groups are
surjective. Consequently \(\pi=\operatorname{Aut}(F)\) acts transitively
on every connected fiber as well.
Moreover \(\pi\) is the closed subgroup of the product of the finite
permutation groups \(\operatorname{Sym}(F(X))\) cut out by naturality.
It is therefore profinite with the stated topology.

A \(\pi\)-equivariant map \(F(X)\to F(Z)\) has invariant graph in
\(F(X\times Z)\). Orbits are exactly fibers of connected components,
so this graph is \(F(W)\) for a union \(W\) of those components.
The projection \(W\to X\) becomes a bijection under \(F\), hence is
an isomorphism by conservativity. Its other projection realizes the
given map. Thus \(F\) is fully faithful.

It remains to realize a transitive finite continuous set \(\pi/H\).
Openness of \(H\) gives finitely many objects whose combined action
kernel is contained in \(H\). Replace those objects by all their
connected components; the collection remains finite and the combined
kernel is unchanged, since the action preserves each component.
We may therefore suppose that every chosen object is connected.
A connected Galois object dominating a component of their product
surjects on the fiber of each chosen object. Its fiber is \(\pi/N\),
with \(N\) normal and contained in that combined kernel. Normality follows from transitivity
of its automorphism action: the group of equivariant automorphisms
of \(\pi/N\) is \(N_\pi(N)/N\), so transitivity forces
\(N_\pi(N)=\pi\).
The quotient of this Galois object by the right action of \(H/N\)
exists by the finite-quotient axiom, and its fiber is \(\pi/H\).
Finite coproducts realize every finite continuous \(\pi\)-set.
This proves essential surjectivity and the theorem.
\end{proof}

All the Galois-category axioms are used here; exactness and conservativity
of the fiber functor alone do not imply them.

The following is the standard fiber-functor construction
\cite[V, Corollaries~6.2--6.3, pp.~135--136; Proposition~6.13,
pp.~139--140]{c2arith:SGA1}; see also
\cite[Tag 0BN5]{c2arith:Stacks}.
\begin{proposition}[Functoriality and slices]\label{c2arith:galois-functor}
Let \(T:\mathcal C\to\mathcal D\) be an exact functor between Galois categories, with a specified isomorphism
\(F_{\mathcal C}\simeq F_{\mathcal D}\circ T\).
It induces a continuous homomorphism
\(\pi_{\mathcal D}\to\pi_{\mathcal C}\).
Changing the specified fiber isomorphism changes the homomorphism by an inner automorphism of the target. If \(Z\in\mathcal C\) is connected and \(z\in F_{\mathcal C}(Z)\), then \(\mathcal C/Z\) is a Galois category with fundamental group equal to the open stabilizer of \(z\).
\end{proposition}

\begin{proof}
An automorphism of \(F_{\mathcal D}\) restricts along \(T\), and conjugation by the specified fiber isomorphism makes it an automorphism of \(F_{\mathcal C}\). Stabilizers of elements in finite fibers define the profinite topologies, so this construction is continuous. Replacing the fiber isomorphism conjugates the resulting action by an automorphism of \(F_{\mathcal C}\).

For the slice assertion, apply Theorem \ref{c2arith:galois-category}. We may write \(F(Z)=\pi/H\), where \(H\) is the open stabilizer of \(z\). Finite \(\pi\)-sets over \(\pi/H\) correspond to finite \(H\)-sets by taking the fiber over \(H\). The inverse construction is induction \(\pi\times^H T\to\pi/H\). These functors are mutually inverse and preserve the fiber, proving the claim.
\end{proof}

\begin{proposition}[A conservative geometric fiber on a connected equivariant model]\label{c2arith:equivariant-fiber}
Let a finite group \(G\) act on a nonempty scheme \(Z\), and suppose that its only \(G\)-stable open-and-closed subsets are the empty set and \(Z\). A geometric fiber of the category of \(G\)-equivariant finite étale covers is finite, exact and conservative. These properties also pass to a filtered finite-stage category when the transition functors and the chosen fibers are compatible and exact.
\end{proposition}

\begin{proof}
Finite limits, finite coproducts and finite quotients of finite étale covers are computed on their finite geometric fibers, giving exactness. For a morphism of covers, the locus in \(Z\) where it is an isomorphism is open and closed; finite étale maps are locally maps of finite constant sets. Equivariance makes this locus \(G\)-stable. If the morphism is an isomorphism on the chosen fiber, the locus is nonempty and hence all of \(Z\), proving conservativity.

In a filtered finite-stage category, every morphism and every finite diagram is represented at some stage. Its fiber is computed at that stage. If the resulting fiber map is an isomorphism, conservativity at that stage makes the represented morphism an isomorphism. Likewise each finite exactness assertion can be checked at a common stage. This proves the final assertion under the stated finite-stage hypotheses.
\end{proof}

The realization statements are those of cote~29, scan~16, line~3,
and scan~17, lines~3--5 \cite{GrothCote29}.
The normality step is the normalization argument of
\cite[I.10.1--10.3, pp.~21--22]{c2arith:SGA1}.
\begin{proposition}[Faithfulness and full faithfulness of quotient realization]\label{c2arith:realization}
Let a finite group \(G\) act on \(Z\), and let \(V\subset Z\) be a \(G\)-stable open subscheme which is a \(G\)-torsor over \(U=V/G\). Consider \(G\)-equivariant finite étale covers of \(Z\) and their restriction and descent to \(U\).

If every \(G\)-stable open-and-closed subset of \(Z\) disjoint from \(V\) is empty, this functor is faithful. If \(Z\) is normal and locally noetherian and \(V\) meets every irreducible component, it is fully faithful.
\end{proposition}

\begin{proof}
For faithfulness, let two equivariant morphisms agree over \(V\). Their equalizer is open and closed in the source cover, because the target is finite étale and its diagonal is open and closed. The complement is \(G\)-stable. Its image in \(Z\) is open and closed, since the source cover is finite étale, and it is disjoint from \(V\). The assumed condition makes that image empty, so the two morphisms agree everywhere. Descent along the torsor \(V\to U\) is an equivalence on finite étale covers, giving faithfulness of the stated functor.

For full faithfulness, a finite étale cover of a normal locally noetherian scheme is the normalization in its finite generic algebra, component by component. A morphism over the dense open \(V\) gives a homomorphism of those generic algebras. Integral elements map to integral elements, so the homomorphism extends uniquely to the normalizations. Uniqueness makes the extension \(G\)-equivariant whenever the original morphism was. We again use torsor descent to pass from equivariant covers of \(V\) to covers of \(U\).
\end{proof}

\begin{proposition}[The equivariant fundamental-group extension]\label{c2arith:equivariant-extension}
Let \(Z\) be a connected nonempty scheme with an action of a finite group \(G\). The category of \(G\)-equivariant finite étale covers of \(Z\), with a geometric fiber functor, has fundamental group fitting into an exact sequence
\[
 1\longrightarrow\pi_1(Z)
   \longrightarrow\pi_1([Z/G])
   \longrightarrow G\longrightarrow1.
\]
No splitting is asserted.
\end{proposition}

\begin{proof}
Finite limits, finite coproducts and finite quotients in the equivariant category are inherited from finite étale covers, and the ordinary geometric fiber is exact and conservative because \(Z\) is connected. Thus Theorem \ref{c2arith:galois-category} applies.

Consider \(P=Z\times G\), with action
\(h\cdot(z,g)=(hz,hg)\). Its underlying components are the copies of the connected scheme \(Z\), and \(G\) permutes them transitively. Hence \(P\) is connected as an object of the equivariant category. Right translation on its \(G\)-coordinate gives commuting automorphisms. Consequently the fundamental-group action on its fiber \(G\) lies in the left regular permutation group. Connectedness makes the action transitive, so its image is the whole left regular \(G\).

The slice category over \(P\) is equivalent to the ordinary finite étale category of \(Z\). One direction takes the part over the identity component of \(P\). Conversely, from \(Y\to Z\) we form copies indexed by \(g\in G\), with base map on the \(g\)-copy equal to \(g\circ(Y\to Z)\), and let \(G\) translate the index. Proposition \ref{c2arith:galois-functor} identifies the slice group with the stabilizer of the identity in the regular action. That stabilizer is the kernel, and the exact sequence follows.
\end{proof}

The local-ring facts used next are
\cite[Tags 04GH, 06DD and 04GK]{c2arith:Stacks}.
\begin{proposition}[Strictly henselian finite models]\label{c2arith:strict-henselian}
Let \(S\) be strictly henselian local, and let \(Z\to S\) be finite and connected. Then \(Z\) is strictly henselian local. If a finite group \(G\) acts on \(Z\), its equivariant finite étale covers are equivalent to finite \(G\)-sets.
\end{proposition}

\begin{proof}
A finite algebra over a henselian local ring is a finite product of henselian local rings. Connectedness leaves one factor. Its residue field is a finite extension of the separably closed residue field of \(S\), so it is purely inseparable and is again separably closed. Thus \(Z\) is strictly henselian local and every finite étale cover is a disjoint union of copies of \(Z\). An equivariant structure on such a cover is exactly a permutation action on those copies. This proves the categorical equivalence.
\end{proof}

A realization of such an equivariant cover on a quotient base can be ramified. The proposition describes covers of the model \(Z\), not étaleness of every quotient realization over \(S\).

For finite-étale inverse-limit descent we use
\cite[Tag 0BTV, Lemma 58.14.1]{c2arith:Stacks}.
The distinction in the following example is the one raised in
cote~34, scan~194, lines~5--34, and scans~195--197
\cite{GrothCote34}.
\begin{proposition}[Limits and a distinction between two kinds of objects]\label{c2arith:profinite-limit}
For a nonempty connected inverse limit \(X=\varprojlim_iX_i\) of eventually connected quasi-compact quasi-separated schemes with affine transition maps and compatible geometric points, finite étale descent gives
\(\pi_1(X)\simeq\varprojlim_i\pi_1(X_i)\).
The resulting profinite group does not in general determine the original object in the pro-category of profinite groups.
\end{proposition}

\begin{proof}
A finite étale algebra is finitely presented, so it and every morphism between two such algebras descend to a finite stage of an affine inverse system. The same descent, after an affine covering, gives the finite étale category of \(X\) as the filtered colimit of the finite-stage categories. Applying the compatible fiber functors and Theorem \ref{c2arith:galois-category} gives the group identity.

For the distinction, fix a prime \(p\) and take \(X_n=\operatorname{Spec}\mathbf F_{p^{n!}}\). Under the inclusion into the Galois group of \(\mathbf F_p\),
\[
 \pi_1(X_n)=n!\widehat{\mathbf Z},\qquad
 \bigcap_n n!\widehat{\mathbf Z}=0.
\]
The scheme limit is \(\operatorname{Spec}\overline{\mathbf F}_p\). Nevertheless the pro-object with these transition inclusions is nonzero: at every fixed stage, no later transition map is the zero map, which is the criterion for the identity pro-morphism to be zero.

For a prime \(\ell\ne p\), the map from \(\mathbf Z\) sending \(1\) to \(p\in\mathbf Z_\ell^\times\) extends continuously to \(\widehat{\mathbf Z}\). Its restriction to \(n!\widehat{\mathbf Z}\) sends the topological generator \(n!\) to \(p^{n!}\ne1\). Thus it gives a nonzero germ of maps into the constant profinite group \(\mathbf Z_\ell^\times\), although the inverse-limit group is zero. By contrast, every map to a fixed finite group becomes trivial at a sufficiently divisible factorial stage.
\end{proof}

The distinction in this example is between a profinite inverse limit and an object of \(\operatorname{Pro}(\text{profinite groups})\). It is not a failure of the usual equivalence between profinite groups and inverse systems of finite groups.

We use the definitions of
\cite[XIII, \S2.1, Definitions~2.1.0--2.1.1, p.~372;
V, \S2, pp.~111--112]{c2arith:SGA1}.
\begin{proposition}[Normal crossings and inertia conventions]\label{c2arith:inertia}
Normal crossings are defined étale locally by the strict normal-crossing condition. In a finite Galois cover, the inertia group attached to a geometric point is determined only up to conjugacy when that point is not chosen.
\end{proposition}

\begin{proof}
The first assertion specifies the étale-local convention of SGA~1, Expos\'e~XIII, Section 2.1; it must not be replaced by a global strictness assumption. For the second, inertia is the stabilizer of the relevant geometric point in the group action. If \(g\) sends that point to another one, its stabilizer is \(gIg^{-1}\). In a Galois fiber the relevant points form one orbit, giving precisely the conjugacy ambiguity.
\end{proof}

We use all finite continuous group sets when forming a Galois category, including non-Galois connected covers. Restricting to regular quotient sets alone would omit the open subgroups which are not normal.

\begin{theorem}[Effective arithmetic in a specified separable closure]\label{c5agbasic28:592}
Here the superscript \(\mathrm{sep}\) denotes a separable algebraic closure. Saying that \(t_1,\ldots,t_r\) is a \(p\)-basis means that the monomials \(t_1^{a_1}\cdots t_r^{a_r}\), \(0\leq a_i<p\), form a basis over the subfield of \(p\)th powers; the component functions return the unique \(c_a\) in \(x=\sum_a t^a c_a^p\).

For every prime power \(q\) of characteristic \(p\)
and every finite \(r\ge1\), there is an explicitly
constructed countable presentation
\[
       S_r=\mathbf F_q(t_1,\ldots,t_r)^{\rm sep}        \tag{1}
\]
with decidable exact finite names, equality and
arithmetic.  The elements \(t_1,\ldots,t_r\)
form a \(p\)-basis, and their \(p\)-component
functions are computable.
Every finite system of polynomial equations
and inequations over \(S_r\) has an ordinary
terminating solution decision; a positive
answer constructs an exact solution.

Uniformly, the same solution decisions hold
for finite-dimensional commutative \(S_r\)-algebras
given by tables, by writing variables in their given \(S_r\)-bases. All finite field towers over \(S_r\) have
decidable validity, exact arithmetic and
ordinary univariate factorization, including
inseparable towers and polynomials.
Every finite field extension of \(S_r\) is
purely inseparable and separably closed.
No unspecified equation-solving oracle is
assumed in these assertions.
\end{theorem}
\begin{proof}
Put \(k_0=\mathbb F_q(t_1,\ldots,t_r)\). We first give
the finite-stage operations used to construct the field, so that
the assertion does not depend on an unspecified factorization
or equation-solving procedure. The classical effective-field
background is recorded in
\cite[Section 2.2, Theorems 2.1--2.2; Section 3, Lemma 3.1]
{C5B28HarrisonTrainor}; those statements distinguish separable
extensions from general inseparable extensions. We give the
finite-stage arguments needed here explicitly.

\paragraph{Finite separable stages.}
Rational functions over the finite field have decidable equality
and arithmetic. To factor a univariate polynomial over \(k_0\),
clear denominators and remove its coefficient content, obtaining
a primitive polynomial in
\(\mathbb F_q[t_1,\ldots,t_r,X]\). Every nonconstant factor
has total degree at most that of the polynomial. The finite field
and this degree bound give a finite exhaustive list of possible
factors. Exact division decides which candidates occur. Recursing
by degree gives irreducible factors in the polynomial ring;
Gauss's lemma gives the factorization over \(k_0\), with
factors independent of \(X\) becoming units. No complexity
bound is asserted.

Suppose that an infinite computable field \(E\) has an
algorithm for factoring separable polynomials and that
\(L=E(\theta)\) is given by a separable irreducible polynomial.
Arithmetic in its power basis and norms as determinants are
effective. For a monic separable \(f\in L[X]\), enumerate
\(c\in E\) until
\[
 N_{L/E}\bigl(f(X-c\theta)\bigr)
\]
is separable, as tested by its gcd with its derivative. Such a
\(c\) exists. In an algebraic closure, its roots are
\(\beta+c\sigma(\theta)\), where \(\sigma\) ranges over
the embeddings of \(L/E\) and \(\beta\) ranges over the
roots of \(\sigma(f)\). Within one embedding they are
distinct. For two distinct embeddings the values of
\(\sigma(\theta)\) differ, so any specified pair of roots
collides for at most one \(c\). Only finitely many values are
excluded, whereas \(E\) is infinite.

Factor this separable norm over \(E\). For any irreducible
factor \(g\) of the shifted polynomial over \(L\), its norm
is a power of one irreducible polynomial over \(E\): adjoining
one of its roots and using all embeddings gives exactly that
root's \(E\)-conjugates, with a constant multiplicity. Since
the whole norm is separable, that multiplicity is one, and
distinct factors give distinct norm factors. Gcds over \(L\)
with the irreducible norm factors therefore recover the
irreducible factors of the shifted polynomial. Undoing the
shift factors \(f\). This proves effective separable
factorization at every finite separable tower over \(k_0\).

Construct a nested sequence \(k_0\subset k_1\subset\cdots\)
of explicit finite separable extensions. Use a fixed effective
coding of polynomials at each previously constructed stage. At
stage \(n\), process the finitely many codes at most \(n\)
from each stage numbered at most \(n\). For each valid separable
polynomial, factor it over the current field and adjoin roots
successively until it splits. Each step is a finite separable
extension, with explicit embeddings of all previous stages.
Every separable polynomial over the union has its coefficients
at a finite stage and eventually occurs in this schedule. The
union \(S\) is consequently separably closed and separable
algebraic over \(k_0\), so it is a presentation of \(S_r\).
A finite name specifies a stage and its rational power-basis
coordinates. Constructing that finite stage decides validity;
transport to a common later stage decides equality and performs
arithmetic. Enumeration of the valid finite names enumerates
the field, with harmless repetitions.

\paragraph{The named \(p\)-basis and its effective components.}
Let \(L/k_0\) be one finite separable stage, of degree \(d\).
The extension \(L/k_0L^p\) is both separable, as a subextension
of a separable extension, and purely inseparable, since every
element's \(p\)th power belongs to \(L^p\). Hence
\(L=k_0L^p\). Frobenius identifies \(L/k_0\) with
\(L^p/k_0^p\), so degree multiplication gives
\[
 [L:L^p]=p^r.
\]
The monomials \(t^a=\prod_i t_i^{a_i}\), with
\(0\leq a_i<p\), span because \(L=k_0L^p\); their number
is the displayed degree, so they form an \(L^p\)-basis.
They continue to span in the union. Any finite relation between
them has all its coefficients in the \(p\)th powers of one
finite stage and is therefore trivial. Thus they form an
\(S_r^p\)-basis of \(S_r\).

Let \(e_1,\ldots,e_d\) be the known \(k_0\)-basis of
\(L\). Both \(t^ae_i\) and \(t^ae_i^p\) are
\(k_0^p\)-bases of \(L\). Their change-of-basis matrix is
computable over
\(k_0^p=\mathbb F_q(t_1^p,\ldots,t_r^p)\). In particular,
a coefficient \(A/B\) in \(k_0\) is expanded in its
restricted monomials by rewriting it as \(AB^{p-1}/B^p\)
and grouping the numerator's exponents modulo \(p\).
Solving the resulting finite linear system expresses every
\(x\in L\) uniquely as
\[
 x=\sum_a t^a c_a^p,\qquad c_a\in L.
\]
The inverse Frobenius of a coefficient in \(k_0^p\) is
computed by dividing exponents and using the inverse Frobenius
automorphism of the finite field. Hence every \(c_a\) receives
an exact finite name in the same stage. These are precisely the
component functions in the statement.

\paragraph{Decisions and witnesses.}
Haran's effective quantifier-elimination theorem applies to a
separably closed field with this named finite \(p\)-basis in
the language containing its component functions
\cite[Theorem 1.2 and Sections 1--3, pp. 464--469]{C5B28Haran}.
It supplies an explicit syntactic procedure for eliminating
quantifiers, rather than a solution oracle. Treat the finitely
many coefficients of a proposed system as parameters. Apply that
procedure to the existential formula for its unknowns. The
resulting quantifier-free formula is decidable using the field
arithmetic, equality, and component functions just constructed.
Inequations are allowed as logical negations of equations; over
the field they could also be expressed by adjoining inverses.
If the answer is positive, enumerate tuples of exact finite
names and test the original finite system. At least one tuple
satisfies it, so this search terminates and returns a witness.

For a finite-dimensional commutative \(S_r\)-algebra supplied
by a basis and multiplication table, write every unknown in that
basis. Each equation becomes finitely many coordinate equations
over \(S_r\). Each inequation becomes the finite disjunction
that at least one coordinate is nonzero. The same quantifier
elimination and subsequent witness enumeration therefore decide
and solve all such systems. No assumption that this algebra is
reduced or a field is needed.

For a monic polynomial of degree \(d\) over a finite
field extension \(L/S_r\), a monic factorization of degrees
\(j,d-j\), with \(1\leq j<d\), is a finite system for
the unknown coefficients of the two factors. Expressing those
coefficients in the \(S_r\)-basis of \(L\)
reduces it to the preceding decision. If all \(d-1\) systems
have negative answers, the polynomial is irreducible. Otherwise
the witness procedure produces a factor pair, and recursion by
degree gives the entire factorization. Leading coefficients,
constant polynomials, and the zero polynomial are handled
directly. A proposed tower is validated in order: decide
irreducibility of its next defining polynomial over the already
validated preceding field, and only then form the next power
basis. Thus field validity is not presumed in its own decision.

Finally, the separable part of an algebraic extension of a
separably closed field is trivial. The separable--purely
inseparable decomposition in
\cite[Section 9.14, Lemma 9.14.6, Tag 09HD]{Stacks} therefore
shows that every finite extension of \(S_r\) is purely
inseparable. Its algebraic closure is the same algebraic
closure as that of \(S_r\), and is purely inseparable over
each intermediate field. Each finite extension is consequently
separably closed as well. Every step above applies when \(p=2\);
the restricted monomial exponents are then zero or one.
\end{proof}

\begin{lemma}[Effective enumeration of all places and Laurent expansions]\label{c5agbasic28:593}
Here \(q\) is a prime power, a given finite field tower is given by monic irreducible defining polynomials and their power-basis coordinates, a place is a nontrivial discrete valuation trivial on \(\mathbb F_q\), and \(\mathcal O_v=\{0\}\cup\{x:v(x)\ge0\}\) is its valuation ring. The symbols \(K_v\) and \(\kappa_v((U))\) denote the corresponding completion and Laurent-series field.

Uniformly for every given finite tower \(K/\mathbf F_q(t)\),
there are ordinary algorithms for field arithmetic, equality,
enumeration, linear algebra, and univariate factorization.
The same assertions hold after every further supplied finite
tower, including inseparable towers.

There is an ordinary enumeration, with possible repetitions,
of all places \(v\) of \(K\). Each enumerated place includes a
finite field \(\kappa_v\), a named uniformizer \(u_v\in K\), and
an explicit embedding
\[
             K\longrightarrow \kappa_v((U)),
             \qquad u_v\longmapsto U,
\]
whose completion is an isomorphism
\(K_v\cong\kappa_v((U))\).
For a named nonzero element of \(K\), its valuation, leading
residue, and any prescribed finite Laurent expansion are
computable. All rings
\(\mathcal O_v/(u_v^N)\cong\kappa_v[U]/(U^N)\) are consequently
effective finite rings. An element of \(K\) with any prescribed
finite Laurent approximation in this completion can be found
by an ordinary algorithm.
\end{lemma}
\begin{proof}
The power bases of the tower give exact operations
and linear algebra. Rational-function names and finite tower
coordinates give an effective countable enumeration; equality
removes repetitions if desired.

\paragraph{Factorization, including inseparability.}
For a polynomial over \(k=\mathbb F_q(t)\), clear denominators
and take its primitive part in \(\mathbb F_q[t,X]\). Every
factor has total degree at most the input degree. Enumerate the
finite set of polynomials within that bound and use exact division
to find proper factors. Recursion by degree terminates; Gauss's
lemma gives the factorization over \(k\), with factors independent
of \(X\) becoming units.

There is an effective \(p\)th-root test in every finite
extension \(L/k\), whether or not it is separable. If
\(e_1,\ldots,e_s\) is its known \(k\)-basis, the elements
\(t^ae_i\), \(0\leq a<p\), form a \(k^p\)-basis of \(L\),
where \(k^p=\mathbb F_q(t^p)\). Frobenius carries the original
basis to the \(k^p\)-basis \(e_i^p\) of \(L^p\).
Expand a rational coefficient by \(A/B=AB^{p-1}/B^p\), grouping
exponents modulo \(p\). A finite linear system over \(k^p\)
then decides whether the input belongs to the span of the
\(e_i^p\). When it does, inverse Frobenius on the coefficient
rational functions and on the finite field computes its unique
root. This argument makes no separability assumption on \(L/k\).

Suppose \(L=E(\theta)\) is a separable simple step and
factorization over \(E\) is known. For monic separable
\(f\in L[X]\), enumerate \(c\in E\) until
\(N_{L/E}(f(X-c\theta))\) has no repeated roots. This norm is
a computable determinant. Its roots are
\(\beta+c\sigma(\theta)\), with \(\sigma\) an embedding
of \(L/E\) and \(\beta\) a root of \(\sigma(f)\).
Within one embedding the roots are distinct; for two different
embeddings their slopes are distinct. Each pair can therefore
collide for at most one \(c\). Only finitely many values are
excluded, whereas \(E\) contains the infinite field
\(\mathbb F_q(t)\). The search terminates.
The norm of an irreducible factor of the shifted polynomial is
a power of a single irreducible polynomial over \(E\), since
all its roots are the conjugates of one root. Separability of the
whole norm forces that power to be one and prevents repetitions
from distinct factors. Factor the norm over \(E\), take gcds
with the shifted polynomial over \(L\), and undo the shift.
This proves the separable-input step explicitly; compare the
classical algorithm credited in
\cite[Section 2.2, Theorem 2.1]{C5B28HarrisonTrainor}.

To treat a general polynomial over this field, split off any
nontrivial proper gcd with its derivative and recurse by degree.
Gcd one is the separable case. Derivative zero gives
\(f(X)=h(X^p)\); factor the lower-degree \(h\) recursively.
For an irreducible factor \(g\) of \(h\), the polynomial
\(g(X^p)\) is either irreducible or the \(p\)th power of
one monic irreducible polynomial. Indeed, if \(\beta\) is a
root of \(g\) and \(\alpha^p=\beta\), the extension
\(L(\alpha)/L(\beta)\) has degree either \(p\) or one.
In the former case the minimal polynomial of \(\alpha\) over
\(L\) has degree \(p\deg g\); in the latter its degree
over \(L\) is \(\deg g\)
and its \(p\)th power is \(g(X^p)\). The latter case occurs
exactly when every coefficient of \(g\) has a \(p\)th root
in the coefficient field. The root test above decides this and
constructs the irreducible factor. These recursions decrease degree.

For an arbitrary simple step \(L=E(\theta)\), write the
irreducible defining polynomial as \(G(X^{p^a})\), with
\(G\) separable. The field \(E'=E(\theta^{p^a})\) is an
explicit separable intermediate field and \(L/E'\) is purely
inseparable of exponent at most \(a\). For \(f\in L[X]\),
the polynomial \(f^{p^a}\) has coefficients in \(E'\),
where it can be factored by the preceding step. Under a purely
inseparable field extension, an irreducible polynomial has a
unique monic irreducible factor, with multiplicity a power of
\(p\). In a common algebraic closure, every automorphism
fixing the lower field fixes the purely inseparable extension,
since its elements are unique roots. Hence the orbit of distinct
roots is unchanged, and only its inseparable multiplicity can
change. At every proposed polynomial \(p\)th-root step, first test that
every exponent with nonzero coefficient is divisible by \(p\),
or equivalently that the derivative is zero, and then test that
every coefficient has a \(p\)th root. Divide those exponents
by \(p\) and take the coefficient roots when both tests pass.
Successive such steps remove exactly the purely inseparable
multiplicity and produce the irreducible factor over \(L\). Repeated exact
division of the original \(f\) recovers its multiplicities.
This proves factorization over arbitrary finite towers. The same
induction tests a proposed next defining polynomial over the
already validated preceding field, so it also decides validity
of further tower presentations. Zero and constant polynomials
are handled separately from these positive-degree recursions.

\emph{Finite certificates for places.}
Enumerate the following finite data:
\begin{enumerate}
\item elements \(u,a\in K\) and a polynomial
\(f(U,T)\in\mathbf F_q[U,T]\), monic in \(T\) and irreducible
over \(\mathbf F_q(U)\), with \(f(u,a)=0\);
\item rational expressions over \(\mathbf F_q\) for the original
\(t\) and every tower generator in \(u,a\), with
nonzero denominators and with the asserted equalities in \(K\);
\item a finite extension \(\kappa/\mathbf F_q\) and an element
\(a_0\in\kappa\) generating it, such that
\(f(0,a_0)=0\) and \(f_T(0,a_0)\ne0\).
\end{enumerate}
Every condition is decidable by the preceding algorithms or
finite-field computation. The second condition implies that
\(K=\mathbf F_q(u,a)\). It also forces \(u\) to be transcendental:
if \(u\) were algebraic over \(\mathbf F_q\), then the monic
equation would make \(a\) algebraic, and the asserted expression
for \(t\) would be impossible. Irreducibility of \(f\) therefore
identifies \(K\) with \(\mathbf F_q(U)[T]/(f)\).

The simple root \(a_0\) has a unique lift
\(\alpha(U)\in\kappa[[U]]\) solving \(f(U,\alpha(U))=0\).
Its coefficients are computed successively: at each degree
the correction coefficient is multiplied by the fixed unit
\(f_T(0,a_0)\). Sending \(a\) to \(\alpha(U)\) thus gives an
injective field map \(K\to\kappa((U))\).
The induced valuation has value group \(\mathbf Z\), since
\(u\) maps to \(U\), and residue field exactly \(\kappa\), since
the residue of \(a\) generates \(\kappa\).

For a named nonzero input, enumerate rational expressions in
\(u,a\) until exact field equality identifies one with the input;
the certificate guarantees that this search terminates. Substitute
that expression in the computed series. The numerator and denominator are nonzero series.
Successively compute coefficients until the first nonzero
one of each appears; injectivity guarantees termination.
This gives the valuation, leading coefficient, and every
further prescribed precision by series division.
Zero inputs are first detected by exact field equality.

These embeddings have dense image. For \(b\in\kappa\), express
\(b=P_b(a_0)\) with \(P_b\in\mathbf F_q[T]\) and use \(P_b(a)\)
as a lift. To approximate a finite Laurent polynomial,
correct its coefficients in increasing order, adding
\(u^jP_b(a)\) at the current degree \(j\). Each correction fixes
that coefficient and leaves all lower ones fixed. A finite
number of corrections attains any specified precision.
This proves both density and the asserted approximation
algorithm, and identifies the completion with
\(\kappa((U))\).

\emph{Every place occurs.}
The field \(K\), regardless of inseparability in its presentation, is the function field of a normal projective
curve over \(\mathbf F_q\) by
\cite[Theorem 53.2.6, Tag 0BY1]{Stacks}.
Its closed points give all places. The local rings are
discrete valuation rings and their residue fields are finite
extensions of \(\mathbf F_q\).
At such a point \(x\), choose a uniformizer \(u\in K\) and
an affine neighborhood on which it is regular.
The resulting finite-presentation map
\(\mathbf F_q[U]\to S\), \(U\mapsto u\), is étale at \(x\):
the map on local rings is flat since it is a torsion-free
module over a discrete valuation ring, \(u\) generates the
target maximal ideal, and the residue extension is finite
separable. These are exactly the hypotheses of
\cite[Lemma 10.143.7, Tag 00U6]{Stacks}.
After shrinking about \(x\), \cite[Proposition 10.144.4, Tag 00UE]{Stacks} gives a standard étale presentation
\[
 S_g\cong \mathbf F_q[U,T]_h/(F),
 \qquad F\text{ monic in }T,
\]
with \(F_T\) invertible. Let \(a\) be the image of \(T\) and let
\(f\) be its monic minimal polynomial over \(\mathbf F_q(U)\).
Because \(a\) is integral over \(\mathbf F_q[U]\), this monic
factor of \(F\) belongs to \(\mathbf F_q[U,T]\); equivalently,
use Gauss's lemma for the integrally closed polynomial ring.
Writing \(F=fh\), the nonzero residue of \(F_T(u,a)\) implies
that \(f_T(0,a_0)\ne0\). The standard presentation gives
\(K=\mathbf F_q(u,a)\) and \(\kappa(x)=\mathbf F_q(a_0)\).
Consequently all the data just constructed appear in the
enumeration. Its induced valuation is the given one, since
the local presentation embeds at the chosen simple root.
This proves completeness without an oracle for normalization
or for factoring polynomials over a completed field.
\end{proof}

\begin{proposition}[Noetherian arithmetic Galois towers are virtually procyclic]\label{c5agbasic29:597}
Let \(F\) be a number field, let \(S\) be a finite set of finite primes
of \(F\), and let \(K/F\) be an algebraic Galois extension.  Let \(R\) be
the integral closure of \(\mathcal O_F[S^{-1}]\) in \(K\).  If \(R\) is
noetherian, then \(\operatorname{Gal}(K/F)\) has an open procyclic
subgroup.  In particular, if \(K/F\) is an infinite pro-\(p\) extension,
there is a finite intermediate field \(F'/F\) such that \(K/F'\) is a
\(\mathbf Z_p\)-extension.
\end{proposition}
\begin{proof}
Write \(A=\mathcal O_F[S^{-1}]\).  The ring \(R\) is a normal domain,
integral over the Dedekind domain \(A\), with fraction field \(K\).
Its nonzero prime ideals are maximal.  Thus, under the stated
noetherianity hypothesis, \(R\) is Dedekind.

Fix a nonzero prime \(\mathfrak q\) of \(A\).  Choose
\(0\ne a\in\mathfrak q\).  Every prime of \(R\) over \(\mathfrak q\)
contains \(a\), so the factorization of \(aR\) in the Dedekind domain
\(R\) shows that there are only finitely many such primes.  Choose
one, \(Q\), and let \(D\subseteq G=\operatorname{Gal}(K/F)\) be its
decomposition subgroup.  The Galois action on the primes over
\(\mathfrak q\) is transitive, by the finite-extension statement
and compactness.  Consequently \(D\) is open in \(G\).

We also record explicitly the ramification consequence of
noetherianity.  The local ring \(R_Q\) is a discrete valuation ring;
normalize its valuation \(v_Q\) to have value group \(\mathbf Z\).
If \(\pi\in F\) is a uniformizer at \(\mathfrak q\), put
\(e_\infty=v_Q(\pi)>0\).  For a finite intermediate field
\(F\subseteq E\subseteq K\) and the induced prime \(Q_E\), the
restriction of \(v_Q\) to \(E^\times\) is a positive integral
multiple of the normalized valuation at \(Q_E\).  It follows that
\[
                 e(Q_E/\mathfrak q)\mid e_\infty.
\]
In particular, all finite-level ramification indices along \(Q\)
are bounded by the same integer.

For finite Galois intermediate fields, the inertia group has
order equal to that ramification index, and the quotient of the
decomposition group by inertia is the Galois group of the finite
residue-field extension.  We use the local decomposition and
inertia statements in \cite[Theorem 7.58 and Propositions 8.10--8.11, pp. 131 and 139--140]{C4MilneANT}.
Passing to inverse limits therefore gives an exact sequence
\[
  1\longrightarrow I\longrightarrow D\longrightarrow
  \operatorname{Gal}(\kappa(Q)/\kappa(\mathfrak q))
  \longrightarrow1,
\]
where \(I\) is finite: all its finite quotient orders are bounded
by \(e_\infty\).  The group on the right is procyclic because
\(\kappa(\mathfrak q)\) is finite.

Choose a topological generator \(\overline\sigma\) of \(D/I\) and
a lift \(\sigma\in D\).  The closed subgroup
\(H=\overline{\langle\sigma\rangle}\) is procyclic.  Its image
in \(D/I\) is compact and contains the dense cyclic subgroup
generated by \(\overline\sigma\), so that image is all of \(D/I\).
Hence \(D=HI\) and \([D:H]\le |I|\).  A closed finite-index
subgroup of a profinite group is open, so \(H\) is open in \(G\).
If \(G\) is infinite pro-\(p\), then \(H\) is an infinite procyclic
pro-\(p\) group, hence isomorphic to \(\mathbf Z_p\).  Its fixed
field is the required finite extension \(F'\).

We give the limit and finiteness arguments used above.
First, every algebraic element of \(K\) has a nonzero
\(A\)-multiple integral over \(A\), by clearing the finitely
many denominators in a monic polynomial. Thus
\(\operatorname{Frac}(R)=K\). Primes outside the finite set
\(S\) exist, and lying over supplies \(Q\).
For transitivity at the infinite level, finite Galois
subextensions have transitive prime actions. The sets of
automorphisms carrying the prescribed restricted primes to
one another are nonempty closed subsets of the compact group
\(G\); their finite intersections are nonempty by passing
to a common finite Galois subextension. Their intersection
therefore gives an automorphism carrying the full primes.
The stabilizer \(D\) is closed, and its finite index makes it open.

At every finite Galois level \(E\), the map \(D\to D_E\)
is onto. Indeed, extend an element of \(D_E\) to \(K\),
and then compose with an element of
\(\operatorname{Gal}(K/E)\) carrying its image prime back
to \(Q\); the latter exists by the same transitivity argument.
Finite-level residue actions are onto, so compactness gives
the stated surjection on the inverse limit. The residue
field of \(R_Q\) is the union of the finite-level residue
fields, and their Galois groups are generated compatibly
by finite-field Frobenius. The kernel \(I\) has images
of order at most \(e_\infty\) in all finite Galois levels.
If \(I\) had more than \(e_\infty\) distinct elements,
a common finite level separating \(e_\infty+1\) of them
would contradict that bound. This proves its finiteness
without assuming an additional infinite-ramification theorem.

Finally an infinite procyclic pro-\(p\) group is a quotient
of \(\mathbb Z_p\); a nonzero closed kernel would be open
and make that quotient finite. It is consequently
\(\mathbb Z_p\) itself. The open subgroup \(H\) need
not be normal in \(G\): the extension \(K/K^H\) is still
Galois with group \(H\), and \([K^H:F]=[G:H]\).
\end{proof}

\begin{lemma}[PAC fields exclude discrete valuation models]\label{c5agbasic29:598}
A field is pseudo-algebraically closed if every geometrically integral variety over it has a rational point. A pseudo-algebraically closed field admits no nontrivial discrete
valuation. Consequently it cannot be the fraction field of a
positive-dimensional noetherian domain.
\end{lemma}
\begin{proof}
Suppose a nontrivial discrete valuation exists on
\(K\), and normalize it as \(v:K^\times\to\mathbb Z\).
Choose \(t\) with \(v(t)=1\), a prime \(q\) different
from the characteristic, and an integer \(m\geq2\)
also prime to the characteristic. The affine curve
\[
                  y^q=t(1+t^q x^{mq})                     \tag{1}
\]
is geometrically integral. Indeed, over \(\overline K\)
the polynomial \(1+t^q x^{mq}\) has simple nonzero
roots: its derivative \(mq\,t^q x^{mq-1}\) is nonzero
there. At any such root \(a\), the monic polynomial
in \(y\) defining (1) is Eisenstein at \(x-a\).
It is therefore irreducible over \(\overline K(x)\),
and Gauss's lemma makes the corresponding affine
coordinate ring a domain over \(\overline K\).

There is no \(K\)-point. If \(x=0\) or \(v(x)\geq0\),
the right side has valuation one. If \(v(x)<0\), then
\(v(x)\leq-1\), whence \(q+mqv(x)<0\) and
\[
 v\bigl(t(1+t^q x^{mq})\bigr)=1+q+mqv(x)\equiv1\pmod q.
\]
There is no cancellation because the two terms in
parentheses have distinct valuations. In each case
the nonzero right side has valuation not divisible
by \(q\), and cannot be a \(q\)-th power. This contradicts
the PAC rational-point property.

If a positive-dimensional Noetherian domain \(B\)
had fraction field \(K\), choose a nonzero nonunit
\(b\) and a prime minimal over \((b)\). The principal
ideal theorem gives height at most one; it is not
the zero prime, so has height one. Its localization
\(A\) is a one-dimensional Noetherian local domain
with fraction field \(K\). The normalization
\(\widetilde A\) in \(K\) is Dedekind, and its spectrum
maps onto \(\operatorname{Spec}A\), by the
Krull--Akizuki consequence
\cite[Tag 09IG, Lemma 10.120.18 and proof]{Stacks}.
A localization above the maximal ideal is therefore
a nontrivial discrete valuation ring with the same
fraction field, a contradiction. This does not
assert finite normalization and does not require
excellence. Conversely a discrete valuation ring
itself is a positive-dimensional Noetherian model.

Hong discusses divisible value groups on PAC fields, citing
Fried--Jarden \cite[Section 5.6, Example 5.6.7]
{C5B29Hong2013}.
\end{proof}

\begin{lemma}[Primitive elements in one-variable residue fields]\label{c5agbasic29:599}
Let \(k\) be perfect, let \(\kappa/k\) be a finitely generated field
extension of transcendence degree one, and let \(\lambda/\kappa\)
be finite.  Then \(\lambda=\kappa(\overline u)\) for some
\(\overline u\in\lambda\), even when \(\lambda/\kappa\) is inseparable.
\end{lemma}
\begin{proof}
In characteristic zero the finite extension is
separable, and the primitive element theorem applies
\cite[Tag 030N, Lemma 9.19.1 and its proof]{Stacks}.
Suppose the characteristic is \(p>0\). Choose any
transcendence basis element \(t\) of \(\kappa/k\),
and put \(d=[\kappa:k(t)]\). Frobenius identifies
\(\kappa\) with \(\kappa^p\), and perfection of \(k\)
identifies its image of \(k(t)\) with \(k(t^p)\).
Thus
\[
 [\kappa^p:k(t^p)]=d,\qquad
 [\kappa:k(t^p)]=dp,\qquad [\kappa:\kappa^p]=p.             \tag{1}
\]
No separating condition on \(t\) has been imposed.

Let \(E\) be the maximal separable subextension of
\(\lambda/\kappa\); then \(E/\kappa\) is finite separable
and \(\lambda/E\) is purely inseparable. If
\(d'=[E:\kappa]\), Frobenius gives
\([E^p:\kappa^p]=d'\). Comparing the two degree
towers from \(\kappa^p\) to \(E\) gives
\([E:E^p]=p\), by (1). Iteration proves
\[
                         [E^{1/p^r}:E]=p^r
                         \quad(r\geq0),                 \tag{2}
\]
inside a fixed algebraic closure, where the roots
are unique.

Let \(e\) be the smallest exponent such that
\(\lambda^{p^e}\subset E\). If \(e>0\), some
\(b\in\lambda\) has \(b^{p^{e-1}}\notin E\);
its purely inseparable degree over \(E\) is \(p^e\).
Since \(E(b)\subset\lambda\subset E^{1/p^e}\),
(2) forces \(\lambda=E^{1/p^e}\). The same equality
is immediate if \(e=0\).

Choose a separable primitive element \(a\) for
\(E/\kappa\). By (1), choose
\(t_0\in\kappa\setminus\kappa^p\).
It cannot belong to \(E^p\): a \(p\)-th root in
the separable extension \(E/\kappa\) would be both
separable and purely inseparable over \(\kappa\),
and hence belong to \(\kappa\). If \(a\in E^p\),
replace it by \(a+t_0\); this preserves
\(\kappa(a)=E\) and makes \(a\notin E^p\).
Set \(\overline u=a^{1/p^e}\in\lambda\).
For \(e>0\), the polynomial \(T^{p^e}-a\) is
irreducible over \(E\), so
\(E(\overline u)=\lambda\) by (2). Moreover
\(a=\overline u^{p^e}\), hence
\(E=\kappa(a)\subset\kappa(\overline u)\).
Thus \(\lambda=\kappa(\overline u)\).
For \(e=0\), this is exactly the separable result.

The lemma is contained in Geyer's
Proposition 1.11(a)--(c), printed pages 13--14
of the 2013 publication \cite{C5B29Geyer2013};
the 2012 Winter School version states the same
imperfection-degree-one conclusion in
Proposition 6(c), printed page 7
\cite{C5B29Geyer2012}.
\end{proof}

\begin{lemma}[A uniform bound on residual inseparability]\label{c5agbasic29:600}
Let \(M/F\) be a finitely generated extension of fields of
characteristic \(p>0\).  There is a finite purely inseparable
extension \(F_0/F\), depending only on \(M/F\), with the following
property: for every finite extension \(L/F\) in a common
overfield for which \(LM/M\) is separable, we have
\[
                 [L:F]_{\mathrm{insep}}\mid [F_0:F].
\]
We may choose any \(F_0\) for which \(MF_0/F_0\) is separable.
In characteristic zero the corresponding bound is one.
\end{lemma}
\begin{proof}
Choose an integral finite-type \(F\)-scheme
with function field \(M\).
By \cite[Tag 0BXT, Lemma 33.27.4 and proof]{Stacks},
there is a finite purely inseparable extension
\(F_0/F\) such that its normalization after base
change is geometrically normal over \(F_0\).
Purely inseparable base change has one reduced
generic point, whose field is \(MF_0\).
Normalization preserves this function field.
Geometric normality implies geometric
reducedness of that field, equivalently
separability of the finitely generated
extension \(MF_0/F_0\). This proves existence.

Fix any such finite purely inseparable \(F_0/F\),
and put \(M_0=MF_0\), \(L_0=LF_0\).
The extension \(L_0M_0/M_0\) is finite separable,
by base change of \(LM/M\). Let \(E_0\) be the
maximal separable subextension of \(L_0/F_0\).
The extension \(L_0M_0/E_0M_0\) is purely
inseparable because \(L_0/E_0\) is; it is also
separable because it lies in the separable
tower over \(M_0\). Hence
\[
                         L_0M_0=E_0M_0.                 \tag{1}
\]
Separability of \(M_0/F_0\) is preserved by
extension of its coefficient field, so
\(E_0M_0/E_0\) is separable. Its algebraic
subextension \(L_0/E_0\) is therefore both
separable and purely inseparable, by (1).
It is trivial, and \(LF_0/F_0\) is separable.

Now let \(E\) be the maximal separable
subextension of \(L/F\). The extension
\(LF_0/EF_0\) is purely inseparable because
\(L/E\) is, and separable because \(LF_0/F_0\)
is. Thus \(LF_0=EF_0\), giving
\(E\subset L\subset EF_0\). Finite separable
and purely inseparable extensions of a field
are linearly disjoint. The degree tower gives
\[
 [L:F]_{\mathrm{insep}}=[L:E]\mid[EF_0:E]=[F_0:F].
\]
This proves the exact divisibility uniformly
for all eligible \(L\) and for any stated
choice of \(F_0\). In characteristic zero every
finite extension is separable, giving bound one.

The last paragraph in the current online proof of
Tag 0BXT descends a dense open \(V_K\subset X_K\),
but prints \(V\subset Y\), then uses
\(\nu^{-1}(V)\to V\) for \(\nu:Y\to X_{F_0}\).
The descended open must lie in \(X_{F_0}\),
the target of \(\nu\). This typing correction
leaves the normalization argument and theorem
unchanged. It is a source-proof
notation defect, not a false normalization theorem.
\end{proof}

\begin{proposition}[The vertical-component primes of a fixed cycle parameter scheme]\label{c5agbasic29:606}
Let \(L\) be a number field, \(R=\mathcal O_L[1/b]\) with \(b\ne0\), and let \(X/R\) be a fixed smooth projective model with an ample line bundle. Let \(\mathscr H_D/R\) be the projective parameter space for pairs of effective cycles of degree at most \(D\), with universal classes, and cover it by the explicitly presented affine charts \(\operatorname{Spec}B_j\). Here \(\operatorname{Min}(B_j)\) is the set of minimal prime ideals, and a vertical irreducible component has image a closed point of \(\operatorname{Spec}R\).

For this fixed arithmetic parameter space, write
\(\mathscr H_D=\bigcup_j\Spec B_j\) and set
\[
 \mathcal E_D^{\rm vert}
 =\left\{\mathfrak p\ne0:\ \mathfrak p=
           \mathfrak q\cap R\text{ for some }
           \mathfrak q\in\operatorname{Min}(B_j),
           \ \mathfrak q\cap R\ne0\right\}.
\]
This is precisely the set of places supporting a vertical
irreducible component of \(\mathscr H_D\).
Together with the bad-model places it is the component
exceptional set of the fixed-fiber lifting criterion proved below.
It is finite and computable by primary decomposition of the
chart ideals and contraction to the number ring.
It is contained in the support of every valid flatness
denominator in the preceding flatness-denominator lemma.
\end{proposition}
\begin{proof}
All schemes in the assertion are Noetherian.
Projectivity gives a finite affine subcover.
The irreducible components of an affine chart
are precisely \(V(\mathfrak q)\) for its
minimal primes \(\mathfrak q\). Intersecting
a global irreducible component with an open
chart which meets it gives a component of
that chart; conversely, the closure of a
chart component is a global component.
For the generic point of such a component,
the image in \(\operatorname{Spec}R\) is
\(\mathfrak q\cap R\). If this contraction
is nonzero, it is maximal, since \(R\)
is Dedekind, and the whole component lies
over that closed point. If it is zero,
the component dominates the base.
Projectivity then makes its image the
whole base. This proves the asserted
formula. There are finitely many components
on finitely many charts, so the set is finite.

We give the coefficient-ring part of the
computability assertion explicitly.
Choose an integral basis
\(1=\omega_1,\omega_2,\ldots,\omega_d\)
of \(\mathcal O_L\), and its integral
multiplication constants. The presentation
\[
 \mathcal O_L\simeq
 \mathbb Z[t_1,\ldots,t_d]/
 \bigl(t_1-1,\,
 t_i t_j-\sum_k c_{ij}^{\,k}t_k\bigr)                 \tag{1}
\]
is exact: the relations reduce every
polynomial to an integral linear combination
of the \(t_k\), and the independence of
the \(\omega_k\) proves injectivity.
Write \(b\) in this basis and adjoin a
variable \(s\) with relation \(bs-1\).
Every given chart is consequently an
explicit quotient
\[
 B_j\simeq\mathbb Z[t_1,\ldots,t_d,s,z_1,\ldots,z_m]/J_j.
                                                               \tag{2}
\]
Primary decomposition over the integer
polynomial ring is algorithmic
\cite[Sections 1--3, especially the
extraction lemma and Algorithms 1--3]
{C5B29PfisterSadiqSteidel2011}.
Compute its associated primes and retain
those minimal under inclusion.
Ideal containment is decidable by a
strong Gr\"obner basis over \(\mathbb Z\).
Eliminating the chart variables \(z_i\)
from each retained prime computes its
contraction to \(\mathbb Z[t_1,\ldots,t_d,s]\);
quotienting by the fixed base relations
computes its contraction to \(R\).
A contraction is zero exactly when its
preimage equals the base-relation ideal,
again an ideal-membership test.
This gives exactly the nonzero prime
ideals in the formula. Integral-basis
arithmetic then describes the corresponding
places of the number field.

The cited algorithm is used under its exact hypotheses: the extraction uses a
\emph{maximal} independent variable set
modulo the residual prime, as required
by its extraction lemma, and the
separator routine receives the list of
primes followed by the distinguished
prime. The printed pseudocode interface
needs these two qualifications.
The intended primary-decomposition
theorem, with those types and hypotheses,
is cited, not proved here.

Let \(d\ne0\) be any valid flatness
denominator from Lemma~\ref{c5agbasic29:605}.
Suppose a vertical minimal prime
\(\mathfrak q\) contracts to
\(\mathfrak p\), but \(d\notin\mathfrak p\).
The prime survives in \(B_j[1/d]\),
which is flat over \(R[1/d]\).
Choose \(0\ne a\in\mathfrak p\).
Multiplication by \(a\) is injective
on this flat module, by tensoring the
injection \(R[1/d]\xrightarrow{a}R[1/d]\)
\cite[Tag 0538, Lemma 15.22.9 and proof]{Stacks}.
It remains injective after localization
at the surviving minimal prime.
That localization is a nonzero
zero-dimensional Noetherian local ring,
hence Artinian. Its maximal ideal is
nilpotent, so the image of \(a\) is
nilpotent. Multiplication by a nilpotent
element cannot be injective on a nonzero
ring. This contradiction proves
\(d\in\mathfrak p\), and hence the
claimed containment in the support of \(d\).

The containment need not be equality:
embedded torsion can obstruct flatness
without producing a vertical minimal
prime. For example,
\[
                 \mathbb Z[\epsilon]/(p\epsilon,\epsilon^2)
                                                               \tag{3}
\]
has the single minimal prime
\((\epsilon)\), contracting to zero,
but has nonzero \(p\)-torsion. Its spectrum is
finite, hence projective, over
\(\operatorname{Spec}\mathbb Z\). Thus the distinction
already occurs for projective schemes;
no assertion that every nonflat prime
is a component-exceptional prime has
been made.

We now prove the fixed-fiber
lifting criterion. Fix a good geometric place
\(v\notin\mathcal E_D^{\rm vert}\),
an auxiliary prime \(\ell\) different
from its residue characteristic, a
rational Betti class \(t\), and the
embedding and geometric place used
to define \(\operatorname{sp}_{v,\ell}(t)\).
Suppose a represented pair at \(v\)
satisfies
\[
 \operatorname{cl}_{\ell}(Z_v^+-Z_v^-)
      =N\operatorname{sp}_{v,\ell}(t),
 \qquad \deg Z_v^\pm\leq D,\quad N\geq1.             \tag{4}
\]
We prove that a characteristic-zero
pair satisfies the same equality in
rational Betti cohomology with the
same \(N\) and degree bounds.

Choose a reduced irreducible component
\(C\) of the parameter scheme through
the given parameter point. It is
horizontal, since \(v\) is outside the
displayed component-exceptional set.
Every affine coordinate ring of \(C\)
is a domain into which \(R\) injects,
so it is torsion-free over \(R\), hence
flat by the Dedekind criterion.
Pass to the strict henselization
\(T=\operatorname{Spec}(R_v^{\rm sh})\).
The lifted point of \(C_T\) has a
generization over the generic point
of \(T\). Indeed, in an affine
neighborhood of that point, the
uniformizer is a nonzerodivisor by
flatness. Any minimal prime contained
in the point avoids it, by the
Artinian-local argument just used.
That minimal prime is the required
generic-fiber generization.
This proof needs flatness of the
chosen reduced horizontal component,
not flatness of the entire parameter
scheme.

Smooth proper base change, applied directly
over \(T\), where \(\ell\) is invertible, makes
\[
             \mathcal V_\ell
               =R^{2r}(f_T)_*\mathbb Q_\ell(r)
\]
a lisse sheaf on \(T\); here
\(r\) is the codimension of the
cycles. The locally constant
coefficient hypothesis is imposed
in applying
\cite[Expos\'e XVI, Theorem 2.1,
Corollary 2.2, and the proof through
Corollary 2.3 and Lemma 2.4]{SGA4}.
On the strictly henselian trait \(T\),
this sheaf is constant. Thus the
chosen generic \(\ell\)-adic
realization of \(t\) extends to a
constant section there, without
requiring \(t\) to be globally
Galois invariant over \(L\).

By the base-change property of the
universal classes, the difference of the
universal classes and \(N\) times
this section is a section of the
pullback lisse sheaf on the parameter
scheme over \(T\). Its value vanishes
at the chosen special point by (4).
Lisse sections and their vanishing
are preserved along geometric
generizations: one may check this
on a lattice modulo every
\(\ell^a\). Hence it vanishes at
the generic generization just found.
For the usual finite Hilbert
parameterization, the exact
universal-class input is
\cite[Cycle, Sections 2.3.1--2.3.4,
Lemma 2.3.7 and Theorem 2.3.8]
{C5B29SGA4HalfCycles}: the ambient
scheme is smooth over the parameter
base, and the universal subschemes
are flat with fibers of dimension
at most the cycle dimension.
Their structure sheaves give the
allowed finite-Tor-dimension weights.
Arbitrary base change identifies
the class with that of the
top-dimensional fundamental cycle,
including boundary fibers with
embedded or lower-dimensional
components. Neither smoothness nor
flatness of the parameter scheme
over \(R\) is required for this
class construction.

Over an algebraic closure of \(L\),
the ambient variety is fixed and its
cohomology sheaf is constant. The
geometric generic connected component
containing the generization therefore
has the same universal difference
class at every point. It has a
closed point over the algebraic
closure, and that point, its cycles,
and their finitely many equations
descend to a finite extension of
\(L\). The parameter space ensures
their original degree bounds.
Betti--étale comparison under the
chosen embedding carries the
\(\ell\)-adic equality to rational
Betti equality, since scalar
extension of a rational vector
space to \(\mathbb Q_\ell\) is
injective. This proves the full
fixed-fiber implication (4).
Inverting the bad-model primes
as well gives precisely the
component exception specified
in the statement.

\end{proof}

\begin{proposition}[Computing generic flatness over a number ring on a finite affine cover]\label{c5agbasic29:607}
The ring \(\mathcal O_K\) is the full ring of integers of the specified number field. For the bounded-cycle application, \(\mathcal Q_D\) is the stipulated projective parameter space of effective surface cycles with nonnegative integer coefficients and polarization degree at most \(D\), and \(\mathcal H_D=\mathcal Q_D\times_R\mathcal Q_D\) parametrizes pairs. Its finite affine presentations and universal families are the explicit parameter-space input. The term integral refers to the coefficients; the support need not be irreducible. The integer \(b_D\) excludes the residue characteristics of the chosen bad fibers.

Let \(R=\mathcal O_K[1/b_0]\), where \(K\) is an explicitly presented number
field and \(b_0\) is a positive integer. Given a finite affine cover and
equations for a finite-type \(R\)-scheme \(Y\), one can compute a positive
integer \(b\) such that \(Y_{R[1/b]}\) is flat over \(R[1/b]\).

In particular, apply this algorithm to the bounded cycle parameter space
constructed from equations for the individual cycle parameter space and its square. The resulting \(b\), enlarged
by \(b_0\) and the chosen coefficient characteristic, is a valid
exceptional integer \(b_D\) for the fixed-fiber arithmetic component-lifting criterion. It depends on the arithmetic model,
polarization and degree bound \(D\), and not on the target class or its
multiplier.
\end{proposition}
\begin{proof}
Let an affine chart have the finite presentation
\[
        B=R[x_1,\ldots,x_s]/(f_1,\ldots,f_a).
\]
Fix a global monomial order. A field
Gr\"obner-basis algorithm over the
explicit number field \(K\) computes
a finite monic basis
\(G=(g_1,\ldots,g_c)\) of the generic
ideal and retains identities
\[
     g_i=\sum_j u_{ij}f_j,\qquad
     f_j=\sum_i v_{ji}g_i.                          \tag{1}
\]
The algorithm tracks the first
expressions, and polynomial division
gives the second. Retain the
zero-remainder \(S\)-polynomial
reductions as well. This is a
finite list of polynomials with
algebraic-number coefficients.

Use an integral basis of the full
ring \(\mathcal O_K\). Express every
coefficient in that basis with
rational coordinates and take a
positive common denominator \(b_Y\)
for those finitely many rational
numbers. Then all coefficients
of \(G\), (1), and the reductions
belong to \(R'=R[1/b_Y]\).
The original coefficients already
belong to \(R\), and their possible
powers of \(b_0\) have already
been inverted. The identities
prove equality of the original
extended ideal and \((G)\) over
\(R'\), not merely equality over
the generic field.

Division by the monic \(G\) expresses
every quotient class over \(R'\)
as a linear combination of the
standard monomials. A relation
among these monomials maps to a
relation over \(K\), where field
normal-form uniqueness makes
every coefficient zero. Since
\(R'\hookrightarrow K\) is injective,
every coefficient was already
zero in \(R'\). Thus the localized
chart ring is free, possibly of
infinite rank, over \(R'\).
The argument uses only a global
monomial order and does not rely
on the comparison in
\cite[Section 3, Definitions 3.8--3.10,
Propositions 3.11 and 3.13,
and Remark 3.12]{C5B29HaimanSturmfels2004}.

The extreme generic ideals are included.
If the generic ideal is the unit ideal,
the retained expression for \(1\)
makes the localized chart empty,
whose zero module is free and flat.
If it is zero, the empty monic
basis gives the polynomial algebra.
Take the product of the finitely
many positive chart denominators.
Flatness is local on the source,
so the resulting positive integer
works for \(Y\). This proves the
effective assertion, with no bound
on its running time or minimality.
It refines the existence result
\cite[IV, Theorem 6.9.1 and
Lemma 6.9.2 with their proofs]
{c2ag05EGAIVtwo} and
\cite[Tag 052A, Proposition 29.28.1
and its proof]{Stacks}.

Here an effective
integral cycle means a sum
\(\sum_i n_i[Y_i]\), where the
coefficients \(n_i\) are nonnegative
integers. It need not have irreducible
support.
For the stipulated projective Hilbert
model, let \(\mathcal P_D\) be the
finite list of Hilbert polynomials
of the reduced integral surface
supports that occur with polarization
degree at most \(D\), computed with
a fixed very ample power \(H^m\).
The boundedness input is
\cite[Lemma 2.4 and Theorem 3.2]
{C4FGA221}. If \(\delta(P)\) is
twice the leading coefficient
divided by \(m^2\), the model is
the finite disjoint union
\[
 \mathcal Q_D=
 \coprod_{\substack{0\leq q\leq D,\,
       P_i\in\mathcal P_D,\ 1\leq n_i\leq D\\
       \sum_i n_i\delta(P_i)\leq D}}
       \prod_{i=1}^{q}\operatorname{Hilb}^{P_i}(X/R),
 \qquad
 \mathcal H_D=\mathcal Q_D\times_R\mathcal Q_D.       \tag{2}
\]
For \(D=0\), use the base with the
zero cycle; the empty product in
(2) includes that cycle for every
\(D\). Each support has positive
integral \(H\)-degree, so every
effective cycle of the bounded
degree occurs in this finite model.

All the factors in (2) are full
projective Hilbert schemes. At
their boundary points the universal
subschemes can be reducible,
nonreduced, or have embedded or
lower-dimensional components.
Their top-dimensional fundamental
cycles still have degree
\(\delta(P_i)\); weighted sums
therefore retain the bound.
The generally open locus of
geometrically integral subschemes
is not substituted for a projective
factor. The finite affine
presentations and universal families
in the statement are the explicit presentations of this
model. Once a finite polynomial
list and its Hilbert presentations
are given, all products and sums
in (2) are finite effective
operations. The ordinary
Grassmannian-equation construction
is described in
\cite[Section 4, Lemma 4.1,
Proposition 4.2 and equation (20)]
{C5B29HaimanSturmfels2004}.

Apply the chart algorithm
to \(\mathcal Q_D\) and, if desired,
to the charts of
\(\mathcal H_D\). Flatness of
\(\mathcal Q_D\) already implies
flatness of its self-product by
base change and composition.
Multiply the resulting integer
by \(b_0\), by the chosen auxiliary
coefficient prime \(\ell\), and
by any specified bad-fiber
characteristics not already
excluded. Call the product \(b_D\).
All of these inputs depend only
on the chosen model, polarization,
degree bound, and coefficient
prime, never on a target vector
or a positive multiplier.

The universal cycles on (2) are
flat over their parameter schemes
and have fiber dimension at most
two. The relative cycle classes
and their arbitrary-base-change
compatibility therefore have
exactly the hypotheses of
\cite[Cycle, Sections 2.3.1--2.3.4,
Lemma 2.3.7 and Theorem 2.3.8]
{C5B29SGA4HalfCycles}; the ambient
smoothness comes from the fixed
smooth projective arithmetic model.
Smooth proper base change for the
constant prime-to-characteristic
coefficients is
\cite[Expos\'e XVI, Theorem 2.1
and Corollary 2.2]{SGA4}.
Consequently, at a good place
not dividing \(b_D\), any bounded
pair with
\[
 \operatorname{cl}_{\ell}(Z_v^+-Z_v^-)
       =N\operatorname{sp}_{v,\ell}(t)
\]
lifts to a characteristic-zero
pair with the same positive
integer \(N\), the same degree
bounds, and rational Betti
difference \(Nt\). The proof
is the strict-henselian
generization, constant-section,
and finite-number-field point
argument of
Proposition~\ref{c5agbasic29:606}.
Here the full parameter scheme
is flat, so all of its components
are horizontal; thus every point
satisfies that argument.
\end{proof}

\begin{theorem}[Weighted quadratic paths]\label{c5agbasic31:640}
Let \(q\) be a prime power, let \(\psi\) be a nontrivial additive
character of \(\mathbb F_q\), and let \(t:\mathbb F_q\to[0,\infty)\).
For \(h\in\mathbb F_q^\times\) and \(k\ge1\), put
\[
 \begin{gathered}
 Q_k(x)=\sum_{i=1}^{k-1}x_ix_{i+1},\qquad
 S_k(h)=\sum_{x\in\mathbb F_q^k}\prod_i t(x_i)\psi(hQ_k(x)),\\
 N_k=\sum_{Q_k(x)=0}\prod_i t(x_i),\qquad
 M=\sum_x t(x).
 \end{gathered}
\]
Set \(D=\operatorname{diag}(t)\), \(a_x=\sqrt{t(x)}\),
\(K_h(x,y)=\psi(hxy)\), \(A=D^{1/2}K_hD^{1/2}\), and \(P=aa^*\).
Then
\begin{align*}
 S_k(h)&=a^*A^{k-1}a=\operatorname{Tr}(A^{k-1}P),\\
 \operatorname{Tr}(A^k)
 &=\sum_{x_1,\ldots,x_k}\prod_i t(x_i)
   \psi\!\left(h\left(\sum_{i<k}x_ix_{i+1}+x_kx_1\right)\right),\\
 \sum_{k\ge1}S_k(h)z^{k-1}
 &=-\left.\partial_u\log\det(I-zA-uP)\right|_{u=0}
 \qquad\text{for sufficiently small }z.
\end{align*}
With counting-measure norms, for \(k\ge2\),
\[
 qN_k=M^k+R_k,\qquad
 |R_k|\le(q-1)q^{(k-1)/2}\|t\|_2^2\|t\|_\infty^{k-2}.
\]
The bound is attained by \(t=1\) for every odd \(k\ge3\). At
\(k=2\) the zero exponent is interpreted as one, including when
\(t=0\).

For the cyclic ring \(\mathbb Z/q\mathbb Z\), where \(q\ge2\)
is any integer and \(\psi_h(x)=\exp(2\pi ihx/q)\), the corresponding
valid bound is
\[
 |R_k|\le q^{(k-1)/2}\|t\|_2^2\|t\|_\infty^{k-2}
 \sum_{h=1}^{q-1}\gcd(h,q)^{(k-1)/2},\qquad k\ge2.
\]
The field bound fails on this ring for \(q=4\), \(t=1\), \(k=3\).
The field expression also fails at \(k=1\) for some nonnegative
weights over a prime field.

For \(q=3\), \(h=1\), \(t=1\), and
\(\psi(x)=\exp(2\pi ix/3)\), the eigenvalues of \(K_h\) are
\(\sqrt3,-\sqrt3,i\sqrt3\), whereas
\[
 S_3=9,\qquad \operatorname{Tr}(K_h^2)=3,
 \qquad \operatorname{Tr}(K_h^3)=-3i\sqrt3.
\]
The matrix is not self-adjoint, and no nonzero complex scalar
multiple is a positive operator. Conjugating the character conjugates
the imaginary eigenvalue and the last trace.
\end{theorem}
\begin{proof}
In a product of the entries of \(A\) along an open path, each
interior vertex supplies its full weight and each endpoint supplies
one square root of its weight. The vectors \(a\) supply the remaining
endpoint factors. This proves \(S_k(h)=a^*A^{k-1}a\), including
\(S_1(h)=a^*a=M\). The rank-one trace identity
\(\operatorname{Tr}(Baa^*)=a^*Ba\) gives the second expression.
A trace of \(A^k\) also contains the matrix entry from \(x_k\) back
to \(x_1\), giving the closing edge in its stated formula. This
description includes \(k=1\), where the trace contains
\(\psi(hx_1^2)\) and is not the open-path sum.

For \(z\) near zero, let \(R_z=(I-zA)^{-1}\). The rank-one
determinant identity gives
\[
 \det(I-zA-uP)=\det(I-zA)\bigl(1-u\,a^*R_za\bigr).
\]
It follows directly, for example by choosing a basis beginning
with the rank-one image, from
\(\det(I-uv w^*)=1-u w^*v\). Choose the logarithm defined near
\((z,u)=(0,0)\) with value zero there. Its negative \(u\)-derivative
at zero is \(a^*R_za\). Expanding the convergent finite-dimensional
resolvent series proves the generating-function identity.

For \(b\ne0\), translating \(\sum_x\psi(bx)\) by a point \(v\)
with \(\psi(bv)\ne1\) multiplies the sum by that nonidentity character
value without changing it, so the sum vanishes. For \(b=0\) it
equals \(q\). In particular,
\[
 (K_hK_h^*)_{x,x'}=\sum_y\psi(h(x-x')y)
 =q\delta_{x,x'},\qquad \|K_h\|_{\mathrm{op}}=\sqrt q.
\]
Writing \(t\) also for the real column vector of weights, for
\(k\ge2\) we have
\[
 S_k(h)=t^{\mathsf T}K_hD K_hD\cdots D K_ht,
\]
with \(k-1\) factors \(K_h\) and \(k-2\) factors \(D\).
Cauchy--Schwarz and submultiplicativity therefore give
\[
 |S_k(h)|\le\|t\|_2^2q^{(k-1)/2}\|t\|_\infty^{k-2}.
\]
Character orthogonality also gives
\[
 q\mathbf1_{\{Q_k(x)=0\}}=\sum_{h\in\mathbb F_q}\psi(hQ_k(x)),
 \qquad qN_k=M^k+\sum_{h\ne0}S_k(h).
\]
Summing the preceding estimates proves the field bound. If \(t=0\)
all sums vanish, so the stated convention at \(k=2\) is valid.

When \(t=1\), orthogonality without complex conjugation yields
\(K_h^2=qJ\), where \(Jv(x)=v(-x)\). Since
\(J\mathbf1=\mathbf1\), for \(k=2m+1\ge3\),
\[
 S_k(h)=\mathbf1^{\mathsf T}K_h^{2m}\mathbf1=q^{m+1}.
\]
Hence \(R_k=(q-1)q^{m+1}\), exactly the claimed upper bound.
This calculation also holds in characteristic two.

On \(\mathbb Z/q\mathbb Z\) the orthogonality computation instead
gives
\[
 (K_hK_h^*)_{x,x'}=q\mathbf1_{\{h(x-x')=0\bmod q\}}.
\]
For \(g_h=\gcd(h,q)\), the equivalence classes in this display
have size \(g_h\). After reordering coordinates, the matrix is a
direct sum of blocks \(q\mathbf1_{g_h\times g_h}\), whose largest
eigenvalue is \(qg_h\). Thus
\(\|K_h\|_{\mathrm{op}}=\sqrt{qg_h}\). The same matrix product
estimate and the still valid character orthogonality identity
prove the cyclic-ring bound.

For the asserted counterexample on \(\mathbb Z/4\mathbb Z\),
\(Q_3=x_2(x_1+x_3)\). At a fixed \(x_2\), there are
\(4\gcd(x_2,4)\) pairs \((x_1,x_3)\) with \(Q_3=0\), where
\(\gcd(0,4)=4\). Therefore
\[
 N_3=4(4+1+2+1)=32,\qquad R_3=4\cdot32-4^3=64.
\]
The field expression would be \(3\cdot4\cdot4=48\); the corrected
cyclic-ring expression is \(16(1+2+1)=64\).
For the separate failure at \(k=1\), take \(q=3\) and the weights
\((1,1/2,0)\). Then \(Q_1=0\), so \(R_1=2M=3\), while the
putative continuation of the field bound is
\(2\|t\|_2^2/\|t\|_\infty=5/2\), with nonzero denominator.

Finally, with \(\omega=\exp(2\pi i/3)\),
\[
 K=\begin{pmatrix}1&1&1\\1&\omega&\omega^2\\1&\omega^2&\omega\end{pmatrix}.
\]
The vector \((0,1,-1)\) has eigenvalue
\(\omega-\omega^2=i\sqrt3\). On vectors \((a,b,b)\), the action
is \((a,b)\mapsto(a+2b,a-b)\), with characteristic polynomial
\(X^2-3\). These invariant subspaces give the three stated
eigenvalues. Their squares and cubes give the two traces; the
open-path calculation above gives \(S_3=9\). The nonreal diagonal
entry \(\omega\) rules out self-adjointness. Any nonzero scalar
multiple retains two opposite nonzero eigenvalues, which cannot
both be nonnegative real, as positivity would require. Complex
conjugation proves the final character-conjugation assertion.
\end{proof}

\begin{proposition}[An elliptic Frobenius that cannot be positive]\label{c5agbasic31:643}
The projective curve \(E/\mathbb F_3\) defined by
\(y^2z=x^3-xz^2\), with origin \(O=(0:1:0)\), is elliptic and
has \(\#E(\mathbb F_3)=4\). Its degree-one zeta factor is
\(P_1(T)=1+3T^2\). In a complex realization of the degree-one
Frobenius polynomial, normalized Frobenius has eigenvalues
\(i,-i\). No nonzero complex scalar multiple of this operator
is positive for any positive Hilbert inner product.

For the group-scheme kernel \(E[n]=\ker([n]:E\to E)\),
\[
 E[3](\overline{\mathbb F}_3)=\{O\},\qquad
 \operatorname{length}E[3]=9.
\]
Thus \([4]\) has one geometric fixed point and fixed-point scheme
of length nine.
\end{proposition}
\begin{proof}
On \(z=1\), the derivative with respect to \(x\) of
\(y^2-x^3+x\) is one. At infinity, the unique point is \(O\),
and the derivative with respect to \(z\) of
\(y^2z-x^3+xz^2\) is \(y^2+2xz=1\) at that point. These tests
remain valid over the algebraic closure, so the projective cubic
is geometrically smooth. The exact sequence
\[
 0\longrightarrow\mathcal O_{\mathbb P^2}(-3)
 \longrightarrow\mathcal O_{\mathbb P^2}
 \longrightarrow\mathcal O_E\longrightarrow0
\]
and the usual cohomology of projective space give
\(H^0(E_{\bar k},\mathcal O)=\bar k\) and
\(\dim H^1(E_{\bar k},\mathcal O)=1\), as in
\cite[Tag 0BYD]{Stacks}. Thus it is geometrically connected.
The components of a smooth curve are disjoint, so it is also
geometrically integral. With its rational point \(O\), it is an
elliptic curve.

For each \(x\in\mathbb F_3\), \(x^3-x=0\), giving exactly one
affine point with that \(x\), namely \(y=0\). Including \(O\)
gives four points. In \(\mathbb F_9=\mathbb F_3[i]\), \(i^2=-1\),
write \(x=a+bi\). Then \(x^3-x=bi\). For \(b=0\) there are
three affine solutions. Both \(i\) and \(-i\) are nonzero squares,
since \((1-i)^2=i\) and \((1+i)^2=-i\). Each of the six choices
with \(b\ne0\) therefore has two solutions. Hence
\(\#E(\mathbb F_9)=3+12+1=16\).

We use the projective-curve trace formula in its exact standard
scope: a smooth projective geometrically integral genus-one curve
over \(\mathbb F_q\) has two degree-one Frobenius eigenvalues
\(\alpha,\beta\), with
\[
 \#E(\mathbb F_{q^m})=1+q^m-\alpha^m-\beta^m,
 \qquad P_1(T)=(1-\alpha T)(1-\beta T).
\]
This is the projective portion of Tags 03V7--03V8
\cite{Stacks}; the underlying cohomological trace theorem is cited, not proved here. The two counts yield
\[
 \alpha+\beta=0,\qquad \alpha^2+\beta^2=-6,
 \qquad \alpha\beta=3.
\]
It follows that \(P_1(T)=1+3T^2\), with eigenvalues
\(i\sqrt3,-i\sqrt3\). After division by \(\sqrt3\) these are
\(i,-i\). Nonzero scalar multiplication keeps them opposite
and nonzero. They cannot both belong to the nonnegative real
axis, as the spectrum of a positive operator must; changing
a positive inner product does not change eigenvalues.

The group-scheme assertion also has a direct calculation that
does not use the trace formula. Let \(F:E\to E\) be the
\(3\)-power Frobenius. On the dense affine open \(y\ne0\), the
chord-and-tangent addition formulas give the doubling slope
\(1/y\), hence
\[
 x(2P)=x+\frac1{y^2},\qquad
 y(2P)=-y-\frac1{y^3}.
\]
The slope joining \(P\) and \(2P\) is consequently
\(y^3-1/y\). Therefore
\[
 x(3P)=y^6+y^2+x=x^9,
 \qquad y(3P)=(y^3-y^{-1})(x-x^9)-y=-y^9.
\]
For the last equality use
\(x^9-x=y^6+y^2=y^2(y^4+1)\); the first uses
\(y^2=x^3-x\). Equality on this dense open extends to equality
of morphisms on the integral curve with separated target:
\[
 [3]=-F^2,\qquad F^2+[3]=0.
\]
Frobenius is a homeomorphism on geometric points and is finite
on a finite-type scheme over the perfect field \(\mathbb F_3\):
on an affine presentation, its generators are integral over
their cubes and form a finite module over that subring.
Its square therefore has just \(O\) over \(O\), so
\(E[3]\) is finite and supported at \(O\).

The function \(t=-x/y\) is a uniformizer at \(O\). Indeed, in
the chart \(y=1\), with coordinates \(u=x/y\), \(v=z/y\),
the equation is \(v=u^3-uv^2\); its \(v\)-derivative at the
origin is one, so \(u\), and hence \(-u=t\), is a regular
parameter. The computed morphism gives
\([3]^*t=-t^9\). The completed local ring of the fiber is thus
\(\overline{\mathbb F}_3[[t]]/(t^9)\), of length nine.
Finally the fixed-point functor of \([4]\) is the kernel of
\([4]-[1]=[3]\), including its scheme structure. This proves
the last assertion.
\end{proof}
\paragraph{Sources.}
For the zeta function of an elliptic curve over a finite field see
\cite[Chapter~V, Section~2]{C5B31Silverman2009}. The projective trace
formula above is taken from the Stacks Project.

\begin{proposition}[Polynomial content and the positive valuations of roots]\label{c5agbasic32:649}
Let \(F\in\mathbb Z[X]\) be nonzero, with \(F(0)\ne0\), and let \(c(F)>0\) be the greatest common divisor of its coefficients. For a prime \(p\), extend the valuation normalized by \(v_p(p)=1\) to \(\overline{\mathbb Q}_p\), and set
\[
 I_p(F)=\sum_{F(\alpha)=0}\max\{0,v_p(\alpha)\},
\]
where roots occur with their multiplicities. Then
\[
 I_p(F)=v_p(F(0))-v_p(c(F)),\qquad
 \sum_p I_p(F)\log p=\log\frac{|F(0)|}{c(F)}.
\]
For every integer \(N\ge0\), if \(D_N(X)=\prod_{j=1}^N(X+j)\) divides \(F\) in \(\mathbb Z[X]\), then
\[
 \log(N!)\le\sum_p I_p(F)\log p
 \le\log M(F)-\log c(F),
 \qquad
 M(F)=|\operatorname{lc}(F)|\prod_{F(\alpha)=0}\max\{1,|\alpha|\},
\]
where the latter product uses the complex roots. For the divisor itself,
\[
 I_p(D_N)=\sum_{k\ge1}\left\lfloor\frac{N}{p^k}\right\rfloor,
 \qquad M(D_N)=N!.
\]
Empty products and \(0!\) are \(1\).
\end{proposition}
\begin{proof}
We first prove the valuation form of the Gauss lemma over any valued field. For a nonzero polynomial \(P\), write \(m(P)\) for the least valuation of its coefficients. Divide \(P\) by a coefficient realizing this least valuation; the resulting polynomial has coefficients in the valuation ring and nonzero reduction over its residue field. Applying this normalization to \(P\) and \(Q\), the product of their nonzero reductions is nonzero. Therefore
\[
 m(PQ)=m(P)+m(Q).
\]
For the finitely many roots of \(F\), one may work in a finite extension of \(\mathbb Q_p\) containing them. Factorization there gives
\[
 F(X)=a\prod_\alpha(X-\alpha),\qquad
 m(F)=v_p(a)+\sum_\alpha\min\{0,v_p(\alpha)\}.
\]
On the other hand,
\(v_p(F(0))=v_p(a)+\sum_\alpha v_p(\alpha)\), since no root is zero. Subtracting these identities and using \(m(F)=v_p(c(F))\) proves the formula for \(I_p(F)\). This also covers nonzero constant polynomials. Since \(|F(0)|/c(F)\) is a positive integer, unique factorization gives the asserted finite sum over primes.

The same Gauss-valuation identity shows that
\(c(PQ)=c(P)c(Q)\) for nonzero integral polynomials: both sides are positive integers with the same valuation at every prime. Write \(F=D_NG\). The monic polynomial \(D_N\) has content \(1\), whence \(c(F)=c(G)\), and
\[
 \frac{|F(0)|}{c(F)}
 =N!\frac{|G(0)|}{c(G)}\ge N!.
\]
The final factor is a positive integer. Over \(\mathbb C\), factorization gives
\[
 |F(0)|=|a|\prod_\alpha|\alpha|
 \le |a|\prod_\alpha\max\{1,|\alpha|\}=M(F).
\]
Taking logarithms proves both bounds. Finally the roots of \(D_N\) are \(-1,\ldots,-N\), so
\[
 I_p(D_N)=\sum_{j=1}^Nv_p(j)
 =\sum_{k\ge1}\#\{j\le N:p^k\mid j\}
 =\sum_{k\ge1}\left\lfloor N/p^k\right\rfloor.
\]
Their complex absolute values give \(M(D_N)=\prod_{j=1}^Nj=N!\).
\end{proof}
\paragraph{Sources.}
The multiplicativity of the Gauss norm and its consequences for contents are in Conrad's note \cite[Theorems 7--8 and Lemma 10]{C5B32ConradGauss}. The valuation-ring reduction argument above proves the needed multiplicativity over the finite extension containing the roots; no Newton-polygon theorem is used.

\begin{theorem}[The normalized pro-\(2\) Grothendieck--Teichm\"uller group]\label{c5agbasic32:646}
Let \(F\) be free pro-\(2\) on \(x,y\). Use normalized pairs \((\lambda,f)\), with \(\lambda\in\mathbb Z_2^\times\), \(f\in\overline{[F,F]}\), satisfying Drinfeld's two-cycle, hexagon and pentagon relations, with convention
\[
 \Phi_{\lambda,f}(x)=x^\lambda,\quad
 \Phi_{\lambda,f}(y)=f^{-1}y^\lambda f,\qquad
 (\lambda,f)(\mu,g)=(\lambda\mu,f\Phi_{\lambda,f}(g)).
\]
Let \(\mathrm{GT}_2\) be this group and \(M\) its multiplier kernel. For \(c=(-1,1)\) and any \(h\) with multiplier \(t\equiv5\pmod8\), the homomorphism
\[
 C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2\longrightarrow\mathrm{GT}_2,
 \qquad(s,\tau)\longmapsto(c,h),
\]
is an isomorphism. The multiplier identifies its abelianization with \(\mathbb Z_2^\times\). The group \(M\) is free pro-\(2\) on a null sequence \(z_3,z_5,z_7,\ldots\), where \(z_j\) has Magnus leading weight \(j\).
\end{theorem}
\begin{proof}
We retain the usual foundational properties of free pro-\(2\) groups: the faithful integral Magnus expansion, its primitive free-Lie leading terms, the pro-\(2\) Frattini criterion, and the universal property of a free pro-\(2\) group on a sequence converging to the identity. All uses of infinite rank below are made explicit. Existence of an element with multiplier \(t\equiv5\pmod8\) is supplied independently by Drinfeld's normalized arithmetic construction and the surjectivity of the cyclotomic character onto \(\mathbb Z_2^\times\). This uses no conclusion of Theorem~\ref{c5agbasic32:647}. The normalized action is faithful: equality on \(x\) determines \(\lambda\), and equality on \(y\) determines \(f\) up to a power of \(y\); zero abelianization removes that power. Since \(\lambda\) is odd, this action is trivial on \(F/\Phi(F)\). The automorphism kernel on that finite Frattini quotient is pro-\(2\). The defining equations are closed, so \(\mathrm{GT}_2\) is a compact pro-\(2\) group.

Put \(S=x-1\), \(T=y-1\), and filter the integral Magnus algebra by word degree. The first nonzero homogeneous term of an element of \(M\) is a free Lie polynomial. Linearizing the defining relations places it in
\[
 L_n=\mathfrak{grt}_{\mathbb Q_2,n}\cap\operatorname{Lie}_{\mathbb Z_2,n}(S,T).
\]
Group commutators induce the Ihara bracket
\[
 \{P,Q\}=[P,Q]+D_P(Q)-D_Q(P),\qquad
 D_P(S)=0,\quad D_P(T)=[T,P].
\]
Here the rational linear relations include the cabling relation. Drinfeld's Proposition~5.7 proves its redundancy in characteristic zero; an integral solution therefore satisfies that integral equation before reduction. We do not apply characteristic-zero redundancy in characteristic two \cite[Sections~4--5, especially Proposition~5.7]{C5B32Drinfeld1991}.

Each \(L_n\) is a saturated submodule of the finite free integral Lie lattice. Its reduction consequently injects into the space of characteristic-two solutions of the full linear relations, including cabling. Willwacher's Theorem~1.3 identifies that graded Lie algebra as free under the Ihara bracket on
\[
 s_3=[S+T,[S,T]],\qquad
 s_{n+2}=\{[S,T],s_n\}\quad(n\ge3\text{ odd}).
\]
This is Willwacher's theorem \cite[Theorem~1.3, Sections~2--4]{C5B32Willwacher2026}. We now pass to the integral lattice and to the group.

Write \(X=\log x\), \(Y=\log y\) only for the following low-degree calculation over \(\mathbb Q_2\). The hexagon's degree-two equation gives
\[
 \log f_h=a[X,Y]+\alpha[X+Y,[X,Y]]+O(4),
 \qquad a=\frac{t^2-1}{24}\in\mathbb Z_2^\times.
\]
The two-cycle relation makes the two degree-three coefficients equal. Substituting \(X=S-S^2/2+\cdots\), \(Y=T-T^2/2+\cdots\) and comparing the coefficient of \(S^2T\) in the integral Magnus expansion gives \(\alpha-a/2\in\mathbb Z_2\). Conjugation by \(c\) negates \(X,Y\). The degree-two terms of \([c,h]\) cancel, while its degree-three term is \(-2\alpha[X+Y,[X,Y]]\). Thus
\[
 z_3=[c,h]\quad\hbox{has leading reduction }s_3.
\]
In particular the coefficient multiplying \(s_3\) is an odd integral unit.

We induct on weight, maintaining an integral Hall basis for each previously treated \(L_j\), represented by group commutators in the constructed \(z_i\). At an even weight there is no new modular generator: all its Hall words are proper brackets of smaller odd generators. Their integral commutator lifts are linearly independent modulo~2 and span the modular solution space. Saturation places \(L_j/2L_j\) inside that space, while these lifts lie in \(L_j\); hence they form a basis modulo~2 and then an integral basis by Nakayama's lemma.

For an odd \(n\ge3\), suppose \(z_n\) has leading reduction \(s_n\). Form
\[
 v=h z_n h^{-1}z_n^{-t^n}.
\]
Its weight-\(n\) term cancels, since the multiplier acts by \(t^n\) on that weight. Modulo~\(2\), the substitutions \((1+S)^t-1\) and \((1+T)^t-1\) equal \(S,T\) through degree~3: \(\binom t2\) and \(\binom t3\) are even for \(t\equiv5\pmod8\). Here is the complete calculation in those two next weights. Work modulo \(2\), put \(C=[S,T]\), and write the Magnus conjugator of \(z_n\) through the required degree as
\[
 U=1+P_n+P_{n+1}+P_{n+2}.
\]
The degree-two term of \(f_h\) is \(C\). In the normalized product law, the conjugation of \(U\) by the outer factor \(f_h\) contributes \([C,P_n]\); substituting the images under \(\Phi_h\) contributes \(D_C(P_n)\); and applying the conjugated inverse factor \(f_h^{-1}\) contributes \(-D_{P_n}(C)\). Terms involving its degree-three part have weight at least \(n+3\), and products of two terms of \(U-1\) have weight at least \(2n>n+2\). The conjugator of \(h z_nh^{-1}\) is consequently
\[
 U+[C,P_n]+D_C(P_n)-D_{P_n}(C)
 \pmod{\text{weight greater than }n+2}.
\]
Since \(t^n\) is odd, multiplication by the conjugator of \(z_n^{-t^n}\) cancels \(P_n,P_{n+1},P_{n+2}\) in this calculation. The surviving term is precisely \(\{C,P_n\}=s_{n+2}\). Thus the weight-\(n+1\) term of \(v\) is even, and its weight-\(n+2\) reduction, after removal of that preceding term, is \(s_{n+2}\).

More explicitly, the even-weight term belongs to \(2L_{n+1}\). Express it in the already constructed even-weight Hall basis and multiply by the corresponding inverse even \(2\)-adic powers of its group-commutator lifts. These cancel it integrally. Such a correction has even coefficients through weight \(n+2\), because its leading weight is \(n+1\) and \(2(n+1)>n+2\). It therefore does not alter the indicated reduction. Call the corrected element \(z_{n+2}\). Its new generator and all proper Hall brackets give a basis of \(L_{n+2}\) by the same saturation and Nakayama argument. This completes the simultaneous induction in all weights.

The leading term of any element of \(M\) can now be cancelled using integral powers of these Hall commutators. Successive cancellation expresses it as a limit of elements in the subgroup generated by the \(z_j\). The filtration is separated by the Magnus embedding. Its closed decreasing terms have the following containment property: every identity neighborhood contains a sufficiently deep term, by compactness of the complement and the trivial intersection. The terms themselves need not be open or neighborhoods. Thus the limits converge in the pro-\(2\) topology, proving that the \(z_j\) generate \(M\) and form a null sequence.

They freely generate. Indeed, take a nonidentity word in the free pro-\(2\) group on a null sequence of symbols of weights \(3,5,7,\ldots\). Its first weighted Magnus term is a nonzero integral Lie polynomial \(R\); only finitely many symbols occur in that weight. Divide its coefficients by their common power of 2. Evaluation on the leading terms of the \(z_j\), followed by reduction modulo~2, is nonzero by the free Hall theorem just used. The induced leading derivation on the original Magnus algebra sends \(T\) to \([T,R]\). This is nonzero: the centralizer of \(T\) in the free associative series algebra consists of series in \(T\), whereas every nonzero evaluated Hall term has both variables and weight at least~3. Hence the word acts nontrivially. The map from the free pro-\(2\) group to \(M\) is injective as well as surjective.

The units \(-1,t\) generate \(\mathbb Z_2^\times\), and every \(z_j\) lies in the closed subgroup generated by \(c,h\). We have therefore obtained a surjection \(P=C_2*\mathbb Z_2\to\mathrm{GT}_2\). Its multiplier kernel is
\(K=\ker(P\to C_2\times\mathbb Z_2)\), since \((\epsilon,a)\mapsto(-1)^\epsilon t^a\) is an isomorphism. The index-two subgroup of \(P\) is free pro-\(2\) on \(\tau,s\tau s\); replacing the second generator gives the basis \(\tau,b_0\), where \(b_0=[s,\tau]\). The kernel \(K\) is free on the null sequence
\[
 b_{i+1}=[\tau,b_i],\qquad i\ge0.
\]
Here is an explicit verification of this infinite-rank assertion. Let \(L\) be free on null symbols \(\beta_i\). The rule \(\sigma(\beta_i)=\beta_{i+1}\beta_i\) induces on each finite truncation an automorphism whose action modulo Frattini is unipotent. Its closure is pro-\(2\), so compatible truncations define a continuous \(\mathbb Z_2\)-action on \(L\). The group \(L\rtimes\mathbb Z_2\) is generated by \(\tau,\beta_0\), with \([\tau,\beta_i]=\beta_{i+1}\). Conversely iterated commutators \([\tau,\ldots,[\tau,b_0]\ldots]\) converge to 1 in every finite \(2\)-group quotient, giving a continuous map from the null sequence into the free group on \(\tau,b_0\). These two maps are inverse on their generators. Their kernels over \(\mathbb Z_2\) identify \(K\) with \(L\).

Modulo the Frattini subgroup of \(M\), the construction above gives
\[
 [z_{n+2}]=(h-1)[z_n].
\]
Indeed \(1-t^n\) is even, and all even-weight correction factors are proper commutators. Thus the images of the \(b_i\) are the independent basis classes of \(z_{3+2i}\). The surjection \(K\to M\) induces an isomorphism on Frattini quotients. Since \(M\) is free, the map splits. If its kernel \(N\) were nontrivial, it would admit a nonzero continuous character to \(\mathbb F_2\). Its orbit under the compact group \(M\) is finite: continuity of conjugation and compactness of \(N\) give an open stabilizer. The finite-dimensional span is a representation of a finite \(2\)-group and contains a nonzero invariant character. Such a character extends across \(N\rtimes M=K\), by making it zero on the splitting. This contradicts the Frattini isomorphism. Hence \(K\simeq M\), and \(P\simeq\mathrm{GT}_2\). The abelianization and free-kernel assertions follow.
\end{proof}

\begin{theorem}[The arithmetic realization of \(\mathrm{GT}_2\)]\label{c5agbasic32:647}
Let \(\mathbb Q(2)\) be the maximal pro-\(2\) extension of \(\mathbb Q\) unramified outside~2 and infinity. The normalized Galois action on the pro-\(2\) geometric fundamental group of \(\mathbb P^1\setminus\{0,1,\infty\}\) induces an isomorphism
\[
 \operatorname{Gal}(\mathbb Q(2)/\mathbb Q)\xrightarrow{\sim}\mathrm{GT}_2
\]
with the conventions of Theorem~\ref{c5agbasic32:646}.
\end{theorem}
\begin{proof}
We use the normalized arithmetic construction and its two-cycle, hexagon and pentagon relations from Drinfeld's Section~4, together with the prime-to-residue-characteristic tame specialization theorem for a smooth marked curve \cite{C5B32Drinfeld1991,C4SGA1IX_X_XIII}. These give the actual Galois action; the following argument proves its precise kernel and image in this case.

First, a normalized automorphism \(\Phi_{\lambda,f}\) which is inner has \(\lambda=1\) by abelianization. Its conjugator centralizes \(x\), hence is \(x^a\) for \(a\in\mathbb Z_2\). For completeness, the centralizer assertion follows from the Magnus embedding: a series commuting with \(S=x-1\) is a series in \(S\), and retracting the free group by \(y\mapsto1\) identifies such a group element with a power of \(x\). The equation on \(y\) then gives \(f=y^b x^a\), up to replacing both exponents by their signs according to the chosen inner-conjugation convention. Its zero abelianization forces \(a=b=0\). Thus an inner normalized automorphism is the identity.

At every odd prime, the three marked sections have good disjoint reduction on \(\mathbb P^1\). Tame specialization says inertia acts trivially on the outer pro-\(2\) geometric group. The preceding paragraph upgrades this to triviality of the normalized action. Furthermore every normalized automorphism acts trivially on the Frattini quotient of the free pro-\(2\) group, and the kernel of its automorphism action on that quotient is pro-\(2\). Therefore the Galois action factors through
\(G=\operatorname{Gal}(\mathbb Q(2)/\mathbb Q)\).

Continuous quadratic characters of \(G\) correspond to the quadratic fields unramified outside~2. The fundamental-discriminant formula shows that the only nontrivial ones are
\(\mathbb Q(\sqrt{-1}),\mathbb Q(\sqrt2),\mathbb Q(\sqrt{-2})\): a squarefree radicand with no odd discriminant divisor is \(-1,2,-2\). Thus \(G/\Phi(G)\simeq\mathbb F_2^2\). Complex conjugation \(c'\) changes \(\sqrt{-1}\) and fixes \(\sqrt2\). The cyclotomic \(2\)-power extension lies in \(\mathbb Q(2)\), so choose \(h'\in G\) whose multiplier is \(t\equiv5\pmod8\). It fixes \(\sqrt{-1}\) and changes \(\sqrt2\), by their expressions in eighth roots of unity. Their classes form a basis of the Frattini quotient; hence \(c',h'\) topologically generate \(G\).

Since \((c')^2=1\), there is a surjection \(C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2\to G\). Its composite with the normalized action sends the two generators to \(c=(-1,1)\) and a multiplier-\(t\) element \(h\). Theorem~\ref{c5agbasic32:646} proves this composite is an isomorphism. The first map is therefore injective as well as surjective, and the second is an isomorphism too.
\end{proof}
\paragraph{Sources.}
The presentation of \(\operatorname{Gal}(\mathbb Q(2)/\mathbb Q)\) as the free pro-\(2\) product of \(C_2\) and \(\mathbb Z_2\) is Markshaytis's Theorem~1 \cite{C5B32Markshaytis1963}; the proof above does not use it.

\begin{theorem}[Integral leading terms and the exact depth-one ideal]\label{c5agbasic32:648}
For the normalized multiplier kernel \(M\) of Theorem~\ref{c5agbasic32:646}, let
\[
 L_n=\mathfrak{grt}_{\mathbb Q_2,n}\cap\operatorname{Lie}_{\mathbb Z_2,n}(S,T).
\]
The nonzero elements of \(L_n\) are exactly its possible Magnus leading terms of weight \(n\). The graded integral Lie algebra \(\bigoplus_nL_n\) is free under the Ihara bracket on one generator in each odd weight at least~3. For \(r\ge1\), the coefficient of \(S^{2r}T\) on \(L_{2r+1}\) takes precisely the values
\[
 2^{\,2r-2-v_2(r)}\mathbb Z_2.
\]
\end{theorem}
\begin{proof}
The integral Hall bases and their group lifts were constructed weight by weight in Theorem~\ref{c5agbasic32:646}. They prove both the containment of all group leading terms in \(L_n\) and realization of every nonzero integral linear combination: multiply the corresponding Hall commutators with their \(2\)-adic exponents. A nontrivial integral relation among these Hall words could be divided by the common maximal power of 2 and reduced to a nontrivial modular relation. Willwacher's free characteristic-two Lie theorem excludes this. Hence the integral graded algebra is free on the constructed odd generators.

It remains to determine the exact, possibly nonunit, depth-one coefficient. For \(g\in M\), let
\[
 B_g(S)=\sum_{k\ge0}[S^kT]f_g\,S^k\in\mathbb Z_2[[S]],
\]
where only words with exactly one \(T\), at the right end, are retained. The change in \(T\) caused by a multiplier-one conjugator has at least two occurrences of \(T\). The normalized product law consequently makes \(g\mapsto B_g\) additive. In particular it vanishes on all group commutators in \(M\). A direct depth-one expansion of conjugation by a multiplier-\(t\) pair gives
\[
 B_{hgh^{-1}}(S)=t\,B_g((1+S)^t-1).
\]
Put \(B_g(e^s-1)=\sum_k b_{g,k}s^k\) over \(\mathbb Q_2\). The corrected generator construction has only commutator correction factors, so the exact identity, not merely a leading congruence, is
\[
 b_{z_{n+2},k}=(t^{k+1}-t^n)b_{z_n,k}
 \qquad(n\ge3\text{ odd}).
\]

The coefficients \(a_j=[S^j]B_{z_3}(S)\) are bounded in \(\mathbb Z_2\). Mahler's interpolation theorem says that every continuous \(\mathbb Z_2\)-valued function on \(\mathbb Z_2\) has a unique uniformly convergent expansion \(\sum_j c_j\binom uj\), with \(c_j\to0\) \cite[Theorem~1 and its complete proof]{C5B32Mahler1958}. Consequently
\[
 \int\!\left(\sum_j c_j\binom uj\right)d\nu=\sum_j c_j a_j
\]
defines a continuous \(\mathbb Z_2\)-linear functional, or bounded \(\mathbb Z_2\)-valued measure. The formal binomial identity, coefficient by coefficient, yields
\[
 B_{z_3}(e^s-1)=\int e^{us}\,d\nu,
 \qquad (2r)!\,b_{z_3,2r}=\int u^{2r}\,d\nu.
\]
For every \(r\ge1\), the continuous function \(u^{2r}\) modulo~4 is the indicator of \(\mathbb Z_2^\times\). Thus all these moments are congruent modulo~4. At \(r=1\), \(B_{z_3}\) has no terms below degree~2, and its coefficient of \(S^2\) is odd by the construction of \(z_3\). Hence \(2!b_{z_3,2}\equiv2\pmod4\). Every even positive moment therefore has valuation exactly~1, and
\[
 v_2(b_{z_3,2r})=1-v_2((2r)!).
\]

Iterate the exact recurrence up to \(z_{2r+1}\), at \(k=2r\). The factors are \(t^{2r+1}-t^{2j+1}\), \(1\le j\le r-1\), and their valuations equal those of \(t^{2(r-j)}-1\). For \(t\equiv5\pmod8\), factorization of differences of squares gives
\[
 v_2(t^{2i}-1)=3+v_2(i).
\]
Indeed \(v_2(t^2-1)=3\); each subsequent squaring contributes one factor with valuation~1, while passage to an odd exponent contributes an odd geometric sum. Since \(z_{2r+1}\) begins in weight \(2r+1\), its coefficient of \(S^{2r}T\) equals \(b_{z_{2r+1},2r}\). Its valuation is therefore
\[
\begin{aligned}
 1-v_2((2r)!)+\sum_{i=1}^{r-1}(3+v_2(i))
 &=1-r-v_2(r!)+3(r-1)+v_2((r-1)!)\\
 &=2r-2-v_2(r).
\end{aligned}
\]
Here \(v_2((2r)!)=r+v_2(r!)\) follows by separating the even factors. Every proper Hall bracket has zero depth-one projection, because the depth-one map on \(M\) is additive. In weight \(2r+1\), the integral Hall basis consists of the one generator \(z_{2r+1}\) and such proper brackets. The image of its coefficient map is consequently exactly the displayed principal ideal, completing the proof.
\end{proof}

\subsection{Finite-field descent and CM arithmetic}

\begin{proposition}[The finite-field isogeny invariant]
\label{c6bt:finite-field-isogeny}
Let \(k=\mathbb F_q\), where \(q=p^a\), and let \(A/k\)
be an abelian variety. The \(p\)-divisible group over \(k\),
including its \(q\)-Frobenius descent, determines the
\(k\)-isogeny class of \(A\). For abelian varieties over
this same field, the following conditions are equivalent:
isogeny over \(k\); equality of
\[
 P_A(T)=\det(T-\pi_A\mid V_\ell A),\qquad \ell\ne p;
\]
equality of zeta functions; and equality of point counts over
every finite extension of \(k\). Every root of \(P_A\)
has absolute value \(\sqrt q\) under every complex embedding.
\end{proposition}

These are classical results. Tate's Theorem~1(c) gives the four
equivalent conditions \citep[p.~139]{C4Tate1966}.
The Dieudonn\'e realization of \(A[p^\infty]\) has the same
Frobenius polynomial, with the variance convention fixed;
Waterhouse--Milne explain this comparison and the characteristic-
\(p\) form of Tate's theorem in Theorems~5--7
\citep[pp.~56--58]{C6WaterhouseMilne1971}.
The absolute-value assertion is Weil's theorem; the Rosati
positivity proof is recalled by Oort in Sections~3.2--3.5
\citep[pp.~6--7]{C6Oort2007}. In particular, passage to geometric
Newton slopes discards information needed here.

For example, over \(\mathbb F_5\) the curves
\[
 E_1:y^2=x^3+x+1,\qquad E_2:y^2=x^3+x
\]
are nonsingular: their discriminants modulo \(5\) are
\(4\) and \(1\). For \(x=0,1,2,3,4\), the numbers of
affine points above \(x\) are respectively
\((2,0,2,2,2)\) and \((1,0,1,1,0)\). Adding the point
at infinity gives \(9\) and \(4\) points, hence
\[
 P_{E_1}(T)=T^2+3T+5,\qquad
 P_{E_2}(T)=T^2-2T+5.
\]
Both curves are ordinary, since their Frobenius traces are prime
to \(5\). Over \(\overline{\mathbb F}_5\), both BT groups
are \(\mu_{5^\infty}\oplus\mathbb Q_5/\mathbb Z_5\),
but their \(\mathbb F_5\)-isogeny classes differ. This is the
descent distinction in Oort's Section~9.6(2).

\begin{proposition}[CM conductors and a prescribed integral BT group]
\label{c6bt:cm-conductors}
Let \(A/K\) have dimension \(g\), where \(K\) is a number
field, and suppose that the action of a CM field \(F\) of
degree \(2g\) is defined over \(K\). Let \(\epsilon\)
be the Serre--Tate id\`ele character and let
\(\chi_\sigma\), for \(\sigma:F\hookrightarrow\mathbb C\),
be its algebraic Hecke characters. Then
\[
 A\text{ has good reduction at }v
 \quad\Longleftrightarrow\quad
 \epsilon|_{\mathcal O_{K_v}^{\times}}=1.
\]
All \(\chi_\sigma\) have the same finite conductor, and
\[
 \mathfrak f_A=\mathfrak f_{\chi_\sigma}^{2g},
 \qquad
 L(A/K,s)=\prod_{\sigma:F\hookrightarrow\mathbb C}
                 L_K(\chi_\sigma,s).
\]
Use the normalization in which a uniformizer corresponds to
arithmetic Frobenius and the local factor is the reciprocal
determinant of \(1-\operatorname{Frob}_vN(v)^{-s}\) on
inertia invariants.

Let \(S\) be the spectrum of a localization of
\(\mathcal O_K\), and let \(U\subseteq S\) contain the
generic point, with every omitted place above a fixed prime
\(p\). Suppose an abelian scheme \(A_U/U\), a BT group
\(M/S\), and an isomorphism
\(\phi:M_U\xrightarrow{\sim}A_U[p^\infty]\) are given.
There is a unique extension to an abelian scheme on \(S\),
together with the extension of this specified comparison.
For an abelian scheme on \(U\), existence of an extension is
equivalent to unramifiedness of its CM characters at all omitted
places; when \(M\) as above is given, that condition follows.
\end{proposition}

\begin{proof}
The character and conductor assertions are Serre--Tate's
Theorems~10--12 and Corollary~1 to Theorem~11
\citep[pp.~511--514]{C6SerreTate1968}. The realization is a
rank-one module over \(F\otimes\mathbb Q_\ell\);
splitting that algebra gives the characters indexed by
\(\sigma\). Taking determinants on inertia invariants gives
the displayed product of local factors, including at the bad
places.

For the assertion retaining \(\phi\), apply the mixed-
characteristic good-reduction criterion to every missing DVR:
extension of the generic BT group implies good reduction of
the abelian variety
\citep[Expos\'e~IX, Corollary~5.10, pp.~385--386]
{C5B30SGA7IX1972}.
The omitted set is finite. The local good models spread to
neighborhoods of those places and glue with \(A_U\), since
the N\'eron mapping property extends generic homomorphisms
uniquely over a DVR
\citep[Expos\'e~IX, Corollary~2.2.9]{C5B30SGA7IX1972}.
Equivalently, one can apply the normal-base extension theorem
of Krishnamoorthy--P\'al directly to \(S\).

Their Theorem~6.3 extends \(\phi\) and \(\phi^{-1}\)
uniquely over the normal scheme \(S\); their compositions
are identities because they are identities generically
\citep[Theorem~6.3 and Corollary~6.12]{C6KrishnamoorthyPal2021}.
Thus the extension realizes the original integral \(M\) and
the given \(\phi\). Finally, Serre--Tate's local criterion
identifies good reduction at the omitted places with the
stated unramifiedness. This proves both the equivalence and
its specified-comparison form.
\end{proof}

If an elliptic curve over \(\mathbb Q\) has CM defined only
over an imaginary quadratic field \(F\), the representation
over \(\mathbb Q\) is induced from its one-dimensional CM
representation over \(F\). Consequently its Hasse--Weil
\(L\)-function is the corresponding Hecke \(L\)-function
over \(F\). The split product over the base field in the
proposition requires that the full CM action be defined over
that base.

\begin{proposition}[The rational CM slope formula]
\label{c6bt:cm-slopes}
Let \(A\) have CM type \((F,\Phi)\), with good reduction
at a place above \(p\). Choose an identification of its CM
embeddings with \(p\)-adic embeddings. Arrange the integral
\(\mathcal O_F\)-action, or work up to isogeny. The factors
of its rational BT group associated with
\[
 F\otimes\mathbb Q_p=\prod_{w\mid p}F_w
\]
have height, dimension and slope
\[
 h_w=[F_w:\mathbb Q_p],\qquad
 d_w=\bigl|\Phi\cap\operatorname{Hom}(F_w,
                        \overline{\mathbb Q}_p)\bigr|,
 \qquad \lambda_w=\frac{d_w}{h_w}.
\]
When the CM action is defined over the residue field
\(\mathbb F_q\), its Frobenius \(\pi\) belongs to \(F\)
and
\[
 \lambda_w=\frac{w(\pi)}{w(q)}.
\]
If a residue-field extension is needed to define the action,
use its Frobenius and cardinality in this quotient; the
slopes are unchanged. These rational data specify neither an
integral lattice, a chosen order action, nor descent to a
specified finite field.
\end{proposition}

This is the Shimura--Taniyama formula in its BT form.
Tate gives the factor decomposition and its complete degree
argument in Lemma~5 and Section~5, Theorem~3
\citep[pp.~103, 106--108]{C6TateBourbaki352}.
For the normalization, the generic Tate module of the factor
has rank one over \(F_w\). The degree of a nonzero scalar
\(\alpha\) is therefore
\(|N_{F_w/\mathbb Q_p}(\alpha)|_p^{-1}\).
The degrees of the special-fiber Frobenius and of
multiplication by \(q\) are \(q^{d_w}\) and
\(q^{h_w}\). Taking their valuation ratio gives precisely
\(d_w/h_w\). The tangent representation gives the stated
\(d_w\). In the June 2007 Oort version the formula is
Theorem~9.8, following the discussion numbered~9.7
\citep[p.~16]{C6Oort2007}.

\subsection{A specified BT isomorphism and abelian constancy}

\begin{example}[An invertible BT map with a noninvertible algebraization]
\label{c6bt:prime-to-p-obstruction}
Let \(A\) be a positive-dimensional abelian variety over
\(\mathbb F_p\), and let \(\ell\ne p\) be prime.
The map \([\ell]\) is an automorphism of \(A[p^\infty]\),
and it is induced by an abelian homomorphism at the only point
of the base. No abelian-variety isomorphism induces that map.
\end{example}

\begin{proof}
Multiplication by \(\ell\) is invertible on every
\(A[p^n]\), with compatible inverses. The natural map
\[
 \operatorname{Hom}(A,B)\longrightarrow
 \operatorname{Hom}(A[p^\infty],B[p^\infty])
\]
is injective: a homomorphism killing every \(A[p^n]\)
factors through \([p^n]:A\to A\) for every \(n\),
whereas \(\operatorname{Hom}(A,B)\) is a finitely generated
torsion-free abelian group. An isomorphism inducing the given
BT map would thus equal \([\ell]\). Its degree would be
\(\ell^{2\dim A}>1\), which is impossible for an
isomorphism.
\end{proof}

\begin{theorem}[One-point algebraicity with a prescribed comparison]
\label{c6bt:one-point-algebraicity}
Let \(S\) be connected and locally Noetherian of
characteristic \(p\), let \(A/S\) be an abelian scheme,
and let \(B_S\) be a constant abelian scheme. A given
isomorphism
\[
 u:A[p^\infty]\xrightarrow{\sim}B_S[p^\infty]
\]
is induced by an isomorphism \(A\xrightarrow{\sim}B_S\)
if and only if it is induced by an abelian isomorphism at
one point of \(S\). If it is induced merely by a homomorphism
at one point, it extends to a unique homomorphism on \(S\).
No reducedness or normality is assumed.
\end{theorem}

\begin{proof}
We prove the stronger homomorphism assertion for any two
abelian schemes \(A,B\) over \(S\) and any BT homomorphism
\(u:A[p^\infty]\to B[p^\infty]\).

First, abelian homomorphisms are determined by their BT maps,
even after an arbitrary base change. Over a field this is the
divisibility argument just given. For an arbitrary base, the
functor \(\underline{\operatorname{Hom}}(A,B)\) is a
separated unramified scheme locally of finite presentation.
Over a locally Noetherian base this follows from Murre's
representability theorem, applied to
\(\operatorname{Corr}(A,B^\vee)\cong\operatorname{Hom}(A,B)\)
by abelian biduality, or from the pointed-Hom variant
at the end of his Section~3; the arbitrary-base assertion
follows by descending the two finitely presented abelian
schemes to a Noetherian base and then taking base change
\citep[Theorem~4, Corollary~1 and pp.~258--259]
{C5B30Murre1966}.
Its diagonal is both an open and a closed immersion.
Consequently the equalizer of two sections is open and
closed. If their BT maps agree, their restrictions to every
residue field agree, so the equalizer is the entire base.
This proves the required faithfulness, including over tensor
products of rings that need not be Noetherian.

We next prove a local algebraization statement. Let
\((R,\mathfrak m,k)\) be Noetherian local of characteristic
\(p\), and suppose \(u_k\) is induced by
\(v_0:A_k\to B_k\). Serre--Tate full faithfulness gives
unique compatible homomorphisms
\[
 v_n:A_{R/\mathfrak m^{n+1}}\longrightarrow
     B_{R/\mathfrak m^{n+1}}
\]
inducing \(u\) at every Artinian level
\citep[Theorem~1.2.1, pp.~143--144]{C6Katz1981}.
Formal full faithfulness for a proper source and a separated
finite-type target algebraizes them to
\(\widehat v:A_{\widehat R}\to B_{\widehat R}\)
\citep[Theorem~5.4.1, pp.~156--157]{C3EGAIIIone}.
The same faithfulness checks its group law. At each finite
BT level its map equals \(u\): their coordinate maps agree
modulo every \(\mathfrak m^{n+1}\), and the coordinate
modules are finite over the separated complete ring
\(\widehat R\).

The two pullbacks of \(\widehat v\) to
\(\widehat R\otimes_R\widehat R\) induce the same
pullback of \(u\). The arbitrary-base faithfulness just
proved makes them equal. Faithfully flat descent of
morphisms along \(R\to\widehat R\) now produces
\(v_R:A_R\to B_R\), inducing \(u\). This treats
nilpotents in \(R\) without replacing \(R\) by its
reduction.

Let \(Z\subseteq S\) be the set of points where the fiber
of \(u\) is algebraic. We show that \(Z\) is open. If
\(s\in Z\), the preceding local argument gives a
homomorphism over \(\mathcal O_{S,s}\). Since the schemes
are finitely presented, it spreads to a homomorphism \(v\)
on an affine neighborhood \(\operatorname{Spec}D\) of
\(s\), corresponding to a prime \(\mathfrak p\).
Shrink this neighborhood once so that
\[
 D\longrightarrow D_{\mathfrak p}
 \quad\hbox{is injective}.
\]
Here is the simultaneous shrinking argument. The finite set
\(\operatorname{Ass}(D)\) has some primes not contained
in \(\mathfrak p\). For each such prime choose an element
in it but outside \(\mathfrak p\), and invert the product.
All remaining associated primes are contained in
\(\mathfrak p\); hence every element outside
\(\mathfrak p\) is a nonzerodivisor, proving the displayed
injection.

For every \(n\), the coordinate algebra of \(A[p^n]\)
is finite locally free over \(D\), so it too injects into
its localization at \(\mathfrak p\). The two coordinate
maps defining \(v[p^n]\) and \(u[p^n]\) agree there,
and thus agree over \(D\). The same one neighborhood
works for all \(n\). It follows that \(v[p^\infty]=u\)
there, proving openness without an infinite intersection
of neighborhoods.

The set \(Z\) is also stable under specialization. Suppose
\(x\leadsto s\), with \(x\in Z\). A DVR trait maps to
\(S\) with generic point over \(x\) and closed point over
\(s\); this holds for any locally Noetherian scheme
\citep[Tag~054F]{Stacks}.
The homomorphism on the generic fiber of the pulled-back
abelian schemes extends across the DVR, because an abelian
scheme over a trait is the N\'eron model of its generic
fiber \citep[Expos\'e~IX, Corollary~2.2.9]
{C5B30SGA7IX1972}.
Its BT map is the pullback of \(u\): equality on the generic
fiber implies equality at each finite BT level by flatness
over the DVR. On the closed fiber we therefore obtain an
algebraization after a field extension of \(\kappa(s)\).
Its two pullbacks to the tensor square of that field
extension have the same BT map, hence are equal by the
faithfulness proved above. Field descent gives an
algebraization over \(\kappa(s)\) itself. Thus \(s\in Z\).

An open subset stable under specialization in a locally
Noetherian scheme is also closed: on each Noetherian affine,
it is a union of the finitely many irreducible components
whose generic points it contains. Hence \(Z\) is open
and closed. It is nonempty by hypothesis, and connectedness
gives \(Z=S\). The local algebraizations constructed above
then glue by faithfulness, producing the unique global
homomorphism.

Finally, if \(u_s\) is induced by an abelian isomorphism
at one point, \(u_s^{-1}\) is induced by its inverse.
Apply the homomorphism assertion separately to \(u\) and
\(u^{-1}\). Their algebraizations compose to the identity
by faithfulness, and are therefore inverse isomorphisms.
The converse follows by restriction to a fiber.
\end{proof}

The constancy question occurs in Grothendieck's cote~100,
in the discussion of a constant \(T_p\) and a connected
base \citep[scans~9 and~011]{GrothCote100}.
The preceding example isolates the extra condition needed
for a \emph{specified} BT isomorphism: algebraicity as a
homomorphism alone does not assert invertibility of its
algebraization.

\subsection{An elementary wreath quotient and transfer}
\begin{lemma}[The exact module quotient]
\label{c6wreath:quotient-transfer}
Let \(V\) be a finite-dimensional \(\mathbb F_2\)-vector space,
\(G=(V\oplus V)\rtimes\mathbb F_2\), with the last factor
interchanging the first two, and \(H=V\oplus V\). Put
\(\Sigma(x,y;\epsilon)=x+y\) and \(\tau=(0,0;1)\).
Then \(A_0=\ker\Sigma\) is the elementary abelian group
\(\mathbb F_2\oplus V\), where \((b,u)\) represents
\((u,u;b)\). The section \(v\mapsto(v,0;0)\) induces the action
\[
 v\cdot(b,u)=(b,u+bv).
\]
There is a surjection of \(V\)-modules
\[
 \phi:\mathbb F_2[V]\longrightarrow A_0,
                  \qquad e_g\longmapsto(1,g),
\]
and hence a surjection
\(\mathbb F_2[V]\rtimes V\twoheadrightarrow G\) over \(V\).
The transfer to the abelian subgroup \(H\) is
\[
            \operatorname{Ver}_{G,H}(x,y;\epsilon)
                        =(x+y,x+y).
\]
All assertions include \(V=0\).
\end{lemma}
The semidirect-product convention is the standard construction of
\cite[Definition~3.8 and Proposition~3.10, pp.~46--47]{C6MilneGroupTheory2025}.
The quotient and transfer assertions below are computed explicitly.

\begin{proof}
The sum map is a homomorphism because interchange preserves the sum.
Its kernel consists exactly of \((u,u;b)\). Diagonal translations
commute with interchange, and their multiplication is addition in
\(\mathbb F_2\oplus V\). Direct multiplication gives
\[
 (v,0;0)(u,u;b)(v,0;0)^{-1}=(u+bv,u+bv;b),
\]
which proves the stated action and the split description
\(G=A_0\rtimes V\).

The map on a general element of the regular module is
\[
 \phi\left(\sum_g a_ge_g\right)
             =\left(\sum_g a_g,\sum_g a_gg\right).
\]
It is surjective because \(e_0\) maps to \((1,0)\), and
\(e_v+e_0\) maps to \((0,v)\). Translation by \(v\) sends
\(e_g\) to \(e_{g+v}\), whose image is
\((1,g+v)=v\cdot(1,g)\). This proves equivariance and the induced
surjection of semidirect products, including the zero-dimensional case.

Use the two coset representatives \(1,\tau\) to compute transfer.
For \(g=(x,y;0)\in H\), the two factors are \(g\) and
\(\tau g\tau^{-1}=(y,x;0)\). Their product is
\((x+y,x+y)\). For \(g=(x,y;1)\), multiplication interchanges
the two cosets, and the factors are \(g\tau^{-1}=(x,y;0)\)
and \(\tau g=(y,x;0)\), with the same product. The target is
abelian, so the resulting transfer does not depend on these coset choices.
\end{proof}

\subsection{A quadratic step preserving ideal classes modulo two}

\begin{lemma}[Quadratic preservation and doubling]
\label{c6step:quadratic-preservation}
Let \(F\) be a number field and set
\[
 C_F=\operatorname{Pic}(\mathcal O_F[1/2])/2,\qquad
 r=\dim_{\mathbb F_2}C_F>0.
\]
Let \(S\) be a finite set of finite primes of \(F\) containing all
dyadic primes.  There is a quadratic extension \(L/F\) such that every
prime in \(S\) is unramified and inert, extension of ideals induces an
injection
\[
 j_{L/F}:C_F\hookrightarrow C_L,
\]
and
\[
 \dim_{\mathbb F_2}C_L\geq 2r.
\]
Moreover, \(L/F\) can be chosen to ramify at exactly one finite prime,
which is principal and outside \(S\), while every real place splits.
\end{lemma}

\begin{proof}
\par\medskip\noindent\textbf{The ordinary class field.}\quad
Localization identifies
\[
 \operatorname{Pic}(\mathcal O_F[1/2])
  =\operatorname{Cl}(F)/
       \langle[\mathfrak d]:\mathfrak d\mid2\rangle.
\]
Let \(K/F\) be the class field corresponding to the quotient
\(\operatorname{Cl}(F)\twoheadrightarrow C_F\).  Thus
\[
 Q:=\operatorname{Gal}(K/F)\simeq C_F\simeq\mathbb F_2^r.
\]
The extension is unramified at all finite primes, and every dyadic
prime and every real place splits completely.  The real-place
condition is essential here because the group used is the ordinary
class group.  This is the modulus-one class field correspondence,
followed by the quotient that kills the dyadic classes
\citep[Chapter~V, Theorems~3.5--3.6, p.~158;
Example~3.9, p.~159; Exercise~3.15, p.~160]{C4MilneCFT}.
Fix coordinates \(\lambda_1,\ldots,\lambda_r:Q\to\mathbb F_2\).

\par\medskip\noindent\textbf{A principal prime with all local prescriptions.}\quad
For each \(v\in S\), choose one prime \(w_v\) of \(K\) above it.
Prescribe at \(w_v\) a unit squareclass giving the unramified
quadratic extension of \(K_{w_v}\), and prescribe the squareclass
of \(1\) at every other prime of \(K\) above \(v\).
At odd residue characteristic this is a nonsquare residue unit.
At a dyadic completion it is also represented by a unit:
lift an irreducible residual polynomial \(T^2-T+\bar c\) to
\(T^2-T+c\).  Its derivative is a unit modulo the maximal ideal,
and its discriminant \(1-4c\) is a unit; the corresponding
unramified quadratic extension is obtained by adjoining
\(\sqrt{1-4c}\).
The existence and uniqueness of the unramified extension follows
from the correspondence with finite residue-field extensions
\citep[Proposition~7.50 and Example~7.54,
pp.~127--129]{C4MilneANT}.

These local squareclasses are open.  Indeed, for a normalized
valuation \(\operatorname{ord}_w\), taking
\(n>2\operatorname{ord}_w(2)\) makes every element of
\(1+w^n\mathcal O_{K_w}\) a square by Newton's lemma applied at
\(1\) to \(X^2-u\)
\citep[Theorem~7.32, pp.~120--121]{C4MilneANT}.
Weak approximation therefore gives \(a\in K^\times\) in all
prescribed local unit squareclasses and positive at every real place
\citep[Theorem~7.20, p.~114]{C4MilneANT}.

Choose a \(Q\)-invariant modulus \(\mathfrak m\) whose finite support
is the primes above \(S\), with exponents deep enough to preserve
these squareclasses, and whose infinite part contains all real
places of \(K\).  Let \(R/K\) be its ray class field, and set
\[
 h=\operatorname{Art}_{R/K}((a)).
\]
The field \(R/F\) is Galois: conjugation carries the ray class field
for \(\mathfrak m\) to the ray class field for the same invariant
modulus, and uniqueness applies.

Chebotarev gives a prime \(\mathfrak p\notin S\) of \(F\) and a
prime of \(R\) above it with Frobenius exactly \(h\)
\citep[Chapter~V, Theorem~3.23, p.~164]{C4MilneCFT}.
Since \(h|_K=1\), the prime \(\mathfrak p\) splits completely in
\(K/F\).  For the underlying prime \(\mathfrak P\) of \(K\),
the ray class is \([\mathfrak P]=[(a)]\), because the residue
degree of \(\mathfrak P/\mathfrak p\) is one.  Thus
\[
 \mathfrak P(a)^{-1}=(c),\qquad
 c\equiv1\pmod{\mathfrak m_0},
 \qquad c>0\ \hbox{at every real place}.
\]
Put \(\pi=ac\).  Then
\[
 (\pi)=\mathfrak P,
\]
so \(\pi\) is integral, has all the prescribed local squareclasses,
and is totally positive.  This argument does not require the
local prescriptions to be \(Q\)-invariant; only the modulus is
invariant.

Put
\[
 d=N_{K/F}(\pi),\qquad L=F(\sqrt d).
\]
Since \(\mathfrak p\) splits completely,
\[
 (d)=N_{K/F}(\mathfrak P)=\mathfrak p.
\]
Consequently \(d\) has odd valuation at \(\mathfrak p\), and
\([L:F]=2\).  It is positive at all real places of \(F\).

\par\medskip\noindent\textbf{Unramified inertness at the prescribed primes.}\quad
For each \(v\in S\), the local norm factorization is
\[
 d=\prod_{w\mid v}N_{K_w/F_v}(\pi).
\]
If \(v\) is dyadic, every extension \(K_w/F_v\) has degree one,
and exactly one factor is in the nontrivial unramified quadratic
squareclass.  Hence \(d\) has that squareclass in \(F_v\).

If \(v\) is nondyadic, each \(K_w/F_v\) is unramified.
All factors except the one at \(w_v\) are squares.
A finite-field norm takes a nonsquare to a nonsquare: the norm
of a multiplicative generator of the larger field generates
the multiplicative group of the smaller field.
Thus \(N_{K_{w_v}/F_v}(\pi)\) has nonsquare residue.
Again \(F_v(\sqrt d)/F_v\) is the unramified quadratic extension.
Therefore every prime of \(S\) is unramified and inert.

\par\medskip\noindent\textbf{The Kummer extension and its group.}\quad
For \(q\in Q\), put \(\pi_q=q(\pi)\), and choose \(z_q\) with
\(z_q^2=\pi_q\).  The squareclasses \([\pi_q]\) are independent:
at the prime \(q(\mathfrak P)\), precisely \(\pi_q\) has odd
valuation.  Hence
\[
 \widetilde N=K(z_q:q\in Q)
\]
has independent sign changes, with Galois group
\(\mathbb F_2[Q]\) over \(K\), by elementary Kummer theory
\citep[Chapter~VII, Appendix~A, Theorem~A.3,
p.~226]{C4MilneCFT}.
The automorphism \(x\in Q\) lifts by
\[
 x|_K=x,\qquad x(z_q)=z_{q+x}.
\]
The relations are preserved, and independence gives the monomial
basis, so these lifts are automorphisms that form a section.

Define
\[
 b_0=\prod_{q\in Q}z_q,\qquad
 b_i=\prod_{\lambda_i(q)=1}z_q\quad(1\leq i\leq r),
 \qquad N=K(b_0,b_1,\ldots,b_r).
\]
The functions \(1,\lambda_1,\ldots,\lambda_r\) are independent.
Therefore their corresponding radicands are independent, and
\[
 [N:K]=2^{r+1},\qquad b_0^2=d,\qquad L=F(b_0).
\]
The field \(N\) is Galois over \(F\), since sign changes preserve it
and
\[
 x(b_0)=b_0,\qquad
 x(b_i)=
 \begin{cases}
 b_i&\text{if }\lambda_i(x)=0,\\
 b_0/b_i&\text{if }\lambda_i(x)=1.
 \end{cases}
\]

Write \(A=\operatorname{Gal}(N/K)\) as pairs
\((t,z)\in\mathbb F_2\oplus\mathbb F_2^r\), according to the signs
on \(b_0,b_1,\ldots,b_r\).  Conjugation by the lift of \(x\in Q\)
acts by
\[
 x\cdot(t,z)=(t,z+tx).
\]
Consequently the triples in \(G=\operatorname{Gal}(N/F)\) multiply by
\[
 (t,z,x)(t',z',x')
   =(t+t',z+z'+t'x,x+x').
\]
The subgroup fixing \(L\) is
\[
 B=\operatorname{Gal}(N/L)
   =\{(0,z,x):z,x\in\mathbb F_2^r\}
   \simeq\mathbb F_2^{\,2r}.
\]
Thus \(N/L\) is elementary abelian.

This is the same finite quotient as
Lemma~\ref{c6wreath:quotient-transfer}.  Explicitly,
\[
 (t,z,x)\longmapsto(z,z;t)(x,0;0)
\]
identifies \(G\) with
\((Q\oplus Q)\rtimes\mathbb F_2\).
The present construction realizes the quotient on the dual
Kummer side by the affine-linear functions on \(Q\).

\par\medskip\noindent\textbf{All ramification and splitting conditions.}\quad
At every nondyadic prime different from \(\mathfrak p\), all the
radicands \(\pi_q\) are units, so their quadratic extensions are
split or unramified.  As \(K/F\) is unramified, this proves that
\(N/F\) is unramified there.

At \(q(\mathfrak P)\), precisely one radicand has odd valuation.
The residue characteristic is odd, so inertia in
\(\widetilde N/K\) has order two and changes the sign of \(z_q\)
alone.  Its image in \(G\) is
\[
 (1,q,0).
\]
Because \(\mathfrak p\) splits in \(K/F\), this is the full inertia
group in \(N/F\), and it meets \(B\) trivially.
Thus \(N/L\) is unramified above \(\mathfrak p\).
The extension \(L/F\) itself has ramification index two there.

At a dyadic prime \(v\), the primes of \(K\) above \(v\) form a
simply transitive \(Q\)-set.  At any fixed completion, exactly
one of the \(\pi_q\) has the nontrivial unramified quadratic
squareclass, and all others are squares.  The local extension
in \(\widetilde N/F\) is therefore contained in the unramified
quadratic extension of \(F_v\).  It already contains \(L_v\),
which is that quadratic field.  Hence, for each prime
\(\mathfrak n\) of \(N\) above the prime \(\mathfrak l\) of \(L\),
\[
 N_{\mathfrak n}=L_{\mathfrak l}.
\]
Every dyadic prime of \(L\) therefore splits completely in \(N/L\).

Finally, every real place of \(K\) sees all the conjugates
\(\pi_q\) as positive.  Adjoining their square roots preserves
all real embeddings.  Thus every real place of \(L\) splits in
\(N/L\).

We have proved that \(N/L\) is unramified at all finite primes
and split at every real and dyadic place.  The only finite
ramification in \(L/F\) occurs at the principal prime
\(\mathfrak p\).

\par\medskip\noindent\textbf{The class-rank quotient.}\quad
The ordinary class field correspondence now gives a surjection
\[
 \operatorname{Pic}(\mathcal O_L[1/2])\twoheadrightarrow B.
\]
Dyadic splitting permits localization at \(2\), and real splitting
ensures use of the ordinary rather than narrow class group.
Because \(B\) has exponent two, this factors through a surjection
\[
 \alpha:C_L\twoheadrightarrow B\simeq\mathbb F_2^{\,2r}.
\]
Therefore \(\dim_{\mathbb F_2}C_L\geq2r\).

\par\medskip\noindent\textbf{Full transfer and injectivity.}\quad
Set
\[
 \tau=(1,0,0),\qquad
 \iota:Q\hookrightarrow B,\quad x\longmapsto(0,x,0).
\]
The multiplication formula gives \(\tau^2=1\) and, for
\(b=(0,z,x)\in B\),
\[
 \tau b\tau^{-1}=(0,z+x,x),\qquad
 b(\tau b\tau^{-1})=(0,x,0).
\]
For \(g=(1,z,x)\notin B\), it gives
\[
 g^2=(0,x,0).
\]
With the coset representatives \(1,\tau\), these are exactly
the two cases of transfer:
\[
 \operatorname{Ver}_{G,B}(t,z,x)=\iota(x).
\]
In the coordinates of Lemma~\ref{c6wreath:quotient-transfer},
this is the diagonal map \(x\mapsto(x,x)\).

For completeness, its ideal-theoretic interpretation can be
checked directly.  Let \(\mathfrak v\nmid2\mathfrak p\), and let
\(g=(t,z,x)\) be a Frobenius element in \(G\) above it.
Its restriction to \(K\) is
\(x=\operatorname{Art}_{K/F}(\mathfrak v)\).
If \(t=0\), the prime splits in \(L\), and the Frobenius elements
of its two prime factors are \(g\) and
\(\tau g\tau^{-1}\).  If \(t=1\), it is inert in \(L\), and
the Frobenius of its sole prime factor over \(L\) is \(g^2\).
Thus in either case
\[
 \operatorname{Art}_{N/L}(\mathfrak v\mathcal O_L)
   =\iota\bigl(\operatorname{Art}_{K/F}(\mathfrak v)\bigr).
\]
This is also the reciprocity/extension-of-ideals compatibility
described after Proposition~3.18 in Milne's class field theory notes
\cite[Chapter~V, p.~162]{C4MilneCFT}.

Extend multiplicatively to ideals prime to \(2\mathfrak p\).
Every class of \(C_F\) has such a representative: dyadic factors
disappear upon localization, and
\(\mathfrak p=(d)\) is principal.  We obtain
\[
 \alpha\circ j_{L/F}
  =\iota\circ\operatorname{Art}_{K/F}:C_F\longrightarrow B.
\]
Since the Artin map \(C_F\to Q\) is an isomorphism and \(\iota\)
is injective, \(j_{L/F}\) is injective.  This finishes the proof.
\end{proof}

\section{Weil-number germs and the weight splitting}

We use the full Weil-number convention of
\cite[Definition~2.5]{C6MilneMotives1994}, including integrality after
multiplication by a power of the fixed prime. The finite-level tori and
the germ protorus are those of
\cite[\S3, pp.~23--24, equations~(26)--(28)]{C6MilneGerbes2003}.
The weight splitting is compatible with the earlier description in
\cite[Proposition~2.27 and Corollary~2.28]{C6MilneMotives1994}.

\begin{proposition}[The canonical identification of Weil-number germs]
\label{c6weil:germs}
Fix a rational prime \(p\) and an algebraic closure
\(\overline{\mathbf Q}\subset\mathbf C\).
For \(n\geq1\), let \(W(p^n)\) be the multiplicative group of nonzero
algebraic numbers \(a\) such that \(p^Na\) is an algebraic integer for
some \(N\geq0\), and such that, for one integer \(w\),
\[
 |\sigma(a)|=p^{nw/2}
 \qquad\text{for every complex embedding }\sigma.
\]
Use the transition maps
\[
 W(p^n)\longrightarrow W(p^{n'}),\qquad
 a\longmapsto a^{n'/n}\qquad(n\mid n'),
\]
and put
\[
 W=\varinjlim_{n\mid n'}W(p^n),\qquad
 \Gamma=W(p),\qquad
 \Gamma^0=\ker(w:\Gamma\to\mathbf Z).
\]
Then
\[
 \Phi:W\xrightarrow{\ \sim\ }\Gamma/\mu_\infty,\qquad
 [a,n]\longmapsto[a^{1/n}]
\]
is a canonical, weight-preserving isomorphism of discrete continuous
\(\operatorname{Gal}(\overline{\mathbf Q}/\mathbf Q)\)-modules.
Writing \(D(M)\) for the group of multiplicative type with character
module \(M\), one has canonical identifications
\[
 P=D(W)\simeq H^0\times\mathbf G_m,\qquad
 P_0\simeq H^0,\qquad
 H^0=D(\Gamma^0/\mu_\infty),
\]
where \(P_0=D(\ker(w:W\to\mathbf Z))\).
The protorus \(P\) is also the inverse limit of Milne's finite CM-field
levels \(P^K\).
\end{proposition}

\begin{proof}
\noindent\textbf{The groups and the root map.}
Weights add under multiplication. They change sign under inversion,
and integrality after a power of \(p\) is preserved under inversion
because
\[
 a\overline a=p^{nw},\qquad
 a^{-1}=p^{-nw}\overline a.
\]
Thus the indicated sets are groups. Their elements of finite order
are exactly the roots of unity.

Let \(a\in W(p^n)\), and let \(b^n=a\).
If \(p^Na\) is integral, then
\[
 (p^Nb)^n=p^{(n-1)N}(p^Na)
\]
is integral, and therefore \(p^Nb\) is integral. Every complex
conjugate of \(b\) has absolute value \(p^{w/2}\), so
\[
 b\in\Gamma,\qquad w(b)=w_n(a).
\]
Any two choices of \(b\) differ by an \(n\)-th root of unity.
Consequently \([b]\in\Gamma/\mu_\infty\) is choice independent.
If \(n\mid n'\), then \(b^{n'}=a^{n'/n}\), which proves
compatibility with the transitions. Products are respected after
passing to a common level. This constructs \(\Phi\).

Its inverse is
\[
 \Psi:\Gamma/\mu_\infty\longrightarrow W,\qquad
 [b]\longmapsto[b,1].
\]
Indeed, if \(\zeta\) has order \(r\), then the transition to level \(r\)
makes \(b\zeta\) and \(b\) equal. The two composites satisfy
\[
 \Phi\Psi([b])=[b],\qquad
 \Psi\Phi([a,n])=[b,1]=[b^n,n]=[a,n].
\]
For a Galois automorphism \(\sigma\), the element \(\sigma b\) is an
\(n\)-th root of \(\sigma a\), so \(\Phi\) and \(\Psi\) are
Galois equivariant. The actions are continuous for the discrete
topology because each algebraic representative has an open
stabilizer. The calculation of absolute values proves weight
compatibility.

\medskip
\noindent\textbf{The canonical weight section.}
The germ
\[
 \varepsilon=[p,2]\in W
\]
has weight one and is Galois fixed. Hence
\[
 \mathbf Z\longrightarrow W,\qquad m\longmapsto\varepsilon^m
\]
is a canonical Galois-equivariant section of the weight map.
Its image under \(\Phi\) is \([\sqrt p]\); changing the square root
changes it only by a root of unity. Thus, with
\(W_0=\ker(w:W\to\mathbf Z)\),
\[
 W_0\simeq\Gamma^0/\mu_\infty,\qquad
 W\simeq W_0\oplus\mathbf Z.
\]
Explicitly the latter decomposition on \(\Gamma/\mu_\infty\) is
\[
 [a]\longmapsto
 \bigl([a\,p^{-w(a)/2}],w(a)\bigr),
\]
with inverse
\[
 ([u],m)\longmapsto[u\,p^{m/2}].
\]
All square-root choices disappear in the quotient.
The kernel identified with \(\Gamma^0/\mu_\infty\) is the kernel of
the weight map.

\medskip
\noindent\textbf{The finite CM-field levels.}
For a finite Galois CM field \(K\subset\overline{\mathbf Q}\), let
\(W^K\) be the subgroup of germs having a representative in \(K\)
and satisfying
\[
 f_\pi^K(v):=s_\pi(v)[K_v:\mathbf Q_p]\in\mathbf Z
 \qquad(v\mid p),
\]
where for \(\pi=[a,n]\),
\[
 s_\pi(v)=\frac{\operatorname{ord}_v(a)}
                 {\operatorname{ord}_v(p^n)}.
\]
The slope is invariant under the transition maps. These are the
finite CM-field levels used in
\cite[p.~23, equation~(26)]{C6MilneGerbes2003}.

We verify that they exhaust \(W\). For any Weil number \(a\),
complex conjugation preserves \(\mathbf Q(a)\), since
\(\overline a=p^{nw}/a\). For every embedding \(\sigma\) of this
field, this involution satisfies
\[
 \sigma(\overline a)=p^{nw}/\sigma(a)=\overline{\sigma(a)}.
\]
If the involution is trivial, the field is totally real.
Otherwise its fixed field is totally real, its extension has degree
two, and it has no real embedding; hence it is CM.
The normal closure of a CM field is CM: on the compositum of its
conjugates, complex conjugation is a central involution, its fixed
field is totally real, and the extension has degree two.
A totally real field can first be adjoined an imaginary quadratic
field. Thus every representative lies in a finite Galois CM field
after an enlargement.

For a representative \(a\in W(p^n)\), enlarge that field further by
adjoining \(\mu_{p^n-1}\).
If \(p^n-1>1\), the unramified local cyclotomic extension
\(\mathbf Q_p(\mu_{p^n-1})/\mathbf Q_p\) has residue degree \(n\):
the order of \(p\) modulo \(p^n-1\) is \(n\), since no positive
smaller \(h\) can have \(p^n-1\mid p^h-1\).
If \(p^n-1=1\), then \(n=1\), and no enlargement is needed.
Consequently the residue degree \(f_v\) of every completion of the
enlarged field is divisible by \(n\).
With \(\operatorname{ord}_v(p)=e_v\), this gives
\[
 s_\pi(v)[K_v:\mathbf Q_p]
 =\frac{\operatorname{ord}_v(a)}{ne_v}\,e_vf_v
 =\frac{f_v\operatorname{ord}_v(a)}n\in\mathbf Z.
\]
Therefore \(\pi\in W^K\) for some \(K\).
If \(K\subset K'\), the local-degree formula multiplies
\(f_\pi^K(v)\) by the integer \([K'_{v'}:K_v]\), so these groups
are compatible with enlargements. Finite Galois CM fields form a
directed family under compositum, and hence
\[
 W=\varinjlim_K W^K.
\]

The valuation-and-weight map embeds \(W^K\) in
\(\mathbf Z^{\{v\mid p\}}\oplus\mathbf Z\).
To see injectivity, take a germ with zero weight and zero slopes
and a representative \(a\in K\). It is integral at primes away
from \(p\) by the full Weil condition and has valuation zero at
primes over \(p\), so it is an algebraic integer. Every complex
absolute value is one. Such an integer is a root of unity:
the minimal polynomials of all its powers have bounded degree and
bounded integral coefficients, so only finitely many powers are
possible. Its germ is therefore trivial.
Thus each \(W^K\) is a finite-rank free abelian group, with continuous
Galois action, and \(P^K=D(W^K)\) is a torus. It follows that
\[
 D(W)=\varprojlim_K P^K,
\]
as claimed.

\medskip
\noindent\textbf{Duality and its variance.}
The module \(\Gamma/\mu_\infty\) is torsion-free: if \(a^r\) is a
root of unity, then \(a\) is a root of unity.
More generally, any torsion-free discrete Galois module is the
filtered union of the finite-rank Galois-stable lattices generated
by finitely many finite Galois orbits. Its multiplicative-type
dual is consequently a protorus. This also applies to \(W_0\).
The dual of the split decomposition gives
\[
 P=D(W_0)\times D(\mathbf Z)
   \simeq H^0\times\mathbf G_m,
 \qquad P_0=D(W_0)\simeq H^0.
\]
Because \(D\) is contravariant, the weight map \(W\to\mathbf Z\)
gives the cocharacter \(\mathbf G_m\to P\); the section
\(\mathbf Z\to W\), \(1\mapsto\varepsilon\), gives the projection
\(P\to\mathbf G_m\). The inclusion \(W_0\subset W\) initially
gives the quotient \(P\to P_0\), which the canonical splitting
identifies with the indicated direct factor.
\end{proof}

\begin{remark}[The integrality clause in the abbreviated definition]
\label{c6finding:milne-integrality}
The short definition on the printed p.~23 of
\cite{C6MilneGerbes2003} gives the archimedean condition without
printing the power-of-\(p\) integrality condition. The full condition
appears in \cite[Definition~2.5(a),(b)]{C6MilneMotives1994} and is
the convention used in Proposition~\ref{c6weil:germs}.
Taken literally in isolation, the abbreviated condition defines a
larger group. For \(p\ne5\),
\[
 \alpha=\frac{3+4i}{5}=\frac{2+i}{2-i}
\]
has all complex conjugates of absolute value one, but has valuation
\(-1\) at the Gaussian prime \((2-i)\), which no power of \(p\)
can remove. For \(p=5\), the example
\[
 \beta=\frac{5+12i}{13}=\frac{3+2i}{3-2i}
\]
has the analogous negative valuation over \(13\).
Neither is a root of unity. Both have zero weight and zero
valuations at primes over \(p\); their nontrivial germs would
therefore obstruct the injectivity of the valuation-and-weight
map in the finite-level description if the omitted clause were
not restored. This finding concerns that short printed definition;
the full convention makes the comparison above valid.
\end{remark}

\begin{remark}[The printed transition target]
\label{c6finding:milne-transition}
The same paragraph on the actual p.~23 of
\cite{C6MilneGerbes2003} prints, for \(n\mid n'\), the exponent
\(n'/n\) with target \(W(p^{nn'})\).
These two indices are inconsistent. For example, take \(n=2\),
\(n'=4\), and \(a=p\), which has relative weight one in \(W(p^2)\).
The displayed power gives \(p^2\), but membership in \(W(p^8)\)
would require an integer weight \(w\) satisfying \(p^2=p^{4w}\),
or \(w=1/2\).
For the divisibility-directed system with exponent \(n'/n\), the
target must be \(W(p^{n'})\), as used in
Proposition~\ref{c6weil:germs}. This correction preserves the
relative weight and makes the transition system well defined.
\end{remark}

\par\medskip\noindent\textbf{Sources.}\quad
This is the classical Weil-protorus comparison and weight splitting
of Milne, at the full stated Weil-number convention.

\section{Real places and quadratic Artin tests}

\begin{proposition}[Quadratic tests for labeled real Frobenius]
\label{c6places:real-frobenius}
Let \(k\) be a number field with \(r_1\) real embeddings.
Once the real-Frobenius involution is retained at each labeled
place, \(\max\{r_1-1,0\}\) quadratic Artin objects suffice
to distinguish all the real embeddings. This holds for the
degree-zero realization with coefficients in \(\mathbb Z\),
\(\mathbb Q\), or \(\mathbb R\).
\end{proposition}

\begin{proof}
Choose a primitive element \(\theta\) for \(k/\mathbb Q\)
\cite[Section~9.19, Lemma~9.19.1]{Stacks}.
Distinct embeddings have distinct values on \(\theta\).
Order the real ones so that
\(u_1(\theta)<\cdots<u_{r_1}(\theta)\), and for each
\(1\leq j<r_1\) choose a rational number \(q_j\) strictly
between \(u_j(\theta)\) and \(u_{j+1}(\theta)\).
Use the finite étale quadratic scheme
\[
 S_j=\operatorname{Spec}k[T]/(T^2-(\theta-q_j)).
\]
For coefficients \(R\) in any of the three stated rings, its
degree-zero Betti realization at \(u\) is the permutation
module \(R^2\) on its two complex points. If
\(u(\theta)>q_j\), both points are real and conjugation has
matrix \(I_2\), of trace two. If \(u(\theta)<q_j\), the
points are exchanged and conjugation has matrix
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
of trace zero. The traces across the ordered tests distinguish
the \(r_1\) successive sign patterns. An isomorphism respecting
the labeled involutions preserves each trace, so cannot
identify distinct patterns. For \(r_1\leq1\) the empty list
already suffices.
\end{proof}

\section{A bounded number of sparse equations}

The following written-input bound uses the classical finite-field
indicator and monomial-summation method associated with
Chevalley and Warning \cite{C6Chevalley1935,C6Warning1935}.
Its underlying congruence is Fermat's; see also Lagrange's
derivation in \cite[No.~5]{C6Lagrange1771Wilson}.
Gopalan, Guruswami and Lipton give the corresponding sparse
modular counting algorithms and the product combining
prime-field equations
\cite[author preprint, Sections~3.1 and~3.3, pp.~5--8]
{C6GopalanGuruswamiLipton2008}.
The argument below records explicitly the dependence on the
number of equations and on binary coordinate labels.

\begin{remark}[A bibliographic correction]
\label{c6finding:warning-author}
The publisher metadata for \cite{C6Warning1935} incorrectly makes
``Herrn Chevalley'' a coauthor. The Hamburg journal archive lists Ewald
Warning alone; Chevalley is the subject of the preceding work, and the
misplaced words belong to the article title.
\end{remark}

\begin{theorem}[Bounded sparse systems]
\label{c6sparse:bounded}
Fix a prime \(p\) and an integer \(c\geq0\). Let \(r\geq1\),
and let at most \(c\) homogeneous polynomials over
\(\mathbb F_p\) be given as explicit sparse lists in
\(r\) homogeneous coordinates. Coefficients, exponents, and
coordinate labels are part of the written input, with exponents
and labels in binary. The number modulo \(p\) of common
\(\mathbb F_p\)-points in \(\mathbb P^{r-1}\) is computable
in deterministic polynomial bit time in the complete written
length \(L\). The ambient coordinate count may itself be
given in binary.

If \(T_i\) is the term count of the \(i\)-th equation, the
algorithm enumerates at most
\[
 \prod_i(1+T_i^{p-1})
\]
contributions. No smoothness, reducedness, dimension, or
complete-intersection hypothesis is required. For equations
having at most three terms, the same conclusion holds when
their number is \(O(\log L)\), with \(p\) and the implicit
constant fixed independently of the input.
\end{theorem}

\begin{proof}
Reduce coefficients, combine duplicate exponent vectors if
necessary, and discard zero terms and zero equations. A
nonzero constant equation gives the empty scheme and answer
zero. Every remaining equation \(f_i\) has positive
homogeneous degree. If there are no equations, the answer is
\[
 \#\mathbb P^{r-1}(\mathbb F_p)
 =1+p+\cdots+p^{r-1}\equiv1\pmod p.
\]

Suppose the remaining number of equations is \(q\). Fermat's
congruence shows that
\[
 \Delta(x)=\prod_{i=1}^{q}(1-f_i(x)^{p-1})
\]
is the indicator of their common affine zero set. If \(A\)
is the integer number of its points, then
\[
 A\bmod p=\sum_{x\in\mathbb F_p^r}\Delta(x)
 \quad\text{in }\mathbb F_p.
\]
For each factor, either choose its constant \(1\), or choose
an ordered tuple of \(p-1\) written monomials of \(f_i\),
multiply them, and attach one minus sign. There are at most
\[
 E=\prod_{i=1}^{q}(1+T_i^{p-1})
\]
such choices. Repeated exponent vectors can be processed
separately. Their accumulated contributions give the required
multinomial coefficients, so no additional factorial computation
or cancellation rule is needed.

For every nonnegative integer \(e\),
\[
 \sum_{a\in\mathbb F_p}a^e=
 \begin{cases}
  -1,&e>0\text{ and }p-1\mid e,\\
  0,&e=0\text{ or }p-1\nmid e.
 \end{cases}
\]
Here \(a^0=1\), including at zero, so the first excluded case
has sum \(p=0\) in the field. For a positive multiple of
\(p-1\), the nonzero elements all contribute \(1\).
Otherwise reduce the exponent to
\(t\in\{1,\ldots,p-2\}\). A polynomial of degree \(t\)
cannot vanish on all of \(\mathbb F_p^\times\), so there
is \(\lambda\in\mathbb F_p^\times\) with
\(\lambda^e\neq1\). Multiplication by \(\lambda\)
permutes the summation set and forces the sum to vanish.
At \(p=2\), this last case is empty.

Consequently an enumerated monomial \(a_\nu x^\nu\)
contributes zero unless every ambient exponent is a positive
multiple of \(p-1\). If it does satisfy that condition,
its contribution is \((-1)^r a_\nu\). In particular,
exponent zero must not be identified with a positive multiple
of \(p-1\).

Represent a chosen monomial by the dictionary of its occurring
coordinate labels and positive exponents. Merge equal labels
and add exponents when multiplying. If the number of distinct
labels is smaller than the binary integer \(r\), an ambient
exponent is zero and the contribution vanishes. If there are
exactly \(r\) distinct valid labels, they cover every
coordinate; test the positive written exponents for divisibility
by \(p-1\) and apply the preceding formula. Read the parity
of \(r\) from its last bit. This procedure never visits
unwritten coordinates. In particular, if some ambient
coordinate is absent from the whole input, the affine sum
is zero modulo \(p\).

Each chosen contribution multiplies at most \(q(p-1)\)
input monomials. Its exponents are therefore sums of at most
that many input exponents, and their binary lengths increase
by at most
\[
 \left\lceil\log_2(q(p-1)+1)\right\rceil.
\]
Only written labels are processed. Thus every contribution
has polynomial bit cost in \(L\) when \(q\leq c\), and
also when \(q=O(\log L)\) and \(p\) is fixed. For a
fixed equation bound,
\[
 E\leq(1+L^{p-1})^c.
\]
For trinomials with \(q\leq C_0\log_2(L+2)\),
\[
 E\leq(1+3^{p-1})^q
 \leq(L+2)^{C_0\log_2(1+3^{p-1})},
\]
where \(p\) and \(C_0\) are fixed. These are polynomial
bounds in the complete written length.

Finally the positive-degree homogeneous equations define an
affine cone containing the origin. Its nonzero rational points
form free orbits of size \(p-1\) under scalar multiplication,
one orbit for each projective rational point. If \(B\)
denotes the projective count, then
\[
 A=1+(p-1)B,\qquad B\equiv1-A\pmod p.
\]
Only the computed affine residue modulo \(p\) is needed,
because \(p-1\) is invertible modulo \(p\). The initial
constant-equation check ensures that the origin is present
when this identity is used. Rational points depend only on
the vanishing equations, so the argument applies equally to
nonreduced and non-equidimensional common zero schemes.
No saturation or coordinate-content division is performed.
\end{proof}

\begin{remark}[Affine and projective presentations]
The affine indicator calculation also applies to nonhomogeneous
sparse polynomials. To use a projective presentation instead,
homogenize each equation in a new coordinate \(h\), at its
own maximum total degree. This preserves term count and has
polynomial binary cost. The affine count equals
\[
 \#V(F_1,\ldots,F_q)(\mathbb F_p)
 -\#V(F_1,\ldots,F_q,h)(\mathbb F_p).
\]
The second term removes the points at infinity. The conversion
adds one coordinate and at most one equation, preserving both
the fixed equation-count regime and the logarithmic trinomial
regime. For the homogeneous systems of the theorem, the simpler
cone identity already gives the projective count directly.
\end{remark}
\space
\backmatter
\bibliographystyle{seriesnat}

\space
\end{document}